\documentclass[11pt,twoside]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[letterpaper,inner=30mm,outer=29mm,top=29mm,bottom=29mm,
  headheight=23pt,headsep=16pt]{geometry}
\usepackage{newpxtext}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newpxmath}
\ifdefined\pdfglyphtounicode
  \def\MapMathSizes#1#2{%
    \pdfglyphtounicode{#1big}{#2}%
    \pdfglyphtounicode{#1Big}{#2}%
    \pdfglyphtounicode{#1bigg}{#2}%
    \pdfglyphtounicode{#1Bigg}{#2}}
  \MapMathSizes{parenleft}{0028}
  \MapMathSizes{parenright}{0029}
  \MapMathSizes{bracketleft}{005B}
  \MapMathSizes{bracketright}{005D}
  \MapMathSizes{braceleft}{007B}
  \MapMathSizes{braceright}{007D}
  \MapMathSizes{floorleft}{230A}
  \MapMathSizes{floorright}{230B}
  \MapMathSizes{ceilingleft}{2308}
  \MapMathSizes{ceilingright}{2309}
  \MapMathSizes{radical}{221A}
  \pdfglyphtounicode{dotacc}{02D9}
  \pdfglyphtounicode{nequivalence}{2262}
  \pdfglyphtounicode{barex}{007C}
  \pdfglyphtounicode{bardblex}{2016}
  \pdfglyphtounicode{hatwide}{02C6}
  \pdfglyphtounicode{hatwider}{02C6}
  \pdfglyphtounicode{hat6}{02C6}
  \pdfglyphtounicode{tildewide}{02DC}
  \pdfglyphtounicode{parenlefttpA}{239B}
  \pdfglyphtounicode{parenleftexA}{239C}
  \pdfglyphtounicode{parenleftbtA}{239D}
  \pdfglyphtounicode{parenrighttpA}{239E}
  \pdfglyphtounicode{parenrightexA}{239F}
  \pdfglyphtounicode{parenrightbtA}{23A0}
  \pdfglyphtounicode{bracelefttp}{23A7}
  \pdfglyphtounicode{braceleftmid}{23A8}
  \pdfglyphtounicode{braceleftbt}{23A9}
  \pdfglyphtounicode{braceex}{23AA}
  \def\MapLargeOperator#1#2{%
    \pdfglyphtounicode{#1display}{#2}%
    \pdfglyphtounicode{#1text}{#2}}
  \MapLargeOperator{union}{22C3}
  \MapLargeOperator{intersection}{22C2}
  \MapLargeOperator{product}{220F}
  \MapLargeOperator{summation}{2211}
  \pdfglyphtounicode{tfm:txsyb/R}{211D}
  \pdfglyphtounicode{tfm:txsyb/C}{2102}
\fi
\usepackage{microtype,booktabs,tabularx,longtable,array,enumitem}
\usepackage{xcolor,graphicx,fancyhdr,needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,patterns}
\usepackage{xurl}
\definecolor{ink}{HTML}{162D41}
\definecolor{teal}{HTML}{006C68}
\definecolor{mist}{HTML}{E8F3F0}
\definecolor{rust}{HTML}{A3441E}
\usepackage[unicode,final,breaklinks=true,colorlinks=true,linkcolor=teal,
  citecolor=teal,urlcolor=teal,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Robust positive metric entropy in the conservative H\'enon family},
  pdfauthor={},
  pdfkeywords={area-preserving maps, elliptic cycles, metric entropy, period doubling,
    SRB measures, Lean 4},
  pdfsubject={Local entropy, elliptic periodic orbits and separated SRB measures}}
\setlist{leftmargin=*,itemsep=3pt,topsep=5pt}
\renewcommand{\headrulewidth}{0.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{teal}\leaders\hrule height\headrulewidth\hfill}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem*{mainAone}{Theorem A1}
\newtheorem*{mainAtwo}{Theorem A2}
\newtheorem*{mainAthree}{Theorem A3}
\newtheorem*{mainAfour}{Theorem A4}
\newtheorem*{mainAfive}{Theorem A5}
\newtheorem*{mainTfour}{Theorem T4}
\newtheorem*{mainTfive}{Theorem T5}
\newtheorem*{mainTsix}{Theorem T6}
\newtheorem*{mainB}{Theorem B}
\newcommand{\lean}[1]{\begingroup\small\color{teal}\nolinkurl{#1}\endgroup}
\newcommand{\file}[1]{\begingroup\small\nolinkurl{#1}\endgroup}
\newcommand{\guide}[1]{\par\smallskip\noindent{\small\color{ink}#1}\par\medskip}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}

\newcommand{\dd}{\mathrm{d}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\eps}{\varepsilon}
\newcommand{\diff}{\mathrm D}
\newcommand{\bO}{\mathcal O}
\newcommand{\bP}{\mathcal P}
\newcommand{\bE}{\mathcal E}
\newcommand{\bH}{\mathcal H}
\newcommand{\id}{\mathrm{id}}
\newcommand{\htop}{h_{\mathrm{top}}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diam}{\operatorname{diam}}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Int}{\operatorname{int}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\Hn}{H\'enon}
\newcommand{\TopA}{A^\uparrow}

\title{\vspace{-1.5em}\textbf{Robust positive metric entropy\\[2pt]
in the conservative H\'enon family}\vspace{-0.7em}}
\author{}
\date{\vspace{-1.6em}}

\begin{document}
\maketitle
\thispagestyle{plain}

\begin{abstract}
\noindent For the real diffeomorphism $H_a(X,Y)=(Y,a-X-Y^2)$ we follow a marked
orbit along the first period-doubling cascade, from the fixed point up to
the accumulation parameter $a_\infty$ within $2\cdot10^{-13}$ of
$4.13616680390427$. For almost every $-1<a<a_\infty$, and at every
finite doubling, each neighborhood of this orbit contains a compact
invariant set of positive area with positive metric entropy for normalized area. Uniform
positive lower bounds at a fixed scale persist under arbitrary
sufficiently small area-preserving perturbations of class $C^{12}$ or
$C^{11,1}$. The assertion holds for each signed power and every one of
its subcycles.

We prove this local assertion at six explicit parameters, at every
elliptic orbit for a residual set of parameters, and simultaneously
for periods with odd part $1$, $3$ or $5$ on a set of full measure.
The supremum of elliptic parameters equals the least parameter with
topological entropy $\log 2$. Left neighborhoods of size $\eps$ of this
endpoint contain elliptic windows of length at least $c\eps^{8/3}$ with
the local assertion almost everywhere. For every period $n\ge8$ we
also prove it at a specified algebraic parameter of trace zero on an
upper branch. For polynomial forces of each degree at least three,
almost every coefficient vector has the all-period conclusion. We obtain arbitrarily many positive-area
ergodic components in disjoint Lyapunov exponent intervals.
On the conservative slice $b=-1$ the associated SRB measures contradict
Newhouse's proposed residual absence, with an open interval for each
prescribed finite multiplicity.

Beyond the \Hn{} family we consider reversible biholomorphisms
of \(\C^2\) preserving the real plane and its area. Under a specified
normal form at an elliptic resonance of order at least five, positive
metric entropy persists at every scale even when the perturbation
breaks reversibility.
\end{abstract}

\vfill
\begingroup
\footnotesize
\setlength{\parindent}{0pt}
\setlength{\parskip}{3pt}
\rule{0.28\linewidth}{0.4pt}\par
\par
\emph{Formalization.}
The main statements and applications have
\href{https://github.com/junyucao1024/henon-robust-entropy}{Lean 4 proofs on GitHub}.
Appendix~\ref{sec:formalization} relates the theorems to the Lean
declarations and describes the computations and use of AI.
The literature argument on the hyperbolic plateau and the supplementary
estimate for periods restricted to powers of two are outside the formal claims.\par
\endgroup
\clearpage
\tableofcontents

\vspace{15mm}
\begingroup
\noindent{\color{teal}\Large\bfseries Guide to the main theorems}\par
\medskip
\noindent Definition~\ref{def:robust} gives the local entropy test
shared by A1--A5 and T4. Claims about every elliptic orbit can hold
when there are none. A4 and A5 provide marked orbits throughout
the intervals they describe.

\medskip
\renewcommand{\arraystretch}{1.25}%
\newcommand{\resultrow}[3]{%
  \hyperref[result:#1]{\textbf{#1}} & #2 & \pageref{result:#1} & #3\\}
\noindent\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}Xrl@{}}
\toprule
\textbf{Result} & \textbf{Conclusion} & \textbf{Page} & \textbf{Proof sections}\\
\midrule
\resultrow{A1}{Six parameters and two rational families}
 {\ref{sec:square}--\ref{sec:category}}
\resultrow{A2}{All periods on one residual set}
 {\ref{sec:category}--\ref{sec:arithmetic}}
\resultrow{A3}{Odd parts $1,3,5$ on one conull set}
 {\ref{sec:arithmetic}--\ref{sec:many}}
\resultrow{A4}{The first cascade and its finite flips}
 {\ref{sec:cascade}, \ref{sec:certificates}}
\resultrow{A5}{Windows of width at least $c\eps^{8/3}$}
 {\ref{sec:windows}--\ref{sec:scale}, \ref{sec:placement}}
\midrule
\resultrow{T4}{Polynomial forces of every degree $D\ge3$}
 {\ref{sec:polynomial}--\ref{sec:shapes}}
\resultrow{T5}{Components in disjoint exponent bands}
 {\ref{sec:components}}
\resultrow{T6}{Newhouse's conjecture and SRB multiplicity}
 {\ref{sec:newhouse}}
\midrule
\resultrow{B}{Reversible resonances beyond the \Hn{} family}
 {\ref{sec:proof-B}}
\bottomrule
\end{tabularx}

\medskip
\noindent For the algebraic trace-zero parameters of A5 see
Section~\ref{sec:definite}. The endpoint identification is in
Section~\ref{sec:top}. Appendix~\ref{sec:annular} proves the annulus
estimate used in the square construction.
Appendix~\ref{sec:formalization} matches the mathematical
statements to the Lean declarations.
\endgroup
\clearpage

\section{Local entropy and the main results}
\label{sec:results}

The orbit of a periodic point has zero area and zero metric entropy.
We ask how much hyperbolic behavior can persist in arbitrarily small
neighborhoods of such an orbit. There are two choices to be made even
for the unchanged map. The orbit must be specified, as two periodic
orbits at one parameter may have different answers. The invariant
probability must also be specified. We use normalized area on invariant
compacta, and then find ergodic restrictions of positive area inside them.

Write $H_a(X,Y)=(Y,a-X-Y^2)$ and identify $\R^2$ with $\C$ by
$(X,Y)\leftrightarrow X+\ii Y$. Derivatives on this plane are real
derivatives. A periodic sequence of positions represents the sites
$(x_i,x_{i+1})$, and the orbit equation is
\begin{equation}\label{eq:word}
                     x_i^2+x_{i-1}+x_{i+1}=a .
\end{equation}
We use least periods unless a return time is indicated. For a map $f$,
a site $z$ of least period $n$ is elliptic if
$|T|<2$ for $T=\tr\diff_z f^n$. Its turn is the unique
$t\in I=(0,1/2)$ with $T=2\cos(2\pi t)$. Write $U_{\bP}$ for the
parameters of $H_a$ with some real elliptic orbit of length in $\bP$,
and $\bE=U_{\N_{>0}}$. We use natural logarithms and Euclidean operator
norms. Area is denoted by $\dd A$ or by $|\,\cdot\,|$.

\subsection{The perturbation and entropy tests}
\label{subsec:tests}

For the local results $f$ is a real analytic plane diffeomorphism
with determinant one and $O$ a periodic orbit. Given $k\ge1$ and
$x\in O$, let $S=\{f^{kj}x:j\ge0\}$. It is the same set for the two
signs of $k$. Set
\[
 K_R(S)=\{z:\dist(z,S)\le R\},\qquad
 V_R(S)=\{z:\dist(z,S)<R\}.
\]
Fix $m\ge12$ integral and $Z\in\{C^m,C^{m-1,1}\}$. A perturbation
on a compact $K$ is a diffeomorphism $g$ of an open neighborhood of $K$
onto an open image, with $g,g^{-1}$ of class $Z$ there and
$\det\diff g=1$ there. Lipschitz regularity on open sets is local.
For $C^m$ the norm of $w=g-F$ on $K$ is the maximum of the uniform
norms through order $m$, including values. For $C^{m-1,1}$ take the
maximum through order $m-1$ and include
\[
       \sup_{\substack{x,y\in K\\x\ne y}}
       \frac{\norm{\diff^{m-1}w(x)-\diff^{m-1}w(y)}}{\norm{x-y}} .
\]
Pairs in different components count. No estimates of higher derivatives
are imposed. We use the two classes at $m=12$ for the main results.

For a compact $gE=E$ put
\[
 \chi_g^+(z)=\lim_{j\to\infty}\frac{1}{j}\log\norm{\diff_z g^j},
 \qquad I_g(E)=\int_E\chi_g^+\,\dd A,\qquad
 \mu_E=\frac{\mathbf1_E\,\dd A}{|E|}\quad (|E|>0).
\]
Assign zero at points where the limit does not exist in $\R$.
An \emph{entropy witness} on $K$ in a prescribed region $U\subset K$
with floor $c>0$ is such a compact $E\subset U$ with $|E|>c$,
for which the limit exists almost everywhere on $E$, the exponent is
integrable, $\mu_E$ is an invariant probability and
\begin{equation}\label{eq:witness}
      I_g(E)>c,\qquad
      h_{\mu_E}(g|_E)=\frac{I_g(E)}{|E|}>\frac{c}{|K|}.
\end{equation}
The time unit is one application of $g$. The formal definition of
metric entropy takes the supremum over finite measurable partitions
of the infimum of the length-$j$ word entropy divided by $j$, $j\ge1$.
On the complement of a local carrier $E$ we extend by the identity for
this definition. Such an extension is immaterial to $\mu_E$.
The derivative in $\chi_g^+$ always uses the given local map.

\begin{definition}\label{def:robust}
We say that \emph{robust positive metric entropy holds at all scales}
at $O$ if for every $R>0$ and finite power bound $D$ there are
\[
               0<\rho<\sigma<R,\qquad \delta,c>0
\]
such that for all $1\le k\le D$, $x\in O$, $F=f^{\pm k}$, $m\ge12$
and both classes $Z$, every perturbation on $K=K_R(S)$ with
$\norm{g-F}_{Z(K)}<\delta$ admits an entropy witness in
$V_\sigma(S)\setminus K_\rho(S)$ with floor $c$.
\end{definition}

In particular the perturbation can be chosen independently at each
power and sign. It can break reversibility and need not be an iterate.
Every neighborhood of $S$ contains a sufficiently small such tube.
One can take minima of the tolerances and floors across finitely many
choices. The sets themselves may depend on $g$.

A stronger test used in the proofs allows a hole around \emph{every}
point of $O$. For a ceiling $\gamma>0$ we may choose
$\sigma<\min(R,1/4)$ and $0<\ell<\gamma$ along with the preceding
constants and put
\begin{equation}\label{eq:shell}
       H=K_\sigma(S)\setminus V_\rho(O),\qquad
       U=V_\sigma(S)\setminus K_\rho(O).
\end{equation}
Here $|H|<64$ and $U\subset\Int H$. We require the test for \emph{any}
compact $K\supset H$, including $H$ itself, with witness in $U$ and
\begin{equation}\label{eq:band}
 \begin{gathered}
   0\le\chi_g^+<\gamma\ \text{on }E,\qquad
   |\{z\in E:\ell<\chi_g^+(z)<\gamma\}|>c,\\
                   I_g(E)/|E|>c/64 .
 \end{gathered}
\end{equation}
We call this the punctured test. It gives Definition~\ref{def:robust}
by taking $K=K_R(S)$. The bound on the measure in the positive band
applies to the whole compact witness. A separate argument below
extracts an ergodic component from that band.
\subsection{Five results for the quadratic family}
\label{subsec:five}

In A1--A5 the local assertion is Definition~\ref{def:robust}.
In each positive conclusion one can also require the punctured test.
All parameter sets referred to as conull are conull for Lebesgue
measure on the indicated domain.

\begin{mainAone}[Specified orbits]
\leavevmode\phantomsection\label{result:A1}\ignorespaces
The following orbits have the local assertion.
\begin{center}
\begin{tabular}{@{}rll@{}}
\toprule
Parameter $a$ & Consecutive positions & Least period\\
\midrule
$-3/4$ & $-1/2$ & $1$\\
$0$ & $0$ & $1$\\
$5/4$ & $-1/2,-1/2,3/2$ & $3$\\
$3$ & $1$ & $1$\\
$13/4$ & $1/2,3/2$ & $2$\\
$4$ & $0,2$ & $2$\\
\bottomrule
\end{tabular}
\end{center}
For every reduced $t=p/q\in I$ with $q\ge5$, put $u=\cos(2\pi t)$.
The same holds at the fixed point of position $-u$ for $a=u^2-2u$,
and at the two-cycle of positions $1\pm\sqrt{a-3}$ for $a=(7-u)/2$.
Both have turn $t$.

At $a=5/4$ every invariant compact of $H_a$ in the closed disk of
radius $\sqrt2$ about $(1/2,1/2)$ has area zero. Every larger concentric
disk contains a neighborhood of the displayed three-cycle.
\end{mainAone}

\begin{mainAtwo}[All periods by category]
\leavevmode\phantomsection\label{result:A2}\ignorespaces
There is a dense $G_\delta$ set $G_{\rm cat}\subset\R$ on which
\emph{every real elliptic periodic orbit}, with no restriction on
period, has the local assertion. The set may be chosen to consist of
Liouville numbers. In that case every periodic orbit is either
irrational elliptic or hyperbolic. In the hyperbolic case a sufficiently
small closed tube traps only the orbit in both time directions.
This isolation holds also for each subcycle under either signed power.
\end{mainAtwo}

The open locus $\bE$ is the natural domain of the corresponding
existence statement. Within $\bE$ the residual assertion applies
to at least one orbit. It places no requirement of existence at a
parameter outside $\bE$. The same convention applies to any restricted
list of periods.

For the metric results use
\begin{equation}\label{eq:periods}
  \bP=\{2^j,3\cdot2^j,5\cdot2^j:j\ge0\},\qquad
  \omega(r)=r\log(1/r)\quad(0<r<1),\quad \omega(0)=0.
\end{equation}
The Hausdorff measure $\bH^\omega$ uses the cost $\omega(\diam V)$
in covers by sets $V$ of small diameter. Its scale is relevant even
on the line, since $\omega(r)/r\to\infty$.

\begin{mainAthree}[Simultaneous metric assertion]
\leavevmode\phantomsection\label{result:A3}\ignorespaces
There is a single conull dense $G_\delta$ set $G_{\rm meas}\subset\R$
such that every real elliptic orbit of least period in $\bP$ at every
parameter in $G_{\rm meas}$ has the local assertion. The complement
has $\sigma$-finite $\bH^\omega$ measure.

On the turn line $I$ and on the trace line $(-2,2)$ the analogous
conclusion holds with the same kind of exceptional set. A good value
works at every parameter and every elliptic mark of listed period
realizing that value. For each fixed listed period the exceptional
turn and trace sets have finite $\bH^\omega$ measure.
\end{mainAthree}

A2 and A3 use separately chosen sets. In particular one can make
the Liouville choice in A2, a Lebesgue null set. The two theorems
do not imply an all-period conull assertion in the quadratic family.
\begin{mainAfour}[The first cascade]
\leavevmode\phantomsection\label{result:A4}\ignorespaces
There are a strictly increasing sequence $b_j$, a limit $a_\infty$
and continuous sites $z_j:[b_j,b_{j+1}]\to\R^2$ satisfying
\[
 b_0=-1,\quad b_1=3,\quad b_2=4,\quad b_j\uparrow a_\infty,\qquad
 |a_\infty-4.13616680390427|<2\cdot10^{-13}.
\]
The initial site has both coordinates $\sqrt{1+a}-1$.
For each $j\ge0$, the site has least period $2^j$ on $(b_j,b_{j+1}]$.
There is an increasing homeomorphism
$\alpha_j:[0,1/2]\to[b_j,b_{j+1}]$ on which the trace of the
$2^j$-return is $2\cos(2\pi t)$ at $a=\alpha_j(t)$. At the right
endpoint $z_j(b_{j+1})=z_{j+1}(b_{j+1})$. The return of the child
there traverses the parent twice. Moreover
\[
 \lim_{j\to\infty}\frac{b_{j+1}-b_j}{b_{j+2}-b_{j+1}}
                  \ \in\ (8.72108,8.72111).
\]
For every $a\in J=(-1,a_\infty)$ take the first index $j$ with
$a\le b_{j+1}$ and denote the orbit of $z_j(a)$ by $O_a$.
This gives a continuous marked site throughout $J$ and selects the
parent at every finite doubling.

There is a conull dense $G_\delta$ set $G\subset J$ with $\sigma$-finite
$\bH^\omega$ loss such that $O_a$ has the local assertion for every
$a\in G$. It includes $0$ and all $b_{j+1}$. On each finite collection
of open sweeps the parameter and turn losses for these orbits are
finite in $\bH^\omega$. There is also a common conull dense $G_\delta$
of turns valid on every sweep, with $\sigma$-finite loss.
\end{mainAfour}

Two obstructions on the very same branch delimit this conclusion.
At $t=1/3$ in every sweep, and at $t=1/4$ for $j\ge1$, a sufficiently
small neighborhood of $O_a$ contains no positive-area compact invariant
under the unchanged map. In fact for either sign of a fixed power,
every invariant compact in a sufficiently small tube is contained in
$O_a$. The tube may depend on the power. At $t=1/4$ for the fixed
point, A1 instead applies since $a=0$.

\begin{mainAfive}[Windows at the upper endpoint]
\leavevmode\phantomsection\label{result:A5}\ignorespaces
The nonempty set $\bE$ is bounded above. Write
\[
   \TopA=\sup\bE,\qquad
   a_*=\inf\{a:\htop(H_a)=\log2\}.
\]
Here topological entropy is taken on the one-point compactification.
Then $\TopA=a_*$ and $28/5<a_*<6$.
For every $n\ge8$ there are algebraic numbers $A_n,W_n$ with
\[
    28/5<A_n<W_n<A_{n+1}<a_*,\qquad A_n\uparrow a_* .
\]
Each closed interval carries a continuous marked orbit of least period
$n$, symmetric under coordinate swap, with trace strictly decreasing
from $2$ to $-2$. Its site is analytic on the interior. At the
unique parameter $X_n$ of trace zero on this branch, the local
assertion holds for \emph{every} $n\ge8$. These parameters are
algebraic and increase to $a_*$. For the full windows one also has
\[
          \frac{16}{9\cdot 64^{n-1}}\le W_n-A_n
                     \le\frac{16}{16^{n-1}} .
\]

There are positive $c,c_1,c_2,\eps_0$ such that for every
$0<\eps<\eps_0$ one can choose $N\in\bP$ with
\[
 \begin{gathered}
 [A_N,W_N]\subset(a_*-\eps,a_*),\qquad W_N-A_N\ge c\eps^{8/3},\\
          c_1\log(1/\eps)\le N\le c_2\log(1/\eps).
 \end{gathered}
\]
At every $a\in(A_N,W_N)\cap G_{\rm meas}$ the marked orbit has the
local assertion. On each such sweep its own exceptional set has finite
$\bH^\omega$ measure. The same $G_{\rm meas}$ works at every scale.
\end{mainAfive}

The restriction of A2 to each open sweep gives the separate residual
conclusion for all periods. The proof of Theorem~\ref{thm:ray} includes
attainment of the topological entropy at $a_*$ itself. The windows are
strictly below that parameter. In particular the trace-zero
conclusion picks an individual parameter even for periods outside
$\bP$. It concerns the upper windows and is compatible with the
exclusions on the first cascade.
\subsection{Polynomial forces and positive-area components}
\label{subsec:applications}

For a real polynomial $P$, denote by $F_P$ the area-preserving
polynomial diffeomorphism
\begin{equation}\label{eq:poly}
       F_P(X,Y)=(Y,P(Y)-X),\qquad F_P^{-1}(X,Y)=(P(X)-Y,X).
\end{equation}
Coefficient measure means Lebesgue measure in the full vector
$(s_1,\ldots,s_D,a)$ of $P(Y)=a+\sum_{i=1}^D s_iY^i$.
This specifies the family in T4. The conclusion concerns one polynomial
force, with no claim for general compositions of polynomial automorphisms.

\begin{mainTfour}[Every degree at least three]
\leavevmode\phantomsection\label{result:T4}\ignorespaces
Let \(D\ge3\). The set of coefficient vectors with \(s_D\ne0\)
for which every real elliptic orbit of \(F_P\) satisfies the
punctured test and the multiplicity assertion of T5 is a conull
dense \(G_\delta\) in \(\R^D\times\R\). There is a Borel set
\(E\subset\R^D\) of Hausdorff dimension at most \(D-1\) such
that for every \(s\notin E\) we have \(s_D\ne0\) and the same
conclusion holds on the line of constant terms.

For every such shape the successful sets of parameters, traces and
turns are conull dense $G_\delta$ sets with $\sigma$-finite
$\bH^\omega$ loss. For traces and turns success requires the
conclusion at every realization along the line. At each fixed period
the trace and turn losses are finite in $\bH^\omega$.
\end{mainTfour}

To state T5 we distinguish the compact invariant carrier $L$ and the
invariant Borel part $B\subset L$ of positive area on which normalized
area is ergodic. We call the latter a positive-area component. All
component entropies below are computed for $\mu_B$. For a local map
the inverse used on $L$ is the inverse on the given open image.

\begin{mainTfive}[Components in separate exponent intervals]
\leavevmode\phantomsection\label{result:T5}\ignorespaces
At the orbits with the positive conclusions of A1--A5 and T4, fix
$R,\gamma>0$, a finite bound $D_0$ on the powers and a number $N\ge1$.
One can choose $\delta,c>0$ and intervals
\[
 (\rho_i,\sigma_i)\subset(0,\min(R,1/4)),\qquad
 (\ell_i,u_i)\subset(0,\gamma),\quad 1\le i\le N,
\]
with strictly positive lower endpoints and strictly smaller upper
endpoints than the respective ceilings. In each list the intervals
are strictly ordered downwards, so
$\sigma_{i+1}<\rho_i$ and $u_{i+1}<\ell_i$.
These choices precede the signed power, starting site,
regularity $m\ge12$, class $Z$, compact control and perturbation.
The floors apply to the carriers and their positive bands.
Only positive area is asserted for the individual ergodic parts.
For each signed power up to $D_0$ and every subcycle $S$ form
$H_i,U_i$ by \eqref{eq:shell} with these radii. The union of the
$H_i$ has area below $64$.

Every permitted perturbation on any compact $K\supset\bigcup_i H_i$
within $\delta$ has disjoint invariant compact carriers $L_i\subset U_i$
with \eqref{eq:witness}, each having the positive-band conclusion
of \eqref{eq:band} with endpoints $\ell_i,u_i$. Their union is
also an entropy witness with normalized entropy above $c/64$.
There are components $B_i\subset L_i$ with
\[
 \chi_g^+(x)\in(\ell_i,u_i)\quad(x\in B_i),\qquad
 h_{\mu_{B_i}}(g)=\lambda_i\in(\ell_i,u_i).
\]
These probabilities are mutually singular. At almost every
point for $\mu_{B_i}$ the same two independent directions
have forward rates $-\lambda_i,\lambda_i$ and backward
rates $\lambda_i,-\lambda_i$, respectively. In each $B_i$
one Borel set of full area belongs to the basin for all
continuous observables. On $L_i$ the local unstable
conditional assertion of Section~\ref{sec:components} holds.
If $g$ is a global $C^2$ plane diffeomorphism the same
probabilities are SRB measures in the plane.

For the unchanged maps one can choose countably many such
pairs of separated radial and exponent intervals, with
endpoints tending to zero and individual positive floors
$c_i$. The choices are common to the specified powers,
signs and starting sites. For each such request there are
pairwise disjoint compact carriers $L_i$ eventually contained
in every neighborhood of $S$, with mutually singular SRB
components of strictly decreasing positive entropy tending
to zero.
\end{mainTfive}

In particular arbitrarily many components persist at any one prescribed
finite count. Neither the tolerance nor the uniform floor for finite
families is asserted to be independent of $N$. The choice of disjoint
exponent bands follows from the dynamics. The theorem allows an
arbitrarily small upper ceiling on them.

There is a useful implication independent of the construction of
the return. Given only Definition~\ref{def:robust} on an orbit whose
return trace has absolute value at most two, T5 still holds with
the finite perturbation tested on $K\supset K_R(S)$. In particular
this version follows from the full-tube assertions of A1--A5.
The conclusions for the unchanged maps are identical.

\begin{mainTsix}[The conservative Newhouse slice]
\leavevmode\phantomsection\label{result:T6}\ignorespaces
Write $N_{a,b}(x,y)=(1+y-ax^2,bx)$. Fix $b=-1$.
For every neighborhood $V$ of $(1/3,-1/3)$, every $\gamma>0$
and $N\ge1$, some open interval about $3$ has the following property.
Each parameter in it gives at least $N$ distinct, mutually singular
positive-entropy SRB probabilities supported in $V$. Their entropies
lie in disjoint intervals chosen below $\gamma$ before the parameter
varies. In particular the set of parameters with no SRB measure is
not residual. This gives a counterexample to Conjecture~1.3 of
Newhouse~\cite{Newhouse}.

At every nonzero parameter and orbit with the positive conclusions
of A1--A5 the same stable finite assertion holds about that parameter,
with $V$ a neighborhood of
\[
                  \{(Y/a,-X/a):(X,Y)\in O\}.
\]
At the parameter itself there are infinitely many such measures,
with entropies strictly decreasing to zero and supports eventually
contained in every neighborhood of this transformed orbit. On $J$ and on each open window $(A_n,W_n)$ with
$n\in\bP$, $n\ge8$, each prescribed finite multiplicity holds
on an open dense conull set with $\sigma$-finite $\bH^\omega$ loss.
The intersection of these open sets over all finite counts
has finite loss on each listed window and on each finite union
of open sweeps of the first cascade.
The probabilities are normalized restrictions of area to
positive-area components. At the algebraic point $X_n$ itself
the stable finite and accumulating assertions hold for
\emph{every} $n\ge8$.
\end{mainTsix}

The similarity used for T6 degenerates at $a=0$. In fact
$N_{0,-1}$ has zero metric entropy for every invariant probability,
whereas the zero parameter in A1 and A4 gives robust positive
entropy for $H_0$.
The proof of the contradiction near $3$ uses only the local square
theorem and the measure argument.

\subsection{Beyond the H\'enon family}

The local argument at a rational turn extends to reversible maps
outside the \Hn{} family. A condition on the normal form at one elliptic
fixed point suffices to obtain positive entropy and separated Lyapunov
exponent bands in every disk about that point.

\begin{mainB}[Reversible elliptic resonances]
\leavevmode\phantomsection\label{result:B}\ignorespaces
Let \(A,R\) be biholomorphic automorphisms of \(\C^2\) fixing zero,
commuting with coordinatewise conjugation and having constant complex
Jacobian determinants \(1,-1\), respectively. Suppose
\(R^2=\id\) and \(RAR=A^{-1}\). Write \(f\) for the real restriction
of \(A\). In a real analytic chart \(\Psi\) at zero fixing zero
with constant determinant \(1\) or \(-1\), assume that \(R\) acts by
\(z\mapsto\bar z\) and that
\[
 \Psi^{-1} f\Psi(z)=\ee^{2\pi\ii u/d}F(z)+O(|z|^d),
 \quad 0<u<d,\quad (u,d)=1,\quad d\ge5 .
\]
Here \(F\) is the time-one map of \((H_y,-H_x)\), where
\[
 H=P(I)-\frac{\beta}{2}(z_1^d+z_2^d),\qquad
 z_1=z/\sqrt2,\quad z_2=\bar z/\sqrt2,\quad I=z_1z_2 .
\]
The real polynomial \(P\) satisfies
\(P(I)=\tau I^2/2+O(|I|^3)\), with \(\tau,\beta>0\).

\smallskip
\noindent\textit{(B.1) Entropy at every scale.}
Fix an integer \(m\ge12\), \(Z=C^m\) or \(C^{m-1,1}\), and \(r>0\).
In the original plane put \(U=B(0,r)\), \(K=\cl U\).
There exist \(\delta,c,v>0\) such that for either \(h=f,f^{-1}\)
every conservative perturbation \(g\) of Section~\ref{subsec:tests}
with \(\norm{g-h}_{Z(K)}<\delta\) has a compact invariant
\(E\subset U\) of area greater than \(v\) satisfying
\eqref{eq:witness}. The exponent exists almost everywhere on \(E\)
and is integrable there. Normalized area on \(E\) is invariant.
The perturbation may break reversibility.

\smallskip
\noindent\textit{(B.2) Separated exponent bands.}
Given also \(N\ge1\) and \(\gamma>0\), the constants can be chosen
together with \(N\) intervals \((a_i,b_i]\), before choosing \(h,g\),
so that \(0<a_i<b_i<\gamma\), \(b_{i+1}<a_i\), and one such \(E\)
satisfies
\[
 \chi_g^+<\gamma\ \text{on }E,\qquad
 |\{x\in E:a_i<\chi_g^+(x)\le b_i\}|>v\qquad(1\le i\le N).
\]
\end{mainB}

Theorem B treats the two directions \(f\) and \(f^{-1}\) in the
original time unit. The perturbation can move the fixed point.
We give the proof in Section~\ref{sec:proof-B}.

\subsection{Background and organization of the proof}

\paragraph{The choice of measure.}
For a conservative surface diffeomorphism the presence of an
elliptic orbit motivates a perturbative question. How close is
the map to one with positive metric entropy? Berger and
Turaev~\cite{BT} produce such approximations in the presence
of an elliptic fixed point. Here the parameter can be prescribed
by an orbit condition, a full-measure assertion or an explicit
value. We seek a whole neighborhood in a differentiable topology
about the selected map. We also localize the measure to a
prescribed region. We cannot conclude from the existence of
a horseshoe, since an invariant probability on it can be singular
with respect to area. Conversely A1 gives an example of a positive
answer on one orbit and a negative answer at a different site of
the same map. At \(5/4\) the fixed point has trace \(-1\) and the
three-cycle has return trace \(-2\).

\paragraph{Geometry in parameter space.}
For the theory of conservative period doubling and its
renormalization fixed point see Eckmann, Koch and
Wittwer~\cite{EKW}, and for the rigidity of limiting Cantor
sets see Gaidashev, Johnson and Martens~\cite{GJM}. A4 requires
a continuation for a particular polynomial family in its original
parameter. Section~\ref{sec:cascade} checks the passage from the
first three periods to a neighborhood on which a single argument
renews the estimates at each step. The entropy conclusions are
made before the accumulation parameter. None is required at the
limit to prove the assertions at the finite flips.

There is a different source of elliptic orbits at the upper
endpoint. For elliptic isles along unfoldings of homoclinic
tangencies see Duarte~\cite{Duarte}. For the global geometry
of the horseshoe and maximal-entropy loci see Arai and
Ishii~\cite{AI}. In Sections~\ref{sec:windows} and~\ref{sec:top}
we use the same difference equation to locate elliptic intervals
and to count the realizable orbit segments for topological entropy.
We need the relative rates at which interval lengths shrink and
the intervals approach the endpoint. The last ingredient for
\(8/3\) is the spacing of the periods for which our metric
argument works. Section~\ref{sec:scale} also gives a separate
conclusion at a single spatial scale, without a parameter exception.

\paragraph{From a parameter to a map.}
The shortest path to the entropy result at \(3\) goes through
the annulus estimate, its realization on a square and the analytic
return at the first flip. These are Lemma~\ref{lem:annular},
Section~\ref{sec:square} and Section~\ref{sec:flip}.
Sections~\ref{sec:transport}--\ref{sec:resonance} give the other
local constructions. The issue for A2 is to find enough successful
parameters on each branch, and for A3 to prove quantitative tests
for the unchanged map. Sections~\ref{sec:category}--\ref{sec:many}
separate these two steps. For T4 we replace the arithmetic part
of this argument by variation of the nonconstant coefficients,
in Sections~\ref{sec:polynomial}--\ref{sec:shapes}.

\paragraph{From an integral to components.}
The measure-theoretic setting is that of nonuniform hyperbolicity
and the entropy formula of Pesin~\cite{Pesin}. The use of an
arbitrary compact control requires a local version. We specify
the restrictions, conditional laws and invariant sets in
Section~\ref{sec:components}. This step is also what connects
the problem about growth of derivatives with the question of
Newhouse~\cite{Newhouse}. For the counterexample alone, the square
at \(3\), the local measure theory and
Section~\ref{sec:newhouse} suffice.

\section{From a real annulus to a square at the first flip}
\label{sec:square}

The proof uses the same local source of metric entropy throughout.
We first explain how to transport it between a lift of a cylinder
and an ordinary plane square. Two independent arguments enter this
step. One controls real perturbations on the cylinder. The other
constructs an analytic return of the \emph{unperturbed} polynomial.
The use of a fixed finite return is essential. Its time can become
large as the requested scale decreases, but we choose it before
choosing the tolerance for a perturbation.

The later reductions work in the following order. Section~\ref{sec:transport}
allows finite changes of time, holes in the control and arbitrary
powers. Section~\ref{sec:flip} supplies the analytic return and its
variants for the other flips. For a prescribed resonant orbit one
first constructs a return arbitrarily close to $H_3$ and then uses
the square. For A2 it is enough to find such centers densely on
each branch. For A3 we must make a successful selection at almost
every fixed parameter. That argument requires quantitative lower
bounds on two different resonances.

\subsection{The two inputs}

Let $p=(1,1)$ and $Q_R=p+[-R,R]^2$. For a lift $F=(X,Y)$ on
the plane write $F(z+j)=F(z)+j$ for equivariance under translation
by $(j,0)$, $j\in\Z$. Denote by $D_0$ the intersection of a periodic
set $D$ with $0\le x<1$. The reference lift is
\begin{equation}\label{eq:sine-lift}
   S_A(x,y)=(x+y+s(x),y+s(x)),\qquad
                 s(x)=\frac{A}{2\pi}\sin(2\pi x).
\end{equation}

\begin{lemma}[Real annulus]\label{lem:annular}
Outside one countable exceptional set, for every sufficiently small
$A>0$ there are $B\ge16$ and $\epsilon,c>0$ as follows. Suppose a
horizontally equivariant lift is $C^{12}$ with determinant one on
$|y|\le B$, differs there from $S_A$ by less than $\epsilon$ in
$C^{12}$ and satisfies
\[
                       \int_0^1Y(x,0)X_x(x,0)\,\dd x=0 .
\]
Then there is a measurable periodic set $D\subset\{|y|\le9\}$ with
$F(D)=D$ and $I_F(D_0)>c$.
\end{lemma}

The proof, including the choice of a common time in the finite
logarithmic growth estimate, is in Appendix~\ref{sec:annular}.
We use only the conclusion as stated. In particular the lift will
be constructed anew for each perturbation.

\begin{lemma}[Analytic return]\label{lem:prototype}
Let $0<R\le1$. There are arbitrarily large $T>0$ for which the
following holds. For any $B'>0$ and $\epsilon'>0$ there are
$0<h<\epsilon'$, $\gamma\in\R$, a section $Z$, a lift $G=(G_1,G_2)$,
and positive integer times $N,M$ with
\[
                       N(10/h+10)<M .
\]
The section is a local analytic diffeomorphism with a constant
nonzero determinant $\rho$. It is injective on the cell
\[
     C=\{0\le x\le1,\quad 20T\le hw\le400T\}.
\]
It extends to a convex open strip containing the cell and its
lifted image. On the respective overlaps and near the cell
\begin{equation}\label{eq:seam}
 Z(z+1)=H_3^N Z(z),\qquad Z(Gz)=H_3^M Z(z),\qquad
                         G(z+1)=G(z)+1 .
\end{equation}
The initial patch extends slightly past both ends of the cell.
Its translates through some $J\in\N$ with $JN\le M$ cover the needed
strip. All visits from this patch through $M+N$ are interior to
$\overline B(p,15R/32)$. On the real cell $0<hG_1<10$.
More precisely one can use open strips
$\Pi_j(u)=(-u,1+j+u)\times I_u$ with bounded open intervals
satisfying $\overline I_u\subset I_{u'}$ for $u<u'$.
For some $0<8s\le1/4$ take the patch and the extended chart
on $\Pi_0(8s)$ and $\Pi_J(8s)$, respectively, and the cell
and its image in $\Pi_0(s)$ and $\Pi_J(s)$.

The lift is real on real inputs. With complex coordinates $(x,w)$
it is holomorphic near
\[
 \begin{gathered}
   0\le\re x\le1,\qquad |\im x|,|\im w|\le B',\\
                            T\le h\re w\le2000T ,
 \end{gathered}
\]
has $\re G_2>0$ there and satisfies the estimate
\begin{equation}\label{eq:unkick}
 \left\|\left(G_1-\gamma-h^{-1}\log G_2,\ G_2\right)
             -\left(x,w+\sin(2\pi x)\right)\right\|_\infty<\epsilon'.
\end{equation}
The logarithm is principal, and the lift agrees by translation
near the two vertical ends.
\end{lemma}

Section~\ref{sec:flip} proves this lemma in a polynomial frame and
then uses the change of variables to the physical plane. Only the
real cell has to be embedded. Distinct translated copies need not
have disjoint images.

\subsection{Placing a prescribed small strength}

Choose $T$ in Lemma~\ref{lem:prototype} large enough that some
admissible $A$ in Lemma~\ref{lem:annular} satisfies
\[
                         50T<S=2\pi/A<100T .
\]
Such $A$ exist in the indicated open interval by countability of the
exception. Fix $A,B,\epsilon,c$ and take models with $B'\to\infty$,
$\epsilon'\to0$. Choose the integer $k$ and real height $w_0$ by
\[
 k=\floor{\gamma+h^{-1}\log(S/h)},\qquad
           w_0=\exp(h(k-\gamma)).
\]
Then $S\ee^{-h}<hw_0\le S$ and
$\gamma+h^{-1}\log w_0=k$. The embedding
$P(x,y)=(x,w_0+Sy)$ sends the closed fundamental rectangle of the
strip $|y|\le B$ inside the vertical range of $C$ for all sufficiently
late models. Extend $G$ by translation in $x$, and form
\[
                        F=P^{-1}GP-(k,0).
\]
On each fixed compact complex set, after translation in the real
part of $x$, we may apply \eqref{eq:unkick} for late models.
If $d=Sy+\sin(2\pi x)+o(1)$ denotes $G_2(P(x,y))-w_0$, then
\[
                  F(x,y)=
 \left(x+o(1)+\frac1h\log(1+d/w_0),\ d/S\right).
\]
As $hw_0\to S$ the maps converge to $S_A$. Agreement on the overlaps
makes this holomorphic convergence across the cut in the first
coordinate. Cauchy estimates on slightly larger compact sets give
convergence through twelve real derivatives on the fundamental
rectangle. Fix a single model with error strictly below $\epsilon/2$
and with all the indicated vertical margins.

\subsection{Preserving the two return identities}

Consider a determinant-one $C^{12}$ perturbation $g$ on $Q_R$.
We first deform the section so that it translates under $g^N$.
On an open rectangle near the right boundary of the initial patch,
use the local branch near the identity to solve
\[
                           Z(A_g z)=g^N Z(z-1).
\]
The determinant of $A_g$ is one. Since the equation at $g=H_3$
has solution $A_g z=z$, the inverse function theorem gives a solution
on a fixed smaller rectangle with $A_g\to\id$ in $C^{12}$.
Here and in later such arguments one can cover a closed subrectangle
by finitely many local inverse neighborhoods. Uniqueness in a fixed
small neighborhood of the indicated values gives agreement on the
overlaps. The same argument for a varying chart follows by uniform
invertibility on each small neighborhood, followed by differentiating
the implicit equation up to the indicated order.

We describe the conservative cutoff explicitly. For a map
$A:(x,y)\mapsto(X,Y)$ near the identity use $(x,Y)$ as independent
variables and write $W=(X-x,Y-y)$ in those variables. Put
\begin{equation}\label{eq:mixed}
 L_W(x,Y)=(x,Y-W_2(x,Y)),\qquad
 U_W(x,Y)=(x+W_1(x,Y),Y).
\end{equation}
Then $A=U_W L_W^{-1}$. The Jacobians of $L_W,U_W$ are respectively
$1-\partial_Y W_2$ and $1+\partial_x W_1$, so that
$\partial_x W_1+\partial_Y W_2=0$. Hence
$W_1\,\dd Y-W_2\,\dd x=\dd P_0$ on a convex rectangle. Fix the
constant at an interior point. Here $P_0\to0$ in $C^{13}$ because
its first derivatives tend to zero in $C^{12}$. A smooth cutoff
$\chi$ equals one on a smaller neighborhood of the seam and
vanishes outside the larger neighborhood on the patch. Use
$(\partial_Y,-\partial_x)(\chi P_0)$ in \eqref{eq:mixed}. This
gives a map $B_g$ close to the identity in $C^{12}$, identical
near the left end and equal to $A_g$ near the right end. The fixed
margins accommodate both mixed-coordinate changes.

Now $Z_g=ZB_g$ has determinant $\rho$ and satisfies the first
identity of \eqref{eq:seam} for $g$ across the seam. Extend the
definition by $Z_g(z+j)=g^{jN}Z_g(z)$ from the initial patch.
The identities agree on overlaps, and the prescribed visits are
still in $\overline B(p,15R/32)$ by compactness. Since $JN\le M$,
the $N$ steps after any required translate are available. Injectivity
on the closed cell persists by uniform local injectivity and separation
of pairs at a fixed positive distance. One can use the
perturbed patch on $\Pi_0(2s)$ and its extension on
$\Pi_J(3s/2)$, leaving a common compact collar in the
larger strips for the seam and image comparisons.

Next solve $Z_g(Qz)=g^M Z_g(z)$ locally near $Gz$. This is a
determinant-one map tending to $G$ in $C^{12}$. At opposite ends of
the cell, $Q(z+1)$ and $Q(z)+1$ solve the same equation near the
same value by the two chart identities. Their equality gives a
$C^{12}$ periodic extension as a lift. These arguments use only
finitely many compositions in the interior of the original square.
In particular we can ensure $0<hQ_1<10$ on the cell and keep
$P^{-1}QP-(k,0)$ within $\epsilon$ of $S_A$.
\subsection{The period of the return action}

A small flux error would still leave open the possibility of escape
through the cylinder. We show exact vanishing. Use the one-form
$\lambda=y\,\dd x$ in each plane. On the open physical ball of
radius $R$ and on the convex chart strip choose primitives
\[
    \dd L=g^*\lambda-\lambda,\qquad
    \dd D=Z_g^*\lambda-\rho\lambda .
\]
These forms are closed by the determinant identities. Write
$L_j=\sum_{i=0}^{j-1}L\circ g^i$ and
\[
              P_Q=L_M\circ Z_g+D-D\circ Q .
\]
The jump identity gives $\dd P_Q=\rho(Q^*\lambda-\lambda)$.
On the overlap the expression
$D(z+1)-D(z)-L_N(Z_g z)$ is constant, by the shift identity
and convexity. When comparing $P_Q$ at $z$ and $z+1$, the
same constant occurs at $z$ and $Qz$. The remaining terms cancel
by
\[
                   L_M\circ g^N+L_N=L_N\circ g^M+L_M .
\]
In particular $P_Q$ takes equal values at $(0,w_0)$ and $(1,w_0)$.
So does $Q_1-x$. Subtracting $\rho w_0(Q_1-x)$ and integrating
its adjusted derivative gives
\[
       \int_0^1(Q_2(x,w_0)-w_0)\partial_x Q_1(x,w_0)\,\dd x=0 .
\]
After division by $S$ this is the period condition on the lift
$F_g=P^{-1}QP-(k,0)$ required by Lemma~\ref{lem:annular}.

\subsection{The time measured in the physical map}

Apply the lemma and write $G_g=P^{-1}QP$, $\widehat Z=Z_gP$.
By equivariance $G_g^j=F_g^j+(jk,0)$, so both lifts have the same
exponents and both preserve $D$ by equality. For $z\in D_0$ set
\[
 r(z)=\floor{(G_g z)_1},\qquad
 \mathcal Tz=G_g z-(r(z),0),\qquad
 \tau(z)=M-Nr(z).
\]
Then $\mathcal T(D_0)=D_0$, $r(z)\ge0$ and $1\le\tau(z)\le M$.
All translates between $\mathcal Tz$ and $G_gz$ are in the chart
strip by convexity in the original section coordinates. Hence
\[
        g^{Nr(z)}\widehat Z(\mathcal Tz)
           =\widehat Z(G_gz)=g^M\widehat Z(z).
\]
Cancelling the last $Nr(z)$ applications of $g$ is legitimate by
injectivity along these finite visits. In fact one has the germ
identity
\begin{equation}\label{eq:frozen-date}
           g^{\tau(z)}\widehat Z(u)
                     =\widehat Z(G_gu-(r(z),0))
                \qquad(u\ \text{near }z).
\end{equation}
Here $r(z)$ stays fixed in taking derivatives, even at an integer
crossing. The map $\mathcal T$ itself may jump at such a crossing.

Take the closure $E$ of the union of the points
$g^i\widehat Z(z)$, $z\in D_0$, $0\le i<\tau(z)$.
The union maps onto itself, and its closure is compact in
$\overline B(p,15R/32)$ and again maps onto itself. On any invariant
compact for a local area diffeomorphism the subadditive ergodic
theorem applies to the log norms of the derivative products with
restricted area. Thus the physical limit exists almost everywhere.
It is nonnegative since the determinants equal one. Pull this
full-measure assertion back to $D_0$ using the embedded section with
constant Jacobian modulus $|\rho|S$. The sum of the first $j$
return times lies in $[j,jM]$. Along that sequence
\eqref{eq:frozen-date} conjugates the derivative product to that of
$G_g^j$ up to bounded factors at the two endpoints. The inverse
chart derivatives are bounded as well by the fixed determinant
and compactness. Consequently
\[
      \chi^+_{G_g}(z)\le M\chi_g^+(\widehat Z(z))
                             \quad\text{for a.e. }z\in D_0 .
\]
The zero convention makes the inequality valid also if the lift
limit fails. Integrate over this single embedded level to obtain
\begin{equation}\label{eq:var-roof}
            I_g(E)\ \ge\ \frac{|\rho|S}{M}\, I_{G_g}(D_0)
                               \ >\ \frac{|\rho|S c}{M}.
\end{equation}
This proof does not need the average of the return times to converge.
Other levels may overlap. It is the bound $M$ in original time that
appears in the denominator.

\begin{proposition}[The square]\label{prop:square}
For every $R>0$ there are positive $\eta,b,v$ with $\eta\le1$
such that the following holds for all $m\ge12$ and both regularities
of Section~\ref{subsec:tests}. For either choice $F=H_3^{\pm1}$, a
permitted perturbation on $Q_R$ at distance less than $\eta$ from
$F$ has a compact invariant set $E\subset B(p,R/2)$ with
\[
                |E|>v,\qquad I_g(E)>b,\qquad
                   h_{\mu_E}(g|_E)=I_g(E)/|E| .
\]
One may further fix a finite upper bound on $\chi_g^+$ on every
invariant compact contained in $Q_R$.
\end{proposition}

\begin{proof}
For integer order twelve in the forward direction this follows
from \eqref{eq:var-roof}. The one-step derivative is bounded on
$Q_R$ uniformly for perturbations within one of the reference map.
Take a positive upper bound $M_1$ for the logarithm of this bound.
It gives the last assertion including at points where the assigned
exponent is zero. Hence an integral floor $b$ supplies area floor
$b/M_1$. The entropy formula on an invariant compact is proved in
Section~\ref{sec:components}. Coordinate swap is an isometry
preserving the square and conjugating the inverse to the forward
map. This proves the result for both signs at integer order twelve
and hence for all higher integer orders. An integer test on a smaller
square suffices at arbitrarily large $R$.

For $C^{11,1}$ take an integer test on an interior disk, using
a still smaller square inside that disk. Lemma~\ref{lem:approx}
below provides area-preserving approximations there, converging in
$C^1$ and lying within the required integer tolerance. Choose the
disk inside $B(p,R/2)$ and apply Lemma~\ref{lem:accum}. Reduce both
positive floors to retain strict inequalities. All endpoint cases
$m>12$ already imply the integer test at twelve. Taking minima
over the two signs and the integer and endpoint cases proves
uniformity.
\end{proof}

\guide{The analytic input is \lean{RobustPositiveEntropy.return_models}.
The annular input and the transfer to a physical square are
\lean{RobustPositiveEntropy.Rough.RealFlip.real_annular_entropy}
and \lean{RobustPositiveEntropy.Rough.RealFlip.real_squares}.
These are proved in the Open Dense dependency. In the present
project \lean{RobustPositiveEntropy.Rough.Henon.uniform_bounds}
in \file{HenonLocal/Rough/Input.lean} gives the common
test constants and the forward integer cap. The other
caps follow directly from the one-step bound.}

\section{Finite returns, powers and punctured controls}
\label{sec:transport}

We work with compact subsets of the plane. The fixed reference
maps used below are global area-preserving diffeomorphisms. Even
when the reference is entire, the nearby maps are only required on
an open neighborhood of the indicated compact control. We begin
with the approximation needed at the Lipschitz endpoint.

\subsection{Interior approximation with the area constraint}

\begin{lemma}\label{lem:approx}
Let $f$ and its inverse be $C^{12}$, with $\det\diff f=1$, and
let $L$ be compact in the interior of a compact set $K$. Given
$\delta>0$, every $C^{11,1}$ perturbation $g$ sufficiently close
to $f$ on $K$ admits a sequence of area-preserving $C^{12}$
diffeomorphisms $g_j$ on neighborhoods of $L$ with
\[
       \norm{g_j-f}_{C^{12}(L)}<\delta,\qquad
                           g_j\longrightarrow g\ \text{in }C^1(L).
\]
We may take the same sequence on a fixed compact neighborhood of
$L$ in $\Int K$, chosen before $\delta$.
\end{lemma}

\begin{proof}
Cover $L$ by finitely many open disks of a common radius $r/64$
with the concentric closed disks of radius $r$ contained in
$\Int K$. One can use the union of the small closed disks as
the enlarged compact. In the construction below we work on finite
unions of such disks with a succession of smaller radii. Each step
has a fixed positive margin. Operations on overlapping disks use
the same function.

Put $H=f^{-1}g$. On the union with radius $r/2$, $H-\id$ is small
in $C^{11,1}$. To verify this, differentiate $f^{-1}\circ g$ through
order eleven. Products of the lower derivatives converge uniformly
to the unperturbed products and have the corresponding small errors
in Lipschitz norm by one further differentiation. The varying
outer factor of order eleven has derivative given by
$\diff^{12} f^{-1}(g)\diff g$ on each disk. Its difference from
the unperturbed expression tends uniformly to zero by continuity
on a compact neighborhood. In the one factor involving $\diff^{11}g$
use the given Lipschitz error. For two points at distance less than
the margin, the segment lies inside the larger union. For points
farther apart, twice the sup norm divided by the margin bounds the
difference quotient. This last observation also applies in the
subsequent changes of variables.

Encode $H$ by $W$ in \eqref{eq:mixed}. The mixed coordinate map
$T(x,y)=(x,H_2(x,y))$ is close to the identity. On a smaller union
the equation $Tz=u$ has a unique solution close to $u$ by contraction
on a ball of radius less than the margin. In particular these
inverses agree wherever two disks overlap. To estimate the inverse,
differentiate $T\circ T^{-1}=\id$. At first order invert
$\diff T$ at the inverse point. At each higher order isolate
$\diff T\,\diff^j T^{-1}$. The other terms contain lower derivatives
of the inverse and a derivative of $T$ of order at least two.
Induction and the product rule for Lipschitz constants give
smallness of $T^{-1}-\id$ through order eleven including its last
Lipschitz constant. This proves smallness of $W=(H-\id)T^{-1}$,
where juxtaposition here denotes composition.

Smooth $W$ by convolution with a nonnegative smooth kernel of
integral one supported in a ball of radius decreasing to zero.
Use a cutoff outside a larger union if needed. On the smaller
union the integral does not encounter the cutoff, so divergence
remains zero. The first eleven derivatives are averages of the
original derivatives. The twelfth derivatives of the averages are
bounded by the Lipschitz constant of the eleventh derivative, by
taking directional difference quotients under the average.
Consequently the smoothed fields $W_j$ are uniformly small in
$C^{12}$ and converge in $C^1$ on smaller compact sets to $W$.

Reconstruct $H_j=U_{W_j}L_{W_j}^{-1}$ there. The same inverse
estimates through order twelve, now with sup norms, make
$H_j-\id$ uniformly small in $C^{12}$. Both mixed maps are injective
near the required compact. For short chords use a derivative bound
on a larger union and for long chords use the small displacement.
Their Jacobians agree by the divergence identity. Thus $g_j=fH_j$
is an area-preserving diffeomorphism near the compact. It converges
in $C^1$ to $g$ and is within $\delta$ of $f$ in $C^{12}$ by
choosing the original tolerance small enough. In the last comparison
uniform continuity suffices for the fixed twelfth derivative of
$f$. For example the successive radii $r/2,r/4,r/8,r/16,r/32$
allow composition, encoding, cutoff, averaging and reconstruction,
leaving the small closed disks inside the resulting region.
\end{proof}

\begin{lemma}\label{lem:accum}
Suppose $g_j\to g$ in $C^1$ on a compact $L$, with all maps area
diffeomorphisms near $L$. Suppose $g_j E_j=E_j$ for compact
$E_j\subset L$, with $|E_j|\ge v$ and $I_{g_j}(E_j)\ge b$.
Then the compact
\[
            E=\bigcap_{i\ge1}\cl{\bigcup_{j\ge i} E_j}
\]
satisfies $gE=E$, $|E|\ge v$ and $I_g(E)\ge b$.
\end{lemma}

\begin{proof}
For each limit point take a realizing subsequence. Its images
converge to the image, and preimages have a convergent subsequence
in $L$, proving invariance in both directions. The area assertion
follows from the decreasing compact supersets in the definition.
For any $n\ge1$ write
\[
          a_n(g,z)=n^{-1}\log\norm{\diff_z g^n}.
\]
On the respective sets all these functions are nonnegative and
bounded by a common constant. If $z$ belongs to $E_j$ for infinitely
many $j$, then $z\in E$, and along those indices
$a_n(g_j,z)\to a_n(g,z)$ for every fixed $n$ by the chain rule.
Extending by zero off the corresponding sets, we obtain
\[
   \limsup_j\mathbf1_{E_j}a_n(g_j,\cdot)
                               \le\mathbf1_E a_n(g,\cdot).
\]
Integrate on $L$ and apply reverse Fatou. Every $n$ gives an
integral at least $b$ because on an invariant compact $C$,
\begin{equation}\label{eq:king}
        I_g(C)=\inf_{n\ge1}\int_C a_n(g,z)\,\dd A(z).
\end{equation}
This is the integrated subadditive theorem with invariant area,
and the same equality holds for each $g_j$. Take the infimum for
$g$ to conclude.
\end{proof}

A useful feature of these two lemmas is the order of choices.
The region where the integer test is required must first be confined
to a fixed compact in the open control. The approximants need only
converge in $C^1$. No continuity of the infinite-time exponent under
arbitrary changes of maps is being used.

\subsection{A single finite itinerary}

Let $P:\Omega\to P(\Omega)$ be a $C^m$ diffeomorphism between
open sets with $\det\diff P=d\ne0$ constant. Let $Q\subset\Omega$
be compact and $U$ open. We call the following data a finite
return in $U$ when $n\ge1$ and the following conditions hold.
\begin{equation}\label{eq:finite}
    F^iP(Q)\subset U\ (0\le i<n),\qquad
    F^nP(Q)\subset P(\Omega),\qquad
                    \mathcal R_F=P^{-1}F^nP .
\end{equation}
The normalized return is defined near $Q$. In the application
$F$ is already a chosen signed power. We require no disjointness
of the displayed levels. If for every $\eta>0$ one has such a
return with $\norm{\mathcal R_F-G}_{C^m(Q)}<\eta$, write
\[
                         F \ \xrightarrow[U]{m,Q}\ G .
\]
The data $P,\Omega,d,n$ may depend on $\eta$.

Suppose an integer test on $Q$ near $G$ has positive integral
floor $b$ on a compact invariant subset of $Q$. Choose just one
return with error less than half the tolerance. More generally we
can start with an integral floor for a neighborhood of the fixed
$\mathcal R_F$ itself. Let $K$ be any compact containing $U$.
For every sufficiently close $C^m$ perturbation $g$ of $F$ on
$K$ the return $\mathcal R_g$ is a determinant-one diffeomorphism
near $Q$ passing that test. Indeed, the finitely many levels in
\eqref{eq:finite} are compact in their open domains. Induction
using the chain rule and continuity of the derivatives of the fixed
maps gives uniform convergence through order $m$ on $Q$, including
after the final inverse chart. The determinants $d$ and $1/d$
cancel. The final condition in \eqref{eq:finite} is needed to take
this inverse. We do not require $F^nP(Q)\subset P(Q)$.

For the resulting invariant compact $L\subset Q$, put
\begin{equation}\label{eq:suspend}
                 E=\bigcup_{i=0}^{n-1}g^iP(L).
\end{equation}
This compact lies in $U$ and $gE=E$. At $Pz$, conjugacy compares
the block derivatives with those of $\mathcal R_g$ at $z$ by two
uniformly bounded factors with bounded inverses. Between block
times only finitely many other derivatives and inverses intervene.
Thus at points where the limit exists it is
$\chi_g^+(Pz)=\chi_{\mathcal R_g}^+(z)/n$. The same argument
preserves the limit under translation to any other level. A change
of variables on the starting level gives
\begin{equation}\label{eq:lift-mass}
            |E|\ge |d||L|,\qquad I_g(E)> |d|b/n .
\end{equation}
Indeed the exponent is nonnegative everywhere on $E$. A positive
area floor for $L$ follows from the bound on the one-step derivative
on $Q$, as in the square proof. The entropy formula for $E$ then
gives \eqref{eq:witness} after choosing the smaller of the two
floors.
The set of levels in \eqref{eq:finite} through $n-1$ is compact
in $U$. Enclose it in an open set $V$ whose compact closure is still
in $U$. Applying Lemma~\ref{lem:approx} on $\cl V$, with enough
margin that the perturbed levels are still in $V$, and then
Lemma~\ref{lem:accum} inside $\cl V$ proves the endpoint assertion.
This is also valid when $U$ is the open shell in \eqref{eq:shell}
and $K$ is the closed shell itself. The smoothing procedure then
uses values only on the closed shell. For a larger compact containing
that shell, restrict the perturbation to the shell and use
$|E|\le|K|$ in \eqref{eq:witness}.

\subsection{Two successive returns}

We isolate a property of a reference map at a fixed point $x$.
We say that it has returns to the square at $x$ if, for every
neighborhood $V$ of $x$ and every $r>0$,
\begin{equation}\label{eq:point-return}
                     F \ \xrightarrow[V\setminus\{x\}]{19,Q_r}\ H_3 .
\end{equation}
In this notation $Q_r$ is always centered at $p=(1,1)$ in the
normalized coordinates. The order nineteen is convenient for
reusing analytic return estimates. A limit in that order also gives
a limit through order twelve. It is only the reference maps that
are compared in \eqref{eq:point-return}.

\begin{lemma}\label{lem:nest}
Suppose \eqref{eq:point-return} holds and that, for every $k\ge1$,
$H_3^k$ has returns to the square at $p$. Then for every $k\ge1$
and every neighborhood $V$ of $x$, the reference $F^k$ has a
finite return in $V\setminus\{x\}$ whose normalized map has a
positive integer-order-twelve integral floor on a fixed compact
for all sufficiently close area perturbations.
\end{lemma}

\begin{proof}
Fix $k$. Choose a closed disk $D$ of positive radius about $p$ so
that $H_3^i(D)\subset\Int Q_1$ for $0\le i<k$. Continuity allows
this because $H_3p=p$. On $D$, the map $H_3^k$ itself has a
robust integral floor. Indeed take one of its returns in
$\Int D\setminus\{p\}$ to $Q_1$ and apply Proposition~\ref{prop:square}
and \eqref{eq:lift-mass}.

Now choose returns of $F$ to $Q_1$ as in
\eqref{eq:point-return}, with times denoted by $n$. On $D$
the $k$ iterates of the normalized return converge through order
twelve to $H_3^k$, since the intermediate iterates stay interior
to $Q_1$. Repeat the underlying branch $k$ times and retain
every $k$-th visit. Its time for $F^k$ is $n$, its normalized map is
$(P^{-1}F^n P)^k$ and all the required visits remain in
$V\setminus\{x\}$. The same identity holds on a neighborhood of
$D$ by the intermediate margins. Take one such branch with error
below half the tolerance of the test on $D$. The triangle inequality
leaves a fixed positive tolerance for that normalized map.
\end{proof}

The construction gives a test for arbitrary nearby maps of $F^k$.
The only iteration of an approximation in this proof took place
while constructing the branch for the reference. For actual
perturbations we vary the map at every one of the $n$ retained
steps. Corollary~\ref{cor:flip-powers} in Section~\ref{sec:passage} proves the required assertion about
$H_3^k$ by aligning the times of a return. Lemma~\ref{lem:nest}
then avoids any coprimality condition between an elliptic turn
denominator and the desired sampling time.

\subsection{From one site to all subcycles}

\begin{proposition}\label{prop:punctured}
Let $x$ have least period $n$ for an analytic area-preserving plane
diffeomorphism $f$. Suppose $|\tr\diff_x f^n|\le2$ and that both
$f^n$ and $f^{-n}$ have returns to the square at $x$.
Then the punctured test holds at $O=\bO_f(x)$.
\end{proposition}

\begin{proof}
We use the assertion about $H_3^k$ from Corollary~\ref{cor:flip-powers}.
For either choice of sign, Lemma~\ref{lem:nest} applies to the
least return. The resulting property transports to each site by
conjugation with an iterate of $f$. Such a coordinate change
multiplies the constant chart determinant by one and preserves
the location of the omitted point. More generally a conjugacy with
any constant nonzero determinant can be used, including one reversing
orientation.

Fix $k\ge1$, a site $y$ and $F=f^{\pm k}$, and write $S$ for the
subcycle of $y$. For any $\sigma>0$, choose a neighborhood $V$ of
$y$ so small that for $0\le i<n$
\[
        F^i(V)\subset V_\sigma(S)\setminus
                                      (O\setminus\{F^iy\}).
\]
This uses only finitely many strict inclusions at $y$.
Injectivity gives
$F^i(V\setminus\{y\})\subset V_\sigma(S)\setminus O$.
Start with the finite return for
$(f^{\pm n})^k=F^n$ inside $V\setminus\{y\}$. Insert the $n-1$
intermediate steps between consecutive visits. This yields an
actual finite return for $F$ with the same normalized map, all
of whose required levels are compact in $V_\sigma(S)\setminus O$.
This applies even if the subcycle has period strictly less than $n$.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
\foreach \x/\l in {0/0,4.1/2,8.2/4}{
 \fill[mist] (\x,0) circle (1.14);
 \draw[teal] (\x,0) circle (1.14);
 \fill[white] (\x,0) circle (.31);
 \draw[rust] (\x,0) circle (.31);
 \fill[ink] (\x,0) circle (1.35pt);
 \node[above,ink] at (\x,1.18) {$y_{\l}$};
}
\foreach \x/\y/\a in {-.3/.61/15,4.27/.67/-13,8.55/.54/-40}{
 \begin{scope}[shift={(\x,\y)},rotate=\a]
  \fill[teal] (-.24,-.09) rectangle (.24,.09);
 \end{scope}
}
\draw[->,thick,ink] (-.03,.66) to[out=28,in=147]
  node[above] {$F$} (3.95,.74);
\draw[->,thick,ink] (4.55,.62) to[out=29,in=151]
  node[above] {$F$} (8.31,.68);
\draw[->,thick,ink,rounded corners=10pt] (8.78,.4) -- (9.95,.4) -- (9.95,-1.66)
 -- node[below] {$F$} (-1.75,-1.66) -- (-1.75,-.74) -- (-.22,-.74);
\draw[->,thick,ink] (.22,-.74) to[out=-4,in=184]
 node[below] {$F$} (3.88,-.74);
\draw[->,thick,ink] (4.32,-.74) to[out=-4,in=184]
 node[below] {$F$} (7.98,-.74);
\foreach \x in {0,4.1,8.2}{
 \fill[teal] (\x-.16,-.8) rectangle (\x+.16,-.66);
}
\end{tikzpicture}
\caption{Six successive levels for $F=f^2$ near a period-six orbit,
with $y_i=f^iy_0$. Only the three even sites are sampled.
The small central disks are removed before choosing the tolerance.}
\label{fig:holes}
\end{figure}

There are finitely many choices for $1\le k\le D$, the sign and
$y$. For every sufficiently small $\rho>0$ all the selected levels
are inside the corresponding open shells of \eqref{eq:shell}.
The finite-return argument and interior approximation give uniform
positive tolerance and integral and area floors for both regularities.
In particular they apply on the closed shells with no control at
any point of $O$.

It remains to specify the upper ceiling and a positive band.
The return matrices at the different sites are conjugate, and
their inverses have the same trace. A real determinant-one matrix
of absolute trace at most two has powers bounded by $C(1+j)$.
For distinct unit eigenvalues this follows by diagonalization over
$\C$. For a repeated root, the square of the difference from
$\pm\id$ is zero by the characteristic equation. Thus the derivative
products along $O$ for each of the finitely many $F$ have
subexponential growth. Given $\gamma>0$ choose a block length $l$
for each $F$ with
\[
                 \norm{\diff_z F^l}<\exp(l\gamma/2)
                                   \qquad(z\in O).
\]
For $\sigma$ and the $C^1$ tolerance sufficiently small, every
$l$-block of a trapped orbit inside $V_\sigma(O)$ on the controlled
set has derivative norm at most $\exp(3l\gamma/4)$. To see this
without evaluating an uncontrolled point, argue by contradiction
along shrinking tubes. Take a convergent subsequence of the finitely
many entries of the block and their derivative matrices. The limit
is a genuine $F$ block on $O$ by the two uniform bounds on the
controlled points. This contradicts the strict reference estimate.
The remaining partial block is uniformly bounded. Hence
$0\le\chi_g^+<\gamma$ at every point of a trapped compact.

Choose $\sigma<\min(R,1/4)$ satisfying this condition and
$A_0=|K_\sigma(O)|<64$, possible since $O$ is finite. Perform the
preceding choice of branches and $\rho$ at this $\sigma$, and take
the tolerance small enough for the block estimates as well.
Let $c_0>0$ be a common area and integral floor. Set
\[
      \ell=\min\left(\frac{\gamma}{2},\frac{c_0}{2(A_0+1)}\right),
      \qquad c=\min\left(c_0,\frac{c_0}{2\gamma}\right).
\]
The integral outside $\{\ell<\chi_g^+<\gamma\}$ in the witness is
at most $\ell A_0<c_0/2$. Therefore the band has area above
$c_0/(2\gamma)$. Dividing by $|E|\le A_0<64$ gives the remaining
normalized inequality. Enlarging the order above twelve preserves
the same bounds. This proves the proposition.
\end{proof}

\guide{The fixed branch and normalized return are defined in
\file{OpenDenseSquare/Lift/Data.lean}. The approximation and
accumulation arguments are in \file{HenonLocal/Henon}. The power
and shell arguments use \file{HenonLocal/Sampling} and
\file{HenonLocal/Rough/Orders.lean}, \file{Shell.lean}.
For the quadratic family the conclusion is
\lean{Henon.Mark.holeAt_of_point}.}

\section{Two splittings at a flip}
\label{sec:flip}

A return at a reversing maximum is a very small perturbation of
a twist. In the first passage we compute its size \(\kappa\), including
its sign. Its saddle has log multiplier \(h\sim\sqrt\kappa\).
The second passage detects a splitting on the much smaller scale
\(h^{-2}\exp(-\pi^2/h)\). An error of order \(\kappa^2\) in the
first passage would overwhelm this second quantity. We use the
first estimate on a long \emph{complex} strip to restart the
calculation at the new scale.

\subsection{The two polynomials}

For \(\eta=0,1/64\) respectively put
\begin{equation}\label{eq:raw-flip}
 \begin{split}
 w&=v-r^2/2,\qquad b=r+w+\eta w^2,\\
 F_\eta(r,v)&=(-b,-v+(r^2-b^2)/2),\qquad I(r,v)=(r,-v).
 \end{split}
\end{equation}
Suppress \(\eta\) where possible. Each map has determinant one
and inverse \(IFI\), by the two half velocity changes and the
intervening horizontal shear with sign reversal. The charts
\[
 \Theta(r,v)=(1+r-v-r^2/2,1-r),\qquad
 \Theta_4(r,v)=(r/4,2+(v-r^2/2)/16)
\]
intertwine \(F_0,F_{1/64}\) with \(H_3,H_4^2\), respectively.
Their determinants are \(-1,1/64\). The second polynomial therefore
describes a return at \((0,2)\), and one intermediate date lies
near \((2,0)\). The distinction between the two polynomials matters
in the proof of the sign.

Write \(S_\sigma(X,Z)=(\sigma X,\sigma^2 Z)\) and use
\(F_\sigma=S_\sigma^{-1}F S_\sigma\), keeping \(\eta\) implicit.
Use the same scaling convention for coordinate changes.
Set \(D(X,Z)=(X+X^2/4,Z/(1+X/2))\). On bounded complex sets,
with \(\varphi\) the flow of \(\dot X=Z,\ \dot Z=-X^3/2\),
\begin{equation}\label{eq:raw-jet}
 D_\sigma^{-1} F_\sigma D_\sigma=-\varphi_\sigma+O(\sigma^2),
 \qquad
 D_\sigma^{-1} (F_\sigma)^2 D_\sigma=\varphi_{2\sigma}+O(\sigma^3).
\end{equation}
Indeed the coefficient of \(\sigma\) before conjugating the first
map is \((-Z+X^2/2,X^3/2-XZ)\). The odd difference of the second
coefficient, its value at \((-X,-Z)\) minus its value at \((X,Z)\),
is \((0,-X^2Z)\). Substitution gives the two expansions. In particular
the extra shear does not affect them.

\subsection{An exact section through an ascending zero}

Let \(x_E\) be the quartic oscillator starting at its positive
maximum \(l=(8E)^{1/4}\), with energy \(Z^2/2+X^4/8\).
The real quarter period and the distance to the first pole
above the maximum coincide. Indeed \(x=lv\) on the real arc and
\(x=l/v\) along positive imaginary time give the same integral
\[
               L(E)=\frac{2}{l}\int_0^1\frac{\dd v}{\sqrt{1-v^4}}.
\]
Denote by \(E_*\) the energy for which \(L_*=1/4\).
At \(T=\ii L(E)\), \(1/x_E\) has a simple zero with derivative
\(\ii/2\), since it satisfies \(w'^2=2Ew^4-1/4\) and
\(w''=4Ew^3\). In particular \(x_E(T+t)=-2\ii/t+O(t)\).

Here are the analytic domains used below. Write
\(P(u,E)=(x_E,x_E')(u-L(E))\). Its determinant in \(u,E\) is
one, by the energy equation. The ascending-zero solution satisfies
\(P(\ii y,E_*)=(\ii P_1(y,E_*),P_2(y,E_*))\). It is injective on
an imaginary segment of half-length strictly between \(L_*\)
and \(2L_*\), by the real least period. Local inversion and
compactness give an injective chart on a fixed thin open rectangle
around this segment times a disk about \(E_*\).
Regular horizontal continuations to the crest are available on
closed subrectangles avoiding the poles. One direct check uses
the addition formula for the normalized solution \(c\) of
\(c''=-c^3,\ c(0)=1,\ c'(0)=0\),
\[
 c(s+t)=
 \frac{c(s)c(t)-c'(s)c'(t)}
 {1-(1-c(s)^2)(1-c(t)^2)/2}.
\]
Differentiation using \(2c'^2=1-c^4\) proves the formula by uniqueness.
For real \(s\) and purely imaginary \(t\) up to the pole, the
denominator is at least one. At its height multiply both numerator
and denominator by \(1/c(t)^2\), using the pole expansion. The result
extends if \(c(s)^2\ne1\). These arguments give spare margins on
regular compact sets, also for complex energies close to \(E_*\).
Near a pole one uses the reciprocal equation.

Take \(N=4n+1,\ \sigma=1/(2N)\). We construct real holomorphic
charts \(C_\sigma\) such that on overlaps
\begin{equation}\label{eq:cut}
 \begin{split}
  F_\sigma^2 C_\sigma(u,E)&=C_\sigma(u+2\sigma,E),\\
  C_\sigma(-u,E)&=F_\sigma I C_\sigma(u,E),\qquad \det\diff C_\sigma=1,\\
  C_\sigma(u,E)&=D_\sigma P(u+\sigma/2,E)+O(\sigma^2).
 \end{split}
\end{equation}
The last estimate includes regular continuations with margins, while
the identities extend by the actual polynomial maps.

To prove this, start with the approximation in the last line.
In those coordinates \(F_\sigma I\) is an involution \(B\) equal
to \(J(u,E)=(-u,E)\) up to \(O(\sigma^2)\), by
\eqref{eq:raw-jet}. The change \((\id+JB)/2\) conjugates it to
\(J\). The two-step displacement is still \((a,0)+O(a^3)\), where
\(a=2\sigma\), because the derivative of the correction is
\(O(a^2)\). Invert the midpoint map locally and write this
displacement as \((a,0)+a^3 K(\text{midpoint})\).
The function \(K\) and its derivatives are bounded on smaller
rectangles. Reversibility interchanges a pair of consecutive
points with the reflected pair in opposite order. This sends
the midpoint to its reflection and the displacement to the
negative of its reflection, so \(KJ=-JK\).
A correction of the chart on the
right by \(\id+b\) must satisfy
\[
 b_+-b_-=a^3K\big((u,E)+(b_++b_-)/2\big),
 \qquad b_\pm=b(u\pm a/2,E),\qquad |\re u|<a/4 .
\]

For reference, the difference on the left has a holomorphic right
inverse of norm \(O(1/a)\) on rectangles of fixed height, with
output on \(|\re u|<3a/4\). In \(z=u/a\), place the input \(g\)
with factors \(\chi-1,\chi\) on its two translates by \(-1/2,1/2\).
Here \(\chi(\re z)\) changes smoothly from zero to one in
\((-1/8,1/8)\), and the preliminary output is zero between the
translates. Its \(\bar\partial\) is the restriction of a periodic
function \(b_0\) of norm \(O(\|g\|)\). Subtract the integral of
\(\cot(\pi(z-\zeta))b_0(\zeta,E)\) in area over one period and the
available height. The local kernel \(1/(\pi(z-\zeta))\) gives
the required \(\bar\partial\) by the Cauchy formula with a small
disk removed. The singularity is integrable and the rest costs
\(O(1/a)\). Averaging with conjugation and reflection imposes
reality and \(J\)-equivariance on the corresponding subspace
of real holomorphic inputs \(g\) satisfying \(gJ=-Jg\). The inverse applied
to the right hand side of the equation for \(b\) has norm
and Lipschitz constant \(O(a^2)\) on a ball of radius \(Ca^2\).
Fix \(C\) large and then \(a\) small. This gives the desired
solution. Wherever two adjacent translates overlap, their
arguments differ by \(a\) and their midpoint has real part
of modulus less than \(a/4\) in the central cell. Hence the
solutions glue by the very equation just solved.

Extend by all two-step translates. The error in
\eqref{eq:cut} on regular arcs follows by summing local errors
\(O(a^3)\) with factors \(1+O(a)\) for \(O(1/a)\) steps.
Cauchy estimates on smaller domains give the derivative bounds.
The Jacobian \(j\) is even, \(a\)-periodic and \(1+O(a^2)\).
Changing the energy coordinate to
\(E_*+\int_{E_*}^E j(u,v)\,\dd v\), composing the chart
with the inverse change, preserves both identities and
rectifies area. On the original thin rectangle injectivity follows
from derivative closeness in \(P^{-1}\) coordinates.

\subsection{The primary comparison}

Let \(c(E)\) be the time of zero velocity near the crest. Since
the acceleration there is nonzero,
\(c(E)=L(E)-\sigma/2+O(\sigma^2)\). Define
\begin{equation}\label{eq:flip-crest}
 \begin{gathered}
 c(E_c)=2n\sigma,\qquad d=-2c'(E_c),\qquad
 \lambda=1/(\pi d),\qquad E=E_c+\lambda\sigma p_0,\\
 H(p_0)=2\pi(2n\sigma-c(E))/\sigma
      =p_0+\gamma_0p_0^2+O(\sigma^2 |p_0|^3),\qquad
 \gamma_0=-\frac{\sigma c''(E_c)}{\pi d^2}.
 \end{gathered}
\end{equation}
Thus \(E_c=E_*+O(\sigma^2)\) and \(d\to-2L'(E_*)>0\).
For \(Q=\pi z\) match the two pairs
\[
 \Phi^u(z,p_0)=S_\sigma C_\sigma(c(E)+\sigma z,E),
 \qquad
 \Phi^s(z,p_0)=S_\sigma I C_\sigma(c(E)-\sigma z,E).
\]
Both advance by \(F^2\) when \(z\) increases by two, and both have
Jacobian \(\lambda\sigma^5\) in \(z,p_0\).

\begin{lemma}[Primary comparison]\label{lem:primary}
For each of the two polynomials there is a constant \(\alpha>0\).
Set
\[
              \kappa=20\pi d\alpha\sigma^{-5}
                                \exp(-\pi/(4\sigma)).
\]
For every fixed \(P_0,r_0>0\), the equality
\(\Phi^u(z,p_0)=\Phi^s(z',p_0')\) defines a real holomorphic
area-preserving lift \(W(Q,p_0)=(\pi z',p_0')\) near the band
\(|p_0|\le P_0,\ |\im Q|\le\log(r_0/\kappa)\).
We take the branch with bounded increments in both variables,
enlarging the fixed bounds before taking inverses.
It fixes the line \(Q=0\), is reversed by \(J(Q,p_0)=(-Q,p_0)\)
and satisfies, with any fixed number of derivatives,
\begin{equation}\label{eq:primary-est}
 W^{\pm1}(Q,p_0)=(Q,p_0)\ \pm\
 \kappa\ee^{p_0/2}\left(\frac{\cos Q-1}{2},\sin Q\right)
             +o\big(\kappa\ee^{|\im Q|}\big).
\end{equation}
\end{lemma}

Before proving this, record the physical meaning of the lift. With
\(T_{H/2}(q,p_0)=(q+H(p_0)/2,p_0)\), let
\[
 Y(q,p_0)=S_\sigma C_\sigma(\sigma q/\pi,E),
 \qquad R_0=T_{H/2}WT_{H/2}.
\]
Then
\begin{equation}\label{eq:primary-advance}
              F^2Y(q,p_0)=Y(q+2\pi,p_0),\qquad F^N Y=Y R_0 .
\end{equation}
Indeed \(Q=q+H(p_0)/2\) puts the first pair at \(F^{2n}Y\).
The reflection in \eqref{eq:cut} puts the second pair at
\(F^{-1-2n}Y(Q'+H(p_0')/2,p_0')\).
This also proves separate injectivity of the two parametrizations
on each enlarged bounded real phase interval, through a height
slightly greater than \(L_*/\sigma\) in \(z\), using the original
thin rectangle. On bounded complex \(q,p_0\), all physical dates
through \(N\) of \(Y\) are \(O(\sigma)\) by regular continuation
along the real arc and one extra polynomial step for odd dates.
The determinant of \(Y\) is \(\lambda\sigma^5/\pi\).
\subsection{Why the first harmonic has a sign}

We prove Lemma~\ref{lem:primary} in three steps. The first takes
place entirely in the variable \(\zeta\) near the pole. It gives
two entire solutions \(S^u,S^s\) of
\(S(\zeta+2)=F^2 S(\zeta)\), normalized at the left and right
ends, respectively, by
\begin{equation}\label{eq:pole-normalization}
 D^{-1}S(\zeta)=
  \left(-2\ii/\zeta+O(\zeta^{-3}),\
                 2\ii/\zeta^2+O(\zeta^{-4})\right).
\end{equation}
On bounded vertical strips towards \(-\ii\infty\), write
\(q_*=\exp(-\ii\pi\zeta)\), \(e=(S^s)'\). We claim
\begin{equation}\label{eq:signed-jump}
 \begin{split}
 (S^u-S^s)/q_*&=
 (\alpha\zeta^3+O(\zeta^2),3\alpha\zeta^2+O(\zeta)),\\
 \det(e,S^u-S^s)/q_*&=10\ii\alpha+O(\zeta^{-1}),\qquad \alpha>0.
 \end{split}
\end{equation}

\paragraph{A coefficient lower bound.}
Set \(t=\ii\zeta\), \(\partial=-\dd/\dd t\). The positions of
the two parities have formal series \(\epsilon s+d_1\),
\(\epsilon=\pm1\). Here \(s\) starts with \(2/t\) and is odd,
and \(d_1\) starts with \(1/t^2\) and is even. Write the midpoint
momenta as \(-x-\epsilon\ii y\), with \(x,y\) even starting
with \(2/t^2\). The centered velocity at parity \(\epsilon\)
is half the difference of the midpoint series at
\((\epsilon,t+\ii/2)\) and \((-\epsilon,t-\ii/2)\).
Let
\[
 K=\sec(\partial/2),\qquad L_0=\frac{\partial/2}{\sin(\partial/2)},
 \qquad U=s^2+d_1^2,\qquad V=2s d_1 .
\]
Substitution in the two half steps of \eqref{eq:raw-flip} gives
\begin{equation}\label{eq:laurent-system}
 \begin{aligned}
 \partial s &= L_0(y-2\eta yx), & 2d_1&=K(x+\eta(y^2-x^2)),\\
 2x&=K U, & \partial y&=L_0V .
 \end{aligned}
\end{equation}
Indeed let \(r_\epsilon=\epsilon s+d_1\) and
\(m_\epsilon=-x-\epsilon\ii y\). The half velocity changes
and the horizontal step read
\[
 \begin{split}
 m_\epsilon(t+\ii/2)+m_{-\epsilon}(t-\ii/2)
     &=-r_\epsilon(t)^2,\\
 r_\epsilon(t-\ii/2)+r_{-\epsilon}(t+\ii/2)
     &=-m_\epsilon(t)-\eta m_\epsilon(t)^2 .
 \end{split}
\]
The symmetric sum of the half shifts has symbol
\(2\cos(\partial/2)\), their difference
\(-2\ii\sin(\partial/2)\) in the first line.
Separating the two parities gives \eqref{eq:laurent-system}.
In particular the centered velocity at parity \(+1\) begins
with \(-2\ii/t^2+2\ii/t^3\), just as required by
\eqref{eq:pole-normalization} after applying \(D\).
At index \(j\ge1\) use powers \(2j+1\) for \(s\), \(2j+2\)
for \(d_1,x,y\), all in \(1/t\). Elimination has divisor
\((2j+1)(2j+2)-6>0\). This specifies a unique series.

We give details of a positivity argument since a sign change here
would affect the second passage. All comparisons in the next
paragraphs are coefficientwise. We will prove nonnegativity and
\begin{equation}\label{eq:gap-bounds}
 y\le\partial s,\quad V\le\partial y,\quad
 x\le2d_1,\quad \tfrac58 Kx\le 2d_1,\qquad
 U\le4d_1\le U+2\partial^2 d_1 .
\end{equation}
For \(K=\sum k_j\partial^{2j}\) we use
\(k_j/12\le k_{j+1}\le k_j/8\).
Indeed, if \(T(z)=\tan(z/2)/(z/2)=\sum a_j z^{2j}\),
then \((2j+3)a_{j+1}=[z^{2j}]T^2/4\) and
\(2(j+1) k_{j+1}=[z^{2j}]T\sec(z/2)/4\).
For the first recurrence, separate the initial term \(a_{j+1}\)
in the convolution at \(j+1\) and bound the remaining sum by
\(1/12\) and \(1/8\) times the preceding convolution, using the
ratios already proved. In the second separate \(k_{j+1}\)
and use the bounds on \(a_j\). With \(a_1=1/12,\ k_1=1/8\)
these give the stated induction. The series \(L_0\) has positive
coefficients and second coefficient \(1/24\), for instance by
iterating the half-angle identity for sine. Also
\[
 (Kf)(Kg)\le K(fg),\qquad
  \partial^2 Kf/12\le (K-1)f\le \partial^2 Kf/8
\]
for nonnegative \(f,g\). For the first apply Leibniz and
\(k_i k_j\le \binom{2(i+j)}{2i} k_{i+j}\), a consequence of
the ratio bounds since \((12/8)^{\min(i,j)}\) is at most the
binomial coefficient.

Assume \eqref{eq:gap-bounds} through the preceding index.
The estimates for the corrections at the new index involve only
these earlier coefficients. In this range,
\[
 \begin{split}
 \partial^2 U&\ge4s^2d_1+2d_1\partial^2 d_1+2(\partial s)^2,\\
 2y^2&\le\partial^2 U,\qquad yx\le\partial V,\qquad
 d_1^2\le2\partial^2d_1,\qquad U^2\le4\partial^2 U .
 \end{split}
\]
For the third bound on the second line, induct within the range,
substituting the preceding bound on \(d_1^2\) in
\(4d_1\le s^2+d_1^2+2\partial^2 d_1\). Multiplication by \(d_1\)
then gives \(4d_1^2\le s^2 d_1+4d_1\partial^2d_1
\le2\partial^2 U\le8\partial^2d_1\).
Similarly \(U^2\le4d_1(s^2+d_1^2)\) gives the last inequality.
Thus \(x^2\le K(U^2)/4\le 2\partial^2x\). In particular
\[
 -2\partial^2 Kx\le K(y^2-x^2)\le\partial^2 x,\qquad
  2\eta\partial(yx)\le(L_0-1)V .
\]
For the last inequality use \(2\eta\le1/32<1/24\).
More precisely, when computing index \(j\), the corrections
to \(2d_1\) and \(\partial s\) at power \(2j+2\) only use
products of index at most \(j-1\) in their factors.
In \(\partial(yx)\) the same holds at power \(2j+3\).

It follows first that
\[
    \partial^2s=L_0\big(L_0V-2\eta\partial(yx)\big)
                           \ge L_0V=\partial y.
\]
Also \(V\le\partial y\), \(U\le2x\), and
\(2d_1\ge x+(5/8)(K-1)x\), by the lower tail bound on \(K\).
At the new index \(U_j\ge4s_j,\ V_j\ge2s_j+4(d_1)_j\)
regardless of the signs of the new coefficients. Consequently
\((2j+1)(2j+2)s_j\ge6s_j\), which proves nonnegativity of
\(s_j\) and successively of \(x_j,(d_1)_j,y_j\). Finally
\[
 4d_1-U\le\tfrac14\partial^2 x+
               \tfrac14\partial^2 Kx+2\eta\partial^2 x
           \le2\partial^2 d_1
\]
by the earlier bounds. This closes the induction, starting with
the four specified leading coefficients. In particular
\begin{equation}\label{eq:factorial-jump}
 (d_1)_j\ge \tfrac58 [z^{2j}]\sec^2(z/2)\ (2j+1)! .
\end{equation}
Indeed \(4d_1\ge(5/8)K^2U\) and \(U_0=4\).
The coefficient on the right before the factorial is bounded
below by a positive constant times \((2j+1)\pi^{-2j-2}\), by the
two double poles at \(\pm\pi\) and Cauchy's estimate on \(|z|=2\pi\)
after subtracting their principal parts.

\paragraph{Actual solutions.}
On \(\re\zeta+|\im\zeta|=b\) large, take a truncation of sufficiently
high order. In \(D^{-1}\) coordinates iterate backwards from the
value at \(\zeta+2\), using the norm
\(\max(b^m|u|,b^{m+1}|v|)\) on the error for fixed large \(m\).
The cost from \(b+2\) to \(b\) is at most
\((b/(b+2))^m(1+C/b)\) by \eqref{eq:raw-jet} in \(S_{1/b}\)
coordinates. The constant \(C\) is independent of \(m\) after
enlarging the starting height. Choose \(m\) so the bound is
\(1-1/b\) or smaller. Keeping both series through power \(m+1\) gives defect
\(O_m(b^{-m-2})\) in each component by
\eqref{eq:laurent-system}, hence \(O_m(1/b)\) in this norm.
Indeed \(|\zeta|\ge b/\sqrt2\) and each finite truncation
after a shift is analytic in \(1/\zeta\) near zero.
A fixed error ball is invariant. Two iterations begun at
different distant truncation points therefore differ by at
most twice its radius times the product of the costs on
the common part of their paths. This product tends to zero
locally uniformly. The resulting holomorphic solution
extends to the plane by the polynomial inverse, translating
each compact set sufficiently far to the right first.

For uniqueness under \eqref{eq:pole-normalization} alone, use
\(\max(b^3|u|,b^4|v|/2)\) on the positive real axis.
The matrix in scaled coordinates is
\(\id-(2/b)\left(\begin{smallmatrix}0&1\\6&0\end{smallmatrix}\right)
+O(b^{-2})\). The two row sums after weighting are
\(1+(-6+4)/b+O(b^{-2})\) and \(1+(-8+6)/b+O(b^{-2})\).
The same product argument proves uniqueness, and works from
the negative end with the forward map. Thus all sufficiently high
truncations give the same solution \(S^s\), with the full expansion
on closed subsectors. Reflection gives
\(S^u(\zeta)=IF(S^s(-\zeta-1))\) with the same series on the
opposite sectors. Indeed replacing \(t\) by \(-t\)
interchanges the two position series and negates and
interchanges the centered velocities. In particular
\(D_0=S^u-S^s\) decays faster
than any inverse power on bounded vertical strips at the lower end.

\paragraph{The jump.}
Write \(G=F^2\) here. The vector \(D_0\) advances by the average
\(A\) of \(DG\) along the segment from \(S^s\) to \(S^u\),
and \(e\) by \(A_0=DG(S^s)\). With \(C=2\ii\),
\(e_1=C\zeta^{-2}+O(\zeta^{-3})\),
\(e_2=-2C\zeta^{-3}+O(\zeta^{-4})\).
For \(v=(0,5C/e_1)\), area preservation gives
\[
 A_0v-v(\zeta+2)=b_0 e(\zeta+2),\qquad
 b_0=\frac{5C(A_0)_{12}}{e_1(\zeta)e_1(\zeta+2)}
                   =10\zeta^4/C+O(\zeta^3).
\]
By successively differencing integer powers and
\(\log(\ii\zeta)\) for the term of degree \(-1\), choose
\(f=\zeta^5/C+O(\zeta^4)\) with
\(f(\zeta+2)-f(\zeta)=b_0+O(|\zeta|^{-20})\).
The matrix \(\mathcal B=[e,v+fe]\) has determinant \(5C\),
second column \((\zeta^3+O(\zeta^2),3\zeta^2+O(\zeta))\), and
\(\mathcal B(\zeta+2)^{-1} A\mathcal B(\zeta)=1+E_0\),
\(E_0=O(|\zeta|^{-17})\).

On a downward half strip slightly wider than a period the difference
with shift two has a right inverse \(\mathcal T\) taking
\(O(Mb^{-17})\) to \(O(Mb^{-16})\), \(b=-\im\zeta\).
Use the cutoff construction for \eqref{eq:cut}, now with kernel
\(\frac12(\cot(\pi(\zeta-w)/2)-\ii)\). Beyond unit distance it is
bounded below the observation point and decays exponentially above
it. Integration gives the stated bound. On \(b>B\) with \(B\)
large, \(M_0=1+\mathcal T(E_0 M_0)\) is a contraction equation
on bounded holomorphic matrices. Thus \(\mathcal B M_0\)
advances exactly by \(A\), with \(M_0=1+O(b^{-16})\).
The coordinates of \(D_0\) in this frame are two-periodic
and tend to zero. In \(q_*\) they therefore equal
\(q_*(a_0,\alpha)+O(q_*^2)\). This proves the two asymptotics
in \eqref{eq:signed-jump}. When \(\alpha=0\) the first component
is \(O(b^{-2}|q_*|+b^3|q_*|^2)\), and the second has the same bound.
Fixed shifts of the strip preserve these estimates.

To determine the sign, let \(d^j(\zeta)\) be the average of the
first components of \(S^j(\zeta)\) and \(F(S^j(\zeta-1))\),
for \(j=u,s\). This is the series \(d_1\) on the respective sectors.
Since the position derivative of \(F\) at zero is \((-1,-1)\)
and the shift by one changes the sign of \(q_*\), the two leading
terms add. Thus \(d^u-d^s=q_*(\alpha\zeta^3+O(\zeta^2))\), with
the sharper bound above if \(\alpha=0\). Reflection gives
\(d^u(\zeta)=d^s(-\zeta)\).
Integrate \(t^{m-1}d^s(-\ii t)\) on the upper semicircle and
\(t^{m-1}d^u(-\ii t)\) on the lower, both counterclockwise.
The common expansion and the integrals on the two diameters give,
for \(m=2j+2\),
\[
 (d_1)_j=\frac1{\pi\ii}\int_0^\infty
 t^{m-1}(d^u-d^s)(-\ii t)\,\dd t
 =\frac{\alpha(m+2)!}{\pi^{m+4}}
      +O\left(\frac{(m+1)!}{\pi^{m+3}}\right).
\]
In particular \(\alpha\) is real and nonnegative. If zero, the
integral would be \(O(C_0^m+(m-3)!/\pi^{m-2}+
(m+2)!/(2\pi)^{m+3})\), contradicting
\eqref{eq:factorial-jump}. This proves the strict sign.
\subsection{Moving the comparison away from the pole}

In the following estimates real parts of \(z\) and the disk for
\(p_0\) may be enlarged by any fixed amount. Put
\[
 T=\ii L(E),\qquad Y_*=\frac1{4\sigma},\qquad
 \zeta=z-T/\sigma,\qquad \rho=Y_*-\im z,\qquad
 q_E=\exp(-\ii\pi\zeta).
\]
Then \(q_E=\exp(-\pi Y_*+p_0/2-\ii Q)(1+O(\sigma))\).
We show, for sufficiently small fixed \(\ell>0\), \(B=\ell/\sigma\)
and any \(\rho_0\to\infty\), that on \(\rho_0\le\rho\le B/2\)
\begin{equation}\label{eq:primary-transverse}
 \begin{split}
 \Delta&=\Phi^u-\Phi^s=
      (O(\rho^3\ee^{-\pi\rho}),O(\rho^2\ee^{-\pi\rho})),\\
 \det(\Phi^s_z,\Delta)&=(10\ii\alpha+o(1))q_E .
 \end{split}
\end{equation}
The use of the true tangent in the second line prevents small
errors in the tangent direction from changing the leading term.

\paragraph{The lower boundary.}
On \(\sigma|\im z|\le L_*-\ell/4\) the two pairs in scaled
coordinates differ by \(O_\ell(\sigma^2)\) by \eqref{eq:cut}
and reflection of the oscillator at its maximum. Invert in
\((\sigma z,E)\) using the unit determinant and uniform derivative
bounds in regular neighborhoods. The resulting match changes
\(Q,p_0\) by \(O_\ell(\sigma)\). It is unique on overlapping
enlarged cells by separate injectivity. The common advance gives
periodicity of its displacement, and reflection gives the inverse
identity. At \(z=0\) the two points coincide by definition of the
crest. Thus the constant coefficient of the displacement is minus
the sum of the others. Contour shift bounds coefficient \(k\ne0\)
by \(C_\ell\sigma\exp(-|k|\pi(L_*-\ell/4)/\sigma)\).
On \(B-1\le\rho\le B\) the displacement is therefore
\(O_\ell(\sigma\ee^{-3\pi B/4})\).

\paragraph{Horizontal continuation.}
Compare \(D^{-1}\Phi^j\) with
\(S_\sigma(x_E,x_E')(\sigma z)\) starting at a small fixed
horizontal distance from \(T\), from the left for \(u\) and
from the right for \(s\). Initial errors are \(O(\sigma^3)\)
and \(O(\sigma^4)\) by the crest shift. With
\(b=|\re\zeta|\) use the norm
\(\max(b^3|u_1|,b^4|v_1|/2)\). Down to large fixed \(b\),
the defect in this norm per two dates is \(O(1/b)\) by
\eqref{eq:raw-jet} with scale \(1/b\). The scaled position has
modulus at most \(2+o(1)\) as the starting distance decreases
and the stopping value of \(b\) increases. The row costs can
therefore be bounded by
\[
 (1-2/b)^3(1+4/b+O(b^{-2})),\qquad
 (1-2/b)^4(1+13/(2b)+O(b^{-2})).
\]
Both are at most \(1-1/b\). Take an error ball large enough for
the initial bound and defect, then increase the stopping value
to accommodate that ball. If \(|\im\zeta|\) is large, freeze
the weight when \(b\) reaches \(|\im\zeta|+O(1)\). Another
\(O(b)\) steps at cost \(1+O(1/b)\) reach across the central
half of the resulting interval.

There are two consequences. First, on fixed compact sets in
\(\zeta\) the two raw pairs converge to \(S^u,S^s\). In fact
the horizontal bounds give normal families on the respective
half-planes. A limit solves the two-step equation and satisfies
\eqref{eq:pole-normalization} on the corresponding real tail.
Uniqueness and finitely many polynomial advances give convergence
on each compact set. Second, for large fixed \(R\le\rho\le 2B\)
the comparison errors and their \(j\)-th \(z\)-derivatives are
\(O(\rho^{-3-j}),O(\rho^{-4-j})\), by Cauchy on disks of radius
a small multiple of \(\rho\). With \(\Phi^s=(X,Z)\) this gives
\begin{equation}\label{eq:primary-bounds}
 \begin{gathered}
 \Delta=(O(\rho^{-3}),O(\rho^{-4})),\quad
 |X_z|\asymp\rho^{-2},\qquad |X_{zz}|+|X_{zp_0}|=O(\rho^{-3}),\\
 |Z_z|=O(\rho^{-3}),\qquad |Z_{zz}|=O(\rho^{-4}),\qquad
 \frac{X_{p_0}}{X_z}=-\ii\lambda L'(E)
                       +O(\rho^{-1}+(\sigma\rho)^3).
 \end{gathered}
\end{equation}
For the ratio apply \(\partial_{p_0}+\ii\lambda L'(E)\partial_z\)
at fixed \(\sigma z-T\). The principal part drops out and the
first component of the regular remainder contributes
\(O(\sigma^3\rho)\). The change \(D\) preserves this derivative
ratio.

\paragraph{A rectangle estimate.}
Set \(w=\Phi^s_z,\ A=\Delta_1/w_1,\ B_1=\det(w,\Delta)\).
In both directions the two-date differences satisfy
\begin{equation}\label{eq:transverse-pair}
 \begin{aligned}
 |\delta A|&\le C(\rho^{-3}|A|+\rho^4|B_1|),\\
 |\delta B_1|&\le C(\rho^{-7}|A|+\rho^{-3}|B_1|).
 \end{aligned}
\end{equation}
Indeed \(w\) advances by the derivative, \(\Delta\) by the
same matrix plus \(O(|\Delta|^2)\), and the linear determinant
is unchanged. Use \(\Delta=Aw+(0,B_1/w_1)\) and
\eqref{eq:primary-bounds} in the remainder. On the layer
\(R\le\rho\le R+1\), convergence at fixed height and
\eqref{eq:signed-jump} give
\[
 |A|\le C\rho^5\ee^{-\pi\rho},\qquad
 B_1=(10\ii\alpha+O(1/R)+o_R(1))q_E ,
\]
where \(o_R(1)\to0\) for fixed \(R\) as \(\sigma\to0\).
On \(B-1\le\rho\le B\) the regular match bounds both by
\(\ee^{-2\pi B/3}\), absorbing polynomial factors.

Use \(L_1(u)=\ee^{-\pi u}+\ee^{-2\pi B/3}\) and let \(M_A,M_B\)
be the suprema of \(|A|/(\rho^5L_1(\rho)),|B_1|/L_1(\rho)\)
on one period \(0\le\re z\le2\) between those boundaries.
Integrate against
\[
 \mathcal K(v-z)=
       \frac{\exp(\ii\pi(v-z))}{2(\exp(\ii\pi(v-z))-1)}
\]
on a rectangle of width two, between depths \(R,B\), choosing
the left edge at \(-1/2\) or \(1/2\) so the observation point
has horizontal margin at least \(1/2\). The pole at \(z\)
has residue \(1/(2\pi\ii)\). At depth \(u\) the kernel away from
its poles costs \(O(\exp(-\pi\max(\rho-u,0)))\). The horizontal
terms contribute bounded amounts in the two norms, using the
separate layer estimates within unit distance of an end.
Pairing vertical sides by periodicity gives by
\eqref{eq:transverse-pair} the bounds before multiplication by the kernel
\[
    C L_1(u)\big(u^2M_A+u^4M_B,\ u^{-2}M_A+u^{-3}M_B\big).
\]
At either choice of the left edge, one of the two vertical
sides is inside the defining cell of the norms. Take the
difference in the direction starting on this side.
For \(u\le\rho\) the product of the kernel bound and \(L_1(u)\)
is \(O(L_1(\rho))\). For \(u\ge\rho\) integrate the negative powers
directly. For the positive powers \(j=2,4\) use
\[
 \int_\rho^B u^j L_1(u)\,\dd u
 \le C\big(\rho^j\ee^{-\pi\rho}+B^{j+1}\ee^{-2\pi B/3}\big)
 \le C'\rho^{j+1} L_1(\rho).
\]
In the last bound either \(B\le2\rho\) or the second
exponential gains a factor \(\ee^{-\pi B/6}\) over
\(\ee^{-\pi\rho}\). The resulting inequalities are
\[
 M_A\le C+CR^{-2}M_A+CM_B,\qquad
 M_B\le C+CR^{-1}M_A+CR^{-2}M_B .
\]
These bound both norms for large \(R\). In the second row the
top integral of \(\mathcal K q_E\) reproduces \(q_E\) exactly
by a geometric series. Hence the error in \(B_1\) is bounded by
\((O(1/R)+o_R(1))\ee^{-\pi\rho}+C\ee^{-2\pi B/3}\).
Letting \(\sigma\to0\) and then \(R\to\infty\) proves
\eqref{eq:primary-transverse}, also on any fixed enlargement
by finitely many shifts.

\subsection{Inverting a finite change of action}

To finish Lemma~\ref{lem:primary}, take
\[
 \rho_0=Y_*-\pi^{-1}\log(r_0/\kappa)
   =\pi^{-1}\big(5\log(1/\sigma)+\log(20\pi d\alpha/r_0)\big).
\]
Then \(\rho_0\to\infty\), \(\sigma\rho_0\to0\).
The action displacement on this edge can be of order one.
For each bounded increment \(\xi\), first solve
\(X(z_\xi,p_0+\xi)=\Phi^u_1(z,p_0)\). Dividing the residual
by \(X_z(z,p_0)\) gives a contraction correction by
\eqref{eq:primary-bounds} and \eqref{eq:primary-transverse},
since the derivative ratio on bounded displacements is
\(1+O(1/\rho)\). Thus
\[
 |z_\xi-z|=O(\rho^5\ee^{-\pi\rho}+|\xi|),\qquad
 X_z(\Phi^u_2-Z(z_0,p_0))=B_1+O(\rho^{-6}|z_0-z|^2).
\]
The derivative of the second component at fixed first component
is exactly \(\lambda\sigma^5/X_z\). Consequently the remaining
equation is
\[
 \int_0^\xi\frac{X_z(z,p_0)}{X_z(z_v,p_0+v)}\,\dd v
       =\frac{(10\ii\alpha+o(1))q_E}{\lambda\sigma^5}.
\]
The right side is bounded on the whole interval of depths in use.
Choose the increment disk larger than twice this bound plus one.
The integrand is \(1+O(1/\rho)\), giving a unique solution
there by contraction. Both inversions vary holomorphically.
The separate injectivity already proved gives uniqueness
of the match among bounded increments. The argument works with fixed
enlargements of the real phase interval and of the action
disk, since the estimates hold on each such enlargement.
On the upper edge,
\[
 \xi=(\ii/2+o(1))\kappa\ee^{p_0/2-\ii Q},\qquad
 \pi(z_\xi-z)=-\ii\xi/2+o(1)
\]
by integrating the ratio in \eqref{eq:primary-bounds}.
On \(B/3\le\rho\le B/2\) the new and old matches agree by
injectivity. The same uniqueness on overlapping cells
gives the lift by translation through \(2\pi\).
Conjugation gives the lower edge. Subtract the
displayed principal term in \eqref{eq:primary-est} from the
displacement and estimate nonconstant Fourier coefficients on
edges one unit farther out. The remainder there is \(o(1)\).
The value at zero fixes the constant term. Summing on the
smaller band gives the stated weighted little-oh, and taking
fixed enlargements gives derivatives and compositions.
Reflection yields the inverse formula.
This completes the proof of Lemma~\ref{lem:primary}.

\guide{The two sign proofs are
\lean{RobustPositiveEntropy.Inner.positive_jump} and
\lean{RobustPositiveEntropy.Restoring.positive_jump}.
The common section construction ends at
\lean{RobustPositiveEntropy.primary_sections_for}.
The second polynomial uses the four-series argument in
\file{HenonProof/Restoring/Factorial.lean}.}
\subsection{The scalar equation for the second passage}

We give a common estimate for two linear difference equations.
On a strip
\[
 -1/4<\re z<5/4,\qquad L<\rho=Y-\im z<L_2
\]
allow \(L_2=\infty\) and take \(L\) large. For \(\nu=(-1,2)\)
write \(m_j=\rho^{\nu_j}\) and \(D_\rho=\operatorname{diag}(1,\rho)\).
Let \(A\) be a holomorphic matrix on the overlap
\(|\re z|<1/4\). Suppose a holomorphic matrix \(B\) on
the strip has \(|\det B|\asymp1\),
\(|D_\rho B_j|\le C m_j\) for its two columns and
\[
 |D_\rho(A(z)B(z)-B(z+1))_j|\le C m_j\rho^{-1-d},
             \qquad |\re z|<1/4
\]
for \(d=1\) or \(2\). Then an invertible holomorphic matrix \(B_*\)
exists on the strip with
\begin{equation}\label{eq:frame-correction}
 B_*(z+1)=A(z)B_*(z),\qquad
 |D_\rho(B_*-B)_j|\le C' m_j\rho^{-d}.
\end{equation}
Here and below the shift identity is used on overlaps.

In fact the right inverse for the unit difference takes an input
bounded by \(\rho^{a-1}\) on \(|\re z|<1/4\) to an output bounded
by \(C_a\rho^a\) for any real \(a\ne0\). Use the same cutoff as for
\eqref{eq:cut}, centered at \(1/2\) so that the difference is
taken between \(z\) and \(z+1\), with integral kernel
\(\cot(\pi(z-w))+\ii\sgn a\). It decays exponentially for depths
greater than \(\rho+1\) if \(a>0\), for depths less than \(\rho-1\)
if \(a<0\). On the opposite side integration of the power costs
at most \(\rho^a/|a|\). This proves the bound independently of the
two ends. The poles within unit distance cost
\(O(\rho^{a-1})\) by local integrability. On the decaying
side at depth \(u\), the ratio \((u/\rho)^{a-1}\) grows at
most polynomially in \(|u-\rho|\) since \(u,\rho\ge1\).

The scaled matrix \(D_\rho B\operatorname{diag}(m_j^{-1})\)
has bounded inverse since \(m_1m_2=\rho\). Thus
\(E=B(z+1)^{-1}A(z)B(z)-1\) has entries
\(O((m_j/m_i)\rho^{-1-d})\). For \(B_*=B(1+N_0)\) solve
\[
             N_0(z+1)-N_0(z)=E(z)(1+N_0(z))
\]
by the right inverse with \(a=\nu_j-\nu_i-d\ne0\).
In the supremum norm with entry weights \(\rho^d m_i/m_j\)
the free term is bounded and the linear term costs \(O(L^{-d})\).
Conjugating \(1+N_0\) by \(\operatorname{diag}(m_i)\)
gives \(1+O(L^{-d})\), proving invertibility.
This proves \eqref{eq:frame-correction}. Any vector advancing by
\(A\) now has one-periodic coordinates in \(B_*\).

\begin{lemma}[Scalar jump]\label{lem:scalar}
There is a unique entire solution
\[
 S(z+1)+S(z-1)-2S(z)=\tfrac12\ee^{S(z)},\qquad
 S(x)=-2\log(x/2)+O(x^{-2})\quad(x\to+\infty).
\]
For a constant \(\beta>0\), uniformly on bounded vertical strips
towards \(-\ii\infty\),
\begin{equation}\label{eq:scalar-jump}
 \ee^{2\pi\ii z}\big(S(-z)-S(z)+2\pi\ii\big)
                    =-\ii\beta z^2+O(1).
\end{equation}
\end{lemma}

\begin{proof}
Write \(\Delta^2\) for the centered difference in the lemma.
Use \(t=\ii z\) and seek a series
\(S(z)=-2\log(z/2)+V(t)\), \(V=\sum_{m\ge2}a_m t^{-m}\).
On these series \(\Delta^2=-4\sin^2(\partial/2)\) and
\(\partial^2(-2\log(z/2))=2/t^2\), so the series equation is
\[
 2/t^2+V''=2L_0^2(t^{-2}\ee^V),\qquad
 [X^{2j}]\left(\frac{X}{2\sin(X/2)}\right)^2
      =\frac{2(2j-1)}{(2\pi)^{2j}}\sum_{k\ge1}k^{-2j}
          \quad(j\ge1).
\]
The coefficient identity follows by subtracting
\(\sum_{k\in\Z}(X-2\pi k)^{-2}\) from \(1/(4\sin^2(X/2))\).
The periodic difference is entire and tends to zero at both ends.
At order \(m+2\) the divisor is \(m(m+1)-2\). The odd coefficients
vanish. For even \(m\), all contributions after collecting the
linear term are nonnegative. In particular the term obtained by
differentiating \(t^{-2}\) alone gives
\[
  (m(m+1)-2)a_m\ge4(m-1)(m+1)!/(2\pi)^m .
\]

For existence, truncate just before order \(N\) to get \(P_N\).
On \(b=\re z+|\im z|>R\) the residual
\(r=\ee^{P_N}/2-\Delta^2P_N\) is \(O_N(b^{-N-2})\)
by the power series of the shifted logarithms.
The operator \(\mathcal Lg(z)=\sum_{k\ge1} k g(z+k)\) inverts
\(\Delta^2\) on overlaps, and in norms with weights \(b^j\)
\[
 \|\mathcal Lg\|_N\le
 \left(\frac1{N(N+1)}+\frac1{R(N+1)}\right)\|g\|_{N+2}.
\]
Integrate \((s+1)(b+s)^{-N-2}\) to obtain the estimate.
For large \(N\), then large \(R\), solve
\(v=\mathcal L(r+\ee^{P_N}(\ee^v-1)/2)\)
by contraction on a ball of radius \(2\|\mathcal Lr\|_N+1\),
using \(|\ee^{P_N+v}/2|\le5b^{-2}\).
The solution \(P_N+v\) extends to the entire plane by the backward
recursion. For two solutions on the positive real tail the difference
\(d\) satisfies \(|\Delta^2d|\le3x^{-2}|d|\) and
\(d=\mathcal L\Delta^2 d\) by telescoping, since \(d=O(x^{-2})\).
The same norm estimate at \(N=2\) proves uniqueness there. It also
identifies the solutions from all sufficiently long truncations,
and gives reality by conjugation.

Let \(J(z)=S(-z)-S(z)+2\pi\ii\). On the lower overlap of the
two expansion sectors the logarithms cancel and \(J\) is smaller
than every inverse power. We have
\[
 \Delta^2 J=V_1J,\qquad V_1=\tfrac12\int_0^1\ee^{S+sJ}\,\dd s
                                  =2/z^2+O(|z|^{-4}).
\]
Apply \eqref{eq:frame-correction} with \(Y=0,\ d=2,\ L_2=\infty\),
\(A=\left(\begin{smallmatrix}1+V_1&1\\V_1&1\end{smallmatrix}\right)\)
and columns \((f(z),f(z)-f(z-1))\) for \(f=z^{-1},z^2\).
The determinant is \(3+O(\rho^{-1})\) and each unscaled defect
is \(O(m_j\rho^{-4})\) by symmetric differencing.
The periodic coordinates of \((J(z),J(z)-J(z-1))\) tend to zero.
With \(w=\ee^{-2\pi\ii z}\) they equal \(w(\lambda_0,\theta)+O(w^2)\).
Thus \(J/w=\theta z^2+O(1)\), and if \(\theta=0\) then
\(J=O(|w|/\rho+|w|^2\rho^2)\). Finitely many advances give
the same estimates on any fixed bounded interval of real parts.

Use the semicircle argument of \eqref{eq:factorial-jump}, now with
\(S(-\ii t)+2\log(-\ii t/2)\) above and
\(S(\ii t)+2\log(\ii t/2)\) below. A small circle at zero contributes
\(O(r^m|\log r|)\) for radius \(r\). For even \(m\) one obtains
\[
 a_m=\frac1{\pi\ii}\int_0^\infty t^{m-1}J(-\ii t)\,\dd t,\qquad
 \lim_{m\to\infty,\ 2\mid m}\frac{(2\pi)^{m+2}a_m}{(m+1)!}
                                  =-\frac{\theta}{\pi\ii}.
\]
If \(\theta=0\), the sharper estimate gives
\(O(C^m+(m-2)!/(2\pi)^{m-1}+(m+1)!/(4\pi)^{m+2})\)
for \(a_m\), contradicting the coefficient lower bound.
The positive moments force \(\theta=-\ii\beta\), \(\beta>0\).
\end{proof}

\subsection{The displacement of the secondary pole}

For the map \(R_0\) of \eqref{eq:primary-advance} put
\[
 a^2=\partial_Q W_2(0,0),\quad a>0,\qquad
 h=2\operatorname{arsinh}(a/2).
\]
At zero \(DW\) is the lower shear with entry \(a^2\).
The trace of \(DR_0\) is \(2+a^2\), giving multipliers
\(\ee^{\pm h}\) and \(h^2\sim\kappa\). We use the \emph{exact}
\(h\) below. By \eqref{eq:flip-crest} and
\(L'/L=-1/(4E),\ L''/L=5/(16E^2)\), the constants are
\begin{equation}\label{eq:pole-drift}
 \mu=\tfrac12,\qquad
 \Gamma=\lim\gamma_0\log(1/h)=-\tfrac58,\qquad
 \Lambda=\mu+4\Gamma/3=-\tfrac13 .
\end{equation}

\begin{lemma}[Secondary comparison]\label{lem:secondary}
The unstable and stable arcs \(X^u,X^s\) from the saddles at
\(0,2\pi\), in \((q,p_0)\), admit time parametrizations advancing
by \(h\) and meeting at angle \(\pi\) at time zero. We use each
arc from its saddle to a fixed small time interval about the
crossing, with increasing angle. They satisfy
\begin{equation}\label{eq:secondary-limit}
 \ee^{\pi^2/h}\!
 \begin{pmatrix}h^2&0\\0&h\end{pmatrix}
 (X^u(hx)-X^s(hx))
 \ \longrightarrow\
 \beta\ee^{2\pi\Lambda}
 \begin{pmatrix}(3\pi/2)(\cos(2\pi x)-1)\\6\sin(2\pi x)\end{pmatrix}
\end{equation}
in \(C^1[0,1]\). In particular
\(h^2\ee^{\pi^2/h}\det((X^s)'(0),(X^u)'(0))
\to24\pi\beta\ee^{-2\pi/3}\).
\end{lemma}
\begin{proof}
For this proof abbreviate \(p_0=p\) and \(U=h^2\ee^{|\im q|}\).
The first sine coefficient of \(W_2(Q,p)-p\), divided by \(h^2\),
is a function \(B(p)\to\ee^{\mu p}\). When \(h^2\ee^{|\im Q|}\)
is sufficiently small,
\[
 W-\id=h^2(B'(p)(\cos Q-1),B(p)\sin Q)
                         +O(h^4\ee^{2|\im Q|}).
\]
Indeed on fixed strips the inverse displacement equals minus the
displacement up to \(O(h^4)\). Reversal gives parity to that order
and the determinant gives zero divergence to the same order.
The first cosine of the first component is therefore determined by
the derivative of the first sine of the second, up to
\(O(h^4)\). Fixation gives the constants. On moving the
contours to \(|\im Q|=\log(1/\kappa)\) the coefficients
of orders \(k\) with \(|k|\ge2\) are \(O(\kappa^{|k|})\)
by \eqref{eq:primary-est}. Summing the geometric tail gives
the displayed error, also on smaller action disks after
differentiation. In particular \(B(0)=1+O(h^2)\)
using \(a^2=h^2+O(h^4)\). Put \(b=B'(0)\to\mu\).
For small \(p,U\) the two half twists give
\begin{equation}\label{eq:secondary-step}
 \begin{aligned}
 q_+&=q+p+\gamma_0 p^2+h^2(b(\cos q-1)+\tfrac12\sin q)
                  +O(|p|^3+U|p|+U^2),\\
 p_+&=p+h^2\sin q+h^2p(b\sin q+\tfrac12\cos q)
                  +O(U|p|^2+U^2).
 \end{aligned}
\end{equation}
Contour and Cauchy estimates give the corresponding derivative
bounds, in particular
\(\partial_q p_+=h^2\cos q+O(U|p|+U^2)\).

\paragraph{Real centering and continuation.}
Write
\[
 \begin{gathered} u=4\arctan\ee^t,\quad v=u'=2\operatorname{sech}t,\quad
 c=2\gamma_0/3,\\
 A=c(u-\pi)v,\quad D=c(u-\pi)v'+(b/2-\gamma_0/3)v^2 .\end{gathered}
\]
Then \(A'=D+\gamma_0v^2+b(\cos u-1)\) and
\(D'=A\cos u+bv\sin u\).
In \((q,p/h)\) the curve \((u+hA,v+hD)\) has step error \(O(h^3)\)
on regular compact sets.

Here is a construction of the actual parametrization.
In the eigenbasis \((1,\pm c_h)\),
\(c_h=a^2/(h\sinh h)=1+O(h^2)\), the map in these coordinates is
\(\operatorname{diag}(\ee^h,\ee^{-h})+hN_h\), the first term
acting linearly, with \(N_h\) uniformly bounded and of order two.
Prescribe the unstable series in \(w=\ee^t\) with linear
coefficient \((4(1-hc\pi),0)\) in this basis. In degrees \(j\ge2\)
multiplication of the coefficients of the composed \(N_h\) by
\(h/(\ee^{jh}-\ee^{\pm h})\) has norm at most one.
In the absolute coefficient norm with weights \(\epsilon^j\)
the update contracts the ball of radius \(10\epsilon\) for small
fixed \(\epsilon\), since the derivative majorant is \(O(\epsilon)\).
Changing the approximate curve's linear coefficient to the
prescribed one costs \(O(h^2)w\) and preserves an \(O(h^3)\)
residual. Indeed the linear map and the argument shift are
both \(O(h)\) from the identity. The residual estimate holds
on a larger \(w\)-disk by the same Taylor expansion, including
\(w=0\) by analyticity. Thus it holds in the coefficient norm
by Cauchy's estimate. The update error is \(O(h^2)\) after
division by the denominators. Contraction gives the approximation with \(O(h^2)\)
error, continued by \(O(1/h)\) horizontal steps with cost \(1+O(h)\).
This proves
\[
            (q^u,p^u/h)=(u+hA,v+hD)+O(h^2)
\]
on compact subsets of \(|\im t|<\pi/2\) and on the left side of
\(T=\ii\pi/2\) a little beyond that height. On the tail and on the
remaining compact real arc the angle derivative is positive.
Since \(A(0)=0\), translating time by \(O(h^2)\) centers the
crossing at zero. Reflection
\(X^s(t)=(2\pi-q^u(-t),p^u(-t))\) gives the other arc with the
same approximation.

\paragraph{The inner limit.}
Near \(T\), with \(s=t-T\), one has
\[
 u=-2\ii\log(-\tanh(s/2)),\qquad v=-2\ii/s+O(s),\qquad
                       \cos u=2/s^2+O(1).
\]
The logarithm is real to the left and has imaginary part \(\pi\)
to the right, continued from below. We claim
\begin{equation}\label{eq:secondary-bound}
 X^j=(u+hA,hv+h^2D)+(O(\rho^{-2}),O(\rho^{-3})),\qquad
                   |p^j|=O(1/\rho),\quad U=O(1/\rho^2)
\end{equation}
on both approaches with \(\rho=|\re t|/h\) large, and across
\(|\re t|\le-\im s/2\) with \(\rho=-\im s/h\) large.
For the first estimate start at small fixed \(|\re t|\) with
\(|\im s|\) small. The product \(\gamma_0(u-\pi)\) stays bounded
for \(|s|\ge h\), by \eqref{eq:pole-drift}.
Derivatives of order \(j\le3\) of \(v,A\) are \(O(|s|^{-1-j})\)
and of \(D\) are \(O(|s|^{-2-j})\).
Taylor expansion of \eqref{eq:secondary-step}, using the two
differential identities above, gives residuals
\(O(\rho^{-3}),O(\rho^{-4})\).
In a tube of sufficiently small fixed angle radius and action
radius \(1/\rho\), the absolute derivative is bounded by
\[
 \begin{pmatrix}1+C/\rho^2&1+C/\rho\\
             (5/2)/\rho^2&1+C/\rho^2\end{pmatrix}.
\]
Here the factor \(5/2\) is available because the leading bound
on \(h^2|\cos u|\) is \((2+o(1))/\rho^2\) as the starting distance
shrinks. An error allowance \(D_0(\rho^{-2},\rho^{-3})\) increases
at the next inward point by at least
\(D_0(2\rho^{-3},3\rho^{-4})\).
The factors \(1,5/2\) in the two cross terms leave room for the
residuals for large \(D_0\), then large lower cutoff for \(\rho\).
For the second assertion freeze \(\rho\) and sum the costs
\(1+O(1/\rho)\) in \(|\delta q|+\rho|\delta p|\) over \(O(\rho)\)
steps. The reflected inverse gives identical bounds from the right.

Set \(t=T+h\zeta\) and make the change
\[
 \varphi=-\ii(q+H(p)/2)+\mu p+2\log h,\qquad \Pi=-\ii p .
\]
By \eqref{eq:secondary-bound} these functions are locally bounded
on the respective outer half-planes \(\pm\re\zeta>R\) and the
common sector \(-\im\zeta>R,\ |\re\zeta|<-\im\zeta/2\).
For \(R\) large the primary band has a strict margin on every
compact subset. The limiting displacement of \(W\) is
\((\mu/2,\ii/2)\ee^\varphi\). This leaves \(-\ii Q+\mu p\)
unchanged, so every subsequential limit satisfies
\[
        \Pi_+=\Pi+\ee^\varphi/2,\qquad
        \varphi_+=\varphi+\Pi_+ .
\]
This limiting map and its inverse are entire. They extend the
limit from each half-plane to the whole plane and agree on the
sector with the original local limit.

For fixed \(\zeta\) on either horizontal tail take \(h\to0\).
We can keep \(\im\zeta\) anywhere in a fixed bounded interval.
There \(hv\to-2\ii/\zeta\) and \(c(u-\pi)\to4\ii\Gamma/3\).
The first coordinate, beyond its logarithmic part, has term
\[
 -\ii h v\big(c(u-\pi)+1/2+\ii\mu\big)
        \longrightarrow -2\tau/\zeta,\qquad \tau=1/2+\ii\Lambda ,
\]
with error \(O(|\re\zeta|^{-2})\) in the limit.
The term \(1/2\) comes from the input half twist.
By Lemma~\ref{lem:scalar} the two limits are therefore
\begin{equation}\label{eq:matched-scalar}
       S(-\zeta-\tau),\qquad S(\zeta+\tau)-2\pi\ii ,
\end{equation}
with their backward differences in the second coordinate.
Indeed write \(f^u,f^s\) for the first coordinates of the
two limiting solutions. At \(x\to+\infty\) both
\(f^u(-x-\tau)\) and \(f^s(x-\tau)+2\pi\ii\) have expansion
\(-2\log(x/2)+O(x^{-2})\). The shift cancels the inverse first
power on each tail, and the constant sheet on the right is
fixed by the branch of the logarithm. Both functions solve
the scalar equation. Uniqueness gives convergence without
subsequence extraction.

\paragraph{Transport to real time.}
Write \(z=t/h,\ Y=\pi/(2h),\ \rho=Y-\im z\). Between depths
\(L\) and \(Y+2\) in the strip used in \eqref{eq:frame-correction}
the difference \(\mathcal D=X^u(hz)-X^s(hz)\) advances by the
segment average \(\mathcal A\) of \(DR_0\).
Equations \eqref{eq:secondary-step} and \eqref{eq:secondary-bound}
give
\[
 \mathcal A=
 \begin{pmatrix}
 1+O(\rho^{-2})&1+O(\rho^{-1})\\
 h^2\cos u+O(\rho^{-3})&1+O(\rho^{-2})
 \end{pmatrix}.
\]
Use
\[
        g(t)=-6\ii v(t)\int_T^t v(\xi)^{-2}\,\dd\xi,\qquad
        B=\begin{pmatrix} hv&h^{-2}g\\h^2v'&h^{-1}g'\end{pmatrix}.
\]
The Wronskian is \(-6\ii\), \(g''=(\cos u)g\), and
\(g(t)=s^2+O(s^4)\). The first entries \(f_j\) satisfy
\(f_j''=h^2\cos u\, f_j\) in \(z\), with derivatives of order
\(k\le3\) bounded by \(C m_j\rho^{-k}\).
In the first row of the frame defect the term \(f_j'\)
cancels the displacement of \(f_j\) to first order. In
the second row \(h^2\cos u\,f_j\) cancels \(f_j''\).
The residuals are \(O(m_j\rho^{-2})\) and
\(O(m_j\rho^{-3})\), respectively. Thus
\eqref{eq:frame-correction} applies with \(d=1\)
and \(P_*=B_*^{-1}\mathcal D\) is periodic.

On \(\rho=L+1\), put \(\zeta=z-\ii Y\). By
\eqref{eq:matched-scalar}, as \(h\to0\) the difference approaches
\[
 \begin{pmatrix}\ii&\mu-\ii/2\\0&\ii\end{pmatrix}
 \begin{pmatrix}J(\zeta+\tau)\\J(\zeta+\tau)-J(\zeta+\tau-1)\end{pmatrix},
 \qquad J(w)=S(-w)-S(w)+2\pi\ii .
\]
After multiplication by \(\ee^{2\pi\ii\zeta}\), the limit equals
\(C_*(\zeta^2,2\zeta)+(O(L),O(1))\),
where \(C_*=\beta\ee^{-2\pi\ii\tau}=-\beta\ee^{2\pi\Lambda}\).
The leading vector is the limit of the second column of \(B\).
The correction to that column has the same size as the error.
The second inverse row has bounds \(O(L^{-2})(1,L)\).
Moving the Fourier contours gives for \(m\ge1\)
\[
 |\widehat P_*(-m)|\le C_L\ee^{-2\pi m(Y-L-1)},\qquad
 \ee^{2\pi Y}\widehat P_{*,2}(-1)=C_*+O(1/L)+o_L(1).
\]

The frame can be complex on the real boundary. To recover the
positive frequencies put
\[
 C_0=\begin{pmatrix}2&-3\pi/4\\0&-3\ii\end{pmatrix},\quad
 Z=C_0\operatorname{diag}(h^3,1)P_*,\qquad
 M=\operatorname{diag}(1,h^{-1}) B_*
                   \operatorname{diag}(h^{-1},h^2)C_0^{-1}.
\]
Here \(C_0\) is the matrix of \(v,g\) and their derivatives at
zero, since \(\int_T^0 v^{-2}=-\ii\pi/16\).
On a fixed complex neighborhood of \([0,1]\), \(M=1+O(h)\),
also with two derivatives on the interval. The vector \(Z\) is
periodic, \(Z(0)=0\), and \(MZ=\operatorname{diag}(h^2,h)\mathcal D\)
is real on \([0,1]\). Denote the positive and negative
frequency projections of \(Z\) by \(Z_+,Z_-\).
In the periodic Sobolev norm \(H^2\) we have
\[
 \|Z_+-\overline{Z_-}\|_{H^2}
     \le 2\|\im Z\|_{H^2}\le Ch\|Z\|_{H^2},
\]
by projecting onto positive modes and using
\(\im Z=\im((1-M)Z)\) on the interval. Here only
\(\im Z\) needs to be periodic in estimating the product.
Its \(H^2\) norm is controlled by the interval \(L^2\)
norms of its first two derivatives and its values.
Evaluation at zero bounds the constant by the two
nonconstant parts, since \(H^2\) controls \(C^1\) by
Cauchy--Schwarz on Fourier coefficients. Absorbing gives
\(\|Z\|_{H^2}\le C\|Z_-\|_{H^2}\).
The negative modes below \(-1\) cost \(O_L(\ee^{-4\pi Y})\)
in this norm. Therefore
\[
 \ee^{2\pi Y}MZ(x)=
 2\re\left((\ee^{-2\pi\ii x}-1)C_*
             \begin{pmatrix}-3\pi/4\\-3\ii\end{pmatrix}\right)
                  +O(1/L)+o_L(1)
\]
in \(C^1\). Taking \(h\to0\) and then \(L\to\infty\)
gives \eqref{eq:secondary-limit}. The angle derivatives at the
crossing coincide and tend to two in slow time. Differentiating
the second row and using this fact gives the ordered determinant.
\end{proof}

\guide{The scalar normalization is \lean{Scalar.canonical_exists}
in \file{OpenDenseSquare/LogEquation.lean}, in the namespace
\lean{RobustPositiveEntropy.Return}. The limit at the displaced
pole is used in \lean{RobustPositiveEntropy.secondary_matching}.
See also \lean{RobustPositiveEntropy.Return.secondary_C1}.
The sign follows from the half twist in \eqref{eq:matched-scalar}
and the order of the columns at the real crossing.}
\subsection{Local saddle coordinates on a fixed disk}
\label{sub:clock}

In the scaled variables \((q,P)=(q,p_0/h)\),
\(R_0=\id+h(P,\sin q)+O(h^2)\) on fixed complex compacts.
We need a real canonical chart \(\Psi\) on a bidisk of fixed
positive radius in which reversal exchanges the coordinates
and the step is
\begin{equation}\label{eq:moser-clock}
             (u,v)\mapsto(\ee^{hA(I)}u,\ee^{-hA(I)}v),
           \qquad I=uv,\quad A(0)=1 .
\end{equation}
All changes below converge on slightly smaller bidisks. We include
the argument for a uniform radius as \(h\to0\).

Use determinant-one eigenvector columns interchanged by the reverser,
tending to \((1,1)/\sqrt2,(-1,1)/\sqrt2\).
The nonlinear remainder divided by \(h\) is a bounded analytic
\(N\) vanishing to order two. Group monomials \(u^av^b\) by
\(l=a-b\), and set \(\zeta_1=1,\ \zeta_2=-1\).
For \(Y_1=\id+U_1\) omit group \(\zeta_i\) of component \(i\)
in \(U_1\). With \(Q=N\circ Y_1\), iterate
\[
 A_0=h^{-1}\log(\ee^h+hQ_{1,1}/u),\qquad
 (U_1^{\rm new})_{i,l}=
 \frac{h Q_{i,l}}{\exp(hl A_0)-\exp(h\zeta_i)},\quad l\ne\zeta_i .
\]
Use the sum of absolute coefficients weighted by \(r^{\rm degree}\)
and \(\|U_1\|\le r^{3/2}\), with vanishing first jet.
Majorants at \(2r\) give \(Q=O(r^2)\) with Lipschitz constant
\(O(r)\). Then \(A_0-1=O(r)\) with Lipschitz constant \(O(1)\).
On \(|z-1|\le1/8\) the numbers \(l\re z-\zeta_i\) in the
denominators stay at distance at least \(3/4\) from zero.
The quotients with numerator \(h\) have bounded majorants and
first derivatives on the disk of radius \(1/16\) about one.
Group norms sum, so the update preserves the ball and contracts
with factor \(O(r)\). Fixed finite iterations converge coefficientwise
as \(h\to0\). The uniform contraction gives convergence of the
solution on smaller disks.

Right composition by the proposed normal form multiplies group
\(l\) by \(\exp(hl A_0)\). The remaining defect is thus
\((0,vB(I))\). A leading term \(cI^j\) of \(B\) would contribute
\(\ee^h(j+1)cI^j\) to the determinant difference at degree \(2j\),
whereas that difference is the Jacobian of \(Y_1\) minus its
composition with the normal form, with group zero absent.
Thus \(B=0\). The invariant Jacobian density is then a function
\(b(I)\), again by the group multipliers. Replace \(v\) by
\(v\int_0^1 b(tI)\,\dd t\) to absorb the density, reparametrizing
the product. For the induced reversing involution the product of its
two components is invariant under the normal form.
Every such analytic invariant is a function of the product,
since the multipliers for \(l\ne0\) differ from one at zero.
The induced map on the product is therefore a one-variable
involution tangent to the identity, which is the identity by
its first possible nonlinear term. The two components
of the reversing involution therefore have groups
\(-1,1\), so it is
\((vB_1(I),u/B_1(I))\), \(B_1(0)=1\). The canonical change
\((u/\sqrt{B_1},v\sqrt{B_1})\) gives the desired exchange.
Inverses exist on fixed smaller disks by convergence and the
invertible limiting linear parts.

Use the energy \(E=\int_0^I A(s)\,\dd s\), with inverse
\(I(E)=E+O(E^2)\). Fix \(d_*>0\) so small that the bidisk of
radius \(\ee^{42}d_*\) is interior to the chart. The departure
and arrival times are
\begin{equation}\label{eq:two-clocks}
 t=\frac{\log(u/d_*)}{A(I)},\qquad
 t'=-\frac{\log(v/d_*)}{A(I)},\qquad
 t=t'-\mathcal L(E),\qquad
 \mathcal L(E)=\frac{\log(d_*^2/I(E))}{A(I(E))}.
\end{equation}
Both advance by \(h\), and both wedged with \(\dd E\) give
\(\dd u\wedge\dd v\) after differentiation. The third identity
uses positive real coordinates and then their local analytic
continuations. Translate the arrival chart by \(2\pi\) in angle.

\subsection{The flight and the return to the plane}

Let \(l_*=\log(4\sqrt2/d_*)\) and take an even \(j_f\) with
\(|hj_f-2l_*|\le h\). Starting in departure coordinates at
small \(|\re t|\), \(|\im t|\le1,\ |E|\le2h\), all points
through \(j_f\) steps have, in the scaled variables, the form
\[
        (4\arctan\ee^y,2\operatorname{sech}y)+o(1),
             \qquad y=-l_*+t+jh,\quad 0\le j\le j_f .
\]
In fact the limiting chart conjugates the vector fields by
subtracting the identity from the step and dividing by \(h\).
On the two tails the separatrix has limiting coordinates
\((4\sqrt2\ee^y,0)\) and \((0,4\sqrt2\ee^{-y})\) in the respective
lifts. The constants follow from the linear columns, and the
formulas extend to the stated heights by analyticity. Starting
with this approximation, sum the step errors on a compact tube of
the regular arc, with factors \(1+O(h)\). At arrival
\(v/d_*=\ee^{-t}(1+o(1))\) fixes the branch of the logarithm.

Write the flight as \((T_1(t,E),d(t,E))=(t',E_{\rm arr})\).
It has determinant one. Both \(T_1-t,d-E\) extend periodically
in \(t\) with period \(h\) by commuting one step on the overlaps.
At \(E=0\) the halfway angle crosses \(\pi\) at a time
\(t_0=o(1)\). Reflection gives
\[
 (T_1,d)(t_0,0)=(-t_0,0),\qquad
 (T_1,d)(-T_1(t,E),d(t,E))=(-t,E)
\]
as germs. By Lemma~\ref{lem:secondary},
\begin{equation}\label{eq:signal}
        b_*=\frac h{2\pi}\partial_t d(t_0,0)
          \sim 12\beta\ee^{-2\pi/3} h^{-2}\ee^{-\pi^2/h}>0 .
\end{equation}
To see the normalization, the unstable parametrization of that
lemma has \(v=0\) on its tail by backward convergence. Analyticity
in \(\ee^y\) and \(u(y+h)=\ee^h u(y)\) give \(u(y)=c'\ee^y\),
\(c'>0\). Thus its time differs from the clock by translation.
The stable parametrization is its reflected time reverse.
Transport the two columns, stable first, from the meeting to arrival.
In arrival coordinates they become \((1,0)\) and
\((\partial_t T_1,\partial_t d)\). Scaling momentum by \(1/h\)
divides the determinant by \(h\), which proves \eqref{eq:signal}.

With \(t=t_0+hx,\ E=b_*w\) put
\[
              \Phi=(T_1+t_0)/h,\qquad w'=d/b_*.
\]
On each fixed phase strip and for bounded \(|hw|\),
\begin{equation}\label{eq:flight-sine}
            (\Phi,w')=(x,w+\sin(2\pi x))+o(1).
\end{equation}
For details, shifting the contour to \(|\im t|=31/32\) bounds the
nonconstant coefficients of the two displacements on these
strips by \(O(q_*^{|k|})\), now with \(q_*=\ee^{-6/h}\).
Indeed \(2\pi(31/32)>6\), leaving a margin for each
fixed strip in \(x\).
Cauchy and the determinant give on \(|E|\le h\)
\[
 T_{1,t}=1+O(q_*/h),\quad d_t=O(q_*/h),\quad
 T_{1,E}=O(1/h),\quad d_E=1+O(q_*/h^2).
\]
At zero energy the crossing gives \(T_1=t-2t_0+O(q_*)\)
and \(d=O(q_*)\). In the reversing identity at \(E=0\),
replace \(-T_1\) by \(2t_0-t\) and expand the second argument.
The identity continues across one real period since the arrival
energy is inside the disk. It gives
\(d(2t_0-t,0)+d(t,0)=O(q_*^2/h^2)\). Thus the mean and first
cosine have this bound. The higher modes and their \(x\)-derivatives
sum to \(O(q_*^2)\) on each fixed strip. The first sine coefficient
is \(b_*+O(q_*^2)\) by the crossing derivative. Since
\(q_*^2/(h^2b_*)\to0\), division by \(b_*\) and the energy
derivative bounds give \eqref{eq:flight-sine}.
More explicitly, on \(|hw|\le L\) the errors in the two
coordinates are bounded respectively by
\[
 C_L\left(\frac{q_*}h+\frac{b_*}{h^3}\right),
 \qquad
 C_L\left(\frac{q_*^2}{h^2 b_*}+\frac{q_*}{h^3}\right),
\]
where the constants also depend on the fixed phase strip.

\begin{proof}[Proof of Lemma~\ref{lem:prototype}]
Fix a large \(T\). Choose an integer \(j_0\) by rounding so that
\[
 h j_0-2t_0+\log(b_*/d_*^2)+\log(T/h)=2+O(h).
\]
Then \(h^2j_0\to\pi^2\). Define
\begin{equation}\label{eq:flight-count}
 \begin{aligned}
 M&=N(j_f+j_0)-2,\qquad
 \gamma=j_0+(-2t_0+\log(b_*/d_*^2))/h,\\
 G&=\left(\Phi+j_0+
               (-2t_0-\mathcal L(b_*w'))/h,\ w'\right).
 \end{aligned}
\end{equation}
On the enlarged complex test set the second coordinate has positive
real part. Equations \eqref{eq:two-clocks} and \eqref{eq:flight-sine}
give
\[
 G_1=\Phi+\gamma+h^{-1}\log w'+o(1),\qquad
 h\re G_1=2+\log(h\re w/T)+o(1).
\]
Indeed the delay error divided by \(h\) is bounded by
\(O(|b_*w'|(1+|\log(b_*w')|)/h)\), tending to zero.
These are \eqref{eq:unkick} and the requested height bound since
\(2+\log 2000<10\). The imaginary part of \(G_1\) is bounded on
each fixed test strip as \(\im\log w'=O(h)\).
We spell out the two margins for the imaginary parts. With
\(B'\) from Lemma~\ref{lem:prototype}, take \(T\ge1\) and set
\[
 \begin{gathered}
 \Delta(B)=1+\exp(2\pi B),\qquad H_*=4(B'+\Delta(B'))+4,\\
 \mathcal Q=\{w\in\C:T/(2h)\le\re w\le2100T/h,\ |\im w|\le H_*\}.
 \end{gathered}
\]
On the original test \(|w'-w|\le\Delta(B')\) for small \(h\).
Thus \(w'\in\Int\mathcal Q\) and \(h\re w'>T/2\). Also
\[
 |\im G_1|\le B'+1+2(B'+\Delta(B'))/T<H_*.
\]
These strict margins persist on an open neighborhood of
the test. We use a larger input domain for controlling
the visits. On the \(1/4\)-neighborhood of \(\mathcal Q\)
with \(|\im x|\le H_*+1\), \(|\re x|\le2\), use
\(h\Delta(H_*+1)=o(1)\) and \eqref{eq:flight-sine} on this fixed
phase range. There \(h\re w'>T/3\), \(0<h\re G_1<10\) and
\(h|\im G_1|=o(1)\), since \(2+\log2101<10\).
We do not need this larger domain to map into itself.

Compose the departure chart at \((t_0+hx,b_*w)\) with \(\Psi\),
restore \(p_0=hP\), then apply \(Y\). The resulting map \(X\)
has determinant \(\lambda\sigma^5 h^2b_*/\pi>0\) and is injective
on the real cell by the clocks and the two charts.
Choose \(J=\lceil10/h\rceil+1\). For small \(h\),
\(JN\le M\) and \(N(10/h+10)<M\). The departure formula
\(u=d_*\exp((t_0+hx)A(I)),\ v=I/u\)
is regular over this extended strip, where
\(-1<h\re x<13\). The shift by one represents \(F^N\)
by \eqref{eq:primary-advance} and \eqref{eq:moser-clock}.
In the notation of Lemma~\ref{lem:prototype} take
\(s=1/32\) and \(I_u=(T/(2h)-u,2100T/h+u)\) for
\(0<u\le8s\). The complex strips use \(|\im x|<H_*+u\)
and the open \(u\)-neighborhood of \(\mathcal Q\) for the
ordinate. By the preceding bounds, the test and its image
fit strictly inside the initial and extended strips,
respectively, already at \(u=s\).

The flight uses only bounded scaled variables. At arrival the
product is \(I(b_*w')\), \(v=d_*(1+o(1))\) on the enlarged
initial patch. After \(j_0\) local steps the coordinates are
exactly those of the departure formula at \(G\), in the translated
chart. All intervening local steps and one extra step lie inside
the chart, since \(\re A>0\), \(|u|\) increases to less than
\(\ee^{15}d_*\), and \(|v|\) decreases. Each such step accounts
for \(N\) dates of \(F\), all of size \(O(\sigma)\) by
\eqref{eq:primary-advance}. The translated chart adds \(F^2\).
Thus \(F^{N(j_f+j_0)}X=F^2 X G\). Cancel the two steps with the
polynomial inverse, obtaining the time \(M\) in
\eqref{eq:flight-count}. Equivariance follows from the flight
and the delay formulas.

Finally take \(Z=\Theta X\). For sufficiently large \(n\) every
one of the indicated dates in raw coordinates has both components
of modulus less than \(R/8\), hence the real images under
\(\Theta\) are strictly inside \(\overline B(p,15R/32)\).
This proves both identities in \eqref{eq:seam} and the domain
requirements. The same construction for \(\eta=1/64\) gives
the analogous model for the two-date return. Its section is
\(X\) in raw coordinates, \(\Theta X\) in the reference square
and \(\Theta_4 X\) in the physical plane.
\end{proof}

\guide{The analytic comparisons feed
\lean{RobustPositiveEntropy.models_of_secondary_for}.
At parameter four the polynomial realization is
\lean{RobustPositiveEntropy.Restoring.return_models}.
Only after these analytic comparisons does the real annulus
argument introduce a perturbation.}

\section{Four passages with prescribed sampling}
\label{sec:passage}

The preceding calculation supplies more than is needed to obtain
returns to \(H_3\). In the elliptic and general flip arguments
we have much less information about the secondary splitting.
We now give a criterion that works with a lower bound on its
absolute size. In particular it permits a vanishing first Fourier
coefficient, a flat maximum, and phase translations in the middle
of a physical orbit.

\subsection{What must be observed}

Let \(f\) be an injective analytic plane map of determinant one.
Consider a sequence of local saddles in a fixed open set \(U\),
with log multipliers \(h\to0^+\). We use the following data.

\begin{enumerate}[label=(\roman*)]
\item In coordinates \((x,E)\) the departure and arrival sections
\(X,Y\) have the same constant nonzero Jacobian \(\rho\), possibly
varying along the sequence. They are defined on
\(|hx|<a,\ |E|<r\) for fixed \(a,r>0\), with \(X\) embedded.
All small energy
intervals in (i) and (ii) may be taken fixed, after discarding
finitely many terms. The maps are real on real arguments.
On the departure window $X$ is a $C^{19}$ diffeomorphism onto
its open image. On its window $Y$ is $C^2$.
A unit shift in either section represents \(q\ge1\) dates of \(f\)
on overlaps. All intermediate dates lie in \(U\).
For small positive \(E\) the arrival point \(Y(x,E)\) is the
departure point with coordinates
\[
                \left(x+\frac{c+\log E+R(E)}h,\ E\right).
\]
Here $c$ is bounded above. Fix a small $0<r_0<r$ so that
$d_h(E)=(c+\log E+R(E))/h$ is negative for $0<E<r_0$.
The departure chart continues as a $C^2$ map with the same
determinant on the open corridor
\[
       0<E<r_0,\qquad d_h(E)-a/h<x<a/h .
\]
Whenever $(x,E)$ and $(x+1,E)$ lie in this corridor they
satisfy the same unit-shift identity with all intermediate
dates in $U$.
On \(|z-1|<1/4\), \(R(Ez)\) is holomorphic and
\(O(\sqrt E)\), uniformly for small \(E>0\).
\item A flight of \(n>0\) dates satisfies
\begin{equation}\label{eq:flight-data}
                f^n X=Y G,\qquad G=(G_1,G_2)
\end{equation}
for \(0\le x<1\) and \(|E|\) small, with image inside the
arrival window with horizontal margin \(a/2\). Its intermediate
dates belong to \(U\).
The real holomorphic map \(G\) has determinant one, commutes
with unit translation, and \(G_1(0,0)=0\).
For some fixed \(b,d,M>0\) it satisfies
\[
  |h(G_1-x)|+|G_2|\le M,\qquad |\im x|<b/h,\quad |E|<d .
\]
These data propagate \eqref{eq:flight-data} to all real $x$
with $h(|x|+1)<a/2$ and the same small energies.
Indeed write $x=x_0+j$, $0\le x_0<1$, $j\in\Z$.
The departure and arrival translates stay in their windows
since $h|j|<a/2$. For $j\ge0$ follow the flight from $x_0$
and append $j$ arrival shifts, deleting the initial $jq$ dates.
For $j<0$ prepend $-j$ departure shifts to the flight from $x_0$
and cancel the final $-jq$ dates using injectivity and the
arrival shifts. In both cases the remaining orbit lies in $U$.
\item For some fixed \(C>0\) the observed splitting satisfies
\begin{equation}\label{eq:flight-lower}
               B=\max_{0\le x\le1}|G_2(x,0)|\ge\ee^{-C/h}.
\end{equation}
\end{enumerate}

The form of the delay follows directly from \eqref{eq:two-clocks}
with a possible shift of the arrival origin. The analytic inverse
\(I(E)=E+O(E^2)\) and \(A(I)=1+O(I)\) give a remainder
\(O(E(1+|\log E|))\) on the relative disk. When the sections are
constructed in a reduced coordinate plane we check also the
following physical identities. A constant-Jacobian chart \(\Phi\)
represents \(q\) dates by a reduced map \(B_0\) and \(N\) dates
by a translation \(B_1\). If a flight of \(2D\) reduced steps
ends at \(B_1\) of the arrival point and \(N<2Dq\), the true
flight length is \(n=2Dq-N\). This follows by cancellation of
the last \(N\) dates. A bounded regular flight on a fixed complex
bidisk in \((t,E)\), with \(t=h x\), gives the strip in (ii) by
commutation on overlaps, after subtracting the time at the origin.
The image of the origin before this adjustment will tend to zero.
The local saddle formula gives the extension in (i) because \(u\)
increases and \(v\) decreases along each positive-energy interval.
These checks only require an embedded real section and control
of real intermediate points in \(U\).

\begin{proposition}[Sampled passage]\label{prop:sample}
Assume (i)--(iii). If \(k\ge1\) and \(q\equiv1\bmod k\) along
the sequence, then for any finite set \(O\) with \(f^k O=O\)
and any \(r'>0\),
\[
                     f^k\xrightarrow[U\setminus O]{19,Q_{r'}}H_3 .
\]
For \(k=1\) the congruence is automatic.
\end{proposition}

\subsection{Zero flux and a limiting impulse}

First we show the exact relation
\begin{equation}\label{eq:section-zero}
                \int_0^1 G_2(x,0)G_{1,x}(x,0)\,\dd x=0 .
\end{equation}
For a plane map write \(\lambda=E\,\dd x\) in its own plane,
and let \(\dd S_j=(f^j)^*\lambda-\lambda\), taking \(S_j\)
to be the sum of a fixed primitive over the first \(j\) dates.
This exists globally by simple connectedness.
On the convex section windows take \(\dd P_X=X^*\lambda-\rho\lambda\)
and likewise for \(Y\). The expression
\[
              S_q(Xz)+P_X(z)-P_X(z+(1,0))
\]
is constant on the unit overlap, by differentiation. The two
sections have the same constant. Indeed choose a sufficiently
small positive energy so the delay is negative. Extend \(P_X\)
along the horizontal interval of (i) at that energy, in a thin
rectangular neighborhood. The overlap constant continues there.
On a horizontal line the delay is a translation and \(Y\)
is \(X\) evaluated at that translate. The two primitive differences
between endpoints agree, giving the assertion.
Now differentiate \(S_n(Xz)+P_X(z)-P_Y(Gz)\) along \(z=(x,0)\).
The derivative is the integrand of \eqref{eq:section-zero} times
\(\rho\). Its endpoint values agree by the common constant,
\eqref{eq:flight-data} and
\[
            S_n+S_q\circ f^n=S_q+S_n\circ f^q .
\]
This proves \eqref{eq:section-zero}, even when the initial and
final sections are different.

On fixed \(x\)-strips and a smaller energy disk, Fourier contour
shift in (ii) bounds nonconstant modes of \(G_1-x,G_2-E\) by
\(O(h^{-1}\ee^{-c_0|j|/h})\) for a fixed \(c_0>0\), including
any fixed number of derivatives after shrinking \(c_0\).
Thus \(G_{1,x}=1+O(\ee^{-c_1/h})\), \(G_{1,E}=O(1/h)\)
and \(G_{2,E}=1+O(\ee^{-c_1/h})\) for some \(c_1>0\), using
the determinant in the last estimate. Equation~\eqref{eq:section-zero}
controls the constant term of \(G_2(x,0)\). Hence
\(B=O(\ee^{-c_2/h})\) for some \(c_2>0\). By
\eqref{eq:flight-lower} the normalized functions
\(G_2(x,0)/B\) have a subsequence converging on every fixed
complex strip to a trigonometric polynomial \(g\).
Indeed pick \(J>C/c_0+1\). Frequencies above \(J\) in absolute
value tend uniformly to zero there by geometric summation,
and the rest have coefficients of modulus at most one.
The limit is real, has real supremum norm one and mean zero,
the latter by \eqref{eq:section-zero}. Thus it takes both signs.
In what follows only its entire extension, periodicity and these
signs will be used.

\subsection{Choosing the date and the energy}

Fix a strength \(K>0\). First choose an energy \(e\) with
\[
 c+\log e=-hm,\qquad \frac{B}{he}\to kK,\qquad
                   e/h^2\to0 .
\]
For instance start with \(B/(hkK)\), round the corresponding
\(m\) down and multiply the energy by the exponential of \(h\)
times the discarded fraction. Since \(c\) is bounded above we have
\(m\to+\infty\). Replace
\[
          (m,e)\mapsto(m-r_0,e\ee^{hr_0}),\qquad
                      r_0=(m+n)\bmod k .
\]
The limits persist, and the new waiting times satisfy
\begin{equation}\label{eq:residue}
                   k\mid n+(m-kj)q,\qquad j\in\Z .
\end{equation}
Each fixed \(j\) eventually gives a positive wait. No restriction
on \(n\bmod k\) was needed.

Use the section \(X(x,e(1+hy))\), with constant nonzero
Jacobian \(\rho e h\). In this section the flight followed by
\(m-kj\) shifts has the following expression, writing
\(G(x,e(1+hy))=(x_1,e(1+hy_1))\),
\[
          \left(x_1+\frac{\log(1+hy_1)+R(e(1+hy_1))}h-kj,\ y_1\right).
\]
Uniformly on complex compact sets \(y_1=y+kK g(x)+o(1)\)
by integrating \(G_{2,E}-1\), and \(x_1=x+o(1)\) by the centering,
the derivative estimates and \(e/h\to0\).
The logarithmic term divided by \(h\) is \(y_1+o(1)\)
and the remainder is \(O(\sqrt e/h)=o(1)\).
For real inputs all these energies are positive and the
intermediate times lie in the interval in (i). After stretching
both coordinates by \(k\) at input and dividing by \(k\) at
output the maps tend to
\begin{equation}\label{eq:digit}
     T_j(x,y)=(x+y'-j,y'),\qquad y'=y+K g(kx).
\end{equation}
The normalized limits have every fixed number of derivatives
by Cauchy estimates. Each map is a true branch of a positive
iterate of \(f^k\), by \eqref{eq:residue}.

The initial chart misses \(O\) on every fixed compact set for all
sufficiently late members. Otherwise at an offending point
consider the images for \(j=0,\ldots,\#O\).
They lie in the common embedded chart and would all belong to
\(O\). Their normalized limits have first coordinates separated
by at least one, uniformly on the compact set. Hence they are
distinct, a contradiction. Injectivity and \(f^k O=O\) keep
all intermediate sampled dates outside \(O\) as well.
\subsection{A four-step calculation for an arbitrary profile}

We prove that for \(K>0\) suitably chosen the four maps in
\eqref{eq:digit}, with successive integers
\begin{equation}\label{eq:digits}
                       B_0,\ B_0-p,\ p,\ 0 ,
\end{equation}
model \(H_3\) after one affine change of coordinates, to any
prescribed accuracy on a prescribed complex compact set.
The profile \(g(kx)\) is entire, periodic, real on the real axis
and takes both signs. Replacing it by \(-g(-kx)\) amounts to
negating states and integers. Thus, after this operation if needed
and a positive rescaling absorbed in \(K\), we may use a profile
\(G\) with maximum one and minimum at most \(-1\).

Choose a maximum \(a\) and write \(G'(y)=(y-a)^m H(y)\),
\(m\ge1,\ H(a)<0\). This is possible by analyticity.
There are an integer \(N\ge1\) and regular points \(u,w\) with
\[
                       G(u)=-1/N,\qquad G(w)=2/N-1 .
\]
Indeed on a compact arc joining levels \(-1,1\) there are only
finitely many critical values. Both sequences of levels avoid
them for all sufficiently large \(N\).

For \(t>0\) small put \(e=t^m\). Seek \(Y=a+t\rho\), \(U,W\)
near \(u,w\) and a strength \(\tau=\eta/e\), \(\eta\) near one.
In terms of
\[
 L=2+\tau G'(U),\qquad D=2+\tau G'(W),\qquad
 \beta_0=(L^2D-2L)^{-1},\qquad \alpha_0=(LD-1)\beta_0
\]
solve the four equations
\begin{equation}\label{eq:four-ift}
 \begin{aligned}
 \eta G(Y)+e(2Y-2U)&=1,\\
 \eta G(U)+e(2U-Y-W)&=-1/N,\\
 \eta G(W)+e(2W-2U)&=2/N-1,\\
 2+\eta\rho^m H(Y)&=2\alpha_0 .
 \end{aligned}
\end{equation}
After multiplying the numerator and denominator in \(\alpha_0\)
by \(e^3\), this is analytic at \(t=0\), with \(\alpha_0=0\)
there. The base solution is
\((\eta,U,W,\rho)=(1,u,w,(-2/H(a))^{1/m})\).
The Jacobian in these variables is triangular there with diagonal
\(1,G'(u),G'(w),m\rho^{m-1}H(a)\). Thus the implicit function
theorem gives a branch with \(|L|,|D|\asymp1/e\),
\(\alpha_0=O(e),\ |\beta_0|\asymp e^3\).
Choose \(t\to0\) through \(1/e=Np\), \(p\in\N\),
and set \(B_0=Np\).

In the state \((x,x-u_0+i)\) the preceding position is \(u_0\)
and the preceding integer is \(i\). A step of integer \(j\) has
new position
\[
               x_+=2x+K G(x)-u_0-(j-i).
\]
At strength \(\tau\), starting from preceding position \(U\),
position \(Y\) and integer zero, equations \eqref{eq:four-ift}
give successive positions \(U,W,U,Y\) with \eqref{eq:digits}.
The derivative of \(2x+\tau G(x)\) at \(Y\) is \(2\alpha_0\).
Use the scales and strength
\[
         s=-\frac{2\beta_0}{\tau G''(Y)},\qquad
         b_0=\beta_0 s,\qquad K=\tau+3b_0>0 .
\]
Since \(\tau G''(Y)\) is negative of order \(1/t\),
\(|s|\asymp te^3,\ |b_0|\asymp te^6\). Encode \((X_0,Y_0)\) by
\[
            u_0=U+\alpha_0sY_0+b_0 X_0,\qquad x=Y+sY_0
\]
in the state just described. This affine chart has positive
determinant \(s b_0\). Taylor expansion at \(Y\) shows that the
first displacement from \(U\) is \(\alpha_0 sY_0+b_0 Z\) where
\[
                       Z=3-Y_0^2-X_0+o(1).
\]
The quadratic coefficient is exact by the choice of \(s\), and
the cubic error after division by \(b_0\) costs
\(O(|\tau s^3/b_0|)=o(1)\).

For the next three positions write \(b_0 E_j\) for the error
beyond the linear recurrence at strength \(\tau\), including
the additional \(3b_0 G\) term. For displacements \(O(e|s|)\)
these \(E_j\) are bounded because
\(|\tau|(e s)^2/|b_0|=O(te)\).
The identities \(L\alpha_0=1+L\beta_0,\ DL\beta_0=\alpha_0+\beta_0\)
give second and third displacements
\[
 \begin{split}
   Lb_0(Y_0+Z)+b_0E_1,\qquad
   b_0Y_0+\alpha_0sZ+Db_0E_1+b_0E_2 .
 \end{split}
\]
Both are \(O(e|s|)\), justifying each successive error estimate.
After the fourth step the original affine inverse gives the pair
\[
 \begin{pmatrix}
  Y_0-\beta_0 E_1-L\beta_0 E_2-\alpha_0 E_3\\
  Z+\alpha_0 E_1+L\beta_0 E_2+\beta_0 E_3
 \end{pmatrix}.
\]
For the first row use also
\(\alpha_0^2-\beta_0^2=D\beta_0\).
This tends to \(H_3(X_0,Y_0)\) on every complex compact set.
The calculation uses no assumption on the order of the maximum.

\begin{proof}[Conclusion of Proposition~\ref{prop:sample}]
Given \(Q_{r'}\) and a tolerance, first perform the four-step
calculation on a complex neighborhood of the square, choosing
one strength, affine chart and four integers. The four successive
images and the initial set fit in fixed compact boxes with margins.
Now take the flight sequence far enough out for the four sampled
maps to approximate these steps on those boxes.
Uniform convergence on the enlarged boxes gives the prescribed
\(C^{19}\) accuracy by Cauchy and composition. The common section
contains every input and the final output with margins.
Summing the four positive sampled times gives \eqref{eq:finite},
with the puncture proved above. The choice of the integers and
the choice of the flight belong to successive limits.
\end{proof}

\begin{corollary}\label{cor:flip-powers}
At \(a=3\) both signed powers of every positive order have
\eqref{eq:point-return} at \((1,1)\). At \(a=4\) the same holds
for powers of the least return at either point of the marked pair.
\end{corollary}

\begin{proof}
Use the local saddle charts of Section~\ref{sub:clock}.
The middle flight is regular on a fixed bidisk in unscaled time
and energy. Indeed the limiting compact arc stays in a regular
tube, and the finite-step estimates with factors \(1+O(h)\)
keep a sufficiently small fixed complex neighborhood in that
tube. The arrival logarithm remains regular by shrinking this
neighborhood. Center the arrival time by subtracting the value
at the origin. A period of the energy signal includes
\(t=t_0+h/4\) modulo \(h\). Equations \eqref{eq:signal} and
\eqref{eq:flight-sine} give \eqref{eq:flight-lower}, for example
with \(C=\pi^2+1\). Equation~\eqref{eq:primary-advance}
gives \(q=4n+1\) and the final translation costs two dates.
For each \(k\) take \(n\) through multiples of \(k\).
The sections and all required intermediate dates shrink to zero
in the raw plane, and the cut is embedded on the required fixed
boxes. Proposition~\ref{prop:sample} applies with the singleton
origin removed. Transport by \(\Theta,\Theta_4\), by one step
between the two marked sites and by the reversing exchange
\((X,Y)\mapsto(Y,X)\). Each change has constant nonzero
Jacobian. This gives all the stated returns.
\end{proof}

In particular the second hypothesis of Lemma~\ref{lem:nest}
is now proved. For subsequent applications of that lemma it
suffices to find \emph{one} point return at the original orbit
in each required direction.

\guide{The flux, selection and four-step results are
\lean{Elliptic.Sections.flux}, \lean{Elliptic.Regime.aligned}
and \lean{Elliptic.Profile.models}, under the common namespace
\lean{RobustPositiveEntropy}. The passage conclusion is
\lean{Elliptic.Measurements.returns_power}. The applications are
\lean{sampled_three}, \lean{sampled_three_inverse},
\lean{sampled_four} and \lean{sampled_four_inverse}.
The four-step algebra uses the standard-map dependency's
\lean{StandardMapOpenDense.FourStep} construction.}

\section{The two local answers at five quarters}
\label{sec:examples}

At a fixed point of position \(x\), we have \(a=x^2+2x\) and
trace \(-2x\). At a pair of distinct alternating positions
\(1-d,1+d\), the parameter is \(3+d^2\) and the two-date trace
is \(2-4d^2\). These follow from \eqref{eq:word} and the matrix
\[
                   M(x)=\begin{pmatrix}0&1\\-1&-2x\end{pmatrix}.
\]
In particular the turns in A1 at \(-3/4,13/4\) are both \(1/6\).
The two rational families will follow from the elliptic argument
below. At \(a=5/4\) the fixed point of position \(1/2\) has trace
\(-1\), while the orbit with positions \((-1/2,-1/2,3/2)\)
has least period three and return trace \(-2\). The distinction
has a sharp geometric consequence.

\subsection{Rigidity of the closed disk}

\begin{proposition}\label{prop:corner}
Every invariant compact subset of the closed disk of radius
\(\sqrt2\) about the fixed point \((1/2,1/2)\) lies in the union
of this point and the three-cycle.
\end{proposition}

\begin{proof}
Subtract \(1/2\) from each position. The recursion now reads
\(z=-x-y-y^2\) for consecutive entries \(x,y,z\). Each consecutive
pair satisfies \(x^2+y^2\le2\), hence \(x+y\ge-2\).
We can read a pair in either direction by two-sided invariance
and the symmetry of the recursion.

First the corner \((-1,-1)\) is isolated within any such invariant
set. For a pair \((x-1,y-1)\), the next three entries are
\(1+z,t-1,t-z-t^2-1\), with \(z=y-x-y^2\) and
\(t=-y-3z-z^2\). Applying the lower sum bound to the last
two entries gives
\[
                0\le2t-z-t^2,\qquad 9y\le7x+7y^2 .
\]
If \(x,y<2/7\), read in the direction with \(x\le y\).
Then \(x+y\ge0\) implies \(y\ge0\), and \(2y\le7y^2\) implies
\(y=x=0\). The other two sites are isolated by taking preimages.
Thus deletion of the three-cycle leaves a compact invariant set.

In any nonempty such remainder take the maximum position \(q\).
If all positions are nonpositive, a position strictly between
\(-1\) and zero would force a positive sum of its neighbors.
A zero forces both neighbors to vanish. A nonzero orbit would
therefore consist entirely of entries at most \(-1\), hence all
equal to \(-1\) by the disk bound, contrary to the recursion.
Suppose instead that \(q>0\). Read from \(q\) towards its smaller
neighbor \(-s\). Then
\[
      q+q^2\le2s,\qquad q^2+s^2\le2,\qquad 2s\le3-q^2 .
\]
In particular \(q\le1\). Two more entries after \(-s\) give
\(q-(q+s^2)(q-2s+s^2)\le q\), so \(q-2s+s^2\ge0\).
If \(q<1\), then
\[
 0<(2s-q-q^2)(4-q-q^2-2s)+q^2(1-q)(q+3)
                           =-4(q-2s+s^2),
\]
a contradiction. Thus \(q=s=1\), placing the orbit on the
deleted three-cycle. This proves the proposition.
\end{proof}

\subsection{A signed three-date return}

In physical coordinates put
\[
     (X,Y)=(-1/2+u-v,-1/2+u+v),\qquad
                  r=\sqrt{48}\,u,\quad p=8\sqrt{48}\,v.
\]
The signed polynomial \(F\) in \((r,p)\) is the third iterate.
Indeed, writing \(b_c(x,y)=(y,cy-x-y^2/\sqrt{48})\)
and \(T(r,p)=(r-p/8,r+p/8)\), it is
\(T^{-1} b_1 b_{-3} b_1 T\). Thus it is an area-preserving
polynomial automorphism reversed by \(I(r,p)=(r,-p)\).
Its derivative at zero is the negative unit upper shear.
Put \(\nu=6/\sqrt{48}\). In the scaling \(S_\sigma\) of
Section~\ref{sec:flip}, expansion gives
\[
 \begin{split}
 F_\sigma(X,Z)&=-(X,Z)+\sigma(-Z+\nu X^2/2,X^3/2-\nu XZ)
                             +\sigma^2 E_\sigma(X,Z),\\
 E_0(-X,-Z)-E_0(X,Z)&=((\nu^2-1)X^3/2,(\nu^2-3)X^2Z/2).
 \end{split}
\]
These two polynomial identities follow by multiplying the three
displayed \(b_c\)'s. With \(D\) replaced by
\[
                  D_\nu(X,Z)=(X+\nu X^2/4,Z/(1+\nu X/2))
\]
they give exactly \eqref{eq:raw-jet}. Consequently
\eqref{eq:cut}--\eqref{eq:primary-advance} and the pole transport
apply once we prove the signed jump \eqref{eq:signed-jump}.
Here the normalized leading terms in \(D_\nu^{-1}\) coordinates
are still \eqref{eq:pole-normalization}. The coefficient \(\mu\)
in \eqref{eq:pole-drift} comes from the energy derivative of
the oscillator pole and is still \(1/2\).

\subsection{The six series and their bounds}
\label{sub:third-series}

The following computation establishes the jump without using a
numerical estimate of an exponentially small difference. At the
two lower sites write the actual displacements as
\(u-v,u+v\). At the adjacent upper sites let the displacements
be \(w_-,w_+\). With primes denoting the next visit to the lower
pair, the equations are
\begin{equation}\label{eq:triple-physical}
 w_\pm=\pm2v-(u\pm v)^2,\qquad
 u+v+u'-v'=-3w_+-w_+^2,\qquad w_+=w'_- .
\end{equation}
Use \(t=\ii\zeta\) as before and let \(a=\epsilon/\sqrt{12}\)
with \(\epsilon=\pm1\) alternating by visit. The formal series are
\[
 u=a S+D,\qquad v=\ii(T-aY),\qquad
             w_\pm=-(X\pm\ii a H)(t\pm\ii/2).
\]
Here \(S=\sum S_j t^{-2j-1}\), \(T=\sum T_j t^{-2j-3}\).
The others have powers \(t^{-2j-2}\). Define
\[
 \begin{array}{lll}
 E=(S^2-Y^2)/12+D^2-T^2,& F_1=2(SD+YT),&
 U=TD-YS/12,\\
 V=YD-TS,& W=H^2/12-X^2,& Z=XH .
 \end{array}
\]
With \(\partial=-\dd/\dd t,\ C=\cos(\partial/2),\
 L=2\sin(\partial/2),\ K=C^{-1},\ J=\partial/L\)
the equations reduce to
\begin{equation}\label{eq:six-series}
 \begin{array}{ll}
  CX=E, & CD=M=(3X+W+LT)/2,\\
  LH=2F_1, & 2Y=CH+2V,\\
  4T=LX+4U, & LS=2CY+3H-2Z .
 \end{array}
\end{equation}
For instance \((u+v)^2=E+a F_1+2\ii U-2\ii a V\)
and the square of \(-X-\ii a H\) is \(-W+2\ii a Z\).
Taking the two parity coefficients of the half shifts in
\eqref{eq:triple-physical} gives the six equations.
The initial row in order \(S,D,Y,T,X,H\) is
\[
                       (1,1/8,1/8,1/32,1/12,1/4).
\]
At \(j\ge1\), elimination in the order \(X,D,H,Y,T,S\),
expressing the first five temporarily in terms of \(S_j\),
gives divisor \((2j+1)(2j+2)-6\). In particular all rows
are rational. The leading raw position at parity \(\epsilon\)
is \(2\epsilon/t+\nu/t^2\), and the momentum begins with
\(-2\ii\epsilon/t^2+2\ii\nu/t^3\).
These are precisely the initial terms needed for \(D_\nu\).

\begin{lemma}\label{lem:third-factorial}
For every \(j\ge0\),
\[
             D_j\ \ge\ \frac{(2j+1)!}{12}
                            [z^{2j}]\sec^2(z/2).
\]
\end{lemma}

\begin{proof}
We give the bounds used for the induction, including the finite
test. A subscript on \(E,M,V,W,Z\) uses powers \(2j+2\)
and on \(F_1,U\) uses \(2j+3\). A missing coefficient is zero.
Write \(r_j=2j+1,\ q_j=r_j(r_j-1)\) and \(r=r_j\).
We maintain
\begin{equation}\label{eq:third-cone}
 \begin{gathered}
  0<D_j\le r!/4^j,\quad q_jD_{j-1}\le10D_j,\quad
  0\le X_j\le D_j,\quad 4X_j\le D_j\ (j\ge4),\\
  E_j\ge0,\quad 5X_j/4\le M_j\le3X_j,\qquad
  0\le S_j\le8D_j,\quad r(r+1)S_j\le80D_j,\quad
                 S_j\le20D_{j-1}\ (j>0),\\
  |Y_j|\le D_j,\quad |H_j|\le2D_j,\qquad
  (r+1)(|Y_j|,|H_j|,|U_j|,|V_j|,|Z_j|)
                    \le D_j(8,10,2,1,1/2),\\
  10|T_j|\le3(r+1)X_j,\qquad
                       7D_j/4\le(F_1)_j\le5D_j/2 .
 \end{gathered}
\end{equation}
The rise condition with \(D_{j-1}\) starts at \(j=1\).
For the finite part, the following gives a reproducible rational
test without power series software. Multiply rows by ordinary
convolution at their indicated powers. For a multiplier
\(k(\partial)=\sum k_i\partial^{2i}\) acting at powers
\(2j+b+1\), use the finite sum
\[
   (k f)_j=\sum_{i=0}^j k_i f_{j-i}
                     \frac{(2j+b)!}{(2(j-i)+b)!}.
\]
Use the cosine coefficients \((-1)^i/(4^i(2i)!)\)
and the coefficients of \(L/\partial\),
\((-1)^i/(4^i(2i+1)!)\). Apply \(\partial\) by multiplying a
coefficient by its power and increasing the power by one.
At each \(1\le j<96\) equate the six coefficients in
\eqref{eq:six-series} and solve the linear system just given.
Testing \eqref{eq:third-cone} after clearing positive denominators
gives all inequalities for \(0\le j<96\). The formal certificate
checks both the equations and the inequalities on the integer
rows, then uses uniqueness of the recursion
(\file{HenonProof/Third/SheetEquations.lean} and
\file{HenonProof/Third/Prefix.lean}).
\paragraph{Products in the remaining rows.}
Set \(j=n+1,\ n\ge95,\ B=D_n,\ P=q_j B/10\), and assume
\eqref{eq:third-cone} through \(n\). We detail upper and lower
bounds that do not use positivity of the new row.
For coefficient sequences let \(*\) be ordinary convolution.
For \(32\le l\le n\),
\[
                \sum_{i=0}^{l-1} D_{i+1}D_{l-i}\le4D_l .
\]
Indeed for \(i+1\le k=l-i\) the individual ratio to \(D_l\)
is at most \(3/2\) for \(i=0\) and \(2^{-i-1}\) otherwise.
Use the rise and ceiling of \eqref{eq:third-cone} and
\[
  5^i(2i+3)!(2k+1)!\le2(2(i+k)+1)!\qquad(i\ge1).
\]
This inequality improves with \(k\). For \(1\le i\le6\)
check \(k=16\), and for \(i\ge7\) check \(i=7,k=8\) then
advance on \(k=i+1\) by
\(5q_{i+2}^2\le q_{2i+2}q_{2i+3}\).
Sum the two half ranges. Since \(2800D_{l-1}\le D_l\)
for \(l\ge89\), this also bounds a convolution at index \(l\)
with its two endpoints removed by \(D_l/700\).

More explicitly, if \(|f_i|\le bD_i,\ |g_i|\le dD_i\)
through \(n\), with last bounds \(b',d'\) instead, then
\[
 |(f*g)_n|\le (|f_0|d'+b'|g_0|+bd/700)B .
\]
Use \(b=8,1,1,3r/10,1,2\) for \(S,D,Y,T,X,H\), respectively,
and \(b'=3r/40\) for \(T\). Separating the first and last
summands gives
\[
 \begin{gathered}
  B/4\le(D*D)_n\le13B/50,\qquad
  |(T*T)_{n-1}|\le B/250,\\
  \sum_{i=1}^{j-1} S_i S_{j-i}\le B/25,\qquad
  \sum_{i=1}^{j-1} S_i |f_{j-i}|\le26B/5
                   \quad(|f_i|\le D_i).
 \end{gathered}
\]
For the last two bounds shift \(S_i\) to \(20D_{i-1}\)
once or twice and apply the \(D*D\) estimate.
For the \(T\) bound use the endpoint estimate at \(n-1\)
and \(r_{n+1}^2D_{n-1}\le12D_n\).
Substitution in the six products yields
\begin{equation}\label{eq:third-errors}
 \begin{gathered}
 3B/20\le E_j-S_j/6\le B/2,\qquad
 |(F_1)_j-2D_j-S_j/4|\le rB/10,\\
 |U_j+Y_j/12+S_j/96|\le rB/50,\qquad
 |V_j|\le9rB/100,\qquad |Z_j|\le3B/5,\qquad |W_j|\le B .
 \end{gathered}
\end{equation}

\paragraph{The derivative multipliers.}
For \(k_i=[z^{2i}]\sec(z/2)\) the previous lower ratio
improves to \(k_{i+1}\ge k_i/10\).
In the recurrence from \(C K=1\) keep the first four alternating
terms. The induction bounds on preceding ratios give
\[
       \frac18-\frac{10}{384}+\frac{64}{46080}
                    -\frac{1000}{10321920}>\frac1{10}
\]
as a lower bound. The alternating terms decrease after the first
by the ratio bound, and the first three indices can be checked
directly. Thus for nonnegative earlier coefficients of \(f\) at
powers \(2i+2\) one has
\[
 \tfrac1{10} q_j (K f)_n
       \le ((K-1)f)_j\le \tfrac18 q_j(K f)_n,\qquad
 -((K-1)f)_j\le ((C-1)f)_j\le ((K-1)f)_j/4 .
\]
The second relation compares the cosine coefficients directly,
starting at \(i=1\). Also \(D_i\le3r_i X_i\) wherever
\(M\le3X,\ E\ge0\) through that index. Indeed \(D=KM,\ X=KE\)
and \([z^{2l}]\sec^2(z/2)\le(2l+1)k_l\), by differentiating
the tangent and using \(J(z)\tan(z/2)/(z/2)=\sec(z/2)\).
Here \(J(z)=z/(2\sin(z/2))\).
We obtain
\begin{equation}\label{eq:third-mass}
 \begin{gathered}
   P\le D_j-M_j\le5P/4,\qquad
          6B\le A_j=X_j-E_j\le5P/16,\\
           2M=4X-CE+W+LU .
 \end{gathered}
\end{equation}
For the lower bound on \(A_j\) use \(q_j X_n/10\ge rB/30\),
and for the upper bound \(4X_n\le B\).
The identity uses \(L^2/4=1-C^2\).

Here are bounds on the remaining multipliers. At powers \(2i+3\)
the operator \(J\) costs at most \(9/5\) and \(J^2,CJ\)
at most \(16/5\) in the following sense. Inputs bounded by
\(D_i\) at earlier indices and \(P\) at \(j\) give outputs
at \(j\) bounded by the stated factors times \(P\).
Deleting the constant term decreases each factor by one.
Indeed \(D_i/(2i+1)!\) grows by at least \(1/10\) per step
in the ratio sense, including the provisional value \(P\).
For the extra factorial factor use
\((j+1)/(j+1-l)\le w_l=1+l(l+1)/95\) for \(l\le j\).
The absolute coefficients at order \(2l\) of \(J,L/\partial\)
are at most \(24^{-l}\), and of \(J^2,CJ\) at most
\((l+1)24^{-l}\). The doubling identity gives
\(J(z)=\prod_{s\ge1}\sec(z/2^{s+1})\) coefficientwise.
The upper secant ratio bounds the coefficient at \(2l\)
by \((\sum_{s\ge1}4^{-s}/8)^l=24^{-l}\).
Also \(CJ-z(CJ)'=J^2\) as functions of \(z\), which gives
both the sign and the bound for the nonconstant coefficients
of \(CJ\).
The three sums of \((5/12)^l\) times \(w_l,(l+1)w_l,w_l^2\)
are at most \(9/5,16/5,19/10\), respectively, by differentiating
a geometric series. Using \((r_i+1)|U_i|\le2D_i\)
on earlier indices, one has
\[
  |(LU)_j|\le
  2\frac{2n+3}{2n+2} B
   \sum_{l=0}^n (5/12)^l w_l^2<4B .
\]

Combining \eqref{eq:third-errors} and \eqref{eq:third-mass}
with the cosine comparison gives
\[
 \begin{gathered}
  D_j\ge S_j/4+P,\qquad
  S_j/6\le X_j\le S_j/6+B/2+5P/16,\\
  5X_j+S_j/6\le4M_j,\qquad M_j+S_j/4\le3X_j .
 \end{gathered}
\]
For example \(2M_j=4X_j-E_j-((C-1)E)_j+O(5B)\),
where the error is bounded by \(5B\), and the cosine term is
between \(-A_j\) and \(A_j/4\).

\paragraph{Closing the induction.}
Eliminate from \eqref{eq:six-series} to obtain
\[
 \begin{split}
 \partial H&=2JF_1,\qquad
 \partial Y=CJF_1+\partial V,\\
 \partial^2 S&=8J^2 F_1-\partial^2 F_1/2
                   +2CJ\partial V-2J\partial Z .
 \end{split}
\]
At the new index the last two inputs \(\partial V,\partial Z\)
are bounded by \(P,P/2\) by \eqref{eq:third-errors} and
\(P\ge(9/100)r(r+1)B\). The correction
\(8(J^2-1)F_1-\partial^2F_1/2\) is nonnegative since
\([z^2]J^2=1/12\) and the earlier \(F_1\) entries are nonnegative.
Its upper bound is \(8(16/5-1)(5/2)P\). Using the multiplier
bounds and \(18rB\le P\) gives
\[
       16D_j-10P\le(r(r+1)-2)S_j\le16D_j+54P .
\]
By \(D_j\ge S_j/4+P\) we first get \(S_j\ge0\) and \(D_j\ge P\).
Since \(r(r+1)>30000\), the other side gives \(100S_j\le D_j\)
and \(r(r+1)S_j\le80D_j\). Using the last bounds on
\(M_j,X_j\) in \(D_j\le M_j+5P/4\), with \(3000B\le P\),
gives \(4D_j\le10P\). Hence \(S_j\le20B\), \(4X_j\le D_j\)
and the ceiling on \(D_j\) propagates. This proves the position
and mass inequalities.

The estimate on \(F_1\) now follows from \eqref{eq:third-errors}.
For \(\partial Y\) the tail of \(CJ\) is nonpositive on \(F_1\)
and at least \(-(16/5-1)(5/2)P\). Together with the bounds
on \(\partial V\) this gives \((r+1)|Y_j|\le8D_j\).
For \(\partial H\) the corresponding upper bound is
\(2(9/5)(5/2)D_j\). Now \eqref{eq:third-errors} gives the
remaining bounds on \(U,V,Z\).
Finally \(|(LX)_j|\le(r+1)X_j\) by the decreasing alternating
series for \(L/\partial\) and the rise of \(X=KE\).
As \(D_j\le3r X_j\), the equation \(T=LX/4+U\) implies the
claimed bound on \(T_j\). This completes \eqref{eq:third-cone}.
In particular \(D=KM\ge KX=K^2 E\) coefficientwise.
Keeping just \(E_0=1/12\) proves the lemma.
\end{proof}

For clarity, the moment used in \eqref{eq:signed-jump} now
has coefficients \(\sqrt{48}\,D_j\). The two-step equation and
the reflected solution use the same polynomials in
\eqref{eq:triple-physical}. The derivative of \(F^2\) at zero
still has upper entry two, so the transverse column and the
vanishing-coefficient alternative are unchanged.
Lemma~\ref{lem:third-factorial} rules out that alternative.
The leading moment therefore gives \(\alpha>0\). Applying
the signed passage proof to this polynomial gives
\eqref{eq:point-return} at the lower pair. Coordinate exchange
fixes that pair and reverses the dynamics. Conjugation by the
orbit steps treats all three sites. Proposition~\ref{prop:punctured}
proves the positive assertion at \(5/4\).
All three sites have distance \(\sqrt2\) from the fixed point.
This and Proposition~\ref{prop:corner} give the exact disk threshold.

\guide{The lower bound and sign are
\lean{Henon.Third.factorial_lower} and
\lean{Henon.Third.positive_jump}. The closed disk classification is
\lean{Henon.Boundary.classification}. The positive returns enter
\lean{Henon.Third.Step.samples} and \lean{Henon.Third.Step.inverse_samples}.}

\section{An unsigned criterion on a growing angle interval}
\label{sec:elliptic}

In a general family there may be no sign information comparable
to \eqref{eq:signed-jump}. Even the frequency of the first
visible term can be unknown. We explain how a finite polynomial
at one complex height suffices. A useful device in this argument
is to solve a horizontal equation twice, once in real coordinates
and once after a complex shear. This avoids resonant denominators
in the normalization.

\subsection{Input and conclusion}

Let \(f\) be an analytic diffeomorphism of the plane with
Jacobian one, fixing zero. Let \(n\ge1\) be fixed and \(N\to\infty\)
through positive integers. All data other than \(f,n\) and
the polynomial below may depend on the member of this sequence.
A condition on fixed boxes means that for every fixed size it
holds on the box of that size for all sufficiently large members.
Write
\[
 T_H(Q,P)=(Q+H(P),P),\quad D=T_{2\pi},\quad F=T_HW,\quad
 S(Q,P)=(Q+\ii\ell(P),P)=(\Theta,P).
\]
Assume the following.
\begin{enumerate}[label=(\alph*)]
\item On fixed complex boxes, \(H,\ell,W\) are real holomorphic,
\(H(P)=P+o(1)\), \(\ell=O(\log N)\), \(W\) has Jacobian one
and commutes with \(D\). On each such box either
\(W(0,P)=(0,P)\) or \(\|W-\id\|\le N^{-7}\).
\item For \(\eps>0\) with \(\eps N^k\to0\) for each fixed \(k\),
put \(\xi=\eps\exp(-\ii\Theta)\). There is a nonzero complex
polynomial \(\bP\), \(\bP(0)=0\), such that for all fixed
\(M>0\) and \(K\in\N\) there is a common continuation
\begin{equation}\label{eq:tilted-primary}
 \widehat W=SWS^{-1}=\id+(0,\bP(\xi))+o(1)
 \quad (|P|<M,\quad \eps N^{-K}<|\xi|<1).
\end{equation}
It is holomorphic with Jacobian one, commutes with \(D\) and
agrees on the images under \(S\) of the fixed boxes for large
enough \(K\). Only this upper continuation is required.
\item A chart \(\Phi\) on fixed boxes is holomorphic of constant
nonzero real Jacobian, real and injective on their real parts.
There it satisfies the first of the laws
\begin{equation}\label{eq:primary-laws}
                 \Phi F=f^N\Phi,\qquad \Phi D=f^n\Phi .
\end{equation}
On the real band \(|Q|\le2\pi N/n,\ |P|<M\), for each fixed
\(M\), \(\Phi\) is real, tends uniformly to zero and satisfies
the second law whenever both arguments occur.
\end{enumerate}

\begin{proposition}[Finite angle interval]\label{prop:primary}
Under these conditions there are point returns
\eqref{eq:point-return} for \(f\) at zero. More precisely, if
\(j=\operatorname{ord}_0\bP\), the data of
Section~\ref{sec:passage} exist in every neighborhood of zero
with \(q=jN-n\).
\end{proposition}

The proof occupies the rest of this section. Notice that the
large real band in (c) need not be embedded. At any bounded
real input, dates up to \(N/2\) are controlled by counting
forward in steps of \(n\) from that input. For later dates
start at \(F(Q,P)\), count back in steps of \(n\) and use
at most \(n-1\) forward dates. Both uses of the deck law have
room for bounded translations, since \(F\) takes bounded
inputs to bounded outputs by the estimate below. Continuity
at zero for the finitely many residual iterates thus places
the entire orbit in the prescribed neighborhood.

\subsection{Two graphs and the same small displacement}

Put
\[
 \omega=2\pi/j,\qquad c_j=[\xi^j]\bP,\qquad d=j c_j,\qquad
 L=D^{-1}F^j,\qquad \widehat L=D^{-1}(T_H\widehat W)^j.
\]
On fixed physical boxes \(W-\id=O(N^{-7})\) up to an inessential
fixed factor. To see this in the fixed-line case consider
\((\widehat W-\id)S\) at a fixed complex \(P\). This periodic
function is bounded on \(|\im Q|<A\log N\) for any fixed
\(A\). Indeed, for \(|\ell(P)|\le C\log N\) one has
\(\eps N^{-A-C}\le|\xi|\le\eps N^{A+C}\to0\), so \(K>A+C\)
suffices. The sum of the
nonconstant modes on a fixed strip is \(O_A(N^{-A})\)
by moving the contours. Its value at zero fixes the mean.
Undoing \(S\) costs at most \(O(1+\log N)\) by Cauchy's
inequality. Taking \(A>8\) proves the assertion. Estimates
on fixed boxes cost no powers under fixed differentiation
if a margin is reserved.

Consequently \(L=(Q+jH(P)-2\pi,P)+O(N^{-7})\).
Solve
\begin{equation}\label{eq:zero-horizontal}
 L(Q,p(Q))=(Q,p(Q)+u(Q)),\qquad
 \widehat L(\Theta,\widehat p(\Theta))=
          (\Theta,\widehat p(\Theta)+\widehat u(\Theta))
\end{equation}
near \(P=\omega\). In each case subtract the horizontal
displacement divided by \(j\) from the trial ordinate. For
the first equation the resulting map is \(\omega+o(1)\)
on the disk of radius four about \(\omega\). It contracts
the unit disk into itself. In the second equation the same
argument works for
\(\eps N^{-K}<|\xi|<r\), with \(r>0\) fixed sufficiently
small. In fact for the \(j\) steps the action stays bounded
and the modulus of \(\xi\) changes by a bounded factor at
each step. Enlarge \(K\) and the action disk in
\eqref{eq:tilted-primary} before composing. The displacement
of a single impulse is \(O(r^j)+o(1)\), so the error in
the contraction map is arbitrarily small. Uniqueness makes
both graphs holomorphic and periodic, and the first real.
Writing \(P_c=p(0)\) gives
\[
 P_c\longrightarrow\omega,\qquad
 p-P_c=O(N^{-7}),\qquad u=O(N^{-7})
\]
on fixed boxes, using the first equation also at zero.
At the upper circle we have, uniformly for fixed small \(R>0\),
\begin{equation}\label{eq:top-graph}
 \widehat p=\omega+O(R^j)+o(1),\qquad
 \widehat u=d\,\xi^j+O(R^{j+1})+o(1)
                  \quad (|\xi|=R).
\end{equation}
Indeed at step \(b<j\) the argument of the polynomial is
\(\xi\exp(-\ii b\omega)(1+O(R^j)+o(1))\).
All \(j\) leading terms therefore add. The constants in the
\(O\)-terms are independent of \(R\), and the limits in \(N\)
are taken first.

Set
\[
 t=\eps\exp(\ell(P_c)),\quad
 v(Q)=\widehat u(Q+\ii\ell(P_c)),\quad
 \Delta(Q)=\ii(\ell(p(Q))-\ell(P_c)).
\]
In particular \(\eps N^{-C}\le t\le\eps N^C\).
Although the arguments are close, replacing \(v\) by \(u\)
using additive errors of order \(N^{-7}\) would lose the
desired term. We need the relative estimate
\begin{equation}\label{eq:twin}
 |v(Q+\Delta(Q))-u(Q)|
        \le C N^{-7}(1+\log N)^2|u(Q)|.
\end{equation}
At \(\Theta=Q+\ii\ell(p(Q))\) the point of ordinate \(p(Q)\)
has horizontal displacement
\(\ii(\ell(p(Q)+u(Q))-\ell(p(Q)))\).
The contraction estimate gives
\(|\widehat p(\Theta)-p(Q)|\le C(1+\log N)|u(Q)|\).
Pull back the new point by \(S^{-1}\). The error in its
position is \(O((1+\log N)^2|u(Q)|)\). Vertical displacements
are unchanged by \(S\), and the derivative of \(L_2-P\) on
these boxes is \(O(N^{-7})\). This proves \eqref{eq:twin}.
The change \(Q\mapsto Q+\Delta(Q)\) and its inverse are
\(\id+O(N^{-7}(1+\log N))\) on smaller boxes, by contraction.

Two further identities use the actual physical dynamics. First,
\begin{equation}\label{eq:graph-mean}
                        \int_0^{2\pi}u(Q)\,\dd Q=0 .
\end{equation}
The deck and primary laws imply
\(\Phi L=f^{jN-n}\Phi\) by cancellation. Let \(a\) be a
primitive of \(f^*(y\,\dd x)-y\,\dd x\) on the plane and
write \(a_s=\sum_{i=0}^{s-1}a\circ f^i\). On a real rectangle
containing both graphs of the first equation in
\eqref{eq:zero-horizontal} and their required translates,
\(\Phi^*(y\,\dd x)=\Lambda P\,\dd Q+\dd b\), with
\(\Lambda=\det\diff\Phi\ne0\). On a connected overlap
\(bD-b=a_n\Phi+\mathrm{const}\), where juxtaposition here
means composition. Put \(s=jN-n\). The integral of
\(\Lambda(L^*(P\,\dd Q)-P\,\dd Q)\) along the input
graph over one period is the endpoint difference of
\(a_s\Phi+b-bL\). At \(z=\Phi(0,p(0))\) this equals
\(a_s(f^nz)-a_s(z)+a_n(z)-a_n(f^sz)=0\) by the two
decompositions of \(a_{n+s}\). On the graph the integral
is exactly \(\Lambda\int u\).

Second, with \(R_0(Q)=F_1(Q,p(Q))\), we have
\begin{equation}\label{eq:rot-graph}
 R_0(Q)=Q+\omega+o(1),\qquad
 |u(R_0(Q))-u(Q)|\le C N^{-7}|u(Q)|.
\end{equation}
Commuting \(L\) with \(F\) at the input graph shows that the
horizontal displacement at its \(F\)-image is \(O(|u|)\).
That image is therefore within \(O(|u|)\) vertically of the
graph at \(R_0\). Its vertical displacement equals
\(u+O(N^{-7}|u|)\) since \(F_2-P=O(N^{-7})\).
Moving it to the graph costs \(O(N^{-7}|u|)\) as before.
This argument requires neither a reversor nor an exact
rotation law on the graph.

\subsection{Selecting a single frequency}

We claim, locally uniformly on the complex plane, that
\begin{equation}\label{eq:single-mode}
  u(Q)/t^j\longrightarrow d\ee^{-\ii jQ}
                   +\overline d\ee^{\ii jQ}.
\end{equation}
The main issue is to exclude a larger mode below \(j\).
Choose \(M_0>2\pi+3\) and let
\(m=\max(t^j,\sup_{|Q|\le M_0}|u(Q)|)\).
Pass to a subsequence on which \(t^j/m\to\lambda\in[0,1]\).
On \(\im Q=-1\), \eqref{eq:twin} and periodicity give
\(|v|/m\le2\). On the top \(\im Q=\log(R/t)\),
\(|v|\) is bounded. Apply the maximum principle on this
periodic strip to \(\ee^{\ii jQ}v(Q)/m\). For fixed \(R\)
the bound is independent of \(N\), since \(t^j\le m\).
Using \eqref{eq:twin} again and real reflection for \(u\)
gives on every compact set, eventually,
\[
                   |u(Q)|/m\le C_R\ee^{j|\im Q|}.
\]
Here the constant is independent of the compact set.
A subsequence has an entire limit \(g\) with this bound.
It is real on the real axis, of mean zero by
\eqref{eq:graph-mean}, and has period \(\omega\) by
\eqref{eq:rot-graph}. Shifting the two Fourier contours
arbitrarily far shows that only frequencies \(\pm j\)
remain. By \eqref{eq:twin}, \(v/m\) has the same limit
on fixed boxes. Integrate \(\ee^{\ii j Q}v(Q)/m\) over one
period, shifting to the top. By \eqref{eq:top-graph} the
mean tends to \(\lambda d+O(R)\). Let \(R\downarrow0\).
Thus \(g=\lambda(d\ee^{-\ii jQ}+\bar d\ee^{\ii jQ})\).
If \(\lambda=0\), the supremum defining \(m\) would be
attained by \(u\) for large members, contradicting uniform
convergence to zero on that disk. This proves
\eqref{eq:single-mode} along every subsequence.

There is a useful strengthened form. On the whole intervening
strip the maximum principle applied to the difference gives
\begin{equation}\label{eq:transition-mode}
 \lim_{R\downarrow0}\limsup_{N\to\infty}
 \sup_{0\le\im Q\le\log(R/t)}
 \left|\frac{\ee^{\ii jQ}v(Q)}{t^j}
              -d-\bar d\ee^{2\ii jQ}\right|=0 .
\end{equation}
The bottom estimate is \eqref{eq:single-mode} with
\eqref{eq:twin}, the top estimate is
\eqref{eq:top-graph} and \(O((t/R)^{2j})\) for the reflected
term. In particular all the interior limits just obtained
hold with derivatives on smaller domains.

\subsection{The saddle and its two adjacent arcs}

Choose a real \(Q_0\) with \(d\ee^{-\ii jQ_0}=\ii\beta/2\),
where \(\beta=2|d|\). Set
\[
  \delta=j\sqrt{\beta t^j},\quad
  Q=Q_0+X/j,\quad P=p(Q)+(\delta/j^2)Y .
\]
Let \(B,B_1\) denote \(L,F\) in these coordinates.
The primary chart in these variables has constant Jacobian
\(\Lambda\delta/j^3\). In fixed complex boxes,
\begin{equation}\label{eq:reduced-field}
 B=\id+\delta(Y,\sin X)+o(\delta),\qquad
 B_1=(X+2\pi,Y)+o(1).
\end{equation}
Here is the estimate at the small vertical scale. Subtract
the graph \(p\) from the action, and write the resulting
step as \((Q+A(Q,I),I+C(Q,I))\). Then
\(A(Q,0)=0,\ C(Q,0)=u(Q)\) and
\begin{equation}\label{eq:area-slope}
 C_I(Q,0)=A_I(Q,0)u'(Q)
\end{equation}
by the determinant. Also \(A_I\to j,\ C_{II}\to0\)
uniformly on smaller boxes, from the limiting twist.
Taylor expansion and \eqref{eq:single-mode} now give the
first formula. For the second, the \(F\)-image of the graph
misses it by \(O(u)=O(\delta^2)\) as in
\eqref{eq:rot-graph}, and its normal derivative tends to
one. This proves the claim without estimating the low
Fourier coefficients of \(p\) on the \(\delta\)-scale.

The divided displacement of \(B\) has a simple zero near
\((0,0)\), with derivative tending to the matrix interchanging
the coordinates. The zero is real by uniqueness and the
logarithms of the multipliers are \(\pm h\), \(h/\delta\to1\),
by the determinant. Its image under \(B_1\) is the adjacent
saddle near \((2\pi,0)\) since \(B\) and \(B_1\) commute.
At the first saddle use the canonical chart of
Section~\ref{sub:clock} with determinant-one eigenvector
columns tending to \((1,1)/\sqrt2,(-1,1)/\sqrt2\). The
argument through the rectification of the density uses
only the determinant and the saddle estimates. We stop
there, with no need of a reversing involution. Transport
this chart by \(B_1\) to the second saddle, preserving
the determinant and time orientation.
The limiting branch from the first to the second is
\[
 Z(s)=(4\arctan\ee^s,\ 2/\cosh s).
\]
The limiting expanding parameter on the first end is
\(u=4\sqrt2\ee^s\), and the limiting contracting parameter
on the second is \(v=4\sqrt2\ee^{-s}\). Indeed the rates
on the axes are one and minus one, and comparison at
infinity with the two columns fixes the constants.
For large fixed \(T_0\) put \(d_*=4\sqrt2\ee^{-T_0}\)
and \(D_0=\lfloor T_0/h\rfloor\). Write \(C_-(s,E),C_+(s,E)\)
for the two sections of \eqref{eq:two-clocks}, both in
the chart of the first saddle. Their zero energies give
\(u=d_*\ee^s\) and \(v=d_*\ee^{-s}\), respectively. Set
\[
 M_-=B^{D_0}C_-,\qquad M_+=B^{-D_0}B_1C_+,\qquad
 Z_\pm(s)=M_\pm(s,0).
\]
Then \(BZ_\pm(s)=Z_\pm(s+h)\) and the two arcs near
the middle converge to \(Z\), since \(hD_0=T_0+o(1)\).
On any compact time region used below this follows by
continuation in bounded real time. For a step
\(\id+h V+o(h)\) the comparison error obeys
\(e_{r+1}\le(1+Ch)e_r+o(h)\) for \(O(1/h)\) steps
on a fixed larger compact region of the flow. The same
holds backwards by local inversion. The input germs on
the axes converge by the normalized saddle construction.
On overlaps the shift identity gives the same germs.

Near the real segment the same argument gives bounded
\(M_\pm\) on a fixed small complex bidisk in \((s,E)\).
They have Jacobian one and their central values both tend
to \(Z(0)\). Uniform derivative bounds on trims and the
determinant give inverse branches on disks of fixed radius.
Thus \(K=M_+^{-1}M_-\) is defined near zero with fixed
margins and \(K(0,0)\to0\). The two section laws and
commutation of \(B,B_1\) give
\(K(s+h,E)=K(s,E)+(h,0)\) on a smaller bidisk. Put
\[
 \gamma_*=K_1(0,0),\qquad
 G(x,E)=\left(\frac{K_1(hx,E)-\gamma_*}{h},K_2(hx,E)\right).
\]
Periodize the displacement \(G-\id\) from a neighborhood
of \(0\le\re x\le1,\ |h\im x|<b,\ |E|<d\) for small fixed
\(b,d>0\). This gives the bounded strip data of
Section~\ref{sec:passage} with \(G_1(0,0)=0\).

Use \(C_-(hx,E)\) and \(C_+(\gamma_*+hx,E)\) followed
by the primary chart in reduced variables as physical
sections. Their common Jacobian is \(h\Lambda\delta/j^3\),
and the delay is \((\gamma_*-\mathcal L(E))/h\).
For one reduced step the physical time is \(jN-n\)
by cancellation of the deck translation. Since
\(B^{2D_0}C_-=B_1 C_+ K\), the flight has actual length
\(2D_0(jN-n)-N>0\) by cancellation of the final \(N\)
dates. Apply the count following
Proposition~\ref{prop:primary} at each of the \(j\) primary
steps in one reduced step. This places all real intermediate
points in the prescribed neighborhood, including those
on the positive-energy corridor inside the saddle chart.
It remains to prove \eqref{eq:flight-lower}. This step is
essential. Merely knowing the flight to all algebraic orders
would allow a completely unbroken connection.
\subsection{An inward graph calculation with no rate of convergence}
\label{sub:inward}

Subtract \(\widehat p\) from the tilted action, writing
\[
 \widehat X=j(\Theta-\ii\ell(P_c)-Q_0),\qquad
 \widehat Y=j^2(P-\widehat p(\Theta))/\delta .
\]
The change from \((X,Y)\) is \(\id+o(1)\) on fixed boxes.
For the angle this follows from the shift by
\(O((N^{-7}+\delta)\log N)\). For the action, at \(Y=0\)
the discrepancy of the graphs before scaling is
\(O((1+\log N)|u|)\) by the proof of \eqref{eq:twin}.
On the corresponding fixed boxes in \(\Theta-\ii\ell(P_c)\)
we have \(\widehat p'=O(N^{-7}(1+\log N))\) by that same
comparison, inversion of \(Q+\Delta\) and Cauchy's estimate.
Varying \(Y\) thus adds \(o(\delta)\) to the discrepancy.

Use the projection
\begin{equation}\label{eq:polar}
 w=-2\ee^{\ii\widehat X/2}=\delta T,\qquad
 \eta=\ii w\widehat Y/2,\qquad
 P-\widehat p(\Theta)=-2\ii\eta/(j^2T).
\end{equation}
The limiting separatrix projects to
\[
 w_0(s)=2\tanh((s-\ii\pi/2)/2),\qquad
 \eta_0(w)=1-w^2/4,\qquad
 s_0(w)=\ii\pi/2+\log(1+w/2)-\log(1-w/2).
\]
The signs \(-,+\) refer to departure and arrival. In
\[
         |\re w|<1,\qquad \sigma w\notin(-\infty,0]
                     \quad(\sigma=-1,+1)
\]
use principal logarithms in \(s_0\). Its real part has
the sign of \(\re w\), and the horizontal route from the
corresponding end to \(s_0(w)\) misses the poles. In fact
\(-\pi/2<\im s_0<3\pi/2\) and \(\im s_0=\pi/2\)
only for real \(w\), where the slit retains the appropriate
side. Also \(|\re s_0|<\log3\), so the two starting
axis points stay well inside their local charts by the choice
of \(T_0\). On compact subsets the comparison along these
horizontal segments is uniform. The actual curves can be
inverted near \(s_0(w)\) since \(w_0'=\eta_0\ne0\) there,
and the inverse germs agree by uniqueness. Their ordinates
and inverse times converge with derivatives to
\(\eta_0,s_0\). For the lifts of \(T\) take arguments
in \((-2\pi,0)\) for departure and \((-\pi,\pi)\)
for arrival. In \(\widehat X=-2\ii\log(-w/2)\) take
\(\arg(-w)=\arg T+\pi\). These prescriptions agree on the
lower overlap, as is also seen at \(w=-2\ii\).

For either lift the forward step in \((T,\eta)\) satisfies
\begin{equation}\label{eq:inward-step}
 T'=T+\eta+o(1),\qquad
 \eta'=\eta+\frac{\eta^2-1+o(1)}{T}
 \quad (|T|\to\infty,\quad\delta|T|\to0,\quad|\eta|\le 3).
\end{equation}
The meaning of the two limits is uniform. A prescribed
error holds for \(R<|T|<a/\delta\) by taking \(R\) large,
\(a>0\) small and then \(N\) large. To verify this, set
\(Q_*=\Theta-\ii\ell(P_c)\). We have
\[
 \xi=t\ee^{-\ii Q_*},\quad |\xi|\asymp |T|^{-2/j},
 \qquad \ee^{-\ii jQ_*}=4\ee^{-\ii jQ_0}/(\delta T)^2 .
\]
The tilted graph is defined with margins and \(\im Q_*\to+\infty\).
Equation \eqref{eq:transition-mode} gives
\(T^2\widehat u(\Theta)\to2\ii/j^2\), also with its
differentiated bound \(\widehat u'=O(|T|^{-2})\) on fixed
angle disks. In the centered tilted step write \(A,C\)
as in \eqref{eq:area-slope}. Here \(A_I\to j,\ C_{II}\to0\)
since on those disks and a fixed action disk the tilted
step tends to a twist and the graph to \(\omega\). In
particular \(C_I(\Theta,0)=A_I(\Theta,0)\widehat u'(\Theta)
=O(|T|^{-2})\). Taylor expansion gives
\[
  T(\widehat X'-\widehat X)\longrightarrow -2\ii\eta,\qquad
  T^2 C(\Theta,-2\ii\eta/(j^2T))=2\ii/j^2+o(1).
\]
The first formula means that the difference of its sides
tends to zero for varying bounded \(\eta\).
Indeed \eqref{eq:polar} gives
\[
 T'=T\exp(\ii(\widehat X'-\widehat X)/2),\qquad
 \eta'=(T'/T)\eta+\ii j^2T'C/2 ,
\]
yielding \eqref{eq:inward-step}.
For the inverse, on relative disks in \(T\) and fixed
disks in \(\eta\) normalize the first coordinate by
\(|T|\) at the center. The displacement and its first
derivatives on trims are \(O(1/|T|)\). Inversion by
contraction and substitution give the two increments with
opposite signs. The small angular increment determines
the lift, continuing locally across a slit when necessary.
On compact pieces of the slit domains the same
inverse is obtained from \eqref{eq:reduced-field} by
uniqueness.

Here are details of the continuation, including the control
of time. They will also be useful for other poles. Put
\(z=\sigma T,\ L_0=a/\delta\) and use the step of sign
\(-\sigma\). In these variables write it as
\[
 (z,\eta)\longmapsto
 \left(z-\eta+e_1,\ \eta-(\eta^2-1)/z+e_2/z\right),\qquad |e_i|\le\tau .
\]
Choose \(\tau\) arbitrarily small first, increasing \(R\)
and decreasing \(a\) as needed. On the cap \(\re z>L_0\)
of the region
\begin{equation}\label{eq:inward-domain}
 \mathcal A=\{z=x+\ii y:
     x<5L_0/4,\quad |y|<(L_0+x)/8,\quad x+|y|/2>R\}
\end{equation}
the compact graphs supply an ordinate \(U\) and a clock
\(\chi=\sigma s/h\), using inverse time \(s\). They satisfy
\(|U-1|,|\chi'-1|<\tau\), since \(\delta/h\to1\) and
\(\eta_0(w)=1+O(a^2)\) there. The step decreases \(\chi\)
by one. The step estimates hold throughout the enlarged
domain since \(R/2<|z|<2L_0\), after choosing the margins
in \eqref{eq:inward-step} accordingly.

For clarity we describe the induction across this domain.
If \(|U-1|<10^{-5}\), the projected inward step \(P_0\)
satisfies \(|P_0(z)-z+1|<2\cdot10^{-5}\). Extend the
known region by moving its lower cut on \(x\) to the left
by \(1/2\) at a time. For each new \(z\) the disk of radius
\(1/64\) at \(z+1\) is in the old region. The gain of at
least \(63/64\) in real part absorbs the possible increase
in \(|y|\) in both sloping sides of \eqref{eq:inward-domain}.
For points near the far right cut keep the original cap.
On the concentric half disk the equation \(P_0(y_1)=z\)
has a unique solution by subtracting \(P_0-\id+1\) from
\(z+1\) and applying Cauchy's estimate. Take the new
ordinate from this step and set \(\chi(z)=\chi(y_1)-1\).
The same prescription on the overlaps agrees by uniqueness,
initially by the actual compact shifts. This also proves
the shift identity for any step remaining inside the region.

To close the induction, follow the sources \(y_b\) back to
the cap, \(y_0=z\). With \(s=|z|\),
\(|y_b|\asymp s+b\), since \(\re z>-s/2\),
\(|z+b|\ge(s+b)/2\) and \(|y_b-z-b|\le b/64\).
For \(\mathcal I=(\eta^2-1)/z^2\) the step gives
\[
       |\mathcal I'-\mathcal I|
                  \le C(\tau |z|^{-3}+|z|^{-4}).
\]
Indeed both numerator and denominator acquire the same
first-order factor \(1-2\eta/z\), with additive errors
in the numerator and relative errors in the denominator
of order \(O(\tau/|z|+|z|^{-2})\). Summing back to the
cap and multiplying by \(s^2\) bounds
\(|U^2-1|\le C(\tau+1/s)\). The new value lies on the
branch near one since it is \(O(1/|y_1|)\) from its
source. The bound improves the induction assumption
for small \(\tau\) and large \(R\).

The clock needs a summable error even when no power saving
is available in \eqref{eq:transition-mode}. Use
\[
 V=\id-P_0,\qquad
 V(P_0 y_1)-V(y_1)P_0'(y_1)=O(|y_1|^{-2}).
\]
This identity follows by expanding \(V\) at \(y_1\) to
first order. For the second derivative estimate work on
\[
 \mathcal A'=\{x<9L_0/8,\quad |y|<(L_0+x)/16,\quad
                              x+|y|/4>2R\}.
\]
Disks of small fixed relative radius here lie in \(\mathcal A\)
by the three margins, so the error follows from Cauchy's
estimate on the bounded \(V\). Sources remain in \(\mathcal A'\)
until reaching the cap. Differentiate the clock identity.
The multiplicative change of \(V\chi'\) is
\(V(P_0 y_1)/(V(y_1)P_0'(y_1))=1+O(|y_1|^{-2})\).
On the cap \(V\chi'=1+O(\tau)\), and the sum of the
errors is \(O(1/s)\). Also \(V=1+O(\tau+1/s)\) by the
ordinate estimate, so \(|\chi'-1|\le C(\tau+1/s)\). This bound too may be
made smaller than \(10^{-5}\).

Returning to \(T\), write \(S_\sigma(T)=U(\sigma T)\),
\(\psi_\sigma(T)=\sigma\chi(\sigma T)\). On
\begin{equation}\label{eq:op-sector}
 \Omega_\sigma(r)=\{|T|>r,\ \sigma\re T>-|\im T|/8\},
             \qquad |\delta T|<a/64,\qquad r\ge64R ,
\end{equation}
the ordinates are within \(10^{-5}\) of one and the clock
derivatives within \(10^{-5}\) of one. These sectors lie
in the trimmed domains in oriented coordinates.
The forward step carries each graph into itself with clock
increment one whenever the two arguments lie in the sector.
For the arrival graph use uniqueness of the inverse at the
source. The continued functions still agree with the compact
inverses on fixed annuli in \(w\) within these sectors. Join
such an annulus to the corresponding cap by the real segment
of the appropriate sign. A narrow connected open neighborhood
stays inside both domains, so the agreement follows by the
identity theorem.

\subsection{Why the two limiting graphs must separate}
\label{sub:opposite}

We first prove a fact about entire automorphisms. It will
be used at two different scales.
\begin{lemma}[Opposite ends]\label{lem:opposite}
Suppose \(G\) is a biholomorphic automorphism of \(\C^2\).
On the two untruncated sectors \(\Omega_\sigma(r)\) suppose
there are bounded injective holomorphic immersions
\(\Gamma_\sigma\), holomorphic clocks \(w_\sigma\)
and holomorphic steps \(P_\sigma\), with
\[
 |w_\sigma'-1|<10^{-3},\qquad |P_\sigma(T)-T-1|<10^{-3}
\]
throughout their respective sectors. Suppose
\[
 (\Gamma_\sigma,w_\sigma)(P_\sigma T)
      =(G\Gamma_\sigma(T),w_\sigma(T)+1)
\]
when both arguments are in the sector. The parametrizations
cannot have a common image germ.
\end{lemma}
\begin{proof}
A path along a radius and a circular arc at the smaller modulus
has length at most five times the chord between the two points
in the sector. This follows from the angular aperture being less
than \(3\pi/2\). Thus the clock is injective and differs,
after an additive constant, from the identity by at most
\(0.005|T|+O(1)\). For \(\sigma\re z>b\) with \(b\) large,
the disk of radius \(|z|/32\) at \(z\) lies in the sector.
Inverting the clock there by contraction gives a bounded
injective holomorphic immersion of that half-plane. At
adjacent arguments in a slightly smaller half-plane it
satisfies \(U_\sigma(z+1)=G U_\sigma(z)\), since the
projected step remains inside the sector by the disk
margin. Integer translation and the two entire maps
\(G,G^{-1}\) extend it to an entire immersion. Any two
inputs can be translated into the original half-plane
together, so it remains injective. By continuation
\(\Gamma_\sigma=U_\sigma\circ w_\sigma\).

Let \(\mathcal P\) be the closed set of pairs \((z,w)\)
with \(U_-(z)=U_+(w)\). At an accumulation pair invert
a regular component of \(U_+\) locally. The other component
then agrees by the identity theorem, using the distinct
first coordinates of the accumulating pairs. Thus the
derived set of \(\mathcal P\) is the graph of an injective
holomorphic function \(\varphi\) on an open set \(D_0\).
It is closed in \(\C^2\) and invariant under simultaneous
unit shifts, so \(D_0+1=D_0\) and
\(\varphi(z+1)=\varphi(z)+1\).

At any finite boundary point of \(D_0\) the modulus of
\(\varphi\) tends to infinity by closedness. On a small
disk extend \(1/\varphi\) by zero to the complement.
This continuous extension is holomorphic. Indeed, on the
open part it is injective into the unit disk, hence the
area integral of the square of its derivative is at most
\(\pi\). Extend the derivative by zero. On almost every
horizontal or vertical line it is integrable, and the
increment of the extension is its integral against
\(\dd z\). Sum over the open intervals on the line, using
continuity and zero at complementary endpoints. Fubini
then gives zero contour integral on almost every rectangle,
hence on every interior rectangle by continuity. Integration
along coordinate segments gives a local primitive. This
proves the assertion across the boundary.

The boundary point is therefore an isolated pole.
Two poles are impossible by injectivity, since both
punctured neighborhoods would cover all sufficiently large
values. Translation rules out one pole as well. If the
derived set is nonempty, \(D_0=\C\). An injective entire
function is affine. Indeed the reciprocal of
\(\varphi-\varphi(0)\) is bounded near infinity by openness
at zero and injectivity. Its removable value there must
be zero by Liouville. Thus \(\varphi\) is a polynomial,
and the shift gives \(\varphi(z)=z+c\).
Each half-plane bound for \(U_\sigma\) extends to any
parallel half-plane of the same orientation by a fixed
iterate of \(G^{\pm1}\) on a bounded set. Hence
\(U_-(z)=U_+(z+c)\) is bounded everywhere, contradicting
immersion. The derived set is empty.
\end{proof}

Apply the lemma after extracting simultaneous locally uniform
limits of \(S_\sigma,\psi_\sigma-\mathrm{const}\) on the
untruncated sectors by normality. Subtract the clock at a
fixed interior point for each sign. Derivative bounds give
compact bounds on the recentered clocks. To keep the angle
branch at the limit use
\begin{equation}\label{eq:half-root}
 z=\sqrt t\,\ee^{-\ii Q_*/2},\quad z^2=\xi,\qquad
 Tz^j=-2\ee^{-\ii jQ_0/2}/(j\sqrt\beta).
\end{equation}
In the original tilted action the two curves are
\[
   \Gamma_{\sigma,N}(T)=
       (z,\widehat p(\Theta)-2\ii S_\sigma(T)/(j^2T)).
\]
They are uniformly bounded on the sectors and holomorphic
with the specified lifts. Extract limits. The first coordinate
in \eqref{eq:half-root} proves injectivity and immersion
even when \(j=1\). In these variables the limiting forward
map is the entire automorphism
\begin{equation}\label{eq:entire-inner}
 G=J_0\circ(\mathcal B_0)^j,\qquad
 J_0(z,P)=(-z,P),\quad
 \mathcal B_0(z,P)=(z\ee^{-\ii(P+\bP(z^2))/2},P+\bP(z^2)).
\end{equation}
Indeed the \(j\) steps use \eqref{eq:tilted-primary} on a
fixed small range of \(|\xi|\) bounded away from zero on
each compact sector piece, by increasing \(r\) first.
The deck correction contributes the minus sign. To invert
a single step, undo the exponential at the new action and
then subtract the polynomial at the recovered abscissa.
The first coordinate stays nonzero for all the steps.
The projected \(T\)-step therefore converges by
\eqref{eq:half-root}. It is within \(10^{-3}\) of translation
by \eqref{eq:inward-step} and the graph estimates.
Pass the two shift identities to the limit wherever the
arguments stay in the sectors. Lemma~\ref{lem:opposite}
shows that the limiting ordinates differ somewhere on the
lower overlap. Otherwise the two lifted curves would agree
there because their angle branches agree there.
\subsection{Reading the lower bound at the real section}

We record the elementary rectangle argument independently.
\begin{lemma}[Transfer of a nonzero gap]\label{lem:rect}
Suppose \(H_0\to\infty\) and \(g\) is holomorphic near
\([0,1]+\ii[0,H_0]\), with
\(|g(z+1)-g(z)|\le|g(z)|/2\) near the left side.
If \(g(z+\ii H_0)\) converges locally uniformly on a
connected neighborhood of \([0,1]+\ii[-2,0]\) to a
holomorphic function not identically zero, then
\[
              \max_{[0,1]}|g|\ge \exp(-C H_0)
\]
for a fixed \(C\) and all sufficiently large members.
\end{lemma}
\begin{proof}
The quotient \(A(z)=g(z+1)/g(z)\) extends across zeros on
the seam and has \(|A-1|\le1/2\). Write
\(\alpha(y)=\arg A(\ii y)\) with \(|\alpha|\le\pi\) and
\(m(y)=\int_0^1\log|g(x+\ii y)|\,\dd x\). The mean is finite
and continuous, since a zero contributes an integral of a
logarithm of distance. Away from the zero heights,
\(m'(y)+\alpha(y)\) is a constant integral multiple of
\(2\pi\) by the Cauchy--Riemann equations. Crossing a zero
increases the constant by \(2\pi\) times its order. Indeed
a factor \(z-z_0\) contributes the integral of
\((y-y_0)/((x-x_0)^2+(y-y_0)^2)\) to the derivative.
At a side zero the jump is halved and there is the equal
zero on the other side. Thus \(m+\int_0^y\alpha\) is convex.
For \(0<y<H_0\) this gives
\[
  H_0m(y)\le (H_0-y)m(0)+ym(H_0)+2\pi y(H_0-y).
\]
Choose \(1<b<2\) so the limiting function has no zero
on the row at height \(-b\), possible by isolated zeros
and compactness. The means \(m(H_0-b)\) are bounded below
and \(m(H_0)\) bounded above. Substitution yields
\(m(0)\ge-C H_0\), as claimed.
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
 \begin{scope}[shift={(2.7,2.7)}]
 \fill[teal!10] (0,0) -- (97:2.28) arc[start angle=97,end angle=-97,radius=2.28] -- cycle;
 \fill[rust!13,opacity=.87] (0,0) -- (83:2.28) arc[start angle=83,end angle=277,radius=2.28] -- cycle;
 \fill[white] (0,0) circle (.46);
 \draw[ink!35] (0,0) circle (.46);
 \draw[teal,semithick] (97:2.28)--(97:.46) (-97:.46)--(-97:2.28);
 \draw[rust,semithick] (83:2.28)--(83:.46) (-83:.46)--(-83:2.28);
 \draw[ink!55,->] (-2.45,0)--(2.5,0) node[below] {\(\re T\)};
 \draw[ink!55,->] (0,-2.47)--(0,2.5) node[right] {\(\im T\)};
 \node[rust] at (-1.35,.54) {\(\Omega_-\)};
 \node[teal] at (1.35,.54) {\(\Omega_+\)};
 \draw[ink,very thick,->] (0,-2.27)--(0,-.94);
 \fill[ink] (0,-.89) circle (.05);
 \draw[ink!70] (.03,-.9)--(.65,-1.25);
 \node[ink,right] at (.52,-1.31) {\(-\ii R_2\)};
 \node[ink] at (-1.45,-.65) {\(S_--S_+\)};
 \end{scope}
 \draw[ink!50,->] (5.7,2.48) -- (7.17,2.48) node[pos=.5,above] {\(\psi_-\)};
 \begin{scope}[shift={(7.95,.4)}]
 \fill[teal!9] (0,0) rectangle (2.1,4.37);
 \draw[ink!55] (0,0) rectangle (2.1,4.37);
 \draw[teal,very thick] (0,4.37) -- (2.1,4.37);
 \draw[rust,very thick] (0,0)--(2.1,0);
 \draw[teal,dashed] (0,3.62)--(2.1,3.62);
 \draw[ink,->] (0,1.88)--(2.1,1.88) node[midway,above] {\(z\mapsto z+1\)};
 \node[ink,left] at (0,4.37) {\(\ii H_0\)};
 \node[ink,left] at (0,0) {\(0\)};
 \node[ink,right] at (2.1,0) {\(1\)};
 \node[teal,right,align=left] at (2.21,3.62) {zero-free row\\at \(H_0-b\)};
 \node[rust,below] at (1.05,-.02) {real flight};
 \end{scope}
\end{tikzpicture}
\caption{The lower overlap and the rectangle in departure time.
The top samples a fixed part of the two limiting graphs. The
logarithmic mean transports information to the real side.
The sector radii and the two scales in the rectangle are schematic.}
\label{fig:rect}
\end{figure}

We finish Proposition~\ref{prop:primary}. Take a sufficiently
large fixed \(R_2>4r\), and use the original, unshifted clock
to define \(c\in\R,H_0\in\R\) by
\[
            c+\ii hH_0=h\psi_-(-\ii R_2).
\]
For fixed \(0<\gamma<a/256\),
\(h\psi_-(-\ii\gamma/\delta)\to s_0(-\ii\gamma)\).
The change in the scaled clock along the intervening ray
is at most \(2h\gamma/\delta\). Letting \(\gamma\downarrow0\)
gives \(c\to0,\ hH_0\to\pi/2\).

On a neighborhood of the rectangle of
Lemma~\ref{lem:rect} take the outgoing point at time
\(s=c+h\zeta\). Near the top solve
\(\psi_-(T)=c/h+\zeta\) in the lower overlap. To verify
the domain, put \(\zeta=x+\ii(H_0-y)\). For
\(-2<x<3,\ -2<y<\gamma/\delta-R_2+1\)
use the disk centered at \(-\ii(R_2+y)\) of radius
\((R_2+y)/64\). Its double lies in both sectors.
At the center the residual is bounded by \(3+10^{-5}|y|\).
Subtracting \(\psi_- -\id\) from the target contracts the
disk into its inner half for large \(R_2\). The solutions
glue by uniqueness, with \(T(\ii H_0)=-\ii R_2\) and
\(|T'(\ii H_0)|\ge1/2\). Below this part use the actual
compact projection of \(Z_-(s)\) divided by \(\delta\).
At the join \(s\to\ii(\pi/2-\gamma)\) and
\(w_0(s)\to-2\ii\tan(\gamma/2)=-\ii\gamma+O(\gamma^3)\),
inside the specified scaled disk for small fixed \(\gamma\).
Agreement on compact annuli verifies the same inverse equation.
The rest of the compact path stays near the segment from
\(-2\ii\) to \(-2\ii\tan(\gamma/2)\), in both slit domains.

In the common coordinate form
\[
              g(\zeta)=S_-(T(\zeta))-S_+(T(\zeta)),
\]
with the compact inverses used for the remaining part.
For the forward step \((P_1,J_1)\) in \((T,\eta)\), the
outgoing image projects to \(T(\zeta+1)\) near the left
side by the clock identity and inverse uniqueness.
For both graphs the projected images stay in their domains,
including on the segment between the two ordinates.
Indeed in the sectors the projection moves by less than
three and we have relative disk margins. On the compact
part the step is \(\id+O(h)\) in \((w,\eta)\) with
derivatives, by \eqref{eq:reduced-field} conjugated by
the change preceding \eqref{eq:polar} on a fixed enlargement.
Both ordinates there tend to \(\eta_0(w)\). Integrating
in the ordinate gives \(g(\zeta+1)=A(\zeta)g(\zeta)\)
where \(A\) is the average of
\[
      (J_1)_\eta-S_+'(P_1)(P_1)_\eta
\]
along the joining segment. In the sector
\((P_1)_\eta=O(1),\ (J_1)_\eta=1+O(1/|T|)\) and
\(S_+'=O(1/|T|)\) by Cauchy's estimates. On the compact
part the same bounds hold with \(h\) in place of
\(1/|T|\), since \(\delta\sim h\). Thus
\(|A-1|\le1/2\) after increasing \(R_2\).

After extraction \(T(\zeta+\ii H_0)\) converges on
\((-1,2)+\ii(-3,1)\) into the lower overlap, with nonzero
derivative at zero. The limit of the translated gap there
is not identically zero by the open mapping theorem and
Lemma~\ref{lem:opposite}. On the bottom, at \(0\le x\le1\),
the point lies on the real departure arc at time
\(s=c+hx\to0\). Write \(B_{\mathrm{gap}}\) for the maximum
in \eqref{eq:flight-lower}. Even though \(c/h\) need
not be bounded, we have
\[
 |K_2(s,0)|=|G_2(c/h+x,0)|\le B_{\mathrm{gap}}.
\]
Indeed every shift by \(h\) in reducing \(s\) to \([0,h]\)
stays in the fixed time disk. Now \(K(s,0)\to0\) and
\(M_+\) has uniformly bounded derivatives there. Thus
\(M_-(s,0)=M_+K(s,0)\) is within \(C B_{\mathrm{gap}}\) of
\(M_+(K_1(s,0),0)\). The analytic function
\(\eta-S_+(w/\delta)\) in reduced coordinates has bounded
derivatives near the middle by the compact inversions.
It vanishes at this zero-energy arrival point. Hence
\(|g|\le C B_{\mathrm{gap}}\) on the bottom.
Lemma~\ref{lem:rect} gives \(B_{\mathrm{gap}}\ge\exp(-C'/h)\).
If no common constant worked, apply the extraction to
a sequence with \(B_{\mathrm{gap}}<\exp(-C_N/h)\) and \(C_N\to\infty\).
This proves \eqref{eq:flight-lower}, including exclusion of
zero splitting, and completes Proposition~\ref{prop:primary}
by the sampled passage with \(k=1\).

\guide{The two graph estimates are developed in
\file{HenonLocal/Elliptic}, in particular
\file{Twin.lean}, \file{HarmonicLimit.lean},
\file{ZeroAverage.lean} and \file{Modulation.lean}.
The continuation and the noncoincidence argument are in
\file{Inward}, \file{Opposite}, \file{Rectangle} and
\file{InnerGraph} under \file{HenonLocal}.
The assembled statement is
\lean{RobustPositiveEntropy.Elliptic.PrimarySequence.measurements}.
The formal proof uses ultrafilters for simultaneous limits.
The subsequence arguments above give the same existence
conclusions for the sequences used here.}

\section{Restoring flips without a prescribed harmonic}
\label{sec:unsigned}

Consider a polynomial automorphism \(F=(A,B)\) of \(\C^2\),
real on the real plane, with determinant one,
\(IFI=F^{-1}\) for \(I(x,y)=(x,-y)\), and
\begin{equation}\label{eq:restoring}
 F(0)=0,\qquad \diff_0 F=
 \begin{pmatrix}-1&-b\\0&-1\end{pmatrix},\qquad
 [x^2]B(x,0)=0,\quad [x^3]B(x,0)=v,\qquad b,v>0.
\end{equation}
\begin{proposition}\label{prop:restoring}
The real map \(F\) and its inverse have the point returns
\eqref{eq:point-return} at zero.
\end{proposition}
This will allow the same local entropy argument at every
finite doubling. The coefficients of the polynomials, and
their degrees, can vary from one doubling to the next.
We require no uniformity over those different maps.

\subsection{The weighted jet}

Scale \(x,y\) by \(s,s/b\), where \(s=(2bv)^{-1/2}\).
We keep the letter \(F\) for the conjugate in these units.
The scaling commutes with \(I\), and a constant linear
change of coordinates preserves point returns. Use
\(S_\sigma\) from Section~\ref{sec:flip}. The monomials have weights \(1,2\)
in position and velocity. Thus the scaled map is
\[
 -(X,Z)+\sigma(-Z+\nu X^2/2,X^3/2+B_1XZ)
                         +\sigma^2 E_\sigma(X,Z)
\]
with polynomial remainder. Write \(C_1,G_1\) for the
coefficients of \(X^3\) in the first component of \(E_0\)
and \(X^2Z\) in the second. The determinant at orders
one and two gives \(B_1=-\nu\) and
\(3C_1+G_1=3/2-\nu^2\), the latter by evaluation at
\((1,0)\). The horizontal cubic term in \(FIF=I\)
gives \(4C_1=1-\nu^2\), hence \(4G_1=3-\nu^2\).
The remaining terms in \(E_0\) are multiples of \(XZ\)
in the first component and of \(X^4,Z^2\) in the second.
All are even under \((X,Z)\mapsto(-X,-Z)\). Thus we have the
two identities preceding Section~\ref{sub:third-series}
for arbitrary real \(\nu\). The correction \(D_\nu\)
there gives \eqref{eq:raw-jet}. Use it in constructing
\eqref{eq:cut} and \eqref{eq:flip-crest} with
\(N=4m+1,\ \sigma=1/(2N)\), writing \(m\) in place
of \(n\) in those equations. The zero at the crest is
fixed by \(I\). On fixed regular boxes the match \(W\)
is defined by inversion, has determinant one, fixes
\((0,P)\), and obeys the deck law by uniqueness. The
proof of these facts on the regular region in
Section~\ref{sec:flip} precedes the use of any sign.

\subsection{Extracting a polynomial from an energy difference}
\label{sub:polynomial-signal}

We give the analytic argument once, in a form also used
at the quarter turn. The notation in this subsection is
local. Let \(t\) be a complex coordinate in which one
physical step of the map under study adds \(\ii\). The
overlap of two parametrizations contains bounded-width
neighborhoods of the interval
\[
                 M\le x=\re t\le L,\qquad L\to\infty .
\]
We take fixed margins about the interval, in particular
for \(-2\le\im t\le3\). One first fixes the required widths
and then takes \(M\) large enough. Let \(F_-,F_+\) denote the two parametrizations
in common time and energy coordinates \((s,e)\), with
input \((t,u)\), \(|u|\le1\). Suppose \(d_0=2\) or \(4\),
and assume uniformly in the overlap, with fixed margins,
\begin{align}
 s_\pm&=t+O(x^{-1/2}),&
 e_\pm&=e_0+D_0 u+O(x^{-d_0-3/2}),\label{eq:polar-accuracy}\\
 \det\diff F_\pm&=D_0(1+o(1)),&
 0&<D_0\to0 .\label{eq:polar-density}
\end{align}
Here the relative \(o(1)\) tends to zero as \(x\to\infty\),
uniformly for the small parameters under consideration.
Both maps advance under the same physical step in these
coordinates. On relative time disks of radius \(c x\)
and energy disks of radius \(c x^{-d_0}\) about the
nominal points at \(u=0\), the step has the estimates
\begin{equation}\label{eq:polar-step}
                 (s,e)\mapsto
     (s+\ii+O(x^{-2}),\ e+O(x^{-d_0-3})).
\end{equation}
We use such disks only for estimating the step. Fixed-width
rectangles suffice for \eqref{eq:polar-accuracy}.

Invert \(s_\pm(t,u)\) in \(t\) at fixed \(u\) on smaller
rectangles by contraction. Let \(v_\pm(s,u)\) be the
resulting energy and \(v_\pm^0(s)=v_\pm(s,0)\). Set
\[
  \Delta(t)=v_-^0(s_-(t,0))-v_+^0(s_-(t,0)).
\]
Then
\begin{equation}\label{eq:gap-change}
 |\Delta(t)|\le Cx^{-d_0-3/2},\qquad
 |\Delta(t+\ii)-\Delta(t)|\le C x^{-3}|\Delta(t)|.
\end{equation}
For the second estimate start at the same attained time.
By Cauchy's estimate on the relative energy disks the
increment in time changes by \(O(x^{d_0-2}|\Delta|)\)
and the energy increment by \(O(x^{-3}|\Delta|)\).
The derivative of \(v_+^0\) on the smaller fixed-width
rectangle is \(O(x^{-d_0-3/2})\). Adjusting the new
time on that graph thus costs \(O(x^{-7/2}|\Delta|)\).
Here the new point on the second graph is indeed obtained
by the indicated step. Its old input is the solution of
\(s_+(t',0)=s_-(t,0)\), with \(t'-t=O(x^{-1/2})\), and
the new one has input \(t'+\ii\) by the common advance.
This proves the relative bound, also at zeros.

Suppose, along a subsequence, there is a fixed \(M\)
as large as needed and a fixed interior point with
\(\re t>M\) at bounded distance from \(M\) where
\(|\Delta|\) is bounded below. It suffices to have such
a point after extraction for the sequence in use. We
may suppose \(0\le\im t\le1\), translating by a bounded
number of steps within the available margins if needed
and using \eqref{eq:gap-change}.
Let \(\Lambda=D_0 g\), where \(g>0,\ g\to0\), and suppose
\[
           \sup_{\re t=L,\ -1/4\le\im t\le5/4}|\Delta(t)|=o(\Lambda).
\]
It suffices that \(L^{-d_0-3/2}=o(\Lambda)\), by
\eqref{eq:gap-change}. There exist \(\rho\to0^+\), \(\Lambda\le C\rho\),
and a fixed polynomial \(\bP\ne0,\ \bP(0)=0\)
such that after further extraction
\begin{equation}\label{eq:normalized-signal}
 \frac{\Delta(t)}{\Lambda}=
    \bP\left(\frac{\exp(2\pi(M-t))}{\rho}\right)+o(1)
\end{equation}
uniformly when the argument is bounded,
\(M<\re t\le L-1\), and \(\im t\) is in a fixed
slightly enlarged unit interval.

To prove this, set \(t=L+\ii z\). The logarithm of
\(\Delta(t+\ii)/\Delta(t)\) on the seam extends at
zeros and is \(O(x^{-3})\) by \eqref{eq:gap-change}.
Indeed the quotient off the isolated zeros lies within
\(Cx^{-3}<1/2\) of one and has removable singularities.
The difference inverse used in \eqref{eq:frame-correction}
with exponent \(-2\) produces \(b(z)=O(x^{-2})\) whose
unit difference is that logarithm. It suffices to solve
on the cell \(-1/4<\re z<5/4\), with
\(M-1<L-\im z<L+1\), and identify translates
on \(|\re z|<1/4\). The function \(\ee^{-b(z)}\Delta(L+\ii z)\)
descends to a holomorphic function of
\(w=\exp(2\pi(M-t))\) on
\(\exp(-2\pi(L-M))\le |w|\le1\). Its outer bound is
constant and its inner bound \(o(\Lambda)\).
Its Laurent coefficients \(a_i\), \(i\ge1\), are bounded
by the outer bound. On \(x\le L-1\) the constant and
negative powers have sum \(o(\Lambda)\), by the inner
bound and a geometric series. At a fixed point of the
annulus away from the outer circle its modulus is
bounded below by assumption. Consequently some fixed
positive \(k\) has \(|a_k|>c>0\) on a subsequence,
by first truncating the geometric tail. Choose \(\rho\)
by
\[
               \sum_{i=1}^k |a_i|\rho^i=\Lambda .
\]
Thus \(c\rho^k\le\Lambda\le C\rho\). The vector of
coefficients \(a_i\rho^i/\Lambda\), \(1\le i\le k\),
has a limit along a subsequence, of sum of absolute
values one. The higher powers on \(|w|\le C_0\rho\)
contribute \(O_{C_0}(\rho)\) after division. Since
\(x\to\infty\) there, the factor \(\ee^{-b}\) tends
to one. This proves \eqref{eq:normalized-signal} and
explains why the retained signal can have several terms.

\paragraph{From the signal to the full transition.}
Parameterize the transverse input by \(u=gP\).
In the common chart use the coordinates
\((s,(e-v_+^0(s))/\Lambda)\). The derivative of
\(v_\pm(s,u)\) in \(u\) is
\(\det\diff F_\pm/\partial_t s_\pm\).
By \eqref{eq:polar-density} and the first estimate
of \eqref{eq:polar-accuracy} it equals \(D_0(1+o(1))\).
At bounded \(P\) the incoming parametrization is thus
\((t,P)+o(1)\). The outgoing parametrization is
\[
              (t,\ P+\bP(w/\rho))+o(1).
\]
For the latter use \eqref{eq:normalized-signal} at the
input time solving \(s_-(t',0)=s_-(t,gP)\).
Since \(t'-t=o(1)\), this changes \(w/\rho\) by \(o(1)\)
on every bounded range. The enlarged boxes allow inversion
of the incoming parametrization with derivative near the
identity. This gives a holomorphic matching map with the
displayed asymptotic, unique in a fixed small neighborhood
of the predicted value. Equality of physical points is the
matching equation, by local injectivity of the common chart.
When the two physical area densities agree exactly the
transition has determinant one. It commutes with unit
advance on overlapping lifts by uniqueness, since the
polynomial argument is unchanged. This permits periodization
from a cell with margins. More precisely, work first on a slightly smaller time cell with
\(x\le L-2\) and on any fixed box in \(P,w/\rho\). The small
displacement of the time coordinate leaves the new arguments
inside the enlarged cell. Enlarge the action box by a bound
for the polynomial before solving the matching equation.
All these inversions use only fixed margins, so uniqueness
also identifies the solutions on overlaps of fixed boxes.

If the reference height is \(Y\to\infty\), put
\begin{equation}\label{eq:signal-scale}
 t=Y+\ii\Theta/(2\pi),\qquad
 \eps=\exp(2\pi(M-Y))/\rho .
\end{equation}
Then \(w/\rho=\eps\ee^{-\ii\Theta}\). Suppose
\(Y/\log N\to\infty\) and \(\Lambda^{-1}\) grows at most
polynomially in \(N\). Since \(\Lambda\le C\rho\),
\(\eps N^k\to0\) for every fixed \(k\). The lower and
upper bounds for \(x\) on the collar of
\eqref{eq:tilted-primary} are \(M+(2\pi)^{-1}\log(1/\rho)\)
and \(Y+(K/2\pi)\log N\). Thus if
\((L-Y)/\log N\to\infty\), as for the flip below,
the comparison covers the entire collar uniformly.
In Section~\ref{sec:resonance} it will cover the upper
part, with a separate comparison extending the match
down to the real domain. The physical lift is obtained by undoing the
specified shear, with the match on fixed boxes selected by
the same local uniqueness.

\subsection{The two parametrizations at a restoring flip}

Here \(d_0=4\), and the quantities in the preceding argument are
\[
 \begin{gathered}
   L=\frac{27}{200\sigma},\qquad Y=\frac1{8\sigma},\qquad
   E=E_c+\sqrt\sigma\,u,\qquad
   e_0=\sigma^4 E_c,\quad D_0=\sigma^4\sqrt\sigma,\\
   g=\lambda\sqrt\sigma,\qquad \Lambda=\lambda\sigma^5,\qquad
   \ell(P)=\pi(1/4-L(E_c+\lambda\sigma P))/\sigma .
 \end{gathered}
\]
In this display \(L(E)\) denotes the oscillator quarter period,
distinguished by its argument from the upper endpoint \(L\)
of the time interval. The two physical parametrizations are
\(\Phi^u,\Phi^s\) from Section~\ref{sec:flip}, with
\[
             z=\ii L(E)/\sigma-2\ii t,\qquad
             p_0=u/(\lambda\sqrt\sigma).
\]
Thus \(t\mapsto t+\ii\) represents \(F^2\). Both Jacobians in
\((t,u)\) are \(-2\ii D_0\). At \(u=gP\) the formula
\eqref{eq:signal-scale} is equivalent to \(\Theta=Q+\ii\ell(P)\),
and \(\ell(P)\to P/2\).

For the common coordinate map use the oscillator itself at
physical energy \(e\), time \(\ii L(e)-2\ii s\) from its
maximum, followed by \(D_\nu\). Its determinant is
\(-2\ii\). This description at positive \(e\) extends through
energy zero. Indeed the reciprocal solution at the pole
has initial values \(0,\ii/2\), and its equation
\(w''=4e w^3\) is regular there. Near \(s=1\) the
profile depends holomorphically on \(e\) near zero,
with first coordinate \(1/s\) at energy zero before the
correction. The exact rescaling of the uncorrected profile
uses \((s,e)\mapsto(s/x,x^4 e)\) and the physical
scales \((x^{-1},x^{-2})\). On the compact interval
\(0\le \sigma x\le 3/20\), the relevant scaled energies
at \(s/x=1\) run along \(e'=(\sigma x)^4 E_*\).
For positive \(e'\) the time displacement \(2\) from the
pole is strictly between zero and \(2L(e')\), with
\(L(e')\ge5/3\). The imaginary orbit is regular there
by reflection at the maximum. Local solutions agree on
the overlaps by continuation from the pole. Their common
determinant at zero energy follows by continuity from
positive energies. The compact interval, including zero,
therefore has uniform local inverse neighborhoods. The scaled correction \(D_\nu\) has
coefficient \(\nu/x\), harmless for large \(x\).

For \(\sigma x\) separated from zero the error of the
two physical parametrizations in these scaled units
is \(O(x^{-2})\) by the regular comparison in \eqref{eq:cut}
and \(c(E)=L(E)-\sigma/2+O(\sigma^2)\). When
\(\sigma x\) is small use the horizontal continuation
leading to \eqref{eq:primary-bounds}, with
\(\zeta=-2\ii t\) measured from the moving pole.
Only the polynomial error estimates of that argument
are used. They hold on a fixed energy neighborhood with
the moving pole as origin. In particular, after the change
to \(t\), one uses \(b=|\re(-2\ii t)|\) in the horizontal
comparison and freezes the weight at \(b=2x+O(1)\).
The remaining \(O(x)\) steps cost at most a bounded factor. In scaled units the same
\(O(x^{-2})\) error follows from the respective errors
\(O(x^{-3}),O(x^{-4})\) in physical units. Inversion on
the compact set now gives errors \(O(1/x),O(x^{-6})\)
in \(s,e\), which imply \eqref{eq:polar-accuracy}.
Uniqueness glues the small inverse branches.
The determinant gives \eqref{eq:polar-density} exactly,
since \(x\) is held fixed when inverting near a point and
the chart in unscaled \((s,e)\) is independent of \(x\).
The step in the scaled variables has error \(O(x^{-3})\)
from the two-date flow by \eqref{eq:raw-jet} with
\(\sigma\) there replaced by \(1/x\). This flow advances
the first common coordinate by \(\ii\) and preserves the
second. On the fixed scaled neighborhoods the inverse
costs \(O(1)\). On unscaling we recover errors
\(O(x^{-2}),O(x^{-7})\) as in \eqref{eq:polar-step},
on disks of radii \(c x,c x^{-4}\).

\paragraph{Nonvanishing at a fixed height.}
Put \(t=\ii z_1\) and keep \(u=0\). The horizontal
comparison towards the pole gives bounds for the outgoing
and incoming physical parametrizations respectively on
compact subsets exhausting
\[
       |\im z_1|+\sigma_1\re z_1>R,\qquad
       \sigma_1\re z_1>-|\im z_1|/2,\qquad \sigma_1=-1,+1 .
\]
Here \(\sigma_1\) is a sign, independent of the mesh.
In fact the two errors are \(O(|z_1|^{-3})\) and
\(O(|z_1|^{-4})\) componentwise, compared to the corrected
oscillator at displacement \(2z_1\), by freezing the
horizontal weights as in Section~\ref{sec:flip}.
After extraction the limit on either domain is bounded,
has the exact shift by \(F^2\) and its first coordinate
\(X\) satisfies
\[
                   1/X=\ii z_1+O(1).
\]
This follows from the pole residue and \(D_\nu=\id+O(X^2)\)
in the first coordinate. On a smaller sector of the form
\eqref{eq:op-sector}, taken without the upper bound, the
derivative of the error is \(O(1/|z_1|)\) by Cauchy.
The path estimate in Lemma~\ref{lem:opposite} gives
injectivity and immersion on increasing \(R\).
The same lemma with the identity clock excludes a
common image germ.

If the energy differences tended to zero at every point
of an open fixed patch in the lower overlap, the attained
time inversions would identify the two limiting images
there. Indeed the inversions are uniformly regular by
\eqref{eq:polar-accuracy} and the common coordinate
chart has a local inverse there. This contradicts the last
paragraph. Thus after extraction there is a fixed nonzero
observation as required in Section~\ref{sub:polynomial-signal}.
One may take the patch one or two units to the right
of \(M\), with \(0<\im t<1\). At the other end
\(L^{-11/2}=O(\sigma^{11/2})=o(\Lambda)\). This reasoning will also
apply below when another holomorphic function of the
physical coordinates recovers \(\ii z_1\) up to bounded
error.

We now have \eqref{eq:tilted-primary}. On fixed physical
boxes the predicted output of the tilted match approaches
the input, and it agrees with the original match by the
unique inversion near the crest. More explicitly, the original
match changes the phase and action by \(O(\sigma)\) by the
regular comparison, and its tilted change still tends to
zero. Both solve the same physical equation in the same
inverse patch. The physical chart \(Y\) of
\eqref{eq:primary-advance}, composed with \(T_{-H/2}\)
on the right, gives \eqref{eq:primary-laws} with \(n=2\).
For \(|Q|\le\pi N\) the argument of \(C_\sigma\) is
within \([-1/2,1/2]+O(\sigma)\) on the real time axis,
a regular compact interval. More precisely the time is
\(\sigma(Q-H(P)/2)/\pi\), and \(\sigma N=1/2\).
Thus the whole real band
shrinks to zero and the fixed-box injectivity follows
from the original section. Proposition~\ref{prop:primary}
applies. Conjugating by \(I\) gives the inverse assertion
and proves Proposition~\ref{prop:restoring}.

\guide{The weighted jet computation for the physical charts
is in \file{HenonProof/Universal}. The unsigned argument
is in \file{HenonProof/Fold}, culminating in
\lean{Henon.Fold.primary} and \lean{Henon.Fold.flips_at}.
The finite polynomial extraction uses
\file{HenonLocal/Travel/Spectrum}. The hypotheses of
\eqref{eq:restoring} will be obtained at the end of each
finite sweep in Section~\ref{sec:cascade}.}

\section{The degenerate quarter turn at zero}
\label{sec:zero}

For \(a=0\) the linear rotation at the origin has order
four. The radial and angular leading terms of the return
are of the same degree and there is a degeneracy on the
axes. We construct the data of Proposition~\ref{prop:primary}
directly, with \(n=4\). The varying units in the first
part of the passage will be important.

\subsection{A model with an error of third order}

Write \(A=H_0,\ G=A^4,\ R(x,y)=(x,-y-x^2)\) and
\(S=A R\). Then \(R,S\) reverse \(G\), \(S^2=R^2=\id\),
and \(S\) fixes the curve \(y=-x-x^2\). In auxiliary
coordinates \(u,v\) take energy and velocity field
\begin{equation}\label{eq:quarter-flow}
 e=(uv)^2+u^6/12,\qquad
        (\dot u,\dot v)=(-2u^2v,\ 2uv^2+u^5/2).
\end{equation}
The dot denotes time in units of one step of \(G\).
For \(e>0\) the branch with \(u>0\) and \(v=0\)
at time zero satisfies
\[
 u^3=\sqrt{12e}\,\operatorname{sech}(6\sqrt e\,s),
 \qquad uv=\sqrt e\tanh(6\sqrt e\,s).
\]
Use the following rational correction followed by two
area-preserving shears, denoting the whole map by \(B_0\).
\begin{equation}\label{eq:quarter-correction}
 \begin{aligned}
 U&=u-u^4/8-5v^4/(144u),&
 V&=v+u^3v/2-v^5/(144u^2),\\
 x&=U-V^2/2,& y&=V-x^2/2 .
 \end{aligned}
\end{equation}
It carries \((u,-v)\) to \(R(x,y)\). In particular
\(u\) must stay away from zero in the coordinates in which
we estimate the error.

For positive units \(u_0,v_0\) set
\[
 a=u_0^2/v_0,\quad b=v_0^2/u_0,\quad t_0=ab=u_0v_0,\qquad
 (u,v)=(u_0 X,v_0 Y).
\]
The symbol \(a\) in this calculation is a scale. The map
\(H_0\) remains fixed. Let \(B_{a,b}\) denote the correction
in these units. Replace \(u^4,u^3v\) in the first line
of \eqref{eq:quarter-correction} by \(a^2b X^4,a^2b X^3Y\)
in the corresponding scaled formulas, and the two terms
with denominators by \(b^2Y^4/X,b^2Y^5/X^2\), keeping
their coefficients. The two half-shears have respective
coefficients \(b,a\). The scaled map for \(A^2\) is
\[
    (X,Y)\mapsto (\bar X,-Y-a\bar X^2),\qquad
                      \bar X=-X-bY^2 .
\]
Write \(G_{a,b}\) for the square of this map. Let \(\phi^a\)
be the flow with velocity
\((-2X^2Y,2XY^2+a^2 X^5/2)\), at time \(t_0\)
for one model date. On compact scaled domains with
\(X\ne0\), \(a\) and \(b/a\) bounded, one has
\begin{equation}\label{eq:quarter-error}
 G_{a,b}B_{a,b}=B_{a,b}\phi^a_{t_0}+O(t_0^3).
\end{equation}
The estimate holds with fixed derivatives on smaller
domains. Here are polynomial details to check the
cancellations. By changing the two units by \(X,X^{-1}\)
one reduces the input to \((1,z)\), \(z=XY\), and
changes \(a,b\) by factors \(X^3,X^{-3}\).
The Taylor point of the flow through second order is
\[
 \begin{aligned}
 x_*&=1+t_0 c,\qquad c=-2z+t_0(2z^2-a^2/2),\\
 y_*&=z+t_0(2z^2+a^2/2)+t_0^2(2z^3-3a^2z/2).
 \end{aligned}
\]
Put \(b=a d\), so \(t_0=a^2d\). In evaluating \(B_{a,b}\)
at the Taylor point replace \(1/x_*\) by
\(1-t_0 c+t_0^2 r\). For both components of
\(G_{a,b}B_{a,b}(1,z)-B_{a,b}(x_*,y_*)\) the following
finite calculation gives zero.
\begin{enumerate}[label=\arabic*.]
\item Work in \(\Q[a,d,z,r]\). After each addition or
multiplication discard a monomial \(a^i d^j z^k r^l\)
if \(i\ge6\) and \(j\ge3\).
\item For each evaluation of \(B_{a,b}\) compute \(U,V\)
first, then \(X_1=U-bV^2/2,\ Y_1=V-aX_1^2/2\).
On the first side repeat
\((X_1,Y_1)\gets(-X_1-bY_1^2,-Y_1-a(X_1+bY_1^2)^2)\)
twice. Subtract the second side.
\end{enumerate}
This is reduction modulo the single monomial \(a^6d^3\).
Taking \(r=c^2/x_*\) gives the true reciprocal and a
bounded remainder. Taylor's formula for the bounded flow
on a larger compact set completes \eqref{eq:quarter-error}.
The use of the rational terms in \eqref{eq:quarter-correction}
permits the same calculation even when the two units are equal.

\subsection{A symmetric section and a long approach}

For small positive \(h\) define
\begin{equation}\label{eq:zero-data}
 \begin{aligned}
 D_h&=\log(48/h),\qquad \alpha=l^2,\qquad e=h^2\alpha,\\
 c(l)&=(D_h-\log l)/(12hl)-1/8,\qquad
                    Y(l)=\pi/(12hl)
 \end{aligned}
\end{equation}
near \(l=1\). For \(W=hw\) put
\(p=\sqrt l\exp(2l(W+h/8))\).
In the initial units \(u_0=v_0=\sqrt h\) use the map
\[
 \begin{aligned}
 d_1&=a^2p^6/(48l^2),\qquad
 X=p(1+d_1)^{-1/3},\qquad
 Y=l(d_1-1)/((1+d_1)X),\\
                       \mathcal D_{a,b}(p,l)&=B_{a,b}(X,Y).
 \end{aligned}
\]
The pair before \(B_{a,b}\) has energy \((XY)^2+a^2X^6/12=l^2\),
determinant \(-1/p\) in \((p,l)\), and follows the scaled
flow under \(p\mapsto p\exp(2l t_0)\).
In the initial units \(a=b=\sqrt h\) this parametrizes
\eqref{eq:quarter-flow} at time \(w-c(l)\).
We use it as a trial section for \(G\).

We detail the symmetry correction because the shift by \(1/8\)
in \eqref{eq:zero-data} is relevant at this accuracy.
Write \(r=\sqrt h,\ g=\sqrt l\exp(2lW),\
k=\sqrt l\exp(-2lW)\), so \(gk=l\).
In the initial units the trial section tends to \((g,-k)\),
injective near a thin vertical column
\(|\re W|\le 1/50,\ |\im W|\le 0.52\)
with \(\alpha\) near one. Equality fixes \(l\) by the
product, and then fixes \(W\) since the imaginary length
is less than the logarithmic period. Its limiting Jacobian
in \(W,\alpha\) is \(-1\). The two shears in \(B_{r,r}\)
have determinant one. The corrections of orders \(r^2,r^3\)
before them are divergence free, so the determinant is
\(-1+O(h^2)\) for the trial section.

In the first line of the correction let
\((U,V)=a_1(r,t,g,k)\) use \(p=g\exp(gkt/4)\),
\(d_1=t p^6/(48l^2)\) and the coefficients \(rt,t\)
in place of \(a^2 b,b^2\). Let \((U',V')=a_1(r,t,k,g)\).
The horizontal reflection error after the two shears
at \(t=r^2\) is the value there of
\[
     U'+V+\tfrac r2(U^2-(V')^2)-\tfrac t2UV^2
                                       +\tfrac{rt}{8}V^4 .
\]
At \(t=0\) it vanishes, and its derivative there is
\(-r^2(g^5/8+g^2k^3/2)\) by substitution. Thus it is
\(O(r^4)\) at \(t=r^2\). The vertical error has the same
bound by swapping \(g,k\) and using the formula
\(S(x,y)=(-y-x^2,-x-(-y-x^2)^2)\) in scaled units
with the two quadratic coefficients replaced by \(r\).
The step error is \(O(h^3)\) by \eqref{eq:quarter-error}.

Apply the section construction of \eqref{eq:cut} with
step \(h\) in \(W\). The trial map is uniformly regular,
the true step and inverse in scaled units are
\(\id+O(h)\) on fixed boxes by the explicit square,
and the midpoint correction enforcing the reflection is
\(O(h^2)\) with derivatives on smaller columns. The
same difference equation and area correction therefore
produce an exact section \(C_h(w,\alpha)\) in physical units
satisfying
\begin{equation}\label{eq:zero-cut}
 G C_h(w,\alpha)=C_h(w+1,\alpha),\qquad
 S C_h(w,\alpha)=C_h(-w,\alpha),\qquad
           \det\diff_{w,\alpha} C_h=-h^2 .
\end{equation}
The section is real holomorphic for \(|h\im w|<1/2\),
\(|\alpha-1|<1/200\), and injective in the initial
column with \(|h\re w|<1/50\).
In the units of \eqref{eq:cut} take
\(\sigma=h/4\), time \(W/2\) and energy \(E_*+2(1-\alpha)\).
The strip of half-height \(0.26\), the column of half-width
\(0.01\) and the energy disk of radius \(0.01\) contain the
indicated domains. The input determinant is \(-h\), and
the physical scaling contributes a further factor \(h\).
Integer translates extend the section
across the entire horizontal strip. Its error in the initial
units, on the column needed below, is \(O(h^2)\).

We next follow integer steps from \(|\re W|\le Kh\),
\(-1/20\le\im W\le2/5,\ |l-1|\le Kh\), with \(K\)
fixed. Stop the first part at
\[
            j_*=\left\lfloor (D_h/12-1)/h\right\rfloor .
\]
Use units \(u_j=\sqrt h\exp(2hj),\ v_j=\sqrt h\exp(-2hj)\)
at date \(j\). Thus \(a_j=\sqrt h\exp(6hj)\le\sqrt{48}\ee^{-6}\),
\(b_j=h/a_j\le\sqrt h\), \(b_j/a_j\le1\).
The normalized input evolves ideally as
\[
                  (p,l)\longmapsto(p\exp(2(l-1)h),l).
\]
The subtracted one is the change of units. The ideal \(p\)'s
stay close to the compact arc \(\exp(2\ii\im W)\),
and \(l\to1\). The coordinate maps have uniform local
inversion radii on slightly larger sets. Indeed the
denominator \(1+d_1\) is away from the cut, the first
map has determinant \(-1/p\), and \(B_{a_j,b_j}\)
is close to the vertical half-shear of coefficient \(a_j\)
as \(b_j\to0\). The actual one-step errors in \(p,l\)
are therefore \(O(h^3)\) by \eqref{eq:quarter-error}.
Write \(X_j\) for the relative error in \(p\) and \(Y_j\)
for the absolute error in \(l\). With the initial
\(O(h^2)\) error and a fixed \(C\) one obtains
\[
 \begin{aligned}
   Y_j&\le C h^2+C j h^3,\\
   X_j&\le C h^2+j(8h(C h^2+C j h^3)+2C h^3).
 \end{aligned}
\]
For the second inequality divide by the ideal factor
at each step. The new error is bounded by the preceding
one plus \(8hY_j+2C h^3\) as long as both are \(\le1/8\).
The displayed majorants are \(O(h^2(1+D_h)^2)\),
closing the induction. All physical points on this part
tend uniformly to zero.

\subsection{The coordinate through zero energy}

Now put \(T=Y(l)+\ii(w-c(l))\), advancing by \(\ii\).
Define
\[
\begin{gathered}
 D(T,e)=\frac{\sin(6T\sqrt e)}{\sqrt e},\qquad
 N(T,e)=\cos(6T\sqrt e),\\
 u=\sqrt[3]{\ii}\sqrt[3]{\frac{\sqrt{12}}{\ii D(T,e)}},
       \qquad uv=\ii N(T,e)/D(T,e).
\end{gathered}
\]
The entire power series in \(e\) define \(D,N\) at zero.
Use principal cube roots on the cut \(\ii D\notin(-\infty,0]\).
The time derivative in \(T\) is \(-\ii\) times the field
in \eqref{eq:quarter-flow}. The energy identity and
the two derivatives give determinant \(\ii\) in \(T,e\).
Use \(B_0(u,v)\) as the physical coordinate. With
\(r_0>0\) and units \(r_0^{-1/3},r_0^{-2/3}\),
the same formula takes arguments \(T/r_0,r_0^2 e\)
and correction \(B_{1,1/r_0}\).

For explicit agreement at the change of units, let
\(\chi=6h j_*-D_h/2\in[-7,-5]\). If \(p_*,l_*\) are
the incoming normalized label and frequency, the new
coordinates at the join are
\[
  hT=\frac{\pi/2+\ii(\chi+3\log p_*-\log l_*)}{6l_*},
               \qquad e=h^2l_*^2.
\]
Indeed \(a_{j_*}=2\sqrt{12}\exp\chi\).
Substitute the formula for \(hT\) in \(D,N\) and use
\(\sin(\pi/2+\ii z)=\cosh z\). The cubes and products
agree with the incoming formulas. The determination of
the root agrees at real positive \(p_*,l_*\) and continues
over the relevant set. In fact
\(-1/5<\im\log p_*<1\), \(\log l_*=o(1)\), and the
argument of the dominant exponential in the hyperbolic
cosine lies strictly between \(-\pi\) and \(\pi/2\)
with margins here. This keeps \(D\) off the forbidden
positive imaginary ray. The join errors are consequently
\(O(h(1+D_h)^2)\) in \(T\) and \(O(h^4(1+D_h)^2)\) in \(e\).

Set \(\mathcal R=|\re T|-\im T\). From the join continue
up to any date with
\[
  \mathcal R\ge R_*,\quad \im T\le|\re T|/2,\quad
  |6h\re T|\le3,\quad h\im T\ge-1/2
\]
for fixed large \(R_*\). These inequalities refer to the
nominal final point. On the intervening segment
\(h\mathcal R\le8\), \(\mathcal R\) decreases by one
per step, and the first three inequalities persist.
The scaled arguments \(T/\mathcal R,\mathcal R^2 e\)
stay in a compact regular set with fixed margins.
To see this take \(r_0=\mathcal R\) and pass first to the
limiting real frequency \(l=1\). The first argument has
radius \( |\re(T/r_0)|-\im(T/r_0)=1\), with
\(\im T\le|\re T|/2\). If \(\re T\ne0\), the real part
of the sine divided by the frequency has the sign of
\(\re T\) because \(|6h\re T|\le3<\pi\). If \(\re T=0\),
the imaginary part is strictly negative. The same tests at
frequency zero follow from \(D(T,0)=6T\). Compactness
gives the margins for \(l\) near one. At \(1/r_0=0\)
the remaining correction is a vertical half-shear, so
the inverses are uniform.

In these coordinates \eqref{eq:quarter-error} gives
a time error \(O(\mathcal R^{-2})\) and an energy error
\(O(\mathcal R^{-5})\) by inverting in scaled units.
The nominal evolution is translation. Hence the total
errors from the join up to the current date are bounded by
\begin{equation}\label{eq:quarter-track}
  \sqrt h+C/\mathcal R,\qquad
          (\sqrt h+C/\mathcal R)/\mathcal R^3
\end{equation}
respectively. Sum the inverse powers over the decreasing
radii and use \(h\mathcal R\le8\) at the join.
In scaled coordinates these estimates prevent exit from
the enlarged set by increasing \(R_*\). They hold also on
every shorter segment after the join.
\subsection{The impulse and the count of physical steps}

Use \(u_1\) as the small transverse variable, with
\(\alpha=1+h u_1,\ l=\sqrt\alpha\). For complex \(T\)
in the overlap take the two physical points
\begin{equation}\label{eq:quarter-faces}
 \begin{aligned}
   \mathcal X_-(T,u_1)&=C_h(c(l)+\ii(Y(l)-T),\alpha),\\
   \mathcal X_+(T,u_1)&=R C_h(c(l)-\ii(Y(l)-T),\alpha).
 \end{aligned}
\end{equation}
Their Jacobians are both \(\ii h^3\), and they advance
by \(G\) under \(T\mapsto T+\ii\). Take
\[
             d_0=2,\quad L=3/(10h),\quad Y=Y(1),\quad
             D_0=h^3,\quad e_0=h^2 .
\]
For \(M\le\re T\le L\) with fixed margins and \(\im T\)
bounded, the first argument in the first line of
\eqref{eq:quarter-faces} minus a nonnegative integer
has real part in \([0,1)\), and its imaginary part
multiplied by \(h\) is between \(-1/20\) and \(2/5\).
Hence \eqref{eq:quarter-track} applies. It applies also
to the other point by complex conjugation and \(R\).
On the positive real side the common physical coordinate
satisfies \(B_0(u(\bar T,\bar e),v(\bar T,\bar e))=
 R\overline{B_0(u(T,e),v(T,e))}\) by the choice of
roots. Thus the two determinations of the common coordinate
agree on the overlap. Both physical points can be inverted
there using the same branch.
The uniform inversions there can be made using
the compact interval of scaled arguments
\((1,r^2)\), \(0\le r\le0.31\), where \(D\) is positive.
Since \(h x\le0.301\), \(x=\re T\), the estimates
\eqref{eq:quarter-track} imply \eqref{eq:polar-accuracy}.
In scaled units the determinant of \(B_{1,1/x}\)
tends to one by convergence to a shear. Dividing the
physical determinants by the common coordinate determinant
gives \eqref{eq:polar-density}. Equation \eqref{eq:polar-step}
is the one-step estimate just used in the induction.

For fixed \(T=\ii z_1\) on the outgoing sector
\(\Omega_-(r)\) with \(r\) large, the flight conditions
hold eventually, on compact sets with margins. In fact
\(\im T=\re z_1<|\re T|/8\) and the initial scaled
imaginary part approaches \(\pi/12\). For the incoming
sector use the reflected branch. The physical curves
at \(u_1=0\) have bounded limits after extraction, with
first coordinate \(X\) satisfying
\[
                        \frac{\sqrt{12}}{6X^3}=T+O(1).
\]
Indeed the time and energy errors in the limit are
\(O(1/\mathcal R),O(\mathcal R^{-4})\).
At scaled energy zero the identity follows for the
uncorrected coordinate from \(D(T,0)=6T\). The error
from the scaled correction to its first coordinate
is \(O(1/\mathcal R)\). The same equation holds after
reflection, which preserves that coordinate. Cauchy's
estimate on slightly smaller sectors again gives injective
immersions. The argument with Lemma~\ref{lem:opposite}
in Section~\ref{sec:unsigned} supplies the fixed nonzero
observation, with the identity clock and automorphism \(G\).

Choose \(h\downarrow0\) by \(c(1)=m\) for successive
large positive integers \(m\), possible by strict decrease
and divergence of \(D_h/(12h)-1/8\) at zero. Put
\[
 \begin{gathered}
 N=8m+1,\quad g=\frac{6}{\pi(1+D_h)},\quad
 \Lambda=h^3g,\quad u_1=gP,\\
 H_0(P)=4\pi(m-c(l)),\quad
 \ell(P)=2\pi(Y(1)-Y(l)).
 \end{gathered}
\]
Here \(H_0(P)\) denotes a scalar twist, distinct from
the plane map \(A\). Differentiation in \(\alpha\)
at one gives \(c_\alpha=-(1+D_h)/(24h)\).
Thus \(H_0(P)=P+o(1),\ \ell(P)=o(1)\) on fixed disks.
Also \(L^{-7/2}=o(\Lambda)\) and \(Y,L-Y\) both grow
faster than \(\log N\). Apply
Section~\ref{sub:polynomial-signal} with
\(T=Y(1)+\ii\Theta/(2\pi)=Y(l)+\ii Q/(2\pi)\).
This gives the tilted polynomial limit and the physical
match \(W_0\) on fixed boxes, with \(W_0=\id+o(1)\).
In physical variables its equation is
\[
 C_h(c(l)+Q/(2\pi),\alpha)
               = R C_h(c(l')-Q'/(2\pi),\alpha'),
                   \qquad (Q',P')=W_0(Q,P).
\]
By uniqueness it is real and reversed by
\(J(Q,P)=(-Q,P)\). Reality also follows by solving in
a neighborhood of the real crest using \eqref{eq:quarter-track}.
The midpoint map \((\id+W_0)/2\) is invertible on
smaller boxes. Its inverse at \((0,P)\) is
\((\theta(P),P)\), because \(JW_0\) preserves this
midpoint fiber and hence fixes its unique point. Thus
\(\theta=o(1)\) and \(W_0(\theta(P),P)=(-\theta(P),P)\).
Put
\[
 W=T_\theta W_0 T_\theta,\qquad H=H_0-2\theta,\qquad
 \Phi_0(Q,P)=C_h(c(l)-m+Q/(2\pi),\alpha),\quad
                          \Phi=\Phi_0 T_\theta .
\]
Now \(W\) fixes the required line and its tilted limit is
unchanged, since the two new twists commute with the
tilt and tend to the identity. For the upper range take
the match with a fixed enlargement of the polynomial
argument before restricting to \(|\eps\ee^{-\ii\Theta}|<1\).

The deck law is \eqref{eq:zero-cut}. For the other law
write \(A^{8m+1}=G^m A G^m\). The first \(G^m\)
takes \(\Phi_0\) to the left side of the matching equation.
The middle \(A\) changes \(R\) on the right to \(S\),
which negates the time in \(C_h\). The last \(G^m\)
therefore produces \(\Phi_0 T_{H_0} W_0\). The two
centering shifts give \(\Phi T_H W\) as required.
The chart has determinant \(-h^3g/(2\pi)\ne0\) and is
injective on fixed real boxes by the column estimate.

It remains to control the growing real band. There the
time in \(C_h\) has modulus at most \(2m+O(1)\).
Up to \(m+O(1)\) the uniform smallness follows from the
first part of the approach and \eqref{eq:quarter-track},
since on the real flight the radius after the join is
at least \(c_0/h\) for a fixed \(c_0>0\). Use \(S\)
for negative times. For a time between \(m\) and
\(2m+O(1)\), write it as \(m+t+j\), \(0\le t<1\),
\(0\le j\le m+O(1)\). Express the point at \(m+t\)
by the matching equation with bounded input. Since
\(G^j R=R G^{-j}\), the new time is
\(c(l')-Q'/(2\pi)-j\), of modulus at most \(m+O(1)\)
and with bounded new action. This proves smallness of
the whole band. We have verified every hypothesis of
Proposition~\ref{prop:primary}. Reversal by \(R\)
gives the inverse point returns. With
Proposition~\ref{prop:punctured} this proves the
assertion of A1 at zero.

\guide{The correction and flight are in \file{HenonProof/Quarter},
including \file{Jet.lean} and \file{Flight.lean}. The analytic
comparison and real return are in \file{Horn}, \file{Match}
and \file{Landing} under \file{HenonProof}.
See \lean{Henon.Quarter.Horn.primary},
\lean{Henon.Quarter.points} and \lean{Henon.hole_zero_at}.
The scalar polynomial calculation is generated by
\file{tools/quarter.py} and verified by ring identities
in Lean.}

\section{An elliptic return with no reflection hypothesis}
\label{sec:resonance}

We give the local result needed at the dense set of
parameters for A2 and at the rational turns in A1.
Identify a real oriented coordinate plane with \(\C\),
\(z=x+\ii y\). On complexification write
\(z_1=(x+\ii y)/\sqrt2,\ z_2=(x-\ii y)/\sqrt2\),
so \(z_1,z_2\) are now independent. Use
\[
 I=z_1z_2,\qquad J=z_1^q+z_2^q,\qquad K=\ii(z_1^q-z_2^q).
\]
For the Hamiltonian convention \(X_H=(H_y,-H_x)\) put
\(\{f,H\}=\dd f(X_H)\). Then
\(\dd x\wedge\dd y=\ii\,\dd z_1\wedge\dd z_2\),
\(\{z_1,z_2\}=-\ii\).

\begin{proposition}[Resonant jet]\label{prop:resonant}
Let \(A\) be a biholomorphic automorphism of \(\C^2\),
real on the real plane, fixing zero and with Jacobian one.
In an analytic real chart of constant determinant \(1\)
or \(-1\), suppose the linear map is multiplication by
a primitive \(q\)-th root \(\zeta\), \(q\ge5\). A further
determinant-one change tangent to the identity gives,
for a real polynomial \(P\) with \(P(0)=0\) and \(b\in\C\),
\begin{equation}\label{eq:jet}
 A(z)=\zeta\big(\ee^{\ii P(|z|^2)}z+\ii b\,\bar z^{q-1}\big)
                       +O(|z|^q).
\end{equation}
If \(P'(0)b\ne0\), both real directions of \(A\)
have point returns \eqref{eq:point-return} at zero.
\end{proposition}

Only one germ is used at a time. The entire continuation
enters in separating two curves at the end of the proof.
The coordinate changes and the orbits needed in the real
plane stay in local charts.

\subsection{An even Hamiltonian to any fixed precision}

A homogeneous difference of order \(s-1\), \(s\ge3\),
between two area-preserving maps tangent to the identity
has zero divergence. This follows by comparing the
determinants at degree \(s-2\). If \(V\) is this difference,
\(V=X_U\) for \(U=(yV_1-xV_2)/s\) by Euler's identity.
Let \(R_\zeta\) be rotation by \(\zeta\) and \(\bar U\)
the average over the rotation group. The equation
\[
          \psi-\psi\circ R_\zeta=-(U-\bar U)
\]
is solved by taking
\(\psi_{k,l}=-U_{k,l}/(1-\zeta^{k-l})\)
in the monomial \(z_1^k z_2^l\) when \(q\nmid k-l\)
and taking zero on the kernel. The coefficients preserve
reality. Right composition of the current chart by the
time-one map of \(X_\psi\) removes precisely those
unaveraged terms at degree \(s-1\), after stripping the
rotation from the map. Indeed the precomposition contributes
\(X_\psi\), the postcomposition \(-X_{\psi\circ R_\zeta}\).
Here \(V\) denotes the current stripped map minus its
approximating time-one map, in the first degree where
they can differ. We start with the zero Hamiltonian.
The average can be added to the current Hamiltonian.
The leading change of the time-one map under this addition
is \(X_{\bar U}\), by the integrated flow equation since
the field has vanishing linear part. All these flows
exist on small complex balls by contraction of the integral
equation. The determinant stays one by the divergence
equation.

Up to Hamiltonian degree \(q\) the only invariant terms
are radial powers and the pair \(z_1^q,z_2^q\).
Radial flows give exactly the exponential in \eqref{eq:jet},
and the last pair contributes the displayed complex
coefficient. This proves the first assertion. Replacing
\(z\) by \(\bar z\) changes \((\zeta,P,b)\) to
\((\bar\zeta,-P,-\bar b)\). Composing the chart on the right by
\(z\mapsto\nu z\) changes the current \(b\) to
\(b\nu^{-q}\), so we take \(\nu^q=b/|b|\).
We may therefore use \(P'(0)<0,\ b>0\).
The Hamiltonian through this order has radial part
\(-\int_0^I P(2v)\,\dd v\) and angular part \(-\beta J/2\),
where \(\beta=2^{q/2}b/q\). Indeed in the first complex coordinate the angular
field is \(\ii q\beta z_2^{q-1}/2\), and the radial field
is \(\ii P(2I)z_1\). After multiplication by \(\sqrt2\)
the first gives the coefficient \(\ii b\) of \(\bar z^{q-1}\).
The mixed terms in the integrated field are of order at
least \(q+1\). In particular with
\(\tau=-2P'(0)>0\) its leading terms are
\(\tau I^2/2-\beta J/2\).

We need a model whose own reflection is exact to carry
out the travel calculation. The original map need have
no such reflection. Continue the finite induction to
arbitrarily high order, making the invariant Hamiltonian
even under \(z_1\leftrightarrow z_2\) after each step.
Here is the additional correction. An invariant polynomial
has the form \(U(I,J)+K V(I,J)\), since common powers
of \(I\) can be removed first and \(K^2=4I^q-J^2\).
Suppose the current even part is \(H(I,J)\) with
\(H_J(0,0)=-\beta/2\), and the new odd part \(K V\)
is homogeneous of degree \(s>q\) in \(x,y\).
Use \((I,H)\) as coordinates in the two scalar arguments.
In these variables define a real analytic generator
\(\chi\) by \(\chi(0,H)=0\) and
\[
             \left.\partial_I\chi\right|_H
                         =\frac{V(I,J)}{q H_J(I,J)} .
\]
The equation is solved by substituting \(J=J(I,H)\)
from the implicit function theorem, integrating from zero
at fixed \(H\), and then restoring \(H=H(I,J)\).
Since \(\{I,J\}=qK\), we have
\(\{H,\chi\}=-qK H_J\,\partial_I|_H\chi=-KV\).
The generator has order at least four in \(x,y\) as
\(V(0,0)=0\). It commutes with the rotation through
its flow. Its higher brackets with \(H\) beyond the
first have degree at least \(s+2\), as does its first
bracket with \(KV\). Thus right composition by its
time-one flow removes the odd part to the required
order. In particular it introduces no lower-degree
terms, even if its own degree is low. One may use a
sufficiently long Taylor polynomial in \(I,H\) in this
construction. It is important to hold
the full current \(H\) fixed in this integration.
The identity for pullback of a Hamiltonian by a canonical
chart follows by contraction with the area form.

In particular, to any prescribed finite order \(k\)
there is a chart \(\Psi\), retaining the chosen linear
part, and a real polynomial
\begin{equation}\label{eq:even-model}
 H(I,J)=\tau I^2/2-\beta J/2+O(I^3,IJ,J^2),\qquad
        A_m=\Psi R_\zeta\phi_H^1\Psi^{-1}
\end{equation}
such that \(A^l-A_m^l=O(\|z\|^k)\) for every fixed
integer \(l\), with a constant depending on \(l\).
Here \(O(I^3,IJ,J^2)\) denotes the polynomial ideal.
The word estimate follows by composition and inversion
with bounded local derivatives. For the inverse germ the
jet in \eqref{eq:jet} has data
\((\zeta^{-1},-P,-b)\), by substitution and \(\zeta^q=1\).
It suffices to prove the forward assertion.

We shall use \(\Psi\) in complexified coordinates as
well, measuring its determinant in the two Cartesian
coordinates before and after the change. All estimates for either direction are estimates
of a fixed finite interpolation, with the order chosen
before the flight parameter tends to zero. There is
no claim of convergence of the formal normal form.
\subsection{The real orbit and an imaginary travel time}

Write \(\zeta=\exp(2\pi\ii p/q)\), and let \(1\le a<q\)
satisfy \(pa\equiv1\bmod q\). Throughout this proof set
\[
 \begin{gathered}
 G=A^q,\qquad G_m=A_m^q,\qquad N=q m+a,\quad m\to\infty
                           \ \text{through even integers},\\
 \nu=q/2,\quad \gamma=1/\nu,\quad C_*=\tau/\beta,\quad
 \alpha=\nu\tau,\quad \omega=2\pi/q,\quad b_0=\pi/\alpha=\omega/\tau .
 \end{gathered}
\]
We use \(H\) for the Hamiltonian of \eqref{eq:even-model}
and \(H_N\) for the horizontal displacement in
Section~\ref{sec:elliptic}. Set \(E=H(r,0)\) for small positive
\(r\), allowing also a narrow complex sector about this ray.
The implicit equation \(H(I,J)=E\) gives
\[
 J=J_E(I)=(I-r)\big(C_*(I+r)+O((|r|+|I|)^2)\big).
\]
In polar variables \(z_1=\sqrt I\,\ee^{\ii\theta}\), let
\(\delta=r^{\nu-2}\), \(y=\delta\cos(q\theta)\).
Substitute \(I=rU,\ J=2r^2 y U^\nu\) and divide the equation
by \(r^2\). The divided left side is analytic near
\(r=y=0,\ U=1\), with derivative \(\tau\) in \(U\).
Denote that derivative at the solution by \(v(r,y)\).
At \(y=0\) the solution is identically one. The derivative
in \(U\) of the divided Hamiltonian at fixed \(\theta\)
is \(1/r\) times its derivative in the action. Since
\(\dd x\wedge\dd y=\dd I\wedge\dd\theta\), we obtain
\[
 U=1+y(C_*^{-1}+O(|r|+|y|)),\qquad
          -\dot\theta=r v(r,y),\qquad v(0,0)=\tau .
\]
In particular \(I_\pm=rU(r,\pm\delta)\) have
\(J_E(I_\pm)=\pm2 I_\pm^\nu\), with
\[
       I_+-I_-=2r\delta C_*^{-1}(1+O(|r|+|\delta|)).
\]

Let \(B(w,E)\) be the image by \(\Psi\) of the solution from
\((I_-,\pi/q)\) at elapsed time \(w+a/2\), and \(c(E)\) the
date \(w\) at which it reaches \((I_+,0)\) before applying
\(\Psi\). The next equal time interval takes it to
\((I_-,-\pi/q)\), by the even dependence of the speed on
\(\theta\). This last point is \(R_\zeta^{-a}\) of the
starting point. Thus rotation by \(\zeta^{-a}\) on this
arc adds \(2c(E)+a\) to the elapsed time, and the flow
part of \(A_m^{-a}\) subtracts \(a\). Since the flow
commutes with the rotation,
\begin{equation}\label{eq:ray-identities}
 \begin{split}
 A_m^{-a} B(w,E)&= B(w+2c(E),E),\\
 G_m B(w,E)&=B(w+q,E),\qquad
      \det(B_w,B_E)=\sigma,\quad \sigma=\det\diff\Psi\in\{1,-1\}.
 \end{split}
\end{equation}
For the determinant use \(\dd H(\partial_E)=1\) along the
parametrization before applying \(\Psi\). The real travel time is
\begin{equation}\label{eq:ray-date}
 2c(E)+a=\frac2r\int_0^{\pi/q}
       \frac{\dd\theta}{v(r,\delta\cos(q\theta))}
                 = b_0/r+O(1).
\end{equation}
All odd powers of \(\delta\) integrate to zero, and
\(\delta^2=r^{q-4}\). Thus the remainder is analytic at zero,
even for \(q=5\). Invert the reciprocal to find
\[
  2c(E_c)=qm,\qquad E_c=H(r_c,0),\qquad r_c=b_0/N+O(N^{-2}).
\]
On \(|E-E_c|<N^{-3}\log N\), inversion in \(\sqrt E\) gives
\(r-r_c=O(N^{-2}\log N)\). We reserve fixed fractions of
this disk for estimates.

Measure \(s=w-c(E)\) from the second ray. Before applying
\(\Psi\), Hamilton's equations give
\begin{equation}\label{eq:ray-field}
 \dot I=\ii q H_J(z_1^q-z_2^q),\qquad
 (\log z_1)^{\displaystyle\cdot}=
          -\ii(H_I+q I^{q-1}z_1^{-q}H_J).
\end{equation}
For real \(r\) and \(s\) going up the imaginary axis,
both \(z_i\) remain real. At \(s=0\) their logarithmic
derivatives in imaginary time are \(r v(r,\delta)>0\)
and its negative, respectively. Follow the branch
\(2z_1^q=J_E+\sqrt{J_E^2-4I^q}\) from \(I_+\) to a fixed
small \(I_0>0\). Indeed \(J_E\mp2I^\nu\) both increase there
by \(J_E'=2C_*I+O((r+I)^2)\), and \(H_J<0\).
Along this branch \(I\) has derivative
\(-qH_J\sqrt{J_E^2-4I^q}>0\) in imaginary time after
leaving the simple turning point \(I_+\). The section
is chosen within the germ. Define the height
and the remaining time by
\begin{equation}\label{eq:ray-height}
 Y(E)=\int_{I_+}^{I_0}
  \frac{\dd I}{-qH_J(I,J_E(I))\sqrt{J_E(I)^2-4I^q}},\quad
       t=Y(E)+\ii s,\qquad Y_c=Y(E_c).
\end{equation}
We shall translate by this exact height. To control its
variation we need the estimate
\begin{equation}\label{eq:ray-asymptotic}
              rY(E)=\frac{1}{2\alpha}\log(4C_*/r^{\nu-2})+o(1).
\end{equation}

To prove it on the sector, integrate over the segment to
\(I_0\). With \(S_0=|I|+|r|\) the divided differences of
\(J_E(I)\mp2I^\nu\) from \(I_\pm\) are
\(C_*(I+r)(1+O(S_0^{1/2}))\). This follows by integrating
the derivatives and using \(|I_\pm-r|=O(|r|^{3/2})\).
The sector can be taken so narrow that
\[
 |I+r|\asymp S_0,\qquad
 |I-I_-|\asymp |I-I_+|+|r\delta|.
\]
Take the square roots positive on the real segment and
continue them from there. This gives holomorphy, since
in the segment parameter the only singularity is an
integrable inverse square root, locally uniformly in
nonzero \(r\).
The integrand equals
\[
       \frac{1+O(S_0^{1/2})}
       {\alpha(I+r)\sqrt{(I-I_+)(I-I_-)}}.
\]
After multiplication by \(r\) the error costs
\(O(|r|^{1/2}(1+\log(1/|r|)))\), by integrating the
inverse square root of \(x(x+|r\delta|)\) in
\(x=|I-I_+|\) and using
\(|r| S_0^{-1/2}\le |r|^{1/2}\). The substitution
\(\sqrt{(I-I_+)/(I-I_-)}\) evaluates the leading integral
before multiplication as
\[
 \frac1{\alpha\sqrt{(r+I_+)(r+I_-)}}
  \log\frac{(\sqrt{A_0}+\sqrt{B_0})^2}{A_0-B_0},\qquad
 \begin{array}{l}
  A_0=(r+I_+)(I_0-I_-),\\
  B_0=(r+I_-)(I_0-I_+).
 \end{array}
\]
The numerator inside the logarithm is \(8r I_0(1+O(|r|^{1/2}))\)
and the denominator \((I_0+r)(I_+-I_-)\). This proves
\eqref{eq:ray-asymptotic}. Cauchy estimates on relative
disks now give \(\dd Y/\dd r=O(|r|^{-2}\log(1/|r|))\)
and \(Y(E)-Y_c=O(\log^2 N)\) on the energy disk.
For later use, on this disk
\[
  |Y'(E)|=O(N^3\log N),\qquad
  |c'(E)|=O(N^3),\qquad |c''(E)|=O(N^5)
\]
by \(\dd E/\dd r=\tau r+O(r^2)\) and
\eqref{eq:ray-date}.
\subsection{Three overlapping continuations}

We describe the upper continuation. Conjugate inputs and outputs
give the lower one. All three regions below admit fixed margins.
The reason for using the two rays is now visible. At the height
of interest the initial chart is still regular. Its two
translates approach a singularity from opposite directions.

\paragraph{Initial motion.}
Put \(\xi=\log(z_1/\sqrt r)\), \(I=rU\), so
\(z_2=\sqrt r\,U\ee^{-\xi}\). For fixed large \(C_1\)
and then sufficiently large \(C_2\), take
\[
 -C_1\le\re\xi\le ((\nu-2)/q)\log(1/|r|)-C_2,\qquad
                 |\im\xi|\le C_1 .
\]
The substitution \(J=r^\nu(\ee^{q\xi}+U^q\ee^{-q\xi})\)
in the divided equation gives
\[
 \tau(U^2-1)/2+O(e_1)=0,\qquad
 e_1=|r|+|r|^{\nu-2}(|\ee^{q\xi}|+|\ee^{-q\xi}|),
\]
including a derivative in \(U\) near one. Hence \(U=1+O(e_1)\)
and \(\dot\xi=-\ii\tau r(1+O(e_1))\) by \eqref{eq:ray-field}.
Integrate the reciprocal horizontally and then vertically
from \(\log(I_+/r)/2\). Each exponential costs at most a fixed
multiple of its endpoint sizes. We obtain
\[
       -\ii\tau r s=\xi+O_{C_1}(|r|(1+|\xi|)+e_1)
\]
with derivative error \(O(e_1)\). Invert by contraction on
small fixed disks centered at the linear guess. For
small \(c_1>0\) with \(3c_1<b_0/2\) take
\(C_1>\tau(b_0/2+2c_1)+2\), then \(C_2\) large so
that the error and its derivative are small on the
indicated rectangle. Since \((r-r_c)s=o(1)\) in the range
below, \eqref{eq:ray-asymptotic} gives, for fixed large
\(C_3\), the region
\begin{equation}\label{eq:ray-low}
        |\re s|\le(b_0/2+2c_1)/r_c,\qquad
        0\le\im s\le Y_c-C_3/r_c.
\end{equation}
Indeed \(\tau r_cY_c=((\nu-2)/q)\log(1/r_c)+O(1)\),
so increasing \(C_3\) leaves a fixed margin at the
right edge of the \(\xi\) rectangle. The same argument
permits \(\im s\ge -C\log N\) at the bottom for any fixed
\(C\). Here \(\sqrt{|r|}\lesssim |z_1|\lesssim |r|^\gamma\),
\(|z_2|\lesssim\sqrt{|r|}\) and \(|I|\lesssim|r|\).

\paragraph{Time on the scale \(1/r\).}
In \(v=rt,\ Z=z_1/r^\gamma,\ U=I/r\) the fields and the
energy equation converge on compact sets of \(U,Z,1/Z\) to
\[
       (\log Z)'=-\tau U,\qquad U'=-\alpha Z^q/C_*,
       \qquad Z^q=C_*(U^2-1),
\]
where primes denote \(v\)-derivatives. Indeed
\(\dd s/\dd v=-\ii/r\), \(z_1^q=r^2 Z^q\) and
\(z_2^q=r^{q-2}U^q/Z^q\). The solution selected is
\begin{equation}\label{eq:ray-scaled}
         U=\coth(\alpha v),\qquad
         Z=C_*^{1/q}\sinh(\alpha v)^{-\gamma}
\end{equation}
with positive branch on the right real ray. In fact on the
increasing branch \(t\) equals the remaining integral in
\eqref{eq:ray-height} from \(I\) to \(I_0\). For fixed \(U>1\)
the substitution \(I=rx\) gives
\[
                  rt\longrightarrow
             \int_U^\infty\frac{\dd x}{\alpha(x^2-1)}.
\]
On compact intervals this follows by uniform convergence,
since \(-q H_J\to q\beta/2\),
\(J_E(rx)/r^2\to C_*(x^2-1)\) and \(q>4\).
The tail above \(B\gg1\) is \(O(1/B)\) by the lower
bound of order \(|I|^2\) for the denominator. For complex
\(r\) in the sector follow its ray with a final arc at
radius \(I_0\), of scaled cost \(O(|r|)\). The same bounds
permit deformation, including a short initial segment
near the chosen \(U\). Inversion and the growing root
give \eqref{eq:ray-scaled} locally.

Continue on compact parts of the rectangle
\[
          -c_1\le\re v\le C_3+2,\qquad
                    |\im v|\le b_0/2+3c_1
\]
avoiding zero, going above and below zero from the right
on separate branches. The next zeros of the hyperbolic sine
are \(\pm\ii b_0\). On compact path families of bounded
length the limiting states \(U,Z,1/Z\) remain bounded.
Convergence of the fields with bounded derivatives on
enlargements gives continuation and convergence by solving
the integral equation on successive small disks. Choose
each radius times a derivative bound below \(1/2\), and
radius times the field bound below the margin. A finite
subdivision of a homotopy into such disks proves agreement
on homotopic paths. Agreement with \eqref{eq:ray-low}
follows on the right overlap by the real integral and then
analytic uniqueness. The state bounds of \eqref{eq:ray-low}
persist on these compact parts, including at \(U=0\).

\paragraph{Large time with \(rt\) small.}
Now take energy \(e\) independent and use \(Z_0=1/I\).
The function \(Z_0^2 J_e(1/Z_0)\) is analytic in
\(1/Z_0,eZ_0^2\) near zero with constant term \(C_*\).
Indeed substitute \(J_e=I^2 U_0\), divide the implicit
equation by \(I^2\) and solve for \(U_0\) using the
derivative \(-\beta/2\).
In the square of the scaled radical one subtracts
\(4Z_0^{4-q}\), so the radical has the same leading constant.
Integrate the remaining time from \(Z_0=1/I_0\) along
radii and arcs of bounded lifted argument, keeping
\(|e|\,|Z_0|^2\) small. Work on the logarithmic cover
and fix the determination real on the positive ray for
real energies. The integral is single valued there since
its derivative is holomorphic on the corresponding strip
in \(\log Z_0\). Then
\[
 \frac{\dd t}{\dd Z_0}
  =\alpha^{-1}(1+O(|Z_0|^{-1}+|e|\,|Z_0|^2)),\qquad
 t=Z_0/\alpha+O(1+\log|Z_0|+|e|\,|Z_0|^3).
\]
For \(T=|t|\) large, \(|\arg t|\le3\pi/2\) with spare
angle and \(|e|T^2<c_e\) sufficiently small, subtract
\(\alpha\) times the residual on small relative disks at
\(\alpha t\). This contracts into the disk. We have
\begin{equation}\label{eq:ray-end}
 \begin{split}
 Z_0/(\alpha t)&=1+O((1+\log T)/T+|e|T^2),\\
 z_1&= C_*^{1/q}Z_0^{-\gamma}
      (1+O(|Z_0|^{-1}+|e|\,|Z_0|^2)),\qquad
 z_2=1/(Z_0 z_1).
 \end{split}
\end{equation}
Call the resulting model state after \(\Psi\) \(X_m(t,e)\).
It is holomorphic through \(e=0\) and independent of \(N\).
For \(e=E\) this region reaches \(T\le c_2/r_c\) for small
fixed \(c_2>0\). On the annular overlap in \(v\) the real
integral and continuation give agreement with the respective
determinations of the preceding region. In particular
\(G_m\) advances \(t\) by \(\ii q\) on segments with margins.
On the whole region
\begin{equation}\label{eq:ray-jac}
      \det\diff_{t,e}X_m=-\ii\sigma,\qquad
                    X_m(t,e)=O(T^{-\gamma}).
\end{equation}
For the first identity use \eqref{eq:ray-identities} and
continue in \(e\). Equivalently the time derivative before
applying \(\Psi\) is \(-\ii X_H\), whereas differentiating
the Hamiltonian along the energy derivative gives one. Relative disks cost \(O(T^{-1})\) per
time derivative and \(O(T^2)\) per energy derivative.

As a consequence \(B(w,E)\) is holomorphic on
\begin{equation}\label{eq:ray-tube}
          |\re w|<c_3 N,\qquad |\im w|<Y_c+c_3 N
\end{equation}
for some \(c_3>0\), with states \(O(N^{-\gamma})\).
In the upper part beyond \eqref{eq:ray-low},
\[
 v=r_c(Y_c-\im w)+\ii(r_c\re w-b_0/2)+o(1).
\]
Taking \(b_0 c_3<c_1/4\) keeps this in a compact regular
region of \eqref{eq:ray-scaled}. For \(B(w+2c(E),E)\) the
imaginary offset is \(+b_0/2\), so the path goes above
zero. Near real dates the first inversion allows
\(O(\log N)\) changes in imaginary time in either direction.
The two identities in \eqref{eq:ray-identities} therefore
continue on the tube by uniqueness, restricting to overlaps
for the shift. All fixed germs take small inputs there.
\subsection{The actual translation and its error}

On \eqref{eq:ray-tube}, \(G B(w,E)-B(w+q,E)=O(N^{-k\gamma})\).
We rectify the shift on a single cell and propagate by \(G\).
We give the power losses to justify this procedure even
where the Jacobian in the final coordinates is small.

On trims, Cauchy bounds for the first two derivatives of
\(B\) are \(O(N^3),O(N^6)\), respectively. Cofactors bound
the inverse differential by \(O(N^3)\). On balls of radius
\(N^{-12}\) preconditioning by the center inverse differential
makes the derivative within \(O(N^{-3})\) of the identity.
Thus there is a unique local inverse on image balls of
radius \(c'N^{-15}\) with \(c'\) small. For \(k\gamma>20\)
we obtain the holomorphic displacement
\[
 GB(v)=B(v+(q,0)+\mathcal A(v)),\qquad v=(w,E),\qquad
 \|\mathcal A\|=O(N^{3-k\gamma}),\quad
 \|\diff\mathcal A\|=O(N^{6-k\gamma}),
\]
by uniqueness near translation and then Cauchy estimates.

Fix \(b>12,\ k\gamma>b+12\). Seek
\(B\circ(\id+h)\) on \(|\re w|<3q/4\), with the shift
equation on the overlap
\[
 h(w+q/2,E)-h(w-q/2,E)=
 \mathcal A\big((w-q/2,E)+h(w-q/2,E)\big),\qquad |\re w|<q/4 .
\]
The difference inverse of \eqref{eq:cut} in \(w/q\),
averaged only with its conjugate, costs \(O(N\log N)\)
by \eqref{eq:ray-asymptotic}. It contracts the resulting
equation on the sup ball \(\|h\|\le N^{-b}\) of holomorphic
corrections. Retain fixed fractions of the excess height
over \(Y_c\) and of the energy radius. The Jacobian divided
by \(\sigma\) is \(q\)-periodic by the shift equation, and
equals \(1+O(N^{3-b})\) by the chain rule. If \(j\) denotes
this ratio, change the energy coordinate to
\(E_c+\int_{E_c}^E j(w,e)\,\dd e\), inverting by contraction
on trimmed disks. Its displacement is \(O(N^{-b}\log N)\).
The integral depends holomorphically on \(w\) and is
unchanged by \(w\mapsto w+q\) on the overlap. Thus
composition on the right with the inverse change rectifies
the determinant and preserves the shift law. The resulting
real holomorphic chart \(\mathcal C\) satisfies
\begin{equation}\label{eq:ray-cut}
 \begin{gathered}
  \mathcal C(w+q,E)=G\mathcal C(w,E),\qquad
  \det(\mathcal C_w,\mathcal C_E)=\sigma,\qquad
  \mathcal C-B=O(N^{6-b}),\\
        |\re w|<5q/8,\qquad |\im w|<Y_c+c_3 N/2
 \end{gathered}
\end{equation}
with the first equality on overlaps. It extends along
horizontal paths by using the actual word \(G^j\) at
\(w-qj\), the overlap identity giving agreement.

\paragraph{Control along the paths.}
In \eqref{eq:ray-low} and on the compact parts of
\eqref{eq:ray-scaled} away from zero, use fixed small
boxes in \((\log z_1,I/|r|)\) with local logarithms.
On fixed enlargements
\[
 |z_1|^q=O(|r|^2),\quad |z_2|^q=O(|r|^\nu),\quad
 |I^{q-1}z_1^{-q}|=O(|r|^{\nu-1}).
\]
The field in \eqref{eq:ray-field} and its derivative on
trims are \(O(1/N)\). Conversion of physical errors into the
boxes costs \(O(N)\) by \(|z_1|\gtrsim\sqrt{|r|}\).
Conversion back is bounded. Thus the defects for
\(G^{\pm1}\) relative to \(G_m^{\pm1}\), including a derivative,
are \(O(N^{1-k\gamma})\). Indeed the model flows stay
in the enlargements for the fixed time steps and Cauchy
estimates apply to the errors there. The variational equation
gives a Lipschitz factor at most \(1+C/N\) for either
true step. Over \(O(N)\) steps the accumulated error in
these coordinates is \(O(N^{2-k\gamma})\) plus a bounded
multiple of the initial error. Conjugate boxes work below
the real axis.

In \eqref{eq:ray-end} use \((\log z_1,TI)\), freezing \(T\)
for a step. On fixed enlargements
\[
 |z_1|\asymp T^{-\gamma},\quad |z_2|=O(T^{-1+\gamma}),\quad
 |I|=O(T^{-1}),\quad |I^{q-1}z_1^{-q}|=O(T^{3-q}).
\]
Hence the field and its derivative are \(O(1/T)\).
The defect is \(O_k(T^{1-k\gamma})\), including the
\(O(T)\) cost of entry. With the change of scale
\(|t\pm\ii q|/T\) the true Lipschitz factor is at most
\(1+C_4/T\) where \(C_4\) is independent of \(k\).
To check this, first fix relative bounds from the leading
constants of \eqref{eq:ray-end}. Indeed \(H_I-\tau I=O_k(T^{-2})\) and
\(H_J+\beta/2=O_k(T^{-1})\). Since \(q\ge5\), the
terms of the ideal in \eqref{eq:even-model} contribute
\(O_k(T^{-2})\) to the scaled field and its first
derivatives on trims. The derivative of the defect is at most
\(T^{-2}\) by Cauchy on trims, after increasing the lower
threshold depending on \(k\). These choices require
no uniform bound on the coefficients of the interpolations.

Take vertical steps of \(\ii q\) from below or \(-\ii q\)
from above in \(t\). We allow a crossing to the other side
up to \(|\im t|\le(1+c')|\re t|\) for small \(c'>0\) at
large \(|\re t|\). If the final modulus is \(T\), all
earlier moduli are \(\gtrsim T\). Starting at modulus \(T'\)
the remaining product costs at most
\begin{equation}\label{eq:ray-product}
                     C_5\max(1,T'/T)^{C_5}
\end{equation}
with \(C_5\) independent of \(k\). On the approaching part
with \(|\im t|\ge|\re t|\) sum reciprocal moduli by the
harmonic bound. On the rest there are \(O(1+|\re t|)\)
steps of modulus at least \(|\re t|\). Each dyadic range
of moduli \(T'\) uses \(O(T')\) steps. Thus summation of
the defects with \eqref{eq:ray-product} costs at most
\[
 C_k T^{2-k\gamma}
 \sum_{j\ge0}2^{j(2-k\gamma+C_5)}=O_k(T^{2-k\gamma})
 \qquad(k\gamma>C_5+3).
\]
The estimates apply to every prefix, so as long as the
bounds are below the fixed box margins they justify the
steps by induction.

Fix now \(h_0>1000+10C_5,\ b>h_0+200,\ k\gamma>b+200\).
The regular estimates above leave more than fifty powers
of \(N^{-1}\) beyond \(N^{-h_0}\) for changes of boxes,
the indicated derivatives and coordinate inversions.
Indeed, entering a regular box from \eqref{eq:ray-cut}
costs \(O(N^{7-b})\) in the error and propagation adds
\(O(N^{2-k\gamma})\). The remaining passage to the
\((\log z_1,TI)\) boxes at \(T\asymp N\) has bounded
cost in these norms.

\subsection{Centering and the two translates}

For \(|\re w|\le C N,\ |\im w|\le C\log N\), \(C\) any
fixed constant, invert the angular speed integral on bounded
angle intervals with complex margins. After multiplication
by \(\tau r\) the reciprocal clockwise speed is
\(1+O(|r|+|\delta|)\), including a derivative. Thus
\begin{equation}\label{eq:ray-band}
 \theta=\pi/q-\tau r(w+a/2)+O(|r|+|\delta|),\qquad
                           I=r(1+O(|\delta|)).
\end{equation}
Both \(|z_i|\asymp N^{-1/2}\), so the regular estimates
apply along the entire band. Extending from \eqref{eq:ray-cut}
in either direction costs \(O_C(N)\) steps, giving
\(\mathcal C-B=O_C(N^{-h_0-40})\) on that band.
The shift and determinant in \eqref{eq:ray-cut} are exact
there.

Define
\begin{equation}\label{eq:ray-center}
 \begin{gathered}
  d_N=-2c'(E_c)=\frac{N^3}{\tau b_0^2}(1+O(N^{-1})),\qquad
  \lambda=(\omega d_N)^{-1},\qquad E=E_c+\lambda P,\\
  H_N(P)=\omega(qm-2c(E)),\quad
  V=\omega Y_c,\quad \ell(P)=\omega(Y_c-Y(E)),\\
  \Phi(Q,P)=\mathcal C((Q-H_N(P)/2)/\omega,E).
 \end{gathered}
\end{equation}
The derivative follows from \eqref{eq:ray-date} and
\(E=\tau r^2/2+O(r^3)\). On fixed complex action disks
we have \(H_N(0)=\ell(0)=0,\ H_N'=1+O(1/N)\)
and \(\ell,\ell'=O(\log N)\). Also
\[
      \lambda\sim b_0/N^3,\qquad
      V\sim ((\nu-2)/q)N\log N .
\]
The determinant of \(\Phi\) is \(\sigma\lambda/\omega\),
its deck law is \(\Phi D=G\Phi\), and its states are
\(O(N^{-1/2})\) on the required real band. For injectivity,
take real \(|w|\le3N/2\) and bounded \(P\). The continuous
angle and scaled energy of \(\Psi^{-1}\mathcal C\),
in variables \((w/N,P)\), satisfy
\[
  \left(\theta,\frac{H(I,J)-E_c}{\lambda}\right)
     =(\pi/q-\omega w/N,P)+o(1)
                         \qquad\text{in }C^1 .
\]
For the model use \eqref{eq:ray-band} and the exact energy.
For the difference the angular differential costs \(O(\sqrt N)\),
rescaling time costs \(O(N)\) and \(\lambda^{-1}=O(N^3)\),
all absorbed by the error with Cauchy estimates on fixed
margins. For the model angle itself, \(\partial_{w/N}
\theta=-Nr v=-\omega+o(1)\) and the estimate in
\eqref{eq:ray-band} is uniform on a fixed enlargement of
the \(P\) disk, so \(\partial_P\theta=o(1)\). Integration
along segments gives injectivity of this
pair. The range of the angle has length \(3\omega+o(1)<2\pi\),
so equality of the states implies equality of the pairs.
The shear in \eqref{eq:ray-center} sends the required real
band inside this rectangle.
Define the two translates
\begin{equation}\label{eq:ray-translates}
 \Phi^u(Q,P)=\mathcal C(c(E)+s,E),\qquad
 \Phi^s(Q,P)=A^{-a}\mathcal C(-c(E)+s,E),\qquad s=Q/\omega .
\end{equation}
Their determinants equal that of \(\Phi\) and both advance
by \(G\) under \(D\). Since
\[
 c(E)+s=\frac{Q-H_N(P)/2}{\omega}+\frac{qm}{2},\qquad
 -c(E)+s=\frac{Q+H_N(P)/2}{\omega}-\frac{qm}{2},
\]
on their common real domain they are
\[
              \Phi^u=G^{m/2}\Phi,\qquad
              \Phi^s=A^{-a}G^{-m/2}\Phi T_{H_N}.
\]
Thus \(\Phi^u=\Phi^s W\) implies the first law of
\eqref{eq:primary-laws} with \(f=A,\ n=q\). This is why
the centering in \eqref{eq:ray-center} uses the model date
even for a map with no reflection.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
 \fill[mist] (0,0) -- (2.65,2.65) -- (4.95,2.65) --
 (4.95,-2.65) -- (2.65,-2.65) -- cycle;
 \draw[ink!50,->] (-2,0)--(5.6,0) node[right,ink]{\(\re t\)};
 \draw[ink!50,->] (0,-3.1)--(0,3.1) node[above,ink]{\(\im t\)};
 \draw[ink!45,dashed] (-1.85,-1.85)--(2.65,2.65);
 \draw[ink!45,dashed] (-1.85,1.85)--(2.65,-2.65);
 \fill[white] (0,0) circle (0.32);
 \draw[ink!60] (0,0) circle (0.32);
 \node[font=\scriptsize] at (0,0) {\(0\)};
 \foreach \x in {-1.4,1.85,4.3} {
   \draw[teal,very thick,->] (\x,-2.8)--(\x,-0.23);
   \draw[rust,very thick,->] (\x,2.8)--(\x,0.23);
   \foreach \y in {0.81,1.42,2.03}{
     \fill[teal] (\x,-\y) circle (1.7pt);
     \fill[rust] (\x,\y) circle (1.7pt);
   }
 }
 \node[anchor=east,teal] at (-2,-2.15) {\(\Phi^u,\quad+\ii q\)};
 \node[anchor=east,rust] at (-2,2.15) {\(\Phi^s,\quad-\ii q\)};
 \node[align=center,ink] at (3.07,0.47) {common\\branch};
 \node[anchor=east,align=right,ink] at (-2,0) {different\\branches};
\end{tikzpicture}
\caption{Propagation from a single upper cell. The two
model paths to a point on the left pass on different sides
of zero. The comparison of energies is on the right.
The disk of excluded times and the step size are schematic.}
\label{fig:ray}
\end{figure}

\subsection{Separation on the upper continuation}

In the variables \(t=Y(E)+\ii Q/\omega,\ P\), denote the two
states of \eqref{eq:ray-translates} by \(X_N^u,X_N^s\).
Their steps are now \(t\mapsto t+\ii q\). For the estimates
here allow \(|P|\le2\sqrt{\log N}\), still inside the trimmed
energy disks. Choose integers \(j_u,j_s\) so
\[
   w_u=c(E)+s-qj_u,\qquad w_s=-c(E)+s+qj_s
\]
have real parts in \((-5q/8,5q/8)\). The continued values are
\[
        G^{j_u}\mathcal C(w_u,E),\qquad
        G^{-j_s} A^{-a}\mathcal C(w_s,E).
\]
Their agreement for adjacent choices follows from
\eqref{eq:ray-cut} and commutation of \(A^{-a}\) with \(G\).
In particular both starts use the upper cell for large
positive imaginary \(s\). By \eqref{eq:ray-identities}
the model starts have times \(t-\ii qj_u,t+\ii qj_s\).
Their imaginary parts are
\[
 \im Y(E)+\re w_u-\re c(E),\qquad
 \im Y(E)+\re w_s+\re c(E),
\]
hence \(\mp b_0/(2r_c)+O(\log^2 N)\), respectively.
The errors are \(O(N^{6-b}+N^{-k\gamma})\), using the
fixed word estimate at the second start.

For \(|\re t|,|\im t|\le c_2/(4r_c)\), with \(c_2\)
decreased as needed, both starts have heights in
\eqref{eq:ray-cut}, and \(j_u,j_s\) are positive of order
\(N\). Indeed \(\im w_u,\im w_s=Y_c-\re t+O(\log^2 N)\),
so one may require \(c_2<b_0c_3\) as well. The vertical paths first use compact parts of
\eqref{eq:ray-scaled} at a fixed scaled distance from zero
until \(|\im t|\) is within \(q\) of \(c_2/(2r_c)\).
The errors there, including entry into the last boxes,
are \(O(N^{-h_0})\). For the remaining steps use
\eqref{eq:ray-end} and \eqref{eq:ray-product}. With \(T_*\)
large and \(c_6>0\) small this gives on \(T_*\le T\le c_6N\)
\begin{equation}\label{eq:ray-sheets}
 \begin{gathered}
 X_N^\iota(t,P)=X_m(t,E)+
    O\big(N^{-h_0}(N/T)^{C_5}+T^{2-k\gamma}\big)
                       =X_m(t,E)+O(T^{-h_0}),\\
 -5\pi/4\le\arg t\le\pi/4\quad(\iota=u),\qquad
 -\pi/4\le\arg t\le5\pi/4\quad(\iota=s).
 \end{gathered}
\end{equation}
The arguments in this display are lifted from the positive
ray through the lower half-plane for \(u\) and the upper
half-plane for \(s\), as in Figure~\ref{fig:ray}. There is
spare angle by the permitted crossing of the vertical paths.
For example, on the outgoing path ending above the real
axis one has \(0\le\im t\le|\re t|\) in this sector, so
that the last steps have moduli at least \(T/\sqrt2\).
The absorption of the initial error uses
\((T/N)^{h_0-C_5}\le1\). The bounds for every prefix place the
inputs inside the fixed charts for large \(T_*\), since
each preceding modulus on the last part is \(\gtrsim T\).
Composition and cancellation give the step law throughout
these open regions. In the right overlap the model is
the same. Continuing to larger positive \(\re t\) with
\(|\im t|=O(\log^2 N)\), one again has the compact scaled
estimates and then \eqref{eq:ray-low}, with common model.
Near real dates one uses \eqref{eq:ray-band}.
For clarity, if \(c_6 N\le\re t\le C_3/r_c+O(\log^2 N)\)
and \(|\im t|=O(\log^2 N)\), the whole vertical segment
in \(v\) stays a fixed distance to the right of zero
and inside the rectangle of the middle region. For larger
\(\re t\) up to \(\re Y(E)\) the path in \(s\)
is horizontal with real parts of modulus at most
\(b_0/(2r_c)+O(\log^2 N)\), so \eqref{eq:ray-low} applies
until the regular real band takes over. The fixed overlap
in \(v\) absorbs the \(O(\log^2 N)\) changes of height.

First construct the physical comparison. Put \(B_N=N^{1/10}\).
On each fixed action disk and
\[
      |\re Q|\le C\log N,\qquad
      |\im Q|\le V-B_N/4+3
\]
the states tend uniformly to zero and differ by
\(O(B_N^{-800})\). At the upper end this follows from
\(\re t\ge B_N/(4\omega)-O(\log N)\) and
\eqref{eq:ray-sheets}. Use the regular comparisons below
it and conjugation for the lower end. On fixed trims
first and second derivatives are bounded. The inverse
differential costs \(O(N^3)\) by the common determinant.
On balls of radius \(N^{-12}\), subtraction of the residual
preconditioned by the center inverse differential contracts
with factor \(O(N^{-9})\) and center displacement
\(O(N^3B_N^{-800})\). The unique match
\begin{equation}\label{eq:ray-match}
         \Phi^u=\Phi^s W,\qquad W=\id+O(N^{-12})
\end{equation}
is real, has determinant one, and has periodic displacement
by the common step and uniqueness. Here the actual
displacement from contraction is \(O(N^3 B_N^{-800})\),
strictly inside the uniqueness ball. In particular
solutions from the enlarged boxes and their translates
agree on the smaller ones. The displacement extends
by periods to every real part of \(Q\) in the trimmed strip.
This proves the real identities required at bounded inputs.

We next show that an upper continuation of this very match
has the form \eqref{eq:tilted-primary}. We use the proof of
Section~\ref{sub:polynomial-signal} on the shorter interval
\[
 M\le x=\re(t/q)\le L=B_N/(2\pi),\qquad
                        |\im(t/q)|\le C,
\]
for a fixed width with room for the cells. Use the common
physical chart \(X_m(qs',e)\) in time \(s'\) and energy \(e\).
Its determinant is \(-\ii q\sigma\). In that chart express
\(X_N^u,X_N^s\), in this order, at inputs \((t/q,u)\), with
\[
   P=\sqrt{\log N}\,u,\quad e_0=E_c,\quad
   D_0=\lambda\sqrt{\log N},\quad
   g=1/\sqrt{\log N},\quad \Lambda=D_0g=\lambda .
\]
Both resulting Jacobians are exactly \(D_0\). Indeed
\(Q=-\ii\omega(t-Y(E))\), so each physical determinant
\(\sigma\lambda/\omega\) in \((Q,P)\) becomes
\(-\ii q\sigma\lambda\sqrt{\log N}\) in \((t/q,u)\).
The time and
energy errors from \((t/q,e_0+D_0u)\) are \(O(x^{-800})\).
Indeed, on disks of radii \(c x,c x^{-2}\) centered at
the nominal inputs, the model derivatives of orders one
and two are bounded by \(O(x^2),O(x^4)\) by
\eqref{eq:ray-jac}. The inverse differential costs \(O(x^2)\).
On balls of radius \(x^{-9}\) we therefore have inverses on
image balls of radius \(c x^{-11}\) by the same contraction
argument as for the cut. The branch near the model point
is unique and preserved on overlaps. Apply it first to
\eqref{eq:ray-sheets}, then to the defect of \(G\) relative
to \(G_m\) of order \(O_k(x^{-k\gamma})\). This proves
\eqref{eq:polar-accuracy}--\eqref{eq:polar-step} with \(d_0=2\)
and step \(+\ii\) in the divided time. For the step estimate
use the same argument on the indicated relative disks,
shrinking \(c\) so \(|e|T^2<c_e\). This is possible
since \(x=O(N^{1/10})\) and \(E_c=O(N^{-2})\).
The step in the common coordinates is the branch near
\((s'+\ii,e)\). On either graph the actual advanced point
has that branch, since the inputs and outputs of the
graph comparison are \(O(x^{-800})\) from their nominal
values, well within the uniqueness balls.

To check the fixed lower bound, extract simultaneous locally
uniform limits of \(X_N^\iota(t,0)\) on their untruncated
sectors by normality and diagonal extraction. These limits
are bounded, advance by \(G\) under \(t\mapsto t+\ii q\)
and, in the coordinate \(z_1\) after \(\Psi^{-1}\), have
\[
    z_1=C_*^{1/q}(\alpha t)^{-\gamma}
               (1+O((1+\log T)/T)).
\]
This follows from \eqref{eq:ray-end} at zero energy and
\eqref{eq:ray-sheets}. In \(Z=t/(\ii q)\) take the two
smaller sectors \(\Omega_\pm(r)\) of \eqref{eq:op-sector}
without the upper cutoff. On either, relative disks give
the differentiated estimate. In particular the coordinate
is injective there for sufficiently large \(r\). To see
this, normalize its leading constant and take the power
\(-1/\gamma\) with the indicated branch. It is single
valued on the range because the aperture multiplied by
\(\gamma\) is strictly less than \(2\pi\). Its derivative
in \(Z\) is \(1+o(1)\) after normalization. The path
estimate of Lemma~\ref{lem:opposite} gives injectivity
and immersion. The lemma applies with clock \(Z\) and
step \(Z+1\) since \(G,G^{-1}\) are entire.
The two limit curves cannot have a common image germ.

The energy difference \(\Delta\) of
Section~\ref{sub:polynomial-signal} converges on fixed
interior patches by the local inversions. If its limit
vanished identically on any such patch, equality at the
same attained time and energy would give a common image
germ, a contradiction. This proves the required fixed
lower bound at an interior point. At \(x=L\) the improved
error \(O(L^{-800})=O(N^{-80})=o(\lambda)\) supplies
the inner circle bound directly. The coarser error
\(O(L^{-d_0-3/2})\) would be insufficient here.

Apply \eqref{eq:normalized-signal} and the transverse
matching argument with the divided time \(t/q\), now
using \(\rho\) from that proof and
\[
 \Theta=Q+\ii\ell(P),\qquad
 \frac{t}{q}=\frac{Y_c}{q}+\frac{\ii\Theta}{2\pi},\qquad
       \eps=\ee^{2\pi M-V}/\rho .
\]
Here \(L\) is far below \(Y_c/q\), so a gluing step is
needed. The construction gives the tilted estimate for
\(|\eps\ee^{-\ii\Theta}|\le2\) through
\(V-\im\Theta=5B_N/6\), with fixed margins. In the overlap
\[
                B_N/2\le V-\im\Theta\le 2B_N/3
\]
we have \(\im Q=\im\Theta+O(\log N)\) and on a tilted
cell \(|\re Q|=O(\log N)\). The match \eqref{eq:ray-match}
therefore applies and gives tilted displacement
\(O(N^{-12}\log N)\) by the derivative of the shear.
The predicted polynomial value also tends to zero uniformly
there by \(\lambda\le C\rho\). In the common chart the two
physical states in this equality use the same local inverse.
Indeed their nominal times and energies differ by at most
\(O(N^{-12}\log N)\) and each correction is \(O(x^{-800})\),
within the uniqueness radius \(x^{-9}\).
Thus the matches agree by uniqueness in the transverse
inversion. Periodic extension of the displacements is
consistent by the step law, or by analytic uniqueness on
cell overlaps. Their Jacobians are one by the equality
of the physical Jacobians.

On the rest of the collar, from
\(\im\Theta=-K\log N\) through \(V-B_N/2\), fixed action
disks and a full cell still satisfy \eqref{eq:ray-match}
before the shear, with the same bound after it.
Indeed the lower edge of the tilted collar obeys
\(\im\Theta=-K\log N\), and each such tilted cell has
\(|\re Q|=O_K(\log N)\) and
\(|\im Q|\le V-B_N/2+O_K(\log N)\). The polynomial
argument has modulus at most
\(C\lambda^{-1}\exp(2\pi M-B_N/2)\to0\) there.
Finally \(\eps N^k\to0\) for every fixed \(k\) by the
asymptotic for \(V\). This proves \eqref{eq:tilted-primary}
with a single nonzero polynomial, extracted using only
the curves at \(P=0\). Proposition~\ref{prop:primary}
now proves Proposition~\ref{prop:resonant}, including the
inverse by the inverse jet computed above.

\guide{The formal proof uses the finite Hamiltonian interpolation
in \file{HenonLocal/Free} and the clocks and sheets in
\file{HenonLocal/Travel}. The latter develops the inverses on
overlapping boxes. The scaled continuation, remote time,
identification of physical states and real band can be read
in \file{Travel/Scaled.lean}, \file{Travel/Remote},
\file{Travel/Sheets} and \file{Travel/Plane}. The argument above
uses a remaining-time integral and larger fixed interpolation
orders to give the same local implication. In the formal
argument the reference mirror exchanges the two maps used
for the two directions. The implication from the jet to
the primary input is \lean{FreeChart.primary_jet} under
\lean{RobustPositiveEntropy.Core.Seeds}, using
\lean{Travel.primary_models}.}

\subsection{The reversible normal form}\label{sec:proof-B}

We return to the notation of \hyperref[result:B]{Theorem B}.
To apply Proposition~\ref{prop:resonant} with \(q=d\), we read off
the twist and the resonant coefficient in \eqref{eq:jet} from
the Hamiltonian in Section~\ref{result:B}.

\begin{proof}[Proof of Theorem B]
The radial part of the field is \(-\ii P'(I)z\). The other term is
\(\ii\beta d\,2^{-d/2}\bar z^{d-1}\).
On a unit time interval the orbit differs from its initial point
by \(O(|z|^3)\). Hence replacing the argument of the latter term
by the initial point costs \(O(|z|^{d+1})\). Its effect on the radial
field is also \(O(|z|^{d+1})\), since the radial derivative is
\(O(|z|^2)\) and the orbit changes by \(O(|z|^{d-1})\) upon adding
the resonant term. Thus in \eqref{eq:jet} the phase polynomial is
\(s\mapsto-P'(s/2)\) and \(b=\beta d\,2^{-d/2}\).
Its twist \(-\tau/2\) and \(b\) are both nonzero.
Proposition~\ref{prop:resonant} gives \eqref{eq:point-return}.
In the reversible case one can also transport the forward returns
by \(R\) to obtain inverse returns, starting in a sufficiently small
neighborhood of zero. This is the route used in Lean.

Take the returns inside a smaller disk compactly contained in \(U\).
Keep derivatives through order twelve in the reference return.
Proposition~\ref{prop:square} and the finite return argument
\eqref{eq:finite}--\eqref{eq:lift-mass} now give positive area and
integral floors for \(C^{12}\) perturbations. Choose a return for each
sign and take the smaller bounds. Higher integer orders follow by
restriction. For \(C^{11,1}\) use Lemmas~\ref{lem:approx}
and~\ref{lem:accum} on an intermediate closed disk and decrease the
floors to retain strict inequalities. Higher endpoint orders control
the twelfth derivative directly. The entropy formula on the resulting
compact gives \eqref{eq:witness}.

For either sign \(\diff_0 h^d=\id\). Given \(0<b<\gamma\), on a small
disk and for sufficiently close perturbations the derivative norm of
a block of length \(d\) along any orbit staying there is less than
\(\exp(db)\). Submultiplicativity gives \(\chi_g^+\le b\) on the
compact obtained in that disk. Choose \(0<a<b\) with \(a|K|<c/2\).
The integral floor forces area greater than \(c/(2b)\) in \((a,b]\).
Repeat with ceiling \(a\), each time decreasing the tolerance as needed.
After \(N\) steps take the union of the compact sets and decrease the
common area floor to cover all bands. The exponent is nonnegative
by area preservation, so the union retains an integral floor even
if the sets overlap. Apply the entropy formula on this union.
\end{proof}

\section{Periodic equations, explicit centers and the category argument}
\label{sec:category}

\subsection{Two tests on the ordered positions}

We give the coefficient calculation also for \eqref{eq:poly}.
Write \(U_A(X)=A+\sum_{d=1}^D s_d X^d\) and \(f_A=F_{U_A}\).
The quadratic family has \(s_1=0,\ s_2=-1\).
In this section and in the arithmetic arguments a mark
consists of the parameter and an ordered word \(x\),
\[
        x_{i+n}=x_i,\qquad x_{i-1}+x_{i+1}=U_A(x_i).
\]
A primitive mark has least period \(n\). Repeated neighbors
are counted with multiplicity. Put
\[
 d_i=U_A'(x_i),\qquad
 R_i(v)=U_A(x_i+v)-U_A(x_i)-d_i v=b_i v^2+c_i v^3+\cdots .
\]
Define
\begin{equation}\label{eq:cyclic}
 \begin{gathered}
 M(d)=\begin{pmatrix}d&-1\\1&0\end{pmatrix},\qquad
 T=\tr(M(d_{n-1})\cdots M(d_0)),\\
 (H[l]v)_i=d_i v_i-v_{i-1}-v_{i+1},\qquad
              v_{i+n}=\zeta^l v_i .
 \end{gathered}
\end{equation}
Here \(\zeta+\zeta^{-1}=T\) and we allow complex words.
The transfer matrix acts on consecutive variations in reverse
order. This proves the trace formula for the return by cyclic
permutation. A kernel vector of \(H[l]\) is exactly a solution
of the homogeneous recurrence with multiplier \(\zeta^l\).
More precisely
\[
                  \det H[l]=T-\zeta^l-\zeta^{-l}.
\]
For \(n\ge3\) expand by permutations. The terms using either
winding of the cycle give the two terms
\(-\zeta^l\) and \(-\zeta^{-l}\).
Every other term covers the cycle by disjoint adjacent pairs
of weight \(-1\) and singletons of weight \(d_i\).
Expanding the trace gives the same sum by the two possible
matrix indices. For \(n=1,2\) direct evaluation gives
\(T=d_0,d_0d_1-2\), respectively, with the identical formula
for the determinant. The transpose of \(H[l]\) is \(H[-l]\).

Take \(H[1]e=0\) with \((e_0,e_1)\ne0\), using the extended
\(e_1\) at length one. For a primitive \(q\)-th root \(\zeta\),
\(q\ge5\), define the pure modes
\begin{equation}\label{eq:pure}
 \begin{split}
 E_1&=e,\qquad F_{l,i}=[z^l] R_i\left(\sum_{h=1}^{l-1}
                                      E_{h,i}z^h\right)
                                      \quad(2\le l\le q-1),\\
 H[l]E_l&=-F_l\quad(2\le l\le q-2),\\
 P_q&=\sum_{i=0}^{n-1} e_i F_{q-1,i},\qquad
                  J_q=|P_q|/\|(e_0,e_1)\|^q .
 \end{split}
\end{equation}
The intermediate matrices are invertible. Scaling \(e\)
by \(u\) scales \(E_l\) by \(u^l\) and \(P_q\) by \(u^q\),
so \(J_q\) is independent of this choice. The sum uses
ordinary transpose, also for real words.

At a real elliptic word take
\(\zeta=\exp(2\pi\ii t)\), \(e_0=1\). Indeed the two real
and imaginary parts of an eigenvector are linearly independent,
since the eigenvalue is nonreal. Thus the normalization exists
and \(\im e_1\ne0\). Put
\begin{equation}\label{eq:twist-coeff}
 \begin{gathered}
  \lambda=(2|\im e_1|)^{-1/2},\qquad
  \varepsilon=-\sgn\im e_1,\\
  H[0]m_0=-2b|e|^2,\qquad H[2]E_2=-be^2,\\
  C_r=\frac32\sum_i c_i|e_i|^4+
                (b|e|^2)^*m_0+(be^2)^*E_2,\qquad
        \tau=2\varepsilon\lambda^4 C_r .
 \end{gathered}
\end{equation}
All products of vectors here are pointwise, and \(*\) denotes
conjugate transpose. The last two systems and \(C_r\) make
sense for every \(t\in I\setminus\{1/3\}\), and \(C_r\) is
real by Hermitian symmetry. At a reduced rational turn
of denominator \(q\ge5\) also put
\begin{equation}\label{eq:primary-amplitude}
                 \mathcal B=-2\varepsilon\lambda^q P_q/q .
\end{equation}
The sign of \(\tau\) here uses the original ordered frame
before any changes of orientation.

\begin{lemma}\label{lem:jet-test}
If \(q\ge5\) and \(C_rP_q\ne0\) at a real primitive elliptic mark
of turn \(p/q\) in lowest terms, both signed least returns
have \eqref{eq:point-return} at its site. The orbit satisfies
the punctured test.
\end{lemma}
\begin{proof}
Use the real linear chart with entries
\(\lambda(e_i z_1+\bar e_i z_2)\) at \(i=0,1\),
in the convention of Section~\ref{sec:resonance}.
Its determinant is \(\varepsilon\) and the linear return
is rotation by \(\zeta\). Apply the finite normalization
through \eqref{eq:jet}. Let \(V_i\) be the deviation in
position at date \(i\) in the resulting chart, allowing
all integral dates. Its linear part is the expression above.
It satisfies
\[
  d_i V_i - V_{i-1}-V_{i+1}=-R_i(V_i),\qquad
        V_{i+n}=V_i\circ A_{\rm nf}
\]
for the normalized return \(A_{\rm nf}\).
If the angular coefficient in \eqref{eq:jet} vanished, the
coefficients of \(z_1^l\) for \(1\le l\le q-1\) would
extend with multiplier \(\zeta^l\). Radial terms all
contain both variables. Dividing by \(\lambda^l\) gives
exactly \eqref{eq:pure}, including a solution for \(l=q-1\).
Its right side must be killed by \(e^{\mathsf t}\), giving
\(P_q=0\).

If the linear radial coefficient \(P'(0)\) in
\eqref{eq:jet} vanished, the terms through degree three
would all transform by the linear action. The coefficients
of \(z_1^2,z_1 z_2\) divided by \(\lambda^2\) are then
\(E_2,m_0\). The equation for \(z_1^2 z_2\), after division
by \(\lambda^3\), is
\[
             H[1]v=-2b(e m_0+\bar e E_2)-3c e^2\bar e .
\]
Multiplication by \(e^*\) gives \(0=-2C_r\).
This proves the two required nonvanishings. The polynomial
maps and their inverses extend to biholomorphic automorphisms
of \(\C^2\). Proposition~\ref{prop:resonant} applies at
the translated site. A change of starting site just transports
the returns by a fixed analytic area chart.
Proposition~\ref{prop:punctured} finishes the proof.
\end{proof}

For the quadratic case write
\begin{equation}\label{eq:quadratic-tests}
 \begin{gathered}
   d_i=-2x_i,\quad S_l=\sum_{h=1}^{l-1}E_h E_{l-h},\qquad
   F_l=-S_l,\quad C_a=P_q/q=-e^{\mathsf t}S_{q-1}/q,\\
 C_r=-2(|e|^2)^*H[0]^{-1}|e|^2-(e^2)^*H[2]^{-1}e^2 .
 \end{gathered}
\end{equation}
A real primitive elliptic mark with \(q\ge5\) and
\(C_a C_r\ne0\) will be called a center. This terminology
only refers to the two tests.

\subsection{Two rational sweeps and the six examples}

For the two words of A1 parametrized by turn, substitution
in \eqref{eq:word} and \eqref{eq:cyclic} gives respectively
\[
    x=-u,\quad T=2u,\qquad
    x_0=1-s/2,\quad x_1=1+s/2,\quad T=2-s^2=2u
\]
with \(u=\cos(2\pi t)\) and \(s^2=4(a-3)\) in the second
case. We show both are centers for each reduced \(p/q\in I\)
with \(q\ge5\).

First use \(p=1\), \(h=\ee^{\pi\ii/q}\),
\(r_j=h^j+h^{-j}\), \(s=2\sin(\pi/q)>0\).
For the fixed point the pure recursion starts at one.
The divisors \(2u-2\cos(2\pi j/q)\) for \(2\le j\le q-2\)
are positive. Thus all pure coefficients are positive and
the last sum \(S_{q-1}\) is positive. For the two-cycle
negate the deviations at both sites and divide the second
by \(h^j\) in mode \(j\). Write \(A_j,B_j\) for the two
resulting pure coefficients. With harmless rescaling of the
initial vector the equations become
\begin{equation}\label{eq:pair-pure}
 \begin{pmatrix}2-s&r_j\\ r_j&2+s\end{pmatrix}
 \binom{A_j}{B_j}=\binom{F_j}{G_j},\quad
 F_j=\sum_{i=1}^{j-1} A_i A_{j-i},\quad
 G_j=\sum_{i=1}^{j-1} B_i B_{j-i},\qquad
 (A_1,B_1)=(2+s,-r_1).
\end{equation}
In particular \(r_1^2=4-s^2\).
Inductively \(|B_j|<A_j\) through \(j=q-2\).
Indeed \(|G_j|<F_j\) and the determinant
\(r_1^2-r_j^2>0\) at the intermediate steps. For
\(F>|G|,\ |r|<2\) one has
\[
            |(2-s)G-rF|<(2+s)F-rG.
\]
Subtract and add the expression inside the modulus on the
left. The two differences have the positive terms
\((2\pm r)(F\mp G)\) and \(s(F\pm G)\).
At \(j=q-1\), \(r_{q-1}=-r_1\), so the matrix is singular
and the first adjugate numerator is still positive. Thus
the last equation cannot have a solution. The left kernel
is one-dimensional, giving \(P_q\ne0\).
For the fixed point \eqref{eq:quadratic-tests} gives
\[
       C_r=-\frac2{T-2}-\frac1{T-(T^2-2)}
                 =\frac{1+2T}{(2-T)(1+T)} .
\]
For the two-cycle use the same sign and phase changes
as in \eqref{eq:pair-pure}, with \(h^{-1}\) for the opposite
linear mode and one for the mean. The two linear vectors
can both be normalized to \((2+s,-r_1)\). Write \(M_r\)
for the matrix there with off-diagonal \(r\), and put
\[
  v=\binom{(2+s)^2}{4-s^2},\qquad
  \binom{X}{Y}=M_{2-s^2}^{-1}v,\qquad
  \binom{W}{V}=2M_2^{-1}v .
\]
These are the pure second and mixed second coefficients.
The mixed third equation is solvable only if its right
side is killed by \((2+s,-r_1)\). After division by
\(2(2+s)\), its obstruction is
\[
   (2+s)(X+W)+(2-s)(Y+V)
           =-\frac{6(s+2)(5s^2-12)}{s^2-3}.
\]
The equality follows by the two adjugates using
\(r_1^2=4-s^2,\ r_2=2-s^2\). This projection tests precisely
the vanishing of \(C_r\), since the changes of phases and
scalings are invertible and the left kernel is simple.
Here \(T>0,\ 0<s^2<2\), so neither radial obstruction vanishes.

For general \(p\) extend the isomorphism of cyclotomic
fields sending \(\ee^{2\pi\ii/q}\) to \(\ee^{2\pi\ii p/q}\)
to the algebraic closure of \(\Q\). Transport \(h,s\) and
the equations together. All nonvanishings used in these
tests are algebraic after the chosen changes, including
the displayed mixed projections. The transported \(s\)
is real, since its square is \(2-2\cos(2\pi p/q)>0\).
Its sign only selects a starting site. This proves the
rational assertion by Lemma~\ref{lem:jet-test}.

Taking \(p/q=1/6\) gives \(-3/4\) and \(13/4\).
Corollary~\ref{cor:flip-powers} gives \(3\) and \(4\).
The three-cycle at \(5/4\) was treated together with
Proposition~\ref{prop:corner}, and Section~\ref{sec:zero}
gives the fixed point at zero. In each case the trace is in
\([-2,2]\) and Proposition~\ref{prop:punctured} applies.
This proves A1.

\guide{The two-site calculation is in \file{HenonProof/Seeds},
including \file{Positive.lean}, \file{Mixed.lean} and
\file{Transport.lean}. See \lean{Henon.resonant_at} for
the orbit sets. The general implication from the two tests is
\lean{Henon.JetBridge.center_returns} in the quadratic case.}
\subsection{Finite fibers and moving tests}
\label{sub:projection}

\begin{lemma}\label{lem:incidence}
At fixed shape \(s_D\ne0\), degree \(D\ge2\), and prescribed
trace, the number of complex ordered periodic marks of length
\(n\), including repetitions, is at most
\(n(D-1)D^{n-1}\). Their coordinates and constant terms are
algebraic over the field generated by the trace and the shape
over \(\Q\). At algebraic trace in the quadratic family this
holds also for the scaled entries \(d_i=-2x_i\) and \(4a\),
which are algebraic integers if the trace is an algebraic integer.
\end{lemma}
\begin{proof}
Give the positions weight one and \(A\) weight \(D\).
Modulo the word equations, \(x_i^D=-A/s_D\) up to terms
of lower weight. At fixed trace, the product of all
\(x_i^{D-1}\) also reduces to lower weight by
\eqref{eq:cyclic}, whose leading term in the positions is
\((D s_D)^n\prod_i x_i^{D-1}\).
The resulting algebra is spanned by
\[
       A^k\prod_i x_i^{\alpha_i},\qquad
      0\le\alpha_i<D,\qquad k<\#\{i:\alpha_i<D-1\}.
\]
Indeed reduce high powers first, keeping the same weight
only when a factor \(x_i^D\) is replaced by \(-A/s_D\).
If the inequality on \(k\) fails, multiply the trace
relation by \(\prod_{\alpha_i<D-1}x_i^{\alpha_i+1}\).
Its leading term reduces to a nonzero multiple of the
desired monomial with \(k\) equal to that count. Multiply
by any remaining power of \(A\) and descend in weight.
Summing the counts over exponent vectors gives the
stated dimension bound. Evaluation onto functions on any
finite collection of distinct solutions is surjective by
interpolation, proving the first claim. The same finite
span gives algebraicity by multiplication matrices.
For the quadratic case use instead
\begin{equation}\label{eq:scaled-word}
           d_i^2=4a+2(d_{i-1}+d_{i+1}).
\end{equation}
The leading coefficients in both reductions are one.
This gives a finite module over the ring generated over
\(\Z\) by the trace. The determinant identity for multiplication
on a finite generating list proves integrality.
\end{proof}

At real elliptic marks the position derivative \(H[0]\)
is invertible. Hence every primitive elliptic word continues
locally as a real analytic graph over parameter, with primitivity
preserved by finitely many strict inequalities. In particular
each locus \(U_{\bP}\) is open. By Lemma~\ref{lem:incidence},
trace is nonconstant on every such open arc. Its critical
points are isolated there, so are countable in all by a
countable choice of charts. The algebraic traces also meet
these graphs in only countably many marks. We can therefore
find inverse charts with \(T'\ne0\) at a transcendental trace
inside every open arc. The stronger regularity condition in
the metric argument will also require \(C_r\ne0\).

Here is the topology used to pass to all scales. At a fixed
length the ordered primitive real elliptic locus is locally
closed in a Euclidean space, hence second countable and
\(\sigma\)-compact. For each integer \(j\ge1\) use just the
punctured test with power bound \(j\), \(R=\gamma=1/j\),
both classes at \(m=12\), some admissible constants and
\(K=H\) of \eqref{eq:shell}. We may omit the requirement
\(|H|<64\) in a single test, retaining the last inequality
of \eqref{eq:band}. The intersection of the tests gives
exactly the punctured assertion. Indeed for any request
choose \(j\) large enough also to have
\(|K_{1/j}(O)|<64\), restrict the perturbation to \(H\)
and use monotonicity in \(K\) in \eqref{eq:witness}.
For \(m>12\) either norm controls the integer norm at
\(12\) with the same bound and the map and its inverse are
\(C^{12}\) near \(K\).

Each test is relatively open. To see this, replace \(\rho\)
by \(\rho/2\) and enlarge \(\sigma\) slightly within its
strict upper bound. For sufficiently close words the new
closed shell contains the old one, and the new open target
contains the old open target. Indeed the same date labels
track each other within the smaller of the two radial margins,
also along every subcycle. This argument still works for
closed words with repeated sites at a join. The two signed
powers of the base vary continuously in \(C^{12}\) on a
fixed convex ball containing all the controls. The mean
value bound on that ball also controls the order-eleven
Lipschitz quotient on every pair in each shell. Thus half
the tolerance works nearby. The old witness and its floors
still work, with the entropy inequality on the larger control.
Only finitely many powers and labels are used.

The failure set on the marked locus is consequently a
countable union of compact sets. Its images by parameter,
trace and turn are \(F_\sigma\) and are precisely the values
at which some realization fails. If centers are dense on the
locus, every single test holds densely there. A compact piece
of its failure has nowhere dense parameter image locally in
a marking chart, because the chart projects homeomorphically
onto an open interval. Covering by countably many relatively
compact subcharts gives a meagre projected failure set in the
line. In particular we have proved the following reduction.

\begin{proposition}\label{prop:category}
Suppose every relatively open arc of primitive elliptic
quadratic marks of each length contains a center. Then A2
holds, including the Liouville choice and the classification.
\end{proposition}
\begin{proof}
The complement of the countable union of failures over all
lengths is a dense \(G_\delta\) by the preceding argument
and Baire's theorem. Intersect it with the irrationals and
with the open dense sets
\[
       \bigcup_{q\ge h}\ \bigcup_{p\in\Z}
              (p/q-q^{-j},p/q+q^{-j}),\qquad j,h\ge2.
\]
Density follows by using multiples of the denominator at
each rational. This gives Liouville numbers. They are
transcendental, as can be seen by evaluating a nonzero
integer polynomial with such a proposed root at these
approximants. Off its finite root set the absolute value
is at least \(q^{-\deg P}\), contrary to the mean value
bound for large \(j\). Every periodic trace at these parameters
is transcendental by Lemma~\ref{lem:incidence}. This excludes
parabolic traces and rational elliptic turns.

For a hyperbolic mark consider \(F=f^n\) near any fixed
site \(z\) of the word. At the site
\(\diff F+\diff F^{-1}=T\,\id\) by determinant one.
Consequently for all distinct \(y\) close enough to \(z\)
\[
       2|y-z|<|F(y)-z|+|F^{-1}(y)-z|.
\]
Choose disjoint small closed disks at the sites so that, if
either image lies in their union, it can only be in the
same disk. Maximize the distance from the corresponding
site on the compact closure of a full trapped trajectory.
The maximum is zero by the strict inequality. For a
trajectory of \(f^{\pm k}\) near a subcycle, adjoin the
finitely many intermediate images of each step. Continuity
puts all of them in the first collection of disks if the
subcycle tube was small enough. The same argument gives
the claimed isolation. Restriction of the dense \(G_\delta\)
to any open locus gives the relative existence assertion.
\end{proof}

We record also the metric use of these projections. A set
of finite \(\bH^\omega\) has length zero by comparison
at arbitrarily small mesh, and so does a countable union
of such sets. A map of Lipschitz constant \(C\ge1\)
increases the cost by at most \(C\) at sufficiently small
mesh since \(\omega(Cr)\le C\omega(r)\). Thus finite loss
for turns at a fixed period implies finite loss for traces.
Outside the countable critical marks, countably many
compact inverse charts to parameter have bounded derivatives.
Their images give \(\sigma\)-finite loss in parameter.
On any single branch with a Lipschitz parametrization by
turn one has finite loss for that branch. Finally the
actual projected failure sets are \(F_\sigma\). If null,
their compact pieces have empty interior, so the good sets
are conull dense \(G_\delta\)'s. Taking a countable union
of length lists preserves this last conclusion and
\(\sigma\)-finiteness.

\guide{See \lean{Henon.Incidence.fixed_trace} for the quadratic
fiber bound, \lean{Henon.Generic.TestAt.persist} for moving
the control, and \file{HenonProof/Rough/Simultaneous.lean}
for the projections with their quantifiers.}
\subsection{Cyclic annuli on the same residual set}
\label{sub:refine}

We give a refinement of A2, under the same center density
hypothesis as Proposition~\ref{prop:category}. We may shrink
\(G_{\rm cat}\) by another residual intersection.

\begin{proposition}\label{prop:annuli}
At each elliptic mark on the resulting set, fix an absolute
power \(k\ge1\), a subcycle \(S\), radii and exponent ceilings
\(R,\gamma>0\) and a finite count \(L\). For both signs one
can require \(L\) witness sets on \(K_R(S)\), each consisting
of \(p=n/\gcd(n,k)\) closed annuli cyclically permuted by
\(g\), one about each sampled site. The annuli have Jordan
boundaries on which \(g^p\) is conjugate to an irrational
rotation. There are strictly separated radial intervals
inside \((0,R)\) and exponent intervals inside \((0,\gamma)\)
as in T5, with the bounds \eqref{eq:witness} and
\eqref{eq:band} for each layer and a witness on the union.
The filled outer disk at each site lies strictly inside the
preceding hole. The constants and intervals are fixed before
choosing the sign, regularity or perturbation.
\end{proposition}

\begin{proof}
First construct protected disks at a center for
\(F=f^{\pm k}\). The normal form \eqref{eq:jet} at the
site and its inverse, followed by \(qk\) iterations of
the appropriate least return, give a constant-Jacobian
chart in which
\[
           F^{nq}(w)=\exp(\ii\beta|w|^2)w+O(|w|^4),
                        \qquad \beta>0 .
\]
Indeed \(q\ge5\), and we may conjugate by complex conjugation
to change the sign of the nonzero radial coefficient.
The equality uses chart coordinates at both ends.

Let \(M\) be a large integer, \(t=1/M\),
\(r=\sqrt{2\pi/(M\beta)}\), and put
\[
        P_r(u,v)=r\sqrt{32+v}\exp(2\pi\ii u),\qquad
           A_t(u,v)=(u+t(32+v),v).
\]
The chart determinant is \(-\pi r^2\).
The radial model sends \(P_r\) to \(P_r A_t\).
For each fixed \(M\), take \(g\) sufficiently close to
\(F\) on the tube that the chart expression \(h\) of
\(g^{nq}\) is within \(r^4\) of the indicated return in
\(C^{10}\) on a small closed disk. This follows by finite
composition, with all intermediate images in the tube
on choosing the disk small first. Set
\(e=h(P_r)/P_r(A_t)-1\). A lift of the map adds
\[
      \left(\frac{\im\log(1+e)}{2\pi},
             (32+v)(2\re e+|e|^2)\right)
\]
to \(A_t\). Its determinant is one, and the difference
is \(o(1/M)\) in \(C^{10}\) on \(|v|\le18\). In fact the
analytic remainder of fourth order after scaling by \(r\)
is \(O(r^4)\) with the same ten derivatives in the scaled
input. The perturbation costs \(O(r^4)\) there too.
Division costs \(O(1/r)\), and \(Mr^3\to0\).

Denote the lift by \(B\). On \(|v|\le16\),
\(B^M-A_1\to0\) in \(C^{10}\). For a direct bound let
\(D_j=A_{-jt}B^j-\id\). The increment \(D_{j+1}-D_j\) is
\((B-A_t)\circ B^j\) acted on by the linear part of
\(A_{-(j+1)t}\). As long as \(\|D_j\|_{C^{10}}\le1\),
the derivatives of \(B^j\) through order ten are bounded
independently of \(j\le M\) and the ordinate stays inside
\(|v|\le18\). The chain rule thus bounds every increment
by \(o(1/M)\) uniformly, closing the induction.

After subtracting the integer \(32\) horizontally, apply
the translated-curve construction \eqref{ann:translate}
in Appendix~\ref{sec:annular} with frequency \(\sqrt2\).
It uses \(C^{10}\) proximity to the unit shear and
determinant one. The resulting graph, of height bounded
by three, goes to itself up to a vertical constant.
Its polar image bounds a star-shaped disk \(D\) containing
\(\overline B(0,4r)\) in its interior and contained in
\(\overline B(0,6r)\). The filled disk stays in the
coordinate domain for \(M\) steps of \(h\), since each
step changes radius by at most \(O(r^4)\) on the slightly
larger disk. The image of the origin remains inside \(D\)
as well. Consequently \(D,h^M D\) have intersecting interiors
and equal area. Their boundaries must meet. Indeed disjoint
Jordan curves with overlapping interiors give strict nesting
by Jordan separation, which strictly increases area.
A vertical translate of a graph can meet the original
graph only at shift zero. Thus the two disks coincide
and the boundary action is conjugate to translation by
\(\sqrt2\) modulo one.

Return to physical coordinates, writing \(D\) for the
transported disk and \(m=nqM\). Its first \(m\) images
lie strictly in prescribed small site neighborhoods by
the preceding confinement and the finitely many intervening
steps. There is also a fixed inner ball protected at
each site. Indeed at every date \(0\le j\le p\) the image of the inner
ball of radius \(4r\) contains a ball of fixed positive radius
about the corresponding unperturbed site. This follows by
the inverse function theorem with margins for the finitely
many maps, decreasing the tolerance after \(M\) is fixed.
In particular \(D\) and \(g^pD\) contain a common open ball.
They have equal area, so their boundaries have a common
point. Since \(g^m\) commutes with \(g^p\) there and is
conjugate on each boundary to the same irrational rotation,
the closure of the forward \(g^m\)-orbit of that point
is both boundaries. The disks agree. In the rotation
coordinate \(g^p\) commutes with a dense group of rotations,
so is a rotation by continuity. Its \(m/p\)-th power is
irrational, hence so is this rotation. The other \(p-1\)
disks are its successive images.

The property just proved near each center survives on a
neighborhood of that mark with a smaller protected radius
and slightly larger outer radius. Use half the requested
outer radius first. The labels move continuously, the
perturbation tests persist by restriction to a smaller
original tube, and the strict margins retain the protected
balls and containment. Take the relative interiors of
the resulting tests, for both signs and countably many
powers and radii. They are dense by hypothesis. The
projection argument in Section~\ref{sub:projection}
imposes them simultaneously on a dense \(G_\delta\)
of parameters. A disk test there is available at any
requested radius by restriction, with some positive
protected radius independent of the perturbation.

Finally choose small disjoint site disks inside radius \(R\)
so the exponent cap in the proof of
Proposition~\ref{prop:punctured} holds on invariant subsets
and the total area is below \(64\). Choose outer protected
disks there. Inside their protected balls put the round-shell
entropy witness of A2. Its distance from the sites has a
fixed positive lower bound. Use the disk test again with
outer radius below this bound. Take at each site the first
closed disk minus the interior of the second. The union
is invariant and contains the round-shell witness. The
area, the positive-band measure and the unnormalized
integral can only increase, since the exponent is
nonnegative. The probability and entropy identity on the
new compact follow from the same local area result as
in Section~\ref{sec:transport}. The bound \(64\) gives
the last strict inequality in \eqref{eq:band}.
Choose the next outer bound and exponent ceiling strictly
below the protected inner radius and the positive lower
exponent threshold. Repetition gives the nesting,
disjointness and the union assertion. Take the minimum
of the finitely many tolerances and floors.
\end{proof}

\guide{See \lean{Henon.Refinement.all_periods_refined}.
The formal disk argument in \file{HenonProof/Refinement}
uses \file{Comparison.lean} for the iterated lift and
\file{Descent.lean} for recovery of the actual cycle.
The Jordan boundaries here may depend on the perturbation.}

\section{Dyadic samples on arbitrary quadratic branches}
\label{sec:arithmetic}

This section proves the density needed for A2. It also
quantifies the loss in the primary sampling for A3. We
state the two conclusions together to distinguish the
different uses of density. The period of the marked word
is fixed throughout each of the limiting arguments.

\begin{theorem}\label{thm:primary-samples}
Let \(n=mL,\ m\) odd, \(L\) a power of two. At a real
elliptic primitive mark of length \(n\) with transcendental
trace, \(C_r\ne0\). If also \(T'\ne0\), continue the mark
locally by turn \(t\). For either \(\sigma\in\{-1,1\}\)
and every sufficiently large power of two \(q\), some odd
\(p\) with
\begin{equation}\label{eq:sample-direction}
                    1\le\sigma(qt-p)\le1+2m
\end{equation}
gives a center on this continuation at \(p/q\).

Fix \(\eta>0\) and any infinite subsequence of the dyadic
orders. Outside a set of turns of finite \(\bH^\omega\)
measure, for every real elliptic primitive mark of length
\(n\) at the given turn we have \(T'C_r\ne0\) and for
either sign we can take the centers to satisfy
\begin{equation}\label{eq:primary-size}
               |\mathcal B(p/q)|\ge\exp(-\eta q\log q)
\end{equation}
for infinitely many orders in the chosen subsequence.
The exceptional set may depend on \(n,\eta\) and the
subsequence.
\end{theorem}

In the metric assertion we discard the countably many
algebraic traces and critical marks. The choice of numerator
may depend on the realization. Section~\ref{sub:projection}
and the first part of the theorem prove the center density
hypothesis in Propositions~\ref{prop:category}
and~\ref{prop:annuli}. Thus these results imply A2.

\subsection{Radial nonvanishing by a binary reduction}
\label{sub:radial}

We begin with an argument at large parameter. Its output
is an integer constraint on signs. We then prove that the
constraint cannot hold on a full list of conjugates.

Assume \(C_r=0\) and \(T\) transcendental. The parameter
is transcendental as well, since at fixed \(a\) the position
equations span a finite algebra by reduction of squares.
Choose \(b\) with \(4a=b^2-4b\) and put \(t_0=1/b\).
Let \(Z\) denote cyclic forward shift in the index and
\(N_0=Z+Z^{-1}\). By \eqref{eq:scaled-word},
\[
       d_i=b+2y_i,\qquad y_i^2+by_i=(N_0 y)_i,\qquad
       u_i^2+u_i=t_0(N_0 u)_i,\quad u=t_0 y .
\]
The \(y_i\) are integral over \(\Z[b]\) by reduction of
squares. Each binary word \(\mu\) gives a unique formal
solution with \(u_i(0)=-\mu_i\). At each positive order
the multipliers of the new entries are \(1-2\mu_i=\pm1\)
and all other terms are already known. Thus the lifts
belong to \(\Z[[t_0]]\). They exhaust the solutions in an
algebraic closure of \(\Q((t_0))\), since the \(2^n\)
distinct solutions attain the dimension bound given by
the squarefree monomials.

View the original tuple and all its conjugates over \(\Q(b)\)
in this Laurent field by embedding the finite splitting
field into an algebraic closure at \(t_0=0\). Their bit words
form a nonempty list. They have least period \(n\), since
a shorter bit word would lift by repetition and uniqueness.
The vanishing condition also transports. To see this, in
\eqref{eq:quadratic-tests} replace \(e,\bar e\) by two
reciprocal solutions \(e,f\) of the linear recurrence.
The expression is algebraic with \(ef\) replacing \(|e|^2\)
and \(f^2\) replacing \(\bar e^2\). Interchanging \(e,f\)
transposes the second matrix and leaves the scalar unchanged.
Rescaling the two vectors multiplies it by the square of
the product of their scalings. Consequently on each tuple
we may use either choice of eigenvalue and any nonzero
normalizations. The determinants of the two inhomogeneous
systems are nonzero by transcendence.

\paragraph{The integer constraint.}
Write \(A=\sqrt{4a}=b+O(1)\), \(s_i=(-1)^{\mu_i}\),
\(U_i=s_{i-1}+s_{i+1}\). Here the asymptotics are in
formal Laurent series at infinity. The slope equation gives
\(d_i=s_i(A+U_i)+O(A^{-1})\). Solve independently
\[
       g_i=d_i-1/g_{i-1},\qquad k_i=d_i-1/k_{i+1},\qquad
                       g_i,k_i=d_i+O(A^{-1}).
\]
Iteration from \(d_i\) converges formally, since inversion
improves differences by two inverse powers. Set
\(e_{i+1}=g_i e_i,\ f_{i-1}=k_i f_i,\ e_0=f_0=1\).
The multipliers have orders \(A^n,A^{-n}\), so are
reciprocal by the determinant. The Wronskian
\(\mathcal W=e_{i+1}f_i-e_i f_{i+1}\) is constant and
\[
    \ell_i=\frac{e_i f_i}{\mathcal W}
     =(d_i-g_{i-1}^{-1}-k_{i+1}^{-1})^{-1}
     =d_i^{-1}+O(A^{-3}).
\]
For \(h_i=E_{2,i}/e_i^2\) the periodic equation becomes
\[
     d_i h_i-g_{i-1}^{-2}h_{i-1}-g_i^2h_{i+1}=1.
\]
After division by \(A^2\) its matrix is minus the forward
shift plus \(O(A^{-1})\), giving \(h_i=-A^{-2}+O(A^{-3})\).
Consequently \(\sum_i\ell_i^2 h_i=-n A^{-4}+O(A^{-5})\).
Put \(S=\sum_i s_i,\ P=\sum_i s_i s_{i+1}\).
Expanding \(H[0]^{-1}\) through two terms about the diagonal,
\[
 \begin{split}
  \ell^{\mathsf t}H[0]^{-1}\ell
    &=\sum_i d_i^{-3}+2\sum_i d_i^{-2}d_{i+1}^{-2}+O(A^{-5})\\
    &=S A^{-3}+(2n-6P)A^{-4}+O(A^{-5}),
 \end{split}
\]
using \(\sum_i s_i U_i=2P\). Dividing the transported
\(C_r\) by \(\mathcal W^2\) gives
\begin{equation}\label{eq:score}
   0=-2S A^{-3}+(12P-3n)A^{-4}+O(A^{-5}),\qquad
                        4P=n .
\end{equation}
A cyclic sign word has an even number \(2c\) of changes,
so \(P=n-4c\) and \(3n=16c\). Hence \(L\ge16\).

\paragraph{The permissible changes of the bits.}
The polynomial
\[
       \prod_{y}\left(Y-\sum_{i=0}^{n-1}y_i X^i\right)
\]
over the conjugate tuples has coefficients in \(\Z[b]\).
Indeed they are in \(\Q(b)\), integral over \(\Z[b]\),
and the latter ring is integrally closed. Reduce the
Laurent series modulo two and write \(v\) for a reduced
tuple. The leading coefficient of \(v\) at \(b\) is its
bit word, so the factors remain distinct. We have
\begin{equation}\label{eq:binary-equation}
                    v^{[2]}=(b\,\id+N_0)v
\end{equation}
with entrywise powers. Over \(\mathbb F_2\) put
\(C_0=0,\ C_1=U,\ C_{j+1}=U C_j+C_{j-1}\). Thus
\[
 C_j(N_0)=Z^j+Z^{-j},\qquad
 W=C_m(N_0)=Z^{-m}(1+Z^m)^2,\qquad
             B(U)=C_m(U)^{L/2},\quad B(N_0)=0 .
\]
We claim that for any \(F\in\mathbb F_2[U]\) coprime to
\(B\), \(F(N_0)\) permutes the list.

Take a monic irreducible \(\pi\) of degree \(k\) coprime
to \(B\). In the ring generated by the reduced tuples over
\(\mathbb F_2[b]\) specialize modulo a maximal ideal above
\(\pi(b)\). It exists by integrality from
\eqref{eq:binary-equation}. If \(\xi\) denotes the image of
\(b\), its successive squares through \(k\) conjugates
are the roots of \(\pi\). In this specialization
\[
     \widetilde v^{[2^k]}
         =\prod_{j=0}^{k-1}(\xi^{2^j}\id+N_0)\widetilde v
         =\pi(N_0)\widetilde v .
\]
The specialized product polynomial is fixed by this
Frobenius on coefficients, leaving \(X,Y\) formal.
Uniqueness of the monic linear factors in \(Y\) gives
a listed \(v'\) with \(\widetilde{v'}=\widetilde v^{[2^k]}\),
by comparing all coefficients of \(X\). Then
\(h=\pi(N_0)v-v'\) satisfies \eqref{eq:binary-equation}
and specializes to zero. The matrix in
\[
                 (\operatorname{diag}h+b\,\id+N_0)h=0
\]
specializes to \(\xi\id+N_0\), which is invertible by
\(B(N_0)=0,\ B(\xi)\ne0\). Thus \(h=0\) already before
specialization. Factorization and B\'ezout prove the claim.
Reading the leading coefficients in \(b\) gives the
permutation on the bit words. In particular each transformed
bit word satisfies the integer equality \eqref{eq:score}.

\paragraph{Averaging and its equality case.}
Take a listed \(\mu\) and set \(\eta=(1+Z)\mu,\ \rho=W\eta\).
Average over uniform \(f\) in \(\mathbb F_2[U]/(B)\), with
\(F=1+C_m f\), always a unit there. The transformed adjacent
differences are \(\eta+f(N_0)\rho\). Each nonzero binary
linear functional takes the two values equally often.
Averaging the score thus gives
\[
 \frac n4=\sum_{i\in I_0}(-1)^{\eta_i},\qquad
 I_0=\{i:(f(N_0)\rho)_i=0\text{ for every }f\}.
\]
In particular \(\#I_0\ge n/4\). Each \(i\in I_0\) is a
reflection center of \(\rho\) by taking \(f=C_j\).
Two successive centers with cyclic gap \(u\le3\) would give
period \(2u\) of \(\rho\), hence period \(\gcd(2u,n)\)
dividing \(4m\). This yields
\[
       0=(1+Z^{4m})\rho=Z^{-m}(1+Z^m)^6(1+Z)\mu .
\]
Multiplying by the appropriate polynomial gives
\((1+Z^{8m})\mu=0\), since \(1+Z\) divides \((1+Z^m)^2\).
This contradicts least period and \(L\ge16\).

All gaps must therefore equal four, and equality in the
average gives \(\eta_i=0\) on \(I_0\). Also
\(\eta_{i+jm}=\eta_{i-jm}\) at each such \(i\), since
\(C_j(W)=Z^{jm}+Z^{-jm}\) and \(C_j\) has zero constant
term. In each class modulo \(m\) choose \(i\in I_0\),
possible since \(m\) is odd. The sequence
\((\eta_{i+jm})_j\) has reflections about \(0,4\) in
these indices, hence period eight. Its entries at \(0,4\)
vanish and the remaining six are paired. Any \(8m\)
consecutive indices contain eight successive entries of
each such sequence, so their total in \(\mathbb F_2\)
is zero. Telescoping the definition of \(\eta\) once more
gives period \(8m\) for \(\mu\), a contradiction.
This proves the radial assertion.

\guide{In \file{HenonProof/Arithmetic} the finite-order
expansion in \file{SignCondition.lean} is performed at a
place with \(1/b\) of sufficiently high valuation. The
conjugate argument, binary action and averaging are in
\file{Conjugates.lean}, \file{UnitActions.lean} and
\file{Eight.lean}. The result used on real marks is
\lean{Henon.Arithmetic.radial_nonzero}.}
\subsection{A necessary equation at half the order}
\label{sub:half}

All valuations in the next three subsections are additive
above two, normalized by \(v(2)=1\), with \(v(0)=+\infty\).
For vectors take the minimum over the period. For algebraic
entries any such place can be used. Write \(O_v(c)\) for
a quantity of valuation at least \(c\). In particular
\(O_v(1)\) means divisible by two in the valuation ring.
All large-order estimates in these subsections will be
uniform in the complex word.

Let \(q=2J,\ J=2^j,\ j\ge8,\ \delta=4/q\), and take a
complex quadratic word of trace \(\zeta+\zeta^{-1}\) with
\(\zeta\) primitive of order \(q\). Put
\[
    b=d_0,\quad Y_i=(d_i-b)/2,\quad
    R(z)=\sum_{i=0}^{n-1}Y_i z^i,\qquad
                     D(z)=b-z-z^{-1}.
\]
The \(d_i\) are integral by Lemma~\ref{lem:incidence}.
So are the \(Y_i\). Indeed
\begin{equation}\label{eq:diff-word}
         Y_i^2+bY_i=Y_{i-1}+Y_{i+1}-Y_{-1}-Y_1 ,
\end{equation}
and reduction of squares proves integrality over the
ring generated by \(b\).

\paragraph{A root of the constant equation.}
Take \(U+U^{-1}=b\). Both choices are units.
The trace of the constant word is \(U^n+U^{-n}\), equal
modulo two to the given trace. The factors of the resulting
difference are \(U^n-\zeta,\ U^n-\zeta^{-1}\), up to
a unit. Their difference has valuation \(\delta\).
Indeed \(v(1-\zeta)=\delta/2\), with the same value on
odd powers. This follows by taking the product at one
of the linear factors of \(X^J+1\), since the odd geometric
sums are units. Squaring a unit at distance of valuation
\(a<1\) from one doubles that valuation. Thus by inverting
\(U\) if necessary,
\begin{equation}\label{eq:lift-root}
                U^n=\zeta+O_v(1-\delta).
\end{equation}
Let \(C,B\) be the coefficients taking initial values
\(v_0,v_1\) of the linear recurrence to \(v_n=Bv_0+Cv_1\),
and put \(A_0=\zeta-B\). The trial sequence \(U^i\)
satisfies the recurrence modulo two, as does \(U^{-i}\).
Subtracting gives
\[
 C(U-U^{-1})=U^n-U^{-n}+O_v(1),\qquad v(C)\le\delta .
\]
In particular \(C\ne0\), \(e_0=1,\ e_1=A_0/C\) is the
normalized eigenvector and
\begin{equation}\label{eq:wave-1}
                    e_i=U^i+O_v(1-2\delta).
\end{equation}
The first equation for the eigenvector has nonzero
coefficient \(C\) and the other follows by the trace.
For any even \(l\) we have \(0\le v(D(U^l))\le\delta\).
Indeed each of \(U^l-U^{\pm1}\) has valuation at most
that of the difference of the \(n\)-th powers, namely
\(\delta/2\), by \eqref{eq:lift-root}. Use the factorization
of \(D\).

\begin{lemma}\label{lem:principal}
If \(P_q=0\) in \eqref{eq:pure}, then
\begin{equation}\label{eq:principal}
    D(U^J)\sum_{i=0}^{n-1}X^i-2R(X)=O_v(2-5\delta),
                    \qquad X=U^q .
\end{equation}
\end{lemma}
\begin{proof}
The key is that we only need the modes through \(J\).
Use bilinear pairing \(\langle v,w\rangle=\sum_i v_i w_i\)
and put \(B_l=\langle E_l,S_{q-l}\rangle\), taking
\(S_1=0\) and setting \(B_{q-1}=0\). Then
\(B_l=B_{q-l}\) for \(2\le l\le q-2\) by transposition.
Give \(l\) weight \(l\) for \(l\le J\) and \(l-q\)
above \(J\). The weighted sum of \(B_l\) is
\(B_1+J B_J\). Expand the convolution and average the
weight over the three indices. The sum of the three
weights is \(q\) precisely when no index exceeds \(J\),
and zero otherwise. Hence
\begin{equation}\label{eq:half-action}
  \frac{P_q}q=-\frac{B_J}2-\frac{\mathcal L}3,\qquad
 \mathcal L=\sum_{\substack{a+b+c=q\\1\le a,b,c<J}}
                   \sum_{i=0}^{n-1} E_{a,i}E_{b,i}E_{c,i}.
\end{equation}
Here the triples with an index equal to \(J\) contribute
\(3B_J\) to the unweighted sum and \(P_q=-B_1\).

For \(1\le k\le j\) set
\(\delta_k=v(D(U^{2^k}))\) and put
\[
     r_l=\sum_{k=1}^j\floor{l/2^k}\delta_k,\qquad
     c_1=1,\quad c_{2^k}=c_{2^{k-1}}^2/D(U^{2^k})
                      \quad(1\le k\le j)
\]
with \(c_l=0\) at other \(l\le J\). Thus \(r_l\) is
superadditive, \(r_q=2r_J\), and \(v(c_l)=-r_l\) on the
powers of two. Define \(V_{l,i}=c_l U^{li}\) and
\(L_{l,i}=D(U^l)V_{l,i}\). The trial sequence \(V_l\)
has multiplier \(U^{ln}\) and forcing \(L_l+2Y V_l\) for
the actual position operator. For \(1\le l\le J\)
we prove
\begin{equation}\label{eq:half-errors}
 \begin{split}
 v(E_l)&\ge-r_l,\qquad
 v(E_l-V_l)\ge-r_l+
 \begin{cases}
  1-3\delta& l\ \text{even},\\
  1/2-\delta& l\ \text{odd},\ l<J-1,\\
  1/2-2\delta& l=J-1 ,
 \end{cases}\\
 v(S_l-L_l)&\ge-r_l+1-2\delta\qquad (2\le l\le J,\ l\ \text{even}).
 \end{split}
\end{equation}
An inverse with multiplier \(\zeta^l\) costs at most
\[
    v(1-\zeta^{l-1})+v(1-\zeta^{l+1})
\]
by the determinant and integral adjugate. This also applies
to comparing a trial sequence with a different unit multiplier,
by transferring the endpoint errors to the right side.
For \(V_l\) the endpoint errors have valuation at least
\(1-\delta-r_l\) by \eqref{eq:lift-root}.
The inverse loss for even \(l\) is \(\delta\). For odd
\(l>1\) one of \(l\pm1\) is twice an odd number. The
other is at most \(J\), so the total loss is at most
\(1/2+\delta\) if \(l<J-1\), and \(1+\delta\) at \(J-1\).

Start with \eqref{eq:wave-1}. In \(S_l\) every unequal
pair of indices occurs twice. By superadditivity these
terms have valuation at least \(1-r_l\) together. For
odd \(l<J-1\) this suffices. At \(l=J-1\) every pair
has an index which is not a power of two, since \(J-1\)
has more than two binary digits equal to one. We gain
at least \(1/2-\delta\) from that index by induction.
For even \(l\) the equal-index term differs from
\(V_{l/2}^2=L_l\) by terms of valuation at least
\(1-2\delta-r_l\). In fact in the square of the
difference we gain twice \(1/2-\delta\), and in the
cross term the factor two. Here \(l/2<J-1\).
This proves the source estimate and the same estimate
after subtracting \(2YV_l\). Applying the inverse proves
\eqref{eq:half-errors} by induction.

In \(\mathcal L\) pair triples under exchange of the
first two indices. Nonfixed triples contribute with a factor
two. When fixed, their repeated index lies strictly between
\(J/2\) and \(J\), hence is not a power of two. We gain
\(1-4\delta\) in the repeated factor by
\eqref{eq:half-errors}. Since \(r_q=2r_J\),
\[
              v(\mathcal L)\ge 1-4\delta-2r_J .
\]
By \eqref{eq:half-action}, vanishing of \(P_q\) implies
\(v(B_J)\ge2-4\delta-2r_J\).

Finally abbreviate \(V=V_J,\ L'=L_J,\ E=E_J,\ S=S_J\)
and \(F=L'+2YV\). For the actual and trial multipliers
the product differs from one by \(O_v(2)\). Indeed
\(v((U^n)^J-\zeta^J)\ge j+1-2\delta\) by successive
squaring in \eqref{eq:lift-root}. Thus
\[
      \langle E,F\rangle-\langle V,S\rangle=O_v(2-2r_J).
\]
This follows by summing the difference equations on one
period. Only the two endpoint Wronskians survive, related
by that product of multipliers, and all entries have
valuation at least \(-r_J\). Expand \(B_J\) using this
identity and \eqref{eq:half-errors} to get
\[
 \begin{split}
 B_J&=2\langle V,L'\rangle-\langle V,F\rangle+
                                 O_v(2-5\delta-2r_J)\\
 &=c_J^2\left(D(U^J)\sum_{i=0}^{n-1} X^i-2R(X)\right)
                                 +O_v(2-5\delta-2r_J).
 \end{split}
\]
The two other errors in the first line are
\(2\langle V,S-L'\rangle\) and
\(\langle E-V,S-F\rangle\), with the stated bounds.
Division by \(c_J^2\) proves \eqref{eq:principal}.
\end{proof}
\subsection{A bounded-degree consequence}

Let \(W\) be a primitive \(Lq\)-th root with \(W^n=\zeta\),
and write \(r=q\bmod m\). In particular \((r,m)=1\),
including \(r=0\) if \(m=1\). For \(0\le2k<L\) put
\[
       R_k(z)=\sum_{i=0}^{n-1}\binom ik Y_i z^i,\qquad
       Q_k(y)=
       \begin{cases}
        \sum_{i=0}^{m-1}y^i& L=1,\\
        R_k(y^r)& L>1 .
       \end{cases}
\]
Use the cleared polynomial
\begin{equation}\label{eq:probe}
         \Pi_k=(CW)^{m+rn} Q_k(A_0/(CW)).
\end{equation}
For fixed \(n\) these have bounded degree independent of
\(q\), as polynomials in the entries, the differences
\(Y_i\), \(\zeta\) and \(W\). We claim that
\begin{equation}\label{eq:probe-small}
    (L+5)\delta<1/L,\quad P_q=0
       \quad\Longrightarrow\quad v(\Pi_k)\ge1/(2L)
                                     \quad(2k<L).
\end{equation}

By \eqref{eq:lift-root} there is an \(m\)-th root of unity
\(\Omega\) with
\[
         v(U/W-\Omega)\ge (1-\delta)/L .
\]
Indeed taking a square root of a unit close to one costs
at most a factor two in the lower bound here, and distinct
odd roots are distinct in the residue field. Factoring
the odd-power difference proves the assertion. By
\eqref{eq:wave-1}, \(A_0/(CW)\) is within valuation
\(1/(2L)\) of \(\Omega\). If \(L=1\), we must have
\(\Omega\ne1\), for otherwise \(X=U^q\) reduces to one,
the geometric sum in \eqref{eq:principal} is a unit, and
\(v(D(U^J))\le\delta<1\) contradicts that equation.
Now \(Q_0(\Omega)=0\) as required.

Suppose \(L>1\), put \(\Gamma=\Omega^q\) and
\(h=X/\Gamma-1\). Then \(v(h)=2/L\). To see this, use
\(v(U^n-1)=\delta/2\), \(U/\Omega\equiv1\) in the
residue field, and the exact doubling rule below valuation
one. It gives \(v(U/\Omega-1)=2/(Lq)\), and \(j+1\)
squarings give the result, including \(L=2\).
Also \(v(X^n-1)\ge j+2-2\delta\) by \eqref{eq:lift-root}.
Since \(v(X-1)\le2/L\), \eqref{eq:principal} implies
\begin{equation}\label{eq:near-profile}
                     v(R(X))\ge1-5\delta .
\end{equation}

We prove by induction on \(k<L/2\) that on the whole
squaring orbit of \(\Gamma\),
\begin{equation}\label{eq:moment-small}
              v(R_k(z))\ge1-(k+1)\delta .
\end{equation}
Put \(B_0=1-k\delta\), so all lower-index moments are
\(O_v(B_0)\). In the Taylor equation
\(R(X)=\sum_a R_a(\Gamma)h^a\), the terms above \(k\)
have valuation at least \(2(k+1)/L\). Hence
\[
 v(R_k(\Gamma))\ge
       \min(1-5\delta,B_0,2(k+1)/L)-2k/L\ge1/L
\]
by the strict size condition in \eqref{eq:probe-small}.

For an upgrade at each squaring we have
\begin{equation}\label{eq:moment-square}
       R_k(z)^2+D(z^2)R_k(z^2)=O_v(B_0).
\end{equation}
Here are the coefficient details. In residue modulo two,
\((1+h')^n=1+O((h')^L)\) as a formal polynomial.
Thus with \(w=z^2(1+h')\) the transform
\(\sum_i Y_i w^i\) is multiplied by \(w^{-1}\) or \(w\)
under cyclic shift or its inverse, modulo two through
degree \(L-1\). For the constant sequence, the geometric
sum vanishes modulo two through degree \(L-2\), by
division by \(w-1\), losing one order at \(z=1\).
Apply the transform at degree \(k\) to \eqref{eq:diff-word}.
For \(Y_i^2\) the coefficient equals \(R_k(z)^2\)
modulo two by the binomial coefficients modulo two.
All contributions of lower moments on shifting are
\(O_v(B_0)\). This proves \eqref{eq:moment-square}.

For \(z^m=1\) the two-factor argument for \(D\) gives
\(v(D(z))\le\delta\) since \(v(U^n-1)=\delta/2\).
A lower bound \(a\ge1/L\) at one root therefore gives
\(\min(B_0,2a)-\delta\) at its square. Up to the cap
\(B_0-\delta\) this gains at least \(1/L-\delta>0\).
The orbit is periodic since \(m\) is odd. Iterating
proves \eqref{eq:moment-small} at every root in it.
Since \(\Gamma=\Omega^r\), evaluation of the integral
polynomial \(Q_k\) at the above approximation to \(\Omega\)
and multiplication by the integral clearing factor prove
\eqref{eq:probe-small}.

\subsection{Specializing a small value}

An argument is needed to transfer \eqref{eq:probe-small}
to a limit of angles in the ordinary complex topology.
Smallness for a valuation need not pass to such a limit.
The following lemma is what makes the bounded degree of
\eqref{eq:probe} useful.

\begin{lemma}\label{lem:sparse}
Let \(W_j\) be primitive roots of orders powers of two
tending to infinity, with complex limit \(W_*\).
Suppose \(\xi_j\) are algebraic integers in \(\Q(W_j)\),
bounded by a common constant in every complex embedding.
Suppose also that the sequence, regarded as an element
of the field of germs along a nonprincipal ultrafilter,
is integral over \(\Z[W,W^{-1}]\), where \(W=[W_j]\).
If \(v(\xi_j)\ge c>0\) along that ultrafilter then the
complex ultralimit \(\xi_*\) has positive valuation at
any place above two at which \(W_*\) is a unit.
\end{lemma}
\begin{proof}
Write the order as \(2h\). The powers \(1,W_j,\ldots,W_j^{h-1}\)
are an integral basis in this case. For completeness,
the trace pairing on this basis has determinant up to sign
a power of two, by summing the odd powers of a primitive
root. Thus only denominators at two are possible in an
integral element. In the triangular basis of powers of
\(1-W_j\) the valuations of rational multiples have distinct
fractional parts \(a/h\), \(0\le a<h\), so no denominator
at two is possible either. This uses
\(v(1-W_j)=1/h\) as above. The same trace computation with
complex conjugation shows that the mean of the squared
moduli over embeddings equals the sum of squares of the
integral coefficients. Thus the sum of their absolute
values is bounded. Each \(\xi_j\) is a sum of a bounded
number of roots of dyadic order, absorbing signs into
the roots.

In the field of germs two sequences are equal if they
agree on a set in the ultrafilter. The number of summands
can be fixed there. In this field every finite
zero sum of germs of roots of dyadic order
breaks into opposite pairs. Indeed at each index collect
the terms in the power basis for the largest order and use
linear independence, then fix one of finitely many pairings.
Ultralimits of the roots exist by compactness of the
unit circle and multiplication respects them. Extend the
chosen place to the field of auxiliary limits if necessary,
first by the Gauss valuation on a transcendence basis
and then by algebraic extension. Give each germ weight
equal to the absolute value of its limit at this place.
These weights multiply, and opposite terms
have the same weight. Consequently cancellation of a sum
takes place separately at each weight.

Remove opposite pairs in \(\xi=[\xi_j]\). If its largest
remaining weight were \(w>1\), the sum of terms of weight
\(w\) would be nonzero. In a monic relation of degree
\(d\) for \(\xi\), its \(d\)-th power would be the whole
part of weight \(w^d\), since coefficients in
\(\Z[W,W^{-1}]\) are sums of terms of weight one.
This is impossible in a field. Thus all remaining weights
are at most one.

Take \(2^a c\ge1\). At each relevant index every
coefficient of \(\xi_j^{2^a}\) in the integral power
basis is even. Indeed apply the triangular-basis
valuation argument to \(\xi_j^{2^a}/2\). Expand the
power as products of the remaining summands of \(\xi\).
Each product at index \(j\) is a signed basis element
\(\pm W_j^i\), \(0\le i<h\). Its unsigned multiplicity
has the parity of its signed multiplicity. Thus the
products can be paired up to sign. Fix a pairing on a
set in the ultrafilter. At the limit each product is
integral by its weight, and the two terms in each pair
give zero together in the residue field. This proves
the assertion for \(\xi_*^{2^a}\) and hence for \(\xi_*\).
\end{proof}
\paragraph{Application to the cleared polynomials.}
Fix \(n,k,r\) and a sequence of failures \(P_q=0\) at
dyadic orders tending to infinity with \(q\bmod m=r\).
Suppose \(d_i,W\) tend in the complex topology to
\(d_{i,*},W_*\). We assert that at every place above two
with \(W_*\) a unit,
\begin{equation}\label{eq:failure-limit}
            v(\Pi_k(d_*,W_*^n,W_*))>0 .
\end{equation}
The tuple of differences in the evaluation is defined by
the same formula as before. To apply Lemma~\ref{lem:sparse},
at each order take the monic polynomial with roots the
distinct values of \(\Pi_k\) from all complex failures
at this \(\zeta=W^n\), padding by zeros to degree
\(n2^{n-1}\). The degree bound is Lemma~\ref{lem:incidence}.
All values are algebraic integers by \eqref{eq:probe} and
\eqref{eq:diff-word}. The set of failures is invariant under
conjugation over \(\Q(W)\), since the modes in
\eqref{eq:pure} with \(e_0=1\) obey algebraic equations.
The coefficients therefore belong to \(\Q(W)\).

There is a uniform bound for all their complex conjugates.
Indeed, for a word with \(|\zeta|=1\) the maximum of
\(|e_i|\) in the linear recurrence gives some \(|d_i|\le2\).
If \(M=\max_i|d_i|\), \eqref{eq:scaled-word} then gives
\(|4a|\le4+4M\) and \(M^2\le4+8M\), so \(M\le9\).
The recurrence now bounds \(C,B\) by \(10^n\).
In the expanded polynomial \eqref{eq:probe} all powers
of \(CW\) are nonnegative, so the cleared values have
a bound depending only on \(n\). No lower bound on
\(|C|\) is needed. This also bounds the coefficients by
the fixed degree. Every conjugate is covered since its
multiplier is still primitive.
For the monic relations in the germ field, select an
ordered list of the roots with their words, fixing the
padding on a set in the ultrafilter. Each word in the
germ field satisfies \eqref{eq:scaled-word} and the fixed
trace equation with trace \(W^n+W^{-n}\). The integral
reduction of Lemma~\ref{lem:incidence} applies over
\(\Z[W,W^{-1}]\). Thus the roots as germs and all
symmetric coefficients are integral there.

By \eqref{eq:probe-small} all nonleading coefficients
have valuation at least \(1/(2L)\). Lemma~\ref{lem:sparse}
applies to each. The limiting monic equation consequently
has all roots of positive valuation, by comparison of
the leading term with all others at any argument of
nonpositive valuation. This proves \eqref{eq:failure-limit}.

\subsection{Finding a center on the prescribed side}

Take a mark as in the first assertion of
Theorem~\ref{thm:primary-samples}, and use a star on its
entries and multiplier. The solutions in \eqref{eq:twist-coeff}
vary continuously along the local turn graph by the
determinants, and \(C_r\ne0\) at the chosen point.
For every sufficiently large power of two \(q\)
and each \(0\le i<m\)
choose \(p_i\) odd satisfying \eqref{eq:sample-direction}
with \(m\mid p_i+iq\). This selects a class modulo \(2m\)
in an interval of that length, and \(0<2p_i<q\)
eventually. Put
\[
  W_i=\exp\big(2\pi\ii(p_i/q+i)/n\big),\qquad
  W_{i,*}=\exp\big(2\pi\ii(t+i)/n\big).
\]
The first has order \(Lq\), since \((p_i+iq)/m\) is odd.
At the limit \(W_{i,*}^n=\zeta_*\) and the \(L\)-th
powers of these \(m\) limits are distinct.

Suppose there are infinitely many levels on which none
works. Pass to a subsequence with fixed \(r=q\bmod m\).
On each chosen branch all angular tests must then vanish.
By \eqref{eq:failure-limit} the \(\Pi_k\)'s have positive
valuation at the limiting word for every one of the
\(W_{i,*}\), provided the latter are units.

Choose a place at which the transcendental \(T_*\) is
a unit, for instance the extension of the Gauss valuation
on \(\Q(T_*)\) above two. Only a finite algebraic extension
is needed for the word by Lemma~\ref{lem:incidence}.
Equivalently one can send \(T_*\) to a transcendental
unit in an algebraic closure of the two-adic field and
extend the embedding. Then \(\zeta_*,W_{i,*}\) are units
and \(\zeta_*-\zeta_*^{-1}\) is a unit as well. The proof
of \eqref{eq:lift-root} and \eqref{eq:wave-1} now works
with \(\delta=0\). We have a common choice of \(U\) for
the limiting word, \(C\) a unit, and
\[
           U^n=\zeta_*+O_v(1),\qquad A_0/C=U+O_v(1).
\]
For each \(i\), \(U/W_{i,*}\) reduces to an \(m\)-th root
of unity. These reductions are distinct since the ratios
of the \(L\)-th powers are distinct odd roots relative
to any one of them. Taking their \(r\)-th powers still
gives all \(m\)-th roots. When \(L=1\) choose the reduction
one. Then \(Q_0\) reduces to \(m=1\) in characteristic two,
contradicting \eqref{eq:failure-limit}.

For \(L>1\) reduce the polynomial \(R\) of the limiting
word in the residue field. If every \(\Pi_k\) as above
has positive valuation at every \(W_{i,*}\), the first
\(L/2\) coefficients of \(R(z(1+h'))\) in \(h'\), namely
the \(R_k(z)\), vanish at every \(m\)-th root \(z\).
These roots are nonzero and distinct. Thus the reduced
polynomial is divisible by
\[
                 (z^m-1)^{L/2}=z^{n/2}-1 .
\]
Its degree is below \(n\). Comparing the two halves
gives \(v(Y_{i+n/2}-Y_i)>0\) for every \(i\).
Let \(h_i=Y_{i+n/2}-Y_i\). Subtracting
\eqref{eq:diff-word} from its half shift gives
\[
                (d_i+h_i)h_i=h_{i-1}+h_{i+1}.
\]
This nonzero periodic solution, nonzero by primitivity,
forces trace two for the slopes \(d_i+h_i\).
But their trace reduces to \(T_*\), a unit, a contradiction.
This proves the first part of Theorem~\ref{thm:primary-samples}
and completes A2.

\guide{The half-order identity and its precision are in
\file{HenonProof/Arithmetic/Action.lean} and
\file{Principal.lean}. The bounded-degree implication is
\lean{Henon.Arithmetic.Two.Experiment.test_small}. The
arguments with roots of unity and complex limits lead to
\lean{Henon.Arithmetic.Ultra.failure_transfer}.
See \lean{Henon.Arithmetic.Branch.tests} and
\lean{Henon.Arithmetic.dense_centers} for the physical
selection.}
\subsection{Heights and the turn loss}
\label{sub:height}

For the metric conclusion the nonzero coefficients need a
lower bound. We give the details also at orders other than
powers of two, since a different use of the same estimate
will be needed for the second resonance.

Let \(\zeta\) be primitive of order \(q\ge5\). Consider
all complex words of length \(n\) with trace
\(\zeta+\zeta^{-1}\) and \(C\ne0\), using the notation
\(v_n=Bv_0+Cv_1,\ A_0=\zeta-B\) above. Normalize the
first vector in \eqref{eq:pure} by \((C,A_0)\).
Use \(b=2\) at dyadic orders and \(b=q\) in general.
For the present normalization,
\begin{equation}\label{eq:arith-height}
                 V=(b^2)^{q-2}P_q
\end{equation}
is an algebraic integer. In fact \(b/(1-\zeta^j)\) is
integral for \(1\le j<q\), by the geometric sum to
\(-1\) in the dyadic case and the derivative of the
geometric sum in general. Each intermediate determinant
has the two factors \(1-\zeta^{l\pm1}\) up to a unit.
The adjugate formula and induction on the convolution give
integrality of \((b^2)^{l-1}E_l\) and then of \(V\).
Take the distinct nonzero values at each multiplier.
There are at most \(n2^{n-1}\) by Lemma~\ref{lem:incidence}.
Over all primitive multipliers together their product is
a nonzero rational integer by invariance under conjugation.
Thus the sum of \(\log^+(1/|V|)\) is bounded by the sum of
\(\log^+|V|\), where \(\log^+x=\max(0,\log x)\).

\begin{lemma}\label{lem:divisor-cost}
For each primitive root of order \(q\) there is a number
\(D_\zeta\ge0\), with \(\sum_\zeta D_\zeta=O(q)\),
such that
\[
               \log^+|V|\le C_0 q(n+\log b+D_\zeta)
\]
with \(C_0\) absolute. The same control of divisors applies
to the recursion with a polynomial nonlinearity of fixed
degree, with constants for the bounds on its coefficients
and the linear transfer.
\end{lemma}
\begin{proof}
For integers \(d\ge0\) put \(h_d=2^d\) unless some
\(0<j<2^d\) with \(j<q\) satisfies
\(|1-\zeta^j|\le2\cdot8^{-d}\), in which case put \(h_d=1\).
We need only \(0\le d\le\lceil\log_8 q\rceil+1\), since
a nontrivial \(q\)-th root has distance at least \(4/q\)
from one. At each \(d\), at most \(C q 2^{-d}\) roots
are exceptional in the definition of \(h_d\). Indeed the
number of possible nontrivial image roots is \(O(q8^{-d})\)
by the chord bound
\(|1-\exp(2\pi\ii k/q)|\ge4\min(k,q-k)/q\).
For a given \(j\) there are at most \(j\) preimages and
\(\sum_{j<2^d}j\le4^d\). Hence
\[
              D_\zeta=\sum_d h_d^{-1},\qquad
                           \sum_\zeta D_\zeta=O(q).
\]

Expand a coefficient recursively into rooted ordered trees,
with leaves of degree one. Each internal vertex has at least
two children and degree the sum of their degrees. The final
projection in \(P_q\) costs no inverse. Every other internal
vertex of degree \(l\) has \(2\le l\le q-2\) and incurs
two scalar divisors \(1-\zeta^{l\pm1}\). Fix \(d\) and one
of the signs. Mark vertices with divisor of modulus at most
\(8^{-d}\). Each marked degree is at least \(h_d/2\), and
distinct marked degrees differ by at least \(h_d\), by the
definition of \(h_d\) and the triangle inequality.
There are \(O(q/h_d)\) marked vertices. In the forest of
marked vertices with edges to their nearest marked ancestors,
each terminal vertex uses at least \(h_d/2\) leaves.
A vertex with just one child in this forest uses at least
\(h_d\) further leaves outside that child. These counted
sets are disjoint, and the number of vertices with two or
more children is bounded by the number of terminal vertices.
Summing in \(d\) and the sign gives a total logarithmic
divisor cost at most \(Cq D_\zeta\) along each tree,
by rounding the logarithms up in units of \(\log8\).

All other factors at one vertex cost \(\exp(O(n))\).
Indeed \(|d_i|\le9\) as proved above, the initial column
and \(A_0\) are bounded by \(2\cdot10^n\), and each minor
is at most a fixed constant to the power \(n\) by the
row norm bound. This includes summation over entries in
the inverse and the final projection. The number of trees
is at most exponential in \(q\), since there are at most
\(2q\) vertices and traversal is encoded by a sequence of
down and up steps. Thus summation and the factor in
\eqref{eq:arith-height} give the stated estimate. The
argument for higher degree uses exactly the same count
with the corresponding bound on each nonlinearity.
\end{proof}

The product bound now yields
\begin{equation}\label{eq:global-height}
       \sum_\zeta\ \sum_{V\ne0}\log^+(1/|V|)
                     \le C_1 n2^n (n+\log b)q^2 .
\end{equation}
For a physical word with the original normalization
\(e_0=1\), \(|C|/\lambda\le\|(C,A_0)\|\), because
\(2|\im e_1|\le1+|e_1|^2\). By homogeneity,
\[
         |V|\le|\mathcal B|\exp(C_2 q(n+\log b)).
\]
Similarly for any complex word used above,
\(|V|\le J_q\exp(C_2 q(n+\log b))\).
In particular for a nonzero test we have
\begin{equation}\label{eq:J-height}
             \log^+(1/J_q)\le C_3 n2^n(n+\log q)q^2.
\end{equation}

For fixed \(n,\eta\) and large dyadic \(q\), flag any
odd \(0<p<q/2\) for which a nonzero value at its multiplier
has \(\log^+(1/|V|)>(\eta/2)q\log q\). By
\eqref{eq:global-height} with \(b=2\) the number flagged
is at most \(C(n,\eta)q/\log q\). All unflagged nonzero
physical tests satisfy \eqref{eq:primary-size}.
Take the union of the closed intervals of radius
\((1+2m)/q\) about flagged turns. Their diameters tend to
zero and their total \(\omega\)-cost is bounded independently
of the level. Along any prescribed infinite sequence of
levels the \emph{liminf} of these unions has finite
\(\bH^\omega\) measure. Each intersection over a tail has
covers of that cost at arbitrarily small mesh, and the
tail intersections increase. Off that set, at infinitely
many levels every numerator in \eqref{eq:sample-direction}
is unflagged. Applying the first part at each realization
and discarding countably many critical marks and algebraic
traces proves Theorem~\ref{thm:primary-samples}.

\guide{The formal bound uses a superadditive majorant on
degrees in \file{HenonProof/Arithmetic/Potential.lean}
to count the same small divisors. See
\lean{Henon.Arithmetic.Height.global_bound},
\lean{Henon.Arithmetic.primary} and the covering argument
in \file{HenonProof/Metrics}.}

\section{Common orders for the second resonance}\label{sec:secondary}

In the second sampling for A3, the period \(M=nq\) of
the word already contains the large order \(q\) of the
first resonance. We need a list of new orders that works
simultaneously at all realizations. We use the quadratic
family \(x_{i-1}+x_{i+1}=a-x_i^2\), allowing both \(a\)
and the positions to be complex. The tests are those of
\eqref{eq:cyclic} and \eqref{eq:pure}. As in
Section~\ref{sec:arithmetic}, \(C\) is the coefficient of
\(v_1\) in \(v_M\) for the homogeneous recurrence with
initial data \(v_0,v_1\).

\begin{theorem}\label{thm:orders}
Fix \(n=m2^s\), where \(m\in\{1,3,5\}\) and \(s\) is
a nonnegative integer. Fix a positive integer \(d\).
For every sufficiently large power of two \(q\),
put \(M=nq\). There is a set
\(\mathcal N\) of at least \(q\) integers \(N\ge5\) with
\begin{equation}\label{eq:orders-window}
 \begin{gathered}
     0.009\,q\log q/d\ \le\ \log N\ \le\ 0.011\,q\log q/d,\\
     |\log N-\log N'|>1
                \qquad (N,N'\in\mathcal N,\ N\ne N').
 \end{gathered}
\end{equation}
For every \(N\in\mathcal N\), every primitive \(N\)-th root
\(\zeta\) and every primitive complex mark of length \(M\)
with trace \(\zeta+\zeta^{-1}\), we have
\begin{equation}\label{eq:orders-pass}
               C\ne0,\qquad P_N\ne0,\qquad
                         J_N\ge\exp(-N^{2.005}).
\end{equation}
\end{theorem}

\subsection{The list and the power-of-two case}

The choice \(d=10^6\) will suffice. Write \(q=2^\ell\),
\(L=2^{s+\ell}\), so \(M=mL\). Take
\[
 (r_m,\epsilon_m)=
 \begin{cases}
   (0,0)&m=1,\\
   (1,1)&m=3,\\
   (2,1)&m=5,
 \end{cases}
 \qquad
 j_i=4\left(\floor{\frac{q\ell}{400d}}+i\right)+r_m,\qquad
 N_i=2^{j_i}+\epsilon_m
\]
for \(0\le i<q\). Consecutive ratios are at least eight
and \(\log N_i=0.01\,q\log q/d+O(q)\) uniformly. This
gives \eqref{eq:orders-window}. All the exponents
\(j=j_i\) satisfy \(j\ge8\ell\) for large \(\ell\).
Once \(C P_N\ne0\), \eqref{eq:J-height} gives the last
inequality in \eqref{eq:orders-pass}, since
\[
       C_3 M2^M(M+\log N)=\exp(O_n(q))=o(N^{0.005})
\]
for fixed \(n,d\).

For \(m=1\) use Lemma~\ref{lem:principal} and its consequence
\eqref{eq:moment-small} with period \(M=L\), order \(N=2^j\)
and \(\delta=4/N\). Here \((M+5)\delta<1/M\), and the
calculation preceding that lemma gives \(C\ne0\).
The projected root \(\Gamma\) in that calculation is
one, since \(m=1\). Thus \(P_N=0\) would give, with
\(Y_i=(d_i-d_0)/2\),
\[
      v\left(\sum_{i=0}^{M-1}\binom ik Y_i\right)
                    \ge 1-(k+1)\delta\ge 1/M\qquad(2k<M).
\]
Reduce the valuation ring modulo the ideal \(v\ge 1/M\).
In this ring of characteristic two, \(\sum_iY_i z^i\)
is divisible by
\((z-1)^{M/2}=z^{M/2}-1\). The two halves therefore
agree, so \(v(h_i)\ge1/M\) for \(h_i=Y_{i+M/2}-Y_i\).
In characteristic zero, \(h\ne0\) by primitivity and
\eqref{eq:diff-word} gives
\[
                 (d_i+h_i)h_i=h_{i-1}+h_{i+1}.
\]
This periodic solution forces trace two for the slopes
\(d_i+h_i\) by \eqref{eq:cyclic}. By integrality of the
trace polynomial, \(v(2-T)\ge1/M\), whereas
\(2-T=-(\zeta-1)^2/\zeta\) has valuation \(\delta\).
This proves the theorem for \(m=1\).

For the two remaining odd parts we use \(N=2^j+1\).
Oddness of \(N\) keeps the intermediate determinants
invertible modulo two, while the power of two in \(N-1\)
simplifies the final quadratic source in characteristic
two. The lower bound on \(j\) will be independent of
the period.

\begin{proposition}\label{prop:orders-mixed}
Let \(m=3\) or \(5\), \(f=\operatorname{ord}_m(2)=m-1\).
Take \(L=2H\) with \(H\ge2\) a power of two, \(M=mL\)
and \(N=2^j+1\), \(j\equiv f/2\pmod4\). For all
sufficiently large \(j\) depending only on \(m\),
\(C P_N\ne0\) for all the marks and multipliers in
Theorem~\ref{thm:orders} at these lengths and orders.
\end{proposition}

Assuming \(P_N=0\), we obtain two weighted sums that
must vanish. Their weight selects one nontrivial
character of the odd part. After removing this character,
the first sum can vanish by cancellation of the terms
\(H\) places apart. We prove that this is the only
possibility. The second sum then measures an interaction
with the component of the word that still detects the
full period. We show that it survives by reducing two
calculations over a residue field to bounded periods.

\subsection{Two weighted sums forced by vanishing}

Use the notation of Proposition~\ref{prop:orders-mixed}
throughout the proof, taking \(j\ge3\). In particular
\(2^j\equiv-1\bmod m\) and \(m\mid N\).
Fix a place above two, with \(v(2)=1\),
and let \(\bO\) be its valuation ring, enlarged in the
algebraic closure as needed. We use both
\[
          \mathcal D=\bO/2\bO,\qquad
          \kappa=\bO/\{x:v(x)>0\}.
\]
An element of \(\mathcal D\) is a unit exactly when it
has nonzero image in \(\kappa\). Keeping the full quotient
\(\mathcal D\) will matter when testing sums with weights
close to one.

\paragraph{Choice of a root.}
Use \(b=d_0,\ Y_i=(d_i-b)/2\) as before. They are integral
by Lemma~\ref{lem:incidence} and \eqref{eq:diff-word}.
The reduction of \(\zeta\) in \(\kappa\) still has order
\(N\), since a geometric sum of odd length at a unit
reducing to one is a unit. In particular \(T\) is a unit.
In the proof of \eqref{eq:lift-root} the two factors now
differ by a unit, so we can choose
\[
             U+U^{-1}=b,\qquad U^M\equiv\zeta\pmod2.
\]
The calculation of \eqref{eq:wave-1} shows that \(C\)
is a unit and \(e_i\equiv U^i\pmod2\) for \(e_0=1\).
Write \(u,\beta,p\) for the reductions of \(U,b,Y\) in \(\mathcal D\), retaining
these letters in \(\kappa\). We also retain the names of
other integral quantities upon reduction, specifying the
ring when needed.

In \(\kappa\) the order \(k\) of \(u\) is \(mN\).
Indeed \(k\) is odd and \(k/\gcd(k,mL)=N\). As the
prime \(m\) divides \(N\), the gcd must equal \(m\).
Choose the unique \(m\)-th root of unity \(\lambda\)
in \(\bO\) reducing in \(\kappa\) to \(u^{-N}\).
It is primitive. Set
\begin{equation}\label{eq:orders-phase}
      \alpha=\zeta/U^M,\qquad X=U^N,\qquad Z=\lambda X,
      \qquad Z^M=X^M=\alpha^{-N}.
\end{equation}
Thus \(\alpha\equiv1\bmod2\) and \(Z\) reduces to one
in \(\kappa\). In that field \(p\) has least period \(M\).
Indeed for a shorter period \(k\) the differences
\(h_i=Y_{i+k}-Y_i\) would have positive valuation. The
same perturbed trace argument as above would imply
\(T=0\) in \(\kappa\).

For any sequence \(w\), write
\[
 [w]_{P,a}=\sum_{i=0}^{P-1}a^i w_i,\qquad
 \Sigma_P w=[w]_{P,1},\qquad (Sw)_i=w_{i+1}.
\]
Use \(t(a)=a+a^{-1}\) for units, so \(\beta=t(u)\).
In characteristic two put
\[
   \Delta=1+S,\quad W_a=aS+a^{-1}S^{-1},\quad
   \mathcal L_a=\beta+W_a,\quad
   \partial_u=u+u^{-1}S^{-1},\quad
   \mathcal L_u=\Delta\partial_u .
\]
We use pointwise products of sequences, and write
\(w^{[k]}\) for entrywise powers when operators occur
in the same formula. By \eqref{eq:diff-word},
\begin{equation}\label{eq:orders-sites}
                    p^{[2]}=\mathcal L_1 p+c
\end{equation}
in \(\mathcal D\), with \(c\) constant.

\begin{lemma}\label{lem:orders-sums}
Write \(f_{l,i}=U^{-li} E_{l,i}\) for \(1\le l\le N-2\).
If \(P_N=0\) then
\begin{equation}\label{eq:orders-vanish}
   [Y]_{M,X}\equiv0\pmod2,\qquad
   \alpha\equiv1\pmod4\ \Longrightarrow\
                       [Y f_1]_{M,X}\equiv0\pmod4 .
\end{equation}
\end{lemma}
\begin{proof}
The intermediate determinants in \eqref{eq:pure} are
units, since the order of \(\zeta\) is preserved in
\(\kappa\). All modes are integral and
\(f_{l,i+M}=\alpha^l f_{l,i}\). In \(\mathcal D\) each
\(f_l\) is constant. This holds for \(f_1\) by the choice
of \(U\). For \(l\ge2\) the reduced equation is
\(\mathcal L_{u^l}f_l=\sum_{h=1}^{l-1} f_h f_{l-h}\)
on \(M\)-periodic sequences. Its solution is unique by
the same determinant, and the right side is shift invariant
by induction.

In \(\bO\) write \(a_l=f_{l,0}\), \(f_l=a_l+2g_l\).
For \(2\le l\le N-1\) the quadratic source
\(-U^{-li}F_{l,i}\) satisfies the exact identity
\begin{equation}\label{eq:orders-source}
 \begin{split}
 \sum_{h=1}^{l-1} f_h f_{l-h}&=s_l+4D_l,\qquad
      s_l=\sum_{h=1}^{l-1}a_h a_{l-h},\\
 D_l&=\sum_{h=1}^{l-1}(a_h g_{l-h}+g_h g_{l-h}).
 \end{split}
\end{equation}
The terms linear in the \(g_h\) occur in equal pairs.
Put \(s_1=D_1=0\). In \(\mathcal D\), \(s_{2h}=a_h^2\)
and \((\beta+t(u^l))a_l=s_l\) for \(2\le l\le N-2\),
with the factor a unit by the order of \(u\) in \(\kappa\).
Since \(a_1=1\) and \(N-1=2^j\), \(s_{N-1}\) is a unit.

Since \(e_i=U^i f_{1,i}\), the assumption \(P_N=0\)
now reads
\[
        s_{N-1}[f_1]_{M,X}=-4[f_1D_{N-1}]_{M,X}.
\]
On summing the tangent equation with the same weights
we get
\begin{equation}\label{eq:orders-tangent}
       2[Y f_1]_{M,X}\equiv
                  (t(U/X)-b)[f_1]_{M,X}\pmod8.
\end{equation}
Indeed the shift \(S\) acts in this sum by \(X^{-1}\)
and \(S^{-1}\) by \(X\) up to endpoint errors divisible
by \(X^M\alpha-1=\alpha^{1-N}-1\). This lies in \(8\bO\)
by two squarings from \(\alpha\equiv1\bmod2\).
It follows already that \([Y]_{M,X}\equiv0\bmod2\).

Suppose now \(\alpha\equiv1\bmod4\). Then all \(g_l\)
are \(M\)-periodic in \(\mathcal D\). Substitute
\(f_l=a_l+2g_l\) and \eqref{eq:orders-source} in
the equations before reduction. The discrepancy
\((b-t(U^l))a_l-s_l\) is divisible by two. Dividing
the full equation by two and reducing gives
\begin{equation}\label{eq:orders-correction}
        \mathcal L_{u^l} g_l=a_l p+c_l,\qquad
        1\le l\le N-2,\qquad c_1=0 ,
\end{equation}
where \(c_l\) is the reduction of
\((s_l-(b-t(U^l))a_l)/2\). Here \(X^M=1\) in \(\mathcal D\)
and \(X-1\) is a unit, so constants have zero weighted
sum. The factor multiplying \([g_l]_{M,X}\) is
\(\beta+t(u^l/X)\), a unit since \(u^{l-N}\ne u^{\pm1}\)
in \(\kappa\). Thus \([g_l]_{M,X}=0\) in \(\mathcal D\).

The products \(g_h g_{N-1-h}\) cancel in pairs in
\(\mathcal D\), except for \(g_J^2\),
\(J=(N-1)/2\). By \eqref{eq:orders-sites},
\([p^{[2]}]_{M,X}=0\). Square \eqref{eq:orders-correction}
entrywise at \(J\) and sum with weights \(X^i\).
The factor is now \(\beta^2+t(u^{2J}/X)=\beta^2+\beta\),
a unit since \(u\) has order greater than three in
\(\kappa\). Hence \([g_J^2]_{M,X}=0\) as well.
This proves \([f_1D_{N-1}]_{M,X}\equiv0\bmod2\).
Consequently \([f_1]_{M,X}\equiv0\bmod8\), giving the
second assertion by \eqref{eq:orders-tangent}.
\end{proof}

\guide{The two congruences come from
\lean{Henon.Arithmetic.Mixed.Correction.vanish} in
\file{HenonProof/Arithmetic/CarrierVanishing.lean}.
The reduction for \(m=1\) is in \file{DyadicSecondary.lean}
in the same directory.}

\subsection{Differences, characters and correlations}

We collect the facts about periodic sequences in
characteristic two used below. Call a period dyadic if
it is a power of two. Periods need not be least periods.
In \(\mathcal D\) or \(\kappa\), for a sequence \(w\)
of dyadic period \(P\) define
\[
             \operatorname{rk} w
                =\min\{r\ge0:\Delta^r w=0\}.
\]
Indeed \(\Delta^P=1+S^P\), so the rank is at most \(P\).
Period \(P'\) for any power of two \(P'\) is equivalent
to rank at most \(P'\). For rank \(r>0\) the last
difference \(\Delta^{r-1}w\) is a nonzero constant.
In particular \(\Delta^{P-1}w\) is the constant
\(\Sigma_P w\) by the geometric sum identity. A Laurent
polynomial \(A(S)\) with \(A(1)\) a unit acts invertibly
and preserves rank, since its difference from \(A(1)\)
is nilpotent.

For nonzero \(w\) in \(\mathcal D\), the last difference
is a unit precisely when the rank stays unchanged
on reduction to \(\kappa\). This property passes to every
nonzero difference \(\Delta^i w\) and, conversely, follows
from the property for any such difference. For a nonzero
sequence \(w\), a sufficient condition for its last
difference to be a unit is
\begin{equation}\label{eq:orders-unit}
            w^{[2^a]}=A(S)w,\qquad a>0,\qquad A(1)
                   \text{ a unit}.
\end{equation}
In fact \(\Delta\) commutes with entrywise squaring.
The last difference \(b_*\ne0\) satisfies
\(b_*^{2^a}=A(1)b_*\). If it reduced to zero,
\(b_*^{2^a-1}-A(1)\) would be a unit, a contradiction.

\begin{lemma}\label{lem:orders-weight}
Suppose \(v(Z^P-1)=1\), \(P\) a power of two.
Let \(w\ne0\) be a sequence in \(\mathcal D\) whose last
difference is a unit. If \(w\) has period \(P\), then
\([w]_{P,Z}\ne0\). If it has period \(2P\), then
\([w]_{2P,Z}=0\) implies period \(P\).
\end{lemma}
\begin{proof}
The doubling rule below valuation one gives
\(v(Z-1)=1/P\). In \(\mathcal D\), \(Z^P=1\).
For a \(P\)-periodic sequence a zero weighted sum
remains zero on applying \(\Delta\), which multiplies
the sum by \(1+Z^{-1}\). But for a constant unit the
sum is a unit times \((Z-1)^{P-1}\), nonzero since
\((P-1)/P<1\). For a sequence of period \(2P\), split
the sum in half to get \([\Delta^P w]_{P,Z}=0\).
The first assertion applies if \(\Delta^P w\ne0\).
\end{proof}

For sequences of any common period \(D\), put
\[
          \operatorname{Cor}_D(v,w)_i
                     =\sum_{a=0}^{D-1}v_{a+i}w_a .
\]
Shifting the first factor acts by \(S\) on the correlation,
shifting the second by \(S^{-1}\). Over \(\kappa\),
for \(P\) a power of two,
\begin{equation}\label{eq:orders-cor}
 \operatorname{rk}\operatorname{Cor}_P(v,w)
           =\max(0,\operatorname{rk}v+\operatorname{rk}w-P).
\end{equation}
Indeed identify \(v\) with \(\sum_{i<P} v_i z^i\)
modulo \(z^P-1=(z+1)^P\). Its order at one, truncated
at \(P\), is \(P-\operatorname{rk}v\), since \(S\)
acts by \(z^{-1}\). The correlation corresponds to
multiplication by the polynomial for \(w\) evaluated
at \(z^{-1}\). This proves \eqref{eq:orders-cor}.

\paragraph{The odd part.}
For \(mP\)-periodic \(w\), \(P\) a power of two,
and \(\gamma^m=1\), put
\[
  (\Pi_\gamma w)_i=\frac1m\sum_{a=0}^{m-1}
                        \gamma^{-i-aP}w_{i+aP},\qquad
       w_i=\sum_{\gamma^m=1}\gamma^i(\Pi_\gamma w)_i .
\]
These formulas work in \(\bO\) and its quotients. They
follow by orthogonality since \((m,P)=1\), and give the
unique expansion with \(P\)-periodic coefficients. In
particular, if all coefficients have period \(P'\), another
power of two, then \(w\) has period \(mP'\) and the
same coefficients occur in the expansion at that period.
The operator \(S\) becomes \(\gamma S\) in component \(\gamma\).
Multiplication by a \(P\)-periodic sequence commutes with
\(\Pi_\gamma\). Also,
\begin{equation}\label{eq:orders-weight-proj}
                [w]_{mP,X}=m[\Pi_\lambda w]_{P,Z}
                     \qquad\text{if } Z^P=1 ,
\end{equation}
by grouping terms in the sum. In characteristic two,
\(m=1\) as a scalar and
\begin{equation}\label{eq:orders-fourier}
 \begin{split}
   (\Pi_\gamma w)^{[2]}&=\Pi_{\gamma^2}(w^{[2]}),\\
   \Pi_\gamma\operatorname{Cor}_{mP}(w,w)
            &=\operatorname{Cor}_P(\Pi_\gamma w,\Pi_{\gamma^{-1}}w).
 \end{split}
\end{equation}
For the second identity, expand both factors of the
correlation and sum first over the translates by \(P\).
Only inverse characters pair.

Use the operators and their values at \(S=1\)
\[
  \mathcal U_a(\gamma)=\prod_{i=0}^{a-1}(\beta^{2^i}+W_\gamma),
  \qquad
  \mu_a(\gamma)=\prod_{i=0}^{a-1}(\beta^{2^i}+t(\gamma)).
\]
For \(\gamma^m=1\) each factor of \(\mu_a(\gamma)\)
is a unit, by the order of \(u\) in \(\kappa\).
We put \(R=2^f\). For \(p\) of period \(M=mL\) let
\(h_\gamma=\Pi_\gamma p\). For every nontrivial
character, \eqref{eq:orders-sites} gives in \(\mathcal D\)
\begin{equation}\label{eq:orders-branch}
         h_\gamma^{[2]}=\mathcal L_{\gamma^2}h_{\gamma^2},
          \qquad h_\gamma^{[R]}=\mathcal U_f(\gamma)h_\gamma .
\end{equation}
Indeed after \(a\) squarings the operator is
\(\mathcal U_a(\gamma^{2^a})\) on \(h_{\gamma^{2^a}}\), and
\(\gamma^{2^f}=\gamma\).

In \(\kappa\) all nontrivial \(h_\gamma\) have the same
rank by the first equation, since squaring permutes the
nontrivial roots in one cycle. This rank is positive,
as otherwise \(p\) would have period \(L\). By
\eqref{eq:orders-unit} and the second equation their
last differences are units already in \(\mathcal D\).
At least one of the components, possibly the trivial
one, has rank greater than \(H\) in \(\kappa\), since
\(p\) does not have period \(mH\). Consequently for
\(\mathcal C=\operatorname{Cor}_M(p,p)\) in \(\kappa\),
\begin{equation}\label{eq:orders-even}
      \mathcal C\ne0,\qquad
      \operatorname{rk}(\Pi_\gamma\mathcal C)
          =\max(0,2\operatorname{rk}h_\gamma-L)
                        \quad(\gamma^m=1).
\end{equation}
This follows from \eqref{eq:orders-cor} and
\eqref{eq:orders-fourier}. In particular all these ranks
are even.

\subsection{The valuation of the multiplier correction}

Write \(g=g_1\), so \(f_1=1+2g\). For
\(I_i=U f_{1,i}-U^{-1} f_{1,i-1}\) the tangent equation
gives \(I_{i+1}-I_i=2Y_i f_{1,i}\), whence
\begin{equation}\label{eq:orders-flux}
       (\alpha-1) I_0=2\Sigma_M Y+4\Sigma_M(Yg),
                   \qquad I_0\equiv\beta\bmod2.
\end{equation}
If \(\Sigma_M p\ne0\) in \(\kappa\), we have
\(v(\alpha-1)=1\). Otherwise \(\Sigma_M p=0\) in
\(\mathcal D\) as well. Indeed \eqref{eq:orders-sites}
implies \((\Sigma_M p)^2=\beta\Sigma_M p\) and
\(\beta\) is a unit. In this second case write
\[
                   \Sigma_M Y=2s_0,\qquad
                   \alpha=1+4\delta,\qquad s_0,\delta\in\bO.
\]
We will prove that \(\delta\) is a unit.

Since \(\alpha\equiv1\bmod4\), \eqref{eq:orders-correction}
gives \(\Delta\partial_u g=p\) in \(\mathcal D\), with \(g\)
periodic there. Choose an \(M\)-periodic lift \(\widetilde{G}\)
of \(\partial_u g\) to \(\bO\). Since
\(S\widetilde{G}\equiv \widetilde{G}+Y\bmod2\), summing the difference
of the squares gives
\[
          \Sigma_M(Y^2)+2\Sigma_M(\widetilde{G}Y)\equiv0\pmod4.
\]
On summing \eqref{eq:diff-word} and using \(4\mid M\)
we also have \(\Sigma_M(Y^2)+2b s_0\equiv0\bmod4\).
Thus \(\beta s_0=\Sigma_M((\partial_u g)p)\) in
\(\kappa\). Substitution in \eqref{eq:orders-flux}
gives
\begin{equation}\label{eq:orders-trace-digit}
   \beta^2\delta=\mathcal T_0,\qquad
   \mathcal T=\operatorname{Cor}_M(\partial_u g+\beta g,p)
                                    \quad\text{in }\kappa .
\end{equation}
In this field \(\mathcal C,\mathcal T\) satisfy
\begin{equation}\label{eq:orders-trace-system}
 \begin{gathered}
    \mathcal C_{-i}=\mathcal C_i,\qquad \mathcal C_0=0,\qquad
    \mathcal C^{[2]}=\mathcal L_1^2\mathcal C,\\
                    (1+u^2 S)\mathcal T=\mathcal C .
 \end{gathered}
\end{equation}
The symmetry follows by changing the summation index.
For the square equation use \eqref{eq:orders-sites} on
both factors of the correlation, with
\(\Sigma_M p=0\) and \(M\) even. The last equation
follows from
\[
 (1+u^2 S)(\partial_u g+\beta g)=\mathcal L_u g=p .
\]
Here and below the operator \(1+u^2 S\) is invertible on
periods \(mP\) and \(P\) for \(P\) a power of two, as
\(u^{2mP}\ne1\). Thus \(\mathcal T\) inherits any shorter
period of \(\mathcal C\).

\begin{lemma}\label{lem:orders-trace}
Suppose \(\mathcal C,\mathcal T\) satisfy
\eqref{eq:orders-trace-system} over \(\kappa\) with
period \(mP\), \(P\) a power of two. Assume
\(\mathcal C\ne0\) and that the ranks of all nontrivial
\(\Pi_\gamma\mathcal C\) are even. Then for \(j\)
sufficiently large depending only on \(m\),
\(\mathcal T_0\ne0\).
This includes sequences of dyadic period, for which the
nontrivial components vanish.
\end{lemma}

By \eqref{eq:orders-even} and \eqref{eq:orders-trace-digit}
the lemma gives the promised \(v(\alpha-1)=2\) in the
second case. Its proof occupies the next two subsections.

\subsection{Frobenius and the reduction of periods}

In this subsection work over \(\kappa\). Put
\[
       Q=2^{mj},\qquad \beta_m=t(u^m),\qquad
       V=S^m+S^{-m},\qquad
       B(z)=\prod_{i=0}^{j-1}(\beta_m^{2^i}+z).
\]
We claim that for every \(\gamma^m=1\),
\begin{equation}\label{eq:orders-tower}
        \mathcal U_{mj}(\gamma)=B(V),\qquad B(z)\equiv1+z\pmod{z^2}.
\end{equation}
By \eqref{eq:orders-phase} we have
\(u^{2^j}=(\lambda u)^{-1}\) and
\(\lambda^{2^j}=\lambda^{-1}\). Hence
\(u^{2^{kj}}=(\lambda^k u)^{(-1)^k}\). In particular
\(u^Q=u^{-1}\), \(\lambda^Q=\lambda^{-1}\) and
\(\beta^Q=\beta\).
Let \(D_m\) be the monic degree-\(m\) polynomial with
\(D_m(t(a))=t(a^m)\), obtained from \(D_0=0,D_1=z\)
by \(D_{k+1}=zD_k+D_{k-1}\). The \(m\) quantities
\(\beta^{2^{kj}}\), \(0\le k<m\), are distinct.
Indeed equality of two traces means equality up to
inversion of \(\lambda^k u\), and the inverse alternative
would give \(u^{2m}=1\). Thus
\[
      \prod_{k=0}^{m-1}(\beta^{2^{kj}}+z)=\beta_m+D_m(z).
\]
Apply the \(2^i\)-power map to the coefficients and put
\(z=W_\gamma\). Since \(D_m(W_\gamma)=V\), multiplying
for \(0\le i<j\) proves the first identity.

We have \((u^m)^{2^j}=u^{-m}\), so \(\beta_m\ne0\)
is fixed by the \(2^j\)-power map and \(B(0)=1\).
To calculate the linear coefficient put
\(z_0=u^m/\beta_m\). Then \(z_0^2+z_0=\beta_m^{-2}\)
and \(z_0^{2^j}+z_0=1\). Hence
\[
          \left(\sum_{i=0}^{j-1}\beta_m^{-2^i}\right)^2
             =\sum_{i=0}^{j-1}(z_0^2+z_0)^{2^i}=1.
\]
This proves \eqref{eq:orders-tower}.

For a dyadic period, \(V=S^{-m}(1+S^m)^2\) lowers
rank by two, stopping at zero. In fact
\((1+S^m)/(1+S)\) is a polynomial taking value one
at \(S=1\). The same calculation applies componentwise
on period \(mP\), as \(V\) acts unchanged on every
\(\Pi_\gamma\).

Define two additive maps on sequences or scalars by
\[
       \Phi w=w^{[Q]}+w,\qquad
       \Psi w=w^{[Q^2]}+w=\Phi^2 w.
\]
For \(\mathcal C\) in \eqref{eq:orders-trace-system},
iterating its square equation gives
\[
     \Phi\mathcal C=(B(V)^2+1)\mathcal C,\qquad
     \Psi\mathcal C=(B(V)^4+1)\mathcal C .
\]
Indeed \(\mathcal C^{[Q]}=\mathcal U_{mj}(1)^2\mathcal C\),
and the coefficients are fixed by \(Q\)-th powers.
By \eqref{eq:orders-tower} the two maps lower each
component rank by four and eight respectively, with
negative values replaced by zero.

The equations \eqref{eq:orders-trace-system} persist
under \(\Phi\) on \(\mathcal C\) if we use the new lift
\[
        \mathcal T'=\mathcal T+\mathcal C^{[Q]}
                              +\operatorname{rev}(\mathcal T^{[Q]}),
              \qquad (\operatorname{rev}w)_i=w_{-i}.
\]
Indeed raising the last equation to the \(Q\)-th power
replaces \(u^2\) by \(u^{-2}\). Reversing and multiplying
by \(u^2 S\) gives
\((1+u^2 S)\operatorname{rev}(\mathcal T^{[Q]})
   =u^2 S\mathcal C^{[Q]}\) by symmetry.
Thus \(\mathcal T'_0=\Phi\mathcal T_0\). For \(\Psi\)
the lift is just \(\Psi\mathcal T\), since \(u^{Q^2}=u\).

Consequently, if Lemma~\ref{lem:orders-trace} fails,
we can iterate \(\Phi\) while the largest rank exceeds
four. The resulting \(\mathcal C\) is still nonzero,
its nontrivial component ranks are even and
\(\mathcal T_0=0\). Both sequences now have period
\(4m\). If only the trivial component remains, their
period is four. Then
\(\mathcal C=(0,c_1,c_2,c_1)\), and the square equation
gives \(c_i^2=\beta^2 c_i\) since \(S^2=S^{-2}\).
Multiplying the lift equation by \(u^{2i}\) and summing
over the four entries gives \(\beta^2 c_1+c_2=0\)
when \(\mathcal T_0=0\). This is impossible for nonzero
\(\mathcal C\) because \(\beta\ne0,1\).

\subsection{A place at a nontrivial character}

Two bounded-period calculations will use the same
specialization argument. In each we want to exclude
a fixed finite system of equations and inequations in
characteristic two when \(u\) has sufficiently large
multiplicative order. Its other data include a primitive
\(m\)-th root \(\gamma\) and finitely many field elements.
All relations are polynomial after clearing nonzero
denominators. The finitely many possible ranks can be
treated separately by testing differences for zero.

If there were exceptions at arbitrarily large orders,
there would be one in a field in which \(u\) is
transcendental over \(K=\mathbb F_2(\gamma)\). For
example, take germs of a sequence of exceptions along
a nonprincipal ultrafilter, with the orders tending
to infinity. This gives a field since every nonzero
germ has inverses on a set in the ultrafilter. All the
finitely many relations persist. The germ \(u\) has
infinite order and \(K\) is finite, proving the assertion.

In this field choose an additive valuation \(\nu\)
extending the place of \(K(u)\) at
\[
              x=\gamma^{(m-1)/2},\qquad x^2=\gamma^{-1},
                     \qquad \rho=\nu(u-x)>0 .
\]
This is a valuation in characteristic two, separate from
the original \(v\). For completeness, start with
\(K[u]_{(u-x)}\) and order local extensions inside the
field by domination, meaning that the larger maximal
ideal contracts to the smaller one. By Zorn's lemma
there is a maximal such ring \(A\), with maximal ideal
\(\mathfrak m\), since chains have unions.
If \(a\) is outside \(A\), then
\(\mathfrak m A[a]=A[a]\), since otherwise localization
at a maximal ideal over \(\mathfrak m\) would enlarge
\(A\). Expressing one as a polynomial in \(a\) with
coefficients in \(\mathfrak m\) shows that \(a^{-1}\)
is integral over \(A\). The finite module \(A[a^{-1}]\)
is nonzero modulo \(\mathfrak m\) by Nakayama's lemma,
so the same localization argument gives \(a^{-1}\in A\).
Thus \(A\) is a valuation ring as required.

Both \(u\) and \(\beta=t(u)\) are units there, and
\(\nu(\beta-t(x))=\rho\) by factoring the difference
and using \(x\ne1\). In particular
\begin{equation}\label{eq:orders-pole}
 \begin{split}
  \nu(1+\gamma u^2)&=2\rho,\\
  \nu(\beta^{2^i}+t(\gamma))&=
       \begin{cases}
        2^i\rho& t(x)^{2^i}=t(\gamma),\\
        0&\text{otherwise}.
       \end{cases}
 \end{split}
\end{equation}
Here \(t(x)^2=t(\gamma)\). We have \(t(x)=t(\gamma)\)
for \(m=3\) and \(t(x)\ne t(\gamma)\) for \(m=5\).
We will repeatedly use the fact that a finite vector
\(w\) satisfying \(w^{[k]}=A w\) with \(k>1\) and
integral matrix \(A\) is integral at this place. A
negative minimum valuation among its entries would
give a strictly smaller minimum on the left.

\begin{proof}[Completion of the proof of Lemma~\ref{lem:orders-trace}]
It remains to exclude an exception of period \(4m\)
with some nontrivial component \(c=\Pi_\gamma\mathcal C\)
of rank \(r+1\ge2\). Use the preceding specialization,
which applies since the period is now fixed and the
order \(mN\) tends to infinity. All entries of
\(\mathcal C\) are integral at \(\nu\) by the square
equation. As \(\mathcal T_0=0\), the first-order
recurrence for \(\mathcal T\) makes its entries
integral too. Put \(b'=\Pi_\gamma\mathcal T\).
Then
\[
              (1+\gamma u^2 S)b'=c .
\]
The operator preserves rank over the field since
\(1+\gamma u^2\ne0\). Hence \(b'\) has rank \(r+1\)
and, for \(c_*=(\Delta^r c)_0\ne0\),
\begin{equation}\label{eq:orders-leading}
            c_*=(1+\gamma u^2)(\Delta^r b')_0,
                           \qquad \nu(c_*)\ge2\rho .
\end{equation}

On the other hand \(\gamma^{2^{f/2}}=\gamma^{-1}\).
Symmetry of \(\mathcal C\) gives
\(\Pi_{\gamma^{-1}}\mathcal C=\operatorname{rev}c\).
Applying the square equation \(f/2\) times and projecting
therefore gives
\[
        c^{[2^{f/2}]}=\mathcal U_{f/2}(\gamma^{-1})^2
                                      \operatorname{rev}c .
\]
Reversal preserves the last difference, since
\(1+S^{-1}=S^{-1}\Delta\). Taking \(\Delta^r\) yields
\[
                 c_*^{\,2^{f/2}-1}=\mu_{f/2}(\gamma)^2 .
\]
For \(m=5\), this gives
\(\nu(c_*^3)=4\rho\) by \eqref{eq:orders-pole},
contrary to \eqref{eq:orders-leading}.

For \(m=3\) we get \(\nu(c_*)=2\rho\). Take one fewer
difference. The sequence
\(\Delta^{r-1}\operatorname{rev}c\) has period two,
so \(\mathcal L_{\gamma^{-1}}^2\) acts on it by
\((\beta+t(\gamma))^2\). Consequently
\[
       ((\Delta^{r-1}c)_0)^2
          =(\beta+t(\gamma))^2
                       (\Delta^{r-1}\operatorname{rev}c)_0
\]
has positive valuation. But
\[
       (\Delta^{r-1}c)_0
          =(1+\gamma u^2)(\Delta^{r-1}b')_0
                              +\gamma u^2(\Delta^r b')_0 .
\]
The first term has positive valuation, forcing
\(\nu((\Delta^r b')_0)>0\) and hence
\(\nu(c_*)>2\rho\) by \eqref{eq:orders-leading}.
This contradicts \(\nu(c_*)=2\rho\).
\end{proof}

\guide{The reduction in period is proved in
\file{HenonProof/Arithmetic/TowerOrbit.lean},
\file{TowerLeading.lean} and \file{Shortening.lean}.
The bounded calculation is in \file{TracePole.lean}.
See also \file{SecondDigit.lean} for
\eqref{eq:orders-trace-digit}.}

\subsection{The two halves of the selected character}

Assume \(P_N=0\). We now use both conclusions of
Lemma~\ref{lem:orders-sums}. Since \(Z\) reduces to one
in \(\kappa\), \eqref{eq:orders-phase} and oddness of
\(m,N\) give
\[
                v(Z^L-1)=v(\alpha-1).
\]
In particular \(Z^L=1\) in \(\mathcal D\). Thus the
first sum of \eqref{eq:orders-vanish} reads, by
\eqref{eq:orders-weight-proj},
\[
                  [h]_{L,Z}=0\quad\text{in }\mathcal D,
                             \qquad h=\Pi_\lambda p .
\]
The last difference of \(h\) is a unit by
\eqref{eq:orders-branch} and \eqref{eq:orders-unit}.
Lemma~\ref{lem:orders-weight}
excludes \(v(\alpha-1)=1\). Therefore
\(\alpha=1+4\delta\) with \(v(\delta)=0\), and
\(v(Z^L-1)=2\). Factoring \(Z^L-1\) as a difference
of squares now gives \(v(Z^H-1)=1\). Indeed a smaller
valuation would double to less than two, and a larger
one would increase by one. Put \(\omega=(1+Z^H)/2\)
in \(\bO\). Then
\begin{equation}\label{eq:orders-half-phase}
        \omega^2+\omega=\delta=\mathcal T_0/\beta^2
                                     \quad\text{in }\kappa .
\end{equation}
For this identity, \(\omega^2-\omega=(Z^L-1)/4\),
and the latter reduces to \(\delta\) by
\((Z^L)^m=\alpha^{-N}\), using the two odd geometric
sums at one.

By the second part of Lemma~\ref{lem:orders-weight},
\(h\) has period \(H\) in \(\mathcal D\). The same holds
for every nontrivial \(h_\gamma\), by equality of their
ranks. From now on take in \(\mathcal D\)
\begin{equation}\label{eq:orders-data}
 \begin{gathered}
       D=\Pi_1 p,\qquad y=\Delta^H\Pi_1 g,\qquad
                  k=\Pi_\lambda g ,\\
       G=\partial_u y=\Delta^{H-1} D,\qquad
                  A=\Delta G=\Delta^H D .
 \end{gathered}
\end{equation}
The identity for \(G\) follows by applying \(\Pi_1\)
to \(\Delta\partial_u g=p\). For \(\gamma\ne1\)
the operator \(\mathcal L_{\gamma u}\) is invertible
on period \(L\). Its value at \(S=1\) is a unit,
as \(\gamma u\ne u^{\pm1}\) in \(\kappa\).
Since \(\mathcal L_{\gamma u}\Pi_\gamma g=h_\gamma\),
the nontrivial components of \(g\) have period \(H\)
as well. In particular \(y,G,A,h,k\) all have period
\(H\). The two half-period differences on the original
word are
\begin{equation}\label{eq:orders-halves}
               (S^{mH}-1)p=A,\qquad (S^{mH}-1)g=y .
\end{equation}
Indeed the nontrivial components drop out and
\(S^{mH}=S^H\) on the trivial component.

In \(\kappa\) write \(\operatorname{rk}D=H+r\).
Then \(r>0\) by the least period of \(p\). Equations
\eqref{eq:orders-even} and \eqref{eq:orders-data} give
\begin{equation}\label{eq:orders-ranks}
        \operatorname{rk}y=\operatorname{rk}G=r+1,\qquad
        \mathcal C=\operatorname{Cor}_L(D,D),\qquad
        \operatorname{rk}\mathcal C=2r .
\end{equation}
Here \(\partial_u\) preserves rank and all nontrivial
components of \(\mathcal C\) vanish. Thus the pair
\(\mathcal C,\mathcal T\) in \eqref{eq:orders-half-phase}
has dyadic period \(L\).

\paragraph{One further division by two.}
Lift \(h\) to \(\widetilde h=\Pi_\lambda Y\) over \(\bO\).
Let \(\eta=(S^{mH}-1)Y\), and define \(z\) in
\(\mathcal D\) by
\[
          z=\frac{\Pi_\lambda\eta}{2}\bmod2
            =\frac{(S^H-1)\widetilde h}{2}\bmod2 .
\]
These divisions are integral since \(h\) has period \(H\).
Subtracting \eqref{eq:diff-word} from its translate gives
\[
        \eta^2+2Y\eta+b\eta=(S+S^{-1})\eta .
\]
By \eqref{eq:orders-halves}, \(\eta\) agrees modulo two
with an \(L\)-periodic lift of \(A\). Their squares agree
modulo four, so \(\Pi_\lambda(\eta^2)\equiv0\bmod4\).
Apply \(\Pi_\lambda\), divide by two and reduce to get
\(\mathcal L_\lambda z=Ah\). By invertibility on period
\(L\), \(z\) inherits period \(H\).

We have obtained the following system in \(\mathcal D\)
on period \(H\):
\begin{equation}\label{eq:orders-stage}
  \begin{gathered}
   G=\partial_u y,\quad A=\Delta G,\qquad
   G^{[2]}=\mathcal L_1 G,\qquad h^{[R]}=\mathcal U_f(\lambda)h,\\
          \mathcal L_{\lambda u}k=h,\qquad
          \mathcal L_\lambda z=Ah .
  \end{gathered}
\end{equation}
For the square equation on \(G\), apply \(\Delta^{H-1}\)
to the trivial component of \eqref{eq:orders-sites}.
This kills its constant term since \(H\ge2\).

We claim that the second sum of \eqref{eq:orders-vanish}
now gives
\begin{equation}\label{eq:orders-last}
          [w]_{H,Z}=0 \quad\text{in }\mathcal D,\qquad
                   w=yh+Ak+z+\omega h .
\end{equation}
Indeed \(Z^L\equiv1\bmod4\), so by
\eqref{eq:orders-weight-proj} the sum after division
by \(m\) becomes
\[
        [\widetilde h+2\widetilde k]_{L,Z}\equiv0\pmod4,
                      \qquad \widetilde k=\Pi_\lambda(Yg),
\]
using any periodic lift of \(g\bmod2\) here. Pair the
entries at \(i,i+H\), divide by two and reduce. The
contribution of \(\widetilde h\), apart from \(Z^i\), is
\(\omega h_i+z_i\), since \(Z^H\equiv1\bmod2\).
The remaining contribution is the \(i\)-th entry of
\[
  \Delta^H\Pi_\lambda(pg)
   =\Pi_\lambda((S^{mH}-1)(pg))
   =\Pi_\lambda(yp+Ag+Ay)=yh+Ak
\]
by \eqref{eq:orders-halves}. The product \(Ay\) has
trivial character. This proves \eqref{eq:orders-last}.

The rest of the proof shows that \(w\ne0\) and its
last difference is a unit. This will contradict
Lemma~\ref{lem:orders-weight}. We first settle the
field calculation needed when two ranks overlap.

\subsection{A correlation pairing over the residue field}

Work over \(\kappa\). The term \(yh+Ak+z\) in
\eqref{eq:orders-last} will be summed by expressing all
three contributions through one correlation, that of
\(G\) with \(h\). For this calculation let \(\mathcal E\)
have dyadic period \(P\) and satisfy the first
equation below. Define \(\mathcal X,\mathcal Y\) by the
other two equations, which have unique \(P\)-periodic
solutions.
\begin{equation}\label{eq:orders-pair}
 \begin{gathered}
   \mathcal E^{[R]}=\mathcal U_f(1)\mathcal U_f(\lambda^{-1})\mathcal E,\\
   \partial_u\mathcal X=\mathcal E,\qquad
   \mathcal L_{(\lambda u)^{-1}}\mathcal Y=\Delta\mathcal E .
 \end{gathered}
\end{equation}
Put
\begin{equation}\label{eq:orders-pairing}
          \mathfrak p(\mathcal E)=\mathcal X_0+\mathcal Y_0+
                         \frac{(\Delta\mathcal E)_0}{\beta+t(\lambda)} .
\end{equation}

\begin{lemma}\label{lem:orders-pair}
If \(\mathcal E\ne0\), then for all sufficiently large
\(j\) depending only on \(m\), \(\mathfrak p(\mathcal E)\ne0\).
Suppose in addition that
\(\operatorname{rk}\mathcal E=r+1\) with \(r>0\), and
\(\mathcal C,\mathcal T\) solve
\eqref{eq:orders-trace-system} with dyadic period
and \(\operatorname{rk}\mathcal C=2r\). Then for any
\(\sigma\ne0\) satisfying
\(\sigma^{R-1}=\mu_f(\lambda)\) we have
\begin{equation}\label{eq:orders-separate}
      \left(\frac{\mathfrak p(\mathcal E)}{\sigma}\right)^2+
                \frac{\mathfrak p(\mathcal E)}{\sigma}
                      \ne\frac{\mathcal T_0}{\beta^2}.
\end{equation}
\end{lemma}
\begin{proof}
First we reduce both assertions to period sixteen.
Since \(f\mid 2mj\), iterate the first equation of
\eqref{eq:orders-pair} in blocks of \(f\) squarings.
The character \(\lambda\) is fixed by each block.
Thus, by \eqref{eq:orders-tower} and \(\beta^Q=\beta\),
\[
   \mathcal E^{[Q^2]}=\mathcal U_{2mj}(1)\mathcal U_{2mj}(\lambda^{-1})
                 \mathcal E=B(V)^4\mathcal E .
\]
Hence \(\Psi\) lowers its rank by eight, stopping at
zero. The same iteration for \(\sigma\) gives
\(\sigma^{Q^2}=\mu_{2mj}(\lambda)\sigma=\sigma\)
by evaluation at \(S=1\). All coefficients in
\eqref{eq:orders-pair} and \eqref{eq:orders-pairing}
are fixed by the \(Q^2\)-power map. Therefore applying
\(\Psi\) to the three sequences preserves the equations
and gives \(\mathfrak p(\Psi\mathcal E)=
\Psi\mathfrak p(\mathcal E)\).

If \(\mathfrak p(\mathcal E)=0\), iterate while the
rank is greater than eight. The last sequence is
nonzero with rank at most eight. If equality holds
in \eqref{eq:orders-separate}, it is preserved
by applying \(\Psi\) also to \(\mathcal C,\mathcal T\),
since \(\Psi\) commutes with squaring and division by
\(\sigma,\beta^2\). Put \(a=\lceil(r+1)/8\rceil\).
Then \(\Psi^a\mathcal E=0\), so
\((\Psi^a\mathcal T)_0=0\). Lemma~\ref{lem:orders-trace}
implies \(\Psi^a\mathcal C=0\). The rank drop for
\(\mathcal C\) gives \(2r\le8a\le r+8\), hence \(r\le8\).
Thus in the second case the original ranks are at most
nine for \(\mathcal E\) and sixteen for \(\mathcal C\).
Both bounds give period sixteen, which the auxiliary
sequences inherit from their defining linear systems.

\paragraph{The pole of the second solution.}
An exception at arbitrarily large \(j\) would now give
one over the field with the valuation \(\nu\) used in
\eqref{eq:orders-pole}, taking \(\gamma=\lambda\).
The equations of period sixteen involve only \(m,f\)
and the displayed field variables. The specific value
of \(j\) no longer enters. The entries of \(\mathcal E\)
are integral at \(\nu\) by the first equation of
\eqref{eq:orders-pair}. The entries of \(\mathcal X\)
are integral too. Indeed \(\partial_u\) is a polynomial
in the nilpotent \(\Delta\) with integral coefficients
and unit constant \(\beta\). In the second assertion
\(\sigma,\mathcal C,\mathcal T\) are integral as well,
using the square equation and the unit constant
\(1+u^2\) in \(1+u^2 S\).

Write \(\operatorname{rk}\mathcal E=r+1\), now allowing
\(r=0\). Then \(\mathcal X,\mathcal Y\) have ranks
\(r+1,r\), since both operators are invertible over the
field. If \(r=0\), \(\mathcal E\) is a nonzero constant
and \(\mathfrak p(\mathcal E)=\mathcal E_0/\beta\ne0\).

Suppose \(r>0\) and put \(e_*=(\Delta^r\mathcal E)_0\).
Take the last difference of the first equation and use
\(\mu_f(1)=\beta^{R-1}\) and
\(\mu_f(\lambda^{-1})=\mu_f(\lambda)\). This gives
\[
      e_*^{R-1}=\beta^{R-1}\mu_f(\lambda),\qquad
                            0\le\nu(e_*)\le\rho ,
\]
since \eqref{eq:orders-pole} bounds the valuation of the
product by \(\sum_{i<f}2^i\rho=(R-1)\rho\).
In contrast, at \(a=\lambda u\) we have
\[
       b_*=\beta+t(a)=(1+\lambda)(u^2+\lambda^{-1})/u,
                              \qquad \nu(b_*)=2\rho .
\]
Let \(y_i'=(\Delta^i\mathcal Y)_0\). Apply \(S\) to
the last equation of \eqref{eq:orders-pair}, expand
\(S=1+\Delta\), then take \(\Delta^i\) at zero. This gives
\[
     b_* y_i'+\beta y_{i+1}'+a^{-1}y_{i+2}'
                       =(\Delta^{i+1}\mathcal E)_1 .
\]
At \(i=r-1\) we get
\(\nu(y_{r-1}')=\nu(e_*)-2\rho\le-\rho\).
At each lower index the term \(\beta y_{i+1}'\)
has strictly smaller valuation than the integral
right side and than \(a^{-1}y_{i+2}'\). Descending
gives
\[
                   \nu(\mathcal Y_0)=\nu(e_*)-2r\rho .
\]
This is strictly less than the valuation of the last
term of \eqref{eq:orders-pairing}. Indeed that term has
valuation at least \(-\rho\), and for \(r=1\) it has
valuation at least \(\nu(e_*)-\rho\).
As \(\mathcal X_0\) is integral,
\(\nu(\mathfrak p(\mathcal E))<0\). This excludes
vanishing. It also excludes equality in
\eqref{eq:orders-separate}, whose left side would have
negative valuation and whose right side is integral.
\end{proof}

\subsection{Nonvanishing of the last weighted sum}

We prove the following statement by induction on a
power of two \(P\). Let \(y,h,k,z\) be \(P\)-periodic
in \(\mathcal D\), satisfying \eqref{eq:orders-stage}
with \(y,h\) nonzero in \(\kappa\). Allow a scalar
\(\omega\) with either zero residue or the following
property in \(\kappa\). For some \(r>0\),
\[
      \operatorname{rk}y=r+1,\qquad
      \omega^2+\omega=\mathcal T_0/\beta^2,\qquad
      \operatorname{rk}\mathcal C=2r
\]
for a solution of \eqref{eq:orders-trace-system} with
dyadic period. This period may differ from \(P\).
We claim that \(w=yh+Ak+z+\omega h\) is nonzero
and its last difference is a unit. By \eqref{eq:orders-unit}
applied to \(G,h\), and invertibility of \(\partial_u\), the ranks
of \(y,h\) are positive and unchanged by reduction.

\paragraph{When the ranks overlap.}
If \(\operatorname{rk}y+\operatorname{rk}h>P\), we
show that \(\Sigma_P w\ne0\) in \(\kappa\), which
suffices. This case includes \(P=1\). In the residue
field take
\[
  \mathcal E=\operatorname{Cor}_P(G,h),\qquad
  \mathcal X=\operatorname{Cor}_P(y,h),\qquad
  \mathcal Y=\operatorname{Cor}_P(A,k).
\]
Then \(\mathcal E\ne0\) by \eqref{eq:orders-cor}, and
these vectors satisfy \eqref{eq:orders-pair}. Indeed
\(G^{[R]}=\mathcal U_f(1)G\) by its square equation, and in the
second factor of the correlation \(S\) acts by \(S^{-1}\).
The same rule and \(A=\Delta G\) give the last two
equations. Summing \(\mathcal L_\lambda z=Ah\) and
using \(\Sigma_P(Ah)=(\Delta\mathcal E)_0\) gives
\[
       \Sigma_P w=\mathfrak p(\mathcal E)+\omega\sigma,
                               \qquad \sigma=\Sigma_P h .
\]
By Lemma~\ref{lem:orders-pair} the first term is nonzero.
If the second is also nonzero, then \(h\) has rank \(P\)
and \(\sigma^{R-1}=\mu_f(\lambda)\) by summation of
its \(R\)-th power equation. Now
\(\operatorname{rk}\mathcal E=\operatorname{rk}y=r+1\)
by \eqref{eq:orders-cor} and the condition on \(\omega\).
Cancellation would imply
\(\mathfrak p(\mathcal E)/\sigma=\omega\),
contradicting \eqref{eq:orders-separate}.

\paragraph{Halving the period.}
In the remaining case \(P=2P'\), at least one of
\(y,h\) has period \(P'\) in \(\mathcal D\), since the
sum of their ranks is at most \(P\). Put
\(D'=1+S^{P'}=\Delta^{P'}\). If both have period \(P'\),
then \(k,z\) have this period too by their equations,
and the induction hypothesis applies directly.

If only \(y\) has period \(P'\), use the shorter data
\[
                  (y,D'h,D'k,D'z,\omega).
\]
They satisfy \eqref{eq:orders-stage} since \(D'\)
commutes with the linear operators and entrywise
Frobenius powers, and \(D'(Ah)=A D'h\). The expression
for \(w\) becomes \(D'w\). If only \(h\) has period
\(P'\), so does \(k\), and we use
\[
                   (D'y,h,k,D'z,0).
\]
Here \(A\) is replaced by \(D'A\) and \(D'(\omega h)=0\).
Again the same equations hold and the expression is
\(D'w\). In each case the differentiated input remains
nonzero in \(\kappa\) by equality of ranks before and
after reduction. The condition on the scalar is preserved,
since \(y\) is unchanged whenever the scalar is retained.
By induction \(D'w\ne0\) and its last difference is a
unit. As \(D'=\Delta^{P'}\), the same holds for \(w\).

\begin{proof}[Conclusion of Proposition~\ref{prop:orders-mixed}
and Theorem~\ref{thm:orders}]
Apply the statement just proved at \(P=H\), using
\eqref{eq:orders-half-phase}, \eqref{eq:orders-ranks}
and \eqref{eq:orders-stage}. Since \(v(Z^H-1)=1\),
Lemma~\ref{lem:orders-weight} contradicts
\eqref{eq:orders-last}. This proves \(P_N\ne0\).
The bound on \(j\) comes only from the two bounded-period
calculations. Thus all orders in the list work for
sufficiently large \(q\), and the height estimate at the
start of the section gives \eqref{eq:orders-pass}.
\end{proof}

\guide{For the correlation test see
\file{HenonProof/Arithmetic/TopTest.lean} and
\file{PairSeparation.lean}. The induction is
\lean{Henon.Arithmetic.Mixed.Stage.nonzero}, and the
projection and division by two are in
\file{ProjectedDigit.lean} and \file{PairDigit.lean}.
The common list is given in
\file{Secondary.lean} by
\mbox{\lean{Henon.Arithmetic.secondaryScaled}}.}

\section{Returning to a fixed parameter}
\label{sec:metric}

The centers in Theorem~\ref{thm:primary-samples} have
parameters approaching the one under consideration. The
tolerances in the entropy test can go to zero much faster
than the distances of those parameters. Here we construct
returns for the given map itself. There will be two uses
of a resonant coefficient. The first puts an almost
pendulum map in a chart. The second separates two curves
of this map as the parameter varies in a complex domain.
We transfer the separation estimate back to the real
parameter by a maximum principle argument.

Use the fixed real shape of Section~\ref{sec:category},
including the quadratic case. Write
\[
 d=10^6,\qquad L=q\log q,\qquad r_\lambda=q^{-\lambda/d}.
\]
A list of orders at \(q\) will mean a finite set of at least \(q\) distinct integers
\(N\ge5\) such that
\begin{equation}\label{eq:orders-range}
  .009L/d\le\log N\le .011L/d,\qquad
  |\log N-\log N'|\ge1\quad(N\ne N')
\end{equation}
and with the following property at length \(M=nq\).
At \(\zeta=\exp(-2\pi\ii/N)\), for \emph{every complex}
primitive mark of trace \(\zeta+\zeta^{-1}\) of this length,
allowing the constant term to be complex,
\begin{equation}\label{eq:secondary-size}
                 J_N\ge \exp(-N^{2.005}).
\end{equation}
Here and below \(J\) is from \eqref{eq:pure}. In particular
nothing about the location of the mark in the complex
fiber needs to be known in advance.

\begin{theorem}[Fixed parameter]\label{thm:fixed-map}
There is an absolute \(\eta>0\) with the following property.
For a fixed shape and \(n\), outside a set of turns of zero
\(\bH^{1/2}\) measure, consider any primitive real elliptic
mark with irrational turn \(t\) and \(T'C_r\ne0\).
On its local continuation in turn, put
\(\sigma=-\sgn\tau(t)\) in \eqref{eq:twist-coeff}.
Suppose that for infinitely many dyadic \(q\) there is a
list as above and there is an odd \(p\), \(0<2p<q\),
with
\begin{equation}\label{eq:large-primary}
  1\le\sigma(qt-p)\le16,\qquad
     |\mathcal B(p/q)|\ge\exp(-\eta L/4).
\end{equation}
Then both signed least returns have \eqref{eq:point-return}.
\end{theorem}

We may include in the exceptional set the countably many
turns with algebraic trace. We prove the theorem in this
and the next two sections.

\guide{The two applications instantiate
\lean{Henon.Transfer.Dynamics} with somewhat different
arithmetic data. In the quadratic case
\lean{Henon.Arithmetic.Pass} supplies all primitive secondary
multipliers. For polynomial forces \lean{Henon.Forces.system}
uses a primary estimate uniform in the complex primitive marks and
only the secondary multiplier \(\exp(-2\pi\ii/N)\).
The latter is the one read by the defect equation at the
right vertex.}

All estimates before deleting sets of real starts are
uniform on compact pieces of sufficiently small marking
charts. The lengths \(n\) and the shape are fixed. Bounds
and the first usable \(q\) may depend on the piece.
A large fixed order will be used for the first analytic
change of coordinates.

\subsection{The primary polygon}
\label{sub:polygon}

Fix an irrational turn with the stated regularity. Let
\(g(s)=(A(s),z(s))\) be the local analytic graph of the
constant term and the ordered site as a function of turn.
Use a smaller compact arc around this turn when necessary.
In the frame of Lemma~\ref{lem:jet-test} we first record
the size of the two coefficients. Write \(B\) for \(b\)
in \eqref{eq:jet} and \(a_0=\lambda/\sqrt2\). Then
\begin{equation}\label{eq:actual-coefficients}
          2P'(0)=\tau,\qquad
          -2^{q/2}\bar B/q=\mathcal B
                      \quad\text{at }s=p/q.
\end{equation}
The first formula holds also in a radial normalization
through degree three away from the low resonances.

Here is the boundary computation, useful again at the
second resonance. Let \(v\) solve the homogeneous
recurrence with multiplier \(\mu\) and let
\(d_i y_i-y_{i-1}-y_{i+1}=s_i\) at \(1\le i\le n\),
with \(s_{i+n}=\mu^{-1}s_i\). If
\(y_{i+n}=\mu^{-1}y_i+D_i\) for \(i=0,1\), then
\begin{equation}\label{eq:boundary-pair}
                 \sum_{i=0}^{n-1}v_i s_i
                   =\mu(v_1D_0-v_0D_1).
\end{equation}
Indeed \(v_i s_i\) is the difference of
\(v_{i+1}y_i-v_i y_{i+1}\) at \(i\) and \(i-1\).
In the original \(z=x+\ii y\) variable, the coefficient
\(y_i\) of \(z^2\bar z\) has the inhomogeneity computed
in Lemma~\ref{lem:jet-test}, times \(a_0^3\).
Its end defect is \(a_0 e_i\zeta\ii P'(0)\). Use
\(v=\bar e\), giving
\(-2a_0^3 C_r=2a_0(\im e_1)P'(0)\).
The pure coefficient of \(z^{q-1}\) has inhomogeneity
\(-a_0^{q-1} F_{q-1}\) and defect
\(a_0\bar e_i\overline{\zeta\ii B}\). Use \(v=e\),
giving \(-a_0^{q-1}P_q=2a_0(\im e_1)\bar B\).
These are \eqref{eq:actual-coefficients}.

Choose \(0<\eta<10^{-5}\), to be fixed absolutely below.
Write \(\kappa=10^9\) and choose an integer \(K\)
with \(K\eta>1000\kappa\).
Normalize the return in the moving frame through all
degrees less than \(K\), leaving only radial terms.
This is possible analytically in \(s\) on a fixed small
arc, since the starting turn is irrational. Indeed at each
step of the finite construction in Section~\ref{sec:resonance}
the nonzero rotation divisors persist and only finitely
many are used. The frame, whose sign is constant on the
arc, is analytic by the simple eigenvalue equation.
Translations include the moving site. Complexifying
the change and its inverse on slightly smaller balls
gives an absolute chart \(X_s\) in the paired coordinates.
It maps zero to the site. The normalized return has the form
\[
 \begin{split}
  M_s(z_1,z_2)
   &=(z_1\ee^{\ii\Omega(s,I)},z_2\ee^{-\ii\Omega(s,I)})
                                      +O(\|(z_1,z_2)\|^K),\\
  \Omega(s,I)&=2\pi s+\tau(s)I+I^2 R(s,I),
                    \qquad I=z_1z_2.
 \end{split}
\]
The bound is uniform for complex \(s\) in a smaller
neighborhood. This follows by vanishing of the lower
coefficients on a real interval, analytic continuation,
and Cauchy's estimate. We have \(\det\diff M_s=1\).
The determinant of \(X_s\) is constant of modulus one.

Set \(\beta=p/q\) on this arc, \(\alpha=2\pi\beta\),
\(\tau=\tau(\beta)\), \(r=-2\pi\sigma/\tau>0\).
Both \(|\tau|\) and \(r\) lie in a fixed compact subinterval
of \((0,\infty)\). Use
\begin{equation}\label{eq:primary-polar}
 s=\beta+\sigma b^2,\qquad
 (z_1,z_2)=(b\sqrt V\,\ee^{\ii y},b\sqrt V\,\ee^{-\ii y}),
 \qquad \Pi_b(y,V)=X_s(z_1,z_2).
\end{equation}
Here \(0<|b|\le2r_{.01}\), \(V\) is in a fixed disk about
\(r\) with positive real part, and
\[
         |\im y|<a+6,\qquad a=(1-\eta)\log(1/|b|).
\]
The square root is positive for positive \(V\).
With \(x=|b|\), the paired coordinates are \(O(x^\eta)\)
and both have modulus \(\ge x^3\) for large \(q\).
The product \(I=b^2 V\) and the first coordinate recover
\(V\) and \(y\) modulo \(2\pi\). The Jacobian of \(\Pi_b\)
is constant of modulus \(x^2\).

Lift \(M_s\) in this chart to the step
\begin{equation}\label{eq:step}
 \begin{split}
 S_b(y,V)&=(y+\alpha+b^2 H(V),V)+f(y,V),\\
 H(V)&=2\pi\sigma+\tau(s)V+b^2V^2 R(s,b^2V)
                         =\tau(V-r)+O(x^2),\\
 \|f\|&\le x^{30\kappa}.
 \end{split}
\end{equation}
To see this, divide the output coordinates by their
respective radial expressions. The ratios \(l_1,l_2\)
differ from one by \(O(x^{K\eta-3})\), with the fixed
constants from the chart absorbed here. Then
\(f=((\log l_1-\log l_2)/(2\ii),V(l_1l_2-1))\).
The chosen roots agree by continuity. This gives the
step also when its output requires a slightly wider strip.
It preserves area and commutes with the shift \(y\mapsto
y+2\pi\). All constructions are real for real arguments.

We look for \(Y(\theta),V(\theta)\) and \(K_b(\theta)\)
satisfying
\begin{equation}\label{eq:polygon}
 S_b(Y(\theta),V(\theta))=
      (Y(\theta+\alpha),V(\theta+\alpha)-K_b(\theta)),
 \qquad K_b(\theta+\alpha)=K_b(\theta).
\end{equation}
We use the same letter \(V\) for the variable and the
graph. The solution has \(Y-\theta,V\) of period \(2\pi\)
and is holomorphic in \((b,\theta)\) on
\(|\im\theta|<a+4\).

For details let \(\langle\cdot\rangle\) be the mean on a
\(q\)-cycle and let \(D^{-1}\) send an array \(v\) to the
mean-zero antiderivative of \(v-\langle v\rangle\) under
forward difference. Partial summation gives norm \(\le4q\)
and the operation commutes with shift. Set \(k=b^\kappa\),
\(\xi=|k|\), and write
\[
       m=r+bw,\quad Y_j=\theta+j\alpha+k^8 u_j,\quad
       V_j=m+k^{10} v_j .
\]
Use the following update in the sup norm, evaluating
\(f\) at the list of pairs \((Y_j,V_j)\).
\[
 \begin{split}
 w'&=w-\langle H(V_j)+f_1/b^2\rangle/(b\tau),\\
 u'&=k^{-8} D^{-1}\big(b^2(H(V_j)-H(m))+f_1\big),\\
 v'&=k^{-10}D^{-1} f_2 .
 \end{split}
\]
On the ball of radius two the respective bounds are
\[
  O(x+\xi^{10}/x+\xi^{30}/x^3),\quad
  O(q(x^2\xi^2+\xi^{22})),\quad O(q\xi^{20}).
\]
Indeed \(H\) has bounded derivative, the linear term in
\(w\) cancels and \(q\xi<1\) for large \(q\).
The update goes into a ball of radius \(1/10\).
One-variable Cauchy estimates on unit directions give
a strict contraction on the unit ball, uniformly in
dimension. The fixed point is holomorphic by iteration,
is real for real data and commutes with cyclic relabeling
by uniqueness. Take \(Y=Y_0,\ V=V_0\) and
\(K_b=-\langle f_2\rangle\). The mean and difference
equations give \eqref{eq:polygon} with
\(\sum_jY'(\theta+j\alpha)=q\), where primes denote
angular derivatives. Coprimality gives period \(2\pi/q\)
for \(K_b\).

There is no constant Fourier term in \(K_b\). In paired
coordinates the form \(z_2\,\dd z_1-z_1\,\dd z_2\)
pulls back to \(2\ii b^2 V\,\dd y\).
Its change by \(M_s\) is exact, since its exterior
derivative is preserved on a ball. A primitive is obtained
by line integration along radii. Apply the identity to the
path at each date and sum. By \eqref{eq:polygon} the
change is \(-2\ii b^2 q K_b(\theta)\,\dd\theta\).
The primitive is periodic on each path, proving the claim
also for complex \(b\).
\paragraph{The first harmonic.}
Write
\[
 m_q=.002\log q/d,\qquad e_q=r_{.0001},\qquad
             q^{-2}<|b|<r_{.017}.
\]
On \(|\im\theta|<m_q\) we have
\begin{equation}\label{eq:mode}
 K_b(\theta)=b^{q-2}
       \frac{F(b)\ee^{\ii q\theta}-G(b)\ee^{-\ii q\theta}}{2\ii}
                      +O\big(|b|^{q-2}\ee^{-.001L/d}\big).
\end{equation}
Here \(F,G\) are holomorphic near the closed disk
\(|b|\le r_{.01}\), \(G(b)=\overline{F(\bar b)}\), and
\begin{equation}\label{eq:factor-bounds}
  |F|,|G|\le\ee^{\eta L},\qquad
  |F(0)|=q r^{q/2}|\mathcal B(\beta)| .
\end{equation}
On the reduced strip the errors \(Y-\theta,V-r\) are
bounded by \(e_q\). So are the error of \(S_b\) from
translation by \((\alpha,0)\) and that of
\(b^{-2}\partial_V(S_b)_1\) from \(\tau\), on a fixed
smaller action disk. These statements follow from
\eqref{eq:step} and Cauchy's estimate. Also
\[
 |A(s)-A(\beta)|+\|\Pi_b(y,V)-z(\beta)\|\le e_q
                  \quad (|\im y|<m_q)
\]
by \eqref{eq:primary-polar}.

For \eqref{eq:mode}, define \(F,G\) first by the two
Fourier coefficients as displayed, with the factor
\(b^{q-2}\) taken out. The absolute value of coefficient
\(j\) at frequency \(jq\) is at most \(\ee^{-|j|q a}\)
by contour translation. The tail is bounded by
\(4\ee^{-2q(a-m_q)}\), which gives the stated error since
\(\log(1/x)\ge.017\log q/d\). Both normalized coefficients
are meromorphic at zero, since the unscaled coefficients
are bounded on the punctured disk.

To compute their values there, fix \(q\) and let \(b\)
tend to zero along the positive real axis. Continue the
normalization from order \(K\) to degree \(q-1\) in a
neighborhood of \(\beta\), retaining the potentially
resonant term \(\ii B(s)\bar z^{q-1}\) in the rotating
frame for all \(s\). In the homological equation one
leaves the weight \(\pm q\) terms alone even when
\(s\ne\beta\). All other required divisors are nonzero
at \(\beta\), so this choice is analytic locally.
No uniform estimate in \(q\) is needed for this chart.
The transition from the first normalized coordinates to
these has identity derivative at zero, for all \(s\).
Denote its value by \(Z\) in the \(x+\ii y\) convention.
On real polar arguments in a fixed compact neighborhood
of the polygon,
\[
    \frac{|Z|^2}{2b^2}=V+O(b)\quad\text{in }C^1,\qquad
    \frac{Z}{b}=\sqrt{2V}\,\ee^{\ii y}+O(b).
\]
The change in the left-hand action under the physical
return, evaluated at date \(j\), is
\[
 b^{q-2}
   \re\big(\ii B(\beta)(2r)^{q/2}\ee^{-\ii q\theta}\big)
                                  +o(b^{q-2}).
\]
Indeed the radial term has unit modulus as a factor of
\(Z\) and tends to the linear rotation. Its cross term
with the retained harmonic gives the display.
By \eqref{eq:polygon} the sum over the dates is also
\(-q(1+o(1))K_b(\theta)\) by telescoping and the action
derivative estimate. Evaluate at \(0,\pi/(2q)\), where
the higher harmonics divided by \(b^{q-2}\) tend to zero
by the preceding contour estimate. This gives finite
limits for both coefficients and, by
\eqref{eq:actual-coefficients}, the stated modulus.
Their possible poles are removable. On \(|b|=r_{.01}\)
the bound \(2\ee^{-qa}x^{2-q}\le\ee^{\eta L}\)
and the maximum principle finish \eqref{eq:factor-bounds}.

In particular with \(c=q^6\tau^2\), the input to the next
lemma is available whenever the size test in
\eqref{eq:large-primary} holds. Indeed
\(|\log c|=O(\log q)\), and the fixed factors in
\eqref{eq:factor-bounds} cost at most \(O(q)\) in
absolute logarithm. This completes the preparation.

\guide{The two normalizations, the periodic difference
problem and the coefficient at the origin are developed in
\file{HenonProof/Primary/}. The real-axis comparison uses
\file{Bridge.lean}, \file{Invariant.lean} and \file{Quarter.lean}
there. See also \lean{Henon.Transfer.preparation} and the
polynomial version in \file{HenonProof/Forces/Cartesian.lean}.}

\subsection{Choice of the complex domain and transfer of a scalar bound}
\label{sub:scalar}

Write
\[
 \begin{gathered}
  A_*=cFG,\qquad P_*(b)=b^{2q}A_*(b),\qquad
  B_*(b)=2q A_*(b)+bA_*'(b),\\
  W(u)=\tfrac14\log|P_*(u/\sqrt q)|,\qquad
  w_o=\log(2\pi/N),\qquad \vartheta=\frac{\pi}{2(1+.01/d)} .
 \end{gathered}
\]
We only evaluate \(W\) away from zeros. A cover of cost
\(s\) in this section means a countable cover with
\(\sum\sqrt{\diam V_i}\le s\). This cost is charged in
\(u\), before any change to the turn variable.

\begin{lemma}\label{lem:scalar-transfer}
There is an absolute \(0<\eta<10^{-5}\) such that the
following holds for all sufficiently large \(q\).
Suppose a list satisfies \eqref{eq:orders-range}. Suppose
\(c>0,\ |\log c|\le\eta L\), \(F,G\) have the analyticity,
symmetry and upper bounds of \eqref{eq:factor-bounds}, and
\(|\log|F(0)||\le\eta L\).
One can choose a single order \(N\) in the list and
finitely many triples \((I_*,U,b)\) with the following
properties.
\begin{enumerate}[label=(\roman*)]
\item \(I_*\) is a nonempty interval in \([1,4]\).
Both \(U\) and \(U_\vartheta=U\cap\{|\im w|<\vartheta\}\)
are open and simply connected.
\[
 \begin{split}
  \{|\re w-w_o|<3,\ |\im w|<2\}&\subset U\\
  &\subset\{-.2500001L-1<\re w<w_o+3,\ |\im w|<2\}.
 \end{split}
\]
\item The function \(b\) is holomorphic on \(U\), with
\begin{equation}\label{eq:log-lift}
 \begin{gathered}
    P_*(b(w))=\ee^{4w},\qquad q^{-2}<|b(w)|<r_{.017},\\
   |\log|F(b(w))||,\ |\log|G(b(w))||\le10^{-11}L .
 \end{gathered}
\end{equation}
For \(u\in I_*\),
\[
 W(u)\in U_\vartheta,\qquad |W(u)+L/4|\le10^{-7}L,\qquad
                    b(W(u))=u/\sqrt q .
\]
\item On each \(U_\vartheta\) choose \emph{any} holomorphic
function \(J\) bounded by one, having a sample of size
\(\ge\exp(-N^3)\) within \(1/10\) of \(w_o\).
Except for a subset of \([1,4]\) of covering cost \(q^{-3}\),
each \(u\) belongs to an \(I_*\) for which
\begin{equation}\label{eq:survival}
       |J(W(u))|\ge\exp[-\exp(.250001L)] .
\end{equation}
\end{enumerate}
\end{lemma}

The order and the inverse branches precede the choice
of all the test functions. In particular the arithmetic
condition \eqref{eq:secondary-size} can be guaranteed for
the selected order without specifying its branch.

\begin{proof}
We include the estimates because the coefficient of \(L\)
in the last exponential will determine the number of
Fourier modes that can be retained.

\paragraph{Removing zeros.}
Suppose \(|f|\le\ee^U\) on a disk of radius \(R\le1\),
and \(|f|\ge\ee^{-K}\) somewhere in the concentric
\(h/8\)-disk, where \(4h\ee^g\le R,\ g>0\) and \(U,K\ge0\).
Remove a zero \(a\) in the \(h\)-disk by replacing \(f\)
by \(Rf/(2(z-a))\). This preserves the upper bound by
the outer circle and gains a factor at least \(\ee^g\)
at the sample. Hence at most \((U+K)/g\) steps are
needed, including multiplicities. For the zero-free
remainder \(f_0\), Poisson comparison of the nonnegative
harmonic function \(U-\log|f_0|\) between the sample
and the \(h/8\)-disk costs a factor at most three.
Consequently away from disks of radius \(\ee^{-D}\)
about the \(l\) removed zeros,
\begin{equation}\label{eq:removal}
          |f|\ge\exp(-3(U+K)-lD)
                   \quad\text{on the }h/8\text{-disk}.
\end{equation}

Let \(C\ge1\) be an absolute constant large enough for
the fixed-ratio disk estimates used below. Put
\(X=10^{12}\eta L\), taking \(\eta\) so small that
\(10^{18}CX\le L\). We can suppose \(q\le\eta L\)
and \(\log q\ge10^{12}\). Apply the removal argument to
\(A_*,B_*\) with
\[
 \begin{gathered}
  R=r_{.01}/2,\quad h=r_{.014},\quad g=10^{-9}\log q,\qquad
  U=10\eta L,\quad K=3\eta L,\quad D=14\log q .
 \end{gathered}
\]
The derivative estimate follows from Cauchy on the
outer disk. Both samples are at zero, where
\(B_*(0)=2q A_*(0)\). The union \(S\) of the zero
centers satisfies \(\#S\log q\le X\). On \(|b|\le r_{.017}\)
outside the \(q^{-14}\)-disks the absolute log-moduli
of both functions are bounded by \(20X\). Every critical
point of \(P_*\) there or inside the deleted disks in
this radius, with nonzero value, belongs to \(S\)
since \(P_*'=b^{2q-1}B_*\).
Form the set of real markers
\[
        T_*=\{\tfrac14\log|P_*(a)|:a\in S,\ P_*(a)\ne0\}.
\]
Each marker precludes at most eleven orders by the
condition \(|w_o-t'|<5\), \(t'\in T_*\).
As \(11\#T_*<q\) we can and do avoid all of them.
\paragraph{Starting intervals.}
Use mesh \(q^{-20}\) on \([1,4]\). Retain the coarse
intervals on which \(u/\sqrt q\) avoids the \(q^{-14}\)
disks. Each discarded point satisfies
\(|u-\sqrt q\re a|\le q^{-12}\) for some \(a\in S\)
and this costs \(\le q^{-4}\). On a retained interval
the product \(P_*(u/\sqrt q)\) is positive. The estimates
above give
\[
 |W(u)+L/4|\le10^{-7}L,\qquad
     4u|W'(u)|=\left|B_*(u/\sqrt q)/A_*(u/\sqrt q)\right|.
\]
Thus \(W\) and its inverse are Lipschitz there with
constant at most \(\ee^{1000X}\), since \(W'\) cannot
change sign. Starts having distance less than
\(\delta=\ee^{-2000X}\) from \(T_*\) in the \(W\)
coordinate cost at most
\(O(q^{20}\#T_*\sqrt{\delta\ee^{1000X}})\le q^{-4}\).

Refine the coarse intervals by mesh \(\ee^{-6000X}\),
keeping each interval \(I_*\) with at least one start
\(u_*\) separated by \(\delta\) in the preceding test.
There are at most \(\ee^{7000X}\) intervals. Put
\(t_*=W(u_*)\). On \(I_*\),
\(|W(u)-t_*|\le\ee^{-5000X}\).

\paragraph{Cuts and lifting.}
In \(t_*-1<\re w<w_o+3,\ |\im w|<2\) keep the entire
vertical section except at abscissas \(a\in T_*\), where
we keep just the opening
\[
  |\im w-y(a)|<g_a,\quad
  y(x)=v[x-t_*]_{-h_0}^{h_0},\quad
  g_a=\frac{\min(h_0,|a-t_*|)}{100(q+1)},\quad h_0=10^{-8}.
\]
Brackets clip the argument to the indicated interval.
Try the \(q+1\) slopes \(v=1/4+j/(4(q+1))\),
\(0\le j\le q\). For each forbidden value \(P_*(z)\ne0\),
\(z\in S\), at most one slope admits \(\ee^{4w}=P_*(z)\)
in the opening. Indeed the candidates there are spaced by
\(25g_a\), and the possible imaginary parts solving the
exponential equation are spaced by \(\pi/2\).
A slope avoiding every forbidden value therefore exists.
Call the resulting open domain \(U\). Vertical contraction
onto the graph of \(y\), followed by contraction there,
proves simple connectivity for both domains of (i).
No cuts meet the required rectangle at \(w_o\).
The whole of \(W(I_*)\) is in \(U_\vartheta\).

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.89cm,y=.79cm,>=stealth,font=\small]
 \fill[mist] (0,-1.75) rectangle (12,1.75);
 \draw[ink] (0,-1.75) rectangle (12,1.75);
 \draw[teal,dashed] (0,-1.31) -- (12,-1.31)
                  (0,1.31) -- (12,1.31);
 \foreach \x/\v/\h in {1.8/.12/.105,3/.22/.15,3.7/.22/.11,7.9/.22/.17}{
   \draw[line width=1.4pt,rust] (\x,1.75)--(\x,{\v+\h})
                                      (\x,-1.75)--(\x,{\v-\h});
 }
 \draw[teal,line width=.9pt] (0,-.11)--(1,0)--(2.45,.22)--(12,.22);
 \draw[ink,densely dotted] (8.65,-1.75) rectangle (11.95,1.75);
 \draw[ink] (4.35,-.76) rectangle (7.4,1.2);
 \draw[->,ink,thick] (6.82,.22)--(4.35,.22);
 \node[below,ink] at (5.66,.18) {one rectangle};
 \fill[ink] (1,0) circle (1.6pt) node[below=3pt] {\(t_*\)};
 \fill[ink] (10.3,0) circle (1.6pt) node[below=4pt] {\(w_o\)};
 \fill[rust] (10.52,.42) circle (1.7pt) node[above=2pt] {\(J\) sample};
 \node[teal,anchor=west] at (12.08,1.31) {\(\vartheta\)};
 \node[teal,anchor=west] at (12.08,-1.31) {\(-\vartheta\)};
 \node[ink,anchor=north] at (2.91,-1.88) {critical abscissas};
 \node[ink,anchor=north] at (10.3,-1.88) {terminal box};
\end{tikzpicture}
\caption{The \(w\)-plane, with openings and vertical drift
exaggerated. Lift from left to right in \(U\). Propagate
a lower bound from right to left in \(U_\vartheta\).
The narrow openings are handled by disks.}
\label{fig:lift}
\end{figure}

Choose a circle with radius in
\([r_{.017}/2,r_{.017}]\) missing all the \(q^{-14}\)-disks.
There \(\log|P_*|>4(w_o+3)\), since the lower estimate
is \(-.034 L/d-2q\log2-20X\), whereas
\(4w_o\le-.036 L/d+O(1)\).
In the disk bounded by this circle all preimages of
values in \(\ee^{4U}\) are simple. They give a
covering of this image. Indeed every compact set of values
has compact preimage there, so the local inverse disks
at the finitely many preimages of a value exhaust the
preimage near it. Lift \(\ee^{4w}\) from \(u_*/\sqrt q\).
Simple connectivity gives the single branch on \(U\),
holomorphic by the local inverses. Along \(W(I_*)\)
it agrees with the real lift by uniqueness.
The bound \(|b(w)|>q^{-2}\) follows from
\(\log|A_*|\le3\eta L\) and the left boundary of \(U\).

We still need the lower bounds throughout the complex
domain, where the lift could approach deleted disks.
For each \(w\) there is a \(w'\) with \(\re w'\le\re w+1\),
\(|b(w')|\ge|b(w)|/2\), whose lift avoids those disks.
Use \(t_*\) if it suffices. Otherwise between
\(|b(w)|/2\) and \(|b(w)|\) there is another circle
missing the disks by their total diameter. The lift crosses
it on a path from \(t_*\) to \(w\) using vertical segments
and the graph. Comparing
\[
            \log|A_*(b(w))|=4\re w-2q\log|b(w)|
\]
at the two points gives a lower bound \(-30X\).
The separate upper bounds give \eqref{eq:log-lift}.

\paragraph{Transfer of a sample.}
Let a sample of cost \(K\ge1\) mean \(|J|\ge\ee^{-K}\)
at some point of the indicated disk. In a disk of
holomorphy and boundedness by one, a sample within
a fixed fraction of the radius gives one within any
smaller fixed fraction at cost at most \(C K\), with
\(C\) depending only on the fractions. This follows by
applying the maximum principle on the intervening annulus
to \(\log|J|\) minus the affine interpolant in log-radius.
We will use only finitely many fixed pairs of fractions.

Adjoin \(t_*,w_o\) to the markers, with \(g_a=1\)
for these endpoints. Let
\[
    R(x)=\min\big(1/8,\ \min_a (|x-a|+g_a)/4\big).
\]
The closed disk of radius \(R(x)\) at \(x+\ii y(x)\)
lies in \(U_\vartheta\) on \([t_*,w_o]\).
In fact any cut met has \(|a-x|\le R(x)\), whence
\(g_a\ge3R(x)\), while the graph has slope at most \(1/2\).
We keep a sample within \(R(x)/100\) of its center.
At \(w_o\) this holds with cost \(C N^3\), using a disk
of radius one. For a step to the left of length at most
\(R(x)/100\) the same assertion holds at cost multiplied
by at most \(C\). Indeed \(R\) is \(1/4\)-Lipschitz and
the old sample is within half the new radius.

When all markers are farther than four, take one long step
from \(b'=x\) to \(a'\) two units to the right of the last
marker on the left. The graph is horizontal at height
\(Y\) here. Put
\[
             \alpha_0=1.0000005,\qquad H_0=\pi/(2\alpha_0).
\]
We have \(H_0+2h_0<\vartheta\). In the rectangle
\([a',b'+1]\times[Y-H_0,Y+H_0]\) multiply \(J\) by
\[
  \exp\left(4K\left[
    \exp(-\alpha_0(w-b'-\ii Y))-\exp(-\alpha_0)\right]\right).
\]
The factor has modulus at most one on both horizontal
sides and on the right. The real part in square brackets
is greater than \(1/4\) within \(1/100\) of \(b'+\ii Y\).
Thus the maximum principle gives a sample on the left
of cost \(\le4K\ee^{\alpha_0(b'-a')}\).
A disk of fixed radius strictly between \(H_0\) and
\(\vartheta-h_0\) at \(a'+\ii Y\) is available. Disk
transfer brings the sample within \(1/800\), at cost
at most \(CK\ee^{\alpha_0(b'-a')}\) after increasing
the absolute \(C\). At both ends \(R=1/8\).

For clarity we bound the number of fixed factors.
Use short steps of full length \(R(x)/100\) whenever
some marker is within four, truncating the last step
at \(t_*\). The long steps number at most the number
of markers, since after each one the marker just used
is within two and cannot be used for another long step.
The full short steps have disjoint interiors in the
union of the five-neighborhoods of the markers.
Each costs at least \(1/101\) in the integral
\(\int\dd x/R(x)\) over that union intersected with
\([t_*,w_o]\). To bound the integral, the term \(8\)
costs at most \(80\) per marker, and terms
\(4/(|x-a|+g_a)\) for \(|x-a|\le 5\) suffice for the rest.
For \(|a-t_*|\ge h_0\) and for endpoints each integral
is \(O(\log q)\). For the other markers put \(D_a=|a-t_*|\).
On \(|x-a|\le D_a\) the same estimate follows from
\(D_a/g_a=100(q+1)\). On \(|x-a|>D_a\) the maximum
of all these remaining terms is at most
\(12/(\delta+x-t_*)\), since \(D_a\ge\delta\).
Its integral is at most \(12\log(1+L/\delta)\).
This proves an absolute \(O(X)\) bound altogether,
including even the cuts closest to the starting point.

For example each logarithmic integral per marker above
is at most \(20\log q\) for the chosen large \(q\).
The count, including initial and final disks, is less
than \(5\cdot10^7 X\). Consequently at \(t_*\) we have
a sample of cost at most
\begin{equation}\label{eq:scalar-cost}
  \exp\big(3\log N+\alpha_0(w_o-t_*)+5\cdot10^7 CX\big)
                                \le \exp(.2500005 L).
\end{equation}
Here we used \(10^{18}CX\le L\), \eqref{eq:orders-range}
and the bound on \(t_*+L/4\).

Finally apply \eqref{eq:removal} to the disk of radius
\(R(t_*)\), using \(h=R(t_*)/8,\ g=\log 2,\ U=0,\ D=10L\).
The entire start image lies in its \(h/8\)-disk since
\(R(t_*)\ge\delta/4\). With \(K=\ee^{.2500005L}\)
the number of removed disks is at most \(2K\le\ee^L\),
and \((3+20L)K\le\ee^{.250001L}\). Pulling them back
through \(W\), over all intervals, costs at most
\[
        \ee^{7000X+L}\sqrt{2\ee^{1000X-10L}}\le q^{-4}.
\]
Together the three deletions cost at most \(q^{-3}\).
This proves (iii).
\end{proof}

\guide{See \lean{Henon.Propagation.scalar}. The implementation
counts the short steps by the equivalent sum of clipped
logarithms in \file{HenonProof/Propagation/Potential.lean}
and \file{Gain.lean}.}
\subsection{A second return near the polygon}
\label{sub:satellite}

Fix the \(\eta\) of Lemma~\ref{lem:scalar-transfer}.
Use all the domains and lifts it gives for the size-tested
centers. From now on uniform convergence on phase boxes
means convergence on every \emph{fixed} compact subset
of \(\C^2\), uniformly also in these choices and in
\(w\) on the indicated open domain. Derivatives in phase
variables follow on slightly smaller boxes. No fixed
radius in \(w\) at the cuts is asserted.

Write \(h=\ee^w,\ b=b(w)\), and put
\begin{equation}\label{eq:sat-scale}
     D_*=-\frac{h^2}{q^3\tau b^q},\qquad
     l=\frac{h}{q^2 b^2\tau},\qquad H=h/q .
\end{equation}
Then \(D_*^2=FG\) and
\[
             -b^{q-2}D_*/l=H=q b^2\tau l .
\]
Both \(h\) and \(l\) tend to zero on \(U\), by
\eqref{eq:orders-range} and \eqref{eq:log-lift}.
Choose \(\theta_0\) holomorphically on \(U\) with
\(\exp(\ii q\theta_0)=D_*/F\) by simple connectivity.
It is real at all \(w=W(u)\) in the starting interval,
and \(|\im\theta_0|\le m_q/100\) by \eqref{eq:log-lift}.
Then
\[
   \frac{K_b(\theta_0+Q/q)}{b^{q-2}D_*}
                    =\sin Q+o(1)
\]
uniformly for \(|Q|\le m_q/2\), by \eqref{eq:mode}.
The denominator estimate uses
\(10^{-11}<.001/d\). A unique zero \(Q_*=o(1)\)
on a fixed small disk follows by the argument principle,
and is holomorphic by simplicity. It is real at the starts.
Put \(\theta_*=\theta_0+Q_*/q\).

At each integer date \(j\) use
\begin{equation}\label{eq:satellite-chart}
 \begin{split}
 \theta_j&=\theta_*+j\alpha+Q/q,\\
 p_j(Q,P)&=\left(Y(\theta_j),V(\theta_j)
                                +lP/Y'(\theta_j)\right),\\
 \chi_j&=\Pi_b\circ p_j,\qquad
       \mathcal D(Q,P)=(Q+2\pi,P).
 \end{split}
\end{equation}
Here \(Y'\to1\) uniformly inside the strip. Write
\(z'=S_b p_j(Q,P)\), \(y=Y^{-1}(z'_1)\), and set
\[
   T_j(Q,P)=\left(Q+q(y-\theta_{j+1}),\
                      (z'_2-V(y))Y'(y)/l\right).
\]
The inverse is taken on the smaller strip. Indeed
\(Y-\id=o(1)\) there with small derivative and one solves
by contraction on a unit disk around \(z'_1\). The
result commutes with lifts by \(2\pi\). On every fixed
phase box these operations are eventually defined, with
\(p_{j+1}T_j=S_b p_j\). Since \(\det\diff p_j=l/q\),
\(T_j\) has determinant one and
\begin{equation}\label{eq:sat-det}
                |\det\diff\chi_j|=|h|/(q^3|\tau|).
\end{equation}
By the exact zero and the period of \(K_b\), each \(T_j\)
fixes \(v_-=(0,0)\) and \(v_+=(2\pi,0)\).

The normalized steps have a limit on the full complex
domain \(U\). To prove it write \(T_j=(Q+H U_1,P+H U_2)\).
On \(P=0\) the limit of \((U_1,U_2)\) is \((0,\sin Q)\)
by \eqref{eq:polygon} and the sign in \eqref{eq:sat-scale}.
Also
\[
     \partial_P U_1=
     \frac{(\partial_V (S_b)_1)(p_j)/b^2}
        {\tau Y'(\theta_j)Y'(y)}\ \longrightarrow\ 1.
\]
For the vertical component \(\partial_P(T_j)_2\to1\)
directly, since \(\partial_P y/l=O(b^2)\),
\(\partial_V(S_b)_2\to1\) and \(V',Y''\) are bounded.
Integration on vertical segments gives \(U_1\to P\)
and \((T_j)_2\to P\). By Cauchy's formula their
\(Q\)-derivatives tend to zero. Now use the determinant
without any division of a Taylor remainder by \(H^2\).
It gives identically
\[
      \partial_P U_2=
      \partial_P U_1\,\partial_Q(T_j)_2
                    -\partial_Q U_1\,\partial_P(T_j)_2\to0 .
\]
Thus \(U_2\to\sin Q\).

Define \(R_0=\id,\ R_{j+1}=T_j R_j\) for \(0\le j<q\).
Uniform boundedness of the normalized steps on a larger
box and \(q|H|=|h|\to0\) give \(R_j=\id+O(|h|)\) there
on the original box. Summation now gives
\begin{equation}\label{eq:sat-motion}
   \begin{gathered}
    G_w=R_q,\qquad
    (G_w-\id)/h\ \longrightarrow\ X(Q,P)=(P,\sin Q),\\
    j_*p\equiv1\bmod q,\quad 1\le j_*<q,\qquad
    G_{1,w}=\mathcal D R_{j_*}\ \longrightarrow\ \mathcal D .
   \end{gathered}
\end{equation}
By \(\chi_q=\chi_0,\ \chi_{j_*}=\chi_0\mathcal D\)
these maps represent dates \(q,j_*\) for \(f_{A(s)}^n\)
in the same coordinates. On each fixed box the chart
\(\chi_0\) is injective for large \(q\). In fact
\(\Pi_b\) recovers its arguments modulo \(2\pi\),
\(Y\) is injective modulo this shift on the interior
strip, and the variation of \(Q/q\) on the box is small.
This also proves the commutation of the two maps
where needed. At a real start with \(s=\beta+\sigma u^2/q\)
the chart is real. At the dates \(0,n,\ldots,nq\)
the points are arbitrarily close to \(z(s)\), uniformly on
the fixed boxes, by the estimate on \(\Pi_b\) and \(s-\beta=O(1/q)\).
Between consecutive such dates the points at lag \(i\) are
correspondingly close to \(f_{A(s)}^i z(s)\), \(0<i<n\).

The point \(\chi_0(v_+)\) has least period \(nq\) for
the physical map, throughout \(U\). For multiples of
\(n\) the points are exactly \(\chi_j(v_+)\). Equality
to the first point forces \(j\alpha\) to be a multiple
of \(2\pi\) by the inverses above. For other times, along
any sequence of failures we may pass to a fixed positive
remainder modulo \(n\) and a convergent subsequence
of the primary turns on the compact arc. All \(\chi_j(v_+)\)
approach the limiting marked site and the parameters
approach its parameter. Continuity of the finitely many
remaining iterates would contradict primitivity there.
The same proof holds at the left vertex.

\begin{lemma}[Obstruction at the right vertex]\label{lem:obstruction}
Use the orders of Theorem~\ref{thm:fixed-map}. For large
\(q\), throughout \(U\), let \(u(y)\) be an analytic
curve through \(v_+\) with tangent \(v\),
\(1\le\|v\|\le10\), and put \(\zeta=\exp(-2\pi\ii/N)\).
If
\begin{equation}\label{eq:axis-defect}
        G_w(u(y))-u(\zeta y)=y^{N-1}D_0+O(y^N)
\end{equation}
then \(\|D_0\|\ge\exp(-N^{2.25})\).
\end{lemma}
\begin{proof}
Compose with \(\chi_0\). This gives a physical curve
with tangent \(v'=\diff_{v_+}\chi_0 v\) and end defect
\(D'=\diff_{v_+}\chi_0 D_0\) at time \(M=nq\).
The nonzero tangent is an eigenvector of the physical
return with eigenvalue \(\zeta\). The Taylor coefficients
of its positions through degree \(N-2\) thus solve
\eqref{eq:pure} with \((e_0,e_1)=v'\), because their
twists follow from the curve equation. The degree
\(N-1\) equation has end defect \(D'\) and forcing
\(-F_{N-1}\). By \eqref{eq:boundary-pair}
\[
              P_N=\zeta(v'_0 D'_1-v'_1D'_0).
\]
Primitivity and \eqref{eq:secondary-size} give
\(\ee^{-N^{2.005}}\|v'\|^N\le2\|v'\|\|D'\|\).
Here we can use the maximum norm for both vectors,
since the Euclidean length in \eqref{eq:pure} dominates it.
The absolute chart tends to the marked constant in
phase, so \(\|\diff\chi_0\|\le1\) by Cauchy's formula.
By \eqref{eq:sat-det} and the left boundary in
Lemma~\ref{lem:scalar-transfer} the inverse has norm
at most \(\ee^{10L}\). The claimed estimate follows
from \(\log 20+N^{2.005}+10LN\le N^{2.25}\), using
\eqref{eq:orders-range}.
\end{proof}

\guide{The chart and the two dates are in
\lean{Henon.Transfer.construction}. The physical defect
calculation is \lean{Henon.Transfer.AxisJet.Expansion.pairing}
for the quadratic case and \lean{Henon.Forces.Curve.Packet.pairing}
for general forces.}

\section{Separation by the secondary resonance}
\label{sec:separation}

Our aim in this section is a scalar \(J\) for
Lemma~\ref{lem:scalar-transfer}. The argument goes from
a resonant jet at one endpoint of a separatrix to a
difference of invariant graphs in its interior. The
complex parameter for the jet is slightly outside the
range where we can construct the graphs uniformly.
An auxiliary equation on a real cylinder will allow
the continuation between the two regions.

Use the orders and the triples \((I_*,U,b)\) of
Section~\ref{sec:metric}, with the notation of \eqref{eq:sat-motion}.
Index by \(i\) the triples at each level, retaining the chosen
inverse \(b\) as part of the data. Suppress \(i\) on the maps.
Write \(Q_-=0,\ Q_+=2\pi,\ v_\pm=(Q_\pm,0)\) and
\(a_0(Q)=2\sin(Q/2)\). For the two signs use the
numerical values \(s=-1,+1\), respectively.

\begin{proposition}\label{prop:separate}
For all sufficiently large \(q\), each triple admits invariant
graphs \(P=a_s(w,Q)\) through \(v_s\). They are jointly holomorphic
for \(w\in U_\vartheta\) and \(Q\) in fixed complex neighborhoods
of the segments from \(Q_s\) to \(\pi\). They converge there on compacta
to \(a_0\). Invariance here means the graph identity
on the smaller fixed neighborhoods where it is used.
The domains have a collar for this purpose. At real starts these are the upper unstable
graph on the left and the upper stable graph on the
right. One can choose real \(Q_i\to\pi\), one per triple, such that
\begin{equation}\label{eq:scalar-test}
         J_i(w)=a_-(w,Q_i)-a_+(w,Q_i)
\end{equation}
is an admissible test in Lemma~\ref{lem:scalar-transfer}(iii).
Here convergence and the estimates are uniform in the
choices as \(q\to\infty\).
\end{proposition}

\subsection{Graphs on the two half segments}

Let \(B\) be \(G_w\) for \(s=-1\), and the local inverse
of \(G_w\) for \(s=1\). Near the identity on each fixed
box the inverse is obtained on smaller boxes by contraction,
and is jointly holomorphic. Uniformly on \(U\) we have
\[
       (B-\id)/h\longrightarrow X_s=-sX,\qquad h=\ee^w .
\]
The derivative of the limiting field at \(v_s\) has
simple eigenvalues \(1,-1\). By the quadratic formula
the multiplier and eigenvector corresponding to \(1\)
on the normalized scale take the form
\[
        \exp(\ell_s(w)),\qquad e_s(w)=(1,m_s(w)),\qquad
         \ell_s/h\to1,\quad m_s\to-s.
\]
Both are holomorphic on \(U\), using the logarithm
near one. On \(U_\vartheta\) we have
\(\re\ell_s\ge c|\ell_s|\) and
\(\re\ell_s\ge 15c|h|\) with \(c=\cos(\vartheta)/16>0\).

Use the norm \(\max(|Q+P|,|Q-P|)\) on differences.
On a sufficiently small fixed disk about \(v_s\), \(B\)
has Lipschitz constant at most \(\exp(1.5\re\ell_s)\).
Indeed in this basis the linear model is diagonal with
entries \(1\pm h\), whose moduli are bounded by
\(1+\re h+O(|h|^2)\) on this strip. The derivative error
is bounded by an arbitrarily small multiple of \(|h|\)
on shrinking the disk and then increasing \(q\).
Consider the model parametrization
\[
 M_s(x)=\left(Q_s-2\ii\log\frac{1+x}{1-x},
                         \frac{4s\ii x}{1-x^2}\right),
       \qquad xM_s'(x)=X_s(M_s(x)).
\]
It is holomorphic in the plane cut along the exterior
real rays from \(1,-1\). The segment \([0,-s\ii]\)
parametrizes the required half curve.
With \(\ell=\ell_s\) put
\[
 A(x)=M_s(x)+x(-4\ii e_s-M_s'(0)),\qquad
       A_j(x)=B^j A(\ee^{-j\ell}x).
\]
On the disk of radius \(1/2\),
\[
 BA(\ee^{-\ell}x)-A(x)
    =h\bigl(X_s(M_s(x))-xM_s'(x)\bigr)+o(|h|)=o(|h|).
\]
Here \(A\to M_s\) with two derivatives and \(\ell/h\to1\).
The difference vanishes to order two at zero by the exact
eigenvector condition. Put \(\lambda=\exp(-\re\ell/2)\).
Since \(1-\lambda\ge c'|h|\) for some \(c'>0\), division by
\(x^2\) and the maximum principle bound the difference on a
smaller disk by \(\eps(1-\lambda)|x|^2\) for arbitrarily small fixed
\(\eps\) at large levels. Hence
\[
        \|A_{j+1}-A_j\|
                    \le\eps|x|^2(1-\lambda)\lambda^j
\]
on a fixed disk. Indeed take this disk so that \(A\) maps
it into the concentric half of the Lipschitz ball. Inductively
use \(A_{j+1}(x)=B A_j(\ee^{-\ell}x)\). The new difference
gains the factor \(\exp(1.5\re\ell)\exp(-2\re\ell)=\lambda\).
The sum of the bounds keeps every image in that ball.
The limit is a parametrization close to \(M_s\), with
exact tangent \(-4\ii e_s\), solving
\(B A_\infty(x)=A_\infty(\ee^\ell x)\).
The limit is jointly holomorphic since locally for
fixed level \(\lambda\) is bounded away from one.

We describe the uniform extension, since \(\ell\)
need not be real. Let \(R_0>0\) be a usable local radius.
Choose \(T\) fixed large enough that for each \(\ell\)
one can choose \(j\) with
\(j\re\ell>2/R_0\), \(j|\ell|,j|h|<T\).
On a fixed neighborhood of the segment \([0,-s\ii]\)
all points \(\ee^{-z}x\) with
\(|z|\le T,\ c|z|\le\re z\) are in a compact part of
the slit plane. This follows on the segment by the
strict decrease of modulus for nonzero \(z\), and then
by compactness. We may take \(|x|<2\), so
\(|\ee^{-j\ell}x|<2\exp(-2/R_0)<R_0\). Extend by
\(B^j A_\infty(\ee^{-j\ell}x)\). A usable \(j\) remains
usable locally in \(w\) by the strict inequalities. The
admissible integers are consecutive and adjacent choices
agree by the local equation. This proves joint analyticity
once the iterates are defined. In fact each step has model error
\(o(|h|)\) on the indicated compact set and Lipschitz
bound \(1+C|h|\) on a neighborhood. Summing gives
\(o(1)\ee^{CT}\) including the initial error. This
estimate also justifies continuation by induction
inside a fixed box. At a real start \(\ell\) and \(e_s\)
are real. Thus the parametrizations are real on the segment
by the original limit and its extension. Iterating \(B^{-1}\)
toward the vertex multiplies the local parameter by
\(\ee^{-\ell}<1\), identifying the asserted branches.

The inverse of the first model component is
\[
         x(Q)=\frac{\ee^{\ii(Q-Q_s)/2}-1}
                         {\ee^{\ii(Q-Q_s)/2}+1}.
\]
After this substitution the first component tends
holomorphically to the identity. On a smaller convex tube
its derivative differs from one by less than \(1/2\).
The near-identity inverse there gives the graphs on fixed
smaller neighborhoods. The recursion gives their invariance
in both directions on still smaller neighborhoods. Their endpoint slopes
are \(m_s\), and the slopes at the midpoint converge
to zero.

We will show that for every sufficiently small fixed
\(\rho>0\), eventually each triple has
\begin{equation}\label{eq:complex-gap}
     |a_-(w,Q)-a_+(w,Q)|\ge\ee^{-N^{2.8}},
     \qquad |w-w_o|<.1,\quad |Q-\pi|<\rho
\end{equation}
at some \(w\in U_\vartheta\) and complex \(Q\).
Suppose to the contrary that for a fixed \(\rho\) this
fails along a sequence. Put \(d_N=\exp(-N^{2.8})\).

\subsection{Tuning the multiplier and interpolating one step}
\label{sub:tuning}

The logarithm we tune is \(\ell_+\) of the inverse
at the right endpoint. Use the fixed parameter sets
\begin{equation}\label{eq:zone}
 \begin{split}
   a(z)&=\ii\pi/2-\log z,\\
   \mathcal Z&=\{z:\re z>.01,\ |z|<2,\ |a(z)|<1.8\},\\
   \mathcal D_*&=\{z\in\mathcal Z:\im z>.5,\ |a(z)|<.07\}.
 \end{split}
\end{equation}
The arc \(\ee^{\ii t}\), \(0\le t\le\pi/2-.05\)
lies in \(\mathcal Z\) and ends in \(\mathcal D_*\).
Solve
\[
       w+\log(\ell_+(w)/\ee^w)=w_o+a(z)
\]
on disks of radius \(.08\) about \(w_o+a(z)\). These
disks are contained in the terminal rectangle of \(U\).
The correction tends uniformly to zero there, so by
Cauchy's estimate its derivative is eventually smaller
than \(1/2\) in modulus on the concentric \(.02\)-disk.
The fixed point in this smaller disk is unique and
holomorphic in \(z\). We obtain \(w(z)=w_o+a(z)+o(1)\) and
\begin{equation}\label{eq:tuned}
         R=Nz,\qquad h_*=\ell_+(w(z))=2\pi\ii/R .
\end{equation}
For \(z\in\mathcal D_*\) the graphs and the assumed
small gap apply at \(w(z)\). For \(z=1\) we can use
Lemma~\ref{lem:obstruction}, which required the full \(U\).

Write \(G=G_{w(z)}\). At \(v_+\) its derivative has
multipliers \(\ee^{-h_*},\ee^{h_*}\) by \eqref{eq:tuned}
for the inverse and determinant one. The first eigenvector
is \((1,m_s)\) with \(m_s=m_+\to-1\).
Writing \(g_{ij}\) for the entries of \(\diff_{v_+}G\),
the second is \((1,m_u)\), where
\[
       m_u=(\ee^{h_*}-g_{11})/g_{12}\longrightarrow1 .
\]
Indeed \(g_{12}/h_*\to1\) and \((g_{11}-1)/h_*\to0\)
by \eqref{eq:sat-motion} and \(\ell_+/\ee^w\to1\).
Thus these columns form a holomorphic matrix \(E\)
on \(\mathcal Z\). From here on the subscripts \(s,u\)
denote stable and unstable in this frame. Put
\[
  L_*=\operatorname{diag}(-1,1),\quad
  D_\theta=\exp(\theta h_* L_*),\quad
  A_\theta=E D_\theta E^{-1}-\id .
\]
For \(p=(Q,P)\) interpolate by
\begin{equation}\label{eq:interpolation}
  \Phi_\theta(p)=p+\theta(G(p)-p)
                 +\frac{Q}{2\pi}(A_\theta-\theta A_1)(p-v_+).
\end{equation}
This fixes both vertices, joins \(\id\) to \(G\) and
has derivative \(E D_\theta E^{-1}\) at \(v_+\) for
every \(\theta\). Define
\[
 \begin{split}
 V_\theta&=h_*^{-1}(\partial_\theta\Phi_\theta)
                                          \circ\Phi_\theta^{-1},\\
 W_\theta(Z)&=E^{-1}(\Phi_\theta(v_++EZ)-v_+),\\
 F_\theta(Z)&=E^{-1}V_\theta(v_++EZ)-L_* Z .
 \end{split}
\]
The correction in \eqref{eq:interpolation} and its
\(\theta\)-derivative are \(O(|h_*|^2)\) on fixed
boxes for \(|\theta|<2\). Hence \(V_\theta\to X\)
with first derivatives on, say, the phase ball of
radius twenty, using larger fixed boxes and the
near-identity inverse. We only need the endpoint maps
to preserve area. On a fixed small ball with constants
uniform on \(\mathcal Z,\ |\theta|<2\),
\begin{equation}\label{eq:tuned-flow}
 \begin{gathered}
   W_0=\id,\qquad \diff W_\theta(0)=D_\theta,\qquad
   \partial_\theta W_\theta=h_*(L_* W_\theta+F_\theta(W_\theta)),\\
   \|W_\theta(Z)\|\le C\|Z\|,\qquad
   \|F_\theta(Z)\|\le C\|Z\|^2 .
 \end{gathered}
\end{equation}
The quadratic bound follows by differentiating the
exact tangent relation. All the displayed maps are
holomorphic in \(z\) and their complex arguments.

For \(z\in\mathcal D_*\) apply \(\Phi_\theta\) to
each of the graphs and write the result as
\(P=A_\pm(\theta,Q)\), reusing \(A\) with a sign
subscript. The first component in this operation is
near the identity. Inverting on fixed smaller neighborhoods
gives holomorphic graphs tending to \(a_0\) with their
first derivatives. Invariance gives
\(A_\pm(0,Q)=A_\pm(1,Q)\), and the right slope at
the right vertex is exactly \(m_s\) throughout.
Differentiation of the image relation gives
\begin{equation}\label{eq:graph-transport}
       h_*^{-1}\partial_\theta A_\pm+
        (\partial_Q A_\pm)V_{\theta,1}(Q,A_\pm)
                         =V_{\theta,2}(Q,A_\pm).
\end{equation}
On a smaller fixed disk about \(\pi\) their difference
is bounded by \(24d_N\). Indeed evaluate both original
graphs at the inverse abscissa for the left image.
The two new points differ by at most \(2d_N\), since
\(\Phi_\theta\) has Lipschitz bound two. The abscissas
are inside the right domain and the right slope there
is bounded by two. Moving to the same abscissa costs at
most another \(4d_N\), giving the asserted bound with room.
\subsection{A connecting path on a real cylinder}
\label{sub:cylinder}

Use \(x\in\R,\ 0\le\theta\le1\). Here and in the tail analysis
put \(D=\partial_x+h_*^{-1}\partial_\theta\).
A solution of \(D u=a u+f\) for constant \(a\) will mean a
continuous function \(u\), periodic at the seam in \(\theta\), such that
\begin{equation}\label{eq:cylinder-modes}
       \widehat u_j'=\widehat f_j-(jR-a)\widehat u_j,
    \qquad \widehat u_j(x)=
       \int_0^1\ee^{-2\pi\ii j\theta}u(x,\theta)\,\dd\theta
\end{equation}
for every integer \(j\). Here \(f\) is continuous up
to each end of the period, and its two end values may
differ. We use the definition also on subintervals in \(x\).
A continuous term \(a(x)u\) can be included in the source.

The chain rule for \(A(\theta,u)\) takes the form
\[
  D[A(\theta,u)]=h_*^{-1}\partial_\theta A(\theta,u)
                 +\partial_u A(\theta,u)(a u+f).
\]
Here \(A\) is holomorphic near the values in use and
\(A(0,v)=A(1,v)\) on the common domain. No such matching of
its \(\theta\)-derivatives is required.
To see this, take the average in \(x\) over a
short interval \([x,x+\delta]\). The average \(u^\delta\)
has a continuous \(x\)-derivative and
\[
       \partial_\theta u^\delta
          =h_*(a u^\delta+f^\delta-\partial_x u^\delta)
\]
inside the period. Indeed by \eqref{eq:cylinder-modes}
the right side has \(j\)th coefficient
\(2\pi\ii j\,\widehat{u^\delta}_j\), in particular zero
mean. Its angular primitive with mean
\(\widehat{u^\delta}_0\) is periodic and agrees with
\(u^\delta\) by Fourier uniqueness. The averages stay in
the domain on compact subintervals for small \(\delta\).
Apply the classical rule,
integrate the mode equations in \(x\) and pass to the
limit locally uniformly. Differentiating the resulting
integral identities proves the assertion. This proof
works also with several components and with \(a\)
absorbed into the source before averaging.

Here are two linear bounds used below. Set \(r_R=\re R\)
and \(w_0(x)=\ee^{-3|x|/4}\). For \(r_R\) large and
a continuous coefficient satisfying \(|a(x)|\le1\), the nonzero
modes of \(Du=a(x)u+f\) on the full cylinder are uniquely determined
by the \(O(w_0)\) bound if \(|f|\le B w_0\). Their sum is
bounded by \(C B w_0/r_R\). Integrate each positive
mode from \(-\infty\) and each negative one from
\(+\infty\), with kernel
\[
            \exp\left(-jR(x-t)+\int_t^x a(y)\,\dd y\right).
\]
Within a block \(m\le|j|<2m\) of one sign, the kernel
after weighting is bounded by
\(\ee^{-(m r_R-2)|x-t|}\).
By Bessel's inequality the sum of absolute values of the
source coefficients in the block is at most \(\sqrt m\,B w_0(t)\).
After integration its contribution is at most
\(\sqrt m\,B w_0(x)/(m r_R-2)\). Summation over dyadic \(m\)
gives absolute uniform convergence and the asserted bound.
Conversely the growth directions of homogeneous
solutions give uniqueness. The operator preserves
holomorphic dependence on parameters under uniform
bounds, by local uniform convergence and dominated
integration.

On a right half cylinder \(x\ge X_0\), for a real
constant \(|a|\le1\), the estimate we use is
\begin{equation}\label{eq:improve}
 \begin{gathered}
 r_R\ge20,\quad \tfrac14\le b+a\le r_R-\tfrac14,\qquad
     |u|\le B,\quad \ee^{-a x}\widehat u_0(x)\to0,\\
     |f|\le B\ee^{-b(x-X_0)}
       \quad\Longrightarrow\quad
     |u|\le10^4 B\ee^{-b(x-X_0)} .
 \end{gathered}
\end{equation}
For \(r_R(x-X_0)\le1/2\) use the initial bound,
since \(b\le r_R+3/4\) gives \(\exp(b(x-X_0))\le2\).
Otherwise integrate \(j>0\) from \(X_0\), \(j\le0\)
from infinity. The zero mode costs at most four by
the lower gap. For \(m\le j<2m\) the weighted decay
rate is at least \((m-1)r_R+1/4\ge m/4\), and the
initial term gains at least the decay factor
\(\ee^{-(m-1)/2}\le2/m\). Negative modes have weighted
rate at least \(|j|r_R+1/4\) in the reverse direction.
The same Bessel estimate yields at most \(6B/\sqrt m\)
per block per sign after weighting. This proves
\eqref{eq:improve} by summing and using Fourier uniqueness.

We construct \(H(x,\theta)\), holomorphic in \(z\)
on \(\mathcal Z\), and a scalar \(k(z)\), such that
\begin{equation}\label{eq:connection}
 \begin{split}
       D H&=V_\theta(H)+(0,k\,\cosh x\,\psi'(x)),\\
       H&=(q_0(x),a_0(q_0(x)))+O(B w_0(x)),
                   \qquad q_0(x)=4\arctan\ee^x .
 \end{split}
\end{equation}
Here \(\psi\) is a smooth increasing transition from
zero to one on \([0,1]\), constant elsewhere. The
constant \(B>0\) can be taken arbitrarily small for
sufficiently large \(N\). The extra source is zero on
the right tail.

Write \(H=(q_0+u,a_0(q_0+u)+v)\). We have
\(q_0'=a_0(q_0)\), \(a_0'(q_0)=-\tanh x\) and
\(a_0 a_0'=\sin Q\). Thus the equations become
\[
 \begin{split}
        Du&=-(\tanh x)u+v+f,\\
        Dv&=(\tanh x)v+g+k\cosh x\,\psi'(x).
 \end{split}
\]
For the limiting field the remainders are
\(a_0(q_0+u)-a_0(q_0)-a_0'(q_0)u\) and
\((a_0'(q_0)-a_0'(q_0+u))v\).
For the true field add the two components of \(V_\theta-X\)
at \(H\), with the first component also subtracted
times \(a_0'(q_0+u)\) from the second. Since both
fields vanish at the vertices, in the norm
\(\|u\|_*=\sup |u|/w_0\) the forcing pair at zero
tends to zero. Its Lipschitz constant on the ball of
radius \(B\) is \(O(B)+o(1)\).

For prescribed \(f,g\) the nonzero modes are covered
by the first bound above, solving first for \(v\)
and then for \(u\). The mean solutions, with
\(\widehat u_0(0)=0\), are
\[
 \begin{split}
 k&=-\int_\R \widehat g_0(t)/\cosh t\,\dd t,\\
 \widehat v_0(x)&=\cosh x
       \left(\int_{-\infty}^x\widehat g_0(t)/\cosh t\,\dd t+
                                                        k\psi(x)\right),\\
 \widehat u_0(x)&=\frac1{\cosh x}
      \int_0^x\cosh t\,(\widehat v_0(t)+\widehat f_0(t))\,\dd t .
 \end{split}
\]
These operators are bounded in the weighted norm. For
\(\widehat v_0\) on \(x\ge1\) use the integral from the other
end. Together with the analogous estimate for \(x\le0\)
this bounds \(\widehat v_0\) by a multiple of \(w_0\).
For the pinned mean \(\widehat u_0\), the integrand is
\(O(\ee^{|t|/4})\), giving the same decay after division
by \(\cosh x\). Decay at both ends forces the displayed
\(k\). The resulting linear operator from \(f,g\) to
\(u,v\) has norm bounded independently of \(z,N\).
Composing with the remainder pair therefore gives a
contraction of the closed weighted ball into itself for
small \(B\) and large \(N\), with
holomorphic iterates in the parameter. The chain rule
above verifies \eqref{eq:connection} for its limit.

\paragraph{Comparison on \(\mathcal D_*\).}
On overlapping halves \(x<r,\ x>-r\) for a small fixed
\(0<r<1\), use the two vertical distances
\[
          d_\pm=H_2-A_\pm(\theta,H_1).
\]
Choose \(r\) and then \(B\) sufficiently small so that
the graph domains contain all the arguments and the
gap estimate applies on the overlap. These distances
belong to their respective weighted spaces by convergence
at the two ends and bounded graph derivatives.
By \eqref{eq:graph-transport} and the chain rule,
\[
       Dd_\pm=(\tanh x)d_\pm+
               g_\pm+k\cosh x\,\psi'(x),\qquad
                       |g_\pm|\le\eps |d_\pm|
\]
for arbitrarily small fixed \(\eps\) on taking \(B\)
small and \(N\) large. In fact the coefficient is the
vertical divided difference of
\(V_{\theta,2}-(\partial_Q A_\pm)V_{\theta,1}\) between
the point and its graph at the same \(Q\). It is close
to \(-a_0'(q_0)=\tanh x\).
Use \(d=(1-\xi)d_-+\xi d_+\), where the smooth function
\(\xi\) equals zero for \(x\le-r/2\) and one for \(x\ge r/2\).
Since \(|d_+-d_-|\le24d_N\) on the overlap, the joined
equation has the same correction \(k\), with a remainder
\(g\) satisfying
\[
                  \|g\|_*\le C_r d_N+C\eps\|d\|_* .
\]
Indeed the cutoff derivative only multiplies the difference,
and in the overlap \(|d_\pm|\le |d|+24d_N\), with \(w_0\)
bounded below there. The bounded vertical inverse just proved,
including the forced value of \(k\), gives
\(\|d\|_*\le C_0\|g\|_*\). Taking \(C_0 C\eps<1/2\)
gives \(\|d\|_*\le C_r' d_N\).
In particular
\begin{equation}\label{eq:quiet-graph}
         |d_+(x,\theta)|\le C_r' d_N\qquad (x\ge1).
\end{equation}

\paragraph{The incoming amplitude.}
On \(x\ge T>1\) use \(K=E^{-1}(H-v_+)\).
Uniformly on \(\mathcal Z\) we obtain
\begin{equation}\label{eq:tail-data}
 \begin{gathered}
             D K=L_* K+F_\theta(K),\\
       K=(c(z)\ee^{-x},0)+O(\ee^{-1.5x}),\qquad 2\le |c(z)|\le5.
 \end{gathered}
\end{equation}
Indeed \(K=O(\ee^{-3x/4})\) initially, so the nonlinear
source is \(O(\ee^{-1.5x})\). For the stable mean take
\[
  c(z)=\ee^T\widehat K_{s,0}(T)+
          \int_T^\infty \ee^x\widehat{F_{\theta,s}(K)}_0(x)\,\dd x.
\]
This is holomorphic. The integral is \(O(\ee^{-T/2})\)
with a uniform constant. The first term can be made
within \(1/4\) of \(-4\), since
\(\ee^T((q_0(T),a_0(q_0(T)))-v_+)\to(-4,4)\).
First choose \(T\) large, then \(B\) small and the level
large. Subtract the leading stable term and use
\eqref{eq:improve} at \(b=1.5\) for both coordinates,
increasing the fixed constant for this choice of \(T\).
For the stable coordinate the required mean condition holds
because integration of the zero-mode equation gives
\(\ee^x\widehat K_{s,0}(x)\to c(z)\). For the unstable
coordinate it follows already from boundedness.

On \(\mathcal D_*\) define a holomorphic observable vanishing to second order
\[
   P_\theta(Z)=
    \frac{A_+(\theta,2\pi+Z_s+Z_u)-m_s(Z_s+Z_u)}{m_u-m_s}.
\]
Its value and derivative vanish at zero. By
\eqref{eq:quiet-graph} and the slope at \(v_+\),
\begin{equation}\label{eq:quiet}
 \begin{gathered}
    d=K_u-P_\theta(K),\qquad |d|\le C d_N,\qquad
       Dd=d+g,\qquad |g|\le C\ee^{-x}|d|\quad(x\ge T).
 \end{gathered}
\end{equation}
In fact \(d=d_+/(m_u-m_s)\). The vertical divided
difference used above now equals one at the vertex,
because the functional \((-m_s,1)\) is a left eigenvector
of \(\diff V_\theta(v_+)\) for \(+1\).
Cauchy bounds on the field and the graph give error
\(O(\|K\|)\). All constants and \(T\) here are fixed
before taking the remaining limit in \(N\).

\guide{For the seam, inverse and overlap estimates see
\file{HenonLocal/Cylinder/WeakChain.lean}, \lean{RobustPositiveEntropy.Cylinder.improve},
\lean{RobustPositiveEntropy.Cylinder.HolField.paths}
and \lean{RobustPositiveEntropy.Cylinder.comparison}.
For the nonzero modes the formal iteration uses the \(a=0\)
kernel with the bounded linear terms evaluated at the preceding
iterate. The factor \(O(1/r_R)\) absorbs their Lipschitz bound.
The application to the transported graphs is in
\file{HenonProof/Connection/}.}
\subsection{The first mode of the tail}
\label{sub:tail}

We now produce a single holomorphic function on
\(\mathcal Z\) with incompatible bounds. The point of
using the cylinder is that the amplitude in
\eqref{eq:tail-data} is available even at \(z=1\),
where the multiplier is on the unit circle.

\paragraph{Finite curves in overlapping regions.}
Use integers \(5\le p\le2N\) and the open sets
\[
            |r_R-1-p|<.6,\qquad r_R=\re R.
\]
These cover \(\mathcal Z\) for large \(N\).
In this calculation write \(s=\ee^{-h_*},\ u=\ee^{h_*}\)
for the two multipliers themselves.
For \(2\le k<p\) both \(|s^k-s|,|s^k-u|\)
are at least \(1/(100N)\), and the first estimate
holds also for \(k=p\). Indeed the exponents after
factoring out a multiplier use
\(m=k-1\) or \(k+1\) with \(1\le m\le r_R-.4\).
Then \(|m+jR|\ge.4\) for every integer \(j\).
Put \(v=\ee^{-2\pi\ii m/R}\). If \(|v-1|\le1/2\), then
\[
  2|v-1|\ \ge\ |\log v|
      =\frac{2\pi}{|R|}|m+jR|\ \ge\ \frac{.4\pi}{N}
\]
for some integer \(j\). Otherwise the lower bound on
\(|v-1|\) is immediate. Both multipliers factored out
have modulus at least \(1/3\) for large \(N\), proving
the divisor bound.

Form the polynomials
\begin{equation}\label{eq:tail-jet}
 \begin{split}
   J_2(y)&=(c(z),0)y,\qquad b_k=[y^k]W_1(J_k(y)),\\
   J_{k+1}(y)&=J_k(y)+y^k
           \left(\frac{b_{k,s}}{s^k-s},\frac{b_{k,u}}{s^k-u}\right),
                           \qquad 2\le k<p.
 \end{split}
\end{equation}
The correction changes the composite at degree \(k\)
by the image under \(D_1\) and leaves all lower degrees
unchanged. Thus \(W_1(J_p(y))=J_p(sy)+O(y^p)\).
At \(z=1,\ p=N-1\), add just the stable correction
at \(p\). The remaining defect at that degree is
\((0,b_{p,u})\). Returning by \(E\) and translation to
\(G\), the tangent \(E(c(1),0)\) has norm between one
and ten and the defect has norm at most \(4|b_{p,u}|\).
Here and in the cylinder estimates we use the maximum
norm on pairs. Lemma~\ref{lem:obstruction} proves
\begin{equation}\label{eq:last-defect}
                  |b_{p,u}|\ge\ee^{-N^{2.3}}.
\end{equation}

All coefficients in \eqref{eq:tail-jet} are holomorphic
on their respective sets. Uniformly for \(|y|\le\ee^{-8N}\)
we have \(\|J_p(y)\|\le6|y|\). Indeed assuming this for
\(J_k\), the nonlinear part of \(W_1(J_k)\) is bounded
by \(C'|y|^2\). There is no linear contribution at
degree \(k\), since \(J_k\) has smaller degree.
By Cauchy's formula on the bounding circle the correction
costs at most \(100N C'\ee^{-8N}|y|\).
Summing the bounds over at most \(2N\) steps adds at most
\(|y|\) to the initial \(5|y|\), closing the induction.

Set
\[
       C_\theta(y)=W_\theta(J_p(\ee^{\theta h_*}y)),\qquad
       B_k=[y^k]C_\theta,\qquad
       H_k=[y^k]F_\theta(C_\theta).
\]
The derivative of the rescaled argument contributes
\(h_* y\partial_y C_\theta\) to \(\partial_\theta C_\theta\).
By \eqref{eq:tuned-flow} and the equation for \(J_p\),
\begin{equation}\label{eq:mode-jump}
       \partial_\theta B_k
          =h_*(kB_k+L_*B_k+H_k),\qquad
       B_k(1)=B_k(0)\quad(k<p).
\end{equation}
In particular \(B_1=(c,0)\).
Define the first Fourier coefficients of the unstable
source by
\[
        f_k=\int_0^1\ee^{-2\pi\ii\theta} H_{k,u}(\theta)
                                             \,\dd\theta.
\]
At \(z=1,\ p=N-1\), \(h_*(p+1)=2\pi\ii\).
Multiply the unstable equation in \eqref{eq:mode-jump}
at degree \(p\) by \(\ee^{-2\pi\ii\theta}\) and integrate.
As \(J_p\) has no term in degree \(p\), we obtain
\begin{equation}\label{eq:jump-reading}
          h_* f_p=B_{p,u}(1)-B_{p,u}(0)
                         =\ee^{p h_*} b_{p,u}.
\end{equation}
The unsolved coefficient thus gives a lower bound on
a Fourier coefficient of the source.

\paragraph{Control through degree \(p\).}
Take \(X_0=40N,\ \beta_*=r_R-1.75<p\), and let
\[
 J(x,\theta)=\sum_{k<p}\ee^{-kx} B_k(\theta),\qquad
 M(x,\theta)=\sum_{k<p}\ee^{-kx} H_k(\theta).
\]
By \eqref{eq:mode-jump}, \(D J=L_*J+M\). Here \(J\)
matches at the seam, while \(M\) need not match.
For any holomorphic observable \(A_\theta\) bounded in
norm by \(C\|Z\|^2\) on the fixed ball, with \(C\)
independent of the level and \(\theta\), we claim
\begin{equation}\label{eq:quadratic-expansion}
 \left\|A_\theta(K)-
       \sum_{k\le p}\ee^{-kx}[y^k]A_\theta(C_\theta(y))\right\|
       \le \ee^{20N^2}\ee^{-(r_R-.75)(x-X_0)}
                   \qquad (x\ge X_0).
\end{equation}
No condition at the seam on the observable is needed.

Here are the details of the improvement of the decay rate.
On \(|y|\le\ee^{-10N}\), \(C_\theta\) has size \(O(|y|)\)
by the polynomial bounds, and it and its observable
are bounded by one. Their tails from degree \(m\)
at \(y=\ee^{-x}\) have size at most
\(2\ee^{-m(x-10N)}\) by Cauchy's formula. The leading
term of \(K\) in \eqref{eq:tail-data} is \(\ee^{-x}B_1\).
The sum in \(J\) from degree two is bounded by
\(2\ee^{-2(x-10N)}\). Consequently
\(\|K-J\|\le\ee^{3N}\ee^{-1.5(x-X_0)}\) and both \(K\)
and \(J\) have size at most \(\ee^{2N-x}\) on this tail.
This also gives the stable mean condition for \(K-J\)
in \eqref{eq:improve}.

Suppose \(\|K-J\|\le\ee^{aN}\ee^{-b(x-X_0)}\)
with \(a\ge3,\ 1.5\le b\le\beta_*\).
For \(m=p,p+1\) and \(b'\le\min(m,b+1)\),
\[
 \left\|A_\theta(K)-
        \sum_{k<m}\ee^{-kx}[y^k] A_\theta(C_\theta(y))\right\|
             \le\ee^{(a+6)N}\ee^{-b'(x-X_0)} .
\]
Indeed compare first to \(A_\theta(C_\theta(\ee^{-x}))\)
on the segment from \(K\). The derivative of the
quadratic observable is \(O(\ee^{2N-x})\) there.
Use the assumed bound and the tail from degree \(p\)
for \(C_\theta-J\), then the tail from degree \(m\)
for the observable. This proves the display.

Use \(A_\theta=F_\theta,\ m=p,\ b'=\min(b+1,\beta_*)\).
The equation for \(K-J\) has precisely this error as
source. Apply \eqref{eq:improve} with \(a\) there
equal to \(-1,+1\) respectively. The two inequalities
on \(b'\pm1\) hold up to \(\beta_*\). We obtain the
new exponent \(b'\) at cost at most \(\ee^{7N}\)
in the prefactor. At most \(2N\) repetitions reach
\(\beta_*\), with prefactor at most \(\ee^{(3+14N)N}\).
Use the observable estimate once more with \(m=p+1\)
and \(b'=\beta_*+1\le p+1\).
This gives \eqref{eq:quadratic-expansion}. The spare
quarter in the exponent over \(r_R-1\) will be used
in integration.

\paragraph{Cancellation of poles.}
Put
\[
         \Gamma(R)=\ee^{2\pi\ii R}-1,\qquad
         D_k(R)=\frac{\Gamma(R)}{R-1-k},
\]
with removable value \(2\pi\ii\) at \(R=k+1\).
Both multipliers have modulus \(\le\ee^{25N}\) on
our regions, using the integrated derivative of
\(\Gamma\) along a segment for the second. Consider
\begin{equation}\label{eq:regularized}
 S_{p,x}(z)=\ee^{(R-1)x}
       \left(\Gamma(R)\widehat K_{u,1}(x)
                     -\sum_{k\le p}D_k(R) f_k\ee^{-kx}\right).
\end{equation}
By \eqref{eq:cylinder-modes} its \(x\)-derivative equals
\[
  \ee^{(R-1)x}\Gamma(R)
       \left(\widehat{F_{\theta,u}(K)}_1(x)
                                -\sum_{k\le p} f_k\ee^{-kx}\right).
\]
Let \(B_N=\ee^{101N^2}\). At \(X_0\) the outer factor
in \eqref{eq:regularized} has modulus at most \(\ee^{80N^2}\),
and \(|f_k|\le\ee^{10Nk}\) by Cauchy's formula. Thus the
value at \(X_0\) has modulus at most \(B_N\).
For \(x\ge X_0\), \eqref{eq:quadratic-expansion} bounds
the derivative in modulus by
\[
 \exp\bigl(25N+20N^2+(r_R-.75)X_0-x/4\bigr)
               \le B_N\ee^{-x/4},
\]
since \(r_R<2N\).
Thus the limit as \(x\to\infty\) is holomorphic, bounded
by \(5B_N\), and the remainder is at most
\(4B_N\ee^{-x/4}\). Holomorphy follows from that of
the integrands for fixed real times, by uniform
domination and local uniform convergence.

On overlapping regions the indices differ by at most
one. Passing from \(J_p\) to \(J_{p+1}\) leaves all
source terms through \(p\) unchanged by
\(\diff F_\theta(0)=0\). The extra subtraction has
exponential factor \(\ee^{(R-1-(p+1))x}\), which
tends to zero on the overlap. The limits therefore
define a single holomorphic \(S\) on \(\mathcal Z\).
At \(z=1\) only the resonant subtraction survives, so
\begin{equation}\label{eq:resonant-value}
        S(1)=-2\pi\ii f_{N-1},\qquad
        |S(1)|\ge\ee^{-N^{2.3}}
\end{equation}
by \eqref{eq:jump-reading} and \eqref{eq:last-defect}.

\paragraph{Comparison with the stable distance.}
On \(\mathcal D_*\) use \eqref{eq:quiet} on \(x\ge X_0\).
Starting with decay exponent zero and initial bound
\(C d_N\) on \(d\), repeat \eqref{eq:improve} with
linear coefficient \(+1\). A bound with exponent \(b\)
gives a source bound with exponent \(b+1\) by the
factor \(\ee^{-x}\). Stop at \(\beta_*\), using the
smaller exponent at the last step if necessary.
The mean terminal condition follows from boundedness.
Each step costs at most \(10^4\max(1,C)\), and at most
\(2N\) steps are needed. Applying the source bound once
more and retaining the factor \(d_N\) gives
\[
         |g|\le d_N\ee^{20N^2}\ee^{-(r_R-.75)(x-X_0)} .
\]
By the same derivative estimate as in
\eqref{eq:regularized},
\(\lim_{x\to\infty}\ee^{(R-1)x}\Gamma(R)\widehat d_1(x)\)
exists with modulus at most \(5B_N d_N\).
Subtract it from \(S(z)\) and expand the observable
\(P_\theta(K)\) by \eqref{eq:quadratic-expansion}.
The difference is the limit of a finite sum of terms
\(a_k\ee^{(R-1-k)x}\). Every exponent is nonzero since
\(\im R>0\). A convergent sum of this kind has limit
zero. For one exponent \(A\), take a real \(t\)
with \(\ee^{At}\ne1\) and replace the sum \(f(x)\)
by \(f(x+t)-\ee^{At}f(x)\). Induction proves the claim.
Consequently \(|S|\le5B_N d_N\) on \(\mathcal D_*\).

For large \(N\) we have proved all three bounds
\[
     |S|\le\ee^{N^{2.5}}\ \text{on }\mathcal Z,\qquad
     |S(1)|\ge\ee^{-N^{2.5}},\qquad
     |S|\le\ee^{-N^{2.7}}\ \text{on }\mathcal D_* .
\]
Propagate the last bound along the fixed arc in
\eqref{eq:zone} using finitely many disks compactly
in \(\mathcal Z\). The three-circles estimate gives
\(\log|S(1)|\le N^{2.5}-c N^{2.7}\) with \(c>0\)
independent of \(N\). Indeed at each enlargement
of a small disk with a larger concentric disk available,
the previous saving below the global log bound is
multiplied by a fixed positive fraction. A finite chain
suffices by compactness. This contradicts the middle
bound, proving \eqref{eq:complex-gap}.

\subsection{One real abscissa for each test}

Fix a small closed disk of radius \(\rho\) centered at
\(\pi\) inside the common graph domain. For large levels
the difference of the graphs is bounded there by one,
uniformly on \(U_\vartheta\), since they have a common
limit. Use \eqref{eq:complex-gap} with radius \(\rho/8\)
to choose \(w\) and a complex sample in the smaller disk.
After the substitution \(Q=\pi\pm\rho z\) the sample
has coordinate \(v\) with \(|v|<1/8\), and we choose
the sign so that \(\im v\ge0\). The graph difference
at \(v\) has modulus at least \(\ee^{-K}\),
\(K=N^{2.8}\).
For \(p(z)=1-z^2+2\ii z\) we have \(\re p\le1\)
on the diameter, \(\re p\le0\) on the upper semicircle
and \(\re p(v)>1/2\). Apply the maximum principle
to the difference multiplied by \(\exp(2Kp)\).
There is a point on the diameter with difference at
least \(\ee^{-2K}\) in modulus. Since \(2K\le N^3\)
for large \(N\), this is a sample for the scalar lemma.

The disk can be taken arbitrarily small before going
to large levels. For instance take the largest integer
\(k\le q\) for which a successful real abscissa within
\(1/(k+1)\) of \(\pi\) exists in the fixed common disk.
This \(k\) tends uniformly to infinity. Choose one such
\(Q_i\), keeping it fixed as \(w\) varies. This proves
Proposition~\ref{prop:separate}. Apply
Lemma~\ref{lem:scalar-transfer} to these tests. For each
surviving real start \(u\) at least one triple \(i\) with
\(u\in I_{*,i}\) satisfies
\begin{equation}\label{eq:real-gap}
       |a_-(W(u),Q_i)-a_+(W(u),Q_i)|
             \ge \exp[-\exp(.250001L)].
\end{equation}

\guide{The graph and diameter arguments are in
\file{HenonProof/Axis/}. The tuning and the contradiction
are \lean{Henon.Transfer.Deform.separates}, using
\lean{Henon.Transfer.Deform.lift} and
\lean{Henon.Transfer.Tail.extraction}. The combined
statement is \lean{Henon.Transfer.separation}.}

\section{Three passages with a growing number of modes}
\label{sec:many}

The real estimate \eqref{eq:real-gap} is weaker than
\eqref{eq:flight-lower} with a fixed \(C\).
In particular the normalized impulse need not converge
to a nonzero trigonometric polynomial of fixed degree.
We give the quantitative replacement. At this stage it
suffices to return for the map itself and its inverse.
Powers will be handled by Proposition~\ref{prop:punctured}.

\begin{proposition}\label{prop:many}
Assume (i) and (ii) of Section~\ref{sec:passage} for
a sequence in \(U\) for a plane analytic area-preserving
diffeomorphism \(f\) with a fixed point \(z_*\).
In place of (iii) assume
\begin{equation}\label{eq:slow}
       B\ge\ee^{-C/h},\qquad C\to\infty,\qquad h C^{21000}\le1 .
\end{equation}
Then \(f^{\pm1}\xrightarrow[U\setminus\{z_*\}]{19,Q_r}H_3\)
for every \(r>0\).
\end{proposition}
\begin{proof}
This proof uses the notation of Section~\ref{sec:passage},
so \(G\) is the map between the two sections and \(h\)
is the log multiplier. Put
\[
          D=C^2,\qquad W=\lceil D^{10}\rceil,\qquad
            g(x)=G_2(x,0)/B .
\]
For large levels \(W\le C^{21}\), so \(h\le W^{-1000}\).
The flux and Fourier argument through the upper bound
on \(B\) in Section~\ref{sec:passage} is unchanged.
In particular \(0<B\le W h^4\). The function \(g\)
is real on the real axis, periodic of period one,
has real supremum norm one, and has zero integral
against a density between \(1/2\) and two by
\eqref{eq:section-zero}. Moreover
\[
               |g(z)|\le\ee^{D|\im z|}
                         \quad (|\im z|\le20).
\]
Indeed on the lines \(|\im z|=b/(2h)\) its log modulus
is at most \(\log M+C/h\). Interpolate from the real
axis by the three-lines estimate and use \(C\to\infty\).
Cauchy's formula on disks of radius \(1/D\) gives
\(|g'|\le3D\) on the real axis.

Both extrema have modulus at least \(D^{-2}\).
In fact at the larger one, of modulus one, an interval
of length \(1/(6D)\) has the same sign and modulus
at least \(1/2\). The weighted mean gives the claim
for the other extremum. Take a sign \(\sigma\) and the
smaller absolute height \(H\) so that
\begin{equation}\label{eq:oriented}
       p(x)=\sigma g(\sigma x)/H,\quad
       D^{-2}\le H\le1,\quad \max p=1,\quad \min p\le-1 .
\end{equation}
We use \(p\) also for the complex extension.
On every disk \(|z-x|\le W^{-4}\), \(x\) real,
\(p\) and its first three Taylor divided differences
at \(x\) are bounded in modulus by \(W\), as are
\(p',p''\) on the real axis. For on the \(1/D\)-disk
the bound is \(3D^2\), and each divided difference costs
at most a factor \(2D\) by the maximum principle.

\paragraph{Three suitable levels.}
Call a level \(v\) of a real function \(F\) safe at
width \(\delta\) if on \([0,2]\)
\[
            |F(x)-v|\le\delta\ \Longrightarrow\
                             |F'(x)|>\delta .
\]
For \(F=p,\ \delta=W^{-2}\) and for
\(F=-p',\ \delta=W^{-22}\), at most \(O(D)\) levels
of any \(6\delta\)-separated list with strict separation
can fail. Here is the counting argument. Each of
\(F'\pm2\delta\) has \(O(D)\) zeros on \([0,2]\).
By periodicity and the oscillation of \(p\), the mean
value theorem first gives a slope of absolute size at
least two, and then, using a zero of \(p'\) within
one period, a second derivative of absolute size at
least two. Thus for each test function there is a
point of \([0,2]\) with modulus at least one.
On the disk of radius twelve about that point the
log of the upper bound is \(O(D)\) by \eqref{eq:oriented}
and Cauchy's formula. The zero count follows by
successively dividing out zeros in the disk of radius
two, as in \eqref{eq:removal} after rescaling the larger disk
to unit radius. Between two rejected
witnesses with no crossing of \(|F'|=2\delta\), the
variation of \(F\) is at most \(4\delta\) by integration.
Their levels would be at distance at most \(6\delta\).
This gives the count.

Use the lists
\[
     m_i=16 W^{19}(4W+i),\qquad
     \widetilde r_j=(4W+j)/(16W),\qquad 0\le i,j<4W .
\]
The values \(2/m_i\) have strict separation above
\(6W^{-22}\), since successive denominators differ
by \(16W^{19}\) and are \(\le128W^{20}\).
The \(\widetilde r_j\) have spacing \(1/(16W)>6W^{-2}\).
Choose \(m=m_i,\ r_0=\widetilde r_j\) so that \(2/m\) is safe
for \(-p'\) at the smaller width and \(-r_0,r_0-1\)
are both safe for \(p\) at the larger width.
This is possible since \(W\ge D^{10}\).
In particular
\[
       64W^{20}\le m\le128W^{20},\qquad
        1/4\le r_0\le1/2,\qquad m,m r_0\in\Z .
\]
The last condition follows by multiplication of the
two lists and permits integer waiting times.

\paragraph{Solving for the three positions.}
We seek \(A,x,y\in[0,2]\) and \(k\) with
\begin{equation}\label{eq:three-centers}
 \begin{aligned}
    k p(A)&=m+x+y-2A,\\
    k p(x)&=-m r_0+A+y-2x,\\
    k p(y)&=m(r_0-1)+A+x-2y .
 \end{aligned}
\end{equation}
Start at a maximum in \([0,1]\) and go right until
\(-p'=4/m\) for the first time. Such a point occurs
before a point with \(p\le-1\) within one period.
On this interval \(1-4/m\le p\le1\).
For a provisional \(A\) in it and \(S\in[0,6]\),
take \(k=(m+S-3A)/p(A)\), so \(|k-m|\le20\).
For \(v=-r_0,r_0-1\) choose ascending arcs on which
\(p\) runs from \(v-W^{-2}\) to \(v+W^{-2}\).
One finds them between the low point and the next
maximum by taking a first upper crossing and the
last preceding lower crossing. Safety gives
\(p'>W^{-2}\) on each arc. There solve
\[
               k p(z)+3z-S-mv=0
\]
for \(x,y\), respectively. The endpoint signs follow
since the left side differs from \(k(p(z)-v)\)
by at most 26 and \(k W^{-2}>40\).
The solutions are unique, continuous, and Lipschitz
in \(S\) with constants \(O(W^{-18})\). Indeed the
derivative in \(z\) is at least \(kW^{-2}\) and the
partial derivative in \(S\) is bounded on the arcs.
Thus \(S=A+x+y\) has a unique continuous solution by
contraction on \([0,6]\). This gives \eqref{eq:three-centers}
continuously in \(A\).

Set
\begin{equation}\label{eq:three-scales}
       L_1=2+kp'(x),\quad L_2=2+kp'(y),\qquad
       \beta=(L_1L_2-1)^{-1},\quad
                \alpha=L_2\beta,\quad\gamma=L_1\beta .
\end{equation}
Then \(W^{18}\le L_i\le W^{23}\), and uniformly
\[
     0<\alpha+\gamma\le4 W^{-18},\qquad
     |(2-\alpha-\gamma)/k-2/m|
                         \le 4W^{-38}+40W^{-40}.
\]
The target \((2-\alpha-\gamma)/k\) lies strictly
between zero and \(4/m\). Choose \(A\) by continuity
to have
\begin{equation}\label{eq:three-tune}
             2+kp'(A)=\alpha+\gamma,\qquad
                         |p''(A)|>W^{-22}.
\end{equation}
The second assertion follows from the chosen safety
of \(2/m\). No order of contact at the maximum itself
has been used.

\paragraph{The physical maps with variable offsets.}
Define
\[
 b_*=\tfrac12 k p''(A),\quad s=-\beta/b_*,\qquad
           b_0=s\beta,\quad K=k+3b_0/p(A).
\]
The following deliberately loose bounds follow from
\eqref{eq:three-scales} and \eqref{eq:three-tune}.
\begin{equation}\label{eq:many-bounds}
 \begin{gathered}
 |\alpha|,|\gamma|\le W^{-17},\quad
 W^{-47}\le\beta\le W^{-35},\quad
       W^{-3}\le |b_*|\le W^{23},\\
 W^{-70}\le |s|\le W^{-32},\quad
 W^{-117}\le |b_0|\le W^{-67},\quad
           4\le K/H\le W^{23}.
 \end{gathered}
\end{equation}
Use Section~\ref{sec:passage}'s flight of length \(n\)
and shift of length \(q\). Start with the energy
\(B/(h K/H)\) and round the wait down as before,
giving \(e>0\), \(m_0\in\Z\), and
\[
 c+\log e=-h m_0,\qquad hm_0\ge1,\qquad
 e\le B/h\le W h^3,\quad
             |B/(he)-K/H|\le W^{-977}.
\]
Indeed the rounded strength differs by a factor
\(\ee^{-v}\) with \(0\le v\le h\), and \(c\) is bounded
above. On the rescaled section \(X(t,e(1+h v))\),
for an integer offset \(j\) use the flight followed
by \(m_0-j\) shifts. Write the output in the same
section as \((t',v')\).
For \(|t|,|v|\le W^{30}\), \(|j|\le W^{24}\) and
\(|g(t)|\le W\), the formulas of Section~\ref{sec:passage}
give
\begin{equation}\label{eq:quant-leg}
          v'=v+(K/H)g(t)+O(W^{-900}),\qquad
          t'=t+v'-j+O(W^{-480}).
\end{equation}
To check the uniformity, on \(|\im t|\le W^{30}\)
the Fourier estimates for \(G_{1,t}-1,G_{2,E}-1\)
still give \(O(\ee^{-c_1/h})\) for a smaller \(c_1>0\),
and \(G_{1,E}=O(1/h)\).
Integrate the latter energy estimates on the segment
to \(e(1+h v)\). The vertical error divided by \(he\)
is bounded by \(O(\ee^{-c_1/h}/h)\) plus the rounding
error times \(|g(t)|\). The horizontal error before
the delay is \(O(W^{30}\ee^{-c_1/h}+e/h)\) by centering.
Then \(|v'|\le 2W^{30}\), so the log remainder after
division by \(h\) costs \(O(h W^{60})\), and the
error from \(R\) costs \(O(\sqrt e/h)\le O(W^{-499.5})\).
These estimates prove \eqref{eq:quant-leg}.
All the compositions are holomorphic on the smaller
boxes used below. The flight identity extends to
these real \(t\)'s by integer shifts as \(h(|t|+1)\to0\).
For real data the energies stay positive, the wait
is positive and the two ends of the shift interval
are in the allowed sections. Thus the whole intermediate
orbit lies in \(U\) by (i) and (ii).

In coordinates \((u,z)\) for previous and current
positions, use the state
\((t,v)=(\sigma z,\sigma(z-u+i))\) at offset \(i\).
To pass from offset \(i\) to \(l\) take \(j=\sigma l\)
in \eqref{eq:quant-leg} and invert the output state at
\(l\). This gives
\begin{equation}\label{eq:position-leg}
   (u,z)\longmapsto
   \left(z+b_0 e_1,\
        2z-u-(l-i)+K p(z)+b_0 e_2\right),
              \qquad |e_1|,|e_2|\le W^{-12}.
\end{equation}
Indeed the inverse state is \((\sigma(t'-v')+l,\sigma t')\).
The error estimate uses \eqref{eq:many-bounds}.
Use successive offsets
\[
                          0,\ m,\ m-mr_0,\ 0 .
\]
They are integers in range, with differences as in
\eqref{eq:three-centers}. At the respective inputs
\(|u|\le W^2\) and \(z\) within \(W^{-4}\) of
\(A,x,y\) suffice for all the size estimates just used,
by \eqref{eq:oriented} and the local divided differences.
\paragraph{The normalized return.}
Use the same affine chart at the first and last offset,
\[
        (X_0,Y_0)\longmapsto
       (y+\gamma sY_0+b_0 X_0,\ A+sY_0).
\]
Its determinant \(s b_0\) is nonzero. Take
\(|X_0|,|Y_0|\le W\). By \eqref{eq:three-centers},
\eqref{eq:three-tune} and the definition of \(K\),
the first new position in \eqref{eq:position-leg} is
\(x+s T_1\), where
\[
      T_1=\alpha Y_0+\beta Z,\qquad
               Z=3-X_0-Y_0^2+O(W^{-2}).
\]
Indeed \(s^2 b_*/b_0=-1\). After division by \(b_0\)
the cubic error costs
\(O(k|s^2/b_0|\,|s| W^4)=O(W^{-4})\) since
\(k\le W^{21}\) and \(|s^2/b_0|\le W^3\).
The change in \(3p(A+sY_0)/p(A)\) from three is
\(O(|s|W^2)\). Thus \(|T_1|\le W^{-15}\).

For either later position \(a+sT\) with \(a=x,y\),
\(|T|\le W^{-11}\), the nonlinear error beyond the
linear term at strength \(k\), in units of \(b_0\),
is bounded by
\[
       k W |s^2/b_0|\,|T|^2+3W/p(A)\le W^4 .
\]
Absorb the preceding and current \(e_i\)'s in the two
such errors \(E_1,E_2\), allowing \(|E_i|\le W^6\).
Using \(L_1\alpha=L_2\gamma=1+\beta\), the second
new position is \(y+sT_2\) with
\[
          T_2=\beta Y_0+\gamma Z+\beta E_1,
                    \qquad |T_2|\le W^{-11}.
\]
This verifies the required input bounds successively.
The third new position is
\(A+s(Z+\alpha E_1+\beta E_2)\).
Since \(\gamma\alpha=(1+\beta)\beta\), applying
the initial affine inverse gives the exact output
\begin{equation}\label{eq:three-output}
     (Y_0-\beta E_1-\gamma E_2+e_*,\
                   Z+\alpha E_1+\beta E_2),\qquad |e_*|\le W^{-12},
\end{equation}
where \(e_*\) is the last first-coordinate error.
This tends to \(H_3\) uniformly on fixed complex boxes.

The composition is a positive iterate of \(f\) on
the indicated real inputs. At offset zero the section
point and its unit translate have distinct images by
the embedding and both are defined with margin. They
differ by \(q\) dates, so the section point cannot be
the fixed point \(z_*\). Injectivity excludes \(z_*\)
at every other date. The terminal section is again
available on every fixed box by \eqref{eq:three-output}.
Cauchy's formula gives the required order of convergence.

For the inverse, write \(R_i\) for these normalized
return maps and \(S\) for coordinate interchange.
We have \(H_3^{-1}=S H_3 S\) also on \(\C^2\).
The maps \(R_i H_3^{-1}\) converge holomorphically
to the identity on arbitrary fixed boxes. They have
real holomorphic near-identity inverses on smaller
boxes by contraction. Hence \(R_i^{-1}\to H_3^{-1}\)
there. On real inputs the inverse follows the same
orbit in the opposite order. Its initial point also
belongs to the punctured region since it lies in the
common section there. Conjugate by \(S\) and use
Cauchy's estimates once more. This proves the proposition.
\end{proof}

\subsection{From a graph difference to a measured flight}

We return to the setting of Proposition~\ref{prop:separate}.
Fix a sequence of surviving starts representing one real
mark \(g(t)\), so
\begin{equation}\label{eq:fixed-turn}
                   t=\frac{p+\sigma u^2}{q}
\end{equation}
throughout the sequence. Write \(f\) for the physical
\(n\)-return, translated to fix zero at its marked site.
In this paragraph write \(\delta=\ee^{W(u)}\) for the
parameter in \eqref{eq:sat-motion}, reserving \(h\)
for the actual positive log multiplier of \(G_{W(u)}\)
at the left vertex. Thus \(h/\delta\to1\).
In fact the inverse lift satisfies \(b(W(u))=u/\sqrt q\).
Consequently the turn used by the physical charts is
\[
         s=p/q+\sigma b(W(u))^2=t ,
         \qquad g(s)=(A(t),z(t)).
\]
Throughout the sequence the translated map is therefore
\(f(y)=f_{A(t)}^n(y+z(t))-z(t)\).
Take any small ball \(U_0\) about zero. For sufficiently large
\(q\) the physical identifications of Section~\ref{sub:satellite}
place all the intermediate \(f\)-iterates of any fixed reduced
box in \(U_0\). Each such iterate advances the ambient map by
\(n\) dates. The intervening dates approach the corresponding
sites of the original orbit, as used in
Proposition~\ref{prop:punctured}.

The construction leading from \eqref{eq:reduced-field}
to the two arcs in Section~\ref{sec:elliptic} applies
to \eqref{eq:sat-motion}. We recall the checks affecting
the measurement. The canonical saddle chart
\eqref{eq:moser-clock} needs only determinant one and
the normalized analytic limit, omitting the final
reverser normalization when there is no reverser.
Choose eigenvectors tending to
\((1,1)/\sqrt2,(-1,1)/\sqrt2\), take the two sections
\eqref{eq:two-clocks}, and transport the arrival chart
to the right saddle by \(G_{1,W(u)}\). This map is
a near translation, commutes with \(G_{W(u)}\) and
takes the first vertex to the second. For a fixed
large \(T_0\) use \(D_0=\lfloor T_0/h\rfloor\)
steps forward from departure and \(D_0\) backward
from the transported arrival. The origins are chosen
as in Section~\ref{sec:elliptic}. We obtain charts
\(Z_-(v,E),Z_+(v,E)\) near the midpoint and a
transition \(K=Z_+^{-1}Z_-\) on a fixed small bidisk,
using time \(v\) before division by \(h\).

For clarity, on \(E=0\) both charts converge to
\((4\arctan\ee^v,2/\cosh v)\). On a fixed bidisk
they and their first derivatives are bounded by the
bounded-time step estimate on a larger box. The
Jacobians are equal nonzero constants bounded away
from zero in these time-energy variables. Thus the
inverses exist on fixed smaller neighborhoods and
\(K(0,0)\to0\). Shifts by \((h,0)\) commute with
\(K\) on overlaps by the conjugacy identities.
Write $D(v,E),A(v,E)$ for the departure and arrival at the
left saddle in undivided time and abbreviate the two reduced
maps by $G,G_1$. Thus
\[
 Z_-=G^{D_0}D,\qquad Z_+=G^{-D_0}G_1 A,\qquad
                        G^{2D_0}D=G_1 A K .
\]
Put $\Phi=\chi_0-z(t)$ and $\Delta=K_1(0,0)$. The physical
sections and flight map of (i) and (ii) are
\[
 \begin{aligned}
   X(x,E)&=\Phi D(hx,E),&
   Y(x,E)&=\Phi A(hx+\Delta,E),\\
   \mathcal G(x,E)&=
    \left(\frac{K_1(hx,E)-\Delta}{h},K_2(hx,E)\right).
 \end{aligned}
\]
Indeed $f^{2D_0q}X=f^{j_*}Y\mathcal G$ on the real central
cell. The final $j_*$ dates cancel by injectivity. The two
section determinants acquire the same factor $h\det\diff\Phi$,
and the translation adds $\Delta=o(1)$ to $c$ in the delay.
Thus the flight has length \(2D_0q-j_*>0\)
and gives (i) and (ii) of Section~\ref{sec:passage}.
The extension on a strip follows by using integer shifts
into the original bidisk, since \(|\im v|\) is then
fixed small. The earlier physical bounds apply at every
reduced step in the flight, including the canceled segment.

The two chart axes agree with the graphs of
Proposition~\ref{prop:separate}. One can see the local
uniqueness at each vertex directly. In the expanding
direction of \(G\) on the left, respectively of the
inverse on the right, represent an axis point as the
image of a point arbitrarily far back on that local axis.
Vertical distance to the invariant graph contracts by
at least the factor \(1-h/2\) per forward step in this
direction. Indeed the vertical derivative of the
distance after the step is \(1+h(-1+o(1)+O(r))\)
on a small radius \(r\), by \eqref{eq:sat-motion}
and the limiting endpoint slopes. Thus the distance
is zero locally. Advance along the half segments,
using graph invariance and the convergence of the
arcs, to get agreement near the midpoint.

There is a fixed \(\rho>0\) such that each real
\(|Q-\pi|\le\rho\) is the first component of some
\(Z_-(v,0)\) in the transition disk. This follows from
the limiting velocity two at zero. Compare
\[
       Z_-(v,0)=Z_+(K_1(v,0),K_2(v,0))
              \quad\text{with}\quad Z_+(K_1(v,0),0).
\]
Their distance is at most a fixed multiple of
\(|K_2(v,0)|\). The right graph has slope of modulus
at most one near the midpoint, so the vertical gap at
the same \(Q\) is bounded by twice that multiple.
Translation invariance allows us to move \(v\) by
integer multiples of \(h\) to \([0,h]\) without
changing \(K_2(v,0)\). Therefore the real maximum \(B\)
in the flight is at least a fixed positive multiple
of the right side of \eqref{eq:real-gap}.

Finally \(h\le\ee^{-.2499997 L}\) by
Lemma~\ref{lem:scalar-transfer}(ii). With
\(C=\ee^{.000002L}\) we have \(h C^{21000}\le1\)
and \(C/h\ge2\ee^{.2500011L}\) for large \(L\).
This absorbs the fixed measurement factor and gives
\eqref{eq:slow}. Proposition~\ref{prop:many} proves
\eqref{eq:point-return} for both directions since
\(U_0\) was arbitrary.

\subsection{The remaining exceptional turns}

\begin{proof}[Conclusion of Theorem~\ref{thm:fixed-map}]
Work first in a compact marking arc as in
Section~\ref{sub:polygon}, testing turns in its interior.
For a given dyadic \(q\) with a list of orders, there
are at most \(q\) candidate centers on the arc. At
each eligible center apply Lemma~\ref{lem:scalar-transfer},
then Proposition~\ref{prop:separate} to supply all tests.
Uniformity in the level follows throughout by compactness
of the primary arc and the bounds independent of the
chosen interval and lift. In particular if the asserted
eventual estimates failed, one could use a sequence
of failures with the same fixed constants and the
proofs above would apply along that sequence.

The bad sets of starts with no surviving test have
cost at most \(q^{-3}\) per center in the \(u\)-coordinate.
The map \eqref{eq:fixed-turn} is Lipschitz with constant
at most \(8/q\) on \([1,4]\).
There are at most \(q\) centers on the chosen arc. The sum
of the half-dimensional costs at this level is at most
\(q(8/q)^{1/2}q^{-3}=O(q^{-5/2})\).
Take the limsup of the
images of the bad sets over these levels. Its
\(\bH^{1/2}\) measure is zero since
\(\sum_{q=2^j}q^{-5/2}\) converges and the meshes of the
cover tails tend to zero. For a turn outside this limsup
satisfying the hypotheses, each sufficiently late
eligible \(p/q\) lies on the chosen arc and
\(u=\sqrt{\sigma(qt-p)}\in[1,4]\) survives. We have
the sequence used in the preceding subsection.
Take countably many chart interiors covering all
eligible marks by second countability, and the union
of the null exceptions. This proves the theorem,
including simultaneous validity over all realizations.
\end{proof}

\begin{proof}[Proof of A3]
For any fixed \(n\in\bP\) use Theorem~\ref{thm:orders}
with \(d=10^6\). In Theorem~\ref{thm:primary-samples}
take \(\eta/4\) from Theorem~\ref{thm:fixed-map}.
The distance bound \(1+2m\le11\) suffices for
\eqref{eq:large-primary} with the required sign.
Discard the countable algebraic traces and the finite
\(\bH^\omega\) exceptional set from primary sampling.
The additional set of zero \(\bH^{1/2}\) measure also
has zero \(\bH^\omega\) measure since
\(r\log(1/r)=o(\sqrt r)\).
Every remaining realization has both signed point
returns, hence the punctured test by
Proposition~\ref{prop:punctured}. Apply the metric
projection argument of Section~\ref{sub:projection}.
At fixed length the loss on both turn and trace lines
is finite. The countable union in length and the
countable inverse charts in parameter give the stated
\(\sigma\)-finite losses. The actual failure sets are
\(F_\sigma\), giving the simultaneous conull dense
\(G_\delta\) assertions.
\end{proof}

\guide{The three-position construction and the inverse
return are in \file{HenonLocal/ManyModes/}. The deduction
from a real gap is \lean{RobustPositiveEntropy.Elliptic.RealGap.Satellites.both}.
See \lean{Henon.Transfer.realize},
\lean{Henon.Transfer.Patch.conclusion}, \lean{Henon.finite_turns}
and \lean{Henon.simultaneous} for the passage to A3.}

\section{The first period-doubling cascade}
\label{sec:cascade}

We construct the marked branch before using any measure or category
argument. There are two issues with passing from one doubling to all
doublings. A continuation step must concern iterates of the physical
map and it must be possible to repeat it indefinitely. We use exact
polynomial coordinates for each finite iterate. The degree of these
polynomials is unbounded. Uniform estimates use the sum of absolute
coefficients, with separate bounds for a finite set of coefficients
and the entire remaining tail.

\subsection{The first three sweeps}

Set $s=\sqrt a$ on the third sweep and let $s_*>2$ solve
$16s_*^3(s_*-2)=4$. The first four endpoints are
$-1,3,4,s_*^2$. The initial site and the indicated trace on each
closed interval are
\[
\begin{array}{ccl}
 n & (X,Y)&\multicolumn{1}{c}{T}\\[2pt]
 1&(\sqrt{1+a}-1,\sqrt{1+a}-1)& -2(\sqrt{1+a}-1)\\
 2&(1-\sqrt{a-3},1+\sqrt{a-3})& 2-4(a-3)\\
 4&(\sqrt{s(s-2)},s)&2-16s^3(s-2).
\end{array}
\]
These formulas follow by applying \eqref{eq:word} and multiplying
the matrices $\left(\begin{smallmatrix}0&1\\-1&-2x_i\end{smallmatrix}\right)$.
The four positions on the last line are
$\sqrt{s(s-2)},s,-\sqrt{s(s-2)},s$. The initial sites agree across
each junction. The least periods on the intervals open at the left
are as displayed. The traces are strictly decreasing from $2$ to
$-2$ with Lipschitz inverses, by the formulas. In particular the trace
of the child at birth is the trace of the parent traversed twice.

\subsection{Reversal and matching on an axis}

Let $\psi_a(X)=(a-X^2)/2$ and $\Phi_a(X,v)=(X,\psi_a(X)+v)$.
The conjugate $F_a=\Phi_a^{-1}H_a\Phi_a$ satisfies
\[
       F_a(X,v)=(Z,\psi_a(Z)-X),\qquad Z=\psi_a(X)+v .
\]
With $\iota(X,v)=(X,-v)$, every leg $U=F_a^k$ satisfies
$U\iota U=\iota$ and $U^{-1}=\iota U\iota$. We take $k$ a power
of two starting at $2$. A frame $(a_0,h,u,\ell,b,d)$, with
$\ell\ne0$ and $b,d>0$, defines polynomials $Q,P$ by the identities
\begin{equation}\label{eq:frame}
 F_{a_0+dt}^{\,k}(h+\ell x,by)
      =\left(u+\tfrac58\ell Q(x,y,t),\,\tfrac{32}{13}bP(x,y,t)\right).
\end{equation}
In these coordinates the spatial determinant of $(Q,P)$ is
$\nu=13/20$. Input and output use different units. In particular
the normalized leg by itself is not the physical return.

Put $x_\pm=m\pm s$, $w=s^2$. In the following formulas a subscript
$\pm$ denotes evaluation at $(x_\pm,0,t)$. Form the polynomials
\[
           f(m,w,t)=\frac{Q_+-Q_-}{2s},\qquad
           g(m,w,t)=\frac{P_++P_-}{2}.
\]
The odd numerator in the first expression makes the polynomial
extension to $s=0$ exact. For $s>0$, the equations $f=g=0$
say that the two images of the axis sites under $U$ are exchanged
by $\iota$. Equivalently $U^2$ exchanges the two sites. This closes
the return after $4k$ steps. Every proper divisor of $4k$ divides
$2k$, and the exchanged sites are distinct, so its least period is
$4k$.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
\fill[mist] (-.3,-.38) rectangle (11.9,.38);
\draw[ink!60] (-.3,0) -- (11.9,0);
\draw[ink!45,dashed] (5.8,1.54) -- (5.8,-1.54);
\foreach \x/\l/\a in {1.1/{h+\ell x_-}/east,10.5/{h+\ell x_+}/west}{
  \fill[ink] (\x,0) circle (2.2pt);
  \node[anchor=\a,yshift=-11pt] at (\x,0) {$\l$};
}
\fill[teal] (5.8,1.5) circle (2.4pt);
\fill[rust] (5.8,-1.5) circle (2.4pt);
\draw[->,thick,teal] (1.1,.05) to[out=38,in=180] node[above] {$U$} (5.7,1.5);
\draw[->,thick,teal] (5.9,1.5) to[out=0,in=142] node[above] {$U$} (10.5,.05);
\draw[->,thick,rust] (10.44,-.07) to[out=222,in=0] node[below] {$U$} (5.9,-1.5);
\draw[->,thick,rust] (5.7,-1.5) to[out=180,in=-42] node[below] {$U$} (1.16,-.07);
\draw[<->,ink!75] (6.16,1.25)--node[pos=.28,right] {$\iota$} (6.16,-1.25);
\node[above=2pt,ink] at (5.8,1.5) {$U(h+\ell x_-,0)$};
\node[below=2pt,ink] at (5.8,-1.5) {$U(h+\ell x_+,0)$};
\node[above left,ink!80] at (11.9,0) {$v=0$};
\end{tikzpicture}
\caption{The two axis sites and the two reflected images under a leg.
Each arrow represents $k$ steps. The upper and lower arcs indicate
the order of iteration.}
\label{fig:axis}
\end{figure}

Define
\[
 J=f_mg_w-f_wg_m,\qquad
 B=Q_{y,-}P_{y,+}+Q_{y,+}P_{y,-},\qquad L=BJ .
\]
At a match the physical trace of the $4k$-return is
\begin{equation}\label{eq:chain-trace}
                         T=2-16wL/\nu^2 .
\end{equation}
To verify this identity write $M_\pm$ for the spatial derivatives
of $(Q,P)$ at the two axis sites. In the input units the half-return
derivative from minus to plus is
$\iota M_+^{-1}\iota M_-$. Its upper right entry is $B/\nu$
and its lower left entry is
$(Q_{x,-}P_{x,+}+P_{x,-}Q_{x,+})/\nu$.
Differentiate $Q_+-Q_-=2sf$, $P_++P_-=2g$ in $m,s$
and use $f=0$ to get $-4s^2J$ in the latter numerator. If this
half-return has matrix $D$, the other has matrix
$\iota D^{-1}\iota$. The trace of their product is
$2+4D_{12}D_{21}$, proving \eqref{eq:chain-trace}. At $s=0$ the
match conditions are $Q_x=0$ and $P=0$. The axis point returns
under $U^2$, and the same matrix formula has $D_{21}=0$.
Thus \eqref{eq:chain-trace} holds at birth as well.
\subsection{A common real domain}

Here is the real-variable part of the continuation test. All decimals
in the proof of the bounds represent rationals. Work on
\[
             |m|\le .02,\qquad 0\le w\le .14,\qquad |t|\le .55 .
\]
For every frame to be used, $f=g=0$ at the origin and
$.64\le L\le .85$ throughout this domain.
For two arguments in this domain the difference of each of $f,g,L$
is a linear combination of $\Delta m,\Delta w,\Delta t$ with
coefficients in the corresponding row below.
\begin{center}
\begin{tabular}{@{}c c c c@{}}
\toprule
 & $\Delta m$ & $\Delta w$ & $\Delta t$\\
\midrule
$f$ & $[1.04,1.07]$ & $[-.012,-.009]$ & $[.009,.016]$\\
$g$ & $[.85,.94]$ & $[.55,.64]$ & $[-.23,-.17]$\\
$L$ & $[-.25,.25]$ & $[-.25,.25]$ & $[-.25,.25]$\\
\bottomrule
\end{tabular}
\end{center}
We justify the uniformity in the leg length below and describe
the finite inequalities in Appendix~\ref{sec:certificates}.

At fixed $w$ use the correction
\[
           (m,t)\longmapsto (m-f,\ t+4(g-.85 f)).
\]
Its first and second coordinate differences are bounded by
$(.07,.012,.016)$ and $(.24,2.61,.29)$ dotted with the vector of
absolute input differences, respectively. Comparison with the origin
shows invariance of the rectangle. At fixed $w$ the Lipschitz
constant is at most $3/5$ in the maximum norm. Thus every $w$ gives
a unique match. If $\Delta w\ge0$, elimination in the first two
secant equations gives
\[
        2\Delta w\le\Delta t\le4\Delta w,\qquad
        |\Delta m|\le .09\Delta w .
\]
Indeed, writing the first two secant rows as
$(a_f,b_f,c_f),(a_g,b_g,c_g)$ gives
$(a_fb_g-b_fa_g)\Delta w=(c_fa_g-a_fc_g)\Delta t$
with both factors positive. Use the $f$ equation for the second
bound. Now
$|\Delta L|\le .25(.09+1+4)\Delta w$. Inserting this in
\eqref{eq:chain-trace} gives
\begin{equation}\label{eq:chain-speed}
 17\Delta w\le-\Delta T\le40\Delta w,\qquad
                  4\Delta a\le-d\Delta T\le20\Delta a
\end{equation}
where in the second pair $d$ is the parameter unit in the frame.
This calculation controls the inverse trace at birth, where the
site itself is naturally a function of $\sqrt w$.

For the next frame, denoted by primes, the placement conditions are
\begin{align}
 h'&=h+\ell c,& u'&=h+\ell y_*,& a_0'&=a_0+dq,\label{eq:join}\\
 c&\in[-.372,-.369],&
 y_*&\in[.363,.367],& q&\in[.371,.38].\nonumber
\end{align}
The equations of the next leg at its center give
$F_{a_0'}^{2k}(h',0)=(u',0)$. Hence
$m=(c+y_*)/2$, $s=(y_*-c)/2$, $t=q$ give a match in the
preceding rectangle. Its trace is exactly $-2$ by the next critical
equations proved below. Strict monotonicity in \eqref{eq:chain-speed}
and continuity of the solution cover every parameter through that
endpoint. Choosing $m-\sqrt w$ for the axis mark hits the next
origin exactly, regardless of the sign of $\ell$.

\subsection{The parent return and its sign}

Use ordinary coefficients with $t=0$ and denote them by two indices.
The critical equations at a frame are
\begin{equation}\label{eq:critical}
 \begin{gathered}
 Q_{00}=P_{00}=Q_{10}=0,\quad
 \omega=P_{10}>0,\quad e=P_{01}<0,\quad -Q_{01}\omega=\nu,\\
                  J_0=2Q_{20}P_{20}-Q_{30}\omega>0 .
 \end{gathered}
\end{equation}
The first two vanishings map the axis origin to the axis in $k$
steps. For the parent return of length $2k$ take the chart
$(x,y)\mapsto\Phi_{a_0}(h+\ell x,-by)$, and write the return as
$(A,B)$. Reversal gives
\[
               (Q,P)(A,B,0)=\iota(Q,P)(x,-y,0).
\]
Comparing the linear coefficients and then the pure horizontal
terms through degree three gives
\begin{equation}\label{eq:minus-jet}
 \diff_0(A,B)=
      \begin{pmatrix}-1&2e/\omega\\0&-1\end{pmatrix},\qquad
 B_{20}=0,\quad \omega A_{20}=-2P_{20},\quad
                         \nu B_{30}=2J_0 .
\end{equation}
For example the horizontal cubic equation is
$Q_{01} B_{30}-2Q_{20}A_{20}-Q_{30}=Q_{30}$.
Composing with the return again gives a positive horizontal shear
$-4e/\omega$ and vertical cubic coefficient $-2B_{30}<0$.
The pure horizontal quadratic terms of both components and the
vertical mixed quadratic term vanish. These are precisely the
restoring signs and vanishings in Section~\ref{sec:unsigned}. The
calculation proves the trace used in \eqref{eq:join} and supplies
the dynamical sign at the same physical parent point.
\subsection{Normalized coordinates for indefinitely many doublings}

We now establish the following assertion, including the numerical
part of A4.

\begin{proposition}\label{prop:run}
There are frames satisfying \eqref{eq:frame}, \eqref{eq:critical},
the real-domain test and the consecutive relations \eqref{eq:join}
for $k=2,4,8,\ldots$. At $k=2$ the axis origin is the period-four
site at $s_*^2$. Their parameter centers increase to a limit
$a_\infty$ with
\[
       |a_\infty-4.13616680390427|<2\cdot10^{-13}.
\]
Ratios of a parameter increment to the following increment converge
to a number in $(8.72108,8.72111)$.
\end{proposition}

We specify the finite tests and how they imply the infinite assertion.
For polynomials in $x,y,t$ let $|\cdot|_1$ be the sum of absolute
coefficients, summed over components for a pair. It is submultiplicative.
For substitution into a triple with each norm at most $r$ a monomial
of total degree $j$ costs at most $r^j$. Denote by $\pi$ the five
coefficient functionals
\[
       \pi(Q,P)=(Q_{10},P_{00},Q_{20},P_{10},[t]P).
\]
Use $Q_{00}=0$ and the normalization
\begin{equation}\label{eq:slots}
 \begin{aligned}
     \pi(Q,P)&=(0,0,\alpha,\beta,\delta),\\
  2^{80}\alpha&=636215935243045584511179,\\
  2^{80}\beta&=1082760975354990846459773,\\
  2^{80}\delta&=-249718257171962914146080 .
 \end{aligned}
\end{equation}

For $k=2,4,8,16,32$ first solve for $(h,a_0)$ so that the
horizontal derivative of the first component of $F_{a_0}^k$ at
$(h,0)$ and its vertical output vanish. A fixed invertible
preconditioner at each of five rational centers gives a correction
with norm of its derivative at most $1/4$ on the box of radius
$2^{-225}$, in maximum norm. At the center its displacement is
at most half that radius. Hence there is a true zero. The values
of the unscaled second horizontal coefficient, vertical derivative
in the horizontal direction, and vertical parameter derivative
determine $\ell,b,d$ in succession by \eqref{eq:slots}.
Choose $u$ to absorb the horizontal constant. The tests include the
signs of the units, the real-domain test, the remaining critical
inequalities and the four successive joins.

To identify the first frame, put $z=\psi_{a_0}(h)$ at $k=2$.
The enclosures give $h>0$ and $u<0$. The equations give
\[
    u=a_0-z^2-h,\qquad \psi_{a_0}(u)=z,\qquad 2hz=1 .
\]
Since $\psi_{a_0}(h)=\psi_{a_0}(u)$, we obtain $u=-h$,
$a_0=z^2$ and $h^2=z(z-2)$. Hence $z>2$ and
$16z^3(z-2)=4$, identifying $z=s_*$ and the specified period-four
site. The polynomial at $k=32$ enters the neighborhood used next.
Appendix~\ref{sec:certificates} gives the arithmetic behind these tests.

\paragraph{The new equation.}
Use trial polynomial pairs $A_0,\ldots,A_{21}$ of degree at most
eleven with the prescribed normalizations. At step $i\le20$ put
$P_*=A_i$ and $B_*=A_{i+1}+(r,0)$, where $r$ is a prescribed
constant. The input pair in the current frame is $P_*+E$, where
$\pi E=0$ and the horizontal constant of $E$ is zero. Fix five
nominal numbers $(c,q,\lambda,\mu,\tau)$ for the step. The unknowns
are a polynomial pair $\Delta$, with $\pi\Delta=0$, and a five-vector
$s=(s_0,\ldots,s_4)$. Write $X=(\Delta,s)$. Define
\begin{align*}
 Z_s&=\big(c+\lambda(s_0+(1+s_2)x),\
       \mu(1+s_3)y,\ q+\tau(s_1+(1+s_4)t)\big),\\
 Y_X&=\big(\tfrac58\lambda(1+s_2)(B_{*,1}+\Delta_1),\
      -\tfrac{32}{13}\mu(1+s_3)(B_{*,2}+\Delta_2),\ (Z_s)_3\big),\\
 \mathcal R(E,X)&=(P_*+E)(Y_X)-\iota(P_*+E)(Z_s).
\end{align*}
The negative sign in the second entry of $Y_X$ implements the
reverser. At a zero of $\mathcal R$, apply the inverse of the
physical $k$-leg, given by $\iota F_a^k\iota$, to the equality
in physical units. This gives exactly the $2k$-leg in the next
coordinates. More explicitly, the next input center and units are
\[
 \begin{aligned}
 h'&=h+\ell(c+\lambda s_0),& a_0'&=a_0+d(q+\tau s_1),\\
 \ell'&=\ell\lambda(1+s_2),& b'&=b\mu(1+s_3),&
 d'&=d\tau(1+s_4).
 \end{aligned}
\]
The new horizontal output center is
$u'=h+\tfrac58\ell'[1](B_{*,1}+\Delta_1)$, where $[1]$ extracts the
constant coefficient. Thus the doubled normalized pair is
$B_*+\Delta$ with its horizontal constant removed. These are identities
of polynomials. No truncation enters the identification.

\paragraph{A projected correction.}
Let $C$ send a five-vector to a polynomial pair with $\pi C=\id$,
let $T_0$ be a real five by five matrix and $K$ a two by two
polynomial matrix. The specific dyadic choices are listed in the
companion code. Use
\[
 \mathcal P v=(v-C\pi v,-T_0\pi v),\qquad
       \mathcal F_E(X)=X-\mathcal P\big(K\mathcal R(E,X)\big).
\]
This preserves the restriction $\pi\Delta=0$. We describe precisely
the norms for which the iteration is contracting. The vector $v$
of coefficients through degree eleven in a pair has length
$2\binom{14}{3}=728$. Let $D$ be the dyadic matrix described in
Appendix~\ref{sec:certificates}, and put
\begin{equation}\label{eq:chain-norm}
 \mathcal N(E)=\max\left(
   |v|_1,\ \frac{|Dv|_1}{.78},\ \frac{|D^2v|_1}{.78^2},\
                              35|E_{>11}|_1\right).
\end{equation}
For an output state denote the horizontal constant of $\Delta$ by
$\xi$, and write $\Delta^\circ=\Delta-(\xi,0)$. Use
\[
 \mathcal O(X)=\max\left(
     \mathcal N(\Delta^\circ),\ |\xi|/3,\
      |s_0|/2,\ |s_1|/18,\ |s_2|/2,\ |s_3|/3,\ |s_4|/8\right).
\]
In particular $|\Delta|_1\le4.03\,\mathcal O(X)$.
\subsection{Control of the polynomial iteration}

Here and in Appendix~\ref{sec:certificates} a norm on a displacement
triple is the maximum of the three coefficient norms. A subscript
zero on a substitution triple means $X=0$.
Set $W=\mathcal R(0,0)$, and define
\[
 \begin{aligned}
 S_s&=(s_0+s_2x,s_3y,s_1+s_4t),\\
 F s&=\diff B_*\cdot S_s-(s_2 B_{*,1},s_3 B_{*,2}),\\
 J_*\Delta&=\diff P_*(Y_0)\cdot
                 (\tfrac58\lambda\Delta_1,-\tfrac{32}{13}\mu\Delta_2,0).
 \end{aligned}
\]
The exact linearization with input error zero is
\begin{equation}\label{eq:linear-chain}
      \diff_X\mathcal R(0,0)X=J_*(\Delta-Fs)+\diff W\cdot S_s .
\end{equation}
Indeed $\diff Z_0\cdot S_s$ is the change of $Z_s$, and the
corresponding change of $Y_X$ differs from $\diff Y_0\cdot S_s$
by precisely the rescaled $\Delta-Fs$ in the first two components.
The defect $W$ has degree at most $121$ and
$|W|_1\le2\cdot10^{-12}$, so the derivative term is small as well.

The estimates in the following display hold with input and output
radii at most $10^{-7}$, and with the normalizations just specified.
Let $j_i,f_i,b_i'$ be the three error bounds in the table below,
repeating the last entry in a row when necessary.
\begin{equation}\label{eq:chain-est}
\begin{aligned}
 \mathcal O(\mathcal F_E(X)-\mathcal F_E(X'))
      &\le\kappa_i\,\mathcal O(X-X'),&
              \kappa_i&=f_i+1925j_i+.019,\\
 \mathcal O(\mathcal F_E(0))&\le\gamma_i\mathcal N(E)+1.82\cdot10^{-9},&
              \gamma_i&=.88+2450b_i',\\
 \mathcal O(\mathcal F_E(X)-\mathcal F_{E'}(X))
      &\le(\gamma_i+.001)\mathcal N(E-E').
\end{aligned}
\end{equation}
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Step $i$&0&1&2&3&4&5 and later\\
\midrule
$10^6j_i$ &45&20&10&5&3&3\\
$10^3f_i$ &30&15&7&3&2&2\\
$10^6b_i'$&300&140&65&30&15&7\\
\bottomrule
\end{tabular}
\end{center}

We detail the bounds in \eqref{eq:chain-est}. In the first line
the linear term $X-\mathcal P(\Delta-Fs)$ equals
$(Fs-C\pi Fs,s-T_0\pi Fs)$ since $\pi\Delta=0$.
The five columns give the bound $f_i$ for this operator.
The contribution from $1-KJ_*$ has bound $35\cdot55 j_i$ since
$|\Delta-Fs|_1\le55\,\mathcal O(X)$ and
$\mathcal O(\mathcal P v)\le35|v|_1$. For the remainder one uses
$|Kv|_1\le26|v|_1$. The derivative term of the defect and the
nonlinear difference, after the two operators, cost at most
\[
 35\cdot26\big(121\cdot 2\cdot10^{-12}\cdot26+200\cdot10^{-7}\big)
                       < .019 .
\]
The nonlinear estimate is obtained by varying the actual arguments
of substitution inside the smaller polydisk as detailed in the
appendix. In particular it is independent of the degree of the
physical leg.

For the last two lines, use the input action at step $20$,
\[
          \mathcal L E=K\big(\iota E(Z_0)-E(Y_0)\big).
\]
The bound $\mathcal O(\mathcal P\mathcal L E)\le .88\mathcal N(E)$
uses the powers of $D$ in \eqref{eq:chain-norm}. At a different
step each of the two triples changes from the reference by at most
$b_i'$. The coefficient norm of the change in the action is bounded
by $70 b_i'\mathcal N(E)$ before applying $\mathcal P$. The change
from $X=0$ to a radius $10^{-7}$ adds at most
$35\cdot70\cdot3.1\cdot10^{-7}<.001$ to the operator norm.
The inhomogeneous term costs $35\cdot26\cdot2\cdot10^{-12}$.

In units of $10^{-9}$ take input radii
\[
                  .7,\ 3.5,\ 6.7,\ 9.3,\ 11.3,\ 13,\ 80,\ 80,\ldots .
\]
Through step $19$ take the next input radius as output radius.
For step $20$ take $78\cdot10^{-9}$. With $e_i,r_i$ the actual input
and output radii, rational substitution gives
\[
 \kappa_i\le .14,\qquad
        \kappa_i r_i+\gamma_i e_i+1.82\cdot10^{-9}\le r_i .
\]
The cost $\mathcal N(A_{21}-A_{20})$ of returning to trial $20$ is
at most $2\cdot10^{-9}$. Thus step $20$ can be repeated for every
later doubling.

\paragraph{Why the limit is a physical polynomial.}
The polynomial space with the coefficient norm is incomplete.
We supply a recovery argument. Iterate $\mathcal F_E$ starting at
zero. Successive differences have output norm bounded by
$r_i(.14)^j$ at iteration $j$. In particular the five scalars have
a limit. The two additional estimates
\begin{equation}\label{eq:recover}
      |v|_1\le2|Kv|_1,\qquad |v|_1\le905\mathcal O(\mathcal P v)
\end{equation}
force the residual $\mathcal R(E,X_j)$ to tend to zero in coefficient
norm. To reconstruct $\Delta_j$, let $z_s$ denote the physical
starting pair obtained from $Z_s$ in the current input units,
and put $D_*=\operatorname{diag}(\tfrac58\ell,\tfrac{32}{13}b)$.
In physical units, with $U$ evaluated at the variable parameter
$a_0+d(Z_s)_3$, the pair corresponding to $Y_X$ after reflection is
\[
       U\big(U(z_s)+D_*\iota\mathcal R(E,X)\big).
\]
This is the reversal identity with the residual retained. Its two
components give $B_*+\Delta$ by subtracting the center $(h,0)$
and dividing by the new output units. These units stay nonzero by
the scalar bounds. For this fixed leg the expression is continuous
in the five scalars and in the residual in the coefficient norm,
since it uses finitely many polynomial operations. At the limiting
scalars and zero residual it is a polynomial. Hence $\Delta_j$
converges to that polynomial correction. All bounds and the slot
conditions are closed and the residual vanishes exactly at the limit.
This proves existence of the next \emph{physical} frame.

For clarity, the nominal intervals certified at every step are
\[
 \begin{array}{lll}
 c\in[-.3711,-.3708], & q\in[.376,.3765], & r\in[-2.349,-2.347],\\
 \lambda\in[-.249,-.2488], & \mu\in[.061,.062], & \tau\in[.114,.115].
 \end{array}
\]
For $\mathcal O(X)\le10^{-7}$ the quantities
$c+\lambda s_0$, $\tfrac58\lambda(1+s_2)(r+\xi)$ and
$q+\tau s_1$ therefore belong to the three intervals of
\eqref{eq:join} in that order. Both positive units stay positive.
The horizontal orientation reverses at each doubling. Removing
the horizontal constant preserves \eqref{eq:slots} since
$\pi\Delta=0$. The coefficient bounds of
Appendix~\ref{sec:certificates} then give \eqref{eq:critical}
and the same real-domain test at every step.
Ordinary recursion with $k=32\cdot2^j$ and step index $\min(j,20)$
now continues the physical branch without a last index.
\subsection{The endpoint and the limiting ratio}

Write $a_j,d_j$ for the parameter center and unit of the frames
starting at $k=32\cdot2^j$. Thus $a_0$ here is the period-$64$
flip. The scalar bounds give
\begin{equation}\label{eq:parameter-steps}
 .3759 d_j\le a_{j+1}-a_j\le .3766d_j,\qquad
 .1139 d_j\le d_{j+1}\le .1151 d_j .
\end{equation}
It follows that $a_j+.424d_j$ increases and $a_j+.426d_j$
decreases to the same limit $a_\infty$. A finite sharpening uses
the first eight step bounds on
$(a_{j+1}-a_j)/d_j$ and $d_{j+1}/d_j$. Starting with $[.424,.426]$
at $j=8$, enclose $(a_\infty-a_j)/d_j$ backwards by applying
\[
  v\longmapsto
      [q_j-2.07r_j,q_j+2.07r_j]
        +[\tau_j-.92r_j,\tau_j+.92r_j]v .
\]
These are interval operations with positive factors. The resulting
enclosures, rounded outwards, are
\begin{center}
\begin{tabular}{@{}r r r@{}}
\toprule
$j$& Lower endpoint & Upper endpoint\\
\midrule
$7$& .4248512106314& .4250809341205\\
$6$& .4249454850716& .4249722197531\\
$5$& .4249635219336& .4249669812553\\
$4$& .4249500677509& .4249505283836\\
$3$& .4249825831144& .4249826915543\\
$2$& .4249123849440& .4249124431506\\
$1$& .4250649098793& .4250649495323\\
$0$& .4247336620142& .4247336837850\\
\bottomrule
\end{tabular}
\end{center}
The initial enclosure is
\[
 \begin{aligned}
  4.136164085608768865&\le a_0\le4.136164085608768866,\\
  .000006399999999999&\le d_0\le .000006400000000001.
 \end{aligned}
\]
Combining it with the last row proves the asserted location.

It remains to prove convergence of the ratios. At step $20$ the
output and input Lipschitz bounds in \eqref{eq:chain-est} are
at most $.027$ and $.9$, respectively. If $X_j=(\Delta_j,s_j)$
is the output at tail index $j\ge20$, the next input error is
$E_{j+1}=A_{21}-A_{20}+\Delta_j^\circ$. In particular,
$\mathcal N(E_{j+1}-E_{k+1})\le\mathcal O(X_j-X_k)$ for any
$j,k\ge20$. Suppose all pairwise output differences
for indices $j,k\ge m$, where $m\ge20$, are
at most $r$. For indices $j,k\ge m+1$ they are then at most
$(.027+.9)r\le .93r$ by applying these two inequalities to the fixed
point equations. Initially $2\cdot10^{-7}$ suffices. Thus the five
scalars at step $j$ converge to a vector $s^*$. Since both factors
in \eqref{eq:parameter-steps} stay positive,
\[
 \frac{a_{j+1}-a_j}{a_{j+2}-a_{j+1}}\longrightarrow
       \frac{1}{\tau_{20}(1+s^*_4)},\qquad
     \tau_{20}=\frac{138620839973705286001361}{2^{80}} .
\]
Use $|s^*_4|\le8\cdot78\cdot10^{-9}$ to obtain the strict interval
$(8.72108,8.72111)$. The finite prefix has no effect on this limit.
This completes the proof of Proposition~\ref{prop:run}.
\hfill$\square$

\subsection{Putting the entropy conclusion on the branch}

Attach the first three sweeps to those of Proposition~\ref{prop:run}.
Use $b_j$ for the full sequence of their left endpoints, so the
$a_j$ in the preceding calculation are $b_{7+j}$. On each closed
sweep the negative trace and $-2\cos(2\pi t)$ are increasing
homeomorphisms onto $[-2,2]$. Their composition with the first
map inverted gives the required $\alpha_j$. The site on the whole
open interval $J=(-1,a_\infty)$ is continuous since the two sites at
each junction agree and the junctions accumulate only at the excluded
right endpoint. Select the first sweep whose right endpoint is at
least the parameter. Its marked orbit has the parent period at
each finite birth.

In the interior of a sweep use the punctured conclusion of A3.
Its period is a power of two. At the finite joins $3,4$ use A1.
At all later joins use \eqref{eq:minus-jet} and the restoring
return theorem of Section~\ref{sec:unsigned} for the parent.
Use the zero-parameter construction of A1 also. The good set can
be taken to be the actual success set for the punctured tests on
the chosen orbit. Use the countable tests of
Section~\ref{sub:projection}. Near a join, use the child period
as a common return time on both sides. It traverses the parent
twice on the left and at the join. Repeating a word leaves every
sampled set unchanged, since iteration by the given power visits
the same labels modulo the parent period. The strict-margin
argument for closed words therefore gives relative openness
for each test here as well.
For any fixed test on a compact subset of the good set the same
argument and a finite cover allow uniform positive lower bounds
and tolerance.

The inverse trace on each whole sweep is Lipschitz by
\eqref{eq:chain-speed} or the three elementary formulas.
The fixed-period trace loss in A3 therefore gives finite
$\bH^\omega$ loss on each open sweep. The same holds in turn
coordinates by the turn conclusion of A3. Finite unions preserve
finiteness. Taking all sweeps gives $\sigma$-finite loss and
a conull dense $G_\delta$ in $J$. Intersecting the good turn sets
over all sweeps gives the corresponding common turn statement.
The image of this intersection on any one sweep is conull with
$\sigma$-finite loss, since each $\alpha_j$ is Lipschitz.

In particular at every parameter of this good set, the original
map has positive metric entropy for normalized area on compacta in
arbitrarily small neighborhoods of the indicated orbit. Fixing just
one such test, the difference $H_{a'}-H_a=(0,a'-a)$ shows that
existence somewhere in the plane persists on a relative open
interval. The union of those intervals is open, dense and conull
in $J$.
\subsection{Exclusions on the same cascade}
\label{subsec:exclusions}

We give a local argument for the exceptional thirds and quarters.
Use the chart $(x,y)\mapsto\Phi_a(h_0+\ell x,by)$ at an axis
site with horizontal coordinate $h_0$, using the same units at
the exchanged sites. Take $\ell=b=1$ for the first three periods
and the units of \eqref{eq:frame} thereafter. Let $A$ denote
the return map in these
coordinates, $A(0)=0$, $\iota A\iota=A^{-1}$, and denote its
homogeneous quadratic and cubic terms by $A_2,A_3$. Its linear part
has equal diagonal entries by reversal. Put $s=(\diff A(0))_{21}$
and use $X=sx,\ Y=y$ in the following calculations.

\paragraph{Thirds.}
At trace $-1$ the derivative has rows $(-1/2,u)$ and $(s,-1/2)$,
with $us=-3/4$. Put $p=A_2(1,0)$, $q=A_2(-1/2,s)$ and
\[
                         V=-2sp_1-p_2+sq_1-q_2/2 .
\]
For $A^3$ the linear part is the identity. Its quadratic displacement
in $(X,Y)$ units, multiplied by $s^2$, is
\[
                        V(3XY/2,\ X^2-3Y^2/4).
\]
Indeed the displacement anticommutes with $\iota$ and commutes with
$\diff A(0)$, so its first entry is a multiple of $XY$ and its second
is a linear combination of $X^2,Y^2$ with the displayed ratios.
To compute the remaining factor let $M=\diff A(0)$ and $e_1=(1,0)$.
Then $M^2e_1=\iota M e_1$ and the quadratic part of
$A\iota A=\iota$ gives $A_2(M^2 e_1)=-M\iota p$.
Thus the horizontal input gives $M^2p+Mq-M\iota p$ for the quadratic
term of $A^3$ in the original units. Its vertical entry is $V$.
The function $s^2V(X^2Y-Y^3/4)$ therefore has leading increment
$V^2(X^2+3Y^2/4)^2$ under $A^3$.

\paragraph{Quarters.}
At trace zero the rows are $(0,u),(s,0)$, with $us=-1$. Put
$A_2(1,0)=(a_2,b_2)$, $A_3(1,0)=(a_3,b_3)$ and
\[
                         C=sa_3-2a_2 b_2,\qquad c=-4C .
\]
The linear part of $A^2$ is $-\id$, so $A^4$ is tangent to the
identity with zero quadratic term. As before, parity under the
reverser and commutation with the derivative imply that its cubic
displacement in $(X,Y)$ units, multiplied by $s^3$, is
\[
             (-dX^2Y-cY^3,\ cX^3+dXY^2)
\]
for some $d$. To check the horizontal coefficient, compare
$A\iota A=\iota$ to second order on the horizontal. It gives
$a_2+s(A_2(0,1))_2=0$. Thus the vertical quadratic term of
$A^2$ vanishes on this line. At degree three add the vertical
coefficients of $A^2$ and $A\iota A$ on the same input.
The latter is zero. The terms with $A_3(0,\pm s)$ cancel,
leaving $2sa_3+4sb_2(A_2(0,1))_2=2C$. On composing $A^2$
with itself the vertical cubic therefore becomes $c=-4C$,
since the quadratic term on the horizontal is itself horizontal.

For periods at least two let $R,S$ be the half-returns to and from
the opposite axis site. Their derivatives have rows
$(\alpha,p),(q,\beta)$ and $(\beta,p),(q,\alpha)$ respectively.
The trace and determinant equations give $\alpha\beta=1/2$,
$s=2\alpha q$. Thus $\diff S$ carries the horizontal vector to
$\beta(1,s)$. The opposite return $A'=R\circ S$ satisfies
$A^4 S=S(A')^4$. If $c'$ is the vertical cubic coefficient
of $(A')^4$ on the horizontal, the cubic terms on that input
have vertical entries $\beta^3(c+d)$ and $\alpha c'$,
respectively. Here the cubic term of $A^4$ is evaluated in the
original units at $\beta(1,s)$. It follows that
$c'=2\beta^4(c+d)$. In particular, opposite signs of the two
measured coefficients $C,C'$ imply
$c(c+d)<0$. The function $s^3 cXY(X^2-Y^2)$ has leading increment
under $A^4$ equal to
\[
         (X^2+Y^2)\big(c^2(X^2-Y^2)^2-2c(c+d)X^2Y^2\big).
\]
It is positive away from the origin under this sign condition.

\paragraph{Checking the signs.}
For the first three periods the third-turn tests use $a=5/4$,
$a=15/4$, and $2.022658\le\sqrt a\le2.022659$, respectively.
For the second and fourth periods the quarter-turn tests use
$a=7/2$ and $2.015272\le\sqrt a\le2.015273$. The last brackets
in each list follow by monotonicity of $16s^3(s-2)$. Substitution
in the reversible polynomial step gives $V\ne0$ in all three
third-turn tests and $CC'<0$ in the two quarter-turn tests.
For every longer sweep use the same leg enclosures as for
Proposition~\ref{prop:run}. The interval evaluation in
Appendix~\ref{sec:certificates} gives $V<-.3$ at trace $-1$
and $CC'<0$ at trace zero. The tests concern the very same
matches used to construct the branch.

The leading increments are strictly positive on the unit circle,
so the actual functions increase strictly in a punctured neighborhood.
Any compact invariant by equality under the corresponding iterate
in that neighborhood is contained in the origin. Indeed a maximum
forces the maximizing point to be the origin, and a minimum forces
its preimage to be the origin. Thus the function is constant on
the compact, precluding any point of strict increase. For a fixed
positive sampling time $k$, first shrink the tube so the first $k$
images stay in small disjoint neighborhoods of the sites with the
prescribed cyclic transitions. A compact invariant by either signed
$k$-th power is also invariant by the positive power. Taking the
union of the first $k$ images, starting at time zero, gives an
invariant compact for the original map. Its part at the marked site
is invariant by the return and therefore reduces to at most that
site. Transport around the orbit proves the assertion at every site.
This proves the exclusions stated after A4.

\guide{The physical leg is in \file{HenonProof/ContinuationChain}.
The limit enclosure and convergence of ratios are in
\file{HenonProof/Location}. The theorem
\lean{Henon.Paper.cascade_joint} gives existence, metric estimates,
multiplicity and exclusions on the same choice of branch. The
shorter comparison is \lean{Henon.Paper.cascade}.}

\section{Single-center windows at the elliptic supremum}
\label{sec:windows}

We prove the geometric assertions in A5 first with $\TopA=\sup\bE$.
The proof only needs real periodic orbits and the finite systems
\eqref{eq:word}. A useful feature of this approach is that the
exponential base in the estimate of distance to $\TopA$ is exactly
the base needed for the width estimate. No limiting homoclinic
regularity is required for the $8/3$ result.

\subsection{A forbidden coordinate}

Summing \eqref{eq:word} over a period gives
$\sum_i(x_i+1)^2=n(a+1)$. At $a=-1$ the only orbit has trace $2$
in period one. For $a\ge-1$ all periodic positions have modulus at
most $R(a)=1+\sqrt{1+a}$ by the equation at a position of largest
modulus. At $a\ge16$ one has $a-2R(a)\ge4$. Every binary word of
signs is realized by a unique periodic sequence. Indeed the signed
square-root map
\[
        x_i\longmapsto \sigma_i\sqrt{a-x_{i-1}-x_{i+1}},
        \qquad \sigma_i\in\{1,-1\},
\]
acting simultaneously on $[-R(a),R(a)]^n$, preserves the box and
contracts in the maximum norm by a factor at most $1/2$. All these
orbits are hyperbolic. Each derivative step
$(u,v)\mapsto(v,-u-2x_i v)$ maps the cone $|u|\le|v|$ strictly
inside itself away from zero, expanding the vertical component.
Its return has an expanding eigenline in the cone by the interval
fixed point theorem on slopes, and determinant one. Thus $\bE$ is
bounded. It contains $0$ and is open by the implicit function theorem
at a periodic point with trace different from $2$, since distinct
points of a finite orbit remain distinct locally.

\begin{lemma}[Forbidden cut]\label{lem:cut}
Let $-1<b\le16$, $|c|\le1$. Suppose that at every parameter
in $[b,16]$ every real periodic orbit avoids the line $X=c$.
Then every binary word for the two sides of this line is realized
at every such parameter. Every real periodic orbit there is
hyperbolic, and $\TopA\le b$.
\end{lemma}

\begin{proof}
Fix a length $n$, allowing repetitions. At fixed $a$ the coordinate
algebra of the cyclic equations has dimension at most $2^n$. A square
of any variable can be replaced by an affine expression, so the
square-free monomials span. If every word occurs, evaluation at the
$2^n$ chosen solutions already gives $2^n$ independent functionals
by polynomial interpolation. There is no further solution and no
nonzero cyclic Jacobi field
\[
                 2x_i v_i+v_{i-1}+v_{i+1}=0 .
\]
In fact such a field would give one more independent functional by
differentiating at the corresponding solution in direction $v$.
For independence multiply a coordinate difference with nonzero
derivative by an interpolating polynomial equal to one there and
zero at all the other solutions. The product has zero values and
nonzero directional derivative. In particular trace $2$ is impossible,
since a fixed tangent vector would supply just such a field.

Full occupancy is open in $[b,16]$. The equation $H_a^n(z)-z=0$
has invertible site derivative at every one of the solutions just
described. Full occupancy is also closed by the escape bound and
the absence of a point on the cut. At $16$ it holds by the preceding
contraction. This argument works for each $n$, so a return of trace
$-2$ is excluded too, by doubling its length. Existence of a return
of length $n$ with $|T|<2$ is now both open and closed by continuation
and compactness. At $16$ there is none.
\end{proof}

Here is a simple way to construct a cut, also useful for the more
precise enclosure in Appendix~\ref{sec:certificates}. Suppose a real
sequence $(V_i)_{i\ge1}$ satisfies
\begin{equation}\label{eq:barrier}
 \begin{aligned}
 V_1&=(c^2-b)/2\le-2,& b-c+V_2&<V_1^2,\\
 V_i&\ge2,& b+V_{i-1}+V_{i+1}&\le V_i^2\qquad(i\ge2).
 \end{aligned}
\end{equation}
At $a=b+2s$, $s\ge0$, decrease $V_1$ by $s$ and increase every
other entry by $s$. The same inequalities hold at $a$. Read any
word starting at $u_0=c$ in the direction with
$u_1\ge(a-c^2)/2$. For the shifted sequence put $D_i=-u_i-V_i$.
Then $D_1\le0$, $D_2>0$, and whenever $D_i>0$ at $i\ge2$,
$D_{i-1}+D_{i+1}\ge4D_i$. Thus $-u_i$ is unbounded. This excludes
any periodic word through the cut. At $b=29/5$, $c=0$ one can take
\[
                 V_1=-29/10,\quad V_2=13/5,\quad V_i=19/5\quad(i\ge3).
\]
Consequently $\TopA\le29/5<6$.
\subsection{Solving for the exterior positions}

Fix $n\ge8$, $28/5\le a\le6$ and $0\le y\le1/2$. Prescribe
$x_0=x_n=y$. Solve \eqref{eq:word} at $1\le i<n$, with
\[
  x_1,x_{n-1}\in[2,R(a)],\qquad
                   x_2,\ldots,x_{n-2}\in[-R(a),-2].
\]
The square-root map preserves this box. For instance, next to a
positive exterior entry the other neighbor of a negative entry
is at most $-2$ and $a-R(a)+2\ge4$. At the first entry
$a-y-x_2\ge a-1/2+2$. All radicands are at most $R(a)^2$.
Contraction gives a unique solution, symmetric under $i\mapsto n-i$.
In particular $x_1=x_{n-1}\ge5/2$. The remaining equation is
\[
              G_n(a,y)=y^2+2x_1-a=0.
\]
At a zero the site $(y,x_1)$ has least period $n$ since the position
$y$ occurs only once in a period. Reflection of the word implies
invariance of its orbit under coordinate swap.

We use repeatedly the following maximum estimate. For a
tridiagonal problem with at least two interior sites,
diagonal of modulus at least four and
off-diagonal entries of modulus one, let $m_0$ bound the two boundary
values in modulus and $m_1$ the right side. Then the largest interior
modulus is at most $m_0/3+m_1/2$. At the maximizing site either both
neighbors are interior or exactly one is an endpoint. The bounds are
respectively $m_1/2$ and $(m_0+m_1)/3$.

For two solutions the diagonal in the difference equation is
$x_i+\widetilde x_i$. Thus
\begin{equation}\label{eq:exterior-diff}
      \max_{1\le i<n}|\Delta x_i|
                    \le |\Delta y|/3+|\Delta a|/2 .
\end{equation}
For fixed $y$ and $b\ge a$ apply this first at site $2$, then use the
equation at site $1$ with denominator at least five. The change in
$x_1$ is between zero and $3(b-a)/10$, so
\begin{equation}\label{eq:g-param}
      \tfrac25(b-a)\le G_n(a,y)-G_n(b,y)\le b-a .
\end{equation}
Let $v$ solve the linearized exterior equations with $v_0=v_n=1$.
The interior matrix is invertible by the maximum estimate,
$|v_i|\le1/3$ there, and $-v_1=(1+v_2)/(2x_1)\in[1/12,1/3]$.
At fixed $a$, the error after subtracting $v_i\Delta y$ from
$\Delta x_i$ solves the zero-boundary problem with right side
$-(\Delta x_i)^2$. Thus it is at most $(\Delta y)^2/18$ in modulus.
Writing $S_n(a,y)=2(y+v_1)$ gives
\begin{equation}\label{eq:g-quad}
 \tfrac89(z-y)^2\le G_n(a,z)-G_n(a,y)-S_n(a,y)(z-y)
                          \le\tfrac{10}9(z-y)^2 .
\end{equation}
In particular $S_n=\partial_yG_n$. The same maximum estimate on
the difference of two responses gives
\begin{equation}\label{eq:response-diff}
      \max_{1\le i<n}|\Delta v_i|
              \le \tfrac13\max_{1\le i<n}|\Delta x_i| .
\end{equation}

\subsection{First contact and the upper root}

The lower edge satisfies $G_n(28/5,y)>0$. Indeed if it were
nonpositive, $x_1\le(28/5-y^2)/2$. The equations at $3$ and $2$ give
$x_3\le-3$ and then $x_2<-12/5$. Thus $x_1^2>8-y$. But
\[
 (14/5-y^2/2)^2\le 196/25-(51/20)y^2<8-y ,
\]
by $y^4\le y^2$ and completing the square. At the other edge
$G_n(6,0)<0$, since $x_2^2\le6-5/2+4<9$ and so $x_1^2<9$.
The first parameter at which $G_n$ has a zero in this rectangle
is therefore some $A_n\in(28/5,6)$. Write $h_n$ for the center
coordinate there. At $A_n$ the function is nonnegative on the whole
strip. Testing \eqref{eq:g-quad} at $z=-v_1$ forces $h_n=-v_1$,
and gives
\[
 h_n\in[1/12,1/3],\qquad S_n(A_n,h_n)=0,\qquad
                   G_n(A_n,y)\ge\tfrac89(y-h_n)^2 .
\]
In particular this first contact is unique.

On $A_n\le a\le\min(6,A_n+1/24^2)$ the upper root $y(a)\ge h_n$
exists and is unique, by the signs at $h_n,1/2$ and
\eqref{eq:g-quad}. Its slope $S=S_n(a,y(a))$ is positive after
first contact. The root is continuous by compactness and strictly
increasing by \eqref{eq:g-param}. We will use the bounds
\begin{equation}\label{eq:fold-size}
     a-A_n\le S^2,\qquad
     S\le3\delta\quad\text{if }a-A_n\le\delta^2,\quad0<\delta\le1/24 .
\end{equation}
For the first, use $G_n(a,h_n)\le-2(a-A_n)/5$ and
$G_n(a,h_n)\ge -S(y-h_n)+(8/9)(y-h_n)^2\ge-9S^2/32$.
For the second, evaluate at $y-\delta$, using
$G_n(a,y-\delta)\ge-(a-A_n)$.
\subsection{From the scalar equation to the physical trace}

At an exterior solution use
\[
 q_0=0,\qquad q_1=1,\qquad q_{i+1}=-2x_iq_i-q_{i-1},
                  \qquad D_n=q_n .
\]
At a zero of $G_n$, the derivative of the physical return maps
$(1,v_1)$ to $(1,v_1-S)$ by symmetry of the unit response.
Its image of $(0,1)$ has first coordinate $D_n$. Taking the
determinant in this basis gives the identity for the actual trace
\begin{equation}\label{eq:drop}
                        2-T=D_n S .
\end{equation}
Define
\[
 \Lambda(a)=R(a)+\sqrt{R(a)^2-1},\qquad
 \rho(a)=\Lambda(a)^{-1},\qquad \Lambda(a)+\rho(a)=2R(a).
\]
For every exterior solution, even off the zero set, one has
\begin{equation}\label{eq:column}
        4^{n-1}\le D_n\le18\Lambda(B)^n\qquad (a\le B\le6).
\end{equation}
For the lower bound note that $x_i\le-3$ for $3\le i\le n-3$.
Each negative site has one neighbor at most $-3$ and the other at
most $R(a)\le a-2$, so $x_i\le-17/8$ on the whole negative block.
Starting with $q_2=-2x_1$, induction gives $-q_i\ge4^{i-1}$
through $i=n-1$, with successive growth by at least four. The last
positive position reverses the sign. For the upper bound set $e_i=-q_i$.
On the negative block the difference $e_i-\rho(B)e_{i-1}$ grows by
a factor at most $\Lambda(B)$ at each step, since $-x_i\le R(B)$.
At $i=2$ this difference is at most $\Lambda(B)^2$ and afterwards it
bounds $e_i/2$ from above. The final step costs a factor at most nine.

With $\delta=\rho(B)^n/24$, equations \eqref{eq:fold-size}--\eqref{eq:column}
give $0<2-T\le18\cdot3/24<4$ as long as
$A_n<a\le\min(B,A_n+\delta^2)$. First take $B=6$. Thus
$28/5<A_n<\TopA$, and the branch exists throughout
$[A_n,A_n+1/24^2]$ because $\TopA\le29/5$.
Then take $B=\TopA$. Since $\bE$ is open, the right endpoint of the
short elliptic interval is strictly below $\TopA$.

At $a=A_n+1/24^2$ the trace is strictly below $-2$.
Indeed $T\ge-2$ there would give $1/24\le S\le4/4^{n-1}$
by \eqref{eq:fold-size} and \eqref{eq:drop}, which is
impossible. Let $W_n$ be the first parameter with $T=-2$.
Write $\rho_*=\rho(\TopA)$ and $\Lambda=\Lambda(\TopA)$. We have
\begin{equation}\label{eq:width-single}
       \rho_*^{2n}/576<W_n-A_n\le16/16^{n-1}.
\end{equation}
Here the upper estimate follows by applying the same inequalities at
the crossing.

Strict monotonicity is quantitative. For a parameter increase
$\Delta a>0$ on this closed sweep, write $\Delta y>0$ for the increase
of its upper root. At the earlier point $S\le4/4^{n-1}\le1/16$.
By \eqref{eq:g-param} and \eqref{eq:g-quad},
$(2/5)\Delta a\le S\Delta y+(10/9)(\Delta y)^2$.
Thus $\Delta a\le2\Delta y$, and
\eqref{eq:exterior-diff}--\eqref{eq:response-diff} give
$\max|\Delta x_i|\le2\Delta y$ and $\Delta S\ge(2/3)\Delta y$.
Subtracting the column recurrences gives
\[
                |\Delta D_n|\le n8^{n-1}\max|\Delta x_i| .
\]
Indeed $2|x_i|\le15/2$. The norm $\max(|v_i|,2|v_{i-1}|)$
grows by at most eight per homogeneous step, and the forcing in
step $i$ is at most $2\cdot8^{i-1}\max|\Delta x_i|$.
Since $16n\le2^{n-1}$ for $n\ge8$, we have
$|\Delta D_n|S\le4^{n-1}\Delta y/2$. Applying \eqref{eq:drop}
with the later column multiplying $\Delta S$ yields
\begin{equation}\label{eq:trace-speed}
                 -\Delta T\ge4^{n-1}\Delta a/12 .
\end{equation}
In particular the full inverse trace is Lipschitz, including both
endpoints. The site is analytic on the interior by continuation of
the noncritical periodic point.

\subsection{Order and algebraicity}

Compare the exterior solutions of lengths $n<k$ at the same $(a,y)$.
Write $e_i=x_{k,i}-x_{n,i}$ on the common segment. Then
$e_0=0$, $e_{n-1}\le-4$, and
$e_{i+1}=-(x_{k,i}+x_{n,i})e_i-e_{i-1}$ for $1\le i\le n-2$.
A nonpositive $e_1$ would give $e_2\ge0$ and make the sequence
nonnegative and nondecreasing from $i=2$. The upper growth bound
of eight per step therefore gives $e_1\ge4/8^{n-2}$. It follows
from the minimum property and \eqref{eq:g-param} that
$A_k-A_n\ge8/8^{n-2}$. Comparing with \eqref{eq:width-single} shows
$W_n<A_{n+1}$.

For algebraicity, a return of trace $2$ has a nonzero cyclic Jacobi
field. For trace $-2$ repeat the word twice. Apply any field embedding
$\R\hookrightarrow\C$ to the word and field equations. At a maximum
of the modulus of the field the corresponding position has modulus
at most one. Thus, if $M$ is the largest position modulus and $a'$
the image of the parameter,
\[
               M^2\le |a'|+2M,\qquad |a'|\le1+2M .
\]
In particular $|a'|\le12$. A transcendental parameter can be sent
to arbitrarily large modulus by including it in a transcendence
basis, translating that basis element by an integer and extending
the embedding to the algebraic extension with target $\C$. This
contradiction proves algebraicity at both ends.
\subsection{Distance to the actual supremum}

The converse to the cut test that we use is particularly simple.
For any $-1<b<\TopA$ and any $0\le y\le1/2$, some periodic word
at some $a\in[b,16]$ has a position equal to $y$. Otherwise
Lemma~\ref{lem:cut} would give $\TopA\le b$. There is no restriction
on the length of this word.

\begin{lemma}\label{lem:compare-word}
Let $x$ be the exterior solution at $(A,y)$ and suppose
$x_1+d\le(A-y^2)/2$, $d>0$. If a periodic word at
$a\in[A-d,16]$ crosses $y$, then
\[
                          d\le5120\ee^6\rho(A)^n .
\]
\end{lemma}
\begin{proof}
Read the crossing word $u$ with $u_0=y$ and
$u_1\ge(a-y^2)/2$. Set $s=(a-A+d)/2\ge0$, $e_i=x_i-u_i-s$.
Then $u_1-x_1\ge s+d/2$, giving $e_1\le0$. At the next site
$e_2=u_1^2-x_1^2-(a-A)-s\ge d$. On the negative block
\[
 e_{i+1}=-2x_i e_i-e_{i-1}
        +(u_i-x_i)^2+(-2x_i-2)s-(a-A)\ge-2x_i e_i-e_{i-1}.
\]
In particular $e_i>0$, $3e_{i-1}\le e_i$ for $2\le i\le n-1$.
To retain the exact growth rate use
\[
  D_i'=e_i-\rho(A)e_{i-1},\qquad P_i=3+(x_i-x_{i-1})/3 .
\]
The weights satisfy $0\le P_i\le6$ on these indices. On the negative
block,
\[
  3(P_{i+1}-P_i)
     = (R(A)+x_i)(R(A)-x_i-2)\ge3(R(A)+x_i).
\]
This follows from $R(A)^2=A+2R(A)$ and $R(A)-x_i\ge5$.
Since $D_{i+1}'\ge2e_i$, we obtain
\[
    \Lambda(A)D_i'\le D_{i+1}'+2(R(A)+x_i)e_i
         \le\exp(P_{i+1}-P_i)D_{i+1}' .
\]
The escape bound gives $D_{n-1}'\le e_{n-1}\le10$ and
$D_2'\ge d$. Multiply the inequalities and use
$\Lambda(A)^3\le8^3$.
\end{proof}

Take $A=\TopA$, $d=(\TopA-A_n)/5$, $y=h_n$. By \eqref{eq:g-param}
we have $G_n(\TopA,h_n)\le-2d$, as required in the lemma.
Using the crossing at some $a\ge\TopA-d$ gives
\begin{equation}\label{eq:distance-single}
                  0<\TopA-A_n\le25600\ee^6\rho_*^n .
\end{equation}
This proves convergence of the ordered intervals to $\TopA$.
In particular any unbounded list of lengths gives the same
supremum of the corresponding elliptic locus. For a list also
containing one the infimum is $-1$, by the fixed point branch.

\subsection{Selecting one period at every scale}

Put $B=25600\ee^6$ and $b=1/576$. Let $p$ be the least
positive integer with $B\Lambda^{-p}<\eps$. For small
$\eps$ this gives $p\ge8$ and
\[
                \eps/(B\Lambda)\le\Lambda^{-p}<\eps/B .
\]
Let $N$ be the first member of \eqref{eq:periods} at least $p$.
In each block $[2^j,2^{j+1}]$, $j\ge2$, division of the members
by $2^j$ gives
\[
                           1,\quad 5/4,\quad3/2,\quad2 .
\]
Successive ratios are at most $4/3$, whence $3N\le4p$.
By \eqref{eq:distance-single} the entire closed interval for $N$
lies strictly in $(\TopA-\eps,\TopA)$. By \eqref{eq:width-single}
\[
       (W_N-A_N)^3>b^3\Lambda^{-6N}
              \ge b^3\Lambda^{-8p}\ge b^3(B\Lambda)^{-8}\eps^8 .
\]
This proves the $8/3$ exponent, with $N\asymp\log(1/\eps)$.
The period and interval are chosen before restricting any set
of parameters.

A3 applies simultaneously to the sweeps of all lengths
$N\in\bP$, $N\ge8$. For each such length the exceptional
trace set has finite $\bH^\omega$ measure. Take its image
under the Lipschitz inverse in \eqref{eq:trace-speed}.
The exceptional parameters for the displayed mark alone
therefore have finite $\bH^\omega$ measure.
A2 restricts to every open interval,
including each sweep of unlisted length. The identification
$\TopA=a_*$ is proved in Section~\ref{sec:top}. The additional placement assertion in
Appendix~\ref{sec:placement} allows increasing as well as decreasing
trace.

\guide{See \lean{Henon.Window.Cut.hyperbolic},
\lean{Henon.Center.ordered}, \lean{Henon.Center.cofinal_upper},
\lean{Henon.Center.complete_windows} and \lean{Henon.windows}.
The comparison statement for the window bound is
\lean{Henon.Paper.windows}.}

\subsection{Interval and endpoint consequences}
\label{subsec:locus}

For a list $\mathcal L$ of positive lengths, let $U_{\mathcal L}$
denote the locus of real elliptic orbits of least period in
$\mathcal L$. Strict ellipticity and separation of the finitely
many sites give an open interval in $U_{\mathcal L}$ about each
of its parameters. For any nondegenerate interval
$J'\subset U_{\mathcal L}$ the assertion of A2 restricts to a
relatively dense $G_\delta$ in $J'$. If $\mathcal L\subset\bP$,
A3 gives a relatively conull dense $G_\delta$ in $J'$ with
$\sigma$-finite $\bH^\omega$ loss. Indeed the interior of $J'$ is
dense in $J'$, so intersecting either global dense $G_\delta$ with
$J'$ preserves relative density for every choice of endpoints.
The loss estimate follows by restriction. At each good parameter
at least one of the prescribed orbits exists, and the conclusion
holds at all such orbits.

For $n\ge8$ a second useful bound on the complete window is
\[
              \frac{16}{9\cdot64^{n-1}}\le W_n-A_n
                           \le\frac{16}{16^{n-1}} .
\]
The upper bound is in \eqref{eq:width-single}. It gives
$\delta=\sqrt{W_n-A_n}\le1/24$. At $W_n$ apply
\eqref{eq:fold-size} and \eqref{eq:drop}. The elementary estimate
$D_n\le8^{n-1}$ follows by bounding the growth of
$\max(|q_i|,2|q_{i-1}|)$ by eight per step, since
$2|x_i|\le15/2$. Hence
\[
                         4=D_n S\le 3\cdot8^{n-1}\delta .
\]
This gives the lower bound for the actual flip. The entire window
lies to the right of $a_\infty$ since $A_n>28/5$.

On the physical cascade itself the escape estimate gives an
additional uniformity. Every coordinate of every marked point has
modulus at most $1+\sqrt{1+a}\le15/4$ since $a<6$, including at
the finite flips. With the test radius $\sigma<1/4$ the whole
closed $\sigma$-tube about any sampled subcycle lies in $(-4,4)^2$,
so its punctured control set has the same inclusion.

\guide{See \lean{Henon.Locus.unbounded}, \lean{Henon.Locus.series},
\lean{Henon.Locus.flip_width}, \lean{Henon.Locus.metric},
\lean{Henon.Locus.category}, \lean{Henon.Locus.original} and
\lean{Henon.Locus.boxed}.}

\section{The trace-zero site of each single-center sweep}
\label{sec:definite}

The trace-zero point in A5 is not selected by a measure argument.
It has a fourth-order resonance. The sign of the quartic
distinguishes it both from the exclusions of the first cascade and
from the degenerate case at $a=0$. At a definite, nonsquare
quartic the leading flow has a useful complex singularity. Its
height in the scaled variable stays finite. We locate the
singularity, identify a regular continuation with a branch at
large complex times and use the separation argument of
Section~\ref{sec:resonance}.

\subsection{The signs of the cubic displacement}
\label{sec:centersign}

For every $n\ge8$ the upper root of Section~\ref{sec:windows} has
exactly one parameter $a\in(A_n,W_n)$ of trace zero, by continuity,
the endpoint values and \eqref{eq:trace-speed}. The parameter $X_n$
is algebraic. Indeed the trace of the return squared is $-2$
by the determinant-one identity, so the algebraicity argument
of Section~\ref{sec:windows} applies with length $2n$, allowing a
repeated word. Fix $a=X_n$,
write $y=y(a)$ and retain its full word $x_0,\ldots,x_n$, with
$x_0=x_n=y$. Put
\[
     \Phi_a(X,v)=(X,(a-X^2)/2+v).
\]
The site $(y,x_1)$ is $\Phi_a(y,0)$. Let $P$ denote the return
$H_a^n$ in the chart $(x,v)\mapsto\Phi_a(y+x,v)$. The chart has
determinant one and the return satisfies $P\iota P=\iota$ for
$\iota(x,v)=(x,-v)$. Thus $\diff P(0)$ has rows $(0,u),(s,0)$
with $us=-1$.

As in Section~\ref{subsec:exclusions}, write
$P_j$ for the degree-$j$ part of $P$ and $(a_j,b_j)=P_j(1,0)$.
The displacement of $P^4$ vanishes to second order. Its cubic part,
when expressed in the units $X=sx$, $Y=v$ and multiplied by $s^3$,
is
\begin{equation}\label{eq:centersign-shape}
        (-dX^2Y-cY^3,\ cX^3+dXY^2),
            \qquad c=-4(sa_3-2a_2b_2).
\end{equation}
The derivation of the cubic formula in Section~\ref{subsec:exclusions}
uses only reversal and the given linear part of $P$.

\begin{proposition}\label{prop:centersign}
For every such word,
\[
           s=-1/D_n<0,\qquad 0<c\le8,\qquad c+d>16 .
\]
In particular $d/c>1$. The determinant of the position and the
cubic displacement of $P^4$, in the original $(x,v)$ units, is a
positive definite quartic that is not the square of a quadratic.
\end{proposition}

\begin{proof}
We first estimate the response to changes of the two endpoints,
treating the endpoints as independent. We then use the resulting
identities on the horizontal and on the line $v=sx$.

\paragraph{Two columns.}
With $q_i,D_n$ as in Section~\ref{sec:windows}, set
\[
 e=1/D_n,\qquad p_i=e q_i,\qquad r_i=p_{n-i},\qquad
            (Lz)_i=-2x_i z_i-z_{i-1}-z_{i+1}.
\]
Here $0<e\le1/1000$ by \eqref{eq:column}. All sums without limits
are over $1\le i<n$. By reflection, $p,r$ solve the homogeneous
interior equations with endpoint pairs $(0,1),(1,0)$ respectively.
For any $z$,
\begin{equation}\label{eq:centersign-project}
           z_1=r_1z_0+e z_n+\sum_i r_i(Lz)_i .
\end{equation}
Indeed $r_i(Lz)_i$ is the difference of
$r_{i+1}z_i-r_i z_{i+1}$ and $r_i z_{i-1}-r_{i-1}z_i$, and
$r_{n-1}=e$.

The maximum estimate of Section~\ref{sec:windows} gives
$|r_i|\le1/3$ on the interior. The growth of $|q_i|$ by at least
four through $i=n-1$, with $q_{n-1}<0$, gives $r_1<0$ and
$|r_i|\le 4^{1-i}|r_1|$. On the other hand,
$\max(|q_i|,2|q_{i-1}|)$ grows by at most eight at each step,
since $2|x_i|\le15/2$. Consequently
\[
 |p_i|\le8^{i-1}e,\qquad \sum_i |r_i|\le\tfrac12,\qquad
                     \sum_{i=2}^{n-1} r_i^2\le r_1^2/15 .
\]
The two moments we need are
\[
 U=\tfrac12+\sum_i r_i^3,\qquad
                V=\sum_i r_i^2p_i=\sum_i r_i p_i^2 ,
\]
where the last equality follows by reflection. We have
\begin{equation}\label{eq:centersign-moments}
                     \tfrac14\le U\le1,\qquad 0\le V\le e/4 .
\end{equation}
In fact $\sum_i |r_i|^3\le1/18$. The first summand of $V$ is
$r_1^2e$, and the sum of the moduli of the others is at most
$r_1^2e\sum_{j\ge1}2^{-j}=r_1^2e$.

\paragraph{Three orders of the endpoint equations.}
Take a polynomial input curve through zero and its image under $P$.
Use $(X_j,Y_j)$ and $(X'_j,Y'_j)$ for their coefficients of $t^j$
in the original $(x,v)$ coordinates. The successive physical
positions along this flight are
\[
            x_i+\alpha_i t+\beta_i t^2+\gamma_i t^3+O(t^4),
\]
with coefficients $X_j$ at the left endpoint and $X'_j$ at the
right. By \eqref{eq:word},
\[
      L\alpha=0,\qquad L\beta=\alpha^2,\qquad L\gamma=2\alpha\beta
\]
on the interior, with products taken entrywise. Uniqueness gives
$\alpha_i=r_iX_1+p_iX'_1$. Since
$\alpha_1=-yX_1+Y_1$, we obtain
\[
                   Y_1=(y+r_1)X_1+eX'_1 .
\]
The horizontal direction $(1,0)$ maps to $(0,s)$, so $y+r_1=0$.
Reversal makes the reflected output a new input with the reflected
input as its image. For this same pair of directions in reverse
order the identity gives $-s=e$.

Set
\[
 \begin{aligned}
      Q(x,x')&=Ux^2+2Vxx'+V(x')^2,\\
      B(x,x';l,l')&=2Uxl+2V(xl'+x'l+x'l'),\\
      z_i&=\beta_i-r_iX_2-p_iX'_2 .
 \end{aligned}
\]
Thus $B$ is the differential of $Q$, and $Lz=\alpha^2$ with
zero boundary data. Substituting
$\beta_1=-yX_2-X_1^2/2+Y_2$ and
$\gamma_1=-yX_3-X_1X_2+Y_3$ into \eqref{eq:centersign-project}
gives
\begin{equation}\label{eq:centersign-input}
 \begin{aligned}
     Y_2&=eX'_2+Q(X_1,X'_1),\\
     Y_3&=eX'_3+B(X_1,X'_1;X_2,X'_2)+E,\qquad
                 E=2\sum_i r_i\alpha_i z_i .
 \end{aligned}
\end{equation}
Indeed, $X_1^2/2+\sum_i r_i\alpha_i^2=Q(X_1,X'_1)$, and
the terms from the homogeneous part of $\beta$ together with
$X_1X_2$ give $B$.

If $|X_1|,|X'_1|\le1$, the maximum estimate applied successively
to $\alpha$ and $z$ gives $|\alpha_i|\le1/3$ and $|z_i|\le1/2$
on the interior. In particular $|E|\le1$. For $(X_1,X'_1)=(1,0)$
we have $\alpha=r$ and $|z_i|\le r_1^2/2$. Hence
\[
            -2x_1z_1=r_1^2+z_2\ge r_1^2/2 ,
             \qquad z_1\le-r_1^2/15
\]
since $0<2x_1\le15/2$. The first term therefore decides the sign of $E$, since
\[
           E/2=\sum_i r_i^2 z_i
                   \le -r_1^4/15+(r_1^2/15)(r_1^2/2)<0 .
\]

\paragraph{Horizontal input.}
For $(t,0)$ the second-order equation and its reflected reverse,
followed by the third-order equation, give
\[
               e a_2=-U,\qquad b_2=-V,\qquad
                         E=-e a_3-2V a_2 .
\]
It follows from \eqref{eq:centersign-moments} and the strict sign
just proved that
\[
          -2\le s a_3-2a_2b_2=E+4V a_2<0.
\]
This proves $0<c\le8$.

\paragraph{Diagonal input.}
For $0\le j\le4$ let $(l_j,m_j)$ and $(h_j,k_j)$ be the quadratic
and cubic coefficients of $P^j(t,st)$. The horizontal first-order
coefficients are $1,-1,-1,1,1$. The higher coefficients vanish
at $j=0$, and $l_4=m_4=0$, $k_4=c+d$ by
\eqref{eq:centersign-shape}. The second-order equations give
\[
 \begin{aligned}
        e l_1&=-(U-V),& -m_1&=U-V,\\
        e l_2&=m_1-(U+3V),& e l_3&=-(U+3V).
 \end{aligned}
\]
Here the right column uses the reflected reverses of the first
and last flights. Write $E_j$ for the error of the flight from
$j$ to $j+1$, and $\widetilde E_j$ for that of its reflected
reverse. The four third-order identities we use are
\[
 \begin{aligned}
        E_0&=-e h_1,\\
        \widetilde E_1&=-k_2-e h_1+2(U+V)l_2+4V l_1,\\
        E_2&=k_2-e h_3+2(U-V)l_2,\\
        \widetilde E_3&=-k_4-e h_3-4V l_3 .
 \end{aligned}
\]
Eliminating the intermediate cubic coefficients and substituting
the quadratic ones yields
\[
 \begin{aligned}
       e(c+d)&=8(U+V)^2+e(\widetilde E_1+E_2-\widetilde E_3-E_0)\\
              &\ge\tfrac12-4e>16e .
 \end{aligned}
\]
This proves $d>c$. Finally the determinant in the proposition is
\[
         s^{-4}\bigl(c(X^4+Y^4)+2dX^2Y^2\bigr).
\]
It is positive away from zero. In a quadratic square root both pure
coefficients would be nonzero, forcing the mixed coefficient of the
root to vanish because the quartic has no odd powers. Comparison of
the three remaining coefficients would give $d=\pm c$.
\end{proof}

\guide{The full exterior word is retained by
\lean{Henon.Spacing.Chosen}. The two-point calculation and sign
estimates are in \file{HenonProof/CenterSign/}, with conclusions
\lean{Henon.CenterSign.at_word}, \lean{Henon.CenterSign.definite}
and \lean{Henon.CenterSign.signs}.}
\subsection{A finite model at a definite quarter turn}
\label{subsec:center-model}

Keep the notation for $P$, put $p=\Phi_a(y,0)$ and let
$A(w)=H_a^n(p+w)-p$ denote the centered physical return.
Use $C=\iota$. In the transformed units of
\eqref{eq:centersign-shape}, the actual cubic displacement
of $P^4$ is
\begin{equation}\label{eq:center-cube}
   \frac1{s^3}\bigl(-dX^2Y-cY^3,\ cX^3+dXY^2\bigr).
\end{equation}

\begin{lemma}[Definite quarter turn]\label{lem:center-model}
Suppose \(s<0\) and \(0<c<d\). Define
\[
        \tau=\frac{3c+d}{8s^2},\qquad
        \beta=\frac{d-c}{16s^2}.
\]
Then \(\tau>2\beta>0\). For each integer \(m\ge4\) there is a real
analytic chart \(\Psi\) at zero of constant determinant \(-1\)
and a real polynomial
\begin{equation}\label{eq:center-model}
 H(I,J)=\tau I^2/2-\beta J/2+O(I^3,IJ,J^2),
 \qquad I=z_1z_2,\quad J=z_1^4+z_2^4 ,
\end{equation}
with the following property. Write \(R(x,y)=(-y,x)\),
\(z_1=(x+\ii y)/\sqrt2\), \(z_2=(x-\ii y)/\sqrt2\).
For every fixed integer \(l\ge0\) we have on complexification
\[
     A^l\Psi(w)=\Psi\bigl(R^l\phi_H^l(w)\bigr)+O_l(\norm w^m).
\]
Here the chart acts on Cartesian coordinates. In the independent
variables \(z_1,z_2\) its determinant is \(-\ii\).
\end{lemma}

\begin{proof}
The centered return is a real polynomial automorphism of the
complexified plane, since \(H_a\) and its inverse are polynomial.
Write \(y_0\) for the coordinate \(y\) of the site, put
\(r=\sqrt{-s}\) and take
\[
      \Psi_0(x,y)=\Phi_a(y_0-x/r,ry)-p .
\]
This has determinant \(-1\). In this chart the return
\(F=\Psi_0^{-1}A\Psi_0\) is reversed by \(C\) and has derivative
\(R\), since \(ur^2=1\). The correspondence with
\eqref{eq:center-cube} is simply \((X,Y)=(rx,ry)\). Thus
\begin{equation}\label{eq:center-fourth}
 F^4(w)=w+4V(w)+O(\norm w^4),\qquad
 4V(x,y)=\frac1{s^2}\bigl(dx^2y+cy^3,-cx^3-dxy^2\bigr).
\end{equation}
In the convention \(X_H=(H_y,-H_x)\), we have \(V=X_{H_4}\) for
\[
 H_4=\frac{c(x^4+y^4)+2d x^2y^2}{16s^2}
      =\frac{\tau}{2} I^2-\frac{\beta}{2}J .
\]
Indeed \(J=(x^4-6x^2y^2+y^4)/2\).
The quartic is positive definite and cannot be a multiple of a
quadratic square. A definite quadratic whose square has no odd
mixed monomials has zero cross coefficient. Equality of the two
pure coefficients would then give \(d=c\).
The strict gap is \(\tau-2\beta=c/(2s^2)\).
In the original orientation the quartic
\(-\det(w,[t^3]A^4(tw))/16\) is negative definite. Indeed, on
substituting \(w=\diff\Psi_0(0)v\), the determinant acquires the
factor \(-1\) and \eqref{eq:center-fourth} gives \(-H_4(v)\)
by Euler's identity.

We give the reversible correction explicitly. This keeps the
reflection fixed at each step and avoids a choice of angular phase.
Use \(G=R\phi_H^1\), initially with \(H=H_4\). Since \(H\) is
invariant by \(R,C\), the flow commutes with \(R\) and is reversed
by \(C\). Consequently \(GCG=C\). Suppose \(F,G\) in the current
coordinates agree through degree \(k-1\), with \(k\ge2\), and write
\[
       F(w)-G(w)=R v(w)+O(\norm w^{k+1})
\]
for \(v\) homogeneous of degree \(k\).
Then \(G^{-1}F=\id+v+O(\norm w^{k+1})\), so comparison of
determinants at degree \(k-1\) gives \(\operatorname{div}v=0\).
On such fields put
\[
       Dv=R^{-1}v\circ R,\quad Sv=Cv\circ C,\qquad
       \bar v=\tfrac14\sum_{j=0}^3 D^j v .
\]
Comparing the two sides of \(FCF=GCG\) at degree \(k\) gives
\(Cv(w)+R v(CRw)=0\), or \(DSv=-v\). We have
\(SD=D^{-1}S\), hence \(S\bar v=-\bar v\).
There exists a divergence-free homogeneous field \(b\) with
\[
     (1-D)b=-(v-\bar v),\qquad Sb=b .
\]
Indeed \(b_0=\tfrac14\sum_{j=0}^3 jD^j v\) solves the first
equation. So does \(Sb_0\), by \(Sv=-D^{-1}v\).
Take their mean. The time-one map \(U\) of \(b\) preserves area,
commutes with \(C\) and equals \(\id+b+O(\norm w^{k+1})\).
It follows by composition that
\[
         U^{-1}FU-G=R(v+b-Db)+O(\norm w^{k+1})
                     =R\bar v+O(\norm w^{k+1}).
\]
We replace \(F\) by \(U^{-1}FU\) and the chart by its composition
on the right with \(U\). All the flows used here are analytic on
a sufficiently small complex ball for times in \([0,1]\), by
contraction of the integrated equation since the fields vanish
through first order.

For \(k=2\) the average vanishes. Indeed \(D\bar v=\bar v\)
implies \(\bar v(-w)=-\bar v(w)\) by \(R^2=-\id\).
At \(k=3\) the average also vanishes, now by
\eqref{eq:center-fourth}. To see this, the cubic displacement in
that equation is unchanged by either of the tangent-to-identity
chart corrections. Substituting the new input changes this cubic
only in order four, and the derivative of the inverse chart is
\(\id+O(\norm w)\). On the other hand \(G^4=\phi_{H_4}^4\)
has precisely the same cubic displacement. In the difference
between the fourth iterates the cubic contribution of \(R\bar v\)
at each of the four steps is
\[
          R^{3-j}R\bar v(R^j w)=\bar v(w),\qquad 0\le j<4 .
\]
Hence \(4\bar v=0\). The model now agrees through degree three.

At every remaining step \(4\le k<m\), add the Hamiltonian
\[
           U_{k+1}(x,y)=\frac{y\bar v_1-x\bar v_2}{k+1}
\]
to \(H\). Euler's identity and zero divergence give
\(X_{U_{k+1}}=\bar v\). The rotation invariance of this
Hamiltonian follows from \(D\bar v=\bar v\), and its reflection
invariance from \(S\bar v=-\bar v\) and \(\det C=-1\).
The addition changes the time-one map in degree \(k\) by
\(\bar v\), since the integrated field has no constant or
linear part. This absorbs the discrepancy in degree \(k\).

For completeness, the new Hamiltonians belong to the ideal
in \eqref{eq:center-model}. Invariance under \(R\) forces the
two exponents of each monomial in \(z_1,z_2\) to differ by
a multiple of four. Reflection interchanges them, so after
removing powers of \(I\) the remaining sums are generated by
\[
  P_0=2,\qquad P_1=J,\qquad P_{j+2}=JP_{j+1}-I^4P_j,
             \qquad P_j=z_1^{4j}+z_2^{4j}.
\]
Reality then gives real coefficients. With respective weights
two and four for \(I,J\), all terms have weight \(k+1>4\)
and hence lie in \((I^3,IJ,J^2)\).
This completes the finite induction. Complexification preserves
the order of the error, and finite composition preserves it since
the maps fix zero and have bounded derivatives near zero.
Finally \(\dd x\wedge\dd y=\ii\,\dd z_1\wedge\dd z_2\), giving
the stated complex determinant.
\end{proof}

\guide{The chart and the finite interpolation are in
\lean{Henon.CenterModel.centered}, \lean{Henon.CenterModel.finite}
and \lean{Henon.CenterModel.models}.}
\subsection{A normalized Jacobi triple}
\label{subsec:jacobi}

We record the portion of the complex Jacobi functions needed here.
The parameter convention gives complementary parameter $1-k$.

\begin{lemma}\label{lem:jacobi}
For $0<k<1$ there are $U,V>0$ and a triple
$(f,g,h)$ of complex-valued functions on
\[
 \Omega=\{z\in\C:\ |\re z|<2U,\quad
                  \re z\ne0\ \text{or}\ |\im z|<V\}.
\]
Their values at $0$ and $-U$ are $(0,1,1)$ and
$(-1,0,\sqrt{1-k})$. Every segment $[0,t]$ with $t\in\Omega$
lies in $\Omega$, and on this segment
\begin{equation}\label{eq:jacobi-ode}
  \frac{\dd}{\dd r}(f,g,h)(rt)
           = t(gh,-fh,-kfg)(rt), \qquad 0\le r\le1.
\end{equation}
At the upper end of the imaginary interval,
\begin{equation}\label{eq:jacobi-pole}
  \lim_{y\uparrow V}(V-y)(f,g,h)(\ii y)
                     =(\ii/\sqrt{k},1/\sqrt{k},1).
\end{equation}
\end{lemma}

\begin{proof}
For a real angle $\theta$ put
\[
 F_k(\theta)=\int_0^\theta\frac{\dd u}{\sqrt{1-k\sin^2u}},
             \qquad U=F_k(\pi/2),\qquad V=F_{1-k}(\pi/2).
\]
Since $F_k'\ge1$, this is an increasing bijection of $\R$.
Reflection of the integrand gives $F_k(-\theta)=-F_k(\theta)$
and $F_k(\pi)=2U$. With $\theta=F_k^{-1}(x)$ define
\[
      S(x)=\sin\theta,\qquad C(x)=\cos\theta,\qquad
               D(x)=\sqrt{1-k\sin^2\theta}.
\]
The inverse function rule gives
$(S',C',D')=(CD,-SD,-kSC)$. Use $(s,c,d)$ for the same real
functions with parameter $1-k$, evaluated at $y$.
For $z=x+\ii y$ take
\begin{equation}\label{eq:jacobi-formula}
 \begin{aligned}
   Q &=c^2+kS^2s^2,& P &=Sd+\ii scCD,\\
   R &=Cc-\ii SsDd,& T &=Ddc-\ii kSsC .
 \end{aligned}
\end{equation}
Put $(f,g,h)=(P,R,T)/Q$.
For $0<|x|<2U$ one has $S\ne0$, so $Q>0$ by $c^2+s^2=1$.
For $|y|<V$ one has $c>0$. Thus the formulas apply throughout
$\Omega$, which contains the indicated radial segments. They
reduce to the real triple on the real axis, giving the stated
normalization.

To verify \eqref{eq:jacobi-ode}, let $t=a+\ii b$ and denote
$a\partial_x+b\partial_y$ by a dot. Direct differentiation gives
\[
\begin{aligned}
 \dot Q&=2akSCDs^2+2bscd(kS^2-1),\\
 \dot P&=a\big(CDd-\ii Ssc(D^2+kC^2)\big)\\
       &\qquad +b\big(-S(1-k)sc+\ii(c^2-s^2)dCD\big),\\
 \dot R&=a\big(-SDc-\ii sdC(D^2-kS^2)\big)\\
       &\qquad +b\big(-Csd-\ii SDc(d^2-(1-k)s^2)\big),\\
 \dot T&=a\big(-kSCdc-\ii ksD(C^2-S^2)\big)\\
       &\qquad +b\big(-Ds(d^2+(1-k)c^2)-\ii kSCcd\big).
\end{aligned}
\]
Expanding and replacing $C^2,D^2,c^2,d^2$ by
$1-S^2,1-kS^2,1-s^2,1-(1-k)s^2$, respectively, gives
\[
           Q(\dot P,\dot R,\dot T)-\dot Q(P,R,T)
                      =t(RT,-PT,-kPR).
\]
Division by $Q^2$ proves the equation. Finally on the imaginary
axis the triple is $(\ii s,1,d)/c$ for $|y|<V$. Since
$(s,c,d)(V)=(1,0,\sqrt k)$ and $c'(V)=-\sqrt k$,
the limit in \eqref{eq:jacobi-pole} follows.
\end{proof}

\guide{The construction is in \file{HenonProof/Jacobi/}.
The polynomial identities are in \file{Identities.lean} and
the complete normalized triple is given by
\lean{RobustPositiveEntropy.Core.Seeds.Jacobi.data_exists}.}
\subsection{The regular column at a definite quarter turn}
\label{subsec:corner-column}

From now on $s$ denotes a small amplitude. Use the finite
model of Lemma~\ref{lem:center-model} in the form \eqref{eq:even-model}
for $q=4$, $0<2\beta<\tau$ and interpolation order $m$. Write
$\mathcal H(z)=H(z_1z_2,z_1^4+z_2^4)$, let $T$ be its time-one map,
and put $L(z_1,z_2)=(z_2,z_1)$. We write $\Psi$ for the chart
from paired complex coordinates to physical coordinates. Thus
$\Psi(0)=0$, $\det\diff\Psi=\ii\sigma$ and
$\Psi(L\bar z)=\overline{\Psi(z)}$, where $\sigma=\pm1$.
Take $\zeta^4=1$ and fix an integer $j\ge0$ with $\zeta^j=\ii$.
For each fixed integer $l\ge0$ the interpolation gives
\[
 A^l\Psi(z)=\Psi\big(R_{\zeta^l}T^l z\big)+O(\|z\|^m),
 \qquad R_\xi(z_1,z_2)=(\xi z_1,\bar\xi z_2).
\]
Only $l=4,j$ will be used here. In our application $j=1$,
$\zeta=\ii$ and $\sigma=-1$.

\paragraph{The axis at negative time.}
Let $U,V,f,g,h,\Omega$ be as in Lemma~\ref{lem:jacobi} for
\[
 k=\frac{4\beta}{\tau+2\beta},\qquad
 b=\sqrt{1-k},\qquad
 \nu_0=2\sqrt{(\tau-2\beta)(\tau+2\beta)}.
\]
For amplitude $u$ let $D(u,t)$ start at $(1,1)$ and solve
\[
        \partial_tD=u^{-3} X_{\mathcal H}(uD).
\]
Here $X_{\mathcal H}=(-\ii\partial_2\mathcal H,
\ii\partial_1\mathcal H)$ in paired variables.
The field extends holomorphically to $u=0$ by the order of
$\mathcal H$. At $u=0$ set
\[
 (M_1,M_2,M_3)=
 \left(\frac{D_1^2+D_2^2}{2},
       \frac{\ii(D_1^2-D_2^2)}{2},D_1D_2\right).
\]
The cubic field gives
\[
 M'=(-2(\tau+2\beta)M_2M_3,\,
        2(\tau-2\beta)M_1M_3,\,-8\beta M_1M_2).
\]
Since $\nu_0=2(\tau+2\beta)b$, $\nu_0 b=2(\tau-2\beta)$
and $\nu_0 k=8\beta b$, equation \eqref{eq:jacobi-ode} and
uniqueness give $(M_1,M_2,M_3)=(g,bf,h)(\nu_0t)$ along each
radial segment with $\nu_0t\in\Omega$. While the solution exists,
$D_1^2=M_1-\ii M_2$ and $D_2^2=M_1+\ii M_2$ keep it bounded
on that segment, so it continues to the endpoint. The resulting
solution is jointly holomorphic in $(u,t)$ near each such $(0,t)$.
Here is the continuation argument in more detail. If $F(u,z)$
is the extended field, solve in $C([0,1],\C^2)$ the equation
\[
   \gamma(r)-z-t\int_0^r F(u,\gamma(v))\,\dd v=0 .
\]
Its left side is analytic in $t,u,z,\gamma$, since substitution of
a polynomial is analytic in the uniform norm and integration is
bounded linear. At $t=0$ the derivative in the curve is the identity.
This gives a short analytic solution and endpoint map for arbitrary
initial data. For fixed $u$ and a compact ball of initial values
a finite cover gives a common positive time radius. If all attained
prefix endpoints on a segment of time are in this ball, take a
subdivision finer than this radius. Successive endpoint maps give
the full solution, also analytic for nearby data and nearby
complex time by composition along the same subdivision.
The integral equation gives uniqueness by a Lipschitz estimate on
compact balls. Differentiation along radial prefixes gives the
complex time derivative by holomorphy, with its value at zero
following directly from the short equation. We used boundedness
of the squares only on attained prefixes, so this reasoning makes
no choice of square roots of the $M_j$.

At $t_0=-U/\nu_0$ we have $(M_1,M_2,M_3)=(0,-b,b)$,
so $D_1=\ii D_2$ and $D_2\ne0$. Here
$\partial_t(D_1-\ii D_2)=2\ii(\tau+2\beta)D_2^3\ne0$.
The implicit function theorem gives a holomorphic $c(u)$ near
zero with $c(0)=t_0$ and
\[
             R_{\ii}L D(u,c(u))=D(u,c(u)).
\]
Reality of the field in paired variables gives
$D(\bar u,\bar t)=L\overline{D(u,t)}$ along conjugate segments.
The line $z_1=\ii z_2$ is preserved by $z\mapsto L\bar z$,
so $c(\bar u)=\overline{c(u)}$ by uniqueness.

\paragraph{Time and energy units.}
Choose the positive amplitude unit $\mu$ by
\[
 \mu^2=\frac{\pi\nu_0}{4(\tau-2\beta)U},\qquad
 \tau_*=(\tau-2\beta)\mu^4,\qquad
 \ell=\frac{\nu_0\mu^2}{2\tau_*}=\frac{2U}{\pi}.
\]
Use height $h_*=V/\ell$ and parameter
$\beta_*=4\tau_*\ee^{-2h_*}$, so that
$\frac12\log(4\tau_*/\beta_*)=h_*$.
For $\omega=\pi/2$ and $b_*=\omega/\tau_*$ we have
$-2c(0)/\mu^2=b_*$. Define
\[
 \begin{aligned}
 E(s)&=\mathcal H(\mu s,\mu s)
       =\tfrac12\tau_*s^4+O(s^6),&
 d_j(s)&=-\frac{c(\mu s)}{\mu^2s^2}-\frac j2,\\
 \lambda_S&=\frac{\tau_*}{\omega b_*}S^6,&
 F_S&=2\tau_* S^2 .
 \end{aligned}
\]
For $S>0$ small and $|P|<S^{-1}$ solve
$E(s)=E(S)+\lambda_SP$ with $s/S$ near $1$.
Indeed write $E(s)=s^4e(s)$ and $s=S r$. Then
\[
       r^4e(Sr)-e(S)=\frac{\tau_*}{\omega b_*}S^2P .
\]
The derivative in $r$ at $(S,r)=(0,1)$ is $2\tau_*$.
Consequently $r$ is holomorphic in $S,S^2P$ near zero and
tends to $1$ uniformly in the indicated range. It commutes
with conjugation. In particular $s\ne0$.

\begin{lemma}\label{lem:corner-column}
Consider the column
\[
 \mathcal U_S=\{(w,P)\in\C^2:\ |\re(F_S w)|<1/8,\quad |\im(F_S w)|<h_*+1/8,\quad
     |P|<S^{-1}\}.
\]
With $s=s(S,P)$ as above and $u=\mu s$, set
\begin{equation}\label{eq:corner-column}
 \begin{aligned}
  B_S(w,P)&=uD\big(u,u^2(w-d_j(s))\big),\\
  Y_S&=\Psi\circ B_S,\qquad Z_S=\Psi\circ L\circ B_S .
 \end{aligned}
\end{equation}
These maps are holomorphic and $O(S)$ uniformly on $\mathcal U_S$.
The map $Y_S$ commutes with conjugation and has constant
Jacobian $\sigma\lambda_S$. For small positive $S$ we have the uniform estimates
\[
 \begin{aligned}
 A^4Y_S(w,P)-Y_S(w+4,P)&=O(S^m)
      &&\text{if }(w,P),(w+4,P)\in\mathcal U_S,\\
 A^j Z_S(w,P)-Y_S(-w,P)&=O(S^m)
      &&\text{if }(w,P)\in\mathcal U_S .
 \end{aligned}
\]
In particular a single constant $K$ suffices for the size
bound $K S^{1/4}$ and both error bounds $K(S^{1/4})^m$.
\end{lemma}

\begin{proof}
The date pole cancels in scaled time. For $\xi=F_S w$,
\[
 t=u^2(w-d_j(s))
   =c(u)+u^2 j/2+\frac{\mu^2}{2\tau_*}\,r^2\xi .
\]
On the fixed closed rectangle
$|\re\xi|\le1/8$, $|\im\xi|\le h_*+1/8$ we have
$\nu_0t=-U+\ell\xi+o(1)$ uniformly. Since $\ell<U$, the
limiting real part lies strictly between $-3U/2$ and $-U/2$.
Thus the limiting rectangle lies in $\Omega$ even at its upper
and lower edges. Compactness and the holomorphic dependence
proved above give a uniform bound on $D$ throughout the column
for small $S$. This proves the asserted holomorphy and size
estimates. The conjugation identities for $s,c,D$ give
$B_S(\bar w,\bar P)=L\overline{B_S(w,P)}$, proving reality of
$Y_S$.

Throughout the column we have
\[
       \partial_w B_S=X_{\mathcal H}(B_S),\qquad
       \mathcal H(B_S)=E(S)+\lambda_S P.
\]
The first follows by multiplying the scaled field by $u^3$,
the second by conservation along the segment defining $D$.
They give $\det(\partial_wB_S,\partial_PB_S)=-\ii\lambda_S$.
Multiplication by $\ii\sigma$ proves the stated Jacobian.

It remains to identify the two model iterates. Fix $P$ and
abbreviate $B_S(w,P)$ to $B(w)$. For small $S$ the fixed disk
$|w|\le j+5$ fits inside the time rectangle. By uniqueness
along unit segments $T B(v)=B(v+1)$ there whenever the segment
is contained in the disk. Since $L$ reverses the field,
$T L B(v)=L B(v-1)$ under the corresponding condition.
At $w=-j/2$ the scaled time is $c(u)$, so the value is fixed
by $R_{\ii}L$. This involution also reverses the field.
Consequently
\[
         R_{\ii}L B(v)=B(-j-v)
\]
on the intersection of the disk with its reflection about
$-j/2$, by uniqueness along segments from $-j/2$.
For $|w|<1$ it follows that
\[
 T^4B(w)=B(w+4),\qquad
 R_{\ii}T^j L B(w)=R_{\ii}L B(w-j)=B(-w).
\]
Both fixed iterates are holomorphic near zero and $B_S$ is
uniformly small. The first identity therefore extends by
analytic uniqueness on the convex overlap of the column with
its translate, the second on the entire column. Applying the
fixed interpolation estimates at $B_S$ and $L B_S$ gives the
two bounds, since $\zeta^4=1$ and $\zeta^j=\ii$.
\end{proof}

\guide{The segment argument and endpoint derivative are in
\file{HenonProof/Definite/Prolong.lean} and
\file{HenonProof/Definite/TimeDerivative.lean}.
In \file{HenonProof/Definite/Column/}, the compact rectangle
estimate is \lean{Data.columnPhase_uniform}, the uniform column
estimate is \lean{Data.columnPatch}, and \file{Steps.lean} and
\file{Words.lean} prove the two time identities. The conclusion
in the regular scale is \lean{Corner.Data.approximate} in
\file{Main.lean}.}
\subsection{Matching the upward continuation at a quarter turn}
\label{subsec:quarter-anchor}

The two fourth powers in the angular variable have the same
order along the outgoing branch. We retain both of them in the
energy equation. Work in the independent variables \(z_1,z_2\)
of Lemma~\ref{lem:center-model} and write \(H=H(I,J)\) for the
Hamiltonian in \eqref{eq:center-model}. Below \(X_H\) acts in
these variables, with components
\((-\ii\partial_{z_2}H,\ii\partial_{z_1}H)\).
The time rates $F_s=2\tau_*s^2$ and $F_S=2\tau_*S^2$
are distinguished below. We use the same
\begin{equation}\label{eq:qanchor-units}
 E(s)=H(\mu^2s^2,2\mu^4s^4)=s^4(\tau_*/2+O(s^2)),\qquad h_*=\frac V\ell .
\end{equation}

\paragraph{A logarithmic chart with independent energy.}
Put
\[
     \mathfrak g=\frac{4\tau_*}{\nu_0},\qquad
     Z_+=\mathfrak g^2\frac{\tau+\nu_0/2}{2\beta}.
\]
For \(x=\ee^{-v}\) write
\(I=\mathfrak g x,\ z_1^4=x^2Z,\ z_2^4=x^2\mathfrak g^4/Z\).
The function
\[
 \widehat H(x,P,Q)=x^{-2}H(xP,x^2Q)
\]
extends holomorphically through zero by \eqref{eq:center-model},
with \(\widehat H(0,P,Q)=\tau P^2/2-\beta Q/2\).
For \(y=E/x^2\) solve
\begin{equation}\label{eq:qanchor-root}
       \widehat H(x,\mathfrak g,Z+\mathfrak g^4/Z)=y .
\end{equation}
At \(x=y=0\) the larger root is \(Z_+\). Indeed
\(\mathfrak g^4/Z_+=\mathfrak g^2(\tau-\nu_0/2)/(2\beta)\), so
\[
 \beta(Z_++\mathfrak g^4/Z_+)=\tau \mathfrak g^2,\qquad
 -\frac{\beta}{2}(Z_+-\mathfrak g^4/Z_+)=-\mathfrak g\tau_* .
\]
The second expression is \(Z_+\) times the derivative of the
left side of \eqref{eq:qanchor-root} in \(Z\).
This gives a unique analytic root \(Z(x,y)\) near \(Z_+\),
real for real inputs. Take its logarithm real at the center.
The state with this choice of fourth root is
\begin{equation}\label{eq:qanchor-state}
    W_1(E,v)=\exp\big((\log Z(x,y)-2v)/4\big),\qquad
    W_2(E,v)=\mathfrak g\ee^{-v}/W_1(E,v).
\end{equation}

The time variable \(t\) increases in the direction \(-\ii X_H\).
On the energy surface,
\[
  \frac{\dd I}{\dd t}=4H_J(z_1^4-z_2^4),\qquad
  4\tau_*\frac{\dd t}{\dd v}=\ee^v\,\mathcal R(x,y),\qquad
  \mathcal R(x,y)=\frac{-\mathfrak g\tau_*}{H_J(\mathfrak g x,x^2(Z+\mathfrak g^4/Z))(Z-\mathfrak g^4/Z)} .
\]
The denominator at the origin is \(-\mathfrak g\tau_*\), and
\(\mathcal R(0,0)=1\). The action derivative determines the
velocity since both tangent vectors lie in the energy level
and the action derivative on \(-\ii X_H\) is nonzero for \(x\ne0\).

Fix \(C,\rho>0\) and \(0<\alpha<1\) so that in the polydisk
\(\max(|x|,|y|)<\rho\) the preceding root and rate are regular,
\(Z\) avoids the negative ray and zero, and
\[
  |\mathcal R(x,y)-1|\le C\max(|x|,|y|),\qquad
  |\ee^\eta\mathcal R(x,y)-1|\le\tfrac12\quad (|\eta|<\alpha).
\]
Choose \(a_0>1\) so that \(\ee^{1-a_0}\le\rho\).
For \(r=\re v>a_0-1\) and
\(|E|\exp(2\max(r,a_0))<\rho\) set
\begin{equation}\label{eq:qanchor-clock}
 \mathcal C(E,v)=\ee^v+
   \int_{a_0}^v \ee^u
         \bigl(\mathcal R(\ee^{-u},E\ee^{2u})-1\bigr)\,\dd u .
\end{equation}
The straight segment stays in the indicated domain. The integral
defines a holomorphic function respecting conjugation. For
\(r\ge a_0+1,\ |\im v|\le8\), the length of the segment is at
most \(9(r-a_0)\) and the integrand has modulus at most
\(C(1+|E|\exp(3\re u))\). Integration gives
\begin{equation}\label{eq:qanchor-bound}
       \left|\mathcal C(E,v)\ee^{-v}-1\right|
         \le9C\bigl(r\ee^{-r}+|E|\ee^{2r}\bigr).
\end{equation}

Choose \(L\ge a_0+2\) and \(0<\delta\le\rho/9\) so that
\(9C(r\ee^{-r}+\delta)<\alpha/4\) whenever \(r>L\).
The following open set will be used for the upper continuation,
\begin{equation}\label{eq:qanchor-patch}
   \ii t\notin\R_{\le0},\qquad
   4\tau_*|t|>\ee^L,\qquad |E|(4\tau_*|t|)^2<\delta .
\end{equation}
Take \(v_0=\log(4\tau_*)+\log(\ii t)-\ii\pi/2\) with principal
logarithm, so that \(|\im v_0|<8\).
The equation
\[
      \mathcal C(E,v_0+\eta)\ee^{-v_0}=1
\]
has a unique solution with \(|\eta|<\alpha\), depending
holomorphically on \(t,E\). Indeed the entire correction disk
is in the domain of \eqref{eq:qanchor-clock}, since
\(\ee^{2\alpha}<9\). The derivative of the left side differs
from one by at most \(1/2\). The residual at zero is less than
\(\alpha/4\) by \eqref{eq:qanchor-bound}, so subtracting the
residual contracts the closed disk of radius \(\alpha/2\).
The derivative bound gives uniqueness on the larger disk.
Denote the resulting state \(W(E,v_0+\eta)\) by \(W_+(t,E)\).
It has energy \(E\) and satisfies
\(\partial_t W_+=-\ii X_H(W_+)\).

\paragraph{Choice of a common point.}
Recall that \(D(\xi,u)\) is the trajectory from \((1,1)\) at
time \(u\) for the rescaled Hamiltonian
\(\xi^{-4}H(\xi^2 I,\xi^4 J)\), extended at \(\xi=0\).
Then \(\xi D(\xi,u)\) is the original trajectory from
\((\xi,\xi)\) at time \(u/\xi^2\) for \(\xi\ne0\).
Take a positive width \(\kappa\), set \(s=S\varrho\) with
\(S>0\) real, and put
\[
 \begin{split}
      u_\kappa&=\frac{-\ii\mu^2}{2\tau_*}(\kappa/2-h_*),\qquad
      \Delta_\kappa=\ell\kappa/2,\qquad
      \nu_0 u_\kappa=\ii(V-\Delta_\kappa),\\
      \Xi&=\mu s\,D(\mu s,u_\kappa),\qquad
      x_*=\frac{\Xi_1\Xi_2}{\mathfrak g},\qquad Z_*=\frac{\Xi_1^4}{x_*^2}.
 \end{split}
\]
In this argument limits are taken first as
\((S,\varrho)\to(0^+,1)\) and then as \(\kappa\downarrow0\).
In particular any fixed finite list of strict estimates obtained
from these limits holds for every sufficiently small positive
\(\kappa\), then for every sufficiently small \(S>0\) and every
\(\varrho\) in a disk about one, with radius allowed to depend
on \(\kappa\). At fixed small \(\kappa\) the entire segment to
\(u_\kappa\) avoids the pole. Thus \(D(\xi,u_\kappa)\) is
holomorphic for \(\xi\) near zero, and \(\Xi\) has energy \(E(s)\).
Only this fixed-segment continuation is needed as the size vanishes.

Use the three observables of the Jacobi profile at \(\xi=0\),
\[
 \left(\frac{D_1^2+D_2^2}{2},
       \frac{\ii(D_1^2-D_2^2)}{2},D_1D_2\right)
    =(g,bf,h)(\nu_0 u).
\]
Along the imaginary segment both components of $D(0,u)$ are
real by conjugation of the equations. The first is positive. It starts at one,
and a zero would give energy \(-\beta D_2^4/2\le0\) in place
of \(\tau/2-\beta>0\). At the upper pole the three Jacobi
functions \(g,f,h\)
at \(\ii(V-\Delta)\), multiplied by \(\Delta\downarrow0\),
have limits \(1/\sqrt{k},\ii/\sqrt{k},1\), respectively.
Since \(D_1^2=g-\ii bf\)
at \(\xi=0\), the successive limits at \((\mu s,u_\kappa)\) are
\[
       \Delta_\kappa D_1D_2\to1,\qquad
       \Delta_\kappa D_1^2\to(1+b)/\sqrt{k},\qquad
       \arg D_1\to0 .
\]
In particular, since \(\Delta_\kappa=\mu^2\kappa/\mathfrak g\),
\begin{equation}\label{eq:qanchor-limits}
  \frac{x_*}{S^2/\kappa}\longrightarrow1,\qquad
  Z_*\longrightarrow \mathfrak g^2\frac{(1+b)^2}{k}=Z_+,\qquad
  x_*\longrightarrow0,\qquad \frac{E(s)}{x_*^2}\longrightarrow0 .
\end{equation}
For the evaluation of \(Z_+\) use \(2(\tau+2\beta)b=\nu_0\).

Set \(v_*=-\log x_*\) with the principal logarithm.
The equations \(\Xi_1\Xi_2=\mathfrak g x_*\) and \(\Xi_1^4=x_*^2 Z_*\) give
\(\Xi_2^4=x_*^2\mathfrak g^4/Z_*\). Conservation of energy and
\eqref{eq:qanchor-limits} therefore put \(Z_*\) on the
unique branch \eqref{eq:qanchor-root}. To verify the fourth
root itself, the two expressions
\[
       4(\log\mu+\log s+\log D_1(\mu s,u_\kappa)),\qquad
                  \log Z_*-2v_*
\]
have equal exponentials. With principal logarithms both imaginary parts tend to zero by
the preceding argument and \(\arg x_*\to0\). They are therefore
equal. Formula \eqref{eq:qanchor-state} gives \(W(E(s),v_*)=\Xi\),
first in the first coordinate and then by the action in the second.

\paragraph{The matched height and the overlap.}
Define
\[
   t_*=\frac{\mathcal C(E(s),v_*)}{4\tau_*},\qquad
   Y=t_*-\frac{\kappa/2-h_*}{F_s} .
\]
In the same two limits $\re v_*\to\infty$,
$\im v_*\to0$ and $|E(s)|\exp(2\re v_*)\to0$. Thus
\eqref{eq:qanchor-bound} gives
$\mathcal C(E(s),v_*)\ee^{-v_*}\to1$.
Using \eqref{eq:qanchor-limits} now gives
\[
     \frac{F_S t_*}{\kappa}\to\tfrac12,\qquad
     \frac{F_s t_*}{\kappa}\to\tfrac12,\qquad
     |F_s Y-h_*|<\kappa/512 .
\]
The last inequality holds with the choices specified above.
At fixed \(\kappa,S\) this \(Y\) is holomorphic in \(\varrho\)
near one. It respects conjugation, since \(u_\kappa=-\bar u_\kappa\)
and the rescaled flow satisfies
\(D(\bar\xi,-\bar u)=\overline{D(\xi,u)}\). The choices of logarithm
and the real base of \eqref{eq:qanchor-clock} preserve this identity.

For the open convex set
\[
 \mathcal B=\{t\mid |F_S t|<\kappa,\quad
       \re(F_S t)-\im(F_S t)>\kappa/8\}
\]
we have \(t_*\in\mathcal B\), with \(\re t_*>0\).
Every \(t\in\mathcal B\) satisfies \(\kappa/16<|F_S t|\)
and avoids the upper imaginary cut. Hence the moduli at any two
points of \(\mathcal B\) differ by a factor less than sixteen.
As \(4\tau_*|t_*|\to\infty\) and
\(|E(s)|(4\tau_*|t_*|)^2\to0\), this puts
\(\mathcal B\times\{E(s)\}\) in \eqref{eq:qanchor-patch}.

Finally let \(B_*=\mathcal C(E(s),v_*)\ee^{-v_*}\).
At \(t=t_*\) the logarithmic input \(v_0\) is
\(v_*+\log B_*\). Indeed \(\re t_*>0\) and the imaginary
part of this sum tends to zero. The correction
\(\eta=-\log B_*\) lies in the uniqueness disk and solves the
clock equation. Thus
\begin{equation}\label{eq:qanchor-match}
 W_+(t_*,E(s))=\Xi
    =\mu s\,D\left(\mu s,\frac{-\ii\mu^2}{2\tau_*}F_s(t_*-Y)\right).
\end{equation}
The last expression with \(t\) in place of \(t_*\) has velocity
\(-\ii X_H\) wherever defined. Hence equality propagates on
every connected common domain containing \(t_*\).

\guide{The branch at zero energy is
\lean{Corner.Data.polar}. The common point and the estimates
are given by \lean{Corner.Data.moment_eq},
\lean{Corner.Data.moment_mem}, \lean{Corner.Data.bridge_patch},
\lean{Corner.Data.date_analytic}, \lean{Corner.Data.date_mirror}
and \lean{Corner.Data.date_near} in
\file{HenonProof/Definite/Anchor}.}
\subsection{The two continuations on a common time domain}
\label{subsec:definite-join}

We now compare the real column with the logarithmic chart. We
give the details of the domains, since an argument requiring a
diverging scaled height would fail here. Choose
\[
         0<\kappa<1/8,\qquad 4\kappa<h_*,
\]
small enough for the preceding matching estimates. For
$E=E(S)+\lambda_S P=E(s)$, $|P|\le S^{-1}$, put $Y=Y(s)$,
$\xi=F_St$ and
\[
  \mathcal D_+=\bigl\{t\in\C:\ -1/4<\re\xi<h_*+\kappa/2,\quad |\im\xi|<2,\quad
     \re\xi-\min(\im\xi,h_*/2)>\kappa/32\bigr\}.
\]
Consider the trajectory
\begin{equation}\label{eq:q4-domain}
 W_0(t,E)=\mu s\,D\left(\mu s,
              \frac{-\ii\mu^2}{2\tau_*} F_s(t-Y)\right).
\end{equation}
It is single valued and holomorphic on $\mathcal D_+$, with
norm $O(S)$ uniformly. In fact set $\xi'=F_s(t-Y)+h_*$.
By $s/S\to1$ and $|F_sY-h_*|<\kappa/512$, its distance
from $\xi$ is below $\kappa/128$ for small $S$. Consequently
$\xi'$ belongs to the compact set
\[
   -1/2\le\re\xi'\le h_*+\kappa,\qquad |\im\xi'|\le5/2,\qquad
          \re\xi'-\min(\im\xi',h_*/2)\ge\kappa/64 .
\]
The Jacobi argument $-\ii\ell(\xi'-h_*)$ has real part of
modulus at most $5\ell/2<2U$. Whenever this real part vanishes,
$0<\re\xi'<2h_*$, so that the imaginary part has modulus
strictly less than $V$. This puts the whole compact set inside
the domain given by Lemma~\ref{lem:jacobi} after the indicated
change of variable. The short solution and continuation
argument of Section~\ref{subsec:corner-column} gives the
assertion for all small amplitudes. The truncation at $h_*/2$
in the last inequality defining $\mathcal D_+$ leaves room
on the side of the real band even when $h_*$ is small.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[>=Latex,font=\small,ink]
\begin{scope}[x=1cm,y=1cm]
 \fill[mist] (-0.93,-2.45)--(4.26,-2.45)--(4.26,2.45)
       --(2.08,2.45)--(2.08,.80)--(-.93,-.49)--cycle;
 \draw[ink!45] (-.93,-2.45) rectangle (4.26,2.45);
 \draw[ink!70,->] (-1.24,0)--(4.70,0) node[right] {$\re\xi$};
 \draw[ink!70,->] (0,-2.72)--(0,2.83) node[above] {$\im\xi$};
 \draw[teal,thick] (-.93,-.49)--(2.08,.80)--(2.08,2.45);
 \draw[densely dashed,ink!50] (0,.80)--(2.08,.80);
 \node[left] at (0,.80) {$h_*/2$};
 \node[left] at (0,2.3) {$2$};
 \node[left] at (0,-2.3) {$-2$};
 \draw[rust,very thick] (-.93,0)--(0,0);
 \fill[rust] (0,0) circle (2pt);
 \draw[teal,dashed] (0,0) ellipse (.49 and .21);
 \node[teal] at (.82,-.48) {$\mathcal B$};
 \draw[teal,very thick,->] (.18,-2.10)--(.18,-.15);
 \draw[teal,very thick,->] (3.80,-2.10)--(3.80,-.14);
 \draw (3.85,.06)--(3.85,-.06);
 \node[above] at (3.85,.09) {$h_*$};
 \node[teal] at (3.12,1.62) {$\mathcal D_+$};
 \node at (2.0,-3.15) {Scaled time $\xi=F_S t$};
\end{scope}
\begin{scope}[shift={(9.10cm,0cm)}]
 \begin{scope}
   \clip (0,0) circle (2.35);
   \fill[mist] (-3,-3.294)--(3,2.706)--(3,-3.40)--(-3,-3.40)--cycle;
   \draw[teal,thick] (-3,-3.294)--(3,2.706);
 \end{scope}
 \draw[teal,thick] (0,0) circle (2.35);
 \draw[ink!70,->] (-2.60,0)--(2.77,0) node[right] {$\re\eta$};
 \draw[ink!70,->] (0,-2.72)--(0,2.83) node[above] {$\im\eta$};
 \draw[rust,very thick] (0,0)--(0,2.35);
 \fill[rust] (0,0) circle (2pt);
 \node[teal] at (1.28,-1.26) {$\mathcal B$};
 \fill[ink] (1.175,0) circle (2.1pt);
 \node[above] at (1.175,.05) {$1/2$};
 \node[align=center,font=\scriptsize] at (-1.16,1.0)
   {$\re\eta-\im\eta$\\$=1/8$};
 \draw[ink!70,->] (-1.1,.52)--(-.64,-.87);
 \node at (0,-3.15) {Overlap $\eta=\xi/\kappa$};
\end{scope}
\end{tikzpicture}
\caption{The regular domain and its overlap with the outgoing
logarithmic chart. The left panel exaggerates the margins.
The sloping boundary stops at height $h_*/2$ so that the right
part remains available. The red segments indicate the excluded
Jacobi ray on the left and the logarithmic cut on the right.
In the magnified overlap the matching point tends to $1/2$
in the successive limits of \eqref{eq:qanchor-limits}.}
\label{fig:quarter}
\end{figure}

The overlap $\mathcal B$ in Figure~\ref{fig:quarter}, defined in Section~\ref{subsec:quarter-anchor}
is contained in $\mathcal D_+$. The bound $\kappa<h_*/4$ and
$|\xi|<\kappa$ make the minimum equal to $\im\xi$ there.
As $\mathcal B$ is convex, uniqueness along each segment from
$t_*$ gives
\[
             W_0(t,E)=W_+(t,E)\qquad(t\in\mathcal B).
\]
The second path uses the conjugate domain
$\mathcal D_-=\overline{\mathcal D_+}$, where the bar on a
domain denotes reflection across the real axis. The trajectory
satisfies $W_0(\bar t,\bar E)=\overline{W_0(t,E)}$ by the
time reversal of $D$ and the real choice of $Y$. Its continuation
to large times on this side is
$W_-(t,E)=\overline{W_+(\bar t,\bar E)}$. The two continuations
coincide near the positive ray. They use the determinations of
the logarithm reached through the lower and upper half-planes,
respectively.

Here is the relation to the actual starting cells. Put $j=1$,
$d=d_1(s)$ and $G=A^4$. At $t=Y+\ii(w-d)$,
\[
                  W_0(t,E)=B_S(w,P).
\]
For the other path, at $t=Y+\ii(w+d)$ one has
\[
                  W_0(t,E)=L B_S(-w,P).
\]
The latter follows by reversal of the field under $L$ and
$L(1,1)=(1,1)$. Thus $A^{-1}Y_S(w,P)$ and the second
starting state after application of $\Psi$ agree to order
$O(S^m)$ by Lemma~\ref{lem:corner-column} and boundedness of
the local inverse derivative. The last two identifications are
needed only on the overlaps where the times in question are
regular. They follow by substituting the same scaled time, with
uniqueness along the defining segments. They require no
continuation around a pole.

\guide{The compact set and uniform margin appear in
\file{HenonProof/Definite/Region.lean} and
\file{HenonProof/Definite/Uniform.lean}. The equalities on the
common domain and in the starting cell are
\lean{Corner.Data.bridge_state} and
\lean{Corner.Data.station_column} in \file{Flight.lean}.}
\subsection{A primary sequence with height of order \(N\)}
\label{subsec:quarter-primary}

\begin{proposition}\label{prop:q4-primary}
For the return $A$ of Lemma~\ref{lem:center-model}, the input of
Proposition~\ref{prop:primary} exists with $f=A$ and step four.
\end{proposition}

\begin{proof}
We verify the changes to the construction of
Section~\ref{sec:resonance}. The essential estimates are the
following three. The determinant of the time--energy chart
stays nonzero, errors can be made smaller than any prescribed
power by a finite interpolation, and the two limiting curves
have a nonintegral power at infinity. The last property is
needed in distinguishing their images.

\paragraph{Centering.}
Take $N=4p+1$ with $p$ a large even positive integer. Choose the
small positive $S$ by $2d_1(S)=4p$. In fact
\[
       2d_1(s)+1=s^{-2}(b_*+O(s^2)),\qquad
       b_*=\frac{\pi}{2\tau_*}.
\]
The field defining $D$ depends analytically on the square of
the amplitude, by the weights of $I,J$, so $c(u)$ is even by
uniqueness. Thus the equation has a small real solution
$S^2=b_*/N+O(N^{-2})$ by the inverse function theorem.
Use $E_c=E(S)$, $E=E_c+\lambda_S P$ as in
Section~\ref{subsec:corner-column}. Write $d(E)=d_1(s)$ in
this paragraph and put
\[
 \begin{aligned}
     H_N(P)&=\omega(4p-2d(E)),&
     \mathcal V_N&=\omega Y(S),&
     \ell_N(P)&=\omega(Y(S)-Y(s)).
 \end{aligned}
\]
Here $Y(S)$ means the matched height at $P=0$. Differentiation
using $E'(s)=2\tau_*s^3+O(s^5)$ gives
\[
 -2d'(E)=\frac{b_*}{\tau_*s^6}(1+O(s^2)),\qquad
 H_N(0)=0,\quad H_N'(P)=1+O(N^{-1})
\]
on fixed action disks. In particular $\lambda_S\asymp N^{-3}$.
For the fixed choice of $\kappa$, the holomorphic function
$S^2Y(S\varrho)$ is uniformly bounded on a fixed disk about
$\varrho=1$. Thus Cauchy estimates and
$\varrho-1=O(S^2|P|)$ give
\begin{equation}\label{eq:q4-height}
  \mathcal V_N\asymp N,\qquad
  |\ell_N(P)|=O(|P|),\qquad |\ell_N'(P)|=O(1)
                 \quad (|P|\le2\sqrt{\log N}).
\end{equation}
In particular the excess height of the regular column over
$Y(S)$ is bounded below by a positive multiple of $N$.

\paragraph{An exact cell.}
In variables $(w,E)$ the map $Y_S$ of
\eqref{eq:corner-column} has determinant $\sigma$.
For $G=A^4$ its shift error is $O(N^{-m/2})$ on the
column overlap. Apply the construction of \eqref{eq:ray-cut}
with $q=4$, $Y_c=Y(S)$ and $m/2$ in place of $k\gamma$.
To spell out the uniformity, a time trim of fixed size and
an energy trim of order $N^{-3}$ give the same derivative
bounds $O(N^3),O(N^6)$ for first and second derivatives.
The initial inverse differential is $O(N^3)$. The difference
inverse costs $O(N)$ because the entire column has height
$O(N)$. Given $B>12$, $m/2>B+12$ suffices for the
contraction in the ball of radius $N^{-B}$ and the periodic
Jacobian correction. On a trimmed cell we get
\[
   \mathcal C(w+4,E)=G\mathcal C(w,E),\qquad
   \det(\mathcal C_w,\mathcal C_E)=\sigma,\qquad
   \mathcal C-Y_S=O(N^{6-B}).
\]
The cell includes $|\re w|<5/2$, $|\im w|<Y(S)+c_0N$
for some $c_0>0$ and $|P|<3\sqrt{\log N}$. Extend by
$G^{\pm1}$ horizontally. With $Q$ the real angle coordinate
on the cover, set
\[
 \begin{aligned}
  \Phi(Q,P)&=\mathcal C((Q-H_N(P)/2)/\omega,E),\\
  \Phi^u(Q,P)&=\mathcal C(d(E)+Q/\omega,E),\\
  \Phi^s(Q,P)&=A^{-1}\mathcal C(-d(E)+Q/\omega,E).
 \end{aligned}
\]
All three have determinant $\sigma\lambda_S/\omega$.
The shift by $2\pi$ gives $G$ and, by the choice of $p$,
$\Phi^u=G^{p/2}\Phi$ and
$\Phi^s=A^{-1}G^{-p/2}\Phi T_{H_N}$.
It follows that a match $\Phi^u=\Phi^s W$ gives both
laws \eqref{eq:primary-laws}.

\paragraph{The real band.}
For real $P$ bounded and $|\re w|\le C N$ the model
trajectory in the $D$ variables stays bounded on every
fixed scaled time interval. Indeed the limiting quartic
is strictly positive on the real unit circle, and conservation
confines the limiting real solution to a compact level.
Short analytic dependence along a finite subdivision gives the
same bound with uniform complex margins on the scaled interval.
In physical coordinates its size is $O(S)$. In the variables
$z/S$ the derivative of the fourth-step model is
$\id+O(N^{-1})$ on compact sets, since the field starts
in degree three. The defects of the two actual steps in these
variables are $O(S^{m-1})$, also in first derivative on trims,
by interpolation and inversion. Over $O(N)$ steps this costs
$O(NS^{m-1})$ plus a bounded multiple of the starting error
in these units. The estimates hold for prefixes and conjugate
paths as well. This proves the smallness and the exact step
identity along the band. Injectivity on fixed real boxes can
be seen at the crossing, without a global angle coordinate.
For fixed $P$ the derivative of $D$ in time is nonzero at the
limiting crossing, by transversality. Project on a real direction
where this derivative is nonzero. For the exact chart use
this projected model coordinate divided by $S^3$ and the energy
coordinate $(\mathcal H-E_c)/\lambda_S$, both after undoing
$\Psi$. In the model the latter is $P$, the former has a
$w$-derivative bounded away from zero. Its $P$-derivative
is bounded because $\partial_P s=O(S^3)$ and
$\partial_P(s^2(w-d(E)))=O(S^2)$ on fixed boxes.
For the exact chart the errors in both coordinates tend to
zero in $C^1$, by the preceding estimates with Cauchy margins.
If two states agree, the energy component gives
$|\Delta P|\le o(1)(|\Delta w|+|\Delta P|)$. The first
component gives $|\Delta w|\le C|\Delta P|$ by the mean
value theorem, hence both differences vanish. The bounded
shear used in $\Phi$ preserves injectivity on fixed boxes.
\paragraph{From the cell to the two sectors.}
Use $t=Y(s)+\ii Q/\omega$ in the two translates. Move
$w=d(E)+Q/\omega$ and $w=-d(E)+Q/\omega$ to the central
cell by subtracting and adding multiples of four, respectively.
The values are propagated back by $G$ on the first path and
$G^{-1}$ on the second path, with the additional $A^{-1}$
at the second start. In $t$ the moves away from the starting
cells are steps of $+4\ii$ and $-4\ii$. When $|F_S t|$
is small the starting imaginary parts in the $\xi=F_St$
plane are $-\pi/2+o(1)$ and $\pi/2+o(1)$ since
$F_Sd(E)=\pi/2+o(1)$. The starting real parts differ from
$\re\xi$ by $o(1)$. The same statements hold along the
right overlap to the real band if $|\im t|=O(\log^2 N)$.
All these estimates allow $|P|\le 2\sqrt{\log N}$. By
\eqref{eq:q4-height} and the excess height of the cell,
the starts fit whenever
$-\kappa/4\le\re\xi\le h_*+\kappa/4$, decreasing $\kappa$
if necessary. Indeed the untrimmed excess in scaled units is
$1/8+O(\kappa/512)$, and the construction of the cell can
retain, for instance, half this excess.

For $|\re\xi|\le\kappa/4$ follow the first path to
$\im\xi=-\kappa/2+O(1/N)$ and the second to
$\im\xi=\kappa/2+O(1/N)$. They lie in
$\mathcal D_+,\mathcal D_-$ respectively and reach
$\mathcal B$ and its reflection with fixed margins. From
these points use the two logarithmic charts. For
$\kappa/4\le\re\xi\le h_*+\kappa/4$ one may instead go
all the way to $|\im t|=O(\log^2 N)$ on the regular charts,
where the two states have the same model. At intermediate
positive real parts the bridge identity guarantees agreement.
The vertical steps on the logarithmic charts are legitimate
on trims of \eqref{eq:qanchor-patch}. In fact for
$|F_S t|\le\kappa$, the energy product $|E|(4\tau_*|t|)^2$
is $O(\kappa^2)$, uniformly for all small $S$. The lower
modulus restriction on $t$ is fixed. The approach from below
permits the sector $-5\pi/4\le\arg t\le\pi/4$ and the one
from above permits $-\pi/4\le\arg t\le5\pi/4$. These are
strict trims of the logarithm domains, even when a path
crosses the real axis. This gives precisely the geometry
of Figure~\ref{fig:ray}.

We detail the power losses. Put $T=|t|$. On the logarithmic
chart both $|z_1|$ and $|z_2|$ are comparable with $T^{-1/2}$.
Use boxes in $\sqrt{T}z$ with $T$ frozen during a step.
Here the field and its first derivative are $O(T^{-1})$.
The constant in front of $T^{-1}$ may be fixed from the
quartic alone. Indeed the leading bounds on the scaled states
come from $Z_+$ and $\mathfrak g$, by taking the neighborhoods
of the root and of the clock correction small. The rest of
the field is $O_m(T^{-2})$ on any fixed enlargement.
This last bound only affects the threshold for large $T$.
In particular the contribution of $z_2^4$ in the leading
equation was retained in \eqref{eq:qanchor-root}.
Conjugation by $\Psi$ costs a bounded factor upon entering
and leaving the model coordinates. The actual step defect in
scaled coordinates, including its derivative on trims, is
$O_m(T^{(1-m)/2})$. The change of $\sqrt T$ during a step
has factor $1+O(1/T)$. Thus the product estimate
\eqref{eq:ray-product} holds with some $C_5$ independent of
$m$. On regular parts use the $z/S$ estimates of the real
band, which apply on the same fixed enlargements by the
$O(S)$ bound. The models have the exact time step there by
uniqueness along the step, since $\partial_t W_0=-\ii X_H(W_0)$.
A fixed margin at the two transitions absorbs the final
step of either description.

Choose $h_0>1000+10C_5$, $B>h_0+200$, $m/2>B+200$.
For a final modulus $T$, summing the defects over the
dyadic ranges of earlier moduli costs
\[
    C_m T^{(3-m)/2}
       \sum_{i\ge0}2^{i((3-m)/2+C_5)} .
\]
The propagated starting errors are
$O(N^{-h_0}(N/T)^{C_5})$ after the regular part.
As in \eqref{eq:ray-sheets} these estimates hold at every
prefix, so they justify all box restrictions for sufficiently
large lower threshold $T_*$. We have proved on the two
sectors, for $T_*\le T\le c_6 N$ with $c_6$ small,
\[
      X_N^u(t,P)=\Psi W_+(t,E)+O(T^{-h_0}),\qquad
      X_N^s(t,P)=\Psi W_-(t,E)+O(T^{-h_0}),
\]
where $X_N^\iota$ denotes $\Phi^\iota$ at the indicated
$t,P$. On the right, between this range and the real band,
the regular comparison and the common part of the logarithmic
charts give the corresponding estimate with a common model.
For the portion with $c_6N\le T$ and $\re\xi\le\kappa/4$,
the last logarithmic steps cost a bounded factor depending
on $c_6$ by \eqref{eq:ray-product}. Conjugation of the
physical charts supplies the lower half of the real strip.
\paragraph{Nonvanishing and the return.}
On the right the time--energy chart $\Psi W_+(t,E)$ has
determinant $-\ii\sigma$. This follows from the velocity
$-\ii X_H$ and the identity $H=E$ exactly as for the column.
For $E=0$ the bound \eqref{eq:qanchor-bound} gives
$v=v_0+O(\log T/T)$ by the contraction estimate. Consequently
both limiting curves, obtained by extraction on the two
unbounded sectors at $P=0$, have first coordinate after
$\Psi^{-1}$ of the form
\[
       Z_+^{1/4}(4\tau_* t)^{-1/2}
                    (1+O((1+\log T)/T)).
\]
The error from the discrete comparison is absorbed in this
formula. Local uniform convergence can be used throughout,
including derivatives on smaller sectors. After passage to
$Z=t/(4\ii)$ the curves advance by $G$ under $Z\mapsto Z+1$.
Taking the inverse square of the first coordinate and
multiplying by the appropriate constant gives derivative
$1+o(1)$ on the smaller sectors. The path estimate of
Lemma~\ref{lem:opposite} therefore gives injective immersed
ends. The two branches have opposite leading values at the
negative real ray because of the power $-1/2$. Since
$G^{\pm1}$ are entire automorphisms, the lemma excludes a
common image germ. In particular the transverse difference
of the limit curves on the right cannot vanish identically.

For clarity, the remaining estimates in the passage from
\eqref{eq:ray-match} to \eqref{eq:tilted-primary} apply with
$B_N=N^{1/10}$, $\lambda=\lambda_S$ and $V$ there replaced
by $\mathcal V_N$. On the physical strip up to
$\mathcal V_N-B_N/4+3$ the discrepancy is $O(B_N^{-800})$
and the inverse differential is $O(N^3)$. The same unique
near-identity match gives a real $W$ with periodic displacement
$O(N^{-12})$. On the interval
$M\le x=\re(t/4)\le B_N/(2\pi)$ the polar inverses use
disks of radii $c x,c x^{-2}$ in divided time and energy.
Indeed the logarithmic chart allows these disks on the right,
since $E_c=O(N^{-2})$. The state bounds and the nonzero
determinant just computed give derivative and inverse
differential bounds $O(x^2)$ and second derivative bound
$O(x^4)$. Inversion gives errors $O(x^{-800})$ for the
graphs and for the common step, as in
Section~\ref{sec:resonance}. The preceding nonvanishing
argument gives the fixed interior lower bound on this
interval. At the far end $O(B_N^{-800})=o(\lambda_S)$.
These are the inputs to the polynomial extraction in
Section~\ref{sub:polynomial-signal}.

Use the shear $\Theta=Q+\ii\ell_N(P)$, so that
$t/4=Y(S)/4+\ii\Theta/(2\pi)$. The two matches agree for
$B_N/2\le\mathcal V_N-\im\Theta\le2B_N/3$ by uniqueness
in the same local inverse. The shear and its derivative on
fixed action disks are bounded by \eqref{eq:q4-height}.
With the normalization $\rho$ of \eqref{eq:normalized-signal}
the resulting small scale is
$\eps=\exp(2\pi M-\mathcal V_N)/\rho$.
Here $\lambda_S\le C\rho$ and
$\mathcal V_N\ge c N$ for some $c>0$, so
$N^j\eps\to0$ for every fixed $j$. The match has a
nonzero polynomial in $\eps\exp(-\ii\Theta)$ on the entire
required tilted collar. This proves the proposition.
\end{proof}

\begin{corollary}\label{cor:q4-mark}
For every $n\ge8$ the trace-zero mark at $X_n$ has the
local assertion of Definition~\ref{def:robust}, including both
signs and all sampled subcycles.
\end{corollary}

\begin{proof}
Proposition~\ref{prop:centersign} supplies the hypotheses of
Lemma~\ref{lem:center-model}. The last proposition and
Proposition~\ref{prop:primary} yield point returns of the
centered forward map at zero. Undo the translation. The
involution $(X,Y)\mapsto(X,a-X^2-Y)$ reverses $H_a$ and
fixes the chosen initial site, hence gives point returns
there for the inverse iterate. The return has trace zero
and determinant one. The sampling and puncture arguments of
Section~\ref{sec:transport} now give the assertion. For a
listed period the actual successful set of this mark in
the window thus contains $X_n$.
\end{proof}

\guide{The finite-order choice and construction of the primary
sequence are in \lean{Corner.source_from_models} and
\lean{Corner.primary_models}, under
\lean{RobustPositiveEntropy.Core.Seeds}. The common construction
in \file{HenonLocal/Travel/} uses a height bounded below by a
positive multiple of $N$. Its time domain is defined in
\file{Travel/Match/Bridge.lean}. The physical conclusions are
\lean{Henon.Locus.zero_returns}, \lean{Henon.Locus.trace_zero}
and \lean{Henon.Paper.trace_zero_windows}. The simultaneous
application to T5 and T6 appears in
\lean{Henon.Paper.windows_joint}.}

\section{The upper endpoint and topological entropy}
\label{sec:top}

Write $h(a)$ for the topological entropy of $H_a$ extended by its fixed
point at infinity to the one-point compactification of $\R^2$.
This extension is a homeomorphism since $H_a$ is a homeomorphism of the
plane. In this section we prove the following precise version of the
identification used in A5.

\begin{theorem}\label{thm:ray}
For $\TopA=\sup\bE$, where $\bE$ is the set of parameters with a real
elliptic orbit, we have
\[
 h(a)\le\log 2,\qquad
 \{a\in\R:h(a)=\log 2\}=[\TopA,\infty).
\]
Consequently $a_*=\TopA$ and
\[
             5.699310786700272009740 < a_* < 5.699310786700272009742 .
\]
\end{theorem}

\guide{The independent comparison is \lean{Henon.Paper.upper_endpoint}.
The proof uses the modules \file{HenonProof/Topological},
\file{HenonProof/Pruning} and \file{HenonProof/AtLimit}.
The two numerical tests are described in Appendix~\ref{sec:certificates}.}

The half-line of maximal entropy also follows from the work of Arai
and Ishii~\cite{AI}. The change of coordinates $(X,Y)\mapsto(-Y,-X)$
gives their map $(x,y)\mapsto(x^2-a-y,x)$ at $b=1$.
We give a direct proof that locates the boundary at the supremum of
the elliptic parameters. The key step is to count real solutions of a
two-point boundary problem. Below $\TopA$ we can discard a fixed fraction
of the \emph{complex} solutions repeatedly, once for each of a collection
of disjoint blocks. Multiple roots are allowed.

\subsection{From intersections to entropy}

For $x_0=x$, $x_1=v$, write
\begin{equation}\label{eq:shoot}
      x_{i+1}=a-x_i^2-x_{i-1},\qquad
      H_a^i(x,v)=(x_i,x_{i+1}).
\end{equation}
For $d\ge1$, let $N_a(x,y,d)$ be the number of real $v$ with $x_d=y$.
If, for a fixed $r\ge1$ and every $L>0$, there is a $C_L>0$ such that
\begin{equation}\label{eq:cin}
       N_a(x,y,d)\le C_L r^d \qquad (|x|,|y|\le L,\ d\ge1),
\end{equation}
then $h(a)\le\log r$. In particular the degree $2^{d-1}$ in $v$ gives
$h(a)\le\log 2$.

Here is a proof of the implication, including the treatment of infinity.
Fix an entourage $U$ of the diagonal of the compactification.
Each pair outside $\Int U$ has a finite member, say $z$, and the other
member is outside a closed disk about $z$ of some radius $4s>0$.
The condition that the first member be in the open $s$-disk and the
other outside the closed $4s$-disk, with the order chosen for the pair,
gives an open cover of that compact complement. Take a finite
subcover, adding one disk if the complement is empty. For each disk
put cuts on both sides of each coordinate of its center, at distances
strictly between $s$ and $2s$. Matching all strict
comparisons in the two coordinates forces a pair of finite points to
belong to $U$. The choices allow us to avoid any finite list of
coordinates while keeping both the number of cuts and their absolute
values bounded independently of the list.

Fix $m\ge1$ and take a finite dynamical net, meaning a finite set
of sites with pairwise disjoint dynamical $U$-balls for the first $m$
states. Choose the cuts to avoid all coordinates of these states at
the finite sites, omitting infinity for now. Use the same list of
$s_0\ge1$ distinct cuts in both coordinates and take $L>0$ bounding
their absolute values. Both $s_0$ and $L$ can be fixed in advance.
It suffices to count strict sign patterns of the $M=(m+1)s_0$
levels $x_i-c$, $0\le i\le m$, since sites with the same pattern
lie in each other's dynamical $U$-balls. Each zero curve is a line
parametrized by $v\mapsto H_a^{-i}(c,v)$. Two such curves meet in at most
$N=\lfloor C_L r^m\rfloor$ points by \eqref{eq:cin}, or are disjoint if
their times agree.

Remove all pairwise intersections from the plane. The remainder is
connected, and the open region for any realized strict pattern is a
proper subset, since each line has points left. At a relative frontier
point exactly one level vanishes. On its line, the interval of the
parameter between consecutive deleted points, allowing the two unbounded
intervals, fixes every other sign. The line, the index of that interval
and one extra bit therefore specify the pattern. This gives at most
$2M(1+(M-1)N)$ possibilities. Restoring infinity adds at most one.
The polynomial factors have zero exponential growth. Taking the supremum
over entourages in the net formula for cover entropy proves the assertion.

\subsection{A counting lemma for a missing block}
\label{subsec:blocks}

For a variable real parameter $b$ put $R_b=1+\sqrt{1+|b|}$.
A segment of length $m$ will mean $m$ consecutive \emph{complex}
positions, satisfying \eqref{eq:shoot} at their interior indices with
parameter $b$, each of modulus at most $R_b+10^{-3}$.

\begin{lemma}\label{lem:missing}
Fix $a$. Let $I$ be a real interval containing $a$ and all
$\sigma/t^2$ for sufficiently small $t>0$, where $\sigma=1$ or $-1$.
Suppose there is a test on $m\ge1$ positions with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At every segment for $b\in I$, the truth value is locally constant
in the parameter and positions.
\item No real segment at $a$ passes the test.
\item Fix $p^2=\sigma$. There is a word $w$ of length $m$ over
$\{p,-p\}$ such that whenever $t x_j(t)\to w_j$ for its $m$ positions,
the test at $\sigma/t^2$ passes for all sufficiently small $t>0$.
\end{enumerate}
Then \eqref{eq:cin} holds for some $1\le r<2$.
\end{lemma}

\begin{proof}
The case $d=1$ has exactly one root. For $d\ge2$ take $n=d-1$
interior positions between the prescribed $x,y$.
The boundary equation in the initial free position is monic up to a
sign and has degree $2^n$. Work with all its complex roots including
multiplicities. Every trajectory has modulus at most $\max(L,R_b)$
by applying $|x_i|^2\le |b|+|x_{i-1}|+|x_{i+1}|$ at a maximum.
At distance at least $j$ from either end the bound improves to
\[
        R_b+\max(0,L-j/1000)+1/1000 .
\]
Indeed an excess $u>10^{-3}$ over $R_b$ forces an excess of at least
$2u$ at one neighbor, since $R_b^2=|b|+2R_b$ and $R_b\ge2$.
This proves the bound by induction.

Choose an integer $M_0>1000L$. After setting aside $M_0$ entries on
each end use $k=\lfloor\max(0,n-2M_0)/m\rfloor$ disjoint consecutive
blocks of length $m$. Count, with multiplicities, the roots for which
\emph{none} of these blocks passes. This count is constant on $I$.
For clarity, at a fixed $b$ all ordered lists of the roots at nearby
parameters lie in a common compact product of disks. A list that is
not a factorization at $b$ fails, at some evaluation point, the
identity of the monic polynomial with the product of its linear
factors. This inequality persists locally. At a list that is a
factorization, each entry has locally constant tests by (i) and
continuity of finite trajectories. Since the count is independent
of the ordering, compactness gives local constancy in the parameter.
Connectedness gives constancy. This argument still works at a collision.

At $b=\sigma/t^2$ put $X_i=t x_i$. The scaled equations are
\[
 X_i^2+t(X_{i-1}+X_{i+1})=\sigma,\qquad X_0=tx,\quad X_{n+1}=ty .
\]
At zero each of the $2^n$ words in $\{p,-p\}$ gives a solution with
invertible diagonal derivative. The implicit function theorem continues
all of them simultaneously for small $t>0$. They give distinct roots
since the first free position determines the rest, so this exhausts the
degree. By (iii) each tested block excludes at least the word $w$.
At $a$ every real root is counted by (ii), whence
\[
 N_a(x,y,d)\le (2^m-1)^k2^{n-mk}
      \le 2^{2M_0+m}r^d
\]
for $1\le r<2$ chosen so that $r^m\ge2^m-1$. The choice of $r$ is
independent of $L$.
\end{proof}
\subsection{Above a quarter}

Suppose $1/4\le a<\TopA$. Choose a fold $A_n>a$ from
Section~\ref{sec:windows} with $n\ge8$. On $I=[1/4,\infty)$ use
$m=2n+5$ positions, numbered from $-n-2$ to $n+2$. Require positive
real parts at $-1,1$ and negative real parts at distances $2$ through $n$
from zero. There is no test at the center or at the two outermost sites
on each side. This test contains the limiting word at $+\infty$ with
plus signs just at $-1,1$.

We check local constancy by proving that weak signs force strict signs
on every segment. An imaginary-axis site $z=\ii t$ with both neighbors
of nonpositive real part is impossible, by the real part of its equation.
The only other contacts to check are at distances $1,2,n$ from
zero. Each has four consecutive sites of nonpositive real part on
one side and at least two further sites $e,f$ on the other.
Write $u,v,w$ for the negatives of the real parts of the first three on
the controlled side. The equations imply
\[
 u^2\ge b+v,\qquad v^2\ge b+u+w,\qquad w^2\ge b+v .
\]
The smaller $l$ of $u,v$ satisfies $l^2\ge1/4+l$, so $l\ge6/5$.
Substituting back gives
$w\ge6/5$, $v\ge8/5$ and $u\ge27/20$. Now
\[
 \re e\ge b+t^2+27/20,\qquad
 |e|^2\le b+|t|+R_b+10^{-3}.
\]
These inequalities contradict $R_b\le2+b/2$ and
$|t|\le 2t^2+1/8$, as one sees by bounding
$(\re e)^2\ge (16/5)\re e-64/25$. This excludes every contact.

At $a$ suppose a real segment passes. Put $y=x_0$ and follow the
side $u_i$ with the smaller positive first neighbor $p=u_1$.
Then $2p\le a-y^2$ and $u_2,\ldots,u_n<0$.
For $a\le3$ the preceding three inequalities hold for
$-u_3,-u_4,-u_5$ because $u_2,u_6<0$. They give $-u_3\ge27/20$.
Hence $u_2^2=a-p-u_3>1$ and
\[
        a-y+1\le p^2\le a^2/4\le3a/4 .
\]
This implies $y\ge1+a/4>\sqrt a$, a contradiction.

For $a\ge3$, we have $p^2\ge a-\sqrt a>1$, and $-u_i\ge3/2$ for
$2\le i\le n-2$. At site $2$ use $u_2^2\ge a/2+\sqrt a$ and at
the other sites use the two negative neighbors. Project $y$ to the
nearest $z\in[0,1/2]$. Then $y^2-z^2\ge\max(0,y-z)$.
Let $X$ be the exterior solution at $A_n$ with both endpoints $z$,
and set $s=(A_n-a)/2>0$. The minimum property of the fold yields
\[
       X_1-p\ge s+(y^2-z^2)/2,\qquad X_1+p\ge7/2 .
\]
Thus $e_i=u_i-X_i$ satisfies $e_1\le-s$ and
$e_2=X_1^2-p^2-2s+z-y\ge3s/2$.
For $2\le i\le n-2$,
\[
        e_{i+1}=-(u_i+X_i)e_i-e_{i-1}-2s,\qquad
        -(u_i+X_i)\ge7/2 .
\]
If $e_{i-1}\le e_i$ and $e_i\ge3s/2$, then
$e_{i+1}\ge(5/2)e_i-2s\ge e_i$. Thus $e_{n-1}>0$,
contradicting $u_{n-1}<0<X_{n-1}$.
This proves all three conditions of Lemma~\ref{lem:missing}.

\subsection{At and below a quarter}

For $I=(-\infty,1/4]$ there is a different test, based on the complex
two-cycle
\[
      p=1+\ii s,\quad s=\sqrt{3-b},\quad
      p^2+2\bar p=b,\quad D=|p|=\sqrt{4-b}\ge1.936 .
\]
Use a segment of length $18$. Leave three sites at each end free
and put disks about alternating centers $p,\bar p$ at the other twelve
sites. The radii in units of $D$, read inward from either end, are
\[
             1.2,\quad .48,\quad .20,\quad .09,\quad .04,\quad .04 .
\]
At the first disk on each side also require positive projection on its
center. Use strict inequalities throughout. No real segment can enter
the second disk because $s>.48D$. At $b=-1/t^2$, the scaled centers
$t p,t\bar p$ tend to $\ii,-\ii$, so the alternating word passes in
the sense of Lemma~\ref{lem:missing}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.735cm,y=0.69cm]
  \draw[gray!55] (0,0)--(17,0);
  \foreach \j in {0,1,2,15,16,17} {
    \draw[fill=white,gray] (\j,0) circle (2.5pt);
  }
  \foreach \j in {3,5,7,9,11,13} {
    \fill[teal] (\j,0) circle (3pt);
    \node[above,teal,font=\small] at (\j,0.12) {$p$};
  }
  \foreach \j in {4,6,8,10,12,14} {
    \fill[rust] (\j,0) circle (3pt);
    \node[above,rust,font=\small] at (\j,0.12) {$\bar p$};
  }
  \foreach \j/\v in {0/g,1/f,2/e,3/z,4/u,5/v,6/w} {
    \node[below] at (\j,-0.12) {$\v$};
  }
  \draw[teal,thick,-{Stealth}] (3,1.2)--(8,1.2);
  \draw[rust,thick,-{Stealth}] (14,1.2)--(9,1.2);
  \draw[dashed,gray] (8.5,-.8)--(8.5,1.5);
  \draw[ink,rounded corners] (2.64,-.72) rectangle (3.36,.86);
  \draw[ink,rounded corners] (13.64,-.72) rectangle (14.36,.86);
\end{tikzpicture}
\caption{The alternating test. The two framed sites carry an additional
projection inequality. At a diameter contact at $z$, two equations on
the right bound $u$, forcing escape at $e$, $f$ or $g$ on the left.
Reversal and conjugation treat the other end.}
\label{fig:pruning}
\end{figure}

We verify that weak inequalities force strict ones. If a disk of
relative radius $\beta$ has neighboring radii $\alpha,\gamma$, a
boundary contact implies, upon subtracting the two-cycle equation,
\[
           \beta(2-\beta)D\le\alpha+\gamma .
\]
For $\beta=.48,.20,.09,.04$ the respective upper bounds on
$\alpha+\gamma$ are $1.40,.57,.24,.13$, all less than
$\beta(2-\beta)\cdot1.936$. This covers the two middle disks too.
At the first disk let the position be $z$. Weak projection gives
$|z+p|\ge|z-p|$. A contact with the circle would imply, using
$R_b\le2+|b|/2$ and $b\le1/4$,
\[
 1.44D^2\le R_b+.001+1.48D\le D^2/2+.251+1.48D,
\]
which is impossible for $D\ge1.936$.

It remains to rule out contact with the diameter $\re(\bar p z)=0$.
Write $z=\ii t p$. The radius bound gives $|t|\le .665$.
With the notation of Figure~\ref{fig:pruning},
\[
      D^2\le |p^2-z^2|\le R_b+.001+1.48D\le1.001+2.48D .
\]
Thus $D<3$ and $(s,t)\in[1.658,2.830]\times[-.665,.665]$.
The following finite certificate excludes the entire rectangle.
It evaluates two residuals before iterating the outer sites, to keep
the uncertainty in $u$ small.

For each subrectangle the certificate supplies two complex rational
numbers $X,Y$, upper bounds $r_1,r_2$ on
\[
        |X^2+z+Y-b|,\qquad |Y^2+X+\bar p-b|,
\]
and numbers $L_1,L_2\ge1$ with
\[
 L_1+.48D\le|X+\bar p|,\qquad L_2+.20D\le|Y+p|.
\]
Subtracting the equations at $u,v$ shows that
\[
 L_1|u-X|\le r_1+|v-Y|,\qquad
 L_2|v-Y|\le r_2+|u-X|+.09D .
\]
The recorded $\eps,\eta$ satisfy
$r_1+\eta<L_1\eps$ and $r_2+\eps+.09D\le L_2\eta$.
If $|u-X|>\eps$, then $|v-Y|-\eta>|u-X|-\eps>0$, contradicting
the second inequality. Use the coordinate box of radius $\eps$
about $X$ to enclose $u$ and evaluate
\[
        e=b-z^2-u,\qquad f=b-e^2-z,\qquad g=b-f^2-e .
\]
A recorded choice of one of these positions has modulus strictly
greater than a certified upper bound for $R_b+.001$.

The data are a binary subdivision tree with 158 leaves in
\file{HenonProof/Pruning/Diameter.lean}. Each interval endpoint is
an integer in units of $10^{-7}$. Squared moduli use the coordinate
distances to zero for lower bounds and the larger absolute endpoint
for upper bounds. The comparisons use outward rounding and integer
products. The subdivision lemma checks coverage even along common
edges. The declaration \lean{Henon.Topological.Pruning.Region.passed}
evaluates the tree by kernel reduction. The separate lemma
\lean{Region.terminal} uses the inequalities above to turn that evaluation
into the asserted strictness on complex segments.

The two tests now give $h(a)<\log 2$ for every $a<\TopA$.
The estimates do not give a uniform deficit as $a$ approaches the
boundary.
\subsection{Full entropy above the boundary}

For $\TopA<a\le16$ let $A=\min(a,6)$ and $d=(A-\TopA)/5$.
Recall the forbidden-cut criterion and the comparison of exterior
words from Section~\ref{sec:windows}. Take $n$ so large that
$5120\ee^6\rho(A)^n<d$. At the critical coordinate $h_n$ of
the $n$th fold,
\[
 G_n(A,h_n)\le-\tfrac25(A-A_n)<-2d .
\]
This holds on an interval about $h_n$. A crossing of any of those
coordinates by a periodic orbit at a parameter in $[A,16]$ contradicts
the exterior comparison, applied in the direction with the larger
first neighbor. Thus the interval gives an actual gap in the periodic
coordinates. By the cut criterion each strict binary word of each
length occurs, including words of smaller least period. For $a\ge16$
the signed-root contraction gives the same conclusion directly with
cut zero and all absolute coordinates at least $2$.

Fix the parameter. All these periodic points are in a common compact
ball. There is an entourage on the compactification whose pairs in
the ball have horizontal difference smaller than the gap. Select one
site per word of length $m$. A differing letter separates two sites
in their first $m$ states. After refining to a symmetric entourage
whose square is contained in the chosen one, this gives a dynamical
net of $2^m$ sites. Cyclic shifts with different words count separately.
Thus $h(a)=\log 2$ for $a>\TopA$.

\subsection{Attainment at the boundary}

A gap uniform over all periods is unnecessary. First let $n$ tend
to infinity through a subsequence on which $h_n\to c\in[1/12,1/3]$.
Since $A_n\to\TopA$, continuity of every fixed iterate yields a forward
orbit of positions
\[
     X_0=c,\qquad X_1=(\TopA-c^2)/2\ge5/2,\qquad X_i\le-2\quad(i\ge2).
\]
For each fixed $i$ the fold positions also satisfy the uniform bound
$|x_i|\le R(A_n)$, so this forward orbit is bounded. It extends by
reflection $X_{-i}=X_i$ since $c^2+2X_1=\TopA$.
We claim that any two-sided bounded orbit through the vertical line
$x_0=c$ at $a\ge\TopA$ must have $a=\TopA$ and start at $(c,X_1)$.
Read its positions $u_i$ in the direction with larger first neighbor,
so $u_1\ge(a-c^2)/2$. Put
\[
       s=(a-\TopA)/2,\qquad e_i=X_i-u_i-s .
\]
Unless $s=0$ and $u_1=X_1$, we have $e_1\le0$ and
$e_2=u_1^2-X_1^2-3s>0$. At $i\ge2$,
\[
 e_{i+1}=-2X_i e_i-e_{i-1}+(u_i-X_i)^2+(-2X_i-4)s .
\]
Hence $e_{i+1}\ge4e_i-e_{i-1}$ whenever $e_i\ge0$ there. This gives
$e_{j+2}\ge(j+1)e_2$ for every $j\ge0$, impossible. In the remaining
case the two neighbors coincide, proving the claim.

The special point cannot be periodic by the negative tail. In
particular $c$ is a forbidden periodic cut throughout $[\TopA,16]$.
All strict words occur at $\TopA$. Consider the compact set of sites
whose full orbits stay in the closed ball of radius $12$ about zero,
which includes all periodic sites at $\TopA$. For each integer $K\ge1$
there is a $\delta_K>0$ such that on this set
\begin{equation}\label{eq:right}
  x_j\ge c\text{ for some }2\le j\le K+2
       \quad\Longrightarrow\quad |x_0-c|\ge\delta_K .
\end{equation}
Indeed the condition on the left is closed and excludes the unique
site of the set on the cut.

Take periodic words of length $m+K+2$. In the first $m$ letters keep
the first $K$ bits free in every complete block of length $K+1$.
Prescribe a right visit at all other dates, including the final
padding. For each $0\le i<m$ the dates from $i+2$ through $i+K+2$
lie in the word and include one congruent to $K$ modulo $K+1$.
This is a prescribed right visit.
Using \eqref{eq:right} in the preceding net argument gives one
entourage, for fixed $K$ and every $m$, with at least
\[
                      2^{K\floor{m/(K+1)}}
\]
distinct separated sites. For every $1\le r<2$ take $K$ so large
that $r^{K+1}\le2^K$. The count is at least $r^m/r^{K+1}$.
Taking $r\uparrow2$ proves $h(\TopA)=\log2$ and completes the
dynamical part of Theorem~\ref{thm:ray}.

\subsection{What the interval results leave open}

The following observation uses two published theorems and is separate
from the Lean claims. In particular, A2 must allow parameters with
no elliptic orbit. In the interval
\[
                   [5.1904296875,\ 5.53662109375]
                     \ \subset\ (a_\infty,\TopA)
\]
the chain recurrent set is uniformly hyperbolic by
Arai~\cite[Theorem~1.2]{Arai}. The swap $(X,Y)\mapsto(Y,X)$
turns our map into $(x,y)\mapsto(a-x^2-y,x)$, the convention
$b=-1$ of that theorem. This excludes elliptic periodic points.

It also excludes a compact invariant set $E$ of positive area.
Indeed the support of normalized area on $E$ is compact and invariant
and has positive area. Recurrent points are dense in it by recurrence
on a countable base. A sufficiently close recurrent point and a late
return to its neighborhood give arbitrarily small chains from each
support point back to itself. Thus the support lies in the chain
recurrent set.
Choose $M$ with $E\subset(-M,M)^2$ and a period $P>4(M+1)$.
On the square torus of side $P$ compose the quarter-turn
$(X,Y)\mapsto(Y,-X)$ with $(u,v)\mapsto(u,v+\psi(u))$, using a
$P$-periodic smooth cutoff $\psi$ equal to $a-u^2$ on $[-M,M]$ and
vanishing outside $(-M-1,M+1)$ in the fundamental interval. This
preserves area and exactly realizes the dynamics and derivatives
near the support. Projection is injective on $(-M,M)^2$. The image
of the support would be a proper closed hyperbolic invariant set of
positive area on a compact connected surface,
contrary to Xia~\cite[Theorem~1.2]{Xia}. A compact of positive area
invariant under a nonzero power would give one for $H_a$ by taking
a finite union of images. The observation concerns positive area,
and leaves the possibility of singular invariant measures open.

\section{A uniform test throughout a quadratic interval}
\label{sec:scale}

A width estimate by itself gives no uniform lower bound for the
area or entropy of a perturbation. A different use of the long orbit
gives a result at a single, prescribed spatial scale. Put
\[
 R_*=1+\sqrt{1+a_*},\qquad
 \Lambda=R_*+\sqrt{R_*^2-1},\qquad \rho_*=\Lambda^{-1}.
\]
In this section $k=1$ in the sampling convention of
Section~\ref{subsec:tests}.

\begin{theorem}\label{thm:scale}
For every $0<\theta<\rho_*$ there are positive constants
$W,R,\delta,c,d_0$ with the following property for all sufficiently
small $\eps>0$. There are a single-center sweep $[A_n,W_n]$ and
a closed interval $J$ such that
\[
 J\subset(A_n,W_n),\qquad [A_n,W_n]\subset
 (a_*-\eps,a_*-\theta\eps),\qquad |J|\ge W\eps^2,\qquad
 n\asymp \log(1/\eps).
\]
At every $a\in J$, let $O_a$ be the marked elliptic orbit of this sweep.
Take $K=K_{R\eps}(O_a)$ and $U=V_{R\eps}(O_a)$. For either sign and
each of our regularity classes, if $g$ is a perturbation on $K$ with
$\norm{g-H_a^{\pm1}}_{Z(K)}<\delta\eps^2$, then $g$ has an entropy
witness $E\subset U$ with floor $c\eps^3$ and
\[
          |E|>nc\eps^3,\qquad I_g(E)>c\eps^3,\qquad
                    h_{\mu_E}(g)>d_0/n .
\]
\end{theorem}

Here and below the bounds in $\asymp$ are by positive constants
uniform in the small parameter. The spatial scale $R\eps$ is common
to all parameters in $J$, including its endpoints. No turn on this
interval has to be discarded.

\subsection{Freezing the word at the right endpoint}

Write $w=W_n$, $y=x_0=x_n$, $p=x_1=x_{n-1}$ for the symmetric word
at $w$. Work at the site $(p,y)$, so the second coordinate at time $i$
equals $x_i$. Write $\xi_i=(x_{i-1},x_i)$, with $\xi_0=(p,y)$.
The interior indices are $1,\ldots,n-1$. Use the tridiagonal operator
\[
       (J_x v)_i=-2x_i v_i-v_{i-1}-v_{i+1}.
\]
Take the solution $q$ of $J_xq=0$ with $q_0=0,q_1=1$. Define
\[
 d=q_n^{-1},\qquad s_i=dq_i,\qquad r_i=s_{n-i}.
\]
The exterior estimates of Section~\ref{sec:windows} give $d>0$,
$|x_i|\ge2$ in the interior, $n\ge8$ and
\begin{equation}\label{eq:scale-columns}
 |s_i|\le3^{i-n},\qquad |r_i|\le3^{-i},\qquad
     2(y+r_1)=2d .
\end{equation}
Indeed the recurrence gives $|q_{i+1}|\ge3|q_i|$ starting at $i=1$.
The last equality uses the trace $-2$ and the equal-end response
$r+s$, whose first entry is $r_1+d$. Thus $\sum|r_i|,\sum|s_i|\le1/2$
and $\sum|r_i s_i|\le n3^{-n}$, where unqualified sums in this section
run over the interior.
The two boundary identities for any $v_0=v_n=0$ are
\begin{equation}\label{eq:project}
             v_1=\sum r_i(J_xv)_i,\qquad
             v_{n-1}=\sum s_i(J_xv)_i .
\end{equation}
They follow by subtracting the homogeneous equations times $v_i$ and
telescoping. In particular no large transfer matrix is applied to
a perturbation.

Consider the numbers
\[
 M=\sum r_i^3=\sum s_i^3,\qquad
 \lambda=1+2M,\qquad t=d/\lambda .
\]
The bounds $|M|\le1/8$ and $1/2\le\lambda\le2$ follow from
\eqref{eq:scale-columns}. On the test disk
$Q=K_{1/10}(\{(1,1)\})$, use centered variables $(1+X,1+Y)$.
The chart is the globally invertible triangular map
\begin{equation}\label{eq:frozen}
 P(1+X,1+Y)=
   (p+t r_1Y+t^2 M Y^2+dtX,\ y+tY),\qquad \det\diff P=dt^2 .
\end{equation}
The same $P$ will serve all of $J$. Take $L=\id$ for the positive
sign and $L(X,Y)=(Y,X)$ for the negative sign. In either case
$LH_a^{\pm1}L=H_a$ for the chosen sign. Define $e=LgL-H_w$.
The isometry $L$ preserves area, all the indicated norms and
the set of sites of the symmetric word.

\begin{lemma}\label{lem:frozennorm}
Given $\eta>0$, there are $B,\alpha,\tau>0$ independent of the word
such that if $0<t\le\tau$ and $n3^{-n}\le\tau$, the following holds.
Assume that $g$ satisfies the perturbation hypotheses on a compact
containing the closed balls of radius $Bt$ about $L\xi_i$, $0\le i<n$,
with both the norm of the perturbation and $|w-a|$ at most $\alpha d^2$.
Then
\[
      F=P^{-1}Lg^nLP,\qquad
      \norm{F-H_3}_{C^{11,1}(Q)}<\eta .
\]
All levels $g^iLP(Q)$ lie in the corresponding closed balls up to
time $n$, and those for $0\le i<n$ are pairwise disjoint.
\end{lemma}

\subsection{A boundary equation for the actual iterates}

We prove Lemma~\ref{lem:frozennorm}. Insert a parameter $h\in[0,1]$,
replace $X,Y$ by $hX,hY$ in \eqref{eq:frozen} and iterate
$H_w+he$. For the calculation below $X,Y$ denote the already
multiplied variables. The resulting point at time $i$ is written
\[
      \xi_i+tV_i,\qquad V_i=(Q_i,U_i),\qquad Z=U_n,\qquad
      (A_i,B_i)=h\,e(\xi_i+tV_i)/t^2\quad(i<n).
\]
The intermediate maps need not preserve area. Direct substitution
gives
\begin{align*}
 Q_0&=r_1Y+tMY^2+dX, & U_0&=Y,\\
 Q_{i+1}&=U_i+tA_i, &
 -2x_iU_i-Q_i-U_{i+1}&=t(U_i^2-B_i).
\end{align*}
Set $D_i=U_i-r_iY-s_iZ$. It vanishes at both ends, and
\begin{equation}\label{eq:forced}
      (J_x D)_i=tF_i,\qquad F_i=U_i^2+A_{i-1}-B_i.
\end{equation}
For a column $v$ and an end value $T$ set
$\mathcal R(v,T)=\sum v_i(F_i-v_i^2T^2)$.
Writing $(1+X',1+Z)=P^{-1}(\xi_n+tV_n)$ gives the exact identities
\begin{align}
  \lambda(Z+X+2Y+Y^2)&=B_0-\mathcal R(r,Y),\label{eq:edge-left}\\
  \lambda(X'-Y)&=\mathcal R(s,Z)+A_{n-1}.\label{eq:edge-right}
\end{align}
For the first, substitute $U_1=r_1Y+dZ+D_1$ into the equation at
$i=0$ and use \eqref{eq:project} and \eqref{eq:scale-columns}.
The term $MY^2$ comes once from the chart and once from the sum.
For the second, insert $U_{n-1}=dY+r_1Z+D_{n-1}$ in $Q_n$, and subtract
$r_1Z+tMZ^2$ before dividing by $d$. These cancellations explain
the quadratic term in the chart. In centered variables $H_3$ is
$(Y,-X-2Y-Y^2)$. Thus we have estimates to make on two boundary
errors, including their highest Lipschitz quotients.
\subsection{Two-point estimates and continuation}

For two fixed points $u,v\in Q$ and any function $f$ defined near
them, write $[f]_j$ for the maximum, over $0\le i\le j$, of
\[
 \norm{\diff^i f(u)},\quad \norm{\diff^i f(v)},\quad
 \frac{\norm{\diff^i f(u)-\diff^i f(v)}}{\norm{u-v}} .
\]
Use zero for the last expression when $u=v$. The same convention is
used at any pair of image points. This controls all Lipschitz
quotients needed in a composition, with no convexity requirement on
the image of a map. The product bound for evaluation by a continuous
bilinear map of norm one is
$[fg]_j\le2^{j+1}[f]_j[g]_j$. At order zero subtract the two
products and at the next order use the two terms of the product
rule. By the chain rule, if $[G]_j\le b$, then
\[
 [f\circ G]_j\le C_j(b)[f]_{j,G(u),G(v)},\qquad
 \begin{aligned}
 C_0(b)&=\max(1,b),\\
 C_{i+1}(b)&=\max(1,b,2^{i+1}C_i(b)b).
 \end{aligned}
\]
In fact the divided difference at order zero uses the ratio of the
image distance to the original distance. At order $i+1$ apply the
product bound at order $i$ to $(\diff f\circ G)\diff G$.
All these estimates apply to functions smooth to order $j$ just near
the two points, with the indicated two-point norms finite.

Use $j=11$ and abbreviate $[\cdot]_j$ by $[\cdot]$. The following
choices make the independence of $n$ explicit. Put
\[
 \begin{gathered}
 P_0=2^{j+1},\qquad B_0'=30+100P_0,\qquad B=4(B_0'+20),\\
 F_0=P_0 B^2+2,\qquad C=2P_0B(B+F_0)+2,\qquad C'=2(C+1).
 \end{gathered}
\]
Choose $0<\tau\le1$ so that $\tau B\le1/4$, $\tau F_0\le1$,
$\tau C'\le1$ and $2\tau C'<\eta$. Take
$\alpha=\tau/(8C_j(9)^2)$. On each physical ball the norm of the error
at any two points, before changing coordinates by $L$, is bounded by
$2\alpha d^2$. Indeed the parameter change is a constant vector.
For all derivatives strictly below the top available order use the
segment estimate in that ball. At the top use the given Lipschitz
bound or the next derivative. This works for both tests and all
$m\ge12$.

Suppose that $[V_i]\le B$ at our pair for $0\le i\le n$. Then
$\xi_i+tV_i$ has size at most $9$ since $\norm{\xi_i}\le8$.
Composition with the isometry on the input ball and composition
with this level cost at most $C_j(9)^2$ together. The final linear
isometry has operator norm one. Hence $[A_i],[B_i]\le\tau$, using
$d^2\le4t^2$. It follows from \eqref{eq:forced} that $[F_i]\le F_0$.
At an index maximizing $[D_i]$ in the interior the diagonal has
modulus at least four, so
$4\max[D_i]\le2\max[D_i]+tF_0$. In particular $[D_i]\le tF_0$.
For $(v,T)=(r,Y)$ use
\[
 [U_i-r_iY]\le tF_0+|s_i|B,\qquad [U_i+r_iY]\le2B .
\]
For $(s,Z)$ interchange the columns and the end values. Factoring the
difference of squares gives in both cases
\[
 [\mathcal R(v,T)]
 \le 2P_0 B(tF_0+B n3^{-n})+2\tau\le\tau C .
\]
By \eqref{eq:edge-left} and \eqref{eq:edge-right} each boundary error
has size at most $\tau C'$. In particular $[Z]\le B_0'+1$ since
$[X],[Y]\le10$. Back substitution gives
$[U_i]\le B_0'+12$ and $[Q_i]\le B_0'+13$, using the equation for
$Q_0$ separately. Thus $[V_i]<B$ for every $i$.

For clarity, the continuation from $h=0$ to $h=1$ is done for each
fixed pair $u,v$. At zero all the deviations vanish identically.
At a limit point of the set of $h$ satisfying the non-strict bounds,
the initial level is jointly $C^j$ near both input points. Its
two-point size is continuous in $h$ and the bound passes to the
limit. Both image points therefore lie in the closed site ball,
where $e$ is $C^j$ on a neighborhood. The next level is jointly $C^j$
near the pair as well. Induction gives all bounds at the limit point.
Conversely the strict improvement just proved, and continuity for
the finitely many levels, give relative openness in $[0,1]$.
This proves the bounds at one. In this argument the denominator of
each nonzero quotient is fixed. Continuity of translation in the
strong $C^{11,1}$ norm would be an unjustified extra requirement.

Taking all pairs gives the required estimate for $F$, since the two
boundary errors together cost at most $2\tau C'$. Local
diffeomorphism and determinant one follow by composition on the
finite itinerary, with the two constant chart determinants canceling.
The image of level zero in the coordinates before $L$ has second
coordinate of modulus at most one. The other $n-1$ levels have
second coordinate of modulus greater than one by $|x_i|\ge2$ and
$tB\le1/4$. Injectivity of $g$ allows us to cancel any common
initial number of iterates in a putative intersection of two levels.
This proves the disjointness and finishes Lemma~\ref{lem:frozennorm}.
\hfill$\square$
\subsection{Recovering original time}

\begin{proof}[Proof of Theorem~\ref{thm:scale}]
The local theorem at $H_3$ gives fixed $\eta,b>0$ such that the map
$F$ in Lemma~\ref{lem:frozennorm} has an invariant compact
$D\subset Q$ with $|D|>b$ and $I_F(D)>b$.
Use this $\eta$ to fix the constants of the lemma.
The geometric estimates from Section~\ref{sec:windows} and
Appendix~\ref{sec:placement} allow us to choose arbitrarily large
lengths by decreasing $\eps$. More precisely, for two fixed constants
$0<l_0\le l_1$ and some $b_1>0$ we can take
\[
       l_0\eps\le d\le l_1\eps,\quad W_n-A_n\ge b_1\eps^2,\quad
       n\asymp\log(1/\eps)
\]
with the entire sweep in the indicated distance band. The perturbation
of the word from its right endpoint throughout that sweep moves each
site by less than $25d$, by the single-center estimate following
\eqref{eq:nominal}. It holds for the reflected sites too. Thus
with $R=(2B+25)l_1$ and $t\le2d$
all the closed balls required in the lemma are contained in $U$.
Both smallness conditions on $t,n3^{-n}$ hold for small enough $\eps$.

Take $\delta=\alpha l_0^2$, $W=\min(b_1,\delta)/4$ and
$J=[w-2W\eps^2,w-W\eps^2]$. For each $a\in J$ the bounds on parameter
and physical errors both hold with the same $\alpha$. Form
$E=\bigcup_{i=0}^{n-1}g^i LP(D)$. It is compact, invariant by equality,
and contained in $U$. Disjointness is essential for the exact identities
\[
                    |E|=n dt^2 |D|,\qquad I_g(E)=dt^2 I_F(D).
\]
Indeed the Lyapunov exponent at corresponding points on any level
is the exponent of $F$ divided by $n$. The change of area on every
level is $dt^2$. The $n$ contributions to the integral cancel the
factor $1/n$. The local entropy formula now gives the result with
$c=l_0(l_0/2)^2b$ and $d_0=b/(|Q|+1)$.
\end{proof}

\guide{The two projections, the continuation and the lifting argument
are in \file{HenonProof/Scale/Green.lean},
\file{HenonProof/Scale/Segment.lean} and
\file{HenonProof/Scale/Tower.lean}. The complete statement is
\lean{Henon.Scale.fixed_scale}.}

\section{Polynomial forces and the radial test}
\label{sec:polynomial}

We prove T4 in the next six sections, using the
analytic construction already given for a fixed shape.
The primary arithmetic for the quadratic family had
to detect a good numerator despite possible cancellations
for individual numerators. The extra coefficient
variables in degree \(D\ge3\) make a different argument
possible. We will control all the complex realizations
at a prescribed root of unity by one polynomial test on
the shape. Its degree, its normalization, and the range
of orders where it is available are all important.

Use \(s=(s_1,\ldots,s_D)\) and the polynomial
\(U_A(z)=A+\sum_{i=1}^D s_i z^i\), now over \(\C\)
unless otherwise specified. As before \(s_D\ne0\).
We call a tuple free if its entries are algebraically
independent over \(\Q\), equivalently over
\(k=\overline{\Q}\subset\C\).
The \emph{ordered} words, their slopes, twist and angular
tests are those of Section~\ref{sec:category}.
For the linear equation set
\[
        C_0=0,\quad C_1=1,\quad
        C_{i+1}=d_i C_i-C_{i-1},\qquad C=C_n .
\]
Thus \(C\) is the coefficient of \(v_1\) in \(v_n\)
at a fixed initial date. The following are our two
algebraic assertions.

\begin{proposition}[Radial test]\label{prop:radial}
For every free shape of degree \(D\ge3\) and every \(n\ge1\)
there is a finite set of exceptional multipliers. At any
other multiplier, on any primitive word of length \(n\),
every solution of the equations defining the complex radial
test below has \(\mathcal C\ne0\).
\end{proposition}

\begin{theorem}[High orders]\label{thm:angular}
For fixed \(D\ge3\) there is \(B_D\) such that whenever
\(n\ge1,\ q\ge5,\ q>\exp(B_D n)\), for every free
shape and every primitive \(q\)-th root \(\zeta\),
on every primitive word of length \(n\) with
\(T=\zeta+\zeta^{-1}\) one has
\[
                        C\ne0,\qquad P_q\ne0 .
\]
\end{theorem}

The bound exponential in \(n\) will allow use at length
\(nq\) in \eqref{eq:orders-range}. We prove
Proposition~\ref{prop:radial} here. For the theorem,
Section~\ref{sec:specialization} reduces the question
to finding a degeneration with controlled coefficients.
Sections~\ref{sec:coding} and~\ref{sec:collision}
construct it and calculate the angular test.
Section~\ref{sec:heights} bounds the polynomial
certificates and Section~\ref{sec:shapes} estimates
the set of shapes failing too many of them.

\subsection{The complex radial test}

For multiplier \(\zeta\ne0\) take \(H[1]e=H[-1]f=0\),
\(e_0=f_0=1\), and solve
\[
            H[0]m=-b\,ef,\qquad H[2]y=-b\,e^2 .
\]
The complex test is
\begin{equation}\label{eq:complex-radial}
       \mathcal C=\sum_i\big(3c_i(e_i f_i)^2+
                4b_i e_i f_i m_i+2b_i f_i^2 y_i\big).
\end{equation}
Outside the finite multiplier exception in
Proposition~\ref{prop:radial}, the assertion is
nonvanishing for every solution of these equations at
a primitive word of the specified length.
At a
real elliptic turn away from the low resonances, use
\(f=\bar e,\ m=m_0/2,\ y=E_2\).
Then \(\mathcal C=2C_r\) in \eqref{eq:twist-coeff}.
All equations, including \(\mathcal C=0\), are polynomial
relations after adjoining the reciprocal of \(\zeta\).

We use a field observation several times. A bijection
between two finite free tuples extends to an automorphism
of \(\C\) over \(k\). Indeed extend the tuples to
transcendence bases, match the remaining elements,
and extend to the algebraic closures. More generally
an isomorphism of countable subfields of \(\C\)
extends in the same way since both transcendence
degrees over them are the cardinality of the continuum.
We also use density of free tuples in the complex
coefficient space. The countably many nonzero
polynomials over \(k\) have nowhere dense zero sets,
so Baire's theorem applies.

If the radial assertion fails, infinitely many values
of \(A\) are involved. At fixed shape and \(A\) there
are at most \(D^n\) words, by reduction of \(x_i^D\),
and each gives at most two multipliers. It follows that
the equations for a vanishing test have solutions for
\emph{all} free tuples \((s,A)\). Here are details of
this implication. Take a sequence of solutions with the
original free \(s\) and distinct \(A\)'s and pass to
the field of complex sequences modulo a nonprincipal
ultrafilter. Two sequences define the same element
if they agree on a set in the ultrafilter. Each nonzero
element has an inverse by coordinatewise inversion
there. All the finite polynomial equations persist.
The image of \((s,A)\) in this field is free over \(k\)
because a nonzero polynomial in the last coordinate
over \(k(s)\) has finitely many roots. Its field together
with the finitely many entries used in the equations
is countable over \(k\) and embeds in \(\C\) with the
specified free images. This proves the implication.
In particular it does not require an irreducibility
assertion for the periodic orbit equations.

\subsection{Large scalar multiples of a split polynomial}

Let \(P\) be a monic polynomial with \(D\) distinct roots.
Take a sequence of free coefficient tuples such that
\(t U_A\to P\) coefficientwise, \(t\downarrow0\),
and at each take data with vanishing \(\mathcal C\)
as above. All limits below may be taken after finitely
many subsequence choices in the Riemann sphere.
The positions are bounded. Otherwise divide the scaled
word equation at a largest position by its \(D\)-th
power, contradicting the nonzero leading coefficient.
The limits \(r_i\) are roots of \(P\). Thus
\[
         (t d_i,t b_i,t c_i)\longrightarrow
       (D_i,B_i,C_i^*)=(P'(r_i),P''(r_i)/2,P'''(r_i)/6),
                           \qquad D_i\ne0 .
\]

For each of \(e,f\) there are two possibilities for
the ratios of consecutive entries, all eventually
defined. Writing \(v\) for either solution, they are
\begin{equation}\label{eq:large-ratio}
        t\,v_{i+1}/v_i\to D_i\quad\text{for all }i,
         \qquad\text{or}\qquad
        t\,v_i/v_{i+1}\to D_{i+1}\quad\text{for all }i.
\end{equation}
Indeed if \(v_i/v_{i+1}\) is bounded at any site along
a subsequence, the next ratio
\(v_{i+2}/v_{i+1}=d_{i+1}-v_i/v_{i+1}\) has the first
asymptotic. Its reciprocal tends to zero. Iterate through
a period and use twisted periodicity. Otherwise consecutive
zeros are impossible since \(v_0=1\), a single zero
would start the first case, and \(v_{i+1}/v_i\to0\)
everywhere. The equation backwards gives the second case.
The two solutions must choose opposite possibilities,
since their product is periodic. Consequently
\[
                 p_i=e_i f_i\to D_0/D_i ,
\]
as the ratio of two successive products tends to
\(D_i/D_{i+1}\) and \(p_0=1\).

In the equation for \(m\) multiply by \(t\).
The matrix tends to the invertible diagonal \(D_i\),
so \(m_i\to-B_i D_0/D_i^2\).
In the equation for \(y\) put \(Y_i=y_i/e_i^2\),
which is periodic. Then
\[
 t^2d_i Y_i-
       (t e_{i-1}/e_i)^2Y_{i-1}-
       (t e_{i+1}/e_i)^2Y_{i+1}=-t^2 b_i .
\]
The limiting matrix is a cyclic shift times an
invertible diagonal by \eqref{eq:large-ratio}.
This argument includes lengths one and two since
the two directional coefficients are added at a
repeated neighbor. We get \(Y_i\to0\).
Taking the limit of \(t\mathcal C\) and dividing by
\(D_0^2\) gives
\begin{equation}\label{eq:root-weight}
    \sum_i W_P(r_i)=0,\qquad
    W_P(r)=\frac{3 C_r^* D_r-4B_r^2}{D_r^3},
    \quad (D_r,B_r,C_r^*)=(P'(r),P''(r)/2,P'''(r)/6).
\end{equation}

Choose the \(D\) roots of \(P\) free. No nonempty
multiset of these roots can satisfy \eqref{eq:root-weight}.
For suppose \(\sum m_a W_P(a)=0\) with nonnegative
integer weights and \(m_b>0\). Pick a different root \(a\)
and write \(P(X)=(X-a)(X-b)R(X)\). Since \(D\ge3\),
\(R(a)R'(a)\ne0\) by independence. The purported identity
is rational in the free roots. Thus it persists as
\(b=a+t\) tends to \(a\), with the other roots fixed.
The weights at the other roots stay bounded, whereas
\[
 \begin{split}
 t^3 W_P(a)&=4/R(a)-5tR'(a)/R(a)^2+O(t^2),\\
 t^3 W_P(a+t)&=-4/R(a+t)-5tR'(a+t)/R(a+t)^2+O(t^2).
 \end{split}
\]
These follow by differentiating the two displayed linear
factors. Multiplying the sum by \(t^3\) first forces
\(m_b=m_a\). Multiplying by \(t^2\) now gives
\(-6m_b R'(a)/R(a)^2=0\), a contradiction.
This proves Proposition~\ref{prop:radial}.

\guide{The formal complex test uses half of
\eqref{eq:complex-radial} in \lean{Henon.Forces.radial}.
See \file{HenonProof/Radial/} and
\lean{Henon.Forces.nondegenerate}. The limits of the
finite lists in the proof are implemented by ultrafilter
limits, including the unbounded ratio alternative.}

\section{Specializing a marked orbit at a high order}
\label{sec:specialization}

Write \(Y\) for a variable trace and \(Z=\zeta+\zeta^{-1}\)
for the desired trace. We need to transport a calculation
at one orbit to a given orbit \emph{after} imposing \(Y=Z\).
Even an irreducible equation of small degree can split on
specialization. Here we retain irreducibility by testing
linear independence with a finite number of Taylor
coefficients. Throughout these sections a bound
\(\exp(O_D(n))\) means \(\exp(Bn)\) for a constant
depending only on \(D\), allowed to increase a finite
number of times. In particular each fixed power or product
of such bounds has the same form.

\subsection{A table with strictly decreasing weights}
\label{sub:table}

The following construction also supplies the matrices for
the quantitative part of the proof. Work over
\(\Z[s_1,\ldots,s_D,Y]\), and set
\begin{equation}\label{eq:scaled-positions}
 v=D s_D,\qquad z_i=v x_i,\qquad a=-D v^{D-1}A,\qquad
 r=v^{D-2},\qquad L_{ij}=s_j v^{D-1-j} z_i^j\quad(1\le j<D).
\end{equation}
With \(N_i=z_{i-1}+z_{i+1}\), the orbit equation and
its slope give
\begin{equation}\label{eq:strict}
 \begin{split}
       z_i^D&=a+Dr N_i-D\sum_{1\le j<D}L_{ij},\\
       r z_i d_i&=a+Dr N_i+\sum_{1\le j<D}(j-D)L_{ij}.
 \end{split}
\end{equation}
Give \(a\) weight \(w=D(n+1)-1\), each \(z_i\) weight
\(n+1\) and coefficients weight zero. In both right
sides the only term of weight \(w\) is \(a\). In the
product for the trace, multiply each step matrix by
\(r z_i\). By \eqref{eq:strict} its top left entry
is \(a\) plus terms of lower weight, and all other
entries have lower weight. Thus the scaled trace is
\(a^n\) plus terms of weight less than \(nw\).
Since it equals \(Y\prod_i r z_i\), we have a rule
expressing \(a^n\) in terms of strictly lower weight.
This reasoning involves no division by a position.
All coefficients in either rule have degree \(O_D(n)\)
in the parameters and the logarithm of the sum of
absolute coefficients of each entire right side is
\(O_D(n)\), by the product expansion.

Reduce monomials until they belong to
\begin{equation}\label{eq:table}
        a^j\prod_{i=0}^{n-1} z_i^{u_i},\qquad
       0\le j<n,\quad 0\le u_i<D,\qquad h=nD^n .
\end{equation}
Fix any order of reduction. The list of \(h\) monomials
need only span. For each of \(a,z_i\) this gives an
\(h\)-square matrix for multiplying the list by the
coordinate. At a mark the evaluated list, including the
entry 1, is a common eigenvector with those eigenvalues,
using a common convention of rows or columns. Along any
branch of a reduction for these matrices there are
\(O_D(n^2)\) steps by the initial weight. Degrees and
logarithms of coefficient sums are \(O_D(n^3)\) for their
entries, by multiplying the one-step bounds for the sums
and adding those for degrees. We will only need the weaker
bound \(\exp(O_D(n))\).

In particular for given \(s,Y\) with \(v\ne0\) there
are at most \(h\) marks. Distinct marks have distinct
joint eigenvalues, hence independent evaluation vectors,
as is seen by applying products of coordinate matrices
minus scalars to isolate one vector at a time.
If \(C=0\) we can obtain the same bound with \(Y\)
left unspecified. Length one is impossible. For \(n>1\)
the top left entry of \(M(d_{n-1})\cdots M(d_1)\)
equals \(C\). Multiplying by the corresponding \(r z_i\)
gives \(a^{n-1}\) plus lower weight, hence upon multiplication
by \(a\) we have the same reduction for \(a^n\) without \(Y\).

At a free shape all primitive roots of order \(q\) are
conjugate over \(\Q(s)\). Indeed automorphisms of \(k\)
extend while fixing a transcendence basis containing \(s\).
If \(C=0\) at one such multiplier, the last bound gives
\(\varphi(q)\le 2h\), since each trace has at most two
multipliers. Here \(\varphi\) is Euler's totient. The
elementary inequality \(q\le2\varphi(q)^2\) follows by
multiplying \(p^\nu/\varphi(p^\nu)^2\) over exact prime
powers, with only \(2^1\) giving a factor greater than one.
This proves the assertion about \(C\) in
Theorem~\ref{thm:angular}. In particular every nonzero
tangent at these multipliers has \(e_0\ne0\), by propagation
from \(e_0=0\) to \(e_n=C e_1\).
For each fixed shape this also shows that only finitely many
multipliers can have \(C=0\). Off this finite set, the two
initial normalizations in the radial test are available.
Excluding also \(1\) and the cube roots of unity makes both
inhomogeneous systems invertible by \eqref{eq:cyclic}.

\subsection{Following a single polynomial factor}

Fix the desired primitive mark at \((s,Z)\).
Choose a linear form with nonnegative integral coefficients
\[
                 b=\rho_* a+\sum_i\rho_i z_i
\]
separating all the marks in this finite fiber, by avoiding
finitely many proper hyperplanes. Take the characteristic
polynomial \(Q(X,Y,W)\) of the corresponding combination
of the matrices, with \(X\) denoting the variable shape.
It vanishes at every \(W=b\). It is monic of degree \(h\)
in \(W\), with total degree at most \(\exp(O_D(n))\)
by the determinant expansion. This degree bound is
independent of \(\rho\).

Put aside for now the case \(D=n=3\) with three different
positions, treated directly in Section~\ref{sec:collision}.
The chosen mark can be approached by primitive marks with
free coefficients \((X,A)\). Indeed the Jacobian with
respect to the positions is \(H[0]\), invertible since
\(Z\ne2\). Use the implicit function theorem and the open
condition excluding all shorter periods. In the remaining
case \(D=n=3\) we keep an equality of two positions.
The transposition exchanging them preserves the equations
and fixes the solution at the chosen mark, so local
uniqueness gives the equality all along this branch.

At each such free coefficient tuple the shape and the trace
\((X,Y)\) are also free. Otherwise \(Y\) is algebraic over
\(k(X)\), and \eqref{eq:table} would make \(A\) algebraic
over that field as well. The minimal polynomial \(P\) of
\(b\) over \(k(X,Y)\) is a monic factor of \(Q\) in
\(k[X,Y,W]\), by integral closure or Gauss's lemma.
There are finitely many choices. Passing to a subsequence
gives one \(P\) and by continuity
\begin{equation}\label{eq:specialize-target}
                 P(s,Z,b_{\rm target})=0 .
\end{equation}
Fix one of the free marks on this subsequence. At this
mark and at every image of it under an automorphism
over \(k\), the equation
\begin{equation}\label{eq:through}
              P(X,T,b)=0
\end{equation}
holds on a relative neighborhood in the space of marks.
In fact write \(Q=P^u Q_0\) with \(P\nmid Q_0\).
Minimality and freedom imply \(Q_0\ne0\) at the mark
and the same holds at all its images. Apply continuity
and the universal equation for \(Q\).

\subsection{The data needed from a degeneration}

Let \(m=\deg_W P\ge1\). Increase an integer
\(N\le\exp(O_D(n))\) so that \(m\le N\) and all
coefficients of \(P\) in \(W\) have degree at most \(N\).
We use the following lemma, proved in the next two sections.

\begin{lemma}[Collision section]\label{lem:section}
For the free mark and polynomial just obtained, there
exist a number field \(K\subset\C\) with
\([K:\Q]\le\exp(O_D(n))\), a tuple \(c\in K^D\), and
germs \(\ell(u,y,t)\) holomorphic in \(t\) at zero for
every \(u\in\C^D,\ y\in\C\), with these properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The Taylor coefficient of order \(j\) is a polynomial
in \((u,y)\) over \(K\) of degree at most
\(\exp(O_D(n))(j+1)\).
\item For every \(u,y\), on a punctured neighborhood of zero,
\begin{equation}\label{eq:chart-identity}
    P\left(X_u(t),y,\frac{\ell(u,y,t)}{t^{2D}}\right)=0,
                \qquad X_u(t)=t^{-2}c+t^2 u .
\end{equation}
\item For \(y=Z\), any fixed free \(u\) and all sufficiently
small \(t\ne0\), the last argument in \eqref{eq:chart-identity}
is the value of \(b\) at a primitive mark of this shape and
trace with \(P_q\ne0\) for multiplier \(\zeta\).
\end{enumerate}
\end{lemma}

The qualitative assertion in (iii) is enough. In particular
there is no need for a uniform radius in \(q\). It is (i)
that gives uniform control of the specialization.
\subsection{A rank test using only short jets}
\label{sub:rank}

Assume Lemma~\ref{lem:section}. Write \(L=2N\),
\(U=4L+2Dm\) and \(M=2mU\). We claim that at \(y=Z\)
and any fixed free \(u\), no nonzero polynomial
\begin{equation}\label{eq:lower}
          H(X,W)=\sum_{|\alpha|\le L,\,0\le j<m}
                             h_{\alpha j}X^\alpha W^j,
                \qquad h_{\alpha j}\in k ,
\end{equation}
vanishes identically on that germ. In proving this we
will use \(q>\exp(B_D n)\) with a sufficiently large
constant chosen solely from \(D\).

Let \(J(u,y,t)\) be the Taylor polynomial of \(\ell\)
through order \(M\) and form a matrix with one column for
each \((\alpha,j)\) of \eqref{eq:lower}. The column
consists of the coefficients of \(t^i u^\beta\) for
\(0\le i\le M\) in
\begin{equation}\label{eq:jet-matrix}
        t^{2(L-|\alpha|)+2D(m-j)}
        (c+t^4 u)^\alpha J(u,y,t)^j .
\end{equation}
Only finitely many rows are needed. The matrix is over
\(K[y]\), the number of columns is at most \((L+1)^D m\)
and the entry degrees are at most
\(m\exp(O_D(n))(M+1)\), by part (i).

We first show independence of the columns over \(K(y)\).
A dependence after clearing denominators would give a
polynomial \(H(X,y,W)\) as in \eqref{eq:lower} with
nonzero coefficient vector in \(K[y]\). For the fixed
free mark used in \eqref{eq:through}, denote its shape,
trace and linear form by \(X_0,Y_0,b_0\). Put
\(u_0=X_0-c\) so \(X_{u_0}(1)=X_0\).
For \(G=P,H\) set
\[
   G_t(W)=t^{2L+2Dm}G(X_{u_0}(t),Y_0,t^{-2D}W).
\]
Both are polynomials in \(t,W\) with \(t\)-degree at most
\(U\). At \(t=1\), \(P_1\) is the minimal polynomial of
\(b_0\) over \(k(X_0,Y_0)\) and \(H_1\ne0\) has
\(W\)-degree less than \(m\). In particular \(H_1(b_0)\ne0\).

Take the \(2m\)-square matrix of the coefficient rows
in increasing powers of \(W\) of
\[
             W^j P_t,\quad W^j H_t,\qquad 0\le j<m .
\]
Its determinant \(D(t)\) has degree at most \(M\)
and \(D(1)\ne0\). Indeed a row relation at \(1\)
over \(k(X_0,Y_0)\) would give \(f P_1+g H_1=0\)
with \(\deg f,\deg g<m\). At \(b_0\) this forces \(g\)
and then \(f\) to vanish identically. On the other hand
at \(W=\ell(u_0,Y_0,t)\) every one of the \(2m\)
polynomials is \(O(t^{M+1})\), by \eqref{eq:chart-identity}
and the assumed dependence in \eqref{eq:jet-matrix}.
Replacing \(J\) by \(\ell\) preserves this order since all
the clearing powers in \eqref{eq:jet-matrix} are nonnegative.
Multiply the resulting matrix equation for the vector
\((1,W,\ldots,W^{2m-1})^{\mathsf t}\) by the adjugate.
The first entry gives \(D(t)=O(t^{M+1})\), a contradiction.
Only polynomial values are used at \(t=1\), so no analytic
continuation of \(\ell\) there is required.

There is now a nonzero maximal minor \(\delta(y)\in K[y]\)
using all columns, of degree at most \(\exp(O_D(n))\).
The entries of this minor involve only the section jets and
\(c\) over \(K\). In particular there is no extension of \(K\) by
the coefficients of the chosen factor \(P\) in this estimate.
If \(\delta(Z)=0\), then
\[
      \varphi(q)\le 2[K:\Q]\deg\delta
\]
by adjoining \(Z\) and then a root of \(x^2-Zx+1\).
This contradicts \(q\le2\varphi(q)^2\) and the choice
of \(B_D\). Thus the specialized matrix has full column
rank. If an \(H\) of \eqref{eq:lower} vanished on the
germ for one free \(u\), the cleared coefficients through
order \(M\) would vanish at that \(u\). They are polynomials
in \(u\) over \(k\), so every coefficient vanishes.
This gives a kernel vector of the specialized matrix,
proving the claim.

\subsection{Returning to the prescribed orbit}

Fix a free \(u\) and take a punctured disc as in
Lemma~\ref{lem:section}. Each nonzero \(H\) in
\eqref{eq:lower} excludes at most countably many \(t\)
by the claim and the identity theorem. There are only
countably many such \(H\). Also \(X_u(t)\) is free
outside a countable set. Indeed for any nonzero polynomial
over \(k\) in the shape, substitution gives a nonzero
Laurent polynomial, as seen at \(t=1\) by freedom of
\(c+u\). Choose \(t\) avoiding all exclusions, giving a
mark with shape \(s'\), trace \(Z\), linear form \(b'\)
and nonvanishing angular test.

The monic polynomial \(P(X,Z,W)\) is irreducible over
\(k(X)\). Otherwise a proper monic factor vanishing at
\((s',b')\) has coefficients in \(k[X]\) by Gauss's lemma,
and their degrees are bounded by the total degree of
\(P(X,Z,W)\), at most \(2N\). This contradicts the choice
of \(t\). By \eqref{eq:specialize-target}, the free shapes
\(s',s\) and the two roots \(b',b_{\rm target}\) therefore
give isomorphic fields over \(k\), taking the first tuple
to the second. Extend the isomorphism to \(\C\).
It takes the sampled mark to a mark in the prescribed
fiber with linear form \(b_{\rm target}\), hence exactly
to the given mark by separation. Since \(\zeta\in k\)
and the equations for the vanishing of \(P_q\) are
algebraic, the angular nonvanishing follows. This reduces
Theorem~\ref{thm:angular} to Lemma~\ref{lem:section} and
the exceptional three-cycle calculation.

\guide{For the table see \file{HenonProof/PolyArithmetic/Cut.lean}
and \file{HenonProof/PolyArithmetic/Trace.lean}. The passage
from a generic mark to a factor and back is in
\file{HenonProof/Algebraic/}. The finite rank argument in
\file{HenonProof/Rank/} proves the property
\lean{Henon.Forces.Poly.Preserves}. The transfer conclusion
is \lean{Henon.Forces.Poly.angular_of_sample}.}

\section{Choosing which roots collide}
\label{sec:coding}

Here we construct the symbolic part of the section in
Lemma~\ref{lem:section}. A difficulty is that at two
equal roots several positions can become singular
simultaneously. We need one position, or two consecutive
positions with an exact reflection. We prove that we
can reach such a configuration while keeping the
specified polynomial relation. We do not need to classify
the irreducible components of the orbit equations.

\subsection{Codes and persistence}

Let \(N\) be a variable polynomial of degree at most \(D\),
including its constant term. Write
\begin{equation}\label{eq:outer-word}
           N(x_i)=\eta(x_{i-1}+x_{i+1}),\qquad
               i\in\Z/n\Z .
\end{equation}
At \(\eta\ne0\) the force is \(N/\eta\).
For any holomorphic identity in these variables, say that
it persists at a solution if it holds on the solution set
in a neighborhood of that solution. At a point where the
Jacobian in the positions is invertible, persistence is
locally constant on the solution set. Indeed one can
use the graph of the implicit function over a connected
ball, and any identity on a nonempty open part holds on
the whole graph. We will also use this observation with
other choices of parameters and unknowns. An identity
at a singular limit imposed just at that point would not
suffice.

Number the letters \(0,\ldots,D-1\). At \(\eta=0\)
take \(N=\kappa\prod_j(X-r_j)\) with \(\kappa\ne0\)
and the \(r_j\) distinct. A code \(w\) assigns a letter
to every cyclic position, giving the solution
\(x_i=r_{w_i}\). These solutions are simple. For a given
identity, persistence depends only on the code. Indeed
the space of ordered distinct roots and nonzero leading
coefficient is connected, as can be seen by interpolating
two tuples on a complex line and avoiding finitely many
points. Relabeling all letters therefore leaves the
answer unchanged.

Use \eqref{eq:through} as an identity in \eqref{eq:outer-word},
clearing a power of \(\eta\). It is polynomial since
slopes, trace and the coordinates used by \(b\) are
polynomial in the positions and force coefficients.
The free mark of Section~\ref{sec:specialization} gives
a code at which this identity persists. To see this,
choose \(N_0\) of degree \(D\) with \(D\) simple roots and let
\(\eta\to0\) through nonzero rational values. Approximate
\(N_0\) by polynomials \(N\) with \(N/\eta\) a free
coefficient tuple. Send the free mark there by a field
automorphism over \(k\). Its positions stay bounded by
the largest-position argument of Section~\ref{sec:polynomial}.
A subsequence limits to a code for \(N_0\).
Persistence at the approximating solutions follows from
\eqref{eq:through}, and simplicity transfers it to this code.
The code is primitive. Any shorter cyclic period would
be shared by the nearby solutions by uniqueness and
equivariance of the equations. If \(n=D=3\), two letters
coincide by the equality kept in the approximation.

Take the class \(\mathcal G\) of codes at which precisely
the same polynomial identities persist as at this code.
Testing all the coordinate equalities for a cyclic shift
shows that every member is primitive. An equality at
the limiting code for the whole shift implies persistence
by the same uniqueness argument. For \(n=D=3\) the
same applies to the transposition and excludes all codes
with three different letters. We give operations preserving
\(\mathcal G\), proving equivalences of persistence for an
arbitrary polynomial identity.

\subsection{The first pair of merging roots}

Choose two letters \(a,b\), called inside letters. All
others are called spectators. Put
\[
 V(a)=V(b)=0,\quad V(j)=5^j\ (j\ne a,b),\quad
 B_i=V(w_i),\quad
 R(X)=X^2\prod_{j\ne a,b}(1-X/5^j).
\]
Use the signs \(\sigma_i=1\) at \(a\) and \(-1\) at \(b\).
Consider the chart
\begin{equation}\label{eq:merger}
        U=t^{-2}R+z+t^2 S,\qquad x_i=B_i+t y_i ,
\end{equation}
where \(S\) ranges over polynomials of degree at most
\(D\), with all coefficients allowed. In
\eqref{eq:outer-word} this is
\(\eta=t^2,\ N=R+t^2 z+t^4 S\).
For \(B_i=0\) divide the equation by \(t^2\), and for
\(B_i\ne0\) divide by \(t\). At \(t=0\) the equations are
\[
    y_i^2=r_i-z\quad(B_i=0),\qquad
    R'(B_i)y_i=0\quad(B_i\ne0),\qquad
         r_i=B_{i-1}+B_{i+1}.
\]
At regular \(z\), avoiding the finite list of levels
\(r_i\), use \(y_i=\sigma_i f(r_i)\) on the inside,
where \(f(r)^2=r-z\), with one choice per level.

For now take \(z=-h^{-2}\) with \(h\) small and choose
\(f(r)=h^{-1}\sqrt{1+h^2 r}\) with square root near one.
Persistence for this solution at \(t=0,S=0\) is equivalent
to persistence for the outer code. Here and below in a
new chart we use the original identity composed with
the indicated map. To check the equivalence put
\[
  \eta=v^2 h^2,\qquad N=R-v^2+v^4 S_0,\qquad
  x_i=B_i+v W_i .
\]
Divide the residuals by \(v^2\) inside and by \(v\)
at spectators. At \(v=h=0\) we have simple equations
\(W_i^2=1\) inside and \(R'(B_i)W_i=0\) elsewhere.
Use \(W_i=\sigma_i\) inside. At \(h=0,v\ne0\) small
and \(S_0=0\) we recover the outer code, since the two
small roots of \(R-v^2\) start with \(v,-v\).
At \(v=0,h\ne0\) use \(t=vh,\ z=-h^{-2},\
S=h^{-4} S_0,\ y_i=W_i/h\) to recover the indicated
solution in \eqref{eq:merger}. All changes here give
equivalence of persistence. On the latter side the
change is locally invertible for \(h\ne0\). On the
outer side, for fixed \(v\ne0\) all nearby \(N,x\)
are reached by variation of \(S_0,W\), and both roots
of \(h^2=\eta/v^2\) tend to zero with \(\eta\).
Thus the image of any sufficiently small relative
neighborhood contains a relative neighborhood. Local constancy on the simple graph at
the common origin proves the equivalence.

\subsection{Further quadratic scales}

We give details of the changes used to distinguish
positions with the same initial level. The equations
at every scale have the following form, with parameter
\(\delta\) and the same additional coefficient variables
\(S\). At a fixed site the equation is
\(\alpha_i y_i+\delta L_i=0\) with \(\alpha_i\ne0\).
At an unresolved site it is
\begin{equation}\label{eq:layers}
 y_i^2-r_i+z+\delta\big(y_i^3 G_i-y_{i-1}-y_{i+1}\big)
                   +\delta^2 H_i=0 .
\end{equation}
The functions \(L_i,G_i,H_i\) are holomorphic in all
variables. Initially \(\delta=t\), the fixed sites are
the spectators, and the equations follow by Taylor
expansion in \eqref{eq:merger}. At \(\delta=0,S=0\)
keep a sign at every unresolved site, with the solution
\(\sigma_i f(r_i)\) at regular \(z\). Fixed sites have
\(y_i=0\).

We need two facts about the persistence test in this form.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For fixed signs it is independent of the regular
level \(z\) and of the choices \(f\). In particular one
may change all the signs at any one level \(r_i=u\).
\item For any target \(u\), choose \(\lambda_i=0\) at
fixed sites and \(\lambda_i=\sigma_i\sqrt{r_i-u}\)
elsewhere, with one root per level. Make the change
\begin{equation}\label{eq:layer-down}
       \delta=d^2,\qquad z=u+d^2 z',\qquad
             y_i=\lambda_i+d y'_i .
\end{equation}
The test is equivalent to the new test keeping only
the signs at unresolved sites with \(r_i=u\).
\end{enumerate}
Indeed divide by \(d\) at fixed sites and at those
with \(\lambda_i\ne0\). The latter have new linear
coefficient \(2\lambda_i\). At the remaining sites
divide by \(d^2\). The new equations are again
\eqref{eq:layers} with small parameter \(d\), levels
\(\lambda_{i-1}+\lambda_{i+1}\), and \(G_i\) replaced
by \(d^2 G_i\) after substitution. Thus these are the
only unresolved sites at the new scale.

Here is the proof of the assertions on identities.
At each regular \(z\) all sign choices give simple
solutions. Away from the finite set of levels,
the collection of answers for all square-root choices
is locally constant under continuous choices of the
roots. To prove invariance by reversing one root at
level \(u\) it suffices to do so near \(u\), for all
choices there. Indeed the assertion of invariance for
all choices is then open and closed on the connected
punctured plane. Fix the roots for the other levels
near \(u\) and put
\begin{equation}\label{eq:connector}
    \delta=v^2h^2,\qquad z=u-v^2,\qquad
                         y_i=\lambda_i+v W_i .
\end{equation}
Divide by \(v\) at fixed and newly fixed sites, by
\(v^2\) at those remaining. At the origin the first
group has invertible diagonal equations \(W_i=0\)
up to nonzero factors. The other group has \(W_i^2=1\).
At \(h=0,v\ne0\) the solution taking \(W_i=\sigma_i\)
in this group corresponds to the old choice
\(f(u)=v\). Changing \(v\) to \(-v\) keeps the same
simple graph at the origin and changes precisely that
choice.
For fixed \(v\ne0\) at \(h=0\), the image of each relative
neighborhood of the connector solution contains a relative
neighborhood of the old solution. Indeed recover \(v\) from
\(u-z\) using the square root near the given nonzero value
of \(v\), and recover \(W\) from \((y-\lambda)/v\). Either root
of \(h^2=\delta/v^2\) tends to zero as \(\delta\to0\).
The divided equations are equivalent for \(v\ne0\). Thus
persistence in the connector implies persistence in the
old chart. The converse is immediate by continuity.
Changing the
levels one at a time and using connectedness proves (a).
The same argument works for the equations after
\eqref{eq:layer-down}.

At \(v=0,h\ne0\) small, \eqref{eq:connector} coincides
with the new chart via \(d=vh,\ z'=-h^{-2},\
y'=W/h\). At a remaining site the choice is
\[
       W_i=\sigma_i\sqrt{1+h^2(\lambda_{i-1}+\lambda_{i+1})}
\]
with square root near one. This change is locally
invertible at that axis, proving (b) by local constancy
and (a). These arguments also apply if no sites remain.
In particular any change of signs made at an unresolved
level can be taken back through all previous changes.
The earlier values of \(\lambda\) at those sites were
zero, so the intervening equations and identity have
not changed.
\subsection{Interchanging letters at a specified depth}

A gap is a maximal nonempty block of inside letters
between two spectators, read from either end. A gap of
length \(k\) has positions numbered from 1 through \(k\)
in the chosen direction. The two boundary spectators
may be the same site of the cycle. We use the following
interchanges in all eligible gaps simultaneously, with
both directions included.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Interchange \(a,b\) in all gaps of length one.
\item Fix a boundary spectator letter, \(r\ge1\) and
the initial \(r-1\) inside letters. In gaps of length
\(k\ge2r\) matching these data, interchange \(a,b\)
at position \(r\).
\item As in (ii) but require \(k\ge2r+1\) and also
prescribe the letter at \(r+1\).
\end{enumerate}
Each operation preserves \(\mathcal G\).
For (i) use the initial levels \(B_{i-1}+B_{i+1}\).
The sums of two values of \(V\) distinguish unordered pairs
after merging \(a,b\), by base five, counting zeroes to
make two summands. Reverse the signs for all levels with
two spectators.

For (ii) perform \(p=r-1\) descents \eqref{eq:layer-down}
at target zero. Use a fixed choice of square root for
each complex number. In direction \(e=\pm1\) set
\[
 A_0(i,e)=B_{i+e},\qquad
 A_{j+1}(i,e)=\sigma_{i+e}\sqrt{A_j(i+e,e)}
\]
where only inside letters are used for the signs.
A site is interior to depth \(p\) if all positions at
distance at most \(p\) in either direction are inside.
At scale \(p\) the following facts hold.
\begin{itemize}
\item Every such interior site is unresolved, with level
\(A_p(i,1)+A_p(i,-1)\). A nonzero summand means that
the immediate neighbor in that direction is fixed.
\item Any unresolved site that is not interior to this depth
has level zero and both neighbors fixed.
\end{itemize}
At depth zero this is the initial chart. For the induction
note that \(A_p(i,e)\) is zero precisely when the site
at distance \(p+1\) in that direction is inside.
A site interior to depth \(p+1\) has old level zero.
Its neighbors are interior to depth \(p\), and their
old contributions back towards the site are zero.
The new level is therefore exactly the asserted sum,
and a nonzero contribution fixes that neighbor. A site
which ceases to be interior but remains unresolved must
have had at least one nonzero contribution and old sum
zero, so both contributions were nonzero. Both neighbors
are then fixed and its new level is zero. The same
conclusion persists for sites already in the second case.

Each nonzero \(A_p\) determines the terminating spectator
and all the intervening letters by successive squaring
and comparison with the chosen square roots. No sum of
two nonzero contributions can equal a single nonzero
contribution. For instance reduce the algebraic integers
in this finite calculation at a prime over 2 in a common
number field. Each \(5^j\) reduces to 1 and every successive
signed square root still reduces to 1. A sum of two
reduces to 0. Consequently the nonzero single contribution
\(u\) for the prescribed spectator and prefix identifies
exactly the sites of (ii). The reverse direction must
still be inside at distance \(r\). Reversing the signs
at level \(u\) gives (ii).

For (iii) descend one more time at this \(u\). The
neighbor towards the spectator was fixed. The other
neighbor \(j\) was interior to depth \(p\), with level
\(r_j\) from its far side only. Thus the new level of
the selected site is
\[
                   \sigma_j\sqrt{r_j-u}.
\]
It equals \(\sigma_{\rm prescribed}\sqrt{-u}\) exactly
when \(r_j=0\) and \(j\) has the prescribed inside
letter, by squaring and \(u\ne0\). The condition
\(r_j=0\) means \(k\ge2r+1\). This gives precisely (iii).
The passage back to the outer chart is valid because
interchanging the two letters preserves every \(B_i\)
and changes only the indicated signs.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.94cm,y=.64cm,>=Stealth,
  every node/.style={font=\small}]
 \foreach \x/\t in {0/S,1/a,2/b,3/a,4/b,5/b,6/a,7/a,8/S'}{
   \node[draw=ink!45,rounded corners=1.5pt,minimum width=.75cm,
   minimum height=.63cm,fill=mist] at (\x,0) {\(\t\)};}
 \foreach \x in {0,8}{\draw[ink,line width=1.2pt] (\x-.34,-.55)--(\x+.34,-.55);}
 \node[fill=teal,text=white,rounded corners=1.5pt,minimum width=.75cm,
   minimum height=.63cm] at (3,0) {\(a\)};
 \draw[->,thick,teal] (0,.69) -- node[above,xshift=-5pt]{boundary and prefix} (2.4,.69);
 \draw[->,thick,rust] (4,-1.5) -- (4,-.65);
 \node[below,rust] at (4,-1.5) {additional test at position \(4\)};
 \draw[->,teal,thick] (3,1.37) -- (3,.68);
 \node[anchor=west,teal] at (3.25,1.37) {interchange at depth \(3\)};
\end{tikzpicture}
\caption{Reading a seven-letter gap from the left. The first
two descents at zero distinguish the spectator \(S\) and
the prefix \(a,b\). One further descent tests the next
inward letter. Both ends of every gap are tested.}
\label{fig:gap}
\end{figure}

\subsection{Controlling the length of a gap}

We give the combinatorial reduction in detail since the
operations act on many sites at once. They keep the positions
and values of all spectators for the chosen pair.

First, for any \(l\ge1\) we can interchange the letters
at just the two ends of every length-\(l\) gap, counting
a length-one gap once. Write \(F_r\) for the interchange
at depth \(r\) from both ends on all gaps of length
at least \(2r\). It is the product of (ii) over all
prefixes and boundary letters. None of these tests
changes during that product. Likewise (iii) gives
\(B_r\) on gaps of length at least \(2r+1\) conditional
on the next inward letter being \(b\). Using both choices
of that letter gives \(G_r\) with the same length
condition and no letter condition. The inward letter
being tested is untouched in these products, even when
it is the middle letter of an odd gap.

If \(F\) interchanges depth \(r+1\) for a set of lengths
at least \(2r+2\) and does nothing else, the four
successive operations \(B_r,F,B_r,F\) interchange
depth \(r\) for precisely that set of lengths. Indeed
the inward letter changes once between the two tests
exactly on those gaps, and is restored at the end.
Thus \(F_r G_r\) isolates length \(2r\) at depth \(r\).
Composing \(G_r\) with \(F_{r+1}\) moved one step
outward by the four operations isolates length \(2r+1\).
Move these exact-length interchanges out to depth one
by the same argument. For \(l=1\) use (i).

Second, within any given gap of length \(k\) we can
make its first \(k-1\) letters equal, and all \(k\)
if the spectators differ. This assertion allows changes
in other gaps. For an odd gap choose its middle letter
as the target, and for an even gap choose either inside
letter. Work from depth \(\floor{k/2}\) down to one.
If both letters at the current depth \(r\) are equal,
use \(F_r\) if necessary. If they differ, and the two
boundaries with prefixes are distinguishable, use (ii)
on the side needing a change. If indistinguishable and
\(r\ge2\), first use \(B_{r-1}\). Since the two current
letters differ this makes the prefixes distinguishable,
without affecting the current or deeper positions. At
\(r=1\) with like spectators, set just the first letter
by \(F_1\) if needed. No operation at this step affects
a deeper position already set. This proves the assertion.

\subsection{The longest run}

For \(n>1\) let \(m\) be the maximum length of a run of
a single letter among all codes of \(\mathcal G\).
Primitivity gives \(1\le m<n\). It follows that for
\emph{any} pair of letters, each gap has length at most
\(m+1\), and a gap of length \(m+1\) has like spectators.
In particular if a code has \(A^m B\) with \(A\ne B\)
and some third letter occurs, extend this string to its
full \(A,B\) gap. We must have
\begin{equation}\label{eq:max-block}
                       C\, A^m B\, C
\end{equation}
for a third letter \(C\), since there is no room to
extend the gap.

Suppose first some code with a maximum run has at least
three letters. Apply the exact-length endpoint interchange
for \(A,B\) at length \(m+1\) to \eqref{eq:max-block}.
In the new code we see \(C\,B A^m C\).
Apply the same maximum-run observation to \(A,C\)
to get \(B\) immediately after the trailing \(C\).
The \(A,B\) gap beginning there must also have length
\(m+1\). Were its length different, interchanging the ends
of gaps of that length would change the forced \(B\)
while fixing \(B A^m C\), which is impossible.
Since gap lengths for \(A,B\) were unchanged, this
proves that every occurrence of \eqref{eq:max-block}
in the original code is followed after the last \(C\)
by an \(A,B\) gap of length \(m+1\).

Apply this conclusion also to \(B A^m C B\) in the
changed code using \(A,C\). The next \(A,C\) gap of
length \(m+1\) overlaps the last \(m\) positions of
the just located \(A,B\) gap. These positions must
all be \(A\). Thus this next \(A,B\) gap is \(B A^m\)
in the changed code, hence \(A^m B\) before the endpoint
interchange. The observation \eqref{eq:max-block} forces
the same spectator \(C\) again. Iteration shows the
code repeats \(A^m B C\) and has length \(n=m+2\),
since the primitive period divides \(m+2\) and
\(m+2<2n\) here.

In the other case every code with a maximum run uses
at most two letters. Fix one with \(A^m\) and second
letter \(B\), and choose an unused \(C\).
Each \(B\)-run is a \(B,C\) gap. If its length were
greater than two, interchanging the ends at this length
would leave a \(B\), introduce \(C\), and preserve
\(A^m\). The same contradiction results if two \(B\)-runs
have different lengths, by changing just the ends
at one length. Thus they have one length \(j\le2\).
An \(A\)-run shorter than \(m\) would similarly admit
an \(A,C\) endpoint interchange at that shorter length,
again producing three letters while retaining \(A^m\).
Consequently the code repeats \(A^m B^j\), with
\(j\le m\), and \(n=m+j\) by primitivity.

\subsection{Selection}

We can now choose a code in \(\mathcal G\), a pair
of inside letters and a level in \eqref{eq:merger}
whose inside sites consist of either
\begin{itemize}
\item one site \(i\), or
\item two sites \(i,i+1\), with \(n\ge4\) and
\(w_j=w_{2i+1-j}\) for every \(j\).
\end{itemize}
For \(n=1\) take the letter of the code and a spare
letter. For \(A^m B^j\) take \(B\) and a spare letter.
When \(j=2\), \(m\ge2\) and reflection exchanging
the two \(B\)'s fixes the code. In \(A^m B C\) with
\(m=1\) use \(B\) and a spare letter. The only case
without one is \(D=n=3\) with all letters distinct,
already excluded. If \(m=2\), merge \(A,B\). The
second \(A\) is the sole inside site with both neighbors
inside. If \(m\ge3\), first apply (ii) with the pair
\(A,B\), spectator \(C\), depth two and prefix \(A\).
Only the second \(A\) changes, since the opposite end
starts with \(B\). In \(A B A^{m-2} B C\) merge \(B,C\).
The first \(B\) is the only inside site with two
\(A\) neighbors. The initial sums of the \(V\)'s
distinguish the asserted levels in all cases.

\guide{The formal passage between charts, including all
regularity conditions at the axes, is in
\file{HenonProof/PolyArithmetic/}, in particular
\file{Corner.lean}, \file{Flip.lean}, \file{Isolate.lean}
and \file{Reduction.lean}. The finite word argument in
\file{HenonProof/Words/} proves
\lean{Henon.Forces.Words.reduction}.}

\section{Trace and angular coefficient at a collision}
\label{sec:collision}

\subsection{A section of the trace map}

Use the code selected in Section~\ref{sec:coding} and its
first chart \eqref{eq:merger}. Denote the selected level
by \(\alpha\) and the set of one or two selected sites by
\(I_0\). To avoid confusion with the prescribed trace \(y\),
write the displacement coordinates of \eqref{eq:merger}
as \(Y_j\), so \(x_j=B_j+tY_j\).
Keep the divided equations of that chart outside \(I_0\).
At each selected site prescribe \(Y_j=v_0\), and impose
the average of the removed equations as one extra equation
for \(z\). At \(t=v_0=0\), for every \(S\), there is the
solution
\[
 z=\alpha,\qquad
 Y_j^0=
 \begin{cases}
  0 & B_j\ne0,\\
  \sigma_j\sqrt{r_j-\alpha}& B_j=0 .
 \end{cases}
\]
Use a common square root at each level.
The linearized average determines the change of \(z\)
with coefficient one. The remaining diagonal coefficients
are 1 on \(I_0\), \(R'(B_j)\) at spectators and
\(2Y_j^0\ne0\) at the other inside sites. This gives
a simple solution in \((z,Y)\) with parameters
\((t,v_0,S)\). In the two-site case reflection about
the selected edge preserves the system and this base
point, so by uniqueness it preserves the local solution.
In particular the two removed equations have equal
residual and both vanish.

The cleared identity \eqref{eq:through} persists on this
graph. First take \(S=0\) and \(t=0\) with \(v_0\ne0\)
small. The level is \(z=\alpha-v_0^2\), regular, and the
chosen signs at the selected sites agree in the pair case
by reflection. Section~\ref{sec:coding} applies with the
square root at the selected level giving \(v_0\) after
multiplication by the sign. All nearby solutions of
the modified equations are solutions in the first chart,
so persistence holds on the modified graph. It extends
to \(v_0=0\) by simplicity there and then to any \(S\)
by local constancy along the connected set of base
points.

Restrict \(S=\sum_{j=1}^D u_j X^j\), put \(v_0=tw\)
and impose trace \(y\), with \(w\) a further unknown.
For this last equation use the factors
\[
        \beta_j=
       \begin{cases}
         1& j\in I_0,\\
         t & B_j=0,\ j\notin I_0,\\
         t^2 & B_j\ne0 .
       \end{cases}
\]
Replace each \(M(d_j)\) in \eqref{eq:cyclic} by
\(\beta_j M(d_j)\) and the right side of the trace
equation by \(y\prod_j\beta_j\).
At the selected sites use \(x_j=t^2 w\) for computing
\(d_j\). Thus every scaled entry is polynomial before
solving any equations. At \(t=0\) the limiting top left
entries \(\Gamma_j\) are \(2w,\ 2Y_j,\ R'(B_j)\)
in the three cases above. Off-diagonal entries vanish
outside \(I_0\). Put \(L=\prod_{j\notin I_0}\Gamma_j\)
at \(Y^0\), a nonzero number. The limiting scaled trace
equation is
\begin{equation}\label{eq:collision-trace}
 \begin{array}{c|c|c}
    &\text{equation}& w^0\\ \hline
    n=1 &2w-y=0& y/2\\
    n>1,\ |I_0|=1& 2wL=0&0\\
    |I_0|=2&(4w^2-1)L=0&1/2 .
 \end{array}
\end{equation}
For the last line use the top left entry in the product
of the two adjacent unscaled matrices. There are at
least two other sites. In all cases the linearization
of this equation at the indicated solution has only
the \(w\) entry nonzero among unknowns, with that
coefficient independent of \(u,y\). The other equations
have the invertible linearization already described
and no \(w\) entry at \(t=0\). Hence there is a
holomorphic solution germ at zero for every \(u,y\).

For \(t\ne0\) small these are marks of trace \(y\).
They are primitive. In fact if along a sequence a given
translation preserved the positions, it would first
preserve all \(B_j\) and then all \(Y_j^0\).
It preserves the levels, so at all ordinary inside sites
it preserves the signs. At the selected sites the letters
are either unique there or equal by reflection. Hence
the translation preserves the entire code and is trivial.
There are only finitely many translations to exclude.

The shape is \(X_u(t)\) of \eqref{eq:chart-identity} with
\(c\) the nonconstant coefficients of \(R\), which are
rational. The constant coefficient is \(z\).
With \(v_*=D(c_D+t^4 u_D)\) put
\[
    \ell=-\rho_*D v_*^{D-1} z t^2+
              t^{2(D-1)}\sum_j \rho_j v_* (B_j+tY_j).
\]
This equals \(t^{2D} b\), by \eqref{eq:scaled-positions},
giving part (ii) of Lemma~\ref{lem:section}.

\subsection{Degrees of the section coefficients}

Adjoin the values \(Y_j^0\) to \(\Q\). This gives a
field \(K\) of degree at most \(2^n\). The base values
of the unknowns are polynomials of degree at most one
in \((u,y)\) over \(K\), and the inverse Jacobian in
the unknowns has entries in \(K\) independent of \((u,y)\).
All equations before implicit solution are polynomials
in the parameters and unknowns, with coefficients in
\(K[t]\) and degree in the parameters and unknowns at
most \(E=n(D+2)+1\). Indeed the divided orbit equations
use one expansion of a polynomial of degree \(D\),
and the trace uses a product of \(n\) scaled matrices.

For \(j\ge1\) the Taylor coefficient of order \(j\)
in the unknowns has degree at most \(E(2j-1)\) in
\((u,y)\). To verify this inductively, in a monomial
collect the occurrences of the order-\(j\) unknowns.
They give precisely the linearized equations. For all
other terms, if \(p\) factors use positive orders
\(j_1,\ldots,j_p<j\), the degree is bounded by
\[
                  E+E\big(2\sum_i j_i-p\big)
\]
when \(p>0\), and by \(E\) otherwise. For \(p\ge2\)
use \(\sum_i j_i\le j\), and for \(p=1\) use
\(j_1\le j-1\). The constant inverse Jacobian proves
the bound. Applying the same product estimate to
\(\ell\) gives degree at most \(E(2j-1)+D\) for
\(j\ge1\), with a constant coefficient of degree at
most \(D\). This proves part (i).
\subsection{An identity with one distinguished coordinate}

We next verify part (iii) and the remaining cubic case.
For these arguments the order \(q\ge5\) is fixed, and
\(y=Z\). Rotate the starting site as needed. The last
pairing in \eqref{eq:pure} is invariant under such a shift,
because each summand is periodic by \(\zeta^q=1\).
Renormalizing the shifted tangent multiplies this pairing
by the \(q\)-th power of the nonzero normalization factor.
Use the continuants \(C_i\) of Section~\ref{sec:polynomial}
from the new starting site. Suppose \(C=C_n\ne0\).
For any \(\lambda\ne0\) let \(e(\lambda)\) have
\(e_0=1,\ e_n=\lambda\), solving the homogeneous
recurrence at \(1,\ldots,n-1\). The boundary problem
is unique by \(C\ne0\). For \(V_{j+n}=\lambda V_j\)
solving
\[
             d_j V_j-V_{j-1}-V_{j+1}=b_j ,
\]
we have
\begin{align}
 (Z-\lambda-\lambda^{-1}) V_0
    &= C\sum_{j=0}^{n-1} e_j(\lambda^{-1}) b_j ,
                  \label{eq:wronskian}\\
 C_{j+1}V_j&= C_j V_{j+1}+V_0+\sum_{i=1}^j C_i b_i
                  \qquad(1\le j<n). \label{eq:backward}
\end{align}
Indeed the determinant of the full twisted matrix
is \(Z-\lambda-\lambda^{-1}\), and its minor deleting
index zero is \(C\) by the tridiagonal recurrence.
Eliminating the other variables gives their quotient
as the remaining diagonal entry. Equivalently the
transpose times \(e(\lambda^{-1})\) has only that entry
at zero, giving \eqref{eq:wronskian}, also when the
determinant vanishes. The second formula follows by
subtracting successive terms of
\(C_{j+1} V_j-C_j V_{j+1}\). At length one the minor
has determinant one and only the first formula is needed.

We record the elementary limiting consequences. For the
section take the selected site as zero, with the other
selected site, if present, at 1. For \(n>1\) the slopes
at indices \(2,\ldots,n-1\) diverge in modulus. The
slope at index 1 does also, except for a pair where it
tends to 1. This follows from the scaled slopes and
\eqref{eq:collision-trace}. We will also use the case
\(n=3,\ d_1\to-1,\ |d_2|\to\infty\).
In each case the ratios
\[
        \frac{C_j}{C_{j+1}}
             =\frac{1}{d_j-C_{j-1}/C_j},\qquad 1\le j<n,
\]
starting with \(C_0/C_1=0\), are eventually defined.
They tend to zero except at \(j=1\) with finite limiting
slope, where the limit is that same sign \(1\) or \(-1\).
In particular \(C\ne0\) and \(|C|\to\infty\) if
\(n>1\), since in the two exceptional cases there is
at least one diverging slope after site 1.

For fixed \(\lambda\), if \(V_0\to c_0\) and
\(b_j\to0\) at \(1\le j<n\), \eqref{eq:backward}
gives \(V_j\to0\) at all \(2\le j<n\). At site 1 the
limit is zero in the divergent case and \(\pm c_0\)
in the finite cases. Indeed all \(C_i/C_{j+1}\) for
\(1\le i\le j\) are bounded products of the indicated
ratios, and \(C_{j+1}^{-1}\to0\) except at the finite
first step. Start the backward induction with \(V_n\).
The same conclusions apply to \(e(\lambda)\).

\subsection{The angular test in the section}

For an arbitrary nonzero \(\epsilon\) scale the recursion
by replacing
\[
 E_l\ \text{by}\ \epsilon^{l-1}E_l,\qquad
          [v^d]R_i\ \text{by}\ \epsilon^{d-1}[v^d]R_i .
\]
Each forcing of degree \(l\) is then scaled by
\(\epsilon^{l-1}\), by summing the input orders in
each product. This preserves vanishing of the final
pairing. Normalize \(E_1=e(\zeta)\), possible since
\(C\ne0\). Denote the rescaled coefficients by \(V_{l,j}\)
and the rescaled right sides, including the minus sign,
by \(b_{l,j}\). We use the recursion for \(2\le l\le q-2\)
and compute the last right side at \(l=q-1\).

Take \(\epsilon=-t^2/C\). For every site and \(d\ge2\)
the product \(t^2[v^d]R_i\) has a finite limit by
\eqref{eq:merger}, and for \(d=2\) it tends to 1 on
the selected sites. Thus
\[
       C\epsilon^{d-1}[v^d]R_i
                   =-\epsilon^{d-2}t^2[v^d]R_i
\]
tends to zero for \(d>2\) and to \(-1\) for \(d=2\)
at each selected site.

For \(c_1=1\) and \(2\le l\le q-1\) write
\[
      P_l^*=\sum_{h=1}^{l-1}c_h c_{l-h},\qquad
            \Delta_l=Z-\zeta^l-\zeta^{-l}.
\]
For the solved orders \(1\le l\le q-2\), we show
inductively that \(V_{l,0}\to c_l\) and obtain
the same limit on the other selected site if present,
zero elsewhere. This holds at \(l=1\) by the boundary
problem. Given all lower orders, \(C b_{l,j}\to P_l^*\)
at the selected sites and tends to zero elsewhere.
In particular the \(b_{l,j}\) tend to zero
at the interior indices, since for \(n>1\) we have
\(|C|\to\infty\). For \(l\le q-2\) equation
\eqref{eq:wronskian} at \(\lambda=\zeta^l\) and the
limits for \(e(\lambda^{-1})\) give
\[
                    c_l=|I_0|P_l^*/\Delta_l .
\]
Equation \eqref{eq:backward} gives the other limits.
At \(l=q-1\) use only the right side of \eqref{eq:wronskian}.
Its dual vector is \(e(\zeta)\), so the expression is
\[
             C\sum_j e_j(\zeta)b_{q-1,j}
                        =-C\epsilon^{q-2}P_q
                  \longrightarrow |I_0|P_{q-1}^* .
\]
Here \(P_q\) uses the tangent normalized at the selected site.
There is no need to solve for a coefficient at this order.

This limit is nonzero. In the cyclotomic embedding
sending \(\zeta\) to \(\exp(2\pi\ii/q)\), each
\(\Delta_l\) for \(2\le l\le q-2\) is positive,
by the strict cosine inequality. All the \(c_l\) and
\(P_l^*\) in the recursion therefore have positive
images. We apply the embedding only to the finite
algebraic expressions for the limits. It follows that
the pairing is nonzero for all sufficiently small
\(t\ne0\). This proves part (iii) and completes
Lemma~\ref{lem:section}.
\subsection{Three distinct positions of a cubic}

Let \(n=D=3\), \(x_0,x_1,x_2\) all distinct, with
free shape and trace \(Z\). Write
\[
   h=x_1-x_0,\qquad b=(x_2-x_0)/h,\qquad L=s_3 h^2 .
\]
Interpolation using the three orbit equations gives
\begin{equation}\label{eq:three-cubic}
   \frac{U_A(x_0+h X)-2x_0}{h}
             =1+b-X+L X(X-1)(X-b).
\end{equation}
Indeed the three values of the affine part are the sums
of the other two normalized positions, and \(L\) is
the leading coefficient. Thus the slopes are
\[
    d_0=-1+b L,\quad d_1=-1+(1-b)L,\quad
                                  d_2=-1+b(b-1)L .
\]
Using \(Z=d_0 d_1 d_2-d_0-d_1-d_2\) gives
\begin{equation}\label{eq:three-mu}
              \mu=2-Z=b^2(b-1)^2 L^3\ne0 .
\end{equation}
The number \(b\) is transcendental over \(k\). Otherwise
\(L\) would also be algebraic, whereas
\[
       s_2^2-3s_3(s_1+1)=s_3 L(b^2-b+1)
\]
by \eqref{eq:three-cubic}, contradicting freedom of \(s\).

If the angular test vanished we could therefore keep
\(\zeta\) fixed and carry a vanishing example by field
automorphisms to a sequence with \(|b|\to\infty\), for
instance with successive images \(j b\) for positive
integers \(j\). Along this sequence put \(t=bL\).
Then
\[
    t^3=\frac{\mu}{b(1-b^{-1})^2},\qquad
       t\to0,\qquad L/t^2\to0,\qquad
       t^2 d_2\to\mu,\qquad t^2 C\to-\mu
\]
since \(C=d_1 d_2-1\).
Use the previous scaling with \(\epsilon=-h\).
The new quadratic coefficients at \(0,1,2\) are
\((1+b)L,(b-2)L,(1-2b)L\), and the cubic coefficient is
\(L\). Hence the first two quadratic coefficients are
\(t+o(t^2)\) and the third is \(O(t)\). The first
order terms of their pairing cancel. We compute the
next order.

Use \(P_l^*,\Delta_l\) as before, now for the limits
\(c_l\) in this calculation, with \(P_1^*=0,\ c_1=1\).
For each solved mode the assertions are
\begin{equation}\label{eq:three-cancel}
 V_{l,0}\to c_l,\quad V_{l,1}\to-c_l,\quad
 V_{l,2}/t\to0,\qquad
      (V_{l,1}+V_{l,0})/t\to c_l+P_l^* .
\end{equation}
In fact once the first limit holds and the lower orders
are known, \(b_{l,j}=O(t)\) and \(b_{l,1}/t\to-P_l^*\),
including zero forcing for \(l=1\).
The boundary estimates following \eqref{eq:backward}
give boundedness and the second limit. The equation at
2 then gives \(V_{l,2}=O(t^2)\). At 1 use
\[
 d_1(V_{l,1}+V_{l,0})
   = V_{l,2}+b_{l,1}+(d_1+1)V_{l,0}
\]
and \((d_1+1)/t\to-1\). This proves the assertions for
the first mode and gives the same estimates for the dual
vector \(e=e(\zeta^{-l})\) with \(c=1\), zero forcing.

For \(l\ge2\) let \(P_{l,j}=\sum_{h'=1}^{l-1}
 V_{h',j} V_{l-h',j}\). The lower-order assertions give
\[
  \frac{P_{l,0}-P_{l,1}}{t}\longrightarrow
  A_l=\sum_{h'=1}^{l-1}\big[
       (c_{h'}+P_{h'}^*)c_{l-h'}
            +c_{h'}(c_{l-h'}+P_{l-h'}^*)\big].
\]
For this difference use the sum of the two site values
in the first factor times the site-zero second factor,
minus the site-one first factor times the sum in the
second factor. Since \((e_1+1)/t\to1,\ e_2/t\to0\),
and the cubic terms are \(o(t^2)\), we obtain
\[
    \frac{\sum_{j=0}^2 e_j b_{l,j}}{t^2}
                  \longrightarrow -(A_l+P_l^*).
\]
Thus \eqref{eq:wronskian} gives the first limit in
\eqref{eq:three-cancel} for each \(l\le q-2\) with
\[
                c_l=\mu(A_l+P_l^*)/\Delta_l\qquad(2\le l\le q-2),
\]
closing the induction. At the last order the right
side of \eqref{eq:wronskian} tends to
\(\mu(A_{q-1}+P_{q-1}^*)\). In the same cyclotomic
embedding as before \(\mu\) and all the intermediate
divisors have positive images, so induction makes this
last limit nonzero. This contradicts vanishing along
the sequence. It completes the exceptional case and
Theorem~\ref{thm:angular}.

\guide{The implicit section and coefficient bounds are in
\file{HenonProof/PolyArithmetic/Pretrace.lean},
\file{Section.lean}, \file{Expansion.lean} and their
dependencies. The angular calculations are the two results
\lean{Henon.Forces.Poly.collision_test} and
\lean{Henon.Forces.Poly.cubic_test} in
\file{HenonProof/Collision/}.}

\section{Polynomial certificates for the size of a resonance}
\label{sec:heights}

In the quadratic case we could estimate a finite set of
algebraic numbers at each multiplier. Here the shapes
themselves are variables. We produce one polynomial for
each multiplier whose small values detect every primitive mark
with a small angular coefficient, without choosing any
ordering of the roots over shape space.

Use the box \(\|s\|_\infty\le R,\ R|s_D|\ge1\)
with \(R\ge1\), and take \(D\ge3\). A certificate at
\((n,q,\zeta)\) consists of a nonzero complex polynomial
\(P\) in the \(D\) shape variables, the modulus \(k_0>0\)
of one of its coefficients, and \(B\ge0\), such that
for all free real shapes in the box and all \(t\ge0\),
\begin{equation}\label{eq:shape-test}
   |P(s)|\ge k_0\ee^{-t}\quad\Longrightarrow\quad
                  J_q\ge\ee^{-B-t}
\end{equation}
at \emph{all} complex primitive marks of that shape and
trace \(\zeta+\zeta^{-1}\), including arbitrary complex
values of \(A\). The normalization of \(J_q\) is
\eqref{eq:pure}.

\begin{proposition}\label{prop:height-cert}
For \(q\ge5,\ q>\exp(B_D n)\) as in
Theorem~\ref{thm:angular}, there are certificates for
all primitive \(\zeta\) with
\begin{equation}\label{eq:shape-budgets}
    \deg P_\zeta\le \exp(C n)q,\qquad
          \sum_\zeta B_\zeta\le\exp(C n)(1+\log b)q^2,
\end{equation}
where \(C\) depends only on \(D,R\), and \(b=2\)
at powers of two, \(b=q\) otherwise.
\end{proposition}

\subsection{Multiplication on the list of monomials}

Take \(R\ge2\), enlarging the box if needed.
Write \(v=D s_D,\ W=b^2 v\), and use the \(h=nD^n\)
entries of \eqref{eq:table} as a row vector \(U\).
All matrices below have entries in \(\Z[\zeta][s]\),
and their coefficients transform under conjugation of
\(\zeta\) by using the same expressions at the conjugate.
We represent a quantity \(f\) on marked points by an
integer \(r\ge0\) and a matrix \(M_f\) with
\begin{equation}\label{eq:table-action}
                  U M_f(s)= W^r f U
\end{equation}
simultaneously on those points. Products add the exponents,
using matrix multiplication in a fixed order. Only the
common eigenvector property is used. Increasing an exponent
by one multiplies the matrix by the scalar \(W\).
Additions are performed with equal exponents.

Use the matrix norm \(h\) times the largest entry modulus,
taking a supremum over \(|s_i|\le R\) in \(\C^D\).
It is submultiplicative. Put \(A_n=\exp(C_{D,R}n)\),
increasing \(C_{D,R}\) as necessary. By
Section~\ref{sub:table}, after substituting
\(Y=\zeta+\zeta^{-1}\), a position \(x_i\) has a
representation of exponent one, degree at most \(A_n\)
and log norm at most \(A_n(1+\log b)\). Indeed use
\(b^2\) times the multiplication matrix of \(z_i\).
The same bounds apply to the scalar parameters,
bounded integers depending on \(D\), and any power
of \(\zeta\), by scalar matrices after clearing.
The scalar \(W\) itself has the same degree and norm
bounds. Thus any entry of the slope or any Taylor
coefficient of the nonlinearity needs \(O_D(1)\)
exponents and the corresponding degree and log norm
bounds, with the constant enlarged.

Normalize the first tangent to have entries
\[
              (e_0,e_1)=(C,\zeta-B_0),\qquad
                    v_n=B_0 v_0+C v_1
\]
in the linear recurrence. This is valid by
Theorem~\ref{thm:angular} and the trace equation,
including length one. The entries and their continuations
through one period have representations using \(O_D(n)\)
exponents, by the transfer matrices. For an intermediate
mode \(l\), division by \(\Delta_l\) uses one more exponent
and the scalar matrix
\[
                  W/\Delta_l,\qquad
    \Delta_l=\zeta+\zeta^{-1}-\zeta^l-\zeta^{-l}.
\]
Indeed up to a signed power of \(\zeta\) the denominator
is \((1-\zeta^{l-1})(1-\zeta^{l+1})\), so both factors
are cleared by \(b^2\) as in Section~\ref{sub:height}.
The estimates for \(W\) now have the extra log norm
cost of the two inverse factors when smaller than one.
The rest of one linear solve uses \(O_D(n)\) exponents.
For example expand its adjugate in the scalar slope
variables and then represent each product in a fixed
order, using degree at most \(n-1\) in the slopes.
The number of terms, even bounded by \(n!3^n\) times
a polynomial in \(n\), adds at most \(A_n\) to the
log norm. Equivalently one can propagate the inhomogeneous
equation and solve the two endpoint equations, as is
done in the formal proof.

\subsection{The tree bound and elimination}

Choose an integer \(L_0=O_D(n)\) large enough for one
initial tangent and for one nonlinear coefficient followed
by one solve, including the division. Expand
\eqref{eq:pure} in ordered trees as in
Lemma~\ref{lem:divisor-cost}. Each leaf uses one
initial tangent and each internal node of arity at
least two uses a nonlinear coefficient and at most
one solve. Count the extra tangent in the final projection among the
\(q\) leaves. There are at most \(2q\) vertices since every
internal vertex has at least two children. First use the
unpadded tangent at every leaf. If \(L_0\) bounds the exponent
at any vertex, choose \(L=2L_0\) and pad each resulting product
to exponent \(Lq\) by a scalar power of \(W\). Separately pad
the two initial tangent entries to exponent \(L\). The choices
of reduction order, products, sums and padding are fixed for
all conjugates of \(\zeta\).

The number of ordered shapes of trees is exponential
in \(q\). The sums over spatial indices at each vertex
and the finite choices of Taylor degree add at most
\(A_n\) to its log norm. The total log cost of the
inverse factors on each tree is \(O(qD_\zeta)\) by
Lemma~\ref{lem:divisor-cost}, since the degree at any
solved vertex is the number of its degree-one inputs.
Consequently the matrix \(M\) for \(P_q\) has
\begin{equation}\label{eq:matrix-height}
    \deg M\le A_n q,\qquad
    \log^+\|M\|\le A_n q(1+\log b+D_\zeta).
\end{equation}
Here degree means maximum entry degree. The tangent
matrices also give
\[
        |W|^L\|(e_0,e_1)\|\le
                      \exp\big(A_n(1+\log b)\big)
\]
on the marked points in the box, by taking a largest
entry of the nonzero eigenrow in \eqref{eq:table-action}.
Write the characteristic polynomial of \(M\) as
\[
      \sum_{j=\nu}^h Q_j(s) Z^j,\qquad Q_\nu\not\equiv0,
            \qquad Q_h=1 .
\]
The index \(\nu\) is the lowest nonzero coefficient
as a polynomial identity, and is unchanged by conjugation.
The determinant expansion and \eqref{eq:matrix-height}
show, after another increase of the constant in \(A_n\),
that each \(Q_j\) has degree at most \(A_n q\) and
modulus at most \(\exp(H_\zeta)\) throughout the
complex polydisc, where
\[
                  H_\zeta=A_n q(1+\log b+D_\zeta).
\]
This also bounds the modulus of each individual coefficient,
by averaging on circles of radius 1. Equivalently average
against the inverse character on a product of finite
root grids with orders exceeding all the degrees.

Take \(P_\zeta=Q_\nu\). Fix a complex primitive mark of
length \(n\) with free shape \(s\) in the box and trace
\(\zeta+\zeta^{-1}\). Theorem~\ref{thm:angular} gives
\(z_0=W^{Lq}P_q\ne0\) at this mark. The eigenrow
\eqref{eq:table-action} shows that \(z_0\) is a root of
the evaluated characteristic polynomial. We may therefore
divide its equation by \(z_0^\nu\).
For \(|z_0|\le1\) the
remaining terms give
\[
              |P_\zeta(s)|\le h\exp(H_\zeta)|z_0|.
\]
For \(|z_0|>1\) the same inequality holds directly.
By the choice of the common powers and \eqref{eq:pure},
\[
        |z_0|=J_q\left(|W|^L\|(e_0,e_1)\|\right)^q .
\]
The tangent estimate therefore gives
\[
               |P_\zeta(s)|\le \exp(3H_\zeta) J_q ,
\]
absorbing \(h\) by our choice of \(A_n\).
This use of a low coefficient avoids any requirement
that the table have no extraneous zero eigenvalues.

Choose one monomial of \(P_\zeta\) with nonzero
coefficient, using the same position for all conjugates,
and let \(k_\zeta\) be the modulus of that coefficient.
The product of these coefficients over primitive
\(\zeta\) is a nonzero rational integer. Thus
\[
         \sum_\zeta\log k_\zeta\ge0,\qquad
             \log k_\zeta\le H_\zeta .
\]
It follows that \(B_\zeta=3H_\zeta-\log k_\zeta\)
is nonnegative and gives \eqref{eq:shape-test}.
Summing and using \(\sum D_\zeta=O(q)\) proves
Proposition~\ref{prop:height-cert}.

\subsection{Two consequences on different scales}

For fixed \(D,n,R\) and all large \(q=2^j\), take the
primary roots \(\exp(2\pi\ii p/q)\) for \(p\) odd,
\(0<2p<q\). Their certificates satisfy
\begin{equation}\label{eq:shape-primary}
             \deg P_p\le C q,\qquad \sum_p B_p\le C q^2
\end{equation}
with fixed \(C\). Next fix an integer \(d\ge1\)
and take every \(N=2^i+1\) in the range
\begin{equation}\label{eq:secondary-window-poly}
        .009 q\log q/d\le \log N\le .011 q\log q/d .
\end{equation}
For all large \(q=2^j\) these orders exceed
\(\exp(B_D n q)\). The certificate at length \(n q\)
and multiplier \(\exp(-2\pi\ii/N)\) satisfies
\begin{equation}\label{eq:shape-secondary}
          \deg P\le N^{1.003},\qquad B\le N^{2.003}.
\end{equation}
Indeed use \(b=N\) and even the full sum in
\eqref{eq:shape-budgets} for this single \(B\).
The factor \(\exp(C n q)(1+\log N)\) is at most
\(N^{.003}\) eventually, since its logarithm is
\(o(\log N)\) uniformly in the displayed range.
Both uses of the certificates concern all complex
realizations at once.

\guide{The definition is \lean{Henon.Forces.Certificate}.
The formal calculus with a common eigenrow is in
\file{HenonProof/Height/Calculus.lean}. See in the same
directory \file{Obstacle.lean}, \file{Low.lean},
\file{Certificates.lean} and \file{Balance.lean}
for elimination and the sum bound, followed by
\lean{Henon.Forces.Height.primary} and
\lean{Henon.Forces.Height.secondary}.}

\section{Exceptional shapes and the proof of T4}
\label{sec:shapes}

The ratio of the logarithmic threshold to the polynomial
degree in \eqref{eq:shape-primary} will be a small
multiple of \(\log q\). We need an estimate uniform
in degree, and we will count points at which \emph{many}
primary tests are small. We give a finite covering
argument for both purposes. Use the maximum norm on shape space. In \eqref{eq:pure}
the norm of the initial pair remains Euclidean.

\begin{lemma}[Sublevel sets]\label{lem:sublevel}
Fix \(D\ge1,\ R\ge1,\ 0<\delta<1\), and set
\(\alpha=D-1+\delta,\ \beta=\delta/2\).
There is a constant \(C\) depending only on these data
with the following property. For a complex polynomial
\(P\) in \(D\) variables of degree at most \(m\),
\(m\in\N,\ m\ge1\), with a coefficient of modulus \(k>0\), put
\begin{equation}\label{eq:poly-sublevel}
       E(P,k,m,t)=\{x\in[-R,R]^D:|P(x)|\le k\ee^{-mt}\}.
\end{equation}
This set has a finite cover of total \(\alpha\)-cost
at most \(C\ee^{-\beta t}\), where the cost of a
set is its diameter to the power \(\alpha\).
For a list of \(l\) such tests with a common lower
bound \(t\) on their respective thresholds, the points
in at least \(a\) of the sets, \(a>0\), admit a finite
cover of cost at most \(C(l/a)\ee^{-\beta t}\).
\end{lemma}

\subsection{Mass at a finite mesh}

For mesh \(h=1/N\) test any finite family \(x_i\)
in a bounded set \(E\), with nonnegative weights \(m_i\)
such that
\begin{equation}\label{eq:mesh-mass}
       \sum_{\|x_i-x_j\|\le r} m_j\le r^\alpha
                       \qquad(\text{each }i,\ r\ge h).
\end{equation}
Suppose their total mass \(M\) is at most \(c\) for
every such family at all sufficiently large \(N\).
Then \(E\) has a finite cover of cost at most \(8^\alpha c\).
Indeed take a finite \(h\)-net with centers in \(E\).
On these centers impose just the ball constraints for
radii \(h\) and all distances at least \(h\) to other
centers. They imply all of \eqref{eq:mesh-mass}.
Starting from zero go through the centers in turn,
increasing each weight as far as allowed. Each center
is then in a saturated ball, since a tight constraint
stays tight under further permitted increases. Select
disjoint saturated balls greedily in order of decreasing
radius. The balls with radii multiplied by four cover
the \(h\)-net and its \(h\)-neighborhood. The sum of
the selected radii to power \(\alpha\) is at most \(M\)
by disjointness and saturation. This proves the claim.

Mass bounds pass to a set of points lying in at least
\(a\) out of \(l\) sets by summing the restrictions of
a test family to the individual sets and dividing by
\(a\). For this step \(N\) can exceed all the finitely
many thresholds. Thus we need only prove a mass bound
for one polynomial.

For distances \(r\ge0\) put
\[
        r_h=\max(h,\min(1,r)),\qquad K_u(r)=r_h^{-u},
 \qquad
        \mathcal E_u=\sum_{i,j}m_i m_j K_u(\|x_i-x_j\|).
\]
Under \eqref{eq:mesh-mass} in our box,
\begin{equation}\label{eq:energy}
                   \mathcal E_u\le C_{R,\alpha,u} M
                          \qquad(0<u<\alpha).
\end{equation}
For each center the mass in the whole box is bounded
using radius \(2R\), and the distances between \(h\)
and 1 are grouped in dyadic shells, including the
remaining inner ball at the last scale. The sum per
center is bounded by a constant times
\(1+\sum_{j\ge0}2^{-j(\alpha-u)}\). The same proof
works with a fixed constant on the right in
\eqref{eq:mesh-mass}.

\subsection{A one-variable estimate}

Take a polynomial \(p\ne0\) of degree \(l\le m\), with
leading coefficient \(p_l\) and roots \(z_1,\ldots,z_l\)
including multiplicity. For \(L\ge1\) put
\[
               K=|p_l|\prod_{a=1}^l(L+|z_a|).
\]
This bounds every coefficient modulus and all values
in modulus on the closed disc of radius \(L\).
For points \(t_i\) there with arbitrary finite nonnegative
weights suppose, for \(A\ge1\),
\[
    (4LA)^m |p(t_i)|\le K,\qquad h^{-\beta}>m A^\beta .
\]
Then
\begin{equation}\label{eq:line-bound}
               M^2 A^\beta\le 16\mathcal E_\beta
\end{equation}
with energy computed on the \(t_i\).

Suppose instead the energy were less than
\(M^2 A^\beta/16\). The indices \(i\) with
\[
           \sum_j m_j K_\beta(|t_i-t_j|)
                        \le M A^\beta/4
\]
have mass at least \(M/2\). For each \(z_a\) choose
a nearest point among those indices. For all indices
in this group their distance to the chosen point is
at most twice their distance to \(z_a\), also after
truncation. Thus the sum over the group of
\(m_i K_\beta(|t_i-z_a|)\) is at most \(M A^\beta/2\),
since \(2^\beta\le2\). Sum over the roots and average.
Some \(t_i\) has \(\sum_a K_\beta(|t_i-z_a|)\le
l A^\beta\). Each distance then exceeds \(h\).
The arithmetic-geometric mean inequality gives
\[
                  \prod_a\min(1,|t_i-z_a|)\ge A^{-l}.
\]
This also holds for the empty product. Since
\((L+|z_a|)\min(1,|t_i-z_a|)\le3L|t_i-z_a|\),
we get \(K\le(3LA)^l |p(t_i)|\), a contradiction
as \(m\ge1\). This proves \eqref{eq:line-bound}.
\subsection{Averaging parallel lines}

Set \(L=R+2\). On a grid \(x+1+j/N,\ 0\le j<N\),
\(|x|\le R\), assign weight \(1/N\) to each point.
The mass in any ball of radius \(r\ge h\) is at most
\(3r\). Hence by \eqref{eq:energy} with exponent 1 in
the ball constraint and \(u=\beta\), the energy of
any subset is at most a fixed constant times its mass.
Choose \(A_0\) large enough that \eqref{eq:line-bound}
forces a mass less than \(1/2\) at this \(A_0\).
For all sufficiently large \(N\), uniformly in the
base \(x\), at least half the grid has
\[
                   |p|\ge k C_0^{-m},\qquad C_0=4L A_0
\]
for any specified coefficient modulus \(k>0\).
Indeed the excluded points satisfy the hypothesis since
\(k\le K\). The required mesh threshold here depends
on \(m,A_0,\beta\) only.

Apply this successively in \(D\) variables. For each
\(x\) in the box, at least \(2^{-D}N^D\) grid vectors
\[
      w=(1+j_1/N,\ldots,1+j_D/N),\quad 0\le j_i<N
\]
satisfy
\begin{equation}\label{eq:good-directions}
                 |P(x+w)|\ge k C_0^{-Dm}.
\end{equation}
If the prescribed monomial is \(X_1^a(X')^\nu\), apply
induction to the polynomial \([X_1^a]P\) in the remaining
variables. At each successful choice this gives a coefficient
of modulus at least \(kC_0^{-(D-1)m}\) for the polynomial in
\(X_1\). The one-variable estimate supplies the last factor
\(C_0^{-m}\) on at least half the first grid.

Now take any family in the box satisfying
\eqref{eq:mesh-mass} and
\[
               |P(x_i)|\le k (C_1 A)^{-m},
                \qquad C_1=8L C_0^D,\quad A\ge1 .
\]
For each \(w\) keep just the indices satisfying
\eqref{eq:good-directions} at \(x_i\). Put \(v=w/w_1\),
write a point as \(x_i=(t_i,x'_i)\), and group these
indices by the cell of side \(h\) of
\(y_i=x'_i-t_i v'\) in the last \(D-1\) coordinates.
Use disjoint half-open cells. For each nonempty group
choose one representative \(j\). Consider
\[
                   p(t)=P(x_j+(t-t_j)v).
\]
Its value at \(t_j+w_1\) has modulus at least
\(k C_0^{-Dm}\), and that argument is in the disc of
radius \(L\). At every \(t_i\) in this group the point
of evaluation is within \(h\) of \(x_i\). By uniform
continuity, once \(N\) is large enough depending also
on the polynomial and the threshold,
\[
                  |p(t_i)|\le 2 k(C_1 A)^{-m}.
\]
This suffices for \eqref{eq:line-bound} since
\[
 (4LA)^m\,2k(C_1A)^{-m}=2^{1-m} k C_0^{-Dm}\le k C_0^{-Dm}.
\]
Take the mesh
small enough also for \(h^{-\beta}>m A^\beta\).
Write \(M_g,\mathcal E_g\) for the group mass and its
one-dimensional energy with exponent \(\beta\).
We have
\[
   M_g^2 A^\beta\le16\mathcal E_g,\qquad
        \sum_g M_g\ge2^{-D}N^D M,\qquad
        \#\{g\}\le C_{R,D} N^{2D-1}.
\]
The last estimate counts the \(N^D\) directions with
multiplicity and uses boundedness of the projected box.

For two points at distance \(\Delta\), membership in
one cell implies
\(\Delta\le2|t_i-t_j|+h\), and so
\(K_\beta(|t_i-t_j|)\le3^\beta K_\beta(\Delta)\).
There are at most \(C_D N(\Delta_h)^{-(D-1)}\)
directions putting them in the same cell, where
\(\Delta_h=\max(h,\min(1,\Delta))\).
For \(\Delta\ge2h\), fix \(w_1\) and use
\[
       |x_{i,l}-x_{j,l}-(t_i-t_j) w_l/w_1|\le h
                                  \quad(2\le l\le D).
\]
Since \(|t_i-t_j|\ge\Delta/4\), each \(w_l\) has
at most \(1+16/\Delta\) choices. For \(\Delta<2h\)
use the trivial bound \(N\) per coordinate. This
argument includes \(D=1\) with one empty projection.
Summing over pairs gives
\[
     \sum_g\mathcal E_g\le C_D N\mathcal E_{D-1+\beta}
                         \le C N M
\]
by \eqref{eq:energy}. Cauchy's inequality now gives
\(N^{2D}M^2 A^\beta\le C N^{2D}M\).
Thus \(M\le C A^{-\beta}\). Taking
\(A=\ee^t/C_1\) when this is at least one, and using
the total box bound for smaller \(t\), proves the
mass estimate. The covering and counting argument
proves Lemma~\ref{lem:sublevel}.
\subsection{Counting the failed tests}

For fixed \(D,n,R,d\), choose certificates as in
\eqref{eq:shape-primary} and \eqref{eq:shape-secondary}.
We use that a sequence of sets with summable costs
of finite covers at exponent \(\alpha>0\) has limsup
of zero \(\bH^\alpha\) measure. Indeed the union of
the covers on each tail has cost tending to zero and
the largest diameter on the tail then tends to zero
as well.

Fix \(\xi>0\) and \(q=2^j\). The primary indices
with \(B_p>(\xi/2)q\log q\) number at most
\(2Cq/(\xi\log q)\). For the others test the sublevel
sets
\[
            |P_p(s)|\le k_p\exp(-(\xi/2)q\log q).
\]
With \(m=\lceil C q\rceil\) and \(C\ge1\), the threshold
in \eqref{eq:poly-sublevel} is at least
\(\xi\log q/(4C)\). For every \(0<\delta<1\),
Lemma~\ref{lem:sublevel} bounds the cost at exponent
\(D-1+\delta\) for shapes in at least \(q/\log q\)
of these sets by
\[
                      C'\log q\,q^{-\delta\xi/(8C)} .
\]
This is summable over the dyadic levels. Outside the
limsup, for each sufficiently large \(q=2^j\) all
but \(O(q/\log q)\) of the odd indices \(0<2p<q\)
therefore give, for free shapes in the box,
\begin{equation}\label{eq:poly-samples}
                     J_q\ge\exp(-\xi q\log q)
\end{equation}
at all the corresponding complex primitive marks.

For the secondary certificates test
\[
                 |P(s)|\le k\exp(-N^{2.003}) .
\]
With \(m=\lceil N^{1.003}\rceil\) the threshold in
\eqref{eq:poly-sublevel} is at least \(N/2\). Group
by integer \(N\). Since \(q\le N\) for all sufficiently
late eligible pairs \((q,N)\), there are at most \(N+1\)
tests per group. The total cost for the union is bounded
by \(C'(N+1)\exp(-\delta N/4)\), summable over \(N\).
Outside the limsup we get
\[
            J_N\ge\exp(-2 N^{2.003})\ge\exp(-N^{2.005})
\]
for all the orders \eqref{eq:secondary-window-poly}
at every sufficiently large dyadic level.

The certificates and bad sets were fixed before choosing
\(\delta\), which enters only in the cost of the covers.
Thus the same limsup sets satisfy the dimension bound as
\(\delta\downarrow0\).
These limsup sets are Borel and have dimension at most
\(D-1\). The same
bound holds for the zero set in each box of any fixed
nonzero rational polynomial, by
Lemma~\ref{lem:sublevel} with \(t\to\infty\).
Remove these zero sets as well, and take the union of
the exceptional sets over integer radii \(R\ge1\),
periods \(n\ge1\), positive integers \(d\) and \(\xi=1/l,\ l\ge1\).
Every remaining shape is free and belongs to a box of
our kind. The primary result holds for every \(\xi>0\)
by decreasing to a listed tolerance. We may fix
\(d=10^6\) from now on.

\subsection{All periods on lines and in coefficient space}

\begin{proof}[Proof of T4]
Fix a remaining shape and a period \(n\).
By Proposition~\ref{prop:radial}, only finitely many
multipliers need be excluded for the radial test.
As in Section~\ref{sub:projection} we may also discard
the countably many critical marks, and rational turns.
The arguments there use the nonzero leading coefficient,
Lemma~\ref{lem:incidence} and the nonsingular elliptic
word equation, all valid at this shape.

For every sufficiently large dyadic \(q\), the secondary
orders \(2^i+1\) just obtained give a list as required
in \eqref{eq:orders-range}. Indeed the permitted
logarithmic interval has length \(.002 q\log q/d\)
and the logarithms are \(i\log2+o(1)\). Taking every
third index gives separation greater than one and
eventually at least \(q\) indices.

For the primary estimates take \(\xi=\eta/8\) with
\(\eta\) from Theorem~\ref{thm:fixed-map}. By
\eqref{eq:primary-amplitude}, at a real elliptic mark normalized by \(e_0=1\),
\(1+|e_1|^2\ge2|\im e_1|\), whence
\[
 |\mathcal B|
   =\frac{2J_q}{q}\left(\lambda\sqrt{1+|e_1|^2}\right)^q
   \ge\frac{2J_q}{q}\ge\exp(-\eta q\log q/4)
\]
at every unflagged turn for large \(q\).
Here we flag
the \(O(q/\log q)\) exceptions to \eqref{eq:poly-samples}.
The unions of closed intervals of radius \(3/q\) about flagged
turns have uniformly bounded \(\omega\)-cost. Their
liminf has finite \(\bH^\omega\) measure by the
tail-intersection argument of Section~\ref{sub:height}.
At any remaining turn \(t\) there are infinitely many
levels on which the entire \(3/q\) neighborhood avoids
flagged centers. For either sign \(\sigma\), the interval
\(1\le\sigma(qt-p)\le3\) contains an odd integer \(p\),
with \(0<2p<q\) eventually. Its mark is obtained on the
local inverse chart, with the required sign taken at
the original turn. This gives \eqref{eq:large-primary}
simultaneously for all realizations.

Theorem~\ref{thm:fixed-map} and
Proposition~\ref{prop:punctured} now apply outside a
set of finite \(\bH^\omega\) measure at each length,
including the additional \(\bH^{1/2}\)-null set.

At any marked orbit the punctured test is equivalent to the
conjunction of that test with the multiplicity assertion of
T5, by the local implication proved in the next section.
This equivalence holds for every shape.
Let \(\mathcal F_n\) be the set of triples \((s,A,x)\) where
\(x\) is a real primitive elliptic word of length \(n\) and
this conjunction fails. Allow all shapes here. The incidence
conditions are locally closed, and failure of each finite test
of Section~\ref{sub:projection} is relatively closed.
Indeed all signed polynomial iterates vary continuously in the
required derivative norms on compact sets as the coefficients
vary. Thus \(\mathcal F_n\) is a countable union of compact sets.
The full coefficient failure set is precisely
\[
    \{s_D=0\}\ \cup\
    \bigcup_{n\ge1}\operatorname{pr}_{s,A}\mathcal F_n ,
\]
hence is \(F_\sigma\).

For a remaining shape \(s\) put \(B_n=\mathcal F_n(s)\).
The trace and turn failures at this length are exactly
\[
  T_n=T(B_n),\qquad
  \Theta_n=\{t\in I:2\cos(2\pi t)\in T_n\}.
\]
One failing realization suffices. Both sets and the parameter
image of \(B_n\) are countable unions of compact sets, using
the continuous inverse from trace to turn on \((-2,2)\).
We have just bounded \(\bH^\omega(\Theta_n)\) by a finite
number, so the Lipschitz cosine map gives the same finiteness
for \(T_n\). For the parameter image use the countable
regular inverse charts and the countable critical marks
of Section~\ref{sub:projection}, giving \(\sigma\)-finite
loss. Taking countable unions over \(n\) gives the claimed
conull dense \(G_\delta\)'s on the three lines. Values outside
the elliptic ranges contribute no failures.
Finally the excluded shapes have zero \(D\)-dimensional
measure. Fubini applied to the Borel coefficient failure set
now gives full measure, hence density, for its complement in
\(\R^D\times\R\).
\end{proof}

\guide{The finite measure argument is in
\file{HenonProof/ShapeMeasure/}, including
\lean{Henon.ShapeMeasure.polynomial_cover} and
\lean{Henon.Forces.selection}. The line and full-space
arguments are in \file{HenonProof/Forces/}, concluding
with \lean{Henon.Forces.coefficient_space}.
The final statement, including multiplicity, is
\lean{Henon.Paper.polynomial}.}

\section{Disjoint components and unstable conditional laws}
\label{sec:components}

This section proves T5. We first explain the two measure-theoretic
facts needed to go from an integral estimate to an ergodic SRB measure.
The distinction between an invariant compactum and a measurable part
of that compactum matters in both steps.

\subsection{Working over a compact carrier}

Let $E$ be compact, $gE=E$, with $g$ a $C^2$ diffeomorphism of a
neighborhood of $E$ onto its image and $\det\diff g=1$ on $E$. Write
$j$ for the inverse. The restriction is a Borel automorphism of $E$.
The change of variables formula gives invariant area there. By using
smooth cutoffs separately near $E$ on the two sides we obtain global
$C^2$ maps $G,J$ agreeing with $g,j$ on neighborhoods of $E$.
The conditions on these new maps are
\[
   GE=JE=E,\qquad JG=GJ=\id\ \text{on }E,\qquad
   \diff_{g x}J=(\diff_xG)^{-1}\quad (x\in E).
\]
All derivatives of each available order for a fixed finite iterate
agree at points of $E$, by induction using continuity and equality of
germs. There is no need to extend the diffeomorphism or its Jacobian
condition to the entire plane.

\begin{lemma}[Entropy on a Borel part]\label{lem:part}
If $B\subset E$ is Borel, $gB=B$ and $|B|>0$, then $\mu_B$ is an
invariant probability, the limit defining $\chi_g^+$ exists $\mu_B$-a.e.,
and
\[
        h_{\mu_B}(g|_E)=\int \chi_g^+\,\dd\mu_B .
\]
At almost every point with $\chi_g^+=\lambda>0$ there are independent
real vectors $s,u$ with forward rates $-\lambda,\lambda$ and inverse
rates $\lambda,-\lambda$, respectively.
\end{lemma}

\begin{proof}
We describe the proof used by the local plane library. It is useful
here because it applies to measurable $B$ with no assumption on its
boundary. Bounded derivative and inverse derivative on the compactum
give integrable one-step bounds. Subadditivity gives the top rate,
which is nonnegative by the determinant. Removing one factor and
inserting a bounded end factor gives the pointwise shift identity
$\chi_g^+(gx)=\chi_g^+(x)$, including the convention at failure of
convergence. Forward and backward rates agree almost everywhere.
Indeed the norm of the inverse of a real determinant-one plane matrix
equals its norm. The two integrated finite-time expressions agree on
each invariant set, hence so do their invariant limits.

For a positive limiting rate the most contracted lines of the forward
products converge. For example, if $A_n=\diff_xg^n$, the sine of the
angle of two successive such lines is bounded by
$C/(\norm{A_n}\norm{A_{n+1}})$, by applying $A_n$ to a unit most
contracted vector for $A_{n+1}$. Summing the tail bounds the distance
to the limit by $\exp(-2n\lambda+o(n))$. The limiting line has rate
$-\lambda$ and every other line has rate $\lambda$. The same argument
applies backwards. The two contracting lines cannot coincide on a
set of positive area. Indeed
project the compact set of base points and unit vectors with both
tails bounded by one from time $N$ on. A vector decaying both ways
would give membership in some such projection. At a late return
to that projection the new test vector is parallel to the transported
one, by preservation of the wedge and forward boundedness. The
transported vector now has norm less than one, so the test vector
of norm one violates its backward bound upon return to the original
time. Recurrence on the countably many projections proves the claim.

For the entropy upper bound, apply a fine square grid to $g^m$ on
$E$. For sufficiently small mesh, linearization at a point of a cell
puts the image of the cell on $E$ inside a strip of bounded width in
mesh units and length $O(1+\norm{\diff g^m})$ in the same units.
The constant is absolute, though the required mesh depends on $m$.
The strip estimate uses the two singular values $s,s^{-1}$ with $s\ge1$.
Write $\mathcal Q$ for the grid restricted to the compact
carrier. The count of image cells is bounded by
$C\norm{\diff_x g^m}$ for \emph{each} $x$ in the source
cell on the carrier, since the linearization estimate is
uniform there. The entropy of the distribution of the
next symbol given the source cell is bounded by the log
of this count. Integrating, and using the chain rule for
successive names, gives
\[
 h_{\mu_B}(g^m,\mathcal Q)
 \le H_{\mu_B}((g^m)^{-1}\mathcal Q\mid\mathcal Q)
 \le\int\log(C\norm{\diff_x g^m})\,\dd\mu_B(x).
\]
Along refining dyadic grids the conditional entropy of any
fixed finite measurable partition given the grid tends to
zero. The chain rule bounds the loss in its entropy rate by
that conditional entropy. Thus the same upper bound holds
for $h_{\mu_B}(g^m)=m h_{\mu_B}(g)$. Divide by $m$ and
use bounded convergence, since the normalized log norms
lie between zero and a common one-step bound.

For the other inequality, fix $d>0$ and give a point the invariant label
\[
 j_0=\floor{\chi_g^+/d},\qquad
 w=\max(0,(j_0-1)d),\qquad r=\exp(w+d/2).
\]
Thus $0\le\chi_g^+-w\le2d$, with $\log r<\chi_g^+$ whenever $w>0$.
Call a vector slow if $r^n\norm{\diff g^n v}\le1$ for all $n\ge0$.
Use the analogous inverse condition on the second vector. Among these
pairs maximize $|s\wedge u|$. Both sets are compact, and on the regular
positive-weight locus the maximum is positive. Use the least $j$ for
which the maximum is at least $2^{-j}$, with a default level at zero
maximum. This is Borel by compact projection.

Any two forward slow vectors at the same point are parallel.
Their wedge is preserved and its absolute value at date $n$
is at most $r^{-2n}$. The inverse statement holds as well.
When the maximum is positive, each column of a maximizing pair
therefore has the largest allowed size on its line. If $M$ bounds $r$ and both one-step
norms, then
\[
          r\,\diff_x g\,s,\qquad M^{-1}\diff_xg\,u
\]
are a forward and a backward slow vector at $gx$.
For the second assertion the first inverse step cancels
$\diff_x g$ and $r/M\le1$. Applying the first assertion also
in reversed time shows that in successive maximizing frames
the linear part is diagonal wherever the maximum is positive.
The absolute values of its two diagonal entries are at most
$r^{-1}$ and at least $r$, respectively. The displayed pair
retains at least $1/M$ of the old absolute wedge. Reversing
time bounds both increments of the level by
$\lceil\log_2 M\rceil$. A zero maximum stays zero.

Record $j_0,j$ and the two floor coordinates
of a grid of mesh $1/(K2^j)$. There are uniformly finitely many next
symbols, say at most $D$, since $j_0$ stays fixed and $j$ has bounded
increments.

For a regular center with $w>0$ we now work in the maximizing
frames. Here is the reason for adapting the scale. The inverse norm of the
frame costs $O(2^j)$ and the derivative variation costs $O(2^{-j}/K)$.
Thus on chords in a common cell the error of the diagonal approximation
in moving coordinates is at most $C/K$ times the chord norm. Choose
$K$ so that
\[
      r^{-1}+C/K\le \ee^w\le r-C/K .
\]
This is uniform because $d$ is fixed and the rates are bounded.
The vertical cone $|v_1|\le |v_2|$ is carried into itself and expands
by at least $\ee^w$. Consider names at dates $0,\ldots,n$, of length $n+1$.
Take a regular center $x$ and two points of its name on a common
line parallel to the second direction of its initial frame.
In the maximum norm of frame coordinates their initial chord
is in the vertical cone. At the final date the adapted distances
to the center are at most one. Indeed the frame columns have
norm at most one and $|\det(s,u)|\ge 2^{-j}$, while the cell
diameter is at most $2/(K2^j)$ with $K\ge2$. Thus the adapted
chord at time zero has norm at most $2\ee^{-nw(x)}$, and the
physical chord has norm at most $4\ee^{-nw(x)}$. Integrating
on the parallel lines, for $E$ in a ball of radius $R_0\ge1$, gives
\[
 \mu_B(\text{name of $x$ at dates $0,\ldots,n$})
 \le \exp(b-nw(x)),\qquad b\ge0,\quad \ee^b\ge 8R_0/|B|.
\]
For weight zero probability alone gives the estimate.

The grid alphabet may be countable. To see why this proves the desired
finite-partition bound, keep a finite set of symbols and replace the
others by a single symbol. Start a word at a retained symbol. Given
the truncated word, there are at most $D^k$ possible original words
if $k$ symbols were dropped, by following the possible successors.
The weight is fixed by the initial symbol. The expected number dropped is $(n+1)$ times the discarded
mass. If $\mathcal A$ is the set of points starting with a kept
symbol, the entropy of the truncated word is therefore at least
\[
 n\int_{\mathcal A}w\,\dd\mu_B-b
 -(n+1)\mu_B(\mathcal A^c)\log D .
\]
Here one first sums over words starting at kept symbols, for
which every refinement has the same initial weight. On the other
words the information is nonnegative. Divide by $n+1$ and let
$n$ tend to infinity, using subadditivity for this fixed finite
alphabet. Exhaust the alphabet and then let $d$ decrease to zero.
This proves the lower bound without an integrability assumption on
the grid level. All finite names of points in $B$ are unchanged by
using the identity off $E$ in place of the cutoff.
\end{proof}

\subsection{Crossing on a set with holes}

For a map $j$ define
\[
  W^u_j(x)=\{y:\exists C>0,\ 0<r<1,\ \forall n\ge0,\
              \dist(j^n x,j^n y)\le C r^n\}.
\]
This relation is symmetric and transitive. It tests the actual
iterates of $j$. We use $W^u_g$ for tracking in forward time.
For local maps all points involved in these definitions are initially
restricted to the compact carrier.

\begin{lemma}[Positive-area selection]\label{lem:hopf}
Every invariant Borel $D\subset E$ of positive area on which
$\chi_g^+>0$ everywhere contains an invariant Borel $B$ of positive
area with $\mu_B$ ergodic.
\end{lemma}
\begin{proof}
We give the geometric input and the selection argument separately.
Up to a null set the positive locus in $E$ is covered by countably
many compact sets $C$ with bi-Lipschitz maps
$b=(b_1,b_2):C\to\R^2$ such that
\[
 \begin{split}
   b_1(x)=b_1(y)&\implies y\in W^u_g(x),\\
   b_2(x)=b_2(y)&\implies y\in W^u_j(x).
 \end{split}
\]
The image is allowed to have holes. Here are details of the input
from the product box construction. Use rates $r>1$ tending to one
and the frames in Lemma~\ref{lem:part}. For each fixed rate the level
$j$ has bounded increments on the compactum and
$j(g^{\pm n}x)=o(n)$ almost everywhere. Indeed the absolute change
over $n$ steps is subadditive with bounded one-step cost. The limiting
rate must be zero by recurrence to the initial level. Thus one can
use countably many uniform bounds on the inverse frames of the form
$D_0\ee^{\tau n}$, with $\tau$ small compared to $\log r$.

In the two time directions choose inverse frame bounds $D_0 c^{-n}$
with $c<1$ sufficiently near one. Choose
\[
 r^{-1}<a<bc,\qquad 0<b<c,\qquad
 r^{-1}+\delta<a,\qquad r-\delta>1
\]
with $\delta>0$. Use observation radii $B_0 b^n$ and much smaller
shooting radii $P_0 a^n$ in frame coordinates. We take
$16D_0 P_0\le B_0$. For $B_0$ small the relative chord error
on the observation scale is bounded by
$\epsilon_n=\delta(b/c)^n$. In fact the physical endpoints
may be as far as $4B_0b^n$ from the center, and the inverse
frame at the next date costs at most $D_0 c^{-n-1}$.
Since the physical columns have norm at most one, the chord
estimate follows from the $C^2$ bound.

On a small patch choose a common line whose direction lies
strictly inside the expanding cone for the initial frames.
Use its second coordinate $t\in[-P_0,P_0]$ in each frame,
with initial first coordinate of absolute value at most $P_0$.
For a finite shooting problem clip the input of the nonlinear
remainder at each date to the square of radius $P_0a^n$.
The first coordinate stays within its next bound.
Once the second coordinate reaches its bound, its absolute value
grows, with the sign changed only by the sign of the expanding
diagonal entry. The two endpoints have opposite signs at any
common terminal date. Shooting to zero at that date and passing
to a convergent subsequence gives a true trajectory within all
the shooting bounds. Two such choices on the line would give a
growing chord in the cone, proving uniqueness.

Follow the chord of two projections and the chord of their centers
in the same frames along the first center. Their difference has
norm at most
\[
      4D_0P_0(a/c)^n\le B_0 b^n/2 .
\]
Name the chords $v_n,z_n$, in either order for which $v_0$ lies
in the expanding cone. Let $L_n\ge r$ be the absolute expanding
diagonal entry. While both norms are at most $B_0 b^n$,
the cone persists, $\norm{v_n}$ gains a factor at least
$L_n-\epsilon_n$ and $\norm{z_n}$ at most $L_n+\epsilon_n$.
Put $C_n=2\exp(2\sum_{k\ge n}\epsilon_k)$. If
$\norm{v_n}>C_n\norm{z_n}$, the difference estimate places both
chords within the observation radius. Moreover
\[
 C_{n+1}(L_n+\epsilon_n)\le C_n(L_n-\epsilon_n),
\]
so the strict inequality persists. It cannot hold initially,
as a nondecreasing positive norm cannot stay below $B_0 b^n$.
This proves the upper estimate for the projection and the reverse
estimate for chords of centers in the cone. In reverse time use
the exchanged frame, so one cone tests every chord.

For each projection take an absolute affine coordinate on
the common line. The shooting coordinate was relative to
the center. On the patch both initial frames and their
inverses are uniformly bounded, so the estimates give
bi-Lipschitz control of the pair of absolute projections.
Equal projections give tracking via the common point.

Here are explicit compact patches. At each $g^{\pm n}x$
require the existence of a forward and a backward slow vector
$v,w$ at that point with
\[
                  D_0|v\wedge w|\ge c^n.
\]
For fixed $n$ this is a closed condition by projection from
two closed unit balls, since all the slow inequalities are
closed. Intersect the conditions for all $n$. Maximizing
pairs now satisfy the same lower bounds, and their inverse
frames have norm at most $D_0c^{-n}$ in the maximum norm.
There is no continuity requirement on the choice of maximizers.

Take $o,e,f$ from a fixed countable dense subset of the plane,
with $4D_0\norm{o-x}\le P_0$. For the line $o+\R e$ require
a backward slow vector $v$ at $x$ with
\[
          1\le D_0\norm v,\qquad 8D_0^2\norm{e-v}\le1.
\]
For the line $o+\R f$ impose the forward version. These
additional tests are again closed by compact projection.
At date zero both vectors of a maximizing pair have norm
at least $1/D_0$, so such choices cover every controlled point.
In any initial maximizing coordinates the vector $v$ in
the first test is vertical and has second coordinate of
absolute value at least $1/(2D_0)$. The error in each coordinate
of $e$ is at most $1/(8D_0)$. Hence its horizontal slope
relative to the vertical coordinate has absolute value below
$1/2$. The offset of $o$ costs at most $P_0/4$ in each
coordinate, so for $|t|\le P_0$ the first coordinate on this
line is bounded by $P_0/4+(P_0+P_0/4)/2<P_0$.
The reverse-time line works in the exchanged frame.
Taking integer $D_0\ge1$ and the countable rate choices
above proves the asserted covering. Only the centers must
stay on the carrier, since the smooth cutoff maps are global.

Some box meets $D$ in positive area. Take a compact positive-area
subset of that intersection and let $P$ be its coordinate image.
Bi-Lipschitz maps in dimension two preserve area null sets in both
directions. Write $P_a=\{t:(a,t)\in P\}$. By Fubini there are $q>0$
and a positive-measure set of rows with $q<|P_a|<2q$.
Take a row of this set in its measure support, and cover that compact
row by an open set of length $<2q$. All nearby rows are in the same
open set by compactness.
More precisely, intersect the Borel set of labels satisfying
the two length inequalities with this open neighborhood.
Its inverse image in the original compact patch is Borel
and has positive area. We fix this block before making any
choice of an invariant test set.
Any two retained rows now overlap in positive length. Moreover after the
removal of a planar null set, almost every pair of retained rows
still overlaps off that set on both rows. This gives crossings
\[
             (a,t)\longleftrightarrow(a,v)
               \longleftrightarrow(b,v)\longleftrightarrow(b,s).
\]

For an invariant measurable test set $A\subset D$ choose compact
cores and open supersets with summable area errors. If the collar
widths are $\eta_k>0$, choose dates $n_k$ so large that
$k(1-1/(k+1))^{n_k}<\eta_k$. Outside a null set the orbit at these
dates eventually avoids all the errors, in either time direction.
Every exponentially tracking pair outside this null set agrees on
membership of $A$. Indeed its distance at the test dates is eventually
less than the collar width. The crossings show that $\mathbf1_A$ is
almost everywhere constant on the retained block. The union $B$ of
all its forward and backward translates is Borel, exactly invariant,
of positive area, and contained in $D$. Constancy propagates to $B$
by invariance. This proves ergodicity, using the invariant-set
criterion, or equivalently replacing an invariant class modulo
null sets by an exactly invariant representative.
\end{proof}

\subsection{Which unstable partitions are tested?}

Let $\mu$ be an absolutely continuous probability carried by $E$ with
positive exponent almost everywhere. Use $T=E$ for the local assertion.
For a globally invertible pair of $C^2$ maps we also use $T=\C$.
An admissible code is a measurable map $p:\C\to Y$ into a standard
Borel space such that, for $\mu$-almost every $x$, its plaque
\[
             P_T(x)=T\cap p^{-1}\{p(x)\}
\]
has positive Hausdorff length and is contained in $W^u_j(x)$.
The unstable assertion requires that such codes exist and that
\begin{equation}\label{eq:ac}
      \mu(\,\cdot\mid p=p(x))\ll
            \bH^1\!\restriction P_T(x)
          \quad\text{for $\mu$-a.e. }x
\end{equation}
for \emph{every} such code. A partition into singleton points cannot
serve as the existence witness.
For the global test this includes a measurable partition
subordinate to unstable curves in the usual sense. Indeed its
typical atom lies in the backward tracking class and contains
an intrinsic interval about the point. The interval has positive
Hausdorff length. On an immersed $C^1$ curve, arclength and
$\bH^1$ have the same null sets, as one sees on a countable
cover by locally bi-Lipschitz parametrizations. Thus
\eqref{eq:ac} implies the usual absolute continuity for each
such partition. The existence code constructed below can have
holes in its plaques. We never need a measurable quotient by
entire unstable leaves.

\begin{lemma}\label{lem:ac}
The unstable assertion holds in both cases above. In the global case
area preservation is needed only on $E$.
\end{lemma}

\begin{proof}
First assign $x$ the index of its first product box and the second
coordinate in that box, using a separate label outside the boxes.
Call the resulting measurable code $q$. Consider also the unused
coordinate. On each box, absolute continuity of $\mu$ and the
bi-Lipschitz estimates imply absolute continuity of the joint
coordinate law with respect to planar Lebesgue measure. Disintegration
in the second coordinate makes almost every conditional first-coordinate
law absolutely continuous with respect to length. A set of zero
Hausdorff length in the plane projects to a set of zero length on
that box. This gives absolute continuity of the conditional probability
in the plane. Since the probability is carried by its plaque, the
plaque has positive length. The tracking property follows from the
second coordinate. The first-occurrence convention keeps all points
in a nonexceptional fibre inside one box, even with $T=\C$.

We next verify $\sigma$-finiteness of length in the tracking
class. Use a countable sequence of rates $r>1$ decreasing to one.
For almost every point in question choose one with
$\log r<\chi_g^+(x)$ and use the frames in inverse time. Write
$m_r(z)$ for the dyadic level at rate $r$. For $z\in E$ put
\[
 {\cal T}(z)=\bigcap_{k\ge0}
 \left\{y:\dist(j^k y,j^k z)
       \le \frac{2}{K2^{m_r(j^k z)}}\right\}.
\]
Here $j$ is the global inverse when available. In the local
argument use the smooth cutoff of the inverse and intersect
the resulting tube with $E$. These balls are centered at the
orbit points. The corresponding grid boundaries play no role.
Choose $K\ge2$ large enough for the chord estimate of
Lemma~\ref{lem:part} to give expansion by $(1+r)/2$ in the
vertical cone. Indeed the endpoint distances in this estimate
are bounded by the displayed radii, and
$r^{-1}<1<(1+r)/2<r$.

At every date the adapted distance of each of the two points
to the center is at most one. A nonzero chord in the vertical
cone would grow beyond two. Thus projection to the first
adapted coordinate is injective, with inverse of Lipschitz
constant at most two on a subset of $[-1,1]$. The compact
tube has finite length. Since $m_r(j^n x)=o(n)$, every bound
$C\rho^n$, $0<\rho<1$, is eventually below the displayed
radius at every subsequent date. Consequently
\[
 W_j^u(x)\cap T\subset
 \bigcup_{n\ge0}g^n\bigl({\cal T}(j^n x)\cap T\bigr).
\]
Each image has finite length by the Lipschitz bound for a
fixed iterate on a compact ball, using the forward cutoff
in the local case. For $T=\C$ this allows the tracked points
to lie outside $E$. Only the centers use frames on $E$.

Fix any admissible $p$. Write $\nu_y$ for the conditional
point law given $q=y$. Take a full Borel set of points on
which the two plaque conditions and the preceding
$\sigma$-finiteness assertion hold. For almost every $y$,
$\nu_y$ is carried by the intersection of this set with
$q^{-1}\{y\}\cap T$. Its points belong to one tracking
class. Distinct $p$-plaques through these points are disjoint
and have positive length in that class by transitivity.
Hence there are at most countably many of them. Equivalently,
$p_*\nu_y$ is concentrated on its atoms.

Let $A$ be a measurable set of pairs $(t,x)$, with
$A_t=\{x:(t,x)\in A\}$. If it has measure zero for
\[
       \int\delta_t\otimes\nu_y\,\dd\mathop{\rm Law}(p,q)(t,y),
\]
then for almost every $y$ we have
$\int\nu_y(A_t)\,\dd(p_*\nu_y)(t)=0$. In particular
$\nu_y(A_t)=0$ at every atom $t$ of $p_*\nu_y$. Summing
over these atoms gives $\nu_y\{x:(p(x),x)\in A\}=0$.
Integrating in $y$ proves the domination of the law of
$(p(x),x)$ by the displayed mixture.
Disintegrating
this domination gives, for almost every $t$,
\[
       \mu(\,\cdot\mid p=t)\ll
                \int \nu_y\,\dd\mathop{\rm Law}(q\mid p=t)(y)
                   \ll \bH^1 .
\]
To justify the first domination use the common first marginal,
the law of $p$. Disintegrate the Radon--Nikodym density against
the conditional mixture and identify the resulting kernel
on a countable generating algebra of the second space.
This gives domination for one full-measure set of labels,
independent of the null set being tested. Restrict to the plaque by conditional support. This
proves \eqref{eq:ac} without assuming that length on the entire
plane is $\sigma$-finite.
\end{proof}
\subsection{Assembling the layers}

\begin{proof}[Proof of T5]
Since $O$ is finite, take $r<\min(R,1/4)$ with $|K_r(O)|<64$.
Apply the punctured test with radius bound $r$ and exponent ceiling
below $\gamma$. After the first choice take the next radius bound at
most $\rho_1$ and the next ceiling strictly below $\ell_1$, and iterate.
Take the minima of the tolerances and floors for the $N$ choices.
The closed shells are disjoint. Indeed a point in a later shell lies
within $\sigma_j<\rho_i$ of a point of $S\subset O$ for $i<j$, so it
cannot be in shell $i$. They all lie in $K_r(O)$. For any compact
control containing them, restrict the perturbation to each shell.
Write $L_i$ for the witnesses. Their finite union is invariant and
compact. Its area and integral each exceed $c$ by nonnegativity and
the estimate on any one member. Lemma~\ref{lem:part} gives the
entropy identity for the union, whose area is below $64$.
The restriction of a single inverse on the given open image works
on all the $L_i$.

Now put
\[
 D_i=L_i\cap\{x:\ell_i<\chi_g^+(x)<u_i\}.
\]
Each $D_i$ is Borel, has area above $c$, and is exactly invariant by
the shift identity. Lemma~\ref{lem:hopf} gives $B_i\subset D_i$.
Ergodicity and the same identity make $\chi_g^+$ constant
$\mu_{B_i}$-almost everywhere at some $\lambda_i$. Since the band
condition holds on \emph{all} of $B_i$, this number lies in the
open band. Lemma~\ref{lem:part} identifies it with entropy and gives
both Lyapunov directions. The support is contained in $L_i$, so the
probabilities are mutually singular. The individual $B_i$ need
not have area above the original floor.

Apply the ergodic theorem first to a countable dense collection of
continuous tests on the compact carrier. Uniform approximation then
gives a single Borel subset of $B_i$ of full area there on which
\[
 \frac1n\sum_{k=0}^{n-1}\varphi(g^k x)
       \longrightarrow\int\varphi\,\dd\mu_{B_i}
           \quad\text{for every continuous }\varphi:\C\to\R .
\]
In particular the basin has positive planar area. For a local map
apply Lemma~\ref{lem:ac} with $T=L_i$. If $g$ and its inverse
are globally $C^2$, apply it also with $T=\C$, using the actual
global inverse. The probability is unchanged. The restriction
and $g$ have the same orbits on $L_i$, so they give the same
finite word laws and the same ergodicity test modulo this probability.

For the unchanged maps continue the recursion indefinitely. At step
$i=0,1,\ldots$ further bound the radius by $r/(i+2)$ and the ceiling
by $\gamma/(i+2)$. The original signed power passes each test with
zero error. The positive floors are now individual. The strict gaps
order the exponents, their ceilings tend to zero, and the outer
radii put the carriers eventually in every neighborhood of $S$.
\end{proof}

\begin{proof}[The implication from the full-tube test]
Suppose only Definition~\ref{def:robust} and the closed return
trace bound $|\operatorname{tr} \diff_x f^{|O|}|\le2$. Fix
$K\supset K_R(S)$. At any step, given a desired radius bound
$r$ and an exponent ceiling $u$, take $0<t<\min(r,R)$ so small
that the site disks of radius $t$ have disjoint closures,
$|K_t(O)|<64$, and the block estimate at the end of
Section~\ref{sec:transport} gives $\chi_g^+<u$ on every trapped
compact in $V_t(O)$ for the finitely many signed powers.
Require the tolerance there as well as the one in
Definition~\ref{def:robust} at radius $t$. A perturbation passing
these tests on $K$ passes them on $K_t(S)$ by restriction.
The witness lies in $V_\sigma(S)\setminus K_\rho(S)$
for some $0<\rho<\sigma<t$. No other site of $O$ can be within
distance $\rho$ of this set. Indeed such a site and a site of
$S$ would have distance less than $2t$. Thus the witness lies
in the open shell of \eqref{eq:shell}.

Apply the integral estimate in Section~\ref{sec:transport} with
$A_0=|K_t(O)|$ and ceiling $u$ to select a positive lower endpoint
and a common area floor for this band. The proof above now applies
at successive radii and ceilings. In the finite case take the
minimum tolerance and floor over those steps. In the infinite
case the unchanged map passes every test. In both cases the area
used in the uniform normalized entropy bound is that of a small
tube containing the carriers. The prescribed compact $K$ itself
may have arbitrarily large area.
\end{proof}

\guide{The local cutoff and entropy arguments use
\lean{DiffeoNear.formula_on}. The full-tube implication is in
\file{HenonLocal/SRB/TubeComponents.lean} and
\file{HenonProof/Applications/FullTube.lean}. Selection and disintegration use
\file{HenonLocal/LocalPlane}, \file{HenonLocal/SRB} and the
\file{Geometry}, \file{Hopf} and \file{Conditional} modules of the
plane library. The common constants come from
\lean{PuncturedAt.layers} and \lean{PuncturedAt.sequence}.}

\section{An open interval in the conservative Newhouse slice}
\label{sec:newhouse}

In the notation of Newhouse~\cite[pp.~1728--1729]{Newhouse},
Conjecture~1.3 proposes generic absence of SRB measures in the
$a$-line for each fixed $b$. In particular the discussion following
the conjecture includes $|b|=1$. The parameter $b$ in that notation
multiplies $x$ in the second coordinate. We use $b=-1$ throughout,
so the determinant is $+1$.

\begin{proof}[Proof of T6]
For $a\ne0$ consider the similarity
\[
       T_a(x,y)=(-ay,ax),\qquad T_a^{-1}(X,Y)=(Y/a,-X/a).
\]
The conjugacy, including its parameter normalization, follows from
\[
 T_a N_{a,-1}(x,y)=(ax,a+ay-a^2x^2)=H_a T_a(x,y).
\]
Lengths scale by $|a|$ and areas by $a^2$. Thus normalized area on
$B$ pulls back to normalized area on $T_a^{-1}B$. The derivative
products are conjugate by the fixed similarity, so even the finite
time operator norms agree. Entropies agree by pulling finite
partitions in both directions. Exact invariance and ergodicity
transfer. The basin and both conditional measure assertions follow
for the transported probability from
Section~\ref{sec:components}, applied with the global inverse
\[
             N_{a,-1}^{-1}(x,y)=(-y,x-1+ay^2).
\]

Fix an indicated orbit $O$ at $a\ne0$ and a neighborhood $V$ of
$T_a^{-1}O$. By finiteness and joint continuity there is $R>0$ such
that for $|\alpha-a|<R$ we have $\alpha\ne0$ and
$T_\alpha^{-1}V_R(O)\subset V$. Choose the layers of T5 with this
radius, the requested ceiling and multiplicity, and power $1$.
The exact identity
\[
                H_\alpha-H_a=(0,\alpha-a)
\]
means that all positive-order differences vanish and the value
difference has norm $|\alpha-a|$. Whenever
$|\alpha-a|<\min(R,\delta)$, take the perturbation to be $H_\alpha$
and the compact control to be the union of the closed shells.
Transport the resulting components by $T_\alpha^{-1}$. Their supports
lie in $V$ and the prescribed entropy bands are unchanged. This
argument makes no continuation assumption on the orbit under
parameter change. For the infinite sequence at $a$ use the last
assertion of T5 with $T_a^{-1}$ fixed. If only the full-tube
assertion is available at a neutral orbit, take $K_R(O)$ as the
control in the same argument. The carriers still lie in $V_R(O)$.

At $a=3$ the fixed point $(1,1)$ of $H_3$ pulls back to
$(1/3,-1/3)$. Taking one component already gives a nonempty open
interval on which every parameter has an SRB probability.
A residual subset of $\R$ must meet that interval, which gives
the contradiction.
The probabilities just obtained are invariant, ergodic
and compactly supported. The whole-plane test in
Lemma~\ref{lem:ac} gives absolute continuity of the unstable
conditionals for the actual inverse of $N_{a,-1}$. These
probabilities thus meet the SRB requirement of the conjecture.

There is also a direct proof at $3$. Write $p=(1,1)$ and
$p'=(1/3,-1/3)$. For rational $0<R\le1/10$ the square
estimate gives $\eta,C>0$ such that $|\alpha-3|<\eta$
supplies a compact invariant $E\subset B(p,R/2)$ with
$I_{H_\alpha}(E)>C$. This follows from
Proposition~\ref{prop:square}. The independent comparison
uses the analytic test on the closed complex polydisk,
where the error is again exactly $|\alpha-3|$.

To see the small exponent ceiling explicitly, set $t=\sqrt R$.
The reference derivative is $-\id+S$, where
$S(v_1,v_2)=(v_1+v_2,-v_1-v_2)$. Let $P_t$ multiply the
anti-diagonal by $t$ and fix the diagonal. Then
$P_t S=t S P_t$, $\norm{S}\le2$, and
$t\norm v\le\norm{P_t v}\le\norm v$. Throughout $E$ the
derivative of $H_\alpha$ differs from the reference by at
most $2t^2$, since the only varying entry is $-2Y$.
Consequently
\[
 \norm{P_t\diff_z H_\alpha\,v}\le(1+4t)\norm{P_t v},
 \qquad
 \norm{\diff_z H_\alpha^k}\le t^{-1}(1+4t)^k
 \quad(z\in E).
\]
This gives the pointwise ceiling $M=4\sqrt R$, since
$\log(1+4t)<4t$.

Reduce the parameter interval to
$|\alpha-3|<\min(\eta,1,R/2)$. Then $2<\alpha<4$ and
$\dist(T_\alpha p',p)\le|\alpha-3|$. Hence
$E'=T_\alpha^{-1}E\subset B(p',R/2)$, and its exponent
integral for $N_{\alpha,-1}$ exceeds $c=C/16$.
Put $K=\overline B(p',R/2)$ and $d=c/(2|K|)$.
Writing $\chi$ for this exponent, we have
\[
 c<\int_{E'}\chi\,\dd A\le d|K|+
                  M\,|\{x\in E':\chi(x)>d\}|.
\]
The strict $d$-superlevel thus has area greater than $c/(2M)$,
and in particular $0<d<M$. By the selection and conditional
measure lemmas there is an SRB probability in the open entropy
band $(d,M)$.

Choose $R$ small enough that $B(p',R/2)\subset V$ and
$M<\gamma$. Repeat with the next ceiling below $d$ and
intersect the finitely many parameter intervals. Distinct
rates give mutually singular probabilities even when the
squares overlap, since each probability gives full mass
to its own Borel exponent level set. At $\alpha=3$ choose
at step $n\ge0$ a carrier in $B(p',2^{-n})$ and a ceiling
below $2^{-n}$ and below the preceding rate when $n>0$.
This uses only the central parameter. The one-measure
assertion in the independent comparison uses $R=1/10$.

For a fixed $N\ge1$ let $P_N$ be the set of parameters admitting
$N$ mutually singular SRB probabilities of strictly decreasing
positive entropy, each given by normalized area on an invariant
Borel part of a compact carrier. Take $J'=J$, or take
$J'=(A_n,W_n)$ with $n\in\bP$, $n\ge8$. Use for $G'$ the good
set of the cascade or the good set of this particular branch,
respectively. Applying the stable assertion with $V=\C$ at
each nonzero point of $G'$ gives
\[
 G'\setminus\{0\}\subset J'\cap\Int P_N,\qquad
 J'\setminus(J'\cap\Int P_N)
       \subset\{0\}\cup(J'\setminus G').
\]
The singleton has zero cost in \eqref{eq:periods}. The open
set is therefore conull and dense in $J'$, with $\sigma$-finite
loss on the cascade and finite loss in a listed window.
In fact, put $V_*=\bigcap_{N\ge1}(J'\cap\Int P_N)$.
The inclusion on the left holds simultaneously for all $N$,
so for every $D\subset J'$,
\[
        \bH^\omega(D\setminus V_*)\le\bH^\omega(D\setminus G').
\]
This proves both the finite bound on any finite union of open
sweeps of the first cascade and the finite bound in each listed
window. It also proves that $V_*$ is a conull dense $G_\delta$.
No common open interval for all $N$ follows from the argument.
The accumulating families at the points $X_n$ use the pointwise
assertion of A5, valid also for the unlisted lengths.
\end{proof}

\paragraph{The exceptional zero parameter.}
Here $N_{0,-1}(x,y)=(1+y,-x)$, a quarter-turn about
$(1/2,-1/2)$. Its fourth iterate is the identity and its
top Lyapunov exponent vanishes at every point. For any
finite partition, words of arbitrary length are determined
by their first four symbols. Thus the word entropies are
bounded and the metric entropy vanishes for every invariant
probability. In the formal proof the same bound is obtained
by using the entropy law for the fourth iterate. The identity
has zero entropy because repeating a symbol twice does not
increase its information rate, whereas the two-step coding
has twice the original rate. It follows that, on the good
set of the cascade, $a=0$ is exactly the parameter with no
positive-entropy SRB probability in the Newhouse coordinates.

\guide{At $3$, \lean{Henon.Paper.newhouse} uses the independent
proof \lean{RobustPositiveEntropy.newhouse_counterexample}. The conjugacy for arbitrary indicated
orbits is in \file{HenonProof/SRB}. The exceptional-set estimate is
\lean{Henon.sliceOpen_loss}. The simultaneous bounds are in
\lean{Henon.Paper.cascade_slice_domain} and
\lean{Henon.Paper.windows_slice_domain}. The zero parameter is
treated in \file{HenonProof/SRB/Zero.lean}.}

\appendix
\section{Finite witnesses and error bounds}
\label{sec:certificates}

We give the tests used in the two infinite constructions. The inputs
to a test are integers. A proposed polynomial, matrix or center can
come from any numerical search. The proofs only use the inequalities
verified on those integers and the exact interpretation of the
inequalities. In particular the small radii below are absolute error
bounds on \emph{all} coefficients in a norm, including coefficients
that are never stored.

\subsection{Shooting and entry into the iteration}

In this subsection use $U=F_a^k$ and let $U^1,U^2$ denote its two
components. The entries of the five records in
\file{HenonProof/ContinuationChain/Anchors.lean} are, in order,
the centers of $h,a_0,u,\ell,b,d$ and the four entries of a matrix
$M$ in row order, all in units of $2^{-360}$. Here are rounded
values for orientation. Only the full integers are used in the tests.
\begin{center}\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$k$ & $a_0$ & $h$ & $\ell$ & $10^6b$ & $10^6d$\\
\midrule
2&4.1204524973&.2463187934&.1670288030&18661.62034&37404.02367\\
4&4.1343639125&.1842758697&$-.0415069214$&1138.89653&4217.87512\\
8&4.1359600588&.1996563419&.0103330962&69.62488&487.73295\\
16&4.1361430974&.1958212169&$-.0025715448$&4.25455&55.72024\\
32&4.1361640856&.1967748676&.0006400000&.26000&6.40000\\
\bottomrule
\end{tabular}
\end{center}

For the two variables $h,a$ propagate values, first derivatives
and the $hh,ha$ derivatives under
\[
              X'=(a-X^2)/2+v,\qquad v'=(a-X'^2)/2-X .
\]
For instance the $ha$ entry of $(a-X^2)/2$ is
$-X_h X_a-X X_{ha}$. Start with $(X,v)=(h,0)$.
The two equations and their matrix of first derivatives are
\[
     e=(U^1_h,U^2),\qquad
     \diff e=\begin{pmatrix}U^1_{hh}&U^1_{ha}\\
                             U^2_h&U^2_a\end{pmatrix}.
\]
Here the subscript $a$ includes the dependence of the map on the
parameter. The tests verify $\det M\ne0$,
$|Me|_\infty\le2^{-226}$ at the center and
$|(\id-M\diff e)_{ij}|\le1/8$ on the box of radius $2^{-225}$.
The same bounds work by propagating secants along segments. This
proves the shooting assertion of Section~\ref{sec:cascade}.
On the resulting zero take
\[
   u=U^1,\qquad \ell=\frac{5\alpha}{4 U^1_{hh}},\qquad
   b=\frac{13\ell U^2_h}{32\beta},\qquad
   d=\frac{32b\delta}{13 U^2_a}.
\]
The first three entries are enclosed to radius $2^{-110}$ and
the last to radius $128\cdot2^{-110}$. Each division checks that
the denominator excludes zero. Substitution gives \eqref{eq:slots}
and division of the consecutive center differences by the respective
units verifies \eqref{eq:join}.

\paragraph{Polynomial error arithmetic.}
Write $D_0=2^e$ and let $(p,u)$ represent any polynomial $P$
satisfying $|D_0P-p|_1\le u$, with $p$ integral. One can choose any
new center $z$ for a product of two such balls $(p,u),(q,v)$.
A valid error at that center is
\[
 \left\lceil
 \frac{|pq-D_0z|_1+uv+|p|_1 v+|q|_1 u}{D_0}
 \right\rceil .
\]
For addition or subtraction simply add the two errors and the norm
of the discrepancy of the new center. These formulas follow by
expansion and the coefficient triangle inequality. The same proof
gives a separate bound for degrees at most $n$ by first discarding
all higher input degrees, since they cannot contribute to these
outputs. We use both bounds in the column tests below.

For the initial physical legs take $(n,e)=(11,132)$. In
\eqref{eq:frame} put $a=a_0+dt$, $X_0=h+\ell x$,
$X_1=\psi_a(X_0)+by$, and run
$X_{j+1}=a-X_j^2-X_{j-1}$ through $X_k$. The physical outputs
are $X_k,\psi_a(X_k)-X_{k-1}$. Subtract the right hand side of
\eqref{eq:frame} formed with the trial pair, and only then divide
the two error bounds by lower bounds on the absolute output units.
The resulting bounds on $|Q-Q_{\rm trial}|_1$ and
$|P-P_{\rm trial}|_1$ are $10^{-12}$ and $19\cdot10^{-12}$,
respectively. They apply to the four auxiliary pairs and to $A_0$
at $k=32$. In particular the last pair has error at most
$35\cdot20\cdot10^{-12}$ in \eqref{eq:chain-norm}, by the matrix
bounds below. This is the initial radius in the schedule.

For clarity, the integer products used to compute the discrepancy are
ordinary convolutions. Put $s=2n+1$ and $w=2e+46$. The coefficient
of $x^iy^jt^l$ occupies position $i+sj+s^2l$ in base
$2^{w+1}$. Positions add correctly for products of two polynomials
through degree $n$. A center has at most $8192$ entries, each of
modulus at most $2^{e+7}$, so its mass is at most $H=2^{20}D_0$.
The bound $H^2+4D_0H<2^w$ leaves room for signed digits, including
the product residual $pq-D_0z$. Digit extraction checks the range
before computing the absolute mass. Thus a rounding or cutoff
proposal is charged even when it changes the sign
of a coefficient. The proof uses $(11,80)$ for the main trial
arithmetic and $(14,80)$ for the wider defect test.

\guide{In \file{HenonProof/ContinuationChain} the relevant files are
\file{Shooting.lean}, \file{Initial.lean}, \file{Orbit.lean},
\file{Entry.lean} and \file{InitialChecks.lean}.
\file{Grid.lean} and \file{Balls.lean} give the signed residual
semantics. The separate projected estimates are in \file{Tight.lean}.}
\subsection{The real matching test and exceptional turns}

There are $\binom93=84$ boxes per component through degree six
in \file{Boxes.lean}, with endpoints in units of $10^{-10}$.
All trial coefficients lie in the corresponding boxes with margin
at least $5\cdot10^{-7}$. Each trial component has mass at most
$10^{-5}$ above degree six. The entry bounds and the schedule of
Section~\ref{sec:cascade} keep the actual normalized coefficients
inside the boxes, with mass at most $2\cdot10^{-5}$ above degree
six. For example four of the rows are
\[
\begin{array}{ccc}
 (i,j,l)&Q&P\\
 (0,1,0)&[-.725741,-.725737]&[-.812502,-.812406]\\
 (1,0,0)&[-.000002,.000002]&[.895637,.895641]\\
 (2,0,0)&[.526264,.526267]&[.597372,.598258]\\
 (3,0,0)&[-.010997,-.009913]&[-.006157,-.005417].
\end{array}
\]
These and the slots give the signs in \eqref{eq:critical}.

To replicate the derivative and secant bounds write
$(m+s)^i=E_i+sO_i$ with $s^2=w$ and start with $(1,0)$. Iterate
\[
       (E_{i+1},O_{i+1})=(mE_i+wO_i,\ E_i+mO_i).
\]
Sum the rows with $j=0$, multiplying by $t^l$, for the even
and odd parts of each axis value. Rows with $j=1$ give the two
parts of its vertical derivative. Thus, if these last pairs are
$(e_Q,o_Q),(e_P,o_P)$, the factor $B$ in the trace is
$2(e_Qe_P-wo_Qo_P)$. Carry the value and both $m,w$ derivatives
under the product rule. For each of the three coordinate directions
also carry a secant interval for every such quantity. Use
\[
       (uv)'_{\rm sec}=u_{\rm left}v'_{\rm sec}
                                      +u'_{\rm sec}v_{\rm right}.
\]
The estimates work also at a zero increment, since the secant
identity after multiplication by the increment is all that is
needed.

Here are bounds that suffice for the whole tail. List in order
the modulus of the value, the maximum of the two derivative moduli
and the maximum modulus of their secants. Include the secant of
the value in the middle bound. On the matching box, $(2,10,100)$
and $(4,20,200)$ are invariant bounds for $E_i,O_i$ respectively
under the displayed recursion. For example the new $m$ derivative
of $E_i$ is bounded by $2+.02\cdot10+.14\cdot20$, and the new
$w$ derivative by $.02\cdot10+4+.14\cdot20$. For a derivative
secant one can use
$20+20+.02\cdot100+.14\cdot200$ for the first component and
$100+20+20+.02\cdot200$ for the second. Multiplication by $t$
preserves the larger bounds since $|t|\le.55$. Thus one adds
$2\cdot10^{-5}(4,20,200)$ to the radii after summing through
degree six. Evaluating $f,g,B(f_mg_w-f_wg_m)$ with these intervals
gives the real-domain bounds. A path of three coordinate segments
gives the stated secant representation for any two samples.

\paragraph{Locating a third or a quarter.}
Repeat the same evaluation with inputs fixed at the following
centers. For trace $T$ set $z=(2-T)\nu^2/16$. The last three
columns bound $|f|,|g|,|w_0L-z|$ there.
\begin{center}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$T$&$m_0$&$w_0$&$t_0$&$F$&$G$&$W$\\
\midrule
$-1$&$-.00235$&.102387&.284305&.00079&.000180&.000335\\
$0$&$-.001586$&.068861&.191582&.00056&.000136&.000210\\
\bottomrule
\end{tabular}
\end{center}
For the actual match let $M,D,T_1$ be the absolute differences
in $m,w,t$. Subtracting the two equations and the trace identity
from their values at the centers gives
\[
\begin{aligned}
  1.04 M &\le F+.012D+.016T_1,\\
  .17T_1 &\le G+.94M+.64D,\\
  .64D &\le W+.25w_0(M+D+T_1).
\end{aligned}
\]
For the last inequality expand $wL-w_0L_0=(w-w_0)L+w_0(L-L_0)$.
Eliminating the three errors gives, componentwise,
\[
 \begin{array}{ll}
 T=-1:&(M,D,T_1)\le(.00094,.001,.0102),\\
 T=0:&(M,D,T_1)\le(.00066,.00054,.0065).
 \end{array}
\]
For instance, substitute the second bound into the first to bound
$M$ in terms of $D$, do the same for $T_1$, and then solve the last
inequality for $D$. Thus $\sqrt w$ belongs to $[.3184,.32156]$
and $[.26136,.26346]$, respectively, giving
\[
\begin{array}{cccc}
 T & x_- &x_+&t\\
 -1&[-.32487,-.31980]&[.31509,.32016]&[.274,.295]\\
 0&[-.26572,-.26228]&[.25910,.26254]&[.185,.1982].
\end{array}
\]

\paragraph{Evaluating the displacement.}
At either site $u=x_\pm$ take a component $p$ of the leg.
For each fixed $a,j\ge0$ with $1\le a+j\le3$, enclose one of
its nine translated coefficients by
\[
 [x^a y^j]\,p(u+x,y,t)\ \in\
   \sum_{\substack{i\ge a,\ l\ge0\\i+j+l\le6}}
      \binom ia p_{ijl}\,u^{i-a}t^l+[-.00016,.00016].
\]
Indeed the tail after the substitution $(u+x/2,y/2,t)$ has norm
at most $.00002$, and recovering a coefficient costs at most $2^3$.
For the half-return $R$ from one site to the other denote the
centered leg expansions at source and target by $U_-,U_+$.
Solve $U_+(\iota R)=\iota U_-$ through order three. In detail,
for either expansion $U$ along a path $z=z_1r+z_2r^2+z_3r^3$
the first three coefficients of $U(z)$ are
\[
 U_1 z_1,\quad U_1 z_2+U_2(z_1),\quad
 U_1 z_3+\diff U_2(z_1)z_2+U_3(z_1),
\]
where $U_j$ denotes the part of degree $j$. Solve the triangular
system for the coefficients of $\iota R(z)$ in succession, using
$(U_{+,1})^{-1}=\operatorname{adj}(U_{+,1})/\nu$.
Reverse the roles of the two expansions for the return trip.
Starting along $(1,0)$ gives
$s$ and the horizontal data of Section~\ref{subsec:exclusions}.
For the third turn also start along $(-1/2,s)$. The interval
upper endpoints for $V$ of the third-turn test and $CC'$ of the
quarter-turn test are strictly below $-.3$ and $0$, respectively.
For the early sweeps use the same directional calculation with the
explicit iterates and unit spatial scales. At the fixed point use
$h_0=1/2$ for the third turn. For period two, the smaller axis
coordinate is in $[.13396,.13398]$ for the third and
$[.29289,.29290]$ for the quarter, with opposite coordinate
$2-h_0$. For period four, the brackets on $\sqrt a$ in
Section~\ref{subsec:exclusions} give the following outward bounds
for the positive axis site, with opposite coordinate $-h_0$.
\[
 \begin{array}{ccc}
 T & a & h_0\\
 -1 & [4.09114,4.09116] & [.21407,.21410]\\
 0 & [4.06131,4.06134] & [.17542,.17546].
 \end{array}
\]

\guide{The tail calculation is in \file{JetTerms.lean},
\file{Tail.lean}, \file{Scan.lean} and \file{Band.lean}.
The turn tests are in \file{HenonProof/Exclusion}, in particular
\file{CenterChecks.lean}, \file{Localize.lean},
\file{CheckedThird.lean} and \file{CheckedFourth.lean}.}
\subsection{The input action and its powers}

Here we justify the use of the particular norm \eqref{eq:chain-norm}.
The data are the trial pairs, the 21 sets of nominal scalars and the
columns of $C,T_0,K$ in \file{Trials.lean} and \file{Reference.lean},
with denominator $2^{80}$, and $D$ in \file{LowTable.lean}, with
denominator $2^{21}$. The polynomial literals use $88$-bit
fields biased by $2^{87}$. Reading from the low end, the field for
$x^iy^jt^l$ of degree $b=i+j+l$ has index
\[
          \binom{b+2}{3}+i(b+1)-i(i-1)/2+j .
\]
For the matrix $D$ use lexicographic order instead. Number the
coordinates through degree eleven from zero. For $x^iy^jt^l$
the number is
\[
     364-\binom{14-i}{3}+j(12-i)-j(j-1)/2+l
\]
in the first component, with $364$ added in the second. The matrix
columns use 72-bit fields with the integer in each field biased
by $2^{23}$. The six constrained positions are retained with zero
rows and columns.

The maximum absolute column sums are bounded by
\[
       \norm D_1\le 4.62,\qquad
       \norm{D^2}_1\le1.36,\qquad \norm{D^3}_1\le .42 .
\]
These tests use the signed sums in each product before taking
absolute values. If $N_0$ denotes the maximum of the first three
terms in \eqref{eq:chain-norm}, then
\[
       N_0(v)\le6|v|_1,\qquad N_0(Dv)\le.78 N_0(v)
\]
since $.42<.78^3$. In particular large individual column sums of
$D$ are compatible with contraction in this norm.

Let $\rho v$ denote $v-C\pi v$ with horizontal constant removed.
Write $\xi(v)$ for the constant removed and $m(v)=-T_0\pi v$.
The column estimates for this projection are
\[
       |\rho v|_1\le2.8|v|_1,\qquad
       |\xi(v)|\le6|v|_1,\qquad |m_j(v)|\le5|v|_1 .
\]
To see the first bound separate the five selected slots and
the horizontal constant from the remaining coefficients. The
absolute masses of the remaining parts of the five columns of $C$
are at most $2.8$, and $\pi C=\id$. All changes are confined to
degrees $\le11$. These bounds also prove
$\mathcal O(\mathcal P v)\le35|v|_1$.

For each unconstrained low monomial $e$ of unit coefficient form
$v=\mathcal L e$ at step 20. If $[p]$ denotes the vector through
degree eleven, the tests give
\begin{align*}
 |[\rho v]-D[e]|_1&\le .0003,& |v_{>11}|_1&\le .012,\\
 |\xi(v)|&\le2.45,& |m_j(v)|&\le .85\,w_j,\qquad w=(2,18,2,3,8).
\end{align*}
In these tests the two substitutions on a monomial use repeated
products of the components of $Z_0$ and $Y_0$. After the two
sign choices and application of $K$, the low part is enclosed to
$\ell^1$ error at most $10^{-6}$. Its center satisfies the three
finite-dimensional comparisons with bounds $.0002,2.4,.84w_j$.
The preceding projection estimates absorb the error. The separate
full mass calculation pays for the high degrees.

Suppose $\mathcal N(E)\le1$ with $\pi E=0$ and horizontal
constant zero, as required for input errors. For the high input
write $v_h=\mathcal L E_{>11}$. Each substituted monomial has norm at
most $.626^{12}$, whence
\[
            35|v_h|_1\le 2\cdot26\cdot .626^{12}<.19 .
\]
By linearity, the low part of $\rho\mathcal L E$ has $N_0$ norm
at most
\[
               .78+6\cdot.0003+6\cdot2.8\cdot.19/35=.873 .
\]
The other terms of the output norm are bounded respectively by
$35\cdot.012+.19$, $2.45/3+2\cdot.19/35$ and
$.85+5\cdot.19/70$. All are below $.88$.

\paragraph{Scalar directions and recovery.}
For the five standard vectors $e_j$ the data give $F e_j$
by formal differentiation of $B_*$. At each step form the sum
over $j$, weighted by $w_j$, of each of the following quantities.
The bounds on these sums are
\[
\begin{array}{lc}
 |F e_j|_1 &50\\
 |\rho F e_j|_1 & f_i/6\\
 |\xi(F e_j)| &3f_i\\
 |(e_j-T_0\pi F e_j)_l| &w_l f_i .
\end{array}
\]
The second row involves only degrees $\le11$, so the factor six
above gives exactly the needed output norm bound.
At step 20 one checks also
$\norm{\id-\pi F T_0}_1\le1/2$. Thus if
$\mathcal O(\mathcal P v)\le r$, the scalar bounds give
$|\pi F T_0\pi v|_1\le50r$ and hence $|\pi v|_1\le100r$.
Since $\norm C_1\le9$, this implies $|v|_1\le(4.03+900)r$.
For $K$ the two column tests are
$\norm{\id-KJ_*}_1\le j_i$ at all steps and
$\norm{\id-J_*K}_1\le1/2$ at step 20. The estimate
$\norm{J_*}_1\le1$ follows from $.16\cdot1.3\cdot4.6<1$
and the derivative bound below. This proves both inequalities
in \eqref{eq:recover}.

\paragraph{Uniformity in degree.}
Here are the remaining size estimates entering the nonlinear
bound. The nominal data and their coefficient sums satisfy
\[
\begin{gathered}
 |\lambda|\le.25,\quad |\mu|\le.062,\quad |\tau|\le.115,\quad
 \max(|5\lambda/8|,|32\mu/13|)\le .16,\\
 |B_{*,1}|_1\le4.1,\quad |B_{*,2}|_1\le2.9,\quad
 |P_*|_1\le4.6,\quad |(P_*)_{>1}|_1\le1.6,\quad
 \max(\norm{Y_0},\norm{Z_0})\le.626 .
\end{gathered}
\]
For the two components of $W$ the bounds are $55$ and $140$
in units of $10^{-14}$. The checks against step 20 use the
componentwise masses of the differences of the nominal triples.

Let $r\le10^{-7}$ bound both output states and the input in the
respective norms, and let $d$ bound the output difference.
Both triples move by at most $3.1r$ from their nominal values,
and their differences cost at most $3.1d$. For instance the time
component changes by at most $.115(18+8)d$. For the first two
components of $Y$ the nonlinear parts are scalar multiples of
$s_2\Delta_1,s_3\Delta_2$. Their differences cost at most
$.16\cdot 2\cdot3\cdot4.03\,rd<4rd$.
All triple norms stay below $.64$. The first and second derivative
costs for a monomial of degree $j$ are bounded by
\[
     j(.64)^{j-1}\le1.3,\qquad j(j-1)(.64)^{j-2}\le5.3
\]
for the applicable positive orders. This follows by testing the
first few integers and using the successive ratios. Subtracting
the linearization at the nominal triple, a difference of two
substitutions of $P_*+E$ therefore costs at most
\[
      \big(1.6\cdot5.3\cdot3.1^2+1.03\cdot1.3\cdot3.1\big)rd
                  \le86rd .
\]
Here $|E|_1\le(1+1/35)r$, and the part of $P_*$ of degree at most
one has no second derivative. The two substitutions and the nonlinear
part of $Y$ together cost at most $(172+1.3\cdot4.6\cdot4)rd<200rd$.
The corresponding coefficient for a change of input and triples
after application of $K$ is at most $2\cdot26\cdot1.3\cdot1.03<70$.
This finishes the bounds used in \eqref{eq:chain-est}.

\guide{The finite estimates are collected in \file{Evidence.lean}.
\file{Keys.lean} identifies the coordinates, \file{LowPowers.lean}
handles the matrix powers and \file{Pass.lean} interprets each input
column. See also \file{FrameScore.lean}, \file{Recover.lean},
\file{Inverse.lean}, \file{Shape.lean} and \file{Remainder.lean}.}
\subsection{A cut with a constant tail}
\label{subsec:recorded-cut}

For the upper bound at the other end of the parameter range put
\[
 \begin{aligned}
 Q&=10^{23}, & A&=569931078670027200974000,\\
 Y&=17019215626896585396000,&
             b&=(A+190)/Q,\qquad c=Y/Q.
 \end{aligned}
\]
Use $X_0=Y$, $D_0=Q$ and Table~\ref{tab:tail}, repeating its last
row forever. The variational column $D_i$ is included to indicate
the tangency calculation behind the choice of these numbers.
For $i\ge1$ the checks give
\[
\begin{aligned}
 |X_i^2+Q(X_{i-1}+X_{i+1}-A)|&\le696389165270456291377500,\\
 |2X_iD_i+Q(D_{i-1}+D_{i+1})|&\le698506100552187140935280.
\end{aligned}
\]
At the center $Y^2+Q(2X_1-A)=4897061164320476816000000$
and $2(Y+D_1)=-270$. These small defects alone would not imply
a cut. Instead put
\[
        V_1=(c^2-b)/2,\qquad V_i=(110-X_i)/Q\quad(i\ge2).
\]
In the notation $U_i=2Q^2 V_i$ the test for $i=2,\ldots,30$ is
\[
        U_i\ge4Q^2,\qquad
        2Q^2\big(2Q(A+190)+U_{i-1}+U_{i+1}\big)\le U_i^2 .
\]
At every later index the three entries are the same as for $30$.
The two inequalities on the first line of \eqref{eq:barrier}
follow directly with $X_2$ as in the table. Hence the cut argument
applies to every length and proves
$\TopA\le b<5.699310786700272009742$.
\begin{table}[tbp]
\centering\small
\caption{Integer tail data for the upper cut. The values at $i=29$ are repeated for every larger index.}\label{tab:tail}
\begin{tabular}{@{}rrr@{}}
\toprule
$i$ & $X_i$ & $D_i$\\
\midrule
1 & $283517270832239595825824$ & $-17019215626896585396135$\\
2 & $-250908565558484355237048$ & $-3495168675137528031305$\\
3 & $-343137274868374810920431$ & $-520139546377521803081$\\
4 & $-356592249812434519919747$ & $-74416654767581701144$\\
5 & $-358511972724535057174428$ & $-10588500564222002759$\\
\addlinespace[3pt]
6 & $-358785017385915966970507$ & $-1505429741899953184$\\
7 & $-358823835611557968742585$ & $-214012158194991040$\\
8 & $-358829353973960599176021$ & $-30423527520730883$\\
9 & $-358830138452113962765892$ & $-4324936322466437$\\
10 & $-358830249971644954914289$ & $-614822467013274$\\
\addlinespace[3pt]
11 & $-358830265824990877930811$ & $-87401668064690$\\
12 & $-358830268078664007927725$ & $-12424808690729$\\
13 & $-358830268399040702090269$ & $-1766280601715$\\
14 & $-358830268444584674169803$ & $-251090156899$\\
15 & $-358830268451059094533149$ & $-35694366360$\\
\addlinespace[3pt]
16 & $-358830268451979482394086$ & $-5074224357$\\
17 & $-358830268452110322495133$ & $-721339401$\\
18 & $-358830268452128922405854$ & $-102543856$\\
19 & $-358830268452131566523949$ & $-14577386$\\
20 & $-358830268452131942405350$ & $-2072286$\\
\addlinespace[3pt]
21 & $-358830268452131995839737$ & $-294592$\\
22 & $-358830268452132003435839$ & $-41879$\\
23 & $-358830268452132004515683$ & $-5954$\\
24 & $-358830268452132004669191$ & $-847$\\
25 & $-358830268452132004691013$ & $-121$\\
\addlinespace[3pt]
26 & $-358830268452132004694115$ & $-18$\\
27 & $-358830268452132004694556$ & $-3$\\
28 & $-358830268452132004694619$ & $-1$\\
29 & $-358830268452132004694629$ & $0$\\
\bottomrule
\end{tabular}
\end{table}
\subsection{Independent shooting for the lower endpoint of the enclosure}

For the lower bound close a period-32 orbit by reflection. Use
$Q'=10^{110}$ and the following integers, concatenating the two
lines in each entry.
\begin{center}\small
\begin{tabular}{@{}rl@{}}
$y'$ & \texttt{1701921562689658539613450696640245187041146306884836402}\\
 & \texttt{4235326433371036766435492264233228924986986400801207733}\\[3pt]
 $m'$&\texttt{56993107867002720097408486102587140790206422575441520244}\\
 & \texttt{7321037351956556422485163974020049714414511680110405280}
\end{tabular}
\end{center}
Let $y=y'/Q'$, $a_\pm=(m'\pm10^{30})/Q'$ and start at
$(X_0,Y_0)=(y,(a-y^2)/2)$. One step on the site and on each of
two initial tangent columns $(1,0),(0,1)$ is
\[
 (X,Y)\mapsto (Y,a-X-Y^2),\qquad (u,v)\mapsto(v,-u-2Yv).
\]
For intervals in units $1/Q'$ use the four endpoint products and
divide by $Q'$, rounding down for the lower endpoint and taking
one plus the floor for the upper. Divide by two in the same way
at initialization. The resulting bounds have the following strict
signs, with $g(a)=2Y_{16}+X_{16}^2-a$.
\[
 \begin{aligned}
     &g(a_-)>0,\qquad g(a_+)<0,\\
     &X_{16}<0,\qquad -2<\tr \diff H_a^{32}(X_0,Y_0)<2
                                  \quad(a_-\le a\le a_+).
 \end{aligned}
\]
For the first two tests run the recurrence separately on each
singleton. The remaining two use the full interval. At a zero
of $g$ both the starting point and the sixteenth image are fixed
by $(X,Y)\mapsto(X,a-X^2-Y)$, a reverser. Thus the point returns
in 32 steps. It cannot return in 16 steps since $y>0$.
Its least period is therefore 32, and
$5.699310786700272009740<a_-\le\TopA$.

\guide{See \file{HenonProof/Window/Rows.lean} for the infinite
upper bound and \file{HenonProof/Window/Witness.lean} for the
independent lower bound. The latter uses
\file{HenonProof/Interval/Shooting.lean}.}

\section{Prescribing the distance to the boundary}
\label{sec:placement}

We strengthen the window selection by putting a lower as well as
an upper bound on the distance to $a_*$. For this appendix put
$A=\TopA=a_*$, $\rho=1/\Lambda$, $t_p=\rho^p$. The trace may now
increase. The full-measure parameter set and the residual parameter
set are still the two sets of A3 and A2.

\begin{theorem}\label{thm:placement}
Fix $0<\theta<\rho$. For all sufficiently small $\eps>0$ there
is a closed sweep of least period $N\in\bP$, with algebraic endpoints,
contained in $(A-\eps,A-\theta\eps)$, of width at least
$c(\theta)\eps^{8/3}$. The period has order $\log(1/\eps)$.
The site is continuous on the closed sweep, analytic and elliptic
on its interior. Its orbit is invariant under coordinate swap.
Its trace maps the closed sweep strictly monotonically onto $[-2,2]$
with a Lipschitz inverse. The metric and category conclusions in A5
hold on its interior.

If one allows only odd parts $1,3$, the same statement holds with
width at least $c(\theta)\eps^3$.
\end{theorem}

We give details of the uniformity in the two lengths. Keep the
notation $G_p,S_p,D_p$ of Section~\ref{sec:windows} and use
$x_{p,i}(a,y)$ for the exterior solutions. For $p<q$ put
\[
 J_{pq}(a,y)=x_{q,1}(a,y)-x_{p,1}(a,y)>0,\qquad
 G_{pq}=\tfrac12(G_p+G_q)=G_p+J_{pq}.
\]
All the strict edge inequalities and the secant and quadratic
estimates for $G_p$ pass to $G_{pq}$ by averaging. Denote its first
zero by $(M_{pq},h_{pq})$. Comparison with the two individual minima
gives $A_p<M_{pq}<A_q$. Use the upper root also for the mixed equation.

\subsection{Three limits for the exterior problem}

The centers $h_p$ converge to some $h$. Indeed, for $q>p$,
\[
  \tfrac89(h_q-h_p)^2\le G_p(A_p,h_q)
        \le G_p(A_q,h_q)+(A_q-A_p)\le A-A_p .
\]
The same argument works for $h_{pq}$. In particular the errors in
the centers are $O(t_p^{1/2})$ by \eqref{eq:distance-single}.
The estimates below apply in shrinking rectangles
$|a-A|+|y-h|\le C(3/4)^p$ for any fixed $C$, intersected with
the original input rectangle. We will use constants
$E,I>0$ and $P\in[2/5,1]$ defined by
\begin{equation}\label{eq:three-limits}
 \begin{aligned}
      D_p(A,h)t_p&\longrightarrow E,&
           J_{p,p+1}(A,h)/t_p&\longrightarrow I,\\
 \frac{G_p(a,y)-G_p(b,y)}{b-a}&\longrightarrow P
          &&\bigl(p\to\infty,\ a<b,\ (a,b,y)\to(A,A,h)\bigr).
 \end{aligned}
\end{equation}

For the third limit let $u_i=(x_{p,i}(b,y)-x_{p,i}(a,y))/(b-a)$.
The vector $u$ has boundary zero and solves the tridiagonal system
with right side one, diagonal $x_{p,i}(a,y)+x_{p,i}(b,y)$ and
off-diagonal entries one. Its maximum norm is at most $1/2$ and
the secant in \eqref{eq:three-limits} is $1-2u_1$.
Subtracting two such systems and using
\eqref{eq:exterior-diff} shows that these vectors, and hence the
displayed secants, are Lipschitz in $(a,b,y)$ with a common constant.
For fixed distinct $a,b$ the secants converge since each $G_p$
increases with $p$ and is bounded. Approximation by a fixed pair of
distinct parameters proves the joint limit. Its bounds follow from
\eqref{eq:g-param}.

For the other limits use the continuant of a row list $c_i$,
with tridiagonal off-diagonal entries $-1$. The determinant is the
product of pivots
\[
         u_1=c_1,\qquad u_i=c_i-1/u_{i-1}.
\]
Here $D_p$ uses rows $-2x_{p,i}$ for $1\le i\le p-1$.
If $C_{pq}$ denotes the absolute continuant for rows
$-x_{p,i}-x_{q,i}$ for $1\le i\le p-2$, subtraction at equal
parameter and center gives
\begin{equation}\label{eq:jump}
             C_{pq} J_{pq}=x_{p,p-1}-x_{q,p-1}\in[4,8].
\end{equation}
Indeed the difference solves the homogeneous recurrence up to that
last position and starts at $(0,J_{pq})$. There is one negative pivot
for $C_{pq}$ and two for $D_p$. All pivots have modulus at least
three. In particular a change of the preceding pivot, at fixed row,
costs at most $1/9$ times that change. Together with
\eqref{eq:exterior-diff}, this gives
\begin{equation}\label{eq:varlogs}
 \max\bigl(|\Delta\log D_p|,\ |\Delta\log J_{pq}|\bigr)
                    \le 2(p+1)(|\Delta a|+|\Delta y|).
\end{equation}
For the second inequality include the numerator of \eqref{eq:jump}.
The bound is independent of $q>p$.

Here are details of the limiting products. In either of the lists
for $D_p,C_{p,p+1}$ insert one row near the middle when passing from
$p$ to $p+1$. A position $d$ sites from the ends of a negative block
differs from $-R(a)$ by $O(2^{-d})$. This follows by comparing with
the constant solution $-R(a)$, using the contraction by $1/2$ on
successively shorter subblocks. Equivalently, at a negative site the
modulus of a difference between two profiles is at most one quarter
the sum of the two neighboring moduli. Thus a middle row differs
from $2R(a)$ by $O(2^{-d})$. Its pivot differs from $\Lambda(a)$ by
$O(2^{-d})$ also, by summing the geometric errors of ratio $1/9$.

On the first half, comparing exterior profiles of consecutive lengths
at the same indices gives exponentially small errors from the far
boundary. To see this, up to the last common negative site apply the
same difference inequality starting at the fixed left boundary,
including the common positive position. At distance $d$ from the
first possible disagreement in signs the error is at most $8\cdot2^{-d}$.
On the second half apply reflection to each profile, shifting the
indices by one. This argument applies to the two summands of the
rows for $C_{p,p+1}$ separately. At the inserted row both adjacent
pivots are exponentially close to $\Lambda(a)$. More explicitly,
insert the row after $\lfloor p/2\rfloor$ rows. The matched rows
differ by $O(2^{-p/2})$ because the distances just used are at least
$p/2-O(1)$. Propagating through the pivots multiplies the preceding
error by at most $1/9$ at every matched row. At the insertion, the
new pivot contributes $\log\Lambda(a)+O(2^{-p/2})$ to the log
absolute determinant and changes the input of the next matched
row by $O(2^{-p/2})$. Since $\log|u|$ costs at most $1/3$ times
the change of a pivot, summation gives
\[
 \big|\log B_{p+1}-\log B_p-\log\Lambda(a)\big|
               \le C_0 p(9/10)^p,\quad
                B_p=D_p\ \text{or}\ C_{p,p+1}
\]
for an absolute $C_0$. Summability proves finite, strictly positive
limits of the products divided by $\Lambda(a)^p$.
The numerator in \eqref{eq:jump} for $q=p+1$ converges by reflection
and convergence of the first two coordinates. Its lower bound is four.
This proves \eqref{eq:three-limits}. In particular $D_i t_i\to E$
uniformly for $p\le i\le3p$ on the shrinking rectangles, by
\eqref{eq:varlogs}. For $J_{pq}$ the ratio to its value at $(A,h)$
tends to one uniformly for every $q>p$ there.
\subsection{One distance constant for both constructions}

Let $(b,z)$ be the first zero of $G_p+2sJ_{pq}$, with $s=1$ or
$s=1/2$. Compare the equations at $z$ and $h_p$. We get
\begin{align*}
 2s J_{pq}(b,z)&\le G_p(A_p,z)-G_p(b,z),\\
 G_p(A_p,h_p)-G_p(b,h_p)&\le 2s J_{pq}(b,h_p).
\end{align*}
Dividing through by the secants and using the uniform bounds proves
\[
        \frac{b-A_p}{J_{pq}(A,h)}=\frac{2s}{P}+o(1)
\]
uniformly in $q>p$. At $q=p+1$, $s=1$ we obtain
$(A_{p+1}-A_p)/t_p\to2I/P$. The tail of the geometric series gives
\[
 U=\frac{2I}{P(1-\rho)}>0,\qquad A-A_p=U t_p+o(t_p).
\]
Taking the ratio of the two increments for general $p,q$ shows
$(M_{pq}-A_p)/(A_q-A_p)\to1/2$ uniformly. Consequently
\begin{equation}\label{eq:nominal}
    A-M_{pq}=\tfrac U2(t_p+t_q)+o(t_p).
\end{equation}
We use the same formula for $p=q$ by putting $M_{pp}=A_p$.

For the single sweep the estimates apply also to its right endpoint.
Indeed $W_p-A_p\le16/16^{p-1}=o(t_p)$, and
\eqref{eq:g-quad} bounds the displacement of the upper root by
$O(\sqrt{W_p-A_p})$. In particular
$d=1/D_p(W_p,y(W_p))\sim t_p/E$, and \eqref{eq:fold-size} gives
$W_p-A_p\le16d^2$ since $S_p=4d$ at $W_p$. For $A_p\le a\le W_p$
put $\Delta y=y(W_p)-y(a)\ge0$. By \eqref{eq:g-quad} at $a$,
$S_p(a,y(a))\ge0$ and \eqref{eq:g-param},
\[
 \tfrac89(\Delta y)^2\le G_p(a,y(W_p))\le W_p-a\le16d^2 .
\]
Thus $\Delta y\le6d$ and \eqref{eq:exterior-diff} bounds the change
of any other position by $2d+8d^2\le12d$ since $d\le1$.
The Euclidean movement of every site is less than $25d$.
This supplies the bounds used in
Section~\ref{sec:scale}. For the single sweep in that section take
$p$ minimal with $(1+\eta)U t_p<\eps$, where
$\eta=(\rho-\theta)/4$. Then $(1+\eta)U t_p\ge\rho\eps$,
and \eqref{eq:nominal} puts the entire closed sweep in the
required band.

\subsection{The increasing trace sweep}

For $p<q\le3p$, at a zero of $G_{pq}$ the site $(y,x_{p,1})$
goes to $(y,x_{q,1})$ in $p$ steps and back in $q$ more. Indeed the
equations at the two centers are both $y^2+x_{p,1}+x_{q,1}=a$.
Only these two positions are small. A shorter period would have to
exchange them, forcing the two gaps to coincide. Thus the least period
is $p+q$. The swap sends $(y,x_{p,1})$ to $(x_{p,p-1},y)$, the
predecessor of the other mark. As the swap conjugates $H_a$ to
$H_a^{-1}$, it preserves the full orbit.
Put $S=(S_p+S_q)/2$, $D=D_p$, $D'=D_q$, $K=1/D+1/D'$.
At the two centers use as ordered bases the respective response
vectors $(1,v_{p,1})$, $(1,v_{q,1})$ and the vertical unit vector.
In these bases the derivative from the first center to the second
has matrix
\[
         \begin{pmatrix}1&D\\-S&1-DS\end{pmatrix}.
\]
The first column follows by transporting the response of gap $p$
and subtracting the response of gap $q$. The other column follows
from its first entry and determinant one. Interchange $D,D'$ for
the next segment. Multiplication gives
\begin{equation}\label{eq:double-trace}
                       T-2=DD'S(S-2K).
\end{equation}

Put $\tau_i=t_i/E$, $\tau=\tau_p$. Consider the upper root from
$M_{pq}$ to $M_{pq}+(4\tau)^2$. For large $p$ this segment is in
the parameter rectangle by \eqref{eq:nominal}. The mixed versions
of \eqref{eq:g-param} and \eqref{eq:g-quad} give
$\tfrac89(y-h_{pq})^2\le a-M_{pq}$ there. Hence all these roots
lie in the shrinking rectangles used in \eqref{eq:three-limits}.
In particular
for large $p$ we have
\[
  9/10\le D_i\tau_i\le11/10\quad(i=p,q),\quad
  D'\ge4D,\quad 4\tau/5\le K\le3\tau/2,\quad p\tau\le10^{-5}.
\]
Here $\Lambda>6$ and $q\ge p+1$. The function $S/K$ starts at
zero and reaches two by the mixed version of \eqref{eq:fold-size}.
Use the section from its last crossing of $3/2$ before that first
crossing of two. At ratio $3/2$ one has
$DD'K^2=2+D'/D+D/D'>16/3$, so $T<-2$. At ratio two $T=2$.

For completeness we bound all secants of the trace on this section.
We have $\tau\le S\le3\tau$, $S-K\ge\tau/3$ and
$0\le a-M_{pq}\le9\tau^2$. For two upper roots in increasing
parameter order, put $r=\Delta y>0$. Testing the quadratic relation
at each of the two roots, once in each direction, gives
\[
    \tau r\le\Delta a\le 8\tau r,\qquad
                  \tfrac23 r\le\Delta S\le4r .
\]
For the first pair of bounds the secant in $y$ is bounded below
by the earlier slope at the earlier parameter and above by the later
slope at the later parameter, with \eqref{eq:g-param} used to change
parameter. For the second pair apply \eqref{eq:response-diff}.
Use \eqref{eq:varlogs} and
$|u-v|\le\max(u,v)|\log u-\log v|$ for positive $u,v$. With
$W=D\tau_p D'\tau_q$, this gives
\[
        |\Delta K|\le48p\tau r,\qquad |\Delta W|\le44pr .
\]
For example, the sum of the two log variations is bounded by
$2(p+q+2)(1+8\tau)r$ and $W\le(11/10)^2$.
For $F=S(S-2K)$ the exact difference is
\[
       \Delta F=\Delta S\big((S-K)_1+(S-K)_0\big)
                         -\Delta K(S_1+S_0).
\]
Thus $\tau r/3\le\Delta F\le25\tau r$. The term
$F_0\Delta W$ costs at most $\tau r/100$ since $|F_0|\le9\tau^2$.
Use $1/2<W<2$ in $W_1\Delta F+F_0\Delta W$. It follows that
\begin{equation}\label{eq:double-speed}
       \frac{E^2}{64}\Delta a
        \le t_{p+q}\Delta T\le64E^2\Delta a .
\end{equation}
Truncate on the left at trace $-2$. This supplies the strictly
increasing closed sweep. Its width is between
$t_{p+q}/(16E^2)$ and $256t_{p+q}/E^2$. All its positions in
parameter space still satisfy \eqref{eq:nominal}, since
$9\tau^2=o(t_p)$.

The endpoint parameters are algebraic by the same cyclic field
argument as for one center. This time the marking is analytic even
across both ends. First solve
$\re H_a^i(y,v)-y=0$ for $v$, for $i=p,q$. Its partial derivative
in $v$ at the solution is $D_i>0$. The mixed equation with the two
analytic neighbors substituted has partial derivative $S>0$ in $y$.
The implicit function theorem applies again. By uniqueness these
solutions agree locally with the closed branch. Extend at the two
ends and use persistence of the distinct finite sites to preserve
least period. In particular the derivative bounds obtained by
dividing \eqref{eq:double-speed} by $\Delta a$ apply at the endpoints
themselves.
\subsection{The discrete choice of gaps}

\begin{proof}[Proof of Theorem~\ref{thm:placement}]
Use a list $\mathcal L$ in which every sufficiently large member is
even with half again in the list. Suppose that for every sufficiently
large integer $k$ the first member strictly larger than $k$ is at most
$dk$, for $1<d\le2$. Put
\[
 N_p=\min\{N\in\mathcal L:N>2p\},\qquad
 q_p=N_p-p,\qquad C_{pq}^*=\tfrac U2(t_p+t_q).
\]
We have $p<q_p\le3p$ for $p$ large. Choose the least $p$ with
$(1+\eta)C^*_{p,q_p}<\eps$, where $\eta=(\rho-\theta)/4$.
This $p$ tends to infinity. If $p\in\mathcal L$ and
$(1+\eta)C^*_{pp}<\eps$, take $q=p$ and the single sweep of period
$p$. Otherwise take $q=q_p$ and the double sweep of period $p+q$.

In every case
\[
             \rho\eps\le(1+\eta)C^*_{pq}<\eps .
\]
For the lower bound in the single case use
$C^*_{p-1,q_{p-1}}\le U t_{p-1}$ and minimality. If the single
choice failed only by distance, $C^*_{p,q_p}\ge C^*_{pp}/2$ suffices.
If $p\notin\mathcal L$, then $N_{p-1}>2p$ since the only intervening
even candidate $2p$ would imply $p\in\mathcal L$. Hence $N_p=N_{p-1}$
and $q_p=q_{p-1}-1$. In particular
$C^*_{p,q_p}\ge\rho C^*_{p-1,q_{p-1}}$.

By \eqref{eq:nominal} the distance of every point of the closed
sweep from $A$ is within $\eta C^*_{pq}$ of $C^*_{pq}$ for all large
$p$. This puts it strictly between $\theta\eps$ and $\eps$, since
$(1-\eta)\rho/(1+\eta)>\theta$. Also $t_p\asymp\eps$, and the
period is between $p$ and $4p$. Both sweep constructions give
width at least a fixed positive multiple of $t_{p+q}$. As
$p+q\le 2dp$, the width is bounded below by a constant times
$\eps^{2d}$. The lists of odd parts $\{1,3,5\}$ and $\{1,3\}$
meet the hypotheses with $d=4/3,3/2$ respectively, by inspection
between successive powers of two. Apply A3 and the inverse trace
bounds as in Section~\ref{sec:windows}. Restrict A2 separately.
\end{proof}

\guide{The normalized products are proved in
\file{HenonProof/Spacing/Profiles.lean}. The one- and two-center
statements are \lean{Henon.Spacing.one_center} and
\lean{Henon.Spacing.analytic_two_centers}. The choice and the entropy
conclusions are \lean{Henon.Spacing.Periods.windows},
\lean{Henon.Spacing.spaced} and \lean{Henon.Spacing.first_entropy}.}

\subsection{Restricting the least period to powers of two}
\label{sec:binary-sweeps}

This subsection is an informal supplement. Its additional
constructions play no part in the proof of A5 or in the Lean
comparisons. The difficulty with powers of two is the jump in
the available period just after $2p$. In a range where two
centers give too small a width we introduce two more. The gap
between them can absorb the excess length without a corresponding
decrease in width.

\begin{proposition}\label{prop:dyadic}
For every $0<\theta<\rho$ and all sufficiently small $\eps>0$
there is a closed sweep in $(A-\eps,A-\theta\eps)$ of width
at least $c(\theta)\eps^3$, of least period a power of two
comparable to $\log(1/\eps)$. The marks are elliptic on its
interior and satisfy A3 on a relatively conull dense $G_\delta$
there. Along a sequence of scales one can achieve width of order
$\eps^2$ with just one center.
\end{proposition}

\paragraph{Independent ends of a gap.}
For $j\ge8$ prescribe $x_0=v,x_j=w$ independently in $[0,1/2]$.
Use the same signs and bounds as in Section~\ref{sec:windows}.
Let $P_j(v,w,a)$ be the resulting $x_1$ and $P_\infty(v,a)$
the first entry of the half-line solution with just $x_1$
positive among the exterior sites. Write
\[
 \Delta_j=P_\infty-P_j,\qquad
 G(a,v)=v^2+2P_\infty(v,a)-a .
\]
On bounded sequences the square-root update is again a
contraction of ratio at most $1/2$. All derivatives of fixed
order in the data are bounded independently of the length.
Indeed the linearized equations have diagonal $2x_i$ and
off-diagonal entries one. Their inverse has norm at most $1/2$
on the supremum space by a geometric series. Apply implicit
differentiation repeatedly, with only products of lower derivatives
as new terms. This argument applies on the half-line as well.
All finite solutions are real analytic.

Write $D_j$ for the continuant of the rows $-2x_i$,
$1\le i\le j-1$. For the rows $-x_i-x_i^\infty$,
$1\le i\le j-2$, take the negative of the continuant and call
it $C_j$, where the superscript denotes the half-line profile.
The signs of the pivots are the signs of their rows. Thus both
quantities are positive. A corner cofactor and propagation of
the difference starting with zero at $i=0$ give, respectively,
\[
      \partial_w P_j=D_j^{-1},\qquad
      \Delta_j=(x_{j-1}-x^\infty_{j-1})/C_j .
\]
The numerator is in $[4,8]$. With
$\Lambda(a)=R(a)+\sqrt{R(a)^2-1}$, the pivot estimates above give
\begin{equation}\label{eq:independent-gap}
\begin{gathered}
 D_j\asymp C_j\asymp\Lambda(a)^j,\qquad
 \Delta_j\asymp\Lambda(a)^{-j},\qquad
 |\partial_w\Delta_j|\lesssim\Lambda(a)^{-j},\\
 |\nabla^r\Delta_j|\lesssim j^r\Lambda(a)^{-j},\qquad
 |\nabla^r\log D_j|+|\nabla^r\log C_j|\lesssim j
                      \quad(r=1,2).
\end{gathered}
\end{equation}
Indeed the discrepancies of the rows from $2R(a)$ have bounded
absolute sum by the exponential tail estimate from either end.
The discrepancies of the pivots from $\Lambda(a)$ have the same
property by the ratio $1/9$. This bounds the log products after
normalization. Differentiating the pivot recursion gives uniform
first and second derivative bounds for each pivot, using the same
ratio for the highest derivative.

In particular $G_j(a,v)\to G(a,v)$ with two derivatives.
Since $(A_j,h_j)\to(A,h)$,
\[
 G(A,h)=G_v(A,h)=0,\quad -G_a(A,h)=P,\quad
 Q=G_{vv}(A,h)\ge16/9 .
\]
At equal ends $h$ and parameter $A$, telescope the jumps
$J_{i,i+1}$ from $j$ to infinity. By \eqref{eq:three-limits}
this gives
\begin{equation}\label{eq:gap-coefficient}
 \Delta_j(h,h,A)\sim g_0 t_j,\qquad
               g_0=I/(1-\rho)=PU/2 .
\end{equation}

\paragraph{Adding centers in reflected pairs.}
We prove a width formula that also describes the limits of
this construction. Fix an even integer $m\ge2$. In cyclic order
use the gaps
\[
          p,\ k,\ d_1,\ldots,d_{m-1},\ k
\]
with $p\le k\le3p$, $L\le d_i\le3p$, $d_i=d_{m-i}$.
Here $L$ is sufficiently large and then $p$ is sufficiently large.
Set $d_0=d_m=k$ and require
\[
        \ell_i=\min(d_{i-1},d_i)<p,\qquad
        z_i=t_{\ell_i},\qquad s=\min_i z_i,\qquad t=t_p .
\]
Let $N$ be the sum of the gaps. The first two centers are at
$0,p$. Number the others $1,\ldots,m$ in order, with values $w_i$.
Use $v_0,v_p$ at the first two. The reflection $r\mapsto p-r$
interchanges these and reverses the numbered centers. We will
obtain a reflected sweep $J$ with
\begin{align}
 A-a&=\tfrac U2(t+t_k)+O(t_k\sqrt{z_1})+o(t)\asymp t
                       \qquad(a\in J),\label{eq:more-location}\\
 |J|&\asymp \Lambda^{-D},\qquad
 D=p+2k+\tfrac12\sum_{i=2}^{m-1}\max(d_{i-1},d_i).
                                             \label{eq:more-width}
\end{align}
The constants are uniform over the gaps for fixed $m$.

Keep $|v_0-h|,|v_p-h|\le p^2 t$ and $A-2Ut\le a\le A$.
Then $\Lambda(a)^{-j}/t_j=1+O(pt)$ for $j\le3p$.
After solving the gaps, the equation at a center of value $v$
with adjacent values $v_l,v_r$ at gaps $j,j'$ is
\begin{equation}\label{eq:center-row}
       G(a,v)-\Delta_j(v,v_l,a)-\Delta_{j'}(v,v_r,a)=0 .
\end{equation}
This expression involves only finite profiles after cancellation.
Its Jacobian in the center values is symmetric, being the Schur
complement of the gap rows in the full residual Jacobian.

Solve the numbered equations in the box
$c_0\sqrt{z_i}\le w_i-h\le C_0\sqrt{z_i}$.
To verify the signs, use
\[
 G(a,v)=P(A-a)+\tfrac12 Q(v-h)^2
 +O\big((A-a)^2+|v-h|(A-a)+|v-h|^3\big).
\]
We have $P(A-a)\le4g_0t\le(4/\Lambda)g_0 z_i$. For fixed box
constants, the sum of the deficits at $w_i$ is between
$0.9g_0z_i$ and $2.1g_0z_i$. Indeed \eqref{eq:gap-coefficient}
applies at the reference data. By \eqref{eq:independent-gap}
the cost of changing $w_i,a$ is
$O(\ell_i z_i(C_0\sqrt{z_i}+t))$ since $jt_j$ decreases.
Changing the far end costs
$O(z_i(C_0\sqrt{t_L}+p^2t))$ by the sharper far derivative.
Both errors divided by $z_i$ can be made uniformly small.
Choose $Qc_0^2/2<g_0/10$ and $QC_0^2/2>3g_0$ and increase
$L,p$. Since $4/\Lambda<2/3$, the lower and upper faces now
give strict negative and positive signs for the corresponding row.
The diagonal derivative in that row is
$Q(w_i-h)+O(z_i+t+\ell_i z_i)\asymp\sqrt{z_i}$ and the sum
of the other derivative magnitudes in the center variables
is $O(z_i)$. Solving each numbered equation with all the other
values frozen thus gives a contraction of the box in supremum
norm. Its fixed point is unique and locally analytic. If $B$ is
the numbered Jacobian block, divide its rows by their positive
diagonals. The result differs from the identity by less than
$1/2$ in operator norm. Hence
\[
       \|B^{-1}\|\lesssim s^{-1/2},\qquad
       \det B\asymp\prod_{i=1}^m\sqrt{z_i}.
\]
For the determinant use the eigenvalue bound and continuity along
the line from the identity. At fixed $v_0,v_p$ we have
$\partial_a w_i=O(s^{-1/2})$ by implicit differentiation.

\paragraph{Separating the two variations.}
Set $v_0=v_p=y$. Uniqueness gives the reflection, and the two
remaining rows agree. Write $F(y,a)$ for their common residual.
By \eqref{eq:independent-gap}--\eqref{eq:gap-coefficient},
\[
 F=P(A-a)-g_0(t+t_k)+O(t_k\sqrt{z_1})+o(t),\qquad
                       F_a=-P+o(1).
\]
Indeed changing $y,a$ costs $O(p^3t^2)$ in the deficits, and
changing the other end of gap $k$ costs $O(t_k\sqrt{z_1})$.
For the derivative the corrections to $G_a$ are
$O(pt+t/\sqrt{s})$, with $s\ge t$. Thus $F$ has opposite
signs at $A-2Ut,A$ and defines a unique analytic $a(y)$,
giving \eqref{eq:more-location}.

Before solving the numbered equations, let the diagonal and
mutual derivatives in the two distinguished rows be $\alpha$
and $v=D_p^{-1}$ and denote their block of derivatives in the
numbered values by $W$. Evaluate on the reflected solution.
After elimination the reduced matrix at fixed $a$ is
\[
       \begin{pmatrix}\alpha&v\\v&\alpha\end{pmatrix}
                         -WB^{-1}W^{\mathsf t}.
\]
It commutes with interchange. Denote its eigenvalues on
$(1,1)$ and $(1,-1)$ by $L_+$ and $L_-$ respectively. Then
\[
 \begin{aligned}
 u&=(L_+-L_-)/2=v+O(t^2/\sqrt{s})\asymp t,\\
 L_\pm&=G_v(a,y)+O(pt+t^2/\sqrt{s})=Q(y-h)+O(pt),\\
 a'&=-F_y/F_a=-L_+/F_a=O(p^2t).
 \end{aligned}
\]
Here $\|W\|\lesssim t$ and $\alpha-G_v=O(pt)$ by
\eqref{eq:independent-gap}. Primes denote differentiation
along $a(y)$. The numbered equations give
$w_i'=O(p^2t/\sqrt{s})=o(1)$. Therefore
\[
       \alpha'=Q+o(1),\qquad
       |v'|+\|W'\|=O(pt),\qquad \|B'\|=O(1).
\]
For the first bound the differentiated diagonal error is
$O(p^2t)$ by the second derivatives in \eqref{eq:independent-gap}.
For the second use the log derivative of each gap determinant.
The third follows from the bounded second derivatives of the
finite profiles. Differentiating the Schur correction now costs
$O(pt^2/\sqrt{s}+t^2/s)=o(1)$, so $L_\pm'=Q+o(1)$.

Both $L_-+u/2$ and $L_-$ increase from negative to positive on
$|y-h|\le p^2t$. Between their respective zeros,
\begin{equation}\label{eq:even-pair}
 |y-h|=O(pt),\qquad -u/2\le L_-\le0,\qquad
            3u/2\le L_+\le2u,\qquad a'\asymp t .
\end{equation}
Only positions $0,p$ have value $y$ since
$\sqrt{s}\ge\sqrt t$ and the open gaps are bounded away from
the center box. A nontrivial shift preserving this pair would
interchange the two positions, which is impossible as $N>2p$.
This proves least period $N$.

\paragraph{Width from the cyclic determinant.}
Let $\mathcal J$ be the Jacobian of the original cyclic equations,
with diagonal $2x_i$ and neighbors one. Then
$\det(-\mathcal J)=T-2$, with $T$ the trace of the return.
Indeed twist the boundary to $b_{i+N}=\zeta b_i$, $\zeta\ne0$.
The terms of the determinant using exactly one corner traverse
the cycle and contribute $-\zeta-\zeta^{-1}$. All other terms
are constant in $\zeta$. At an eigenvalue of the derivative
product the recurrence $b_{i+1}=-2x_i b_i-b_{i-1}$ gives a
kernel. As the product has determinant one, the constant term
is its trace. Now take $\zeta=1$.

Eliminating the open gaps and then the $m$ numbered centers
in the negated matrix, using evenness of $m$, gives
\[
 \begin{aligned}
     T-2&=\Pi L_+L_-,&
     \Pi&=\Big(\prod_{\text{gaps }j}D_j\Big)\det B,\\
 \Pi&\asymp\Lambda^{N-\frac12\sum_i\ell_i},&
             |(\log\Pi)'|&\lesssim p+s^{-1/2}.
 \end{aligned}
\]
The last estimate uses $\tr(B^{-1}B')$. Since
$\ell_1=d_1,\ell_m=d_{m-1}$, adding adjacent minima and maxima
yields
\[
  2\sum_{i=1}^{m-1}d_i-\sum_{i=1}^m\ell_i
       =\sum_{i=2}^{m-1}\max(d_{i-1},d_i).
\]
Hence $\Pi\asymp\Lambda^D$ with $D$ in \eqref{eq:more-width},
and $D\ge3p$. At the first end of \eqref{eq:even-pair},
$T=2-3\Pi u^2/4<-2$ for large $p$, since $\Pi u^2\to\infty$.
At the other end $T=2$. Throughout,
\[
 \frac{T'}{\Pi}=Q(L_++L_-)+o(t)\asymp t ,
\]
as $(p+s^{-1/2})t^2=o(t)$ and $L_++L_-\ge u$.
By \eqref{eq:even-pair}, $dT/da\asymp\Lambda^D$.
Restricting to $-2\le T\le2$ proves \eqref{eq:more-width}.
For $m=2$ the sum is empty. This is the cancellation needed for
the choice of period.
\paragraph{Fitting a power of two.}
\begin{proof}[Proof of Proposition~\ref{prop:dyadic}]
Fix $\eta>0$ with $(1-\eta)\rho/(1+\eta)>\theta$.
For every large $p$ take the largest power of two $N\le4p$.
Thus $2p<N\le4p$. We specify a nominal distance
$w=(U/2)c_p t_p$ for each choice. Fix a sufficiently large
integer $K$ and use the cutoff $L$ above for $m=2$.

If $N\ge3p+2K+L$, take four centers with $k=p+K$ and
$d_1=N-3p-2K$. We have $L\le d_1\le p-2K<p$.
Put $c_p=1$. By \eqref{eq:more-location} the relative error
in $A-a$ from $w$ is $O(\rho^K)+o(1)$, less than $\eta$ by
choosing $K$ and then $p$ large. The width is comparable to
$\rho^{2K}t_p^3$ by \eqref{eq:more-width}.

Otherwise use two centers with $q=N-p\in(p,3p]$ and
$c_p=1+\rho^{N-2p}$. By \eqref{eq:nominal} the relative error
tends uniformly to zero. The width is comparable to
$t_N\ge \rho^{2K+L}t_p^3$ by \eqref{eq:double-speed}.
Whenever $p$ itself is a power of two, insert the single-center
sweep of period $p$ first at this level, with nominal distance
$Ut_p$ and width comparable to $t_p^2$. The latter follows from
\eqref{eq:width-single} for the lower bound and the estimate
$W_p-A_p\le16/D_p(W_p,y(W_p))^2$ above for the upper bound.

These nominal distances decrease to zero and the ratio of a term
to the next is at most $\Lambda$. Indeed within a level the ratio
is at most two. Across levels the last factor $c_p$ is at most the
first factor at $p+1$. This is immediate if $c_p=1$ or $p+1$
is a power of two. Otherwise $N$ does not change and the
two-center choice persists with increasing factor.

Take the first $w$ with $(1+\eta)w<\eps$. Its predecessor gives
$w\ge\rho\eps/(1+\eta)$. The entire closed sweep lies in the
required band, $t_p\asymp\eps$, and its width is at least a fixed
positive multiple of $\eps^3$. The period lies between $p$ and $4p$.
Apply A3 to its elliptic interior. Finally, along powers of two
$j\to\infty$ take $\eps_j=2Ut_j$. The single-center sweep lies in
the prescribed band for all large $j$ since $\theta<\rho<1/2$.
Its width is comparable to $\eps_j^2$.
\end{proof}

\paragraph{What the cubic exponent measures.}
Fix the single- and two-center constructions above and any fixed
finite list of the reflected families in \eqref{eq:more-width},
including the four-center construction. Keep their lower cutoffs
fixed. Restrict to sweeps of least period a power of two.
Along $j=2^r\to\infty$ put $\eps_j=(U/4)t_j$. Then every such
sweep meeting $(A-\eps_j,A)$ has \emph{full} width
$O(\eps_j^3)$. Indeed finitely many initial sweeps stay away
from $A$. For one center of period $n$, the distance is at least
$(U/2)t_n$, so $n>j$, hence $n\ge2j$. Its width is
$O(t_n^2)=O(\eps_j^4)$. With two centers the distance is at least
$(U/3)t_p$, so $p>j$. Now $n=p+q>2j$ forces $n\ge4j$,
and the width $O(t_n)$ is again $O(\eps_j^4)$. For the remaining
families the distance is comparable to $t_p$ and the exact
exponent in \eqref{eq:more-width} is at least $3p$ because
$k\ge p$. Their widths are $O(t_p^3)=O(\eps_j^3)$. Take the
largest constant over the fixed list.

Thus an exponent less than three cannot work at every sufficiently
small scale for a single sweep from these constructions with that
period restriction. This estimate gives no upper bound for other
families, for unbounded numbers of centers or for the length of a
union of sweeps.

\section{A real annulus estimate}\label{sec:annular}

Here we give the estimate on the sine cylinder used in the proof of
local entropy. The parameter of the sine is fixed before we take a
neighborhood of the map. There is an important difference between the
two periodicities in this argument. We shall use the vertical period
of the limiting derivative, but we impose only horizontal equivariance
on the maps in the neighborhood.

Write $\Sigma_s=\{(x,y)\in\R^2:|y|\le s\}$, $e_1=(1,0)$,
$e_2=(0,1)$ and
\[
 T(x,y)=(x+y,y),\qquad
 S_A(x,y)=T\bigl(x,y+(A/2\pi)\sin(2\pi x)\bigr).
\]
For a horizontally periodic set $D$ put
$D_0=D\cap\{0\le x<1\}$. In all derivative expressions we use the
lift, even at points which cross the cut of $D_0$. We write
$[u,v]=\det(u,v)$. We use the logarithmic growth and integral
$\chi_F^+,I_F$ with the same conventions as for a compact carrier,
including the value zero where the limit fails to exist.

\begin{proposition}\label{ann:floor}
There is a countable set $\mathcal X\subset(0,\infty)$ such that for
all sufficiently small $A>0$ outside $\mathcal X$ one can choose
$B\ge16$ and $\eps,c>0$ with the following property. Suppose
$F=(X,Y)$ satisfies
\begin{align}
 F(z+k e_1)&=F(z)+k e_1 \qquad (z\in\R^2,\ k\in\Z), \nonumber\\
 \det\diff F&=1\quad\text{on }\Sigma_B,\qquad
 \norm{F-S_A}_{C^{12}(\Sigma_B)}<\eps,\label{ann:test}\\
 \int_0^1 Y(t,0)\,X_x(t,0)\,\dd t&=0. \nonumber
\end{align}
Here $F$ is $C^{12}$ at each point of the strip, and the norm
is the maximum of the suprema through order twelve, including
values. Then there is a closed horizontally periodic set $D$ with
\[
 \Sigma_{15/2}\subset D\subset \Sigma_{17/2},\qquad F(D)=D,\qquad
 \int_{D_0}\chi_F^+\,\dd A>c .
\]
In fact $D$ can be taken between two invariant graphs.
\end{proposition}

We first construct the graphs. A lower bound on a single finite-time
integral then follows by continuity. The issue is passage to the infimum over all
times. We shall measure the loss by pairs of passages through the same
height of a logarithmic derivative. At a high pair we either see an
isolated maximum or can select two maxima separated by a minimum.
The latter alternative will require estimates on a whole family of
nearby real orbits. The twelfth derivative enters there, in estimating
the error of polynomial interpolation and in obtaining disks on which
to make the estimates.

The uniform estimate to be proved is Proposition~\ref{ann:tail}.
Sections~\ref{ann:disks}--\ref{ann:levels} give the real disk
estimates and select the levels. We recall the two standard
map rigidity inputs in \S\ref{ann:rigidity}, then use the first
one in \S\ref{ann:single}. For the two maxima we first sample
a rectangle in \S\S\ref{ann:coordinates}--\ref{ann:rectangle}.
The finite tests on this rectangle are stated in
\S\ref{ann:tests} and proved in
\S\S\ref{ann:arms}--\ref{ann:completion}. Here the main
estimates are a projective calculation on the arm of the
smaller maximum and the control of a mixed second derivative.
The last two subsections pass to a limit and apply the
second rigidity input.

\subsection{Two bounding circles}\label{ann:circles}

For all sufficiently small $A$ and sufficiently small $\eps$ in
\eqref{ann:test}, independently of $B$, the following preliminary
conclusions hold. The map $F$ is injective on $\Sigma_B$, and its inverse
$G$ on $F(\Sigma_B)$ is defined in particular on $\Sigma_{B-1}$, which
it maps into the interior of $\Sigma_B$. Off $F(\Sigma_B)$ give $G$
arbitrary values. Thus $GF=\id$ on $\Sigma_B$ and $FG=\id$ on
$\Sigma_{B-1}$. On their respective strips, $F,G$ commute with horizontal integral
translations, have determinant one and satisfy
\begin{equation}\label{ann:jets}
             \norm{\diff^j F},\ \norm{\diff^j G}\le4,\qquad
             1\le j\le12 .
\end{equation}
Indeed $\norm{F-T}_{C^{12}}$ can be made arbitrarily small and
$\norm{T^{\pm1}}<2$. The lower Lipschitz bound follows on a segment.
For $w\in\Sigma_{B-1}$, the equation
$z=T^{-1}w-T^{-1}(F-T)(z)$ is a contraction on the closed ball of
radius $1/2$ about $T^{-1}w$. Differentiate $FG=\id$, in increasing
order. Every term at order $j\ge2$ other than
$(\diff F)\diff^jG$ contains a derivative of $F-T$ of order at least
two. This proves \eqref{ann:jets}, with uniformity also in the
location of the inverse chart.

We include the translated-curve argument. It needs only the first ten
derivatives. For each $\omega=k+\sqrt2$, $k\in\Z$, $|\omega|\le9$, we
construct a $C^1$ map $K$ and $b\in\R$ with
\begin{align}
 K(t+1)&=K(t)+e_1,\qquad F(K(t))=K(t+\omega)+b e_2,\label{ann:translate}\\
 \sup_t\norm{K(t)-(t,\omega)}&\le1/32,\qquad
 \sup_t\norm{K'(t)-e_1}\le1/32 .\nonumber
\end{align}
It is useful to have constants independent of the width of the real
strip. Only the original map must have zero flux and preserve area.

\paragraph{Approximation.}
In the complex estimates use the maximum norm on $\C^2$. Write
$r_j=16^{-j-1}$, $p=10^{-100}$ and $a=10^{-40}$.
There are trigonometric polynomials $P_j$ in $(x,y/32)$, real on
the real plane, converging there to $F-T$ for $|y|\le10$, with
\begin{equation}\label{ann:smoothing}
 \norm{P_0}_{8r_0}\le p,\qquad
 \norm{P_{j+1}-P_j}_{8r_{j+1}}\le p r_j^8.
\end{equation}
Subscripts here bound both imaginary parts. To see this, take a smooth
one-periodic $w$ equal to $32t$ on $|t|\le10/32$, zero near the ends
of $[-1/2,1/2]$ and with $|w|\le15$. Use the Fourier series of
$(F-T)(x,w(t))$, identified with a complex scalar $f$. Both sets of
pure derivatives through order ten have bounds
$M\le C_w\norm{F-T}_{C^{10}(\Sigma_B)}$. For $v=(i,j)\in\Z^2$ let
$m_v=\max(1,|i|,|j|)$. Parseval on successive circles gives
\[
 \sum_v m_v^{20}|\widehat f(v)|^2\le4M^2,\qquad
 \sum_v m_v^8|\widehat f(v)|
 \le2M\Big(\sum_v m_v^{-4}\Big)^{1/2}.
\]
Use $m_v\le16^j$ at step $j$. The modes there have modulus at most
$\ee^{2\pi}$ on the indicated tube. In the new terms
$m_v>16^j=(16r_j)^{-1}$. Taking real and imaginary parts on the
real plane, extended by reflection, proves \eqref{ann:smoothing}
when the initial smallness is chosen accordingly.

Put $U_j=T+P_j-k e_1$. On the tube of width $7r_{j+1}$,
$\norm{\diff(U_{j+1}-U_j)}\le32p r_j^7$. In particular
$\norm{\diff U_j-\diff T}\le200p$ on the tube of width $7r_j$.
On the real band $|y|<10$, the error in approximating $\diff F$
is at most $64p r_j^7$ and hence
\[
             |\det\diff U_j-1|\le10^4p r_j^7 .
\]
There is also a quadratic remainder bound
$\norm{U_j(z+v)-U_j(z)-\diff U_j(z)v}\le\norm v^2$ on the tube of
width $2r_j$ for $\norm v\le r_j/4$. Apply Cauchy's estimate to
each increment on its own tube and sum. Apart from the initial term
the resulting second derivative bounds are $O(p r_i^6)$, $i<j$.

We need the determinant estimate also at complex arguments.
On the set
\[
 {\cal C}(r)=\{|\im x|\le2r,\ |\im y|\le r/4,\
                             |\re y|\le9.5+4r\}
\]
one has, at $r=r_j$,
\begin{equation}\label{ann:detcorr}
                     |\det\diff U_j-1|\le a r_j^7 .
\end{equation}
For $j=0$ this follows from the first derivative bound. For the step
take $(x,y)\in\mathcal C(r)$, $r=r_{j+1}$, and use the slice
\[
 \zeta\longmapsto
 \left(\re x+5\zeta\im x,\
       \re y+\frac{24\zeta}{5(1+\zeta^2)}\im y\right).
\]
It passes through $(x,y)$ at $\ii/5$. For $|\im\zeta|<1/2$,
$|1+\zeta^2|\ge|\zeta|+1/4$, so the slice is in
$\mathcal C(16r)$ and in the tube of width $7r$. On the real line it
stays in $|y|<10$. Thus for $U_{j+1}$ the two bounds on the
determinant error are $2a(16r)^7$ and $10^4p r^7$. Three lines
between the real axis and the upper edge give at $\ii/5$ at most
their geometric mean, smaller than $a r^7$. This proves the induction.

\paragraph{Correction of a translated circle.}
At width $r=r_j$ write $K=(t+u,v)$, with $u,v$ periodic and real
on the real line. Keep $K-(t,\omega)$ and its derivative bounded
by $1/128-r/8$ on $|\im t|<4r$. With $+$ denoting translation by
$\sqrt2$, keep
\[
 E=U_j(K)-K_+-b e_2,\qquad \norm E_r\le e=a r^8 .
\]
The initial choice is $K=(t,\omega)$ and $b=0$. The slope bounds
put $K$ on the working strip of width $r$ in $\mathcal C(r)$.
Write $d=r/8$, $h=1+u'$ and
\[
 M=\begin{pmatrix}h&0\\ v'&1/h\end{pmatrix},\qquad
 g=M_+^{-1}E,\qquad
 \beta=\frac{\partial_y(U_j)_1(K)}{h_+ h}.
\]
The first column of $M_+^{-1}\diff U_j(K)M$ is
$e_1+M_+^{-1}E'$ and the upper right entry is $\beta$.
The determinant estimate \eqref{ann:detcorr} therefore bounds the
error from $\left(\begin{smallmatrix}1&\beta\\0&1\end{smallmatrix}\right)$
by $O(e/d)$ on width $r-d$. In particular $|\beta|\le3$ and the
mean of $\beta$ is greater than $1/2$.

Use the correction $(K+M\eta,b+\delta b)$ given by
\[
  \eta_{2,+}-\eta_2=g_2-h_+\delta b,\qquad
  \eta_{1,+}-\eta_1=g_1+\beta\eta_2 .
\]
Take $\delta b$ to be the mean of $g_2$, and choose the constant in
$\eta_2$ to kill the mean in the second equation. For a zero-mean
right hand side the zero-mean solution costs at most $d^{-2}$ times
its norm on losing width $d$. Indeed, for $n\ne0$ the distance of
$n\sqrt2$ to the integers is at least $1/(4|n|)$ by taking the
difference of two squares. In the Fourier solution one sums
$2\sum_{n\ge1} n\ee^{-2\pi nd}\le d^{-2}$.
Thus $|\delta b|\le4e$, the zero-mean part of $\eta_2$ costs at
most $12e/d^2$, its constant at most $80e/d^2$ and
$\norm{\eta}_{r-2d}\le280e/d^4$. The correction to the curve and
its derivative are bounded by $1120e/d^4$ and $1120e/d^5$ on
width $r-3d$. Both are at most $r/16$.

For clarity, the first-column error is at most $4e/d$ in each
entry. Solving for the lower right entry by the determinant gives
error at most $34e/d$, since $|\beta|\le3$. Hence the uncancelled
linear part, after multiplication by $M_+$, is at most
$4\cdot68\cdot280e^2/d^5$. Together with the quadratic remainder and
the change to $U_{j+1}$ this gives, on width $r/16$,
\[
 (80000+1120^2)e^2/d^8+p r^8\le a(r/16)^8.
\]
The slope and position bounds hold on width $4r_{j+1}$.
The corrections are summable with their first derivatives on the real
line. The limit satisfies \eqref{ann:translate}, since $k$ was
subtracted in $U_j$.

\paragraph{Removal of the translation.}
On $|y|<12$ the closed form $Y\,\dd X-y\,\dd x$ has a primitive.
Its increment under $e_1$ is constant, and vanishes by
\eqref{ann:test}. Integrate on the period of $K$. By
\eqref{ann:translate} the integral is $b$, whence $b=0$.
The horizontal coordinate of $K$ is strictly increasing and onto.
With $k=-9,7$ the two resulting graphs have heights in
$[-17/2,-15/2]$ and $[15/2,17/2]$, respectively. Both $F$ and $G$
send the middle line strictly between the graphs. If an image of a
vertical segment from that line to the boundary left the closed
region, an interior point would map to a boundary graph, contrary to
injectivity and invariance of that graph. This proves $F(D)=G(D)=D$
for their intervening region. In particular $15\le |D_0|\le17$.

\subsection{Heights, complete excursions and the finite-time loss}
\label{ann:loss}

For the estimates that follow, $D$ can be any closed periodic set
between the stated strips, invariant under $F$ and its inverse.
Use normalized area on $D_0$. The map which applies $F$ and returns
horizontally to $D_0$ preserves this probability. Indeed the pieces
on which we subtract a fixed integer have disjoint images covering
$D_0$, with Jacobian one. Write
\[
 a_n=\frac1{n|D_0|}\int_{D_0}\log\norm{\diff F^n}\,\dd A,\qquad
 a_\infty=\frac1{|D_0|}\int_{D_0}\chi_F^+\,\dd A .
\]
The derivative products are unchanged by the choice of representative.
The subadditive ergodic theorem gives $a_\infty=\inf_{n\ge1}a_n$
and almost everywhere convergence of the logarithmic growth.

Use a stationary marking by a unit vector. Thus with dates in $\Z$
we have an orbit $z_i$ of the true lift, $z_0\in D_0$, unit vectors
$e_i$ and heights $h_i$ with $h_0=0$ and
\begin{equation}\label{ann:marked}
 T_{ij}=\diff_{z_i}F^{j-i},\qquad
                   T_{ij}e_i=\ee^{h_j-h_i}e_j .
\end{equation}
Negative readings always use $G$. The first marginal is normalized
area. Translation of dates subtracts the new initial height and
translates the entire orbit horizontally by the same integer to put
its initial site back in $D_0$. Give the dates distinct additional
real marks for breaking ties in heights, also shifted. Such laws
exist. On the compact quotient take a weak limit of Cesàro averages
of the unit vector extension, starting with the required marginal.
The extension is invertible, so this gives the two-sided law. One can
adjoin independent continuous marks. We shall use estimates for
\emph{every} stationary marking and can always take the law on the
countable product of its coordinate spaces. Write $\nu$ for this law.

Use also a real level $s$ with Lebesgue measure, so that the measure
of marked paths with a level is
$\lambda=\nu\otimes\dd s$. On changing the initial date to $i$
subtract $h_i$ also from $s$. These changes preserve $\lambda$.
In particular, when we send a mass to a specified date in its
excursion we can sum separately over the displacement of the date.
The total mass is unchanged if the original date can be recovered.
With several possible original dates one counts their multiplicity.
All statements about levels ignore the null sets $s=h_i$.

A complete excursion is an interval $I=[l,r]$ of integer dates,
$r\ge l+2$, with
\[
           h_l,h_r<s,\qquad h_i>s\quad(l<i<r).
\]
Its ends are the two \emph{exterior} dates. Its depth at $i$ is
$h_i-s$. We root it at $l$, meaning that we count only $l=0$ in
$\lambda$. Put
\[
 \mathcal H(J)=\lambda\{(z,e,h,\ldots,s):\text{a complete excursion
 rooted at }0\text{ reaches depth at least }J\}.
\]
The total mass of rooted excursions is at most two since the
one-step height jumps are at most $\log4<2$.

\begin{lemma}\label{ann:finite}
For every stationary marking and $J\ge0$,
\[
       0\le a_n-a_\infty
         \le 2\mathcal H(J)+\frac{2J+\log(2+4n)}{n}.
\]
\end{lemma}

\begin{proof}
In oriented orthonormal frames starting with $e_i$ the one-step
matrices are triangular. Their off-diagonal entries are bounded by
four. Multiplication gives, for $b=\min_{i\le k\le j} h_k$,
\begin{equation}\label{ann:triangle}
 |h_j-h_i|\le\log\norm{T_{ij}}\le
 h_i+h_j-2b+\log(2+4|j-i|).
\end{equation}
For the upper bound a contribution from $k$ in the off-diagonal sum
is bounded by $4\exp(h_i+h_j-h_k-h_{k+1})$. The reversed estimate
uses the same formula with the two ends interchanged.

Put $s_n=h_n-\min_{0\le i\le n}h_i$,
$w_n=(\min_{1\le i\le n+1} h_i)^+$ and
$p_n=\min(w_n,(h_{n+1}-J)^+)$. Delete date zero and recenter.
The respective differences for $s_{n+1}$ and $(s_{n+1}-J)^+$
from the corresponding expressions on the shorter interval are
$w_n$ and $p_n$. Thus
\[
 \mathbb E s_n=\sum_{i<n}\mathbb E w_i,\qquad
 \mathbb E(s_n-J)^+=\sum_{i<n}\mathbb E p_i .
\]
Put $w_\infty=\lim w_i$. A level in $(w_\infty,p_i)$ is
crossed upwards from zero, survives to date $i+1$, reaches
depth $J$, and comes back. Thus
$\mathbb E(p_i-w_\infty)^+\le\mathcal H(J)$ and
$\mathbb E s_n\le J+n(\mathbb E w_\infty+\mathcal H(J))$.
On the other hand $h_n/n$ converges almost surely and in mean to
some $v$ by stationarity of the bounded increments. Then $s_n/n$
converges to $v^+$, so $\mathbb E w_\infty=\mathbb E v^+$.
By \eqref{ann:triangle}, $a_\infty\ge\mathbb E|v|$. Use the upper
bound there with $h_n-2\min h_i=2s_n-h_n$ and
$\mathbb E h_n=n\mathbb E v$.
\end{proof}

\begin{proposition}[Uniform tail]\label{ann:tail}
There is a countable $\mathcal X\subset(0,\infty)$ such that for
every sufficiently small $A>0$ outside $\mathcal X$, every
$0<\sigma<1/4$ and $C_*\ge1$, there exist $J>0$, $B_0\ge16$ and
$\eps>0$ such that $\mathcal H(J)<\sigma$ for all $B\ge B_0$, all
lifts in \eqref{ann:test}, their strip inverses, invariant sets as
above and all stationary markings. Here the first derivatives on
the respective strips are bounded by four and derivatives of orders
one through twelve by $C_*$. The exceptional set is independent of
these bounds and of the choice of marking.
\end{proposition}

\begin{proof}[Deduction of Proposition~\ref{ann:floor}]
The small-parameter standard map entropy theorem gives positive area
entropy on the unit torus for $S_A$ with $A>0$ sufficiently small.
Its kick in turns is $A/(2\pi)$. By the area entropy formula and
subadditivity, for some $H>0$ and all sufficiently large $n$,
\[
    \frac1n\int_{[0,1)^2}\log\norm{\diff S_A^n}\,\dd A>H .
\]
Fix $\sigma=\min(H/200,1/8)$ and use Proposition~\ref{ann:tail}
with $C_*=4$. Set $B=B_0$. Only now choose one $n$ large enough
for this last inequality and for the remainder in
Lemma~\ref{ann:finite} to be less than $2\sigma$. Decrease $\eps$
for the circles and for this one cell integral with $F$ in place
of $S_A$. This is legitimate even when $D$ varies. In a sequence
with error tending to zero, the finite orbits of the cell stay in
$\Sigma_{17/2}$, the sites and derivatives at each fixed date converge,
and $\log4$ dominates the normalized integrand. The cell is contained
in $D_0$ and the integrand is nonnegative on $D_0$. We conclude that
\[
         I_F(D_0)>H-4\sigma |D_0|\ge H-68\sigma>H/2 .
\]
Thus $c=H/2$ works.
\end{proof}

It remains to prove Proposition~\ref{ann:tail}. If it fails at
$A,\sigma,C_*$ there is a sequence with $B\to\infty$ and
$\eps\to0$ for which $\mathcal H(J)\ge\sigma$ eventually for every
fixed $J$. All subsequent selections are made from such a sequence.
We use the same letters for the maps, sets and laws at its successive
terms.

\subsection{Real disks at the dates of an excursion}\label{ann:disks}

Write $[i,j]_{\!*}$ for all dates between $i$ and $j$, in either
order. Put
\[
 M_{ij}=\max_{k\in[i,j]_{\!*}}\norm{T_{ik}},\quad
 \gamma=.09102,\qquad r_{ij}(H)=\ee^{-\gamma H}/M_{ij}.
\]
We say the segment passes the disk test at $H$ if, for each such $k$,
the actual reading $\Phi=F^{k-i}$ is $C^{12}$ at $z_i+u$ for
$\norm u\le r=r_{ij}(H)$, and
\begin{equation}\label{ann:disk}
             r^m\norm{\diff^m(\diff\Phi)(z_i+u)}
               \le\norm{\diff\Phi(z_i)},\qquad 1\le m\le11 .
\end{equation}

\begin{lemma}\label{ann:passing}
Given a positive loss, choose $C$ large enough and then $U$ large
enough, uniformly in the sequence. Outside this loss of rooted mass
the following tests pass.
\begin{enumerate}
\item At most $C(2+w)^{5/4}$ interior dates have depth at most $w$,
for every $w\ge0$. Each such date is within $C(2+w)^2$ of an end.
\item If $H\ge U$ and some date of the closed excursion has depth
at most $H$, one may start within $12H^{4/3}$ dates of that date,
read in either direction for at most $12H^{4/3}$ steps, and use
\eqref{ann:disk} whenever $M_{ij}\le\exp(.5005H)$.
\end{enumerate}
\end{lemma}

\begin{proof}
If an interior date of depth at most $w$ is at distance at least
$m$ from both ends, the $m$ strings of $m$ consecutive interior
dates containing it all have their minimum in $[s,s+w]$.
Recenter at their starting points. The level is now in an interval
of length $w$ determined by the string. The excursion containing
the string determines its original root. Even admitting both
excursions at an exterior date gives the bound $2w/m$ for this
failure. Sum with $m=32^k$, $w=16^k$ for $k$ above a fixed cutoff.
Interpolation between consecutive tests gives both assertions in
the first part.

We prove the second part in some detail. A large cancellation in a
long product makes it essential to have the norm of the
\emph{individual} prefix on the right of \eqref{ann:disk}. Let $f$
denote one of $F,G$, $x$ the initial point of a segment of length
$n$, and $A_i=\norm{\diff_x f^i}$. All its true sites are in $D$ and hence have a unit
margin for the derivative tests. We work in the plane with two
independent complex coordinates. Denote by $P_{x,i}$ the composition
of the Taylor polynomials of degree eleven of $f$ at
$x,fx,\ldots,f^{i-1}x$, in orbit order, starting with $P_{x,0}=\id$.
Let $W_{x,i}=\diff P_{x,i}$. At $x$ the positions and differentials of these polynomials
are exact. Call a bound at radius $r$ and factor $L$
the inequalities
\begin{equation}\label{ann:live}
  \norm{W_{x,i}(z)}\le L A_i\quad (i\le n,\ \norm{z-x}<r).
\end{equation}
Here and in this proof complex balls are for the maximum norm.

\paragraph{Change of center.}
Assume $L\ge1$, $A_i\le M$ and write $V=80LM$. The two smallness
requirements, with constants depending only on $C_*$, are
\begin{equation}\label{ann:budget}
 (n+1)Vr\ll1,\qquad
         L(n+1)^2 V^2(Vr)^{11}\ll1 .
\end{equation}
The symbol $\ll1$ in these two tests means below a sufficiently
small fixed constant. Under \eqref{ann:live} and
\eqref{ann:budget},
\begin{equation}\label{ann:center}
 \norm{W_{y,i}(z)-W_{x,i}(z)}\le A_i/4\quad
      (|y-x|<r/4,\ \norm{z-x}<r/2,\ i\le n).
\end{equation}
Indeed, at a fixed input $w$ the derivative with respect to the
center $u$ of the Taylor polynomial of $f$ is exactly
$\diff^{12}f(u)[\,\cdot\,,(w-u)^{11}]/11!$. All lower terms
cancel. Suppose first that along the segment of centers the
differentials of all polynomials through date $i$ are bounded by
$V$, and the last by $V_i$. On a common convex input ball containing
the centers, this bounds the modeled displacement from the true orbit
of each center by $Vd$, where $d$ bounds the distance from the
input to the moving center. The true prefix norms there are at
most $2V$. Each determinant differs from one at a single step by
$O(Vd)$, so each product has determinant of modulus at least $1/2$
if $d\le2r$. Its inverse has norm at most $4V$.
Pull each new center derivative back by the product up to that
date, sum, then push to date $i$. We obtain
\begin{equation}\label{ann:moving}
       \norm{\partial_y P_{y,i}(z)}
               \le C_0 V_i i V^2(Vd)^{11}.
\end{equation}
Here $C_0$ depends on $C_*$ alone. In particular no product of
successive condition numbers occurs.

To justify the assumed bounds, start at radius $r$ and decrease the
input radius by $r/(2n+2)$ at each step. At step $i$ the induction
bound $2LA_i$ for moving centers extends crudely to
$80LA_{i+1}$, since a single model differential costs at most ten
and $A_i\le4A_{i+1}$. The true centers stay within the required
unit margin by integrating the preceding true derivatives. Apply
\eqref{ann:moving} with $V_{i+1}=80LA_{i+1}$ and $d=2r$,
integrate over the change of center, and take one Cauchy derivative
on the decrease of radius. The cost relative to $A_{i+1}$ is at
most a fixed multiple of the second expression in
\eqref{ann:budget}. This proves \eqref{ann:center} by induction,
since the estimate restores the factor $2L$ at the new date.

The same argument recovers the highest real derivative. For a real
center $y$ in the open quarter ball and a small real $v$, use
\eqref{ann:moving} at $z=y+v$ with $d=|v|$. Keep $z$ fixed
and integrate as the center moves from $y$ to $y+v$.
The final polynomial is exact at this input. Hence
\[
 |f^i(y+v)-P_{y,i}(y+v)|
 \le C_1 L A_i\, i V^{13}|v|^{12}.
\]
Thus the real derivatives through order eleven agree and the error
at order twelve is bounded by the coefficient on the right times
a fixed polarization constant. By Cauchy on radius $r/4$ and
\eqref{ann:budget}, for $1\le j\le11$ we have
\[
              (r/4)^j\norm{\diff^{j+1} f^i(y)}
                           \le C_2 L A_i .
\]
Consequently a fixed further radius reduction by a factor
$C_3 L$ gives the real disk test. This also explains why degree
eleven suffices for the moving models.

\paragraph{Reduction of the factor.}
Suppose \eqref{ann:live} holds at all centers under consideration
in $0\le x_1<1,\ |x_2|<9$, with \eqref{ann:budget}. Fix an integer
$D'\ge1$ with $LM\,2^{-D'}\le1/200$, $0<q'\le1$, and put
$\delta=q'r$, $\rho=\delta/(64D')$. Except on a set of outer area
\begin{equation}\label{ann:fee}
            O\big((n+1)(D')^2 q'\big),
\end{equation}
we can replace $L$ by four on radius $\rho/2000$ for every prefix.

To prove this, first test a scalar entry of $W_{y,i}$ along one
real unit direction, with complex argument of modulus at most
$\rho$. Partition the real rectangle in rotated squares of side
$r/32$ and fix one tested center in each occupied square. If the
entry exceeds $6A_i(y)$ in modulus, use \eqref{ann:center} with
$y$ as initial center, moving to the fixed tested center in the square.
Thus the discrepancy at the test argument and at $y$ is at most
$A_i(y)/4$. In particular the fixed model on this line exceeds
three times the larger of one and the modulus of its value at $y$. Cut its series in the line coordinate,
about the middle of the cross section of the square, at degree
$D'$. The discarded part is less than $1/50$ by the choice of
$D'$ and the available radius. In the absence of a root within
$\delta$ of $y$ the polynomial can increase by a factor at most
$(1+\rho/\delta)^{D'}$, a contradiction. The identically zero
polynomial cannot give a failure. Thus the exceptional length on
each line is at most $2D'\delta$. Integration and summation cost
$O(D'q')$.

Use $4D'+1$ equally spaced directions. The homogeneous term of
degree $j\le D'$ on the real unit circle is a trigonometric
polynomial of degree at most $j$. Discrete Fourier inversion and
Cauchy on the tested disks bound its Fourier coefficients by
$6A_i(y)\rho^{-j}$. In complex coordinates each mode of this term
is a product of $j$ factors $z_1\pm\ii z_2$. On the reduced ball
the sum in degrees $1$ through $D'$ is thus at most
$6A_i(y)\sum_{j\ge1}(2j+1)10^{-3j}$. The remaining tail is
bounded by the original estimate. With the value at zero this gives
$2A_i(y)$ for each entry, hence $4A_i(y)$ in operator norm.
This proves \eqref{ann:fee}. One can use measurable envelopes of
the same outer area throughout. In particular no area estimate has
been conditioned on a bound for a prefix.

\paragraph{Choice of the scales.}
For $(k-1)^3\le H\le k^3$ put $n\le12k^4$. Bin the maximum
prefix norm between one and $\exp(.5005k^3)$ in powers of two,
with upper endpoint $M$. For each bin use
\[
 r_0=\ee^{-.09101 k^3}/M,\quad
 L=4\cdot40^{k^2},\quad D'=40k^4,\quad q'=k^{-60}.
\]
Starting with factor four, extend by $k^2$ steps by the crude
one-step estimate. This costs at most $L$. Restore factor four by
the preceding reduction, multiplying the radius by
$q'/(128000D')$. Repeat at most $12k^2$ times. At every stage
\eqref{ann:budget} holds for large $k$, since
\[
        11\cdot.09101>2\cdot.5005
\]
and the other logarithmic costs in that test are $O(k^2+\log k)$.
The total logarithmic radius loss is $O(k^2\log k)$. Thus even after
the fixed reduction to real disks we cover
$\ee^{-.09102H}/M_{ij}$ uniformly in the band.

For a fixed length the price in area is $O(k^{-43})$ by
\eqref{ann:fee}, the $O(k^3)$ bins and $O(k^2)$ reductions. To
transfer this to excursions, recenter at the true initial date of
the reading. A failure with some date of depth at most $H$ within
$12k^4$ of that start has new level in
$[-k^3-24k^4-2,24k^4+2]$, by the bound on jumps. Sum over the
offset to the date in the excursion and the length of the reading,
each with $O(k^4)$ choices, and both directions. The cost is
$O(k^{-31})$. Integer shifts of the input are harmless also for
the inverse, since the real disks carry every intermediate point
within $2\ee^{-\gamma H}$ of its center by \eqref{ann:disk}.
This proves the lemma on summing over large $k$.
\end{proof}

\subsection{One maximum or two}\label{ann:choice}

Here and below all decimals in the choice of exponents are exact.
Use
\begin{equation}\label{ann:constants}
 \begin{gathered}
 a=1.446,\qquad q=.6916,\qquad q_*=.69168,\qquad \alpha=1.382,\\
 \ell=.18218,\qquad g=.18196 .
 \end{gathered}
\end{equation}
The first three inequalities to keep in mind are
\[
    aq\ge1,\qquad q_*<.5005\alpha,\qquad
    g<\ell<1-q_*-\alpha\gamma .
\]
The last inequality allows the disk test to cover a displacement
of order $\exp(-(1-\ell)w)$ at depth $w$. We will also use
$10g<2<11g$.

On an excursion passing Lemma~\ref{ann:passing}, put
\[
 P_C(w)=2+12C(2+w)^2\sum_{m\ge0}(2+m)^2\ee^{-m}.
\]
For any subinterval with minimum height $v$, if $w\ge\max(0,v-s)$,
\begin{equation}\label{ann:weighted}
            \norm{T_{ij}}\le P_C(w)\exp(h_i+h_j-2v)
\end{equation}
for its two ends $i,j$. Indeed in the off-diagonal sum for
\eqref{ann:triangle}, group one of the two heights in each summand
by its integral excess $m$ above $v$. There are at most
$3C(2+w+m+1)^{5/4}$ choices, including exterior dates, and
$(2+w+m+1)^{5/4}\le(2+w)^2(2+m)^2$. We use the polynomial in the
\emph{minimum} depth even when the largest height on the subinterval
is uncontrolled.

Order dates by height, then by their additional marks, finally by
date. This order, called rank, is unchanged by recentering. Call the
date of largest rank in the interior the top. Starting at the top
and proceeding to either exterior, we allow a succession of blocks
from $i$ to $j$ satisfying
\begin{equation}\label{ann:fall}
 w=h_i-s\ge1,\quad
 h_j=\min_{k\in[i,j]_{\!*}}h_k\le h_i-1,\quad M_{ij}\le\ee^{q_* w},
\end{equation}
followed by a piece all of whose depths are bounded by a fixed $L$.
Call the excursion \emph{single at $L$} if both readings are possible.
This definition imposes no upper bound on the size of a drop.

For example, suppose in either reading from the top we have
\begin{equation}\label{ann:rebound}
 h_i-s\le(1+q)(h_j-s)+d
\end{equation}
at each interior date $i$, for every $j$ between the top and $i$.
Here $d\ge1$ is fixed. Take $W\ge4$ large enough that
$P_C(w)\exp(d+6)\le\exp(.00002w)$ for $w\ge W$. From depth $w\ge W$
read until the first drop of at least one. It is a drop of at most
three. Equation~\eqref{ann:weighted} gives the prefix bound
$P_C(w)\exp(qw+d+6)\le\exp(.69162w)$. Below $W$ the rest has depths
at most $L=(1+q)W+d$ by \eqref{ann:rebound}. Thus
\eqref{ann:rebound} on a passing excursion suffices for singleness.

Set
\[
                       t=2.002\cdot10^{-11}\sigma .
\]
There is a first alternative. For some fixed $L$, arbitrarily late
in our sequence there is mass greater than $t$ of single excursions
reaching arbitrarily large depth. We shall exclude this alternative
separately. Assume for now that for every fixed $L$ and sufficiently
large $J$ this mass at depth $J$ is eventually at most $t$.

\paragraph{Valleys.}
A date $z$ reaches a date $i$ if $z$ has least rank on the interval
between them. Suppose that there are smaller ranks on both sides
of $z$. Of the two dates of highest rank reached on the respective
sides, let $P$ have larger rank than $Q$, with $z$ included on each
side. If $h_Q>h_z$, call $z$ a valley, with major and minor maxima
$P,Q$, and rise $b_z=h_Q-h_z$. Put $b_z=0$ otherwise.

A minor maximum determines its valley. In fact, of two candidate
valleys the one with lower rank reaches the other via the minor
maximum and reaches its major maximum as well. On the same side of
the minor maximum the valley of lower rank must be the farther
one, since otherwise it would interrupt the other's reach. In both
orders the major maximum of the higher valley would be on the
minor side of the lower one, a contradiction. For
$h_z<s<h_Q-J$ the component above $s$ containing $Q$ is complete,
has top $Q$ and reaches depth $J$. The lower ranks give the two
finite bounds and all sites of this component on the side of $Q$
are reached by $z$. Recenter first at $Q$, then at the left
exterior. This proves
\begin{equation}\label{ann:rise}
      \int(b_0-J)^+\,\dd\nu\le\mathcal H(J),\qquad
      \int b_0\,\dd\nu\le2 .
\end{equation}
Write $W_R=\int_{\{b_0>R\}} b_0\,\dd\nu$. We can fix $d\ge1$ so
that for each $R\ge d$ there are arbitrarily late terms with
\begin{equation}\label{ann:gap}
                G(d,R):=W_d-W_R\le t .
\end{equation}
Indeed failure would give successively disjoint rise bands each
eventually costing more than $t$, contrary to \eqref{ann:rise}.

In a complete excursion count a valley $z$ at cutoff $d$ if it is
interior and
\[
                       b_z>d,\qquad h_z-s\le a b_z .
\]
We use the following three facts, valid also at cutoff $R$.
\begin{enumerate}
\item The least in rank among the counted valleys reaches all the
others. For if the minimum rank between it and another counted valley
were lower, the intervening minimum could reach the outward maximum
of each of them. Its rise would be at least the smaller of their
rises, its depth at most the smaller depth. It too would be counted.
\item If none are counted, \eqref{ann:rebound} holds from the top.
A violation would give, at the rank minimum between the top and $i$,
a valley of rise greater than $q$ times its depth plus $d$. Since
$aq\ge1$ this is impossible.
\item If exactly one, $z$, is counted, $P,Q$ are the highest ranks
of the two halves from $z$ to the respective exteriors. In fact a
higher competitor would be beyond a lower rank than $z$. The minimum
between the maximum on that side and the competitor would be another
counted valley. It follows that $P$ is the top. On each half
\eqref{ann:rebound} holds from its own maximum towards either end
of the half, by the same minimum argument. In this assertion one
may even take $1/a$ for $q$.
\end{enumerate}

Fix a large integer $j_0$ for the two exterior estimates below.
Choose $C\ge32^{j_0+1}$ and $U\ge1$ so the loss in
Lemma~\ref{ann:passing} is at most $t$, then $W,L$ as above, then
$J$ so the single mass above $J$ is eventually at most $t$.
Take $R$ arbitrarily large with
\[
 R\ge\max(10^5,200d,W/.76,2J/t),\qquad
 G(d,R)\le t,\qquad H:=\mathcal H(J)\ge\sigma ,
\]
using \eqref{ann:gap} for the last two conditions by going far enough
in the sequence. All further lower bounds on $R$ depending only on
the fixed constants can be imposed at this stage.

\paragraph{Accounting for multiplicity.}
Root now at a valley $0$ of rise $b=b_0>R$. Use the offset $x=-s$,
$0<x\le ab$. Partition these assignments as follows.
\begin{itemize}
\item $\mathcal A$ comprises assignments which are not least at
cutoff $R$, including those without a complete component.
\item $\mathcal L$ comprises least assignments with another valley
counted at $R$.
\item Of the remaining assignments, put in $\mathcal E$ those
which are sole even at $d$ and pass Lemma~\ref{ann:passing}, and
put the rest in $\mathcal F$.
\end{itemize}
Here passing always excludes a measurable envelope of the failure
set at the original exterior root. Other tests are countable tests
on the coordinates or integrations of such tests. We write
$|\cdot|$ for mass in $\lambda$, and for length after fixing a path.

Every excursion with a valley counted at cutoff $R$ reaches $J$.
It is counted once by its least assignment. Among excursions
reaching $J$, those without such a valley together with the ones
represented by $\mathcal F$ cost at most $(2+a)t$. Indeed one pays
at most $t$ for failure of the two passage tests, at most $t$ for
passing with no valley at $d$, by singleness, and at most $aG(d,R)$
for an intervening rise band. Also \eqref{ann:rise} gives
$W_R\le H+2J/R$. Hence
\begin{align}
 W_R&\le H+t,\qquad H\le aW_R+3.446t,\nonumber\\
 |\mathcal A|+|\mathcal F|
 &\le a W_R-H+3.446t\le .446W_R+5t .\label{ann:saturation}
\end{align}
In particular $W_R>.691 H$ and $t<3.5\cdot10^{-11}W_R$.

Let $\mathcal U$ denote the paths with positive $\mathcal E$ length,
and $\mathcal T$ the assignments having positive $\mathcal E$
length at strictly larger offsets on the same path. We have
\[
 |\mathcal L|\le|\mathcal A|,\qquad
 |\mathcal L\cap\mathcal U|\le|\mathcal A\setminus\mathcal T|.
\]
For the first inequality, move to another counted valley. For the
second consider a least valley $w$ and a companion $z$ at level
$s$. Since $w$ reaches $z$, any level at which $w$ is sole must be
strictly below $s$. Indeed at a higher level counting $w$, the
connection from $w$ to $z$ persists and $z$ is still counted.
If $z$ is sole at $s'<s$, the component has grown, so necessarily
$h_w-s'>ab_w$. Any level counting $w$ is then above $s'$. If $w$
were sole at such a level the connection would persist and $z$
would still be counted, again impossible. This proves the second
inequality and also shows that all $\mathcal L$ offsets precede the
$\mathcal E$ offsets on each path. We can therefore use the bound
\begin{align}
 \mathcal P={}&1.85|\mathcal A|+.006|\mathcal A\cap\mathcal T|
       +.864|\mathcal L|+.068|\mathcal L\cap\mathcal U|
       +1.85|\mathcal F| \nonumber\\
 \le{}& 2.782\big(.446W_R+5t\big). \label{ann:cost}
\end{align}
The small saving in the coefficient of $\mathcal L$ on empty
fibers will pay for retaining a prescribed range of offsets.

\subsection{Choosing the two levels}\label{ann:levels}

At $J'=P,Q$ choose among the signed coordinate vectors an axis
$a_{J'}$ for which $\delta_{J'}=[e_{J'},a_{J'}]\ge1/\sqrt2$.
Take the same choice at every offset. Write
\begin{equation}\label{ann:angle}
 W_{J'}=\ee^{-h_{J'}} T_{J'0}a_{J'}/\delta_{J'},\qquad
           \Delta=|[W_P,W_Q]| .
\end{equation}
Thus $[e_0,W_{J'}]=1$ and $W_P-W_Q$ is a multiple of $e_0$
of modulus $\Delta$. Small values of $\Delta$ will necessitate
a change of coordinates before reaching the valley.

\paragraph{The interval of offsets.}
Let $m=.0001$. A fiber with $|\mathcal E|<mb$ costs at least
$.864(a-m)b>1.247b$ in \eqref{ann:cost}. For the others take
the first $k\ge0$ for which $\mathcal E$ has positive length below
$(k+1)mb$, and put $p=kmb$, $c=(k+1)m$. Let $n$ be the largest
nonnegative integer with $|\mathcal E\cap(n,\infty)|\ge mb$.
Thus the part in $(n,n+1]$ has positive length, and $p\le n+1$.
Let $\theta$ be the first mesh point strictly above $a-n/b$.
Set
\begin{align}
 \zeta&=.82\theta+.0007,\qquad
 \xi=\min\left(\zeta,\ m\min\left(10^4,
       \left\lfloor\frac{(-\log\Delta)^+}{mb}\right\rfloor\right)\right),
                       \nonumber\\
 \eta&=\min(\zeta,\xi+m),\qquad \kappa=.327\xi,\nonumber\\
 v_-&=\max(.147+.93c,\ .014+.84c+1.016\xi),\qquad
 v_+=v_-+1.247-.932c-1.85\theta .\label{ann:cell}
\end{align}
For $\Delta=0$ take the angular bin index zero, since these fibers
will be removed. The three indices for $c,\theta$ and the angular
bin specify a cell.

Use a dyadic number $D'\le b<2D'$ and put
$\beta=\lfloor D'b\rfloor/D'$. The interval to sample is
\[
                  \mathcal B=[v_-\beta,v_+\beta]
\]
if $v_-<v_+$, empty otherwise. In a nonempty cell
\begin{equation}\label{ann:caps}
 \begin{gathered}
 \theta<.675,\qquad c<.989v_-,\qquad
 v_++\theta+.15\xi\le1.397,\qquad
 v_++1.822\theta-.657\xi\le1.443 .
 \end{gathered}
\end{equation}
Indeed $.932c+1.85\theta<1.247$ gives the first two inequalities.
Substitute each branch of the maximum and use
$0\le\xi\le .82\theta+.0007$ for the others.
As $b\ge10^5$ we have $\mathcal B\subset(cb,n)$ and
\begin{equation}\label{ann:draw}
 1.247b\le|\mathcal B|+.932p+1.85(ab-n)+2.782mb+1.247 .
\end{equation}
The latter follows by subtracting the two endpoints, allowing
one mesh in each of $c,\theta$ and using $0\le b-\beta\le1$.
It holds also when the interval is empty.

\paragraph{Protection beyond the two ends.}
From $\mathcal B\cap\mathcal E$ delete offsets $x$ with a valley
$w$ of lower rank than zero, major maximum $P$, $-h_w<n$,
$b_w>d$ and
\begin{equation}\label{ann:near}
  -b_w/q\le -x-h_w\le
      \max\big(b_w/.83,\ \min(R,b_w/.333)\big).
\end{equation}
For $b_w\le R$ recenter at $w$. We know $P$ there, hence also
the component containing $P$ and its unique counted valley at
cutoff $d$, which was our initial date. The length at $w$ is at
most $(1/q+1/.333)b_w$. This costs at most $4.65G(d,R)$ in mass.

For $b_w>R$ consider the intervals
\[
               [-h_w,-h_w+a b_w] .
\]
There are finitely many, since every such $w$ reaches $P$ and is
inside its complete excursion at any $\mathcal E$ offset
$y\in(n,n+1]$. At $y$ it cannot be counted, so each right end is
strictly below every such $y$. In the interior of one of the
intervals $w$ belongs to the component of $P$ and is counted if
this component is complete. Thus their union is disjoint from
$\mathcal E$ and is contained, modulo endpoints, in
\[
               Z=\mathcal A\cap\mathcal T\cap(0,n+1] .
\]
For \eqref{ann:near} it suffices to enlarge these intervals by
$.005$ times their lengths to the right and $.834$ times to the
left, since $a(1+.005)>1/q$ and $.834 a>1/.83$. On the left
only intervals starting beyond $p$ need be enlarged. For a finite
union, the extra length in a one-sided enlargement by a fixed
fraction is bounded by that fraction times the length of the
union, by merging overlapping intervals. Hence the further loss
is at most
\[
                    .005|Z|+.834|Z\cap(p,\infty)|.
\]

We explain the balance in \eqref{ann:draw}. Pay for the initial
part $(0,p)$ at rate $.932$, the final part $(n+1,ab]$ at rate
$1.85$, and the interval $\mathcal B$ at rate one. They are
disjoint. In the initial part there is zero $\mathcal E$ length,
in the final part less than $mb$. In the last two parts there is
no $\mathcal L$, since a positive length of $\mathcal E$ precedes
them. Thus the coefficient of $\mathcal L$ is at most $.932$
on $\mathcal U$. On $Z$ the direct payments together with both
enlargements cost at most $1.856$ per unit, using $.932+.005$
before $p$ and $1+.005+.834$ after it. The rest of $\mathcal A$
and all of $\mathcal F$ cost at most $1.85$ per unit. The discarded
$\mathcal E$ length in the last part and rounding of $n$ cost at
most $1.85(mb+1)$, and $1.247/D'$ suffices for the final error
in \eqref{ann:draw}. In all, the mass still present is at least
\begin{equation}\label{ann:retained}
        1.247W_R-\mathcal P-4.65G(d,R)-(.00092+3/R)W_R .
\end{equation}

\paragraph{The angular test.}
Discard a whole fiber in a nonempty cell if
$\Delta<\ee^{-\zeta b}$. We claim that all its $\mathcal E$ offsets
$y>n$ give single excursions at $L$. Their marked top is $P$.
Use \eqref{ann:fall} in the ordinary manner from $P$ on the side
away from the valley. On the side towards zero take successive
first drops until the first starting height $h_i$ at or below
\[
                         h_*=(.41\theta+.00045)b.
\]
Then $h_*-3\le h_i\le h_*$, the minimum since $P$, and $h_i>0$.
The starting depths so far are above $W$, since
$y\ge(a-\theta)b>.76b$. Cross in a single block to the first
date $j$ of lower rank than zero beyond $Q$. Its height belongs
to $[-2,0]$ and is minimal on this block. It is still inside the
excursion. From there use the ordinary construction by
\eqref{ann:rebound} from $Q$. The only issue is the crossing.

Take an early $\mathcal E$ offset $0<y_0<cb$. The crossing up to
but excluding $j$ consists of dates reached from zero. It lies
in the early component and has heights between zero and $b$.
Indeed on the side of $P$ use \eqref{ann:rebound} through $i$,
and on the side of $Q$ use maximality. Here the numerical
inequalities used, with $d\le b/200$, are
\[
 \begin{split}
 (1+q)h_*+qcb+d&\le b,\qquad qcb+d\le(1-\zeta)b,\\
 b-h_i&\le h_i+(1-\zeta)b,\qquad
 h_i+(1-\zeta)b+.0004b\le q_*(h_i+y).
 \end{split}
\]
They follow by using $.932c+1.85\theta<1.247$,
$h_*-3\le h_i\le h_*$ and $y\ge(a-\theta)b$.

Write $V_{J'}(k)=T_{0k}W_{J'}$. By
\eqref{ann:weighted} at the early offset,
$\norm{V_P(i)}\le 2P_C(4b)\ee^{-h_i}$. For a date $k$ before
$j$ on the side of $J'$, let $v$ be the minimum on the segment
from $J'$ to $k$. We have $0\le v\le b$ and
$h_k-2v\le qy_0+d$ by \eqref{ann:rebound}. Thus
$\norm{V_{J'}(k)}\le2P_C(4b)\exp((1-\zeta)b)$. Replacing $Q$ by
$P$ on the minor side costs at most
$\Delta\ee^{h_k}\le\exp((1-\zeta)b)$. In the determinant-one
frame $(\ee^{h_i}e_i,V_P(i))$ this gives
\[
 \norm{T_{ik}}\le\ee^{h_k}\norm{V_P(i)}+\ee^{h_i}\norm{V_P(k)}
 \le(4P_C(4b)+1)\exp\big(h_i+(1-\zeta)b\big).
\]
The last step costs at most four. The polynomial factor including
this four is absorbed in $\exp(.0004b)$ for large $R$.
This proves \eqref{ann:fall} for the crossing, and proves the claim.

The length beyond $n$ in $\mathcal E$ was at least $mb$, the
whole assigned length at most $ab$. Hence deletion of these fibers
costs at most $18000t$ by the single alternative bound and
recentering at $P$. On all remaining fibers we have
\begin{equation}\label{ann:opening}
         \Delta\ge\ee^{-\eta b},\qquad
         \xi>0\ \Longrightarrow\ \Delta\le\ee^{-\xi b}
                                  \le\ee^{-2\kappa\beta}.
\end{equation}

\paragraph{Outward records.}
For a remaining offset $x$ start at either exterior of its component
and go outwards. Index dates on this ray by $i=0,1,\ldots$,
write $h(i)$ for their heights and put
\[
        A_i=-x-h(i),\qquad B_i=\max_{0\le j\le i} A_j,\qquad
        R_x=n-x .
\]
Stop at the first $A_i\ge R_x$, which exists by the later component
at any $\mathcal E$ offset $y\in(n,n+1]$. Up to the stop we have
\begin{align}
 B_i-A_i&\le\min\big(.83 B_i,(R_x-B_i)/a\big)+d+4,\label{ann:record}\\
 B_i-A_i&\le .333 B_i+d\quad
           \text{before the stop if }4B_i\le R .\nonumber
\end{align}
For the second term in the minimum use \eqref{ann:rebound} at
$y$ with $1/a$ in place of $q$, through the date giving the
record. For the first term, suppose the rebound exceeds $.83 B_i+d$
before the stop. Take the rank minimum $w$ between $P$ and
the current date.
It has $h_w=-x-B_i$, rank below zero and $-h_w<n$. It reaches
$P$, the top in the larger component, and the current date on
the opposite side, giving $P$ as major maximum and contradicting
\eqref{ann:near}. Indeed all dates reached from $w$ stay in the
larger component. The same argument with $.333$ works for the
indicated smaller records. At the stop the jump is at most two,
which accounts for the endpoint allowance.

In particular $-A_i\le d$ before the stop. Discard offsets where,
on either side, all depths for the first $32^k$ steps from the
exterior belong to $[-16^k,d]$, for some $k\ge j_0$. For one side
the cost at $k$ is at most $(16^k+d)/32^k$. Recenter at each
of these dates. The new level is in $[-d,16^k]$, and looking
back to the nearest component with a depth greater than $d$
recovers the exterior and the unique counted valley. Sum over
both sides, choosing $j_0$ to make the total less than $t$.
By interpolation between successive scales the remaining offsets
satisfy
\begin{equation}\label{ann:delay}
                        i\le C(2+B_i)^{5/4}
\end{equation}
up to the stop, since $32=16^{5/4}$. We call them successful.
By \eqref{ann:cost} and \eqref{ann:retained} they have total
mass greater than $.0025 W_R$. Indeed
$1.247-2.782\cdot .446-.00092>.0025$ and the remaining costs
are absorbed for large $R$ by $t<3.5\cdot10^{-11}W_R$.

\paragraph{Two simultaneous offsets.}
There exists $\rho\in[.99,.999998]$ for which simultaneous success
at $x$ and $X=\rho x$ has mass greater than $10^{-6} W_R$.
Take the inverse images under the scalings
$x\mapsto(1-.000002 i)x$, $0\le i<1000$. Their masses sum to
more than $2.5W_R$, their union has mass at most $1.6W_R$.
The sum of the pair intersections is at least the difference.
Rescale a pair of large intersection by the larger multiplier.

For a fixed cell retain the fibers passing the angular test and
having the prescribed indices and take the \emph{whole} interval
$\mathcal B$ on each of them. These sets are disjoint and of total
mass at most $1.446W_R$. There are at most $14461^2\cdot10001$.
Since $W_R>.691\sigma$, some cell gives mass
greater than $3\cdot10^{-20}\sigma$ of simultaneous success
and probability greater than $5\cdot10^{-8}$ of this event
on normalizing the whole set of mass $\mu_0$. Indeed the cells
with smaller success mass or smaller proportions together
cannot account for $10^{-6}W_R$. Keep the probability on this
whole set. Conditional on the path, $x$ is uniform on
$[v_-\beta,v_+\beta]$. This uniformity before imposing success will
be essential.

The same cell can be kept along a subsequence with $R\to\infty$.
On simultaneous success we have \eqref{ann:opening}, both passing
components at $x,X$, and \eqref{ann:rebound} in each half from
its own maximum at both offsets. The latter estimate holds also
with offset $cb$ on the readings from either maximum to zero, and
from $Q$ as long as all heights from $Q$ to the date in question
are positive on its side. Indeed these pieces are already in
the early component and increasing the offset preserves the
estimate. The exterior bounds \eqref{ann:record}--\eqref{ann:delay}
will be used at $x$ only. The sharper bound holds eventually on
every fixed bounded range of records.

\subsection{The two signed readings of the sine map}\label{ann:rigidity}

We recall the crossing and profile theorems for the standard map in
the form that we use. Only the constant sine coefficient is needed.
From the left exterior read in increasing time, and from the right
in decreasing time. At the limit the two physical readings are
$S_A$ and $S_A^{-1}$. With the linear substitutions
\[
 \begin{split}
 B_l^{-1}(x,y)&=2\pi(x,x-y),\\
 B_r^{-1}(x,y)&=2\pi(y-x,-x)
 \end{split}
 \qquad
             f_A(q,p)=(2q+A\sin q-p,q),
\]
both become $f_A$. The base points in these coordinates are taken
modulo $2\pi$ in both variables. The multipliers
\begin{equation}\label{ann:signs}
              a_l=\det B_l=-(2\pi)^{-2},\qquad
              a_r=\det B_r=(2\pi)^{-2}
\end{equation}
are opposite. Write $[u,v]_a=a[u,v]$ in these coordinates.

A regular crossing consists of a point $z$ and vectors $E,Y$ with
$[E,Y]_a=1$, on the expanding and contracting lines, of exponents
$\chi,-\chi$ with $\chi>0$ in positive time and $-\chi,\chi$
in negative time. We identify readings up to integer date change,
transporting both vectors by the derivative. A height change $r$
takes $(E,Y)$ to $(\ee^{-r}E,\ee^r Y)$. The crossing volume in a
fixed label $(A,a)$ is normalized torus area times counting of the
orientation of $Y$ times $\dd\log\norm Y$. We can make all choices
measurably by using the last date with $\norm E<1$ as a section.
The reference measure on this section is finite. Indeed
$\norm E$ then lies between a fixed positive constant and one, and
at fixed point and orientation, $\log\norm E+\log\norm Y$ is
fixed. Both integer date changes and height changes preserve the
volume before taking the section, hence the induced height changes
preserve its finite reference measure, by partition into date shifts.

Choose a lift of $z$ and write $z_i=f_A^i z$, $E_i=\diff_z f_A^i E$,
and similarly for $Y_i$. The regular profile theorem gives the
unique real analytic stable parametrization
\[
 \Gamma_{i+1}=f_A\circ\Gamma_i,\quad
 \Gamma_0(0)=z,\quad\Gamma_0'(0)=Y,\quad
 [E_i,\Gamma_i(u)-z_i]_a\longrightarrow u\quad(i\to+\infty),
\]
with $\Gamma_i(u)-z_i$ exponentially small for each fixed $u$.
The velocity is nonzero. Below we check how to recognize an orbit
of this curve from its asymptotic behavior. We also use the
corresponding estimates on the first two derivatives, in particular
the limiting brackets one and zero and exponential decay of those
derivatives in forward time. At area almost every regular base
point, almost every $u$ gives a regular crossing with contracting
vector $\Gamma'_0(u)$ and uniquely normalized expanding vector
$E(u)$. Denote this recentering by $\mathcal S_u$. For each set
of torus area zero and almost every base point, almost every
$u$ avoids this set under recentering, simultaneously for all
regular frames at the base point. The parametrization at a regular recentering is translated
by $u$. Height changes dilate its argument by $\ee^r$.

Put $D(v)=(v_2,-v_1)/\norm v^2$ and
$D_i=B^{-1}D(B\Gamma'_i)$, where $B=B_l$ or $B_r$. In particular
$[D_i,\Gamma'_i]_a=1$. For this crossing the canonical profile is
\begin{align}
 U_i(u)&=[D_{i+1}(u),\diff f_A(\Gamma_i(u))D_i(u)]_a,\nonumber\\
 {\cal G}(u)&=\sum_{i\ge0}(U_i(u)-T_4 U_i(u)),\qquad
 {\cal V}(u)=[D_0(u),E(u)]_a+{\cal G}(u),\label{ann:profile}
\end{align}
where $T_j$ denotes Taylor expansion at zero through degree $j$.
The series is analytic and the profile has an approximate derivative
$\mathcal V^\dagger$ at almost every parameter of the regular
readings above. These functions have jointly Borel versions. The
approximate derivative means the first order expansion in Lebesgue
density. Recenter at $u$, change height by $\log\delta$ and choose
the representative on the section. The new profile at $w$ equals
\begin{equation}\label{ann:scale}
                  \delta^{-2}{\cal V}(u+\delta w)+p(w),
                      \qquad \deg p\le4 .
\end{equation}
This identity holds at regular arguments, including zero for
regular recenterings. Indeed the new velocity has factor
$\delta$, so the complement and the expanding vector both have
factor $\delta^{-1}$. At each finite truncation of the series
the two choices of Taylor subtraction differ by a polynomial
of degree at most four. The limits preserve this degree bound
by interpolation at five arguments. For a forward date change
of one, the new bracket $[D_1,E_1]_a$ is $[D_0,E_0]_a+U_0$,
which cancels the removed shear up to its Taylor polynomial.
Iteration in either direction proves the claim for any
representative. At points of approximate differentiability
the derivative transforms by
$\delta^{-1}$ and the addition of $p'$.

Here are the two consequences of standard map rigidity that we use.
There is one countable exceptional set of positive $A$ outside which
each of the following laws forces the two multipliers to be equal.
\begin{enumerate}
\item A probability of pairs of regular crossings with absolutely
continuous crossing marginals, invariant modulo the two independent
date changes under simultaneous rational height changes and
simultaneous stable recentering for almost every real argument.
One assumes that almost surely an analytic matrix germ $L(u)$
with $a_2\det L(u)=a_1$ takes the first pair of vectors to the
second at zero and takes the regular pairs at parameter $u$ to
each other for almost every nearby $u$.
\item A separately exchangeable pair of marked sequences
$(s_i,P_i)$, $(t_j,Q_j)$, $i,j\ge0$, with the positions two
independent lists of independent uniforms on $(0,1)$, and the
marks regular crossings with absolutely continuous marginals.
Each list has its own fixed frame and label. The two crossings
$\mathcal S_{t_0}P_0,\mathcal S_{s_0}Q_0$ also have absolutely continuous marginals
and their joint law is invariant modulo dates under all common
height changes. For a fixed integer $m_0\ge4$ one assumes that
almost surely, for $0\le i,j\le m_0+1$, one has
\begin{align}
 {\cal V}_{P_i}(t_j)+p_i(t_j)
    &= {\cal V}_{Q_j}(s_i)+q_j(s_i),\label{ann:grid}\\
 {\cal V}_{P_i}^\dagger(t_j)+p_i'(t_j)
    &= {\cal V}_{Q_j}^\dagger(s_i)+r_j(s_i) \nonumber
\end{align}
with real polynomials of degrees at most $m_0$. In the second
line $r_j$ includes $q'_j$ and an arbitrary polynomial of degree
at most $m_0$.
\end{enumerate}
The first assertion is variable-label matching rigidity, the
second follows by the marked profile grid matching theorem and
the first. We take the union of the two exceptional sets, using
the constant schedule in the theorems which allow both
the constant and the alternating schedules with ratio two. The two constant frame
families here are analytic for all positive scales. This fixes the
set $\mathcal X$ in Proposition~\ref{ann:tail}. We will use these
results with the two labels in \eqref{ann:signs}.

\paragraph{Recognizing a crossing.}
We record two details about passing from finite orbits to the
regular data. First, at almost every point for area, a nonzero
column summable in negative time lies on the expanding line and
has positive exponent. To see why zero exponent is excluded, let
$C_N$ consist of points admitting a unit vector with the sum of
backward lengths at most $N$. This is closed by projection from
the unit circle, using partial sums. A summable line is unique
by preservation of determinant. Whenever the backward orbit visits
$C_N$, the tail of the sum starting there is at most $N$ times
its first term. Thus the remaining tail decreases by a factor at
most $1-1/N$ at each visit. For almost every point of $C_N$ these
visits have positive frequency. Now use the two-sided multiplicative
ergodic theorem. The same conclusion is immediate if the column is
exponentially small on an unbounded sequence of backward dates.

Second, let $Z_i$ be a lifted orbit and $u_i=\norm{Z_i-z_i}$.
With $w_i(r)=\exp(r\chi i/50)$, suppose that along a sequence
$i\to\infty$,
\begin{equation}\label{ann:close-dates}
             u_i\le w_i(-32),\qquad
             [E_i,Z_i-z_i]_a\to t .
\end{equation}
Then $Z_i=\Gamma_i(t)$. Indeed, put
$b_i=[E_i,Z_i-z_i]_a$, $c_i=[Y_i,Z_i-z_i]_a$. At large dates
\begin{align*}
 u_i&\le |b_i|w_i(-49)+|c_i|w_i(51),\\
 |b_i-b_{i+1}|&\le|a A|w_i(51)u_{i+1}^2,\qquad
 |c_i-c_{i+1}|\le|a A|w_i(-49)u_{i+1}^2 .
\end{align*}
Use the quadratic remainder in the sine and the fact that the
first coordinate becomes the next second coordinate.
For $0<\delta\le1$ the bounds
$|b_i-t|\le\delta+w_i(-1)$, $|c_i|\le w_i(-80)$ imply
$u_i\le w_i(-28)$. They propagate one step backwards, uniformly
for large dates, because $51-56<-1$ and $-49-56<-80$.
They hold arbitrarily late by \eqref{ann:close-dates}. Descend
then let $\delta\to0$. This gives $u_i\le w_i(-28)$ eventually
and $b_i\to t$.

If instead $u_i\le w_i(-r)$ eventually for some small $r>0$, we
can first improve to $r=32$. For $0<r<32$ use bounds $w_i(50+r/10)$
and $w_i(-50+r/10)$ for the two columns. Sum the estimate for $b_i$
forward and that for $c_i$ backward from its zero limit. Allowing
a strict margin gives
\[
 |b_i|\le w_i(50-1.5r),\qquad |c_i|\le w_i(-50-1.5r)
\]
eventually. The split of $u_i$ now improves the exponent to
$4r/3$.

To prove uniqueness compare $Z_i$ with $\Gamma_i(t)$. Both
satisfy the bound $w_i(-28)$ eventually and both $b_i$ tend
to $t$. Use $\Delta$ for the difference between their data
and put $D_n=\sup_{i\ge n}w_i(28)\norm{\Delta Z_i}$. The
difference of the two sine remainders is at most a constant
times $w_{i+1}(-28)\norm{\Delta Z_{i+1}}$. Thus the increments
of $\Delta b_i,\Delta c_i$ are bounded by constant multiples
of $D_n w_i(-5),D_n w_i(-105)$ for $i\ge n$. Both differences
have limit zero. Sum from infinity and use the splitting
inequality to get $\norm{\Delta Z_i}\le C D_n w_i(-54)$.
Hence $D_n\le C w_n(-26)D_n$ and $D_n=0$ for large $n$.
The orbits agree at all dates by invertibility.

Finally a column along $Z_i$ tending to zero at the test
dates and pairing with $E_i$ to a limit of one is $\Gamma_i'(t)$.
Indeed its determinant with this velocity is constant and tends
to zero, and the bracket fixes the multiple. The same argument
identifies a second derivative by subtraction of the two
inhomogeneous equations, with limiting bracket zero.

\subsection{Control along a descending chain}\label{ann:chain}

We first give a real estimate common to both alternatives. Use the
norm
\[
 \norm f_{r,T}=\max_{0\le k\le r}\sup_{|t|\le T}
                    T^k\norm{f^{(k)}(t)}.
\]
The same convention applies on balls. In estimates at order $r$
all derivatives are ordinary derivatives, with smoothness on a
neighborhood. A product costs at most $2^r$ times the two norms.
If $\norm u_{r,T}\le\delta R$ with $\delta\le1$ and a function
$H$ on the ball of radius $R$ satisfies
$R^j\norm{\diff^j H}\le L$ for $1\le j\le r$, then
\begin{equation}\label{ann:composition}
        \norm{H(u)-H(0)}_{r,T}\le C_r\delta L .
\end{equation}
Use the mean value theorem and the chain rule, with one factor
$\delta$ for each derivative of $u$. If
$\norm u_{r,T}\le V$ and $\norm{u(t)}\ge1/M$ throughout,
then
\[
          \norm{D(u)}_{r,T}\le M(2^r MV)^r .
\]
Indeed in the complex representation of the plane $D(u)$ is
$-\ii/\bar u$. Differentiate the product with $\bar u$ successively.
We allow fixed factors depending only on the order in these rules.

Suppose we start at a peak $p$ on the level $s$, and write
$d_i=h_i-s$ and $E_i=\ee^{d_i}e_i$. At $p$ vary the initial point
by
\begin{equation}\label{ann:arc}
       z_p+t u,\qquad u=\ee^{-d_p}a_p/[e_p,a_p].
\end{equation}
Here the chosen axis has determinant at least $1/\sqrt2$ with
$e_p$. On either side of $p$ denote the true orbit by $Z_i(t)$,
its velocity by $V_i(t)$, the displacement by $U_i(t)=Z_i(t)-z_i$,
and the differential from date $i$ to date $j$ on this orbit by
$M_{ij}(t)$. The argument in parentheses distinguishes the
differential from the maximum of prefix norms. Then
$[E_i,V_i(0)]=1$. A record means a date of minimum height since
$p$ in the direction of the reading.

Consider a descending chain of blocks \eqref{ann:fall} on a passing
component. Set
\[
          \varepsilon_0=10^{-6},\qquad T_w=\exp(gw).
\]
All estimates below hold for block starts of depth $w$ above
a sufficiently large fixed $W_0$. We increase $W_0$ so that
all fixed constants in any one chain or product rule used below
and $P_C(w)$ are each at most $\exp(\varepsilon_0w)$.
The stronger property propagated at a start $i$ is that for
\emph{every later record} $k$, including $i$,
\begin{equation}\label{ann:guard}
 \norm{T_{ik}(V_i-V_i(0))}_{11,T_w}
               \le\exp(-d_k-5\varepsilon_0 w).
\end{equation}
This starts with zero. Since $i$ is a record,
$\norm{V_i(0)}\le 2P_C(w)\exp(-w)$ by \eqref{ann:weighted}.
Taking $k=i$ and integrating gives
\[
 \norm{V_i}_{11,T_w}\le\ee^{-w+3\varepsilon_0 w},\qquad
 \norm{U_i}_{12,T_w}\le T_w\ee^{-w+3\varepsilon_0 w}.
\]

Let the block end at $j$, $v=d_j\le w-1$. By
\eqref{ann:triangle} all depths on it are between $.2002w$
and $1.7998w$. Thus the count test bounds the length by
$3C(2+3w)^{5/4}<12w^{4/3}$ at large $w$. Apply the disk test at
$H=\alpha w$, using $q_*<.5005\alpha$. The displacement norm just
obtained is at most $\exp(-50\varepsilon_0w)$ times its radius,
since
\[
           g+3\varepsilon_0+q_*+\gamma\alpha<1-50\varepsilon_0 .
\]
All readings in the block therefore exist on the real parameter
interval. For each prefix, \eqref{ann:composition} bounds the
variation of its differential relatively to its own central norm.
At $j$ this norm is at most $P_C(w)\ee^{w-v}$. Hence
\begin{align}
 \norm{M_{ij}(\cdot)-T_{ij}}_{11,T_w}
       &\le\ee^{w-v-48\varepsilon_0 w},\nonumber\\
 \norm{V_j-T_{ij}V_i}_{11,T_w}
       &\le\ee^{-v-44\varepsilon_0w}. \label{ann:landing}
\end{align}
For each subsequent record $k$, multiplication of the last error
by $T_{jk}$ costs at most $P_C(w)\ee^{v-d_k}$. Adding it to
\eqref{ann:guard} proves \eqref{ann:guard} at $j$, still on $T_w$,
since
$\ee^{-5\varepsilon_0 w}+\ee^{-43\varepsilon_0w}
\le\ee^{-5\varepsilon_0 v}$ for large $w$. Only then restrict
to $T_v$. At intermediate dates the prefix bound $\ee^{q_*w}$
gives $\norm{V_k}_{11,T_w}\le\exp(-.2w)$.

Write $D_i(t)=D(V_i(t))$ in the physical plane. At either end
$i'$ of this block the bracket with $E_{i'}$ differs from one by
at most $\exp(-5\varepsilon_0 d_{i'})$. In particular
$\norm{V_{i'}(t)}\ge \ee^{-d_{i'}}/2$ and
\begin{equation}\label{ann:frames}
 \norm{V_{i'}}_{11,T_w}\le\ee^{-d_{i'}+3\varepsilon_0 w},\qquad
 \norm{D_{i'}}_{11,T_w}\le\ee^{d_{i'}+56\varepsilon_0w}.
\end{equation}
Introduce the transverse vector and its shear
\[
      N_i=M_{pi}(\cdot)E_p,\qquad
      A_i=[D_i,N_i],\qquad N_i=D_i+A_iV_i.
\]
The orbit stays within the strips of area preservation, by
\eqref{ann:disk}. Thus
\begin{equation}\label{ann:telescope}
       A_j-A_i=[D_j,M_{ij}(\cdot)D_i].
\end{equation}
The norm through order eleven at $T_w$ is at most
$\exp(2w+117\varepsilon_0w)$, using
$\norm{M_{ij}(\cdot)}_{11,T_w}\le\exp(w-v+3\varepsilon_0w)$.
In particular
\begin{equation}\label{ann:shear}
       |(A_j-A_i)^{(11)}|\le\exp(-.0001w),
                   \qquad |t|\le T_w .
\end{equation}
This follows from $11g=2.00156$. We have gained summability over
the starts even when a block ends far below its start.

For the single alternative take $W_0\ge L$. Once a start falls
below $W_0$, the remaining reading has depths at most $2W_0$,
by \eqref{ann:fall} and the definition of the final piece.
It has bounded length by the count test. Therefore on a common
interval $|t|\le r_0\le1$ the last piece has uniformly bounded
differentials through the required orders, and endpoint velocities
bounded away from zero. For instance use the disk test at a fixed
$H$ so large that it dominates $2W_0,U$, the length and the
maximum prefix norm $P_C(0)\exp(4W_0+4)$, using also the
exterior bound $d_i\ge-2$. For a prefix one can use
$P_C(2W_0)$ in place of $P_C(0)$, increasing $H$ if needed.
Take $r_0$ small enough to enter this disk and to preserve half the
central lower bound on endpoint velocity. This proves the following
three conclusions, with uniform constants $C_0$ and $r_0$.
\begin{enumerate}
\item Along both arms
$\max(\norm{U_i(t)},\norm{V_i(t)})\le C_0\exp(-.1d_i)$.
At either exterior $\norm{V_i}_{11,r_0}$ and $\norm{D_i}_{11,r_0}$
are at most $C_0$.
\item At each exterior $o$, $| (A_o-A_p)^{(11)}|\le C_0$.
Indeed sum \eqref{ann:shear} and use \eqref{ann:telescope} once
on the remaining piece. The lower derivatives of the accumulated
shear have no such bound.
\item For each $k\ge1$ and sufficiently high initial peak, on
each arm there is a date $i$ at distance between $k$ and a fixed
$P(k)$ from its exterior with
\begin{equation}\label{ann:pair-test}
       |[E_i,U_i(t)]-t|,\quad |[E_i,V_i(t)]-1|\le1/k .
\end{equation}
Indeed follow the starts down to the last one at or above
$W_0+10^6k$ and use its next record. Its depth lies between
$.2002(W_0+10^6 k)$ and $W_0+10^6 k$. Apply \eqref{ann:guard}
and integrate. The lower distance bound follows from the jumps.
One may take $P(k)=\lceil C(2+W_0+10^6 k)^2\rceil$ by
Lemma~\ref{ann:passing}, since the opposite exterior is farther
away once the top has depth greater than $2P(k)+2$.
\end{enumerate}

\subsection{Exclusion of the single alternative}\label{ann:single}

Suppose the first alternative of \S\ref{ann:choice} holds. Choose
$\tau>0$ so small that, after imposing Lemma~\ref{ann:passing}
with loss less than $t/2$, the single excursions above arbitrarily
high cutoffs still give mass greater than $32\tau$. Recenter at
the top, keep one choice $a_p$ of axis giving mass at least
$8\tau$ and write $s=-d_p$. In the rest of this argument dates
are counted from the top.

\paragraph{Two readings with a common label.}
Fix a sufficiently large integer $M$, independent of the peak
heights. We require $M\tau\ge1$, $2/M\le r_0$, and allow $M$ to
dominate the fixed bounds from \S\ref{ann:chain} and the bounded
lag below. At accuracy $1/n$ take $m'=n+1$, adjoin a uniform
$i\in\{0,\ldots,m'-1\}$ and independently a uniform $v$ in
$[0,1)$. Put
\[
       u=(i+v)/m',\qquad
       \text{label}=\big(s,z_0-\ee^s u a_p/(4M)\big).
\]
We can restrict to mass at least $4\tau$ so that conditionally
on the label each $i$ has probability at most $4/(m'\tau)$.

Here is the proof of this assertion, needed because the peak set
itself depends on the derivatives. Start with the whole law rooted
at the top of a complete excursion, using the same fixed axis
for the label even outside our selected set. Its mass is at most
two, and the densities $f_i$ of the label for fixed $i$ are bounded by one,
by the initial area marginal. Let $f$ be their mean. Use slabs
$-(k+1)\log m'\le s<-k\log m'$ and balls of radius
$12+2(m')^{-k}$ in the space variable. They have volumes at most
$W'=|B_{\R^2}(0,14)|\log m'$ and cover the relevant labels.
Denote the integral of $\sqrt f$ over slab $k$ by $c_k$.
The map
\[
 (s,z)\longmapsto
       \left(s+\log m',z-\frac{\ee^{s+\log m'}}{4M}
                                        \frac{i}{m'}a_p\right)
\]
preserves volume and sends the next slab into the current slab.
There the transported density of $f$ is at most $f_i$.
In fact raising the level without crossing height zero keeps the
top and shrinks its complete component, and the displayed map
converts the uniform displacement at the lower level to digit $i$
at the higher level. Thus $c_{k+1}\le\int_k\sqrt{f_i}$ for each
$i$, and $c_{k+1}\le c_k$. Also
$\sum c_k^2\le2W'$ by Cauchy's inequality.
On discarding samples with $f_i>4f$ in slab $k$ the cost is at most
\[
 \frac4{m'}\sum_i\int_k(\sqrt{f_i}-\sqrt f)^2
                   \le 8(c_k-c_{k+1}).
\]
Choose the height cutoff so large that the sum of these costs
above it is at most $\tau$. Intersect the $8\tau$ set with the
remaining samples and discard labels on which the retained
density is less than $\tau f$. This loses at most $2\tau$ more,
and proves the assertion.

Normalize the retained law and draw a second sample independently
conditional on the label. Denote its data by primes. Its top is
the point of the first arc at parameter $t/M$, where
\[
            t=[e_0,a_p](u'-u)/4\in[-1/4,1/4].
\]
Replacing the fractional part $v'$ in $u'$ by a fresh uniform
changes $t$ by at most $1/n$. The resulting variable $t'$ has
conditional density at most $32/\tau$ given the entire first
sample, by the bound on the digit. In particular in any weak
limit the argument has a density bounded by $32/\tau$ conditional
on any limiting data retained from the first sample. This follows
by testing domination of the joint laws by the first marginal
times length against nonnegative continuous functions.

At every date the actual position of the partner is $Z_i(t/M)$.
Its marked vector, after multiplication by
$\lambda_0=[e_0,a_p]/[e'_0,a_p]$, gives
$\widetilde E_i=\lambda_0 E'_i$, paired to one with $V_i(t/M)$.
In fact the latter is $\lambda_0^{-1}$ times the partner's central
velocity. These velocities are comparable, with factor at most two.
The exterior dates of corresponding arms differ by a bounded
integer. Indeed at the nearer exterior the lower bound on the
velocity there forces the depth of the other sample to be bounded
by the first conclusion of \S\ref{ann:chain}. The distance test
in Lemma~\ref{ann:passing} then bounds the lag, since the other
end is separated by the high top. Call the bound $L_0$.
Consequently at each original exterior
$\norm{\widetilde E_i}\le2\ee^{2L_0}$. This argument is independent
of $M$ once $2/M\le r_0$.

\paragraph{A scalar of bounded third derivative.}
For physical vectors $v,w$, let
\[
             R_b(v,w)=[D(B_b^{-1}v),B_b^{-1}w],
                       \qquad b=l,r .
\]
Adding $\lambda v$ to $w$ adds $\lambda$ to $R_b$. With
$o_b$ the corresponding exterior put
\[
  H(t)=R_r(V_{o_r}(t/M),N_{o_r}(t/M))
              -R_l(V_{o_l}(t/M),N_{o_l}(t/M)).
\]
The expansion $N=D+A V$ and the second conclusion in
\S\ref{ann:chain} bound $H^{(11)}$ uniformly. At a sampled argument
we can replace both $N_{o_b}(t/M)$ by $\widetilde E_{o_b}$.
Indeed the difference at the top is a common multiple of $u$
in \eqref{ann:arc}, and propagation adds the same multiple of
the respective velocities. The scalar is therefore bounded at every
sampled argument by the bounds for the endpoint frames and the lag.

For almost every first sample we can take eleven such arguments
a fixed distance apart. Choose $\delta>0$ with
$11\cdot(32/\tau)\cdot4\delta<1$ and take $1/n<\delta$.
The density estimate for $t'$ permits successive choices separated
by $\delta$ in $t$. Taylor's formula at zero leaves a bounded
remainder with three bounded derivatives. Interpolate the polynomial
of degree ten at the eleven arguments. The separation bounds all
its coefficients. Thus $H$ has a uniform $C^3$ bound on
$[-1/4,1/4]$, and its limits in $C^2$ admit at each point a
quadratic expansion with cubic error. The lower order polynomial
of the top shear has been controlled by real contacts.

\paragraph{Backward tests.}
For $1\le k\le n$ we want a drop below depth $-k$ within
$100Mk$ steps outwards from each exterior, for both samples.
Here and at subsequent finite tests take the peak depth as large
as necessary after fixing $n$. On the whole top law the cost of
failure for one sample is at most $4/(100M)$. To verify this, write
$N=100M$ and take initial depth at least $2Nk$. The loss of the
top on lowering the level by $k$ costs at most $2/N$. The $N$
translates of this failure by raising the level in increments of
$k$ are disjoint and all still have this top. If the top persists
and the drop fails, an original exterior is a date of depth at
most $k$ in the enlarged excursion, at distance at least $Nk$
from both ends. The first estimate in the proof of
Lemma~\ref{ann:passing} costs at most $2/N$.
After normalization and counting both samples, failure at each
$k$ has probability at most $1/4$, since $M\tau\ge1$. Record
success or failure at each $k$.

\paragraph{Taking the limit.}
At both original exteriors take the base point modulo horizontal
translations, its vector $E$, the actual partner displacement,
velocity $V(t/M)$ and transverse vector $\widetilde E$.
The phase marginals of the base points are uniformly bounded
by a constant times torus area. Indeed after recentering at the
specified exterior the level ranges in an interval of length
two, the component recovers the top, and the real domain in a
unit horizontal cell is covered by eighteen unit squares. Either
phase projection preserves normalized area on each such square.
The same argument will apply to the two-maximum construction,
where the counted valley is recovered instead of the top.

These variables, $H$, $t,t'$ and the success bits have a subsequential
weak limit on a compact metrizable space. Use a closed rectangle
for the base lifts and the compact closure of the bounded $C^3$
family in $C^2$. The limit has positive mass of infinitely many
successes, by the bound at each $k$. Restrict to this event and
normalize. Absolute continuity of the phase marginals and of the
joint law with respect to the original central data times length
is preserved. At each fixed horizon the finite readings converge
to those for $S_A^{\pm1}$, with the initial displacement retained
in the chosen lift. This follows by translation of both orbits
by the same horizontal integer, $B\to\infty$ and $C^1$ convergence
on bounded sets. Every finite witness can be kept in a closed
finite test, using the bounds on its dates. We obtain the following
statements almost surely on each arm, with dates now counted
inwards from its exterior.
\begin{itemize}
\item The central $E$ is nonzero. For infinitely many $k$ its
outward reading has size at most $M2^{-k}$ at some signed outward
date in $[-M,100Mk+M]$. The same is true of the partner's
$\widetilde E$ at its displaced point. Here $M\ge L_0$ and
$2\ee^{-k}\le M2^{-k}$. These dates escape to infinity.
\item At every inward date $j$,
$\norm{E_j}\max(\norm{U_j},\norm{V_j})^M\le M^M$. This follows
from $\norm{E_j}=\ee^{d_j}$ and the first estimate of
\S\ref{ann:chain}, increasing $M$ once for the endpoint allowance.
For each $k$ the two bracket tests \eqref{ann:pair-test} hold
with argument $t/M$ at a date in $[k,P(k)]$.
\item The exact difference of the two $R_b$ at the partner
crossings is $H(t)$ and $[\widetilde E,V]=1$ there.
\end{itemize}

Use the coordinates of \S\ref{ann:rigidity} on both arms.
The first test makes the central vector expanding at an area
typical base point. Normalize the contracting vector by this
expanding one. The second test gives exponential decay at a
positive rate, so the recognition argument identifies position
and velocity with the canonical curve and its derivative at
$u=t/M$. This parameter is absolutely continuous conditional
on the central data, including $H$. The regular profile theorem
therefore applies at the displaced points. The backward tests for
$\widetilde E$ identify the normalized expanding vector there.

Let $\mathcal V_r,\mathcal V_l$ be the two central profiles.
Since $[D(y),y]=1$, for $[e,y]_a=1$ one has
\[
 [B^{-1}D(By),e]_a
        =[D(y),e]+[B^{-1}D(By),D(y)] .
\]
Thus at the sampled parameter
\begin{equation}\label{ann:single-contact}
             {\cal V}_r(u)-{\cal V}_l(u)=H(Mu)+J(u)
\end{equation}
where $J$ is analytic, being a difference of the last frame
correction and the shear series on the two sides. In particular
on this set of contacts the difference admits a common quadratic
expansion with cubic error at any contact, with constants allowed
to depend on the two central data and $u$.

\paragraph{A common dilation.}
We give the limiting step explicitly, since the crossing volume
also involves height. At the contact recenter both readings at
$u$. Each new base point has absolutely continuous area marginal,
by the transfer assertion for regular curves. Add a single common
uniform height $j\in[0,1]$ and return each reading to its section.
Each marginal is now absolutely continuous for the finite section
measure. Indeed counting orientation costs no null sets, and the
height smooths the logarithmic length. One can partition by the
two return dates. By restricting to a positive probability event
where the two marginal densities are bounded and renormalizing,
both marginals are dominated by a fixed multiple of section
measure. The underlying law still has a density with respect to
the central law times $\dd u\,\dd j$.

Adjoin an independent uniform $v\in[0,1]$ and make the additional
common height change $-(N+1)(1+v)$, returning again to the section.
Put
\begin{equation}\label{ann:zoom}
              \delta=\exp\big(j-(N+1)(1+v)\big).
\end{equation}
The two marginals remain dominated, hence the laws of pairs
are tight. Any weak limit is invariant under common height
changes, since translating the uniform interval of length $N+1$
has vanishing cost. For fixed $w$, replacing $u$ by $u+\delta w$
changes the original law by $o(1)$ in total variation. This follows
from continuity of translations in $L^1$ on each fiber and dominated
convergence, since $\delta\le\ee^{-N}$ is independent of the
coordinate being translated. Hence with probability tending to
one the translated argument is again a contact. By canonical
recentering it gives exactly the simultaneous stable translation
by $w$ of the final pair, modulo dates. This proves invariance
under stable translation in the limit.

We spell out the use of weak convergence for such assertions.
For a Borel function of a single crossing, use Lusin's theorem
on a compact set whose complement has arbitrarily small section
measure. The uniform marginal dominations, inherited by weak
limits, then permit passage to limits for any finite list of
these functions. Equivalently, use continuous extensions of
bounded test functions of each coordinate on those compact sets.
This argument applies to the section actions and to fixed-argument
profile evaluations. For stable translations one needs the
regular recentering only for almost every $w$, by Fubini.

By \eqref{ann:scale} and the cubic error in
\eqref{ann:single-contact}, the profile difference of the dilated
pair, evaluated at any fixed finite list of $w$'s, is within
$O(\delta |w|^3)$ of a common polynomial of degree at most four
with probability tending to one. The random implied constant
is finite before the dilation, and need not be uniform.
Subtract interpolation at $0,1,2,3,4$. For every fixed $w$ the
residual tends to zero in probability, so vanishes in the weak
limit by the preceding argument. Fubini gives polynomial agreement
almost everywhere and at zero.

Finally write the two regular expanding vectors along the curves
as $D_i+\lambda_i Y_i$, here using the frame complements and
velocities at the initial date of each curve. The difference
$\lambda_1-\lambda_2$ is analytic on the regular parameters in
the sense of restriction, including zero, by the polynomial
agreement and \eqref{ann:profile}. Send $Y_1$ to $Y_2$ and $D_1$
to $D_2+(\lambda_2-\lambda_1)Y_2$ using this analytic extension.
The resulting matrix has determinant $a_1/a_2$ and matches the
expanding vectors. The first rigidity assertion contradicts
\eqref{ann:signs}. This excludes the single alternative.

\subsection{A pair of coordinates at the valley}\label{ann:coordinates}

We turn to the two-maximum alternative and the fixed cell obtained
in \S\ref{ann:levels}. Temporarily forget the choice of $x$,
keeping paths for which simultaneous success is possible. This
can be done measurably by requiring positive length of such offsets
and ignoring a null set of assignments. All statements about these
paths will hold uniformly as the least dyadic size goes to infinity.
We write $D'$ as $d_0$ in the rest of the proof, so
$d_0\le b<2d_0$ and $0\le b-\beta<1/d_0$. In particular
$h_Q=b$, but we have no upper bound on $h_P$ in terms of $d_0$.

\paragraph{A disk for the two peak maps.}
We need a version of \eqref{ann:guard} for the entire differential
and a formal depth, meaning that the offset $Y$ used in the
estimate can exceed the offset of the passing component supplying
the disks. Suppose a descent from $p$ satisfies
\eqref{ann:rebound} at $Y$, with $d+4$ in place of $d$, and set
$d_i=h_i+Y$. For a record $i$ of large depth put
\[
              r_i=\exp(\ell d_i-d_p).
\]
For every record $k$ after $i$, the differential from $p$ to $i$
as a function of displacement $u$ at $p$ satisfies
\begin{equation}\label{ann:spatial}
  \left\|T_{ik}\big(\diff F^{i-p}(z_p+\cdot)-T_{pi}\big)
           \right\|_{11,r_i}
       \le\exp(h_p-h_k-5\varepsilon_0d_i).
\end{equation}
The whole reading to $i$ stays in the strips on this disk.

Indeed one may work back from the specified record to find the
chain to it. Before a record $j$ take the last running minimum
before the first drop below $h_j+1$, or the peak if already
below this threshold. The predecessor $i$ satisfies
$0\le h_i-h_j\le3$, with a drop of at least one unless $i=p$.
For $w=d_i$ large, \eqref{ann:rebound} and
\eqref{ann:weighted} give a prefix bound
$\exp((q+\varepsilon_0)w)$ on this block, on increasing the
fixed large threshold. The disk at $\alpha w$ is available by
the count test at the smaller offset. From \eqref{ann:spatial}
at $i$ and the central estimate the total differential is
bounded by $\exp(h_p-h_i+2\varepsilon_0 w)$ in the scaled norm.
Integration on $r_i$ thus costs
$\exp((-1+\ell+2\varepsilon_0)w)$ in displacement. This is at
most $\exp(-50\varepsilon_0w)$ times the radius of the block
disk. The block differential then varies in the scaled norm
by at most $\exp(-48\varepsilon_0w)$, by
\eqref{ann:composition} and the bounded drop. In the product
with the total differential to $i$ and $T_{jk}$ the new error
is bounded by $\exp(h_p-h_k-43\varepsilon_0 w)$ as in
\eqref{ann:landing}. Add the propagated error, zero for $i=p$,
and shrink to $r_j$. This proves \eqref{ann:spatial}.

For each cell set
\begin{equation}\label{ann:omega}
 \begin{aligned}
 \omega&=\max(.051,.010+.825c+1.001\xi),&
 \lambda_*&=\omega-.0005,& h_*&=.5\xi+.0022,\\
 H_0&=\ee^{-\omega\beta},&
 H_1&=\ee^{-\lambda_*\beta},&
 \delta_0&=\ee^{-220d_0}.
 \end{aligned}
\end{equation}
By \eqref{ann:cell}--\eqref{ann:caps},
\[
 (1-\ell)c+\eta+.006<\omega,\qquad
 \omega+.0005<.99v_-,\qquad
 \eta+.003<2h_*<.56 .
\]
For either $J=P,Q$ use \eqref{ann:spatial} from $J$ to zero with
$Y=cb$, with the early component supplying the disks. The disk of
radius $100\ee^{-h_J}H_0$ at $J$ is smaller than $r_0$ in this
estimate by a factor at most $\exp(-(\eta+.005)\beta)$.
In particular the differential on this disk has norm between
$\ee^{h_J-\varepsilon_0d_0}$ and $\ee^{h_J+7\varepsilon_0d_0}$,
and its value on
\[
                      u_J=\ee^{-h_J}a_J/\delta_J
\]
differs from $W_J$ by at most $2\exp(-(\eta+.005)\beta)$.
The lower bound follows from $[e_0,W_J]=1$, and
$\norm{W_J}\le 2P_C(cb)\le d_0^3$.

\paragraph{Finite information at a dyadic size.}
Use representatives of physical points with horizontal coordinate
in $[0,1)$. At each size $d_0$ record the following data.
\begin{itemize}
\item Record $d_0\beta$, $\lfloor8b/d_0\rfloor$, $n$ and the side
of $P$. For $j=\lfloor 8h_P/d_0\rfloor$ record only
$\lfloor d_0(h_P-jd_0/8)\rfloor$. Record the date of $Q$ and
the residue of the date of $P$ modulo $\lceil d_0^3\rceil+1$.
\item Record both signed axes, $\lfloor d_0\delta_J\rfloor$, and
both coordinates of $e_0,W_P,W_Q$ in intervals of length
$\ee^{-3\sqrt{d_0}}$.
\item For each peak record the first dates on the descent to
zero at which height is at most $h_k^*=k h_*\beta/128$,
$1\le k\le128$. Use date zero for the threshold $h_0^*=0$.
\end{itemize}
Each recorded date other than the residue representative
has modulus at most $d_0^3$ for large
$d_0$. Indeed the rest of the descent from such a date has
heights $O(d_0)$ by the early rebound bound, so has length
$O_C(d_0^{5/4})$, and the entire minor descent has this length.
The logarithm of the number of codes is $O(\sqrt{d_0})$.
The unbounded integer $j$ is reserved for a separate count.

For each code subdivide physical valley positions into squares of
side $H_1$. On a square with fixed code the columns in
\eqref{ann:angle} obey the stronger angular estimate
\begin{equation}\label{ann:tilt}
                  |[W_J,W'_J]|\le\exp(-(\eta+.0005)\beta)
                        \qquad(J=P,Q).
\end{equation}
We give the proof because control at the accuracy of the recorded
directions alone would lose the inverse of the small angle.
The height step $\Delta h=h_*\beta/128$ lies between
$.000015\beta$ and $.0022\beta$. Read from the valley outwards
to the recorded dates $i_k$. Their heights lie in
$[h_k^*-2,h_k^*]$. On $i_k$ to $i_{k+1}$ the minimum is at
$i_k$, and by the early rebound bound the maximum is at most
$h_k^*+L_k+2\varepsilon_0d_0$ with
\[
                  L_k=.6919(h_{k+1}^*+c\beta)+\Delta h .
\]
Thus \eqref{ann:weighted} and the count test issue the disk
at $2(L_k+.005\beta)$, a scale at least $.01d_0$ and covering
the depth at the start. Its radius is at least
\[
        \exp\big(-.82(h_{k+1}^*+c\beta)-1.183\Delta h-.001\beta\big)
\]
since $1+2\gamma<1.183$ and $(1+2\gamma).6919<.82$.
The differential to the next recorded date has norm at most
$\exp(\Delta h+2\varepsilon_0d_0)$.

The difference of positions at $i_k$, with the lift fixed at the
valley, is at most
$\exp(h_k^*-\lambda_*\beta+(4k+1)\varepsilon_0d_0)$.
This holds at zero. Its ratio to the available radius is at most
\[
 f_k=\exp\big(h_k^*-\lambda_*\beta+
     .82(h_{k+1}^*+c\beta)+1.183\Delta h+.002\beta\big)\le1 .
\]
For the last inequality use
$h_k^*\le h_*\beta-\Delta h$, $h_*=.5\xi+.0022$ and
\eqref{ann:omega}. The disk test bounds the change of the
differential by $f_k\exp(\Delta h+2\varepsilon_0d_0)$ and the
position estimate propagates.

At $i_k$ the two transported $u_J$ have lengths at most
$\exp(-h_k^*+3\varepsilon_0d_0)$ by \eqref{ann:weighted}.
By determinant one the change of their mutual determinant between
consecutive dates is at most
\[
 \exp(-h_{k+1}^*-h_k^*+6\varepsilon_0d_0)
                  f_k\exp(\Delta h+2\varepsilon_0d_0)
        \le\exp(-(\eta+.001)\beta).
\]
Indeed after substitution the coefficient of $h_k^*$ is $-.18$,
and $\lambda_*\ge.0095+.825c+1.001\xi$.
At the last date the product of lengths satisfies the same bound
since $2h_*>\eta+.003$. Sum the 129 terms to get
\eqref{ann:tilt}.

\paragraph{The linear chart and the two labels.}
In each occupied square of a given code use the two columns of one
of its paths as the columns of a matrix $U$. Denote by $(u,v)$
the coordinates $U^{-1}z_0$ of the valley and split this plane
into tiles of side $H_0=\ee^{-\omega\beta}$. A group is specified
by size, code, physical square and tile. Its physical tile area is
$|\det U|H_0^2$. On the peak disks just proved, the derivative of
the map to these coordinates in direction $u_J$ differs from
the corresponding coordinate vector by at most
$\epsilon_d=\ee^{-2\sqrt{d_0}}$. In fact
$\norm{U^{-1}}\le\exp(\eta\beta+2\varepsilon_0d_0)$, by
\eqref{ann:opening}. For the central direction use
\eqref{ann:tilt} for the other component and the code accuracy
for the length. Explicitly, writing $W_J=\alpha U_J+\beta' U_{J'}$
for $J'\ne J$, the determinant bound controls $\beta'$ and
$\norm{U_J}\ge1$ bounds $|\alpha-1|$ by
$\norm{W_J-U_J}+d_0^3|\beta'|$. This proves the claim also
off center by the peak disk estimate.

For both peaks set $\widehat h_Q=\beta$,
$\widehat h_P=jd_0/8+\lfloor d_0(h_P-jd_0/8)\rfloor/d_0$ and
\[
 n_J^0=\left\lceil\frac{\widehat h_J+\omega\beta}{\log2}\right\rceil,
 \qquad n_J^1=\left\lceil\frac{\widehat h_J+220d_0}{\log2}\right\rceil .
\]
Let $y_J$ be the signed axial coordinate of the representative
of $z_J$, $y^\perp_J$ the perpendicular coordinate.
The axial label at $J$ is
\[
            (j_J,y^\perp_J,\lfloor 2^{n_J^0}y_J\rfloor),
              \qquad j_P=j,\quad j_Q=0 .
\]
In particular the transverse coordinate is exact. For two
paths with the same code and axial label, the peak positions
differ modulo horizontal translation by $r u_J$, where
\[
               r=\ee^{h_J}\delta_J(y'_J-y_J),\qquad |r|\le2H_0 .
\]
The dates are also equal. For $P$ take the path with the shorter
time to the valley and apply its peak differential estimate at
the displaced input. On the other path the corresponding prefix
has norm at least $\exp(h'_P-2\varepsilon_0d_0)$.
If its minimum has height $v_0$, then by \eqref{ann:weighted}
and \eqref{ann:rebound} its final height $h'$ satisfies
\[
      2v_0-h'\le\log P_C(v_0+cb')+2\varepsilon_0d_0,\qquad
      h'\le (1+q)v_0+qcb'+d .
\]
Since $q<1$, $v_0=O(d_0)$. The rest down to zero stays at
height $O(d_0)$ by the rebound estimate and thus takes fewer
than $d_0^3$ steps. The residue fixes the date.

The row label will be the axial label at $P$. In one group with
common row, the integer in the valley displacement is zero, since
both representatives are in one physical square and the transported
displacement is $O(d_0^3H_0)$. Consequently
\begin{equation}\label{ann:row}
  |u'-u-r|,\ |v'-v|\le\epsilon_d|r|,\qquad
               |r|\le2|u'-u| .
\end{equation}
For the column label we need a finite partition much finer than
the tiles. From $Q$ draw the curve in chart coordinates obtained
by moving the peak by $r u_Q$, $|r|\le40H_0$. Its derivative
is within $\epsilon_d$ of the vertical unit vector. The curve
meets the horizontal midline of its tile at a unique $|r|\le2H_0$.
Take the horizontal coordinate there in bins of width $\delta_0$.
This label is measurable, by strict monotonicity of the vertical
coordinate. With common column in one group,
\begin{equation}\label{ann:column}
 \begin{aligned}
 |r-(v'-v)|&\le2\epsilon_d|v'-v|,\qquad
 |u'-u|\le2\epsilon_d|v'-v|+4\delta_0,\\
 \norm{z'_Q+k e_1-z_Q-r u_Q}&\le\exp(-196d_0)
 \end{aligned}
\end{equation}
for some $r$ and integer $k$.

To see this, write $P(w)$ for the map from displacement $w$ at
$Q$ to chart coordinates, fixing its horizontal lift at the valley.
The inverse along the true reading has derivative bounded by
$\exp(3d_0)$ on the image of the peak disk, by determinant one,
$b<2d_0$ and $\norm U\le2d_0^3$. From any $|w|\le4\ee^{-b}H_0$
we may therefore lift a horizontal segment of length $4\delta_0$
inside the disk. Continue by the local inverse until a first exit,
which the derivative bound prevents. For the linear form
$L(w)=[w,u_Q]/\det U$ the derivative along this lifted segment
with respect to horizontal distance is the vertical component
of $\diff P(w)u_Q$, within $\epsilon_d$ of one.
At the common midline the two intercepts are within $\delta_0$.
Their inverse images on the two axes differ, in the same lift
at the valley, by at most $\exp(3d_0)\delta_0$. In particular
the other peak lies inside our disk and has transverse coordinate
$|L|\le2\delta_0$, since both axes are parallel. Now choose $r$
so the first curve has height $v'$ and lift horizontally from
there until $L$ agrees, a distance at most $4\delta_0$. The
lifted point is the other peak by strict vertical monotonicity
on each segment of constant $L$ in the disk. This gives
\eqref{ann:column}, using $4\exp(3d_0)\delta_0<\exp(-196d_0)$.

\subsection{The entropy of the two labels and the auxiliary samples}
\label{ann:prices}

Let $S_{d_0}$ be the set of paths retained for the construction at
size $d_0$, with any further measurable restriction. We can work
with finitely many sizes and bounded $j$ at all times. In fact
for each measure we can impose these truncations with arbitrarily
small loss in the measure of assignments, including their entire
intervals $\mathcal B$. This follows from
\begin{equation}\label{ann:size}
     w_{d_0}=\nu(S_{d_0})\le2/d_0,\qquad
                 \sum_{d_0}d_0w_{d_0}\le\int b\,\dd\nu\le2 .
\end{equation}
All constants in this subsection are independent of the
truncations. We use entropy with natural logarithms, writing
$H(Y\mid Z)$ for the average entropy of the conditional law of
a finite-valued $Y$ given $Z$, which may be real-valued. Use
regular conditional probabilities throughout, on the marked path
space described in \S\ref{ann:loss}.

Write $w_G$ for the $\nu$-mass of a group $G$. Translate its
tile to the origin and divide by $H_0$ to get coordinates in
$[0,1)^2$. Use the normalized law in the group, omitting empty
groups. Write $S_k$ for the square in the dyadic partition of
the unit square at depth $k$, $\mathsf R,\mathsf C$ for the row
and column labels, and put
\[
 \begin{aligned}
 K&=\left\lceil3d_0/\log 2\right\rceil,\qquad
       P_G=2K\log2-H_G(S_K),\\
 I_G&=I_G(\mathsf R\,;\mathsf C)
         =H_G(\mathsf C)-H_G(\mathsf C\mid\mathsf R).
 \end{aligned}
\]
We claim that
\begin{equation}\label{ann:two-costs}
           \sum_{G\text{ of size }d_0} w_G(P_G+I_G)=O(d_0^{-1/4}).
\end{equation}
The saving here has to be summable over dyadic sizes. An estimate
just giving a small average loss per digit inside each group
would not suffice.

\paragraph{The positional term.}
Let $A_G=|\det U|H_0^2$. The probability of any final square
in $G$ is at most $A_G4^{-K}/w_G$ by the first marginal, so
$P_G\le\log(A_G/w_G)$. At fixed code, $\sum A_G$ is bounded
independently of size. Indeed in each physical square the occupied
parallelograms are disjoint up to boundaries and lie in its
threefold enlargement, since $d_0^3H_0=o(H_1)$. The squares
themselves meet a fixed box. If $N$ is the number of codes, the
sum over all groups of this size is thus at most $C_1 N$, for an
absolute $C_1$. Concavity gives a bound
$w_{d_0}\log(C_1N/w_{d_0})$ for the positional contribution. This
is sufficient by \eqref{ann:size} and $\log N\le d_0^{3/4}$.

\paragraph{Entropy along either peak axis.}
Fix $J$. At $P$ use the index $j$ of \S\ref{ann:coordinates},
at $Q$ use the single index $8$ in the following sum. With index
$j$ and code $\tau$ push the corresponding unnormalized portion of
the law forward by $(y_J,y^\perp_J)$. Denote it by $\mu_{j\tau}$.
For $u\le v$ define
\[
 D_{uv}(\mu)=\norm\mu\left((v-u)\log2
       -H_\mu(\text{digits }u+1,\ldots,v
                \mid\lfloor2^u y_J\rfloor,y^\perp_J)\right)
\]
where $\norm\mu$ denotes mass and the entropy uses the normalized
measure. Take zero for the zero measure. Use half-open intervals,
including for negative coordinates. We claim
\begin{equation}\label{ann:axial}
           \sum_{j,\tau}D_{n_J^0 n_J^1}(\mu_{j\tau})
                              =O(d_0^{-1/4}).
\end{equation}
The two depths are constant for each summand.

We first construct decreasing measures $\mu_j$ dominating
$\sum_\tau\mu_{j\tau}$. Recenter at a peak and define its lifetime
to be the length of the levels at which date zero is the top of
a complete excursion. Its integral is at most two by recentering
at the left exterior. Its value at our peak is at least $h_J$
in the original valley coordinates. Indeed for every level strictly
between the valley and the peak, the component containing the peak
is complete and has this top, by the reach condition. For $\mu_j$
take the path law restricted to lifetimes at least $jd_0/8$,
pushed forward in each of the four signed axial frames, summed
and multiplied by $256$. By the first marginal these measures have
densities $0\le f_j\le1$ relative to
$\mathrm d\lambda_{\rm ax} =128\,\dd A$ on $[-11,11)^2$. Moreover
\[
                 \sum_{j\ge8}\norm{\mu_j}
                       \le1024\cdot16/d_0 .
\]

For the domination at $Q$ use uniqueness of its valley. At $P$
we need the factor $256$. Fix the side and one of 128 intervals
of length $d_0/64$ starting at $jd_0/8$ for the quantity
\[
                     h_P-h_z+c(b_z-d_0)
\]
at a candidate valley $z$. These intervals suffice since $c<1.34$.
If two candidates in the same interval have ranks $z>w$ in
the rank order, then the order of dates going away from $P$ is
$P,z,Q_z,w$, where $Q_z$ is the minor maximum of $z$. Indeed $w$
cannot be on the segment from $P$ to $Q_z$. Applying
\eqref{ann:rebound} on the descent to $w$ at its early offset
increased to $c b_w$, we obtain
\[
 b_z\le q(h_z-h_w+c b_w)+d
           \le q(c b_z+d_0/64)+d ,
\]
impossible for $b_z\ge d_0\ge10^4d$. This proves the claimed
domination by stationarity, with no factor depending on the
number of possible major rises.

For a density $f$ write $f_k$ temporarily for its average on the
axial dyadic intervals at depth $k$, leaving the transverse
coordinate fixed, and write
$E_k(f)=\int f_k\log f_k\,\dd\lambda_{\rm ax}$. Then
\[
                   D_{uv}(f\lambda_{\rm ax})=E_v(f)-E_u(f)\ge0
\]
by disintegration and the entropy chain rule. The two depths
in \eqref{ann:axial} lie between
\[
 a_j=\left\lceil\frac{jd_0/8}{\log2}\right\rceil,\qquad
 b_j=\left\lceil\frac{jd_0/8+224d_0}{\log2}\right\rceil .
\]
Expand each interval to $[a_j,b_j]$. Add the nonnegative cost
of the leftover measure $\mu_j-\sum_\tau\mu_{j\tau}$. The sum
at $j$ is now at most
\[
                  E_{b_j}(f_j)-E_{a_j}(f_j)
                      +\norm{\mu_j}\log(N+1).
\]
Indeed the entropy difference from specifying the code, with an
extra symbol for the leftover, is bounded by the entropy of that
symbol choice. The last terms sum to $O(d_0^{-1/4})$.
For the other terms sum in residue classes modulo $2000$.
We have $b_j\le a_{j+2000}$ and $f_{j+2000}\le f_j$. Since
$y\log y-x\log x\le y-x$ for $0\le x\le y\le1$,
\[
 E_{b_j}(f_j)\le E_{a_{j+2000}}(f_{j+2000})
                           +\norm{\mu_j}-\norm{\mu_{j+2000}}.
\]
At the last end use $E\le0$, at the first end use
$-E_{a_j}(f_j)\le\norm{\mu_j}\log(\lambda_{\rm ax}(\R^2)/\norm{\mu_j})$.
The total for these differences is $O((1+\log d_0)/d_0)$.
This proves \eqref{ann:axial}.

\paragraph{The mutual information.}
Condition just on the size and code. Write $L$ for the physical
square and tile together, and put
\[
 m_0=\left\lfloor\frac{220d_0-\omega\beta}{\log2}\right\rfloor .
\]
Let $Y$ be the next $m_0$ digits of the major axial coordinate
after $n_P^0$. The following three cardinality bounds are uniform.
\begin{enumerate}
\item Given $L$ there are $O(2^{m_0})$ columns. The intercept
lies within $2H_0$ of the tile horizontally.
\item Given $\mathsf R$ there are $O(1)$ values of $L$. Indeed
the common date and axial displacement give valley positions
within $O(d_0^3H_0)$ modulo a horizontal integer, hence only
boundedly many physical squares. In each such square use its
chart and \eqref{ann:row} with $|r|\le2H_0$. This estimate
needed only the square and code, so there are boundedly many tiles.
\item Given $L,\mathsf R,\mathsf C$ there are $O(1)$ possible
values of $Y$. Combining \eqref{ann:row} and \eqref{ann:column}
gives $|u'-u|\le5\delta_0$, hence an axial displacement of at
most $15\ee^{-h_P}\delta_0$. Use
$n_P^0+m_0\le n_P^1\le n_P^0+m_0+1$.
\end{enumerate}
Therefore
\[
 \begin{aligned}
 H(Y\mid\mathsf R)
   &\le H(L\mid\mathsf R)+H(\mathsf C\mid L,\mathsf R)
                   +H(Y\mid L,\mathsf R,\mathsf C),\\
 I(\mathsf R\,;\mathsf C\mid L)
   &\le m_0\log2-H(Y\mid\mathsf R)+O(1).
 \end{aligned}
\]
Since the row includes $j$, the weighted first difference on
the right is bounded by the corresponding terms in
\eqref{ann:axial} for $P$. This finishes \eqref{ann:two-costs}.

\paragraph{Other samples on the same line.}
A successful assignment at both offsets will be called available.
A pair at $J$ has the same date, signed axis and values of
$h_J,\delta_J$ within $1/d_0$. A displacement with argument $t$
at offset $Y$ means, up to a horizontal integer, displacement
\[
                t\ee^{-Y}u_J
       =t\exp(-h_J-Y)a_J/\delta_J
\]
at this common date, using the first path to evaluate it. We now
retain a subset of the available assignments, the \emph{entries},
with the following additional properties. The auxiliary samples
are available assignments in the same code, at the very same
offsets $x,X$. They need not be entries.
\begin{itemize}
\item At each $J$ there are eleven auxiliary samples paired at $J$
with displacements of arguments $|t|\le2$ at $X$, mutually
separated in argument by at least $1/B_*$ for a fixed $B_*$.
\item At $P$ there are ten auxiliary samples paired at both dates,
with arguments $t_i$ at $x$ satisfying
\begin{equation}\label{ann:tiny}
    \ee^{-1.999R_x}\le |t_i|\le\ee^{-1.995R_x},\qquad
             |t_{i+1}|\le |t_i|/2 .
\end{equation}
\end{itemize}
After normalization on the whole retained intervals, the entries
have probability at least $4\cdot10^{-8}$. We may allow loss
from a finite truncation first, keeping the two strict lower bounds
on mass and probability in \S\ref{ann:levels}. In particular we
can restrict to the paths used for the construction by removing
fibers with zero available length.

Here is the choice of $B_*$. Fix a large integer $g'$ and use
$B_*=8\cdot2^{g'}$. Work in a summand $\mu=\mu_{j\tau}$ of
\eqref{ann:axial}. For $P,Q$ use the depth
$\lceil(\widehat h_J+X)/\log2\rceil$. Use also at $P$ the ten depths
\[
 \left\lceil\frac{\widehat h_P+x+\alpha_i(n-x)}{\log2}\right\rceil,
 \qquad \alpha_i=1.9951+.0002i,\qquad 0\le i\le9 .
\]
Every schedule takes a given depth on a set of offsets of length
at most two, since the absolute slope before division by $\log2$
is at least $.99$. On available assignments the depths lie between
$n_J^0$ and $n_J^1-g'$ for large $d_0$. In fact
$X\ge\omega\beta+.0005d_0$ and
$.045d_0\le R_x\le3d_0$ by \eqref{ann:caps} and \eqref{ann:omega}.
For any of these depths $k$, condition on
$(\lfloor2^ky_J\rfloor,y^\perp_J)$, before requiring availability.
If the conditional deficiency of the next $g'$ digits is $l$,
the largest probability of a word is at most
\[
                     \frac{\log2+l}{g'\log2}.
\]
This follows by separating off one word in the entropy. If the
conditional probability of availability at $x$ exceeds sixty times
this bound, we can choose eleven available samples avoiding the
given word and its neighbors, and avoiding one another's words
and their neighbors. At each choice at most three words are
forbidden per previous sample. Conditional measures here are
supported on the specified fiber almost surely. The test on
conditional probabilities gives a measurable retained set and
needs no measurable selection of the auxiliary samples.

Their peak positions differ on the axis by at least
$2^{-k-g'}$ and at most $2^{-k}$. The axial labels coincide,
so the dates and the pairing at $J$ are as asserted, and at
$P$ the code gives the pairing also at $Q$. Multiplying by
$\exp(h_J+X)\delta_J$ gives the first requirement. For the ten
other depths, multiplying by $\exp(h_P+x)\delta_P$ gives
magnitudes between $\ee^{-\alpha_iR_x}/B_*$ and
$2\ee^{-\alpha_iR_x}$, hence \eqref{ann:tiny} for large $d_0$.

The cost of failure for one schedule in the unnormalized measure
is at most
\[
 \sum_{k=n_J^0}^{n_J^1-g'}
       \frac{120}{g'\log2}\big(\norm\mu\log2+D_{k,k+g'}(\mu)\big)
  \le \frac{60000}{g'}d_0\norm\mu+240D_{n_J^0 n_J^1}(\mu).
\]
We used $n_J^1-n_J^0\le500d_0$ and counted each one-digit
deficiency at most $g'$ times. Sum over the twelve schedules,
codes, indices and sizes. By \eqref{ann:size} the first terms
can be made arbitrarily small by the fixed choice of $g'$. By
\eqref{ann:axial} the rest tend to zero with the least size.
This proves the probability assertion, using the fixed lower bound
on the normalizing mass.

\subsection{Sampling the rectangle}\label{ann:rectangle}

Fix an arbitrary array size $m'\ge1$. We prove that one can
sample $m'\times m'$ arrays, putting a path at every site, with
the following properties as the least size tends to infinity.
\begin{enumerate}
\item There is a common group and a common $x$ in its interval.
At each site the pair consisting of the path and $x$ has exactly
the prescribed marginal on the whole intervals. Mark the entries.
The marking probability is at least $p_*=4\cdot10^{-8}$ at each
site. The restriction to a marked site gives, at either exterior
of its excursion at $x$, a phase measure dominated by
$8/(3\cdot10^{-20}\sigma)$ times normalized torus area, using
the corresponding substitution of \S\ref{ann:rigidity}.
\item The array has a factor $1\le f<2$, column positions
$u_j\in[0,1]$ and row positions $v_i\in[0,1]$. For any fixed number
of bits the joint law of those bits of all $2m'$ positions tends
in total variation to independent uniform bits.
\item For marked sites on one row the paths are paired at $P$.
From column $j$ to column $l$ there is a displacement at $x$ of
argument $f(u_l-u_j)+o(1)$. On one column the paths are paired at
$Q$, and from row $i$ to row $k$ there is a displacement at $x$
of argument $f(v_k-v_i)+o(1)$, with an additional vector error
of norm at most $\exp(-196d_0)$ at $Q$. All errors here are
uniform. Between any two marked sites the valley positions are
within $2\exp(-.016\beta)$ and \eqref{ann:tilt} holds.
\end{enumerate}

Use the group weights $w_G|\mathcal B|$ and normalize their sum.
Choose $x$ uniform as above and work at the depth
\begin{equation}\label{ann:stage}
 k=\left\lfloor\frac{x-\omega\beta}{\log2}\right\rfloor,\qquad
                   f=H_0\ee^x2^{-k}.
\end{equation}
Then $0\le k<K$, and the length of offsets giving each depth
is at most $\log2$. Sample a common dyadic square $S_k$ with
its original law in $G$. In that square we shall draw the
$m'$ row labels and $m'$ column labels jointly so that every
row-column pair has the original label law there. Complete
the array by drawing a path at each site, independently
conditional on the labels, by its law in that square given
the two specified labels. This preserves every site marginal.
The phase bound follows by recentering an entry at the specified
exterior. Given its side we recover the unique counted valley
at cutoff $d$. The new level belongs to $(0,2)$, and the
first marginal projects in either frame to at most twice
normalized torus area, by covering $D_0$ with eighteen unit
squares. These factors and the two possible sides give eight
before normalization.

Rescale the selected square to unit size, writing $(U,V)$
for these local coordinates. Average $U$ down each column
to get $u_j$ and $V$ along each row to get $v_i$. For $k\le K$
there is a common $z=o(1)$ such that two sites with the same
row label have $|V'-V|\le z$, and two with the same column
label have $|U'-U|\le z$. This follows from
\eqref{ann:row}--\eqref{ann:column}, since
$2^K\delta_0/H_0=o(\epsilon_d)$. We can for instance take
$z=10\exp(-\sqrt{M})$ for least size at least $M$.
The displacement arguments are $\ee^x r$, with $r$ from the
respective formulas. Equation~\eqref{ann:stage} now gives
the third assertion with argument error $\le20z$, using also
$\lambda_*\ge.0505$ from \eqref{ann:omega}.

\paragraph{A coupling by relative entropy.}
It remains to choose the label law to get the assertion about
bits. We give the replication argument. For a law $\pi$ of a
pair of labels write $J(\pi)$ for the infimum of relative entropy
of laws of $m'$ rows and $m'$ columns with every pair marginal
$\pi$, relative to the product of the $2m'$ individual marginals.
Then
\[
                         0\le J(\pi)\le(m')^2 I_\pi .
\]
Indeed draw one row, then $m'$ independent columns given that row.
The relative entropy so far is $m'I_\pi$. Keep the columns and
draw $m'$ independent rows given all the columns, each from the
posterior of the original row. The conditional part of the
relative entropy is multiplied by $m'$, giving the bound. We
choose the array of labels within $1/K$ of the infimum in each
dyadic square. Finiteness follows from the bound, since even
after conditioning on a finite partition the column label is
finite-valued. We can average over permutations of rows and of
columns by convexity.

Fix a square at depth $k$ and a finite further subdivision with
symbol $T$. Write $\pi_t$ for the label law given $T=t$ and
$\mathbf T$ for the matrix of subdivision symbols in our
completed array. We have
\begin{equation}\label{ann:replicate}
 \mathbb E J(\pi_T)+m'\big(I(\mathsf R\,;T)+I(\mathsf C\,;T)\big)
             \le J(\pi)+1/K+H(\mathbf T).
\end{equation}
To prove it, condition the joint label law on $\mathbf T$.
Its mean relative entropy against the original product increases
by at most $H(\mathbf T)$ by the chain rule. Choose a site
$(i,j)$ uniformly. Given all columns, replicate row $i$ by
drawing $m'$ independent rows from its conditional law. Given
the new rows replicate column $j$ in the same manner. Every
pair now has the former marginal of $(i,j)$ in the conditioned
law. Averaging over the index at each replication cannot
increase relative entropy. For instance, for fixed columns
the sum of the individual row relative entropies is bounded
by the joint one against the product, and this sum is precisely
the average cost of the replicated rows. Mix the resulting laws
conditional only on the symbol at the chosen site being $t$.
By convexity their mean cost still has the same upper bound.
All pairs have law $\pi_t$. Changing reference from the original
product to that of the individual marginals of $\pi_t$ subtracts,
on average, exactly the two information terms on the left.
This proves \eqref{ann:replicate}.

\paragraph{The digits of the means.}
Take $T$ to consist of the next $r$ bits of $U,V$, that is
their first $r$ bits in the rescaled square, with $k+r\le K$.
Write $L=r\log2$, $\Delta_k=2L-H(T)$ in this square. Let $p$
be the probability that $U$ or $V$ is within $3z$ of a boundary
of its dyadic intervals of depth $r$. On a row the $V$ symbol
of a second sample conditional on $\mathsf R$ can differ from
that of the first only on this event. By separating the error
event in the entropy, the conditional entropy of this symbol
given $\mathsf R$ is at most $(3+L)\sqrt p$. Indeed the binary
entropy of a probability $b$ is at most $3\sqrt b$, and the
conditional samples can be taken independent. The analogous
bound holds for $U$ given $\mathsf C$. Therefore
\[
        I(\mathsf R\,;T)+I(\mathsf C\,;T)
                       \ge2L-2\Delta_k-2(3+L)\sqrt p .
\]
If $Z$ denotes the $2m'$ words of the means $u_j,v_i$, then
$H(\mathbf T)\le H(Z)+O_{m',r}(\sqrt p)$, since each site
is within $z$ of its two means and there are $(m')^2$ sites.
It follows from \eqref{ann:replicate} that
\[
 2m'L-H(Z)\le J(\pi)-\mathbb E J(\pi_T)+1/K
                       +2m'\Delta_k+O_{m',r}(\sqrt p).
\]

Average over squares and sum over $k$ by residue classes
modulo $r$. The $J$ terms telescope. At depth $k<r$ their
average is at most $(m')^2(I_G+2r\log2)$ by conditioning on
$S_k$. The sum of the mean $\Delta_k$ is at most $rP_G$ by
the entropy chain rule. Thus after weighting by $w_G$ and
summing over groups, all terms other than the boundary errors
tend to zero by \eqref{ann:two-costs}, since
\begin{equation}\label{ann:sum-group}
       \sum_G w_G K\le12,\qquad \sum_G w_G\longrightarrow0 .
\end{equation}

Fix $s'>0$ integral and require $3z<2^{-r-s'}$. For
$k+r+s'\le K$, the event defining $p$ is covered by a union
of grid strips for $r+s'$ bits of relative area at most
$4(2^r+1)2^{-r-s'}$. By the relative entropy bound for total
variation, $p$ is at most this area plus the square root of half
the corresponding $(r+s')$-bit deficiency. The sum of the latter
deficiencies, averaging in squares and weighting by $w_G$, is
at most $(r+s')\sum_G w_G P_G$. The omitted last $r+s'$ levels
have weight tending to zero. By Cauchy--Schwarz and
\eqref{ann:sum-group}, first sending the least size to infinity
and then $s'$ to infinity makes the weighted sum of the
$\sqrt p$ terms tend to zero. Applying the same total variation
inequality to $2m'L-H(Z)$ proves the assertion on bits. Indeed
the length assigned to any one depth in \eqref{ann:stage} is at
most one, and the normalizing mass is bounded away from zero.

This completes the sampling. We next prove deterministic tests
on the marked sites. We will then extract a fully marked square
and take a limit in these tests.

\subsection{Finite tests at two exteriors}\label{ann:tests}

Here and until the return to probability, consider any sequence of
marked squares of side $m'+1$ in the arrays just obtained, with
\[
               D_*=2\,000\,000,\qquad m'\ge D_*+1 .
\]
Assume the positions in each list are mutually separated by a
fixed positive amount. The width of the strips and the least
dyadic size go to infinity. We recall the scales of this
square. The height at the valley is zero. The heights of
the maxima satisfy $h_P\ge h_Q=b$, $d_0\le b<2d_0$ and
$0\le b-\beta<1/d_0$. The quantities $d_0,\beta,n,x,X$
are common to the square, with
\[
 v_-\beta\le x\le v_+\beta,\qquad
 .99x\le X\le.999998x,\qquad
 .045\beta\le R_x=n-x\le3d_0 .
\]
The levels are $-x,-X$, with $-n$ the level used to stop
the outward readings. In particular $R_x$ and $x$ are
comparable. No such comparison is available for $h_P$.

In a row $i$ use as anchor its
site in column zero, and in a column $j$ its site in row zero.
The arguments relative to these two anchors are respectively
\[
                   t_j=f(u_j-u_0),\qquad s_i=f(v_i-v_0).
\]
We will use the marked square hypothesis for the anchors, including
the corner. For the tests below we ask for comparisons just at
$i,j\ne0$.

On a row read inwards from the exterior on the side of $P$,
on a column from that on the side of $Q$. Temporarily set date
zero at the anchor's exterior, writing $z_r,E_r$ for its site
and marked vector $\ee^{x+h}e$ there and at every relative date
$r$. Denote the inward map by $L$, either $F$ or $G$. At a
sampled argument on the line there will be a motion with
displacement $U_r$, velocity $V_r$, acceleration $W_r$ and
transverse vector $N_r$. Thus $Z_r=z_r+U_r$ is an orbit,
$V_r,N_r$ are transported by $\diff L(Z_r)$,
$[N_r,V_r]=1$ and
\[
               W_{r+1}=\diff L(Z_r) W_r+
                        \diff^2L(Z_r)(V_r,V_r).
\]
Here $W_r$ is local to the motion, distinct from the two columns
$W_P,W_Q$ at the valley. Use
\[
 \begin{aligned}
 D_r&=D(V_r),\qquad \dot D_r=\diff D(V_r)W_r,\qquad
 C_0=[D_0,N_0],\\
 U_r^*&=[D_{r+1},\diff L(Z_r)D_r],\\
 B_r^*&=[N_{r+1},\diff^2 L(Z_r)(V_r,N_r)] .
 \end{aligned}
\]
Write $\dot U_r^*$ for the formal derivative using $\dot Z_r=V_r$
and $\dot D_r$ as given. For integers $h,l\ge1$ put
\begin{align}
 P_0(h)&=C_0+\sum_{0\le r<h}U_r^*,\nonumber\\
 P_1(l,h)&=-[N_0,\dot D_0+C_0 W_0]
               +\sum_{-l\le r<0} B_r^*+\sum_{0\le r<h}\dot U_r^*.
                    \label{ann:traces}
\end{align}

\begin{lemma}\label{ann:panel}
There is $H\ge1$ and there are motions as above, one for each
line and each of its tests, with the following properties.
\begin{enumerate}
\item At relative date zero the displacements and vectors including
accelerations are bounded by $H$, and the lengths of $E_0,V_0,N_0$
are at least $1/H$. For each fixed finite time interval the orbit
and transport equations in both directions hold eventually and
the sum of the lengths of $E_r$ over its negative dates is at most
$H$ eventually.
\item For all sufficiently large $l$, eventually along the sequence
there is for each line an integer $l\le h\le H(1+l)^2$, the same
for all its tests, with
\begin{equation}\label{ann:panel-depth}
 \begin{gathered}
 \norm{N_{-l}}\le H,\qquad
 \norm{E_h}^{2/3}\max(\norm{U_h},\norm{V_h},\norm{W_h})\le H,\\
 |[E_h,U_h]-y|+|[E_h,V_h]-1|+|[E_h,W_h]|\le H/l
 \end{gathered}
\end{equation}
where $y$ is its argument $t_j$ or $s_i$.
\item At these same cuts there are polynomials $p_i,q_j,r_j$ of
degree at most $D_*$ for which
\begin{equation}\label{ann:panel-equations}
 \begin{aligned}
 P_0^P+p_i(t_j)&=P_0^Q+q_j(s_i)+O_H(1/l),\\
 P_1^P+p_i'(t_j)&=P_1^Q+q_j'(s_i)+r_j(s_i)+O_H(1/l).
 \end{aligned}
\end{equation}
Here the superscripts indicate the readings in row $i$ and
column $j$ at their intersection, each with its own $h$. The
polynomials may depend on the square and the cuts.
\end{enumerate}
\end{lemma}

The boundedness statements at date zero are understood eventually.
We will prove Lemma~\ref{ann:panel} in several steps. The value
test is obtained by transport of a transverse vector. The derivative
test requires comparison of two transverse \emph{fields}. In the
direction of the row a projective estimate will give agreement of
their derivatives. The column uses a mixed second derivative of
the return along its arm. The extra polynomial $r_j$ will arise
precisely in this computation.

\subsection{The two arms at a peak}\label{ann:arms}

We return to dates centered at the valley. In the deterministic
proof write
\[
             [a]_x=\exp(ax+o(x)).
\]
An upper bound by this expression means a bound by
$\exp((a+\epsilon)x)$ eventually for each $\epsilon>0$. Use the
same convention with $R_x$ or a growing depth in place of $x$.
The estimates are uniform over any fixed finite set of sites,
and a fixed product adds exponents. Factors polynomial in the
depth will often be displayed as $\operatorname{poly}(w)$.
Coefficients and degrees here are independent of the size, and
we will use a polynomial in $x$ only when it is independent of
the possibly much larger $h_P$.

For one peak $p=J$ and $Y=x$ or $X$ apply \S\ref{ann:chain}
with $d_i=h_i+Y$. Write $o=o_J(Y)$ for its exterior. There
are two descents from $p$, one to $o$ and one to the valley
zero. In the second descent change the complement at zero to
\[
       D_0=\frac{e_0}{[e_0,V_0]},\qquad
       \mathcal W(t)=\ee^Y V_0(t),\qquad \delta(t)=[e_0,\mathcal W(t)] .
\]
Thus $\mathcal W(0)=W_J$ and $\delta(0)=1$. Write
$S_{ij}=A_j-A_i$ for the shear \eqref{ann:telescope}, also when
the reading passes through $p$. Fix a sufficiently large threshold
$W$. On the exterior descent choose a record $b_*$ of depth
in $[W,W+2]$ just before going below $W$. The constants below
may depend on $W$.

Here are the bounds we shall need, for either of the two levels.
On any descent down to a specified record of depth at least $W$
we can use the backwards choice of blocks of
\S\ref{ann:coordinates}. Their drops are at most three. At each
start of depth $w$ the proof of \eqref{ann:guard} works on the
larger radius $\exp(\ell w)$, using
$q+\varepsilon_0$ instead of $q_*$, since
\[
            1-\ell-q-\gamma\alpha>.0004 .
\]
In particular, there the variation of the velocity from its
central value in the scaled norm of order eleven is at most
$\exp(-w-5\varepsilon_0 w)$. On a block ending at $j$ we have,
on the smaller radius $\exp(gw)$, the bounds
\begin{equation}\label{ann:deep-shear}
 \begin{gathered}
 \norm{V_i}_{11,\exp(gw)},\ \norm{V_j}_{11,\exp(gw)}
                 \le\operatorname{poly}(w)\ee^{-w},\\
 \norm{D_i}_{11,\exp(gw)},\ \norm{D_j}_{11,\exp(gw)}
                 \le\operatorname{poly}(w)\ee^{w},\qquad
 \norm{S_{ij}}_{11,\exp(gw)}\le\operatorname{poly}(w)\ee^{2w}.
 \end{gathered}
\end{equation}
These follow from \eqref{ann:weighted}, \eqref{ann:landing}
and the reciprocal estimate, also at the valley by
$|\delta-1|\le1/2$. Intermediate velocities are bounded by
$\exp(-.2w)$ on $[-4,4]$ by the prefix bound. The remaining
piece from $b_*$ to $o$ has bounded length by the rebound and
count estimates. On $[-4,4]$ it has uniform bounds on the
displacements through order twelve, on the differentials through
order eleven and on inverse speeds, by \eqref{ann:jets} and
the lower bound at $b_*$. The widths of the strips tend to
infinity, so the bounded number of further iterates is allowed.
The same argument works for any fixed number of dates beyond
either end of the excursion.

For $T_{10}$ denoting Taylor expansion at zero, the error of
$T_{10}S_{ij}$ in $C^{11}[-4,4]$ on a deep block is at most
$\operatorname{poly}(w)\exp((2-11g)w)$. Thus for a chain down
to depth $v\ge W$,
\begin{equation}\label{ann:arm-rest}
 \norm{(1-T_{10})S_{p j}}_{11,4}
             \le\operatorname{poly}(v)\exp((2-11g)v).
\end{equation}
We have summed a decreasing geometric majorant, since the starts
are separated by at least one with the possible exception of the
first block. The same conclusion, with a constant on the right,
holds for $S_{o0}$. When a shear between records starts at depth
$w$ and goes down to depth $\ge W$, its first eleven coefficients
are bounded by $\operatorname{poly}(w)\ee^{2w}$ by the same
decomposition. This last bound alone would be useless with
$w=h_P+Y$.

\paragraph{Comparison at a shifted peak.}
Suppose a second sample satisfies the pairing at $J$ with a
displacement at $Y$ of argument $|t|\le3$, exact at $P$ and
with allowed error $\ee^{-196d_0}$ at $Q$. We use primes for
its data. The ratio of the first peak direction to the second
is
$\lambda=\exp(h'_p-h_p)\delta'_J/\delta_J=1+O(1/d_0)$.
By equivariance the perturbed first reading agrees with the
second up to a common horizontal integer, exactly in the major
case. In the minor case all positions and all transfers between
dates on the second half from the valley to $o'_Q(Y)$ agree
to within $\exp(-180d_0)$, also on a ball of the allowed error
at the second peak, interpreting this as an estimate in scaled
norm through order two in the peak error.

In fact on either piece out of the second minor peak, down to
the valley or to its exterior, let $w=b'+Y\le4.8d_0$.
By \eqref{ann:weighted} and the rebound bound, prefix norms
are at most $\operatorname{poly}(w)\exp(w+d+4)$.
Use the disk test at $2w$ on both pieces. Each norm is at most
$\exp(4.82d_0)$ and the ratio of the error radius to the available
radius is bounded by $\exp((4.82+9.64\gamma-196)d_0)$.
A transfer is a product of one prefix and the adjugate of
another. Thus \eqref{ann:composition} gives the claimed bound
since $3\cdot4.82+9.64\gamma<16$. We use repeatedly that
adjugation in dimension two is linear and preserves the operator
norm.

At the second exterior the first speed therefore differs from
$\lambda V'_{o'}(0)$ by at most $2\exp(-96d_0)$, and is greater
than $1/2$. If this date is reached before the first exterior
then it is within a bounded number of dates of it. Indeed it
cannot lie in a deep block by the intermediate velocity estimate.
Otherwise reverse the shift with argument $-\lambda t$, still
in $[-4,4]$, and apply the same argument. Thus
\begin{equation}\label{ann:dates}
                          |o-o'|=O(1).
\end{equation}
Consequently the comparisons of paths and transfers are valid
also at the first exterior with error at most $\exp(-96d_0)$.
At a fixed number of additional dates one may use
$\exp(-90d_0)$.

\paragraph{The benefit of the second level.}
Take $Y=X$ and $\Lambda=S_{o0}$ at that offset. Transport the
vector $\lambda^{-1}E'_p$ along the shifted first orbit, and at
the valley multiply it by $\ee^{-X}$. At a paired sample its
result is
\begin{equation}\label{ann:projected}
    \lambda^{-1}e'_0+O(\ee^{-90d_0})
       =\delta(t)^{-1}e_0+
                   \ee^{-2X}\big(\Lambda(t)+c_o\big)\mathcal W(t),
                 \qquad |c_o|\le C_2 .
\end{equation}
Indeed it pairs to one with the moving velocity before the two
reciprocal scalings. Its shear coordinate at the first exterior
is bounded by \eqref{ann:dates} and the comparison of transfers.
In the case of error we used also $\norm{E'_Q}\le\exp(4.8d_0)$.
The formula follows from \eqref{ann:telescope}. Since
$\norm{\mathcal W(t)}\ge1/2$, the eleven separated auxiliary
samples of \S\ref{ann:prices} give
$|\Lambda(t_i)|\le8\ee^{2X}+C_2$. Its Taylor remainder is bounded
by \eqref{ann:arm-rest} and the bounded final piece. Interpolation
gives
\[
       |\Lambda(0)|\le C_3,\qquad
       |[t^j]T_{10}\Lambda|\le C_3\ee^{2X}\quad(1\le j\le10).
\]
The first bound uses the central exterior vector $E_o$ and
$[D_0(0),E_0]=0$ directly.

For a shift at $x$ we can use \eqref{ann:projected} at
$t\ee^{X-x}$, keeping the same allowed position error. Put
$\Delta_x=x-X$, so $2\varepsilon_0 x\le\Delta_x\le.01x$.
The second term on the right of \eqref{ann:projected} is
$O(\operatorname{poly}(x)\ee^{-\Delta_x})$. Taking unit vectors
gives
\begin{equation}\label{ann:aligned}
                         \norm{e'_0-e_0}\le[-2\varepsilon_0]_x .
\end{equation}
Here both multipliers in front of the unit vectors are positive.
This estimate holds between any two sites of the square, by
going along one row and one column.

From now on use $Y=x$. The exterior at $X$ is a record at
depth between $\Delta_x-2$ and $\Delta_x$ on the way to $b_*$.
Under the change of offset from $X$ to $x$, the velocity at the
rescaled argument is multiplied by $\ee^{-\Delta_x}$ and the
complement by $\ee^{\Delta_x}$. Hence for
$S=S_{b_*0}$ we have
\[
       S(t)=\ee^{2\Delta_x}\Lambda(t\ee^{-\Delta_x})
                       -S_{o_J(X)b_*}(t).
\]
The last shear has coefficients at most
$\operatorname{poly}(\Delta_x)\exp(2\Delta_x)$ through degree
ten. Therefore
\begin{equation}\label{ann:normalized}
 \left|[t^j]\ee^{-2x}T_{10}S\right|\le
 \operatorname{poly}(x)\exp(-2X)+
             C_3\,\mathbf 1_{j>0}\exp(-j\Delta_x)
                    \qquad(0\le j\le10).
\end{equation}
This is the smallness we need in comparing the two readings.

\paragraph{The adapted transverse vector.}
Let $T=T_{10}$ for the following formulas. Use the transported
normal
\begin{align}
 \widetilde N_j&=D_j+(T S_{b_*p}+S_{pj})V_j,\nonumber\\
 \widetilde N_o&=D_o-\big(S_{o b_*}+(1-T)S_{b_*p}\big)V_o,
                                         \label{ann:adapted}\\
 \mathcal N(t)=\ee^{-x}\widetilde N_0
      &=\delta(t)^{-1}e_0+
              \ee^{-2x}\big(T S+(1-T)S_{p0}\big)\mathcal W(t).
                                                  \nonumber
\end{align}
All these identities are exact by \eqref{ann:telescope}. In
particular $[\mathcal N,\mathcal W]=1$.
At the exterior all the quantities on the right, with derivatives
through order eleven, are bounded. For the valley set
\[
 \widehat{\mathcal W}=T\mathcal W,\quad
 \widehat\delta=[e_0,\widehat{\mathcal W}],\quad
 \widehat{\mathcal N}
       =\widehat\delta^{-1}e_0+\ee^{-2x}(T S)\widehat{\mathcal W}.
\]
Set
\[
        \mathcal R=\exp(\varepsilon_0 x),\qquad
        \lambda_0=\eta/v_-,\qquad
        \chi_0=.999-(1-\ell)c/v_- .
\]
By \eqref{ann:cell} we have
\begin{equation}\label{ann:chi}
 \chi_0>.16,\qquad\chi_0-\lambda_0>.0001,\qquad
                  11\chi_0-\lambda_0>2.0001 .
\end{equation}
Indeed $c<.989v_-$, and the second branch of $v_-$ gives
$.9989v_->(1-\ell)c+\xi+.0001$. For the last bound,
\[
  8.9889v_- -11(1-\ell)c-\eta
    \ge 1.32-.637c-.82\theta-.0007>0
\]
by the first branch and $.932c+1.85\theta<1.247$.

For every fixed order $m''$ we have
\begin{align}
 \norm{\widehat{\mathcal W}-W_J}_{m'',\mathcal R}
         &\le[\varepsilon_0-\chi_0]_x,\qquad
 \norm{\widehat{\mathcal N}-e_0}_{m'',\mathcal R}
          \le[-\varepsilon_0]_x,\nonumber\\
 \norm{\mathcal W-\widehat{\mathcal W}}_{1,4}
          &\le[-11\chi_0]_x,\qquad
 \norm{\mathcal N-\widehat{\mathcal N}}_{1,4}
          \le[-2-5\varepsilon_0]_x.                \label{ann:models}
\end{align}
Indeed at the formal offset $cb$ the scaled velocity fluctuation
at zero has norm at most one at order eleven on
$\exp(\ell cb)$ by the deep block estimate. On changing the
offset its scaled form $\mathcal W$ just changes argument. Its
radius thus becomes $\exp(x-(1-\ell)cb)\ge\exp(\chi_0 x)$.
Use Taylor's formula there. For the normal use
\eqref{ann:normalized} and the remainder bound
\eqref{ann:arm-rest} at $v=x$. The scaled remainder in the
normal has rate $-11g<-2-5\varepsilon_0$. The reciprocal of
$\widehat\delta$ is allowed at all fixed orders because
$\widehat\delta-1$ tends to zero on the larger interval.
No differentiability of the orbit beyond order twelve is being
asserted.

\subsection{A field at an exterior}\label{ann:records}

Fix an entry and one of its exteriors at $x$. We now number
dates \emph{outwards}, beginning at that exterior. Denote the
outward map by $L_-$, the sites by $z_i$ and the transfers by
$T_{ki}$. Put
\[
 R'=R_x,\quad P_i=B_i,\qquad a_i=A_i-A_0,\qquad
 b_i=2P_i-a_i,\qquad E_i=\ee^{-a_i}e_i ,
\]
using $A_i,B_i$ from \S\ref{ann:levels}. In particular $E_0=e_0$
is unit in this subsection. Denote the stopping date by $N$.
For a fixed large constant $H_1'$ we have up to and including
that date
\begin{equation}\label{ann:outside}
 \begin{gathered}
  0\le P_i\le R'+H_1',\qquad
  a_i\ge\max(.17P_i,1.8P_i-.8R')-H_1',\qquad
  a_N\ge R'-H_1',\\
  i\le H_1'(2+P_i)^2,\qquad
  \ee^{a_i}\le\norm{T_{0i}},\qquad
  \norm{T_{ki}}\le H_1'(1+i)\exp(b_i-a_k)\quad(k\le i).
 \end{gathered}
\end{equation}
Indeed these follow from \eqref{ann:record}--\eqref{ann:delay}
and \eqref{ann:triangle}. The same assertions hold for any
available sample begun a bounded number of dates before or after
its own exterior, with $a_i$ measured from the new start and
the old $P$ read at the corresponding date, using $P_0$ before
the old start. This only enlarges $H_1'$ by a fixed amount.
Some convenient consequences of the two lower bounds are
\begin{equation}\label{ann:outside-cap}
 \begin{aligned}
 b_i&\le R'+O(1),&2b_i-a_i&\le1.73R'+O(1),\\
 b_i-2a_i&\le.8R'+O(1),&a_i&\ge9b_i-8R'-O(1).
 \end{aligned}
\end{equation}

Write $\mathcal J$ for the positive quarter turn. For displacement
$\zeta'$ from the central site at the unshifted exterior define
the affine vector field $\mathcal F$ by
\begin{equation}\label{ann:field}
 \begin{aligned}
 L_i^*(\zeta')&=[E_{i+1},\diff^2L_-(z_i)(T_{0i}\zeta',E_i)],\\
 \mathcal F(\zeta')&=e_0-\Big(\sum_{0\le i<N} L_i^*(\zeta')\Big)
                                   \mathcal J e_0 .
 \end{aligned}
\end{equation}
We prove a uniform bound for $\diff\mathcal F$, with the part
beyond any fixed date $k$ bounded by $C_4/(1+k)$ eventually.
Also $\sum_{i\le N}\norm{E_i}$ is bounded, directly by
\eqref{ann:outside}. The main use of the field will be this
comparison. Let a second available sample, denoted by primes,
start at the same date, within bounded time of its own exterior,
and allow a horizontal integral translation. If
\begin{equation}\label{ann:fine-displacement}
 \norm{z'_0-z_0}\le\delta',\qquad
      \exp(-1.999R')\le\delta'\le[-1.99]_{R'},
\end{equation}
then
\begin{equation}\label{ann:fine-angle}
                     [\mathcal F(z'_0-z_0),e'_0]=o(\delta').
\end{equation}
The initial vectors may even have opposite orientations. The
bound on the linear part and \eqref{ann:fine-angle} require
control of \emph{blocks} of terms in \eqref{ann:field}.

\paragraph{The blocks.}
On the first path take $M$ tending to infinity sufficiently
slowly that $4M\le R$ in \eqref{ann:record}, $M<.97R'$.
Cut at all dates with $P_i\le M$, with $P_i\ge.97R'$, or
with $P_i-2\le a_i$. This includes both ends. From a cut of
either of the first two kinds the next step ends at a cut,
since any increase of $P$ gives a record and $0\le A_0\le2$.
At those starts
\[
                       a_i\ge.667P_i-O(1).
\]
For the initial range this uses the sharper part of
\eqref{ann:record}, and for the final range use
\eqref{ann:outside}. On any other block $[k,l]$ write
$w=P_k>M$. Then
\[
      P_l\le w+2,\qquad a_k,a_l\ge w-2 .
\]
The differential of $\Phi=L_-^{l-k}$ satisfies
\begin{equation}\label{ann:window}
 \begin{aligned}
 \norm{\diff^2\Phi(z_k)}&\le\ee^{.999w},\\
 \norm{\diff\Phi(z_k+\zeta')-\diff\Phi(z_k)}
        &\le\ee^{.999w}\norm{\zeta'}\qquad
                          (\norm{\zeta'}\le\ee^{-.9989w}).
 \end{aligned}
\end{equation}
In fact \eqref{ann:outside} gives prefix norms bounded by
$\exp(.8301w)$ and the final norm by $\exp(.0001w)$ for large
$M$. Apply the disk test at $1.66w$, using
\eqref{ann:delay} for both the distance to the original exterior
and the length. This is allowed since
$.8301<.5005\cdot1.66$ and
$.8301+1.66\gamma<.9989$. The small \emph{final} norm gives
\eqref{ann:window}.

For every block the chain rule and determinant one give
\[
     \sum_{k\le i<l}L_i^*(\zeta')
       =[E_l,\diff^2(L_-^{l-k})(z_k)(T_{0k}\zeta',E_k)] .
\]
For a single step in the initial or final range, the exponent
in the bound for this functional is at most
$b_k-a_l-a_k\le-.001P_k+O(1)$. For the other blocks use
$b_k-a_l-a_k+.999P_k\le-.001P_k+O(1)$. Including the polynomial
factor from \eqref{ann:outside}, each block costs at most
\[
            C_4 w_k',\qquad w_k'=\frac1{1+k}-\frac1{2+k},
\]
since $k\le H_1'(2+P_k)^2$. Summation gives the asserted
bounds at every cut, hence eventually at any fixed date.

\paragraph{Two nearby exterior paths.}
Put $n'=\min(N,N')$, $G_i=H_1'(1+i)\exp b_i$. We first check
\begin{equation}\label{ann:two-paths}
         \norm{z'_i-z_i}\le2G_i\delta',\qquad
         \norm{T'_{0i}}\le2G_i\qquad(i\le n')
\end{equation}
and the interchanged bounds. For the first, expand by variation
of constants from date zero, bounding each quadratic error at
$k<i$ by $C_5(2G_k\delta')^2$. From \eqref{ann:outside} and
\eqref{ann:outside-cap},
\[
 \norm{T_{k+1,i}}G_k^2/G_i
    \le\operatorname{poly}(R')\exp(2b_k-a_k)
    \le\operatorname{poly}(R')\exp(1.73R').
\]
As there are $O((1+R')^2)$ terms, the total is $o(G_i\delta')$.
For the differential use the error
$(\diff L_-(z'_k)-\diff L_-(z_k))T'_{0k}$ at each step and
the same induction. If $n'=N'$ then
$\ee^{R'-H_1'}\le\norm{T'_{0n'}}\le2G_{n'}$, so
$b_{n'}\ge R'-O(\log R')$. By \eqref{ann:outside-cap},
$a_{n'}\ge R'-O(\log R')$. The interchanged argument applies
when $n'=N$. In particular $n'$ is a cut on the first path and
\begin{equation}\label{ann:terminal-angle}
   \norm{E_{n'}}\norm{E'_{n'}}\le
             \delta_{\rm end}=\operatorname{poly}(R')\ee^{-2R'}.
\end{equation}

Let $L_0'\ge1$ be the smallest constant such that
$\norm{E'_k}\le L_0'\exp(-a_k)$ at all cuts up to $n'$ with
$P_k<.97R'$. We will see that $L_0'\le2$. For successive cuts
in $[0,n']$ we have
\begin{equation}\label{ann:transfer-cost}
        \norm{E_l}\norm{(T'_{kl}-T_{kl})E'_k}
                   \le C_6 L_0'\delta' w'_k.
\end{equation}
Indeed in the initial range use \eqref{ann:two-paths} and the
one-step bound. On the intermediate blocks,
$b_k\le P_k+2$ and $P_k<.97R'$, so
$2G_k\delta'\le\ee^{-.9989P_k}$ for large $R'$. Apply
\eqref{ann:window} and use exactly the preceding exponent
calculation for \eqref{ann:field}. In the final range the
one-step exponent is now
\[
       \min(b_k,b'_k)-a_{k+1}-a'_k
                           \le-.0005P_k+O(1).
\]
For example, $a_{k+1}\ge .946R'-O(1)$ and
$a'_k\ge(.17/1.83)b'_k-O(1)$. Use $b_k\le R'+O(1)$.

The left side of \eqref{ann:transfer-cost} bounds the absolute
change of $[E_k,E'_k]$ in the block. Summing to $n'$ shows that
$|[e_0,e'_0]|\le\delta_{\rm end}+C_6 L_0'\delta'$.
Summing the vector errors up to an earlier cut $i$ with
$P_i<.97R'$ gives
\[
                  \norm{E'_i-T_{0i}e'_0}\le G_i C_6 L_0'\delta'
\]
because $\norm{T_{li}}\le G_i\norm{E_l}$. Split $e'_0$ in
the orthonormal frame of $e_0$. We obtain
\[
 \norm{E'_i}\le\ee^{-a_i}+G_i(\delta_{\rm end}+2C_6 L_0'\delta')
                        \le(1+L_0'/2)\ee^{-a_i},
\]
using $b_i+a_i=2P_i<1.94R'$. Minimality gives $L_0'\le2$.

Finally, at each fixed date $i$ the one-step change of
$[E_i,E'_i]$ is
\[
 [E_{i+1},(\diff L_-(z'_i)-\diff L_-(z_i))E'_i]
       =\langle e_0,e'_0\rangle L_i^*(z'_0-z_0)+O_i((\delta')^2).
\]
Use Taylor expansion and the initial angle bound just proved,
since $\delta_{\rm end}=o(\delta')$. Beyond a fixed cut $k$,
both the mixed changes and the linear terms evaluated on the
displacement have total, summed by blocks, at most
$C_7\delta'/(1+k)$. Sum the displayed identity up to $k$, use
\eqref{ann:terminal-angle} and let $k$ tend to infinity after
passing along the sequence. This proves \eqref{ann:fine-angle}
with the sign in \eqref{ann:field}.

\subsection{Going across the lower peak}\label{ann:across}

We will compare two fields at a single entry, on the arc coming
from $P$. The point of this step is to control the other side
using the \emph{same} argument $t$. Write $z_0(t)$ for the
moving valley point from $P$, and let
\[
 \mathscr M_i(t)=\diff F^i(z_0(t)),\qquad
 V_i^P(t)=\mathscr M_i(t)z'_0(t),\qquad
                z'_0(t)=\ee^{-x}\mathcal W_P(t).
\]
As always the notation uses the inverse for negative dates. All
estimates on derivatives along this curve are in the scaled norm
of order eleven. Put
\[
 \begin{gathered}
        h=\kappa\beta,\qquad \varepsilon_b=\varepsilon_0 b,\qquad
        L_*=\min(gx,\chi_0 x-2h),\\
        p(L)=\max\big((1+2\gamma)\beta-x-(2+2\gamma)h,-L\big)
                                  +.001\beta,\qquad
        r(L)=\exp(-p(L)).
 \end{gathered}
\]
In this subsection $h$ is a height. We will use $0\le L\le L_*$.
Some consequences of \eqref{ann:cell}, \eqref{ann:caps} and
\eqref{ann:chi} are
\begin{equation}\label{ann:extension}
 \begin{gathered}
 h\le.22b,\quad 2h\le\eta\beta,\quad x+5.5h\le1.98b,\quad
 qc b+(5+q-2.5\gamma)h\le.998 b,\\
 L_*\ge0,\qquad L_*\ge .13x-.2\xi\beta,\qquad p(0)\le1.96 R_x .
 \end{gathered}
\end{equation}
For the first line use $\xi\le.82\theta+.0007$ and
$.932c+1.85\theta<1.247$. For the second use $\chi_0v_->\eta$ and
$(\chi_0-.13)v_-\ge2\kappa-.2\xi=.454\xi$. Indeed the first
branch of $v_-$ gives a lower bound $.1277-.0097c$ on the
left, sufficient for $\xi\le.25$. For $\xi>.25$ use the
second branch, giving $.0121-.0879c+.8829\xi$, and $c<1.34$.
For $p(0)$ use $n\ge(1.446-\theta)\beta$ and both caps.
In particular all the arguments \eqref{ann:tiny} with their
doubles fit in $r(0)$. We record
\begin{equation}\label{ann:penalty}
 \begin{aligned}
        p(L)+L&\ge900\varepsilon_b,\\
        p(L)+x&\ge(1+2\gamma)b-(2+2\gamma)h+890\varepsilon_b .
 \end{aligned}
\end{equation}
The allowances use $0\le b-\beta<1/d_0$.

\paragraph{The entrance and exit.}
On each descent from $Q$ take a record of height in $[h,h+2]$
just before the height reaches $h$ or less, using the endpoint
if appropriate. Call the one on the valley side $i_-$ and
that on the exterior side $i_+$. Read from the valley to $i_-$,
across $Q$ to $i_+$, then on to $o_Q=o_Q(x)$. We give the
estimates allowing the restart from $i_+$. Figure~\ref{ann:arms-fig}
illustrates the order of the dates when $P$ is on the left.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.94cm,y=.68cm,>=Latex,font=\small]
  \draw[ink!50,->] (-.45,-3.9) -- (-.45,4.22)
                     node[above,ink] {height};
  \draw[ink!45,densely dotted] (-.45,-3.3) -- (13.35,-3.3);
  \node[left,ink] at (-.45,-3.3) {$-n$};
  \draw[teal] (-.45,-1.98) -- (13.35,-1.98);
  \node[left,teal] at (-.45,-1.98) {$-x$};
  \draw[teal,dashed] (-.45,-1.27) -- (13.35,-1.27);
  \node[left,teal] at (-.45,-1.27) {$-X$};
  \draw[ink!45] (-.45,0) -- (13.35,0);
  \node[left,ink] at (-.45,0) {$0$};
  \draw[rust,dashed] (6.9,.58) -- (11.25,.58);
  \node[right,rust] at (11.25,.58) {$h=\kappa\beta$};
  \draw[ink!50,densely dotted] (-.45,2.55) -- (9.05,2.55);
  \node[left,ink] at (-.45,2.55) {$b$};
  \draw[ink,line width=.9pt,line cap=round,line join=round]
    (0,-3.68)--(.48,-2.99)--(.87,-3.13)--(1.40,-2.18)
    --(1.93,-1.04)--(2.16,-.14)--(2.37,-.32)--(2.84,1.36)
    --(3.52,3.68)--(4.04,2.78)--(4.24,2.97)--(4.65,1.6)
    --(5.13,1.22)--(5.51,1.46)--(6.52,0);
  \draw[teal,line width=1.25pt,line cap=round,line join=round]
    (6.52,0)--(7.1,.29)--(7.45,.21)--(7.76,.75)
    --(8.45,1.85)--(8.67,1.67)--(9.05,2.55)--(9.45,1.52)
    --(9.77,1.7)--(10.18,.71)--(10.76,-.33)--(10.93,-.19)
    --(11.18,-1.11)--(11.8,-2.18);
  \draw[ink,line width=.9pt,line cap=round,line join=round]
    (11.8,-2.18)--(12.24,-2.9)--(12.69,-2.78)--(13.15,-3.64);
  \fill[ink] (3.52,3.68) circle (1.7pt) node[above] {$P$};
  \fill[ink] (6.52,0) circle (1.7pt) node[below] {valley};
  \fill[teal] (9.05,2.55) circle (1.7pt) node[above] {$Q$};
  \fill[rust] (7.76,.75) circle (2pt) node[above left] {$i_-$};
  \fill[rust] (10.18,.71) circle (2pt) node[above right] {$i_+$};
  \fill[ink] (1.4,-2.18) circle (1.8pt) node[below right] {$o_P$};
  \fill[ink] (11.8,-2.18) circle (1.8pt) node[below left] {$o_Q$};
  \draw[teal,->] (6.52,-.91) -- (10.97,-.91);
  \draw[ink,<->] (4.7,-1.98) -- (4.7,-3.3);
  \node[right,ink] at (4.7,-2.64) {$R_x$};
\end{tikzpicture}
\caption{A reading across $Q$. The entrance and exit are records
on the two descents from $Q$. Along the highlighted piece one
follows the variation started at $P$ through the valley and
as far as $o_Q$. The levels $-x$ and $-X$ are drawn farther
apart for visibility.}
\label{ann:arms-fig}
\end{figure}

On the first piece heights are nonnegative and at most
$m+2\varepsilon_b$, where $m=qcb+(1+q)h$, by the early rebound
estimate through $i_-$. By \eqref{ann:weighted} the maximum
of prefix norms is bounded by $\exp(m+4\varepsilon_b)$, and
the last norm by $\exp(h+6\varepsilon_b)$. Use the disk at
$2b-4.5h$. Indeed \eqref{ann:extension} bounds $m$ by
$.998b-(4-2.5\gamma)h$, and the depth at the start is within
the required range. The count bound for the whole half is
$O_C(b^{5/4})$. Across the next piece the heights are in $[h,b]$,
so the prefix bound is $\exp(b-h+6\varepsilon_b)$ and the last
norm is at most $\exp(10\varepsilon_b)$. Take its disk at
$2(b-h)$, using $x+h+2\le2(b-h)$.

We claim that, at radius $r(L)$,
\begin{align}
 \norm{\mathscr M_{i_+}(0)}&\le\exp(h+16\varepsilon_b),&
 \norm{V_{i_+}^P(0)}&\le\exp(-x-h+22\varepsilon_b),
                                            \label{ann:exit}\\
 \norm{F^{i_+}(z_0(\cdot))-z_{i_+}}_{12,r(L)}
           &\le\exp(-x-h+L-850\varepsilon_b).
                                            \nonumber
\end{align}
The variations of the first two functions, subtracting their
central values in scaled norm, are bounded by their displayed
bounds times $\exp(-820\varepsilon_b)$.

Indeed $\norm{z'_0}_{11,r(L)}\le\exp(-x+5\varepsilon_b)$.
The variation from the central velocity is bounded by
$\exp(-x-2h-900\varepsilon_b)$, using the vanishing of the
scaled fluctuation at zero on the radius $\exp(\chi_0 x)$
and \eqref{ann:penalty}. Integration gives a displacement bounded
by $r(L)\exp(-x+5\varepsilon_b)$. The ratio to the first disk
radius is bounded by
\[
 \exp\big(-p(L)-x+m+\gamma(2b-4.5h)+9\varepsilon_b\big)
                    \le\exp(-2h-840\varepsilon_b).
\]
Thus the first differential changes by at most its central
bound times $\exp(-2h-838\varepsilon_b)$. Here the extra factor
$\exp(-2h)$ is important, since at the central point
\[
 V_{i_-}^P(0)=\ee^{-x}\big(T_{0i_-}W_Q+
                            [W_P,W_Q]T_{0i_-}e_0\big).
\]
The first vector in parentheses is bounded by
$\exp(-h+6\varepsilon_b)$ by transport from $Q$. For the second
use \eqref{ann:opening}, giving $|[W_P,W_Q]|\le
\exp(-2h+6\varepsilon_b)$ also when $h=0$, by the polynomial
bound on the columns. Thus the velocity bound at $i_-$ is
$\exp(-x-h+12\varepsilon_b)$ and its variation at most that
bound times $\exp(-830\varepsilon_b)$. Integrate this velocity.
The ratio of the resulting displacement to the second disk radius
is at most
\[
           \exp(-p(L)-x-h+(1+2\gamma)(b-h)+19\varepsilon_b)
                           \le\exp(-840\varepsilon_b).
\]
Applying \eqref{ann:composition} once more gives \eqref{ann:exit}
and the claimed variations. The differential from $i_-$ to $Q$
on this arc has the same relative variation bound with central
bound $\exp(b-h+6\varepsilon_b)$. Its inverse is the adjugate.

\paragraph{Descent after the exit.}
Use now a full disk at $i_+$ of radius
\[
                        r_+=\exp(-x-h+L-850\varepsilon_b).
\]
For a record $i$ after the exit of depth $w_i=x+h_i\ge W$,
provided $L\le g w_i$, we have
\begin{equation}\label{ann:carry}
 \left\| T_{ik}\big(\diff F^{i-i_+}(z_{i_+}+\cdot)
                   -T_{i_+i}\big)\right\|_{11,r_+}
      \le (1+|i-i_+|)\exp(h-h_k-400\varepsilon_b)
\end{equation}
for every later record $k$ down to and including $o_Q$.
We include $k=i$. For $L=0$ the assertion holds all the way
to $i=o_Q$.

Here is the induction. The central transfers between these
records are bounded by $\exp(h_i-h_k+6\varepsilon_b)$ by
\eqref{ann:weighted}, with $h_{i_+}\le h+2$. The number of
dates on the whole half is at most $\exp(\varepsilon_b)$.
Thus on reaching $i$ the displacement norm is bounded by
$\exp(-w_i+L-830\varepsilon_b)$. On a block $i$ to $j$
of bounded drop, with $L\le g w_i$, this is at most
$\exp(-800\varepsilon_b)$ times the disk radius at $\alpha w_i$
since $g+q+\gamma\alpha+\varepsilon_0<1$. By
\eqref{ann:composition} the change of the block differential is
at most $\exp(-700\varepsilon_b)$, using the polynomial bound
for its central norm. The new error, multiplied on the right
by the entire incoming differential and on the left by $T_{jk}$,
is at most $\exp(h-h_k-400\varepsilon_b)$. Add this to the
previous propagated error. This proves \eqref{ann:carry} by the
backwards choice of blocks. The same argument from the record at
depth $[W,W+2]$ uses bounded length and the unit displacement disk
when $L=0$. At each step the arc stays in the allowed strips.
Notice that for $L\le g w_i$ the estimate on \emph{one more}
block holds on this radius even if $L>g w_j$.

Substitute the exit motion from \eqref{ann:exit}. For every
record reached in this way, including the end of that one
additional block, we have at radius $r(L)$
\begin{align}
 \norm{\mathscr M_{i_+\!,i}(0)}&\le\exp(h-h_i+10\varepsilon_b),
     &\norm{V_i^P(0)}&\le\exp(-w_i+32\varepsilon_b).
                                               \label{ann:pivot-speed}
\end{align}
We use the two-index notation for a transfer along the moving
orbit. The variations are bounded by these right sides times
$\exp(-390\varepsilon_b)$, by multiplication and
\eqref{ann:carry}. At $o_Q$, for $L=0$, the central velocity
even has a fixed bound. Use the same decomposition as at
$i_-$, with $T_{0o_Q}W_Q$ giving the ordinary $Q$ velocity
after multiplication by $\ee^{-x}$, and the extra term bounded
by $\operatorname{poly}(x)\exp(-2x)$. Thus
\begin{equation}\label{ann:other-speed}
 \begin{gathered}
   \norm{V_{o_Q}^P}_{11,r(0)}\le C_8,\qquad
   \norm{V_{o_Q}^P-V_{o_Q}^P(0)}_{11,r(0)}
                              \le\exp(-350\varepsilon_b),\\
   \norm{\mathscr M_{Q,o_Q}-T_{Q,o_Q}}_{11,r(0)}
                              \le\exp(b+x-350\varepsilon_b).
 \end{gathered}
\end{equation}
For the last inequality multiply the differential from $i_+$ to
$o_Q$ by that from $i_-$ to $i_+$ and the adjugate of the one
from $i_-$ to $Q$, so that the two height factors cancel.

In particular at an argument \eqref{ann:tiny}, both exteriors
of the moving orbit are within $C_9|t|$ of the original sites.
The common shift is exact from $P$, so this orbit is the auxiliary
sample's orbit up to one horizontal integer. Its $Q$ date is the
same. The last bound of \eqref{ann:other-speed}, applied to the
$Q$ velocity at its peak, compares the two central $Q$ velocities
at the first exterior date to within $1/4$ after the direction
ratio. The first has norm at least one. If the second exterior
comes later, the same large speed argument as for
\eqref{ann:dates} bounds the intervening time. In the opposite
order repeat the calculation starting from the auxiliary sample,
using the reverse shift of size at most $2|t|$. All crossing
estimates used for this step hold for available samples, without
needing their own auxiliary samples. This proves \eqref{ann:dates}
at both exteriors for these arguments.

\subsection{A projective telescope}\label{ann:projective}

On the narrow interval $|t|\le r(0)$ of the preceding subsection
denote the displacement of the moving orbit at $o_J$ by $\zeta_J(t)$,
and the exterior field \eqref{ann:field} evaluated there by $F_J(t)$.
Put
\begin{align}
 d_J(t)&=[F_J(t),V_{o_J}^P(t)],\qquad
 C_J(t)=\ee^{-x}\mathscr M_{o_J}(t)^{-1}F_J(t)/d_J(t),\nonumber\\
 m(t)&=\ee^{2x}[C_Q(t),C_P(t)].                 \label{ann:mismatch}
\end{align}
Then $[C_J,\mathcal W_P]=1$, $C_J(0)=e_0$ and $m(0)=0$.
Both $d_J$ equal $\exp(-x-h_{o_J})\ge1$ at zero. They stay
above $1/2$ on this interval, and $F_J,d_J^{-1}$ have bounded
scaled norms through order eleven. For $P$ this follows from
the bounded exterior estimates on $[-4,4]$ and shrinking to
$r(0)$. For $Q$ use \eqref{ann:other-speed}, the integrated
displacement bound and the uniform linear parts in
\eqref{ann:field}.

At each argument of \eqref{ann:tiny} we have
\begin{equation}\label{ann:mismatch-small}
                                m(t)/t\longrightarrow0 .
\end{equation}
Indeed the displacement at each exterior is $O(|t|)$ and
\eqref{ann:fine-angle} applies by the last paragraph of
\S\ref{ann:across}. Pair $C_J(t)$ with the auxiliary sample's
$e_0'$ and transport to $o_J$. This gives
\[
 \ee^{2x}|[C_J(t),e'_0]|
    =\ee^{x+h'_{o_J}} |[F_J(t),e'_{o_J}]|/|d_J(t)|=o(|t|)
\]
by \eqref{ann:dates}. Now $[e'_0,\mathcal W_P(t)]$ is the
positive direction ratio at $P$, tending to one. The identity
$[a,b][c,d]=[a,c][b,d]-[a,d][b,c]$ proves
\eqref{ann:mismatch-small}.

We prove
\begin{equation}\label{ann:mismatch-goal}
                               m'(0)\longrightarrow0 .
\end{equation}
For this we need the degree ten Taylor error divided by $|t|$
to tend to zero at \eqref{ann:tiny}. The crude estimate
for the $Q$ term on the narrow interval would cost a factor
$\exp(2x+2h)$ before Taylor expansion, even when the crossing
allows a much larger radius. To use the gain we decompose the
projective coordinate \emph{before} taking the Taylor remainder.

Transport on the $P$ arm gives
\[
 m(t)=\ee^{2x}[C_Q(t),\delta(t)^{-1}e_0]
          +[D_{o_P}(t),F_P(t)/d_P(t)]+S_{o_P0}(t),
                 \qquad \delta=[e_0,\mathcal W_P(t)] .
\]
The second term has bounded scaled norm on $r(0)$, and
$S_{o_P0}$ has bounded eleventh derivative there by
\eqref{ann:arm-rest}. To handle the first term use records
$i$ from $i_+$ to $o_Q$. At these records write
\[
  X_i(t)=\mathscr M_i(t)e_0,\quad Y_i(t)=V_i^P(t),\quad
  E_i=\exp(x+h_i)e_i,\quad b_i(t)=[E_i,Y_i(t)] .
\]
The central value of $b_i$ is one. It and $\delta$ have reciprocal
norms at most $\exp(200\varepsilon_b)$ on each applicable radius
of \eqref{ann:pivot-speed}, by that estimate and the entrance
calculation. Form the scalar
\[
                    L_i(t)=\frac{\ee^x}{\delta(t)}
                                 \frac{[E_i,X_i(t)]}{b_i(t)}.
\]
For the last term $L_{o_Q}$ in this construction only, use
$F_Q(t)$ in place of $E_{o_Q}$, so $b_{o_Q}=d_Q$. This makes
$L_{o_Q}=\ee^{2x}[C_Q,\delta^{-1}e_0]$. Since
$(\ee^x/\delta)[X_i,Y_i]=1$ and the moving transfers have
determinant one, consecutive records satisfy
\begin{equation}\label{ann:plucker}
             L_j-L_i=\frac{[E_j,\mathscr M_{i,j} E_i]}
                                   {b_i b_j}
\end{equation}
with the same final convention. This equality holds on the common
interval. Each right side separately has an extension to the
radius allowed for its starting depth. Thus the long product
from the valley has disappeared from the numerator.

Take a chain of bounded drops down to the terminal record at
depth $[W,W+2]$, followed by the last piece. Set
\[
       L(w)=\min(L_*,gw),\qquad
                      \mathfrak b=10\cdot1.995R_x-.010\beta
\]
for use in estimating the Taylor errors. The initial
term at $i_+$ has norm in order eleven at radius $r(L_*)$ at most
$\exp(2x+2h+500\varepsilon_b)$, by \eqref{ann:exit}. A nonfinal
step \eqref{ann:plucker} beginning at depth $w$ has norm at most
$\exp(2w+500\varepsilon_b)$ at radius $r(L(w))$. Indeed
$\norm{E_i},\norm{E_j}\le\ee^w$, the local transfer is bounded
there by $\exp(3\varepsilon_b)$ in scaled norm by the bounded
drop and \eqref{ann:carry}, and the two denominators were
estimated just above. We have used the one extra block at this
radius. At the terminal step use $r(0)$ and the bound
$\exp(W+500\varepsilon_b)$, since the remaining transfer has
bounded length.

The numerical point is
\begin{align}
 2x+2h+11p(L_*)&\le10\cdot1.995R_x-.016\beta,\nonumber\\
 2w+500\varepsilon_b+11p(L(w))&\le \mathfrak b,
      \qquad 501\varepsilon_b+11p(0)\le \mathfrak b .
                                                  \label{ann:taylor-budget}
\end{align}
For the first inequality take the two branches of $p$. On the
branch $(1+2\gamma)\beta-x-(2+2\gamma)h$ it suffices that
\[
      10.95v_++19.95\theta-22.00244\kappa
                  \le 19.95\cdot1.446-13.02944 .
\]
Use the second cap of \eqref{ann:caps}. On the branch $-L_*$
use $L_*\ge.13x-.2\xi\beta$ to reduce to
\[
           20.52v_++19.95\theta+2.854\xi
                         \le19.95\cdot1.446-.027 ,
\]
which follows from the first cap. For the next estimate use
$w\le x+h+2$ unless the new maximum in $p(L(w))$ comes from
$-gw$, in which case $2-11g<0$ suffices. For the last inequality
use the first bound again or $R_x\ge.045\beta$.
In particular negative values of $p(L)$ are essential to the
first estimate.

Taylor expansion of each term on its own radius now costs at
most $|t|^{11}\exp(\mathfrak b)$ on the common interval, by
\eqref{ann:taylor-budget} and $W\le\varepsilon_b$ eventually.
There are at most $\exp(\varepsilon_b)$ terms for the descent.
Including the two other terms of $m$ gives
\[
             |m(t)-T_{10}m(t)|\le
                 |t|^{11}\exp(\mathfrak b+3\varepsilon_b).
\]
For $0<|t|\le\exp(-1.995R_x)$ the quotient of this error by
$|t|$ is at most $\exp(-.004x)$. Thus
$(T_{10}m)(t_i)/t_i\to0$ at the ten nodes \eqref{ann:tiny}.
The quotient is a polynomial of degree at most nine. Its
Lagrange basis functions at zero have absolute values at most
$2^9$, since $|t_j|/|t_i-t_j|\le2$ for every pair. Its constant
coefficient tends to zero, proving \eqref{ann:mismatch-goal}.

\paragraph{The resulting spatial derivatives.}
Fix a unit vector $u$ with $\langle u,e_0\rangle$ tending to one.
For a valley displacement $z$ near zero, pull the affine exterior
field at the displaced endpoint back by the differential from
the valley. More explicitly, set
\[
 \begin{aligned}
 M_J(z)&=\diff F^{o_J}(z_0+z),\\
 B_J(z)&=\ee^{-x}M_J(z)^{-1}\mathcal F_J
                         (F^{o_J}(z_0+z)-z_{o_J}),\\
 \operatorname{sl}_u(v)&=[u,v]/\langle u,v\rangle,\qquad
       \Psi_J(z)=\ee^{2x}\operatorname{sl}_u(B_J(z)).
 \end{aligned}
\]
Thus $B_J(0)=\exp(-x-h_{o_J})e_0$. The two potentials have
the same value $\ee^{2x}\operatorname{sl}_u(e_0)$ at zero, and
\begin{equation}\label{ann:primary-jet}
          (\diff\Psi_P(0)-\diff\Psi_Q(0))(\ee^{-x}W_P)=o(1).
\end{equation}
Indeed on the germ of the arc $z_0(t)-z_0$ the potentials equal
$\ee^{2x}\operatorname{sl}_u(C_J(t))$. The derivative of the
slope along $v$ is $[v,v']/\langle u,v\rangle^2$, so the
left side of \eqref{ann:primary-jet} times
$\langle u,e_0\rangle^2$ is $m'(0)$.

We record also the tolerance for the $Q$ field. On a physical
ball of radius $\exp(-6d_0)$ at the valley, \eqref{ann:disk}
at $2b$ applies up to $i_+$ by \eqref{ann:weighted}, since the
minimum height is zero and the maximum at most $b$. The final
central norm is at most $\exp(h+7\varepsilon_b)$. Its displacement
therefore fits the full disk of \eqref{ann:carry} for $L=0$,
using $x\le2.8d_0$, $h\le.44d_0$. The scaled order eleven
bound for $M_Q$ on the ball is at most
$\exp(x+2h+26\varepsilon_b)$ by composition. The displacement
at $o_Q$ has scaled order two norm at most one. It follows
that $B_Q$ has scaled order two norm at most $\exp(6d_0)$.
On the smaller radius $\exp(-30d_0)$ its change from the center
has scaled norm at most $1/4$. The reciprocal rule then gives
\[
               \norm{\Psi_Q}_{2,\exp(-30d_0)}\le\exp(7d_0).
\]
In particular for $|z|\le\exp(-180d_0)$ both the potential
and its differential differ from their central values by at
most $\exp(-112d_0)\le\exp(-40x)$. This use of a spatial ball
is separate from the larger directional intervals in
\eqref{ann:plucker}.

\subsection{Putting the arms in one chart}\label{ann:common}

Return to the whole marked square. Use its corner $(0,0)$
to fix the unit $u=e_0$ and the matrix $U=(W_P,W_Q)$, with
signed determinant $\sigma_U$. These symbols refer only to the
corner, whereas local vectors such as $\mathcal N$ refer to the
specified anchor. Put the valley of the corner at the origin
and use the chart
\[
                         z\longmapsto U^{-1}\ee^x z
\]
for physical displacements there. Use the close horizontal lifts
for all sites and denote their chart positions by $y_{ij}$.
Write $\mathbf p=(1,0)$, $\mathbf q=(0,1)$ in this chart and
$\mathbf j=\mathbf p$ or $\mathbf q$ according as the line is
a row or a column.

On each line let $y_a$ be the chart position of its anchor and
$Y(t)$ the chart position of its moving valley. Thus
$Y(0)=y_a$ and $Y'(t)=U^{-1}\mathcal W(t)$. Here we use
the arm of the appropriate peak of the anchor in each case.
Let $\widehat Y$ be the primitive with the same initial value
and derivative $U^{-1}\widehat{\mathcal W}$. Then for any
fixed order $m''$,
\begin{align}
 \norm{\widehat Y-y_a-t\mathbf j}_{m'',\mathcal R}
          &\le[-\varepsilon_0]_x,\qquad
 \norm{Y-\widehat Y}_{1,4}\le[-2-5\varepsilon_0]_x .
                                               \label{ann:chart-arc}
\end{align}
Indeed $\norm{U^{-1}}\le[\lambda_0]_x$. At the center of any
site the appropriate column in the corner chart is within
$[-2\varepsilon_0]_x$ of $\mathbf j$. For the transverse
component divide \eqref{ann:tilt} by $|\sigma_U|$ and use
\eqref{ann:opening}. For the longitudinal component pair with
$u$, using \eqref{ann:aligned} and $[u,W_P]=[u,W_Q]=1$ at the
corner. For the nonlinear terms and the error integrate
\eqref{ann:models}, using both margins in \eqref{ann:chi}.

Use actual arguments $t$ along the line, differing by $o(1)$ from
the nominal $y=t_j$ or $s_i$. At a site the difference between
$Y(t)$ and $y_{ij}$ is zero on a row and at most $[-60]_x$
on a column, by the physical error $\exp(-180d_0)$ from
\S\ref{ann:arms}. The lifts are consistent, since both valley
positions are close to the corner and the physical displacement
along the arc tends to zero. It follows first along the lines
through the corner, then along the other lines, that
\begin{equation}\label{ann:positions}
                     y_{ij}=(t_j,s_i)+o(1).
\end{equation}

\paragraph{Transport at a test.}
We now specify the motion in Lemma~\ref{ann:panel}. Use the
anchor orbit at the actual argument $t$ with its first and
second derivatives. Write $o$ for the anchor exterior on this
line, $o'$ for that of the tested site. At date $o'$ evaluate
the tested site's field \eqref{ann:field} at the displacement
of this moving orbit from the tested orbit. Divide by the bracket
of the field with the moving velocity and transport the resulting
vector along the moving orbit. This defines $N$ in the lemma.
For differentiation we do this on the germ of the same arc,
keeping the tested site's field and dates fixed.

At $o'$ the displacement is zero or at most $\exp(-180d_0)$
and the bracket differs by $o(1)$ from
$\lambda\exp(-x-h'_{o'})$. Here $\lambda$ is the direction ratio
of \S\ref{ann:arms}. Thus it stays bounded away from zero at
the test. The velocity and its derivative are bounded at $o'$
by \eqref{ann:dates}, and the field and its differential are
bounded by \S\ref{ann:records}. All these bounds hold on
transporting across the bounded interval from $o'$ to $o$.
Consequently $N_o$ and its argument derivative are bounded
at the test. This proves the assertions at relative date zero
in part 1 of the lemma, since pairing gives the lower bounds.
All the stated equations on fixed intervals follow eventually
from \eqref{ann:jets} and equivariance. For the sum of the
backward lengths of the anchor's $E$, use \eqref{ann:outside}
and $x+h_o\le0$.

Define a scalar germ, depending on the test, by
\begin{equation}\label{ann:amplitude}
          a(t)=[D_o(t),N_o(t)]+S_{o b_*}(t)+(1-T_{10})S_{b_*p}(t).
\end{equation}
Here $b_*$ is the terminal record for the anchor and $p$ its
peak on this line. The value and first derivative are bounded
at the test by \eqref{ann:arm-rest}. By transport of
\eqref{ann:adapted}, the scaled transverse vector at the valley
is exactly
\begin{equation}\label{ann:lift}
       \mathcal L(t)=\ee^{-x}N_{\rm valley}(t)
                  =\mathcal N(t)+\ee^{-2x}a(t)\mathcal W(t).
\end{equation}

\paragraph{Potentials on a line.}
Use the tested site's potentials $\Psi_J$ of
\S\ref{ann:projective} with the corner $u$. Write
\[
 \begin{aligned}
 \psi_{ij}&=\Psi_J(0)=\ee^{2x}\operatorname{sl}_u(e_0^{ij}),&
 \qquad G_J(z)&=\diff\Psi_J(z)\circ(\ee^{-x}U),\\
 \Phi(t)&=\ee^{2x}\operatorname{sl}_u(\mathcal N(t)),&
 \widehat\Phi(t)&=\ee^{2x}\operatorname{sl}_u(\widehat{\mathcal N}(t)).
 \end{aligned}
\]
The first two expressions use the site, the last two the anchor
alone. Let $z(t)=\ee^{-x}U(Y(t)-y_{ij})$ be the physical error.
As germs at each test we have
\begin{equation}\label{ann:fraction}
        \Psi_J(z(t))=\Phi(t)+
             \frac{a(t)}
               {\langle u,\mathcal N(t)\rangle
                \langle u,\mathcal L(t)\rangle}.
\end{equation}
In fact the pulled field is a multiple of $\mathcal L(t)$ and
\[
  \operatorname{sl}_u(w)-\operatorname{sl}_u(v)
              =[v,w]/(\langle u,v\rangle\langle u,w\rangle).
\]
Use \eqref{ann:lift} and $[\mathcal N,\mathcal W]=1$.
By \eqref{ann:aligned}, \eqref{ann:models} and the bounded jets
of $a$, the denominator tends to one and its derivative to zero.
Therefore at every actual test
\begin{equation}\label{ann:unadjusted}
       \Phi(t)+a(t)=\psi_{ij}+o(1),\qquad
       \Phi'(t)+a'(t)=G_J(z(t))Y'(t)+o(1).
\end{equation}
We used the spatial tolerance on $Q$ and the exact shift on $P$.
In particular $G_J(z(t))-G_J(0)$ has norm at most $[-40]_x$.

\subsection{One polynomial on the square}\label{ann:subtract}

The numbers $\psi_{ij}$ may be large and the difference
between the actual and nominal grid is only $o(1)$. We must
subtract the same function of \emph{actual} position in both
directions before passing to nominal arguments. We give the
coefficient argument that permits this subtraction.

Take $D_*+1$ rows and $D_*+1$ columns. Interpolate $\psi_{ij}$
on the corresponding positions $y_{ij}$ by
\[
        T_*(z_1,z_2)=\sum_{k,l=0}^{D_*} c_{kl} z_1^k z_2^l .
\]
Its coefficients are bounded by $[2]_x$. Indeed the evaluation
matrix has bounded inverse by \eqref{ann:positions} and the
fixed separations, since the product grid has an invertible
matrix throughout that compact set. We claim the stronger
bounds
\begin{equation}\label{ann:weighted-polynomial}
               |c_{kl}|\le [2-\varepsilon_0\max(k,l)]_x .
\end{equation}

Say the bounds hold at $A'$ if the right side uses $A'$ in
place of $2$. They hold initially at $4$ as
$D_*\varepsilon_0=2$. Assume them at $A'\ge2$. On a selected
row put
\[
              R(t)=\Phi(t)-T_*(Y(t)),\quad
              \widehat R(t)=\widehat\Phi(t)-T_*(\widehat Y(t))
\]
and let $v$ be the second coordinate of $y_a$. We have, through
order $D_*+1$ in the scaled norm at $\mathcal R$,
\begin{align}
 \norm{\widehat R}_{D_*+1,\mathcal R}&\le[A']_x,\nonumber\\
 \norm{\widehat R+T_*(\cdot,v)}_{D_*+1,\mathcal R}
                       &\le[\max(2,A'-\varepsilon_0)]_x,\nonumber\\
 \norm{R-\widehat R}_{1,4}&\le[A'-2-5\varepsilon_0]_x .
                                                   \label{ann:slice}
\end{align}
Indeed $\widehat\Phi$ costs $[2]_x$ by
\eqref{ann:models}, with $C^1$ replacement error
$[-5\varepsilon_0]_x$. The two model coordinates on the row
cost $[\varepsilon_0]_x,[0]_x$. Replacing them by $t,v$
respectively saves $\varepsilon_0$ in any product difference.
For the first coordinate this allows even a bounded constant
offset, and for the second use \eqref{ann:chart-arc}.
The coefficient bound pays for the power of the first coordinate.
The last estimate follows from the same product rule on
$[-4,4]$ using the model errors. The argument for a column
interchanges the variables.

Taylor expansion of $\widehat R$ to degree $D_*$ thus leaves
a $C^1$ error from $R$ at most
$[A'-2-\varepsilon_0]_x$ on $[-4,4]$. By
\eqref{ann:unadjusted}, $R$ is bounded at $D_*+1$ separated
actual arguments on the row, since there the correction in
position is at most $[-60]_x$ and the original coefficients
are bounded by $[2]_x$. Interpolating the Taylor polynomial on
these arguments gives coefficients of order at most
$[\max(0,A'-2-\varepsilon_0)]_x$. The second estimate of
\eqref{ann:slice} now gives
\[
       \left|\sum_l c_{kl}v^l\right|
          \le[\max(2,A'-\varepsilon_0)-k\varepsilon_0]_x ,
\]
since $k\varepsilon_0\le2$. The selected $v$ are separated by
\eqref{ann:positions}. Interpolate in $v$ and repeat with
columns. This improves the bounds to $\max(2,A'-\varepsilon_0)$,
proving \eqref{ann:weighted-polynomial} in a fixed finite number
of steps.

At $A'=2$ the Taylor errors from $R$ tend to zero. Thus, when
$R$ is bounded at $D_*+1$ separated tests on a line, the
coefficients of $T_{D_*}\widehat R$ on the line are bounded.
This proves boundedness at all its tests. Apply this first to
the selected lines. The boundedness transfers at an intersection
from either line to the other by \eqref{ann:unadjusted} and
boundedness of $a$. Hence we obtain polynomials
$p^0=T_{D_*}\widehat R$ with bounded coefficients on every
line, satisfying at all its tests
\begin{align}
 a(t)+p^0(y)&=\psi_{ij}-T_*(y_{ij})+o(1),\nonumber\\
 a'(t)+(p^0)'(y)&=
    \big(G_J(z(t))-\diff T_*(Y(t))\big)Y'(t)+o(1).
                                             \label{ann:adjusted}
\end{align}
Here we can finally use the nominal $y$ in the polynomials.
Both left sides are bounded.

\paragraph{The transverse term.}
Write $S_P,S_Q$ temporarily for the two left sides in the
derivative line of \eqref{ann:adjusted} at one site. There
$Y'_P(t)$ is exactly the direction ratio $\lambda$ times the
site's own $U^{-1}W_P^{ij}$ by the exact major displacement.
As $\lambda\to1$, boundedness and \eqref{ann:primary-jet} give
\[
 S_P=(G_Q(0)-\diff T_*(y_{ij}))\,U^{-1}W_P^{ij}+o(1).
\]
For the rest of this argument $t$ denotes the actual column
test and we put
\[
                    A=G_Q(z(t))-\diff T_*(Y(t)).
\]
We may use $A$ in the preceding equality since both changes of
forms tend to zero. Thus $A$ is bounded on two vectors tending
to $\mathbf p,\mathbf q$ respectively, so is a bounded covector.
In particular $\norm{G_Q(z(t))}\le[2-\varepsilon_0]_x$ by
\eqref{ann:weighted-polynomial} at bounded positions.

For any vector $v$ write
$\mathcal M v=([v,W_Q],[W_P,v])$, using the corner columns.
Thus $U\mathcal M v=\sigma_U v$ and
$\mathcal M\mathcal N(t)\to\mathbf p-\mathbf q$ on the column
by \eqref{ann:models} and \eqref{ann:aligned}. Consequently
\begin{align}
 S_P-S_Q&=H(t)-H_*(t)+o(1),\nonumber\\
 H(t)&=\langle u,\mathcal L(t)\rangle^2
                       G_Q(z(t))\mathcal M\mathcal N(t),\nonumber\\
 H_*(t)&=\langle u,\mathcal N(t)\rangle^2
                       \diff T_*(Y(t))\mathcal M\mathcal N(t).
                                            \label{ann:transverse}
\end{align}
Indeed first use $A\mathcal M\mathcal N(t)$ and multiply by
$\langle u,\mathcal N(t)\rangle^2=1+o(1)$. In the first term
the change of squared projection is at most $[-2]_x$ by
\eqref{ann:lift}, which is sufficient by the improved gradient
bound.

The expression $H_*$ depends on the whole column through its
anchor and the common polynomial alone. Substituting the models
in $H_*$ and keeping the Taylor polynomial of degree $D_*$
leaves an $o(1)$ error at the actual arguments. Indeed the
model is bounded in scaled order $D_*+1$ at $\mathcal R$ by
$[2]_x$, and the substitution error on $[-4,4]$ is at most
$[-5\varepsilon_0]_x$, by the same product estimates as in
\eqref{ann:slice}. A differentiated monomial costs no more
than the original majorant. Denote this column polynomial
by $T_{\rm grad}$. Its individual coefficients need not be
bounded.

\subsection{The mixed derivative and the positive part of the descent}
\label{ann:cubic}

We show that $H$ in \eqref{ann:transverse} is given up to $o(1)$
by another polynomial on the column. Now always $p=Q$.
For the passage from the anchor exterior $o$ to the valley
along the column arc write $T,H_2$ for the differential and
second differential at the moving exterior point. Put
\[
           D^{\rm e}=\widetilde N_o,\quad Y_*=V_o,\quad
                      B=N_o=D^{\rm e}+aY_* .
\]
We also need the spatial variation of $B$. Bring the tested
site's affine field from $o'$ to $o$ as a vector field on a
neighborhood, dividing by the \emph{fixed} normalizing bracket
at the test. Call its derivative in direction $D^{\rm e}$ at
the moving exterior point $B_1$. This vector is bounded by
\eqref{ann:dates}, bounded second derivatives for a fixed number
of iterates and the bounds for \eqref{ann:field}.

The spatial direction being tested in $H$ is
$\ee^{-x}\sigma_U\mathcal N=\ee^{-2x}\sigma_U T D^{\rm e}$.
Since the spatial field just defined has slope after transport
equal to the required slope, differentiation gives
\[
       H=\ee^{-2x}\sigma_U
           \big([TB,H_2(D^{\rm e},B)]+[B,B_1]\big).
\]
Here $\mathcal L=\ee^{-x}TB$ cancels the denominator in the
slope derivative. For clarity write $D=D^{\rm e}$ in the
next two identities. Differentiating
$[TD,TY_*]=[D,Y_*]$ spatially in direction $D$ yields
$[TY_*,H_2(D,D)]=[TD,H_2(D,Y_*)]$. Also
\[
        \mathcal N'=\ee^{-x}\big(H_2(D,Y_*)+TD'\big),\qquad
                              \mathcal W=\ee^x TY_* .
\]
Using both identities in the expansion in $a$ gives
\begin{align*}
 H-\ee^{-2x}\sigma_U[TD,H_2(D,D)]
   =\sigma_U\Big(&2a\big([\mathcal N,\mathcal N']
                                      -\ee^{-2x}[D,D']\big)\\
      &+a^2\ee^{-2x}\big([\mathcal W,\mathcal N']-[Y_*,D']\big)
                               +\ee^{-2x}[B,B_1]\Big)=o(1).
\end{align*}
For the first term use $\norm{\mathcal N'}\le[-\varepsilon_0]_x$
from \eqref{ann:models}. All the exterior quantities are bounded
and $|\sigma_U|\le[0]_x$. Thus only a cubic expression in the
anchor normal remains.

\paragraph{Addition of cubic expressions.}
For dates $i,j$ on this arm let
\[
       C_{ij}=[\widetilde N_j,
       \diff^2 F^{j-i}(Z_i)(\widetilde N_i,\widetilde N_i)] .
\]
This is additive across intermediate dates by the chain rule,
transport of the normal and determinant one. It changes sign
on reversal. The above leading expression is
$\exp(-2x)\sigma_U C_{o0}$. The term from $o$ to $b_*$ is
bounded at the tests, using bounded length and
\eqref{ann:adapted}. Thus we need polynomial approximations
for $C_{p0}$ and $C_{p b_*}$ on the two descents, with error
of order at most $[1.999]_x$ before multiplying by
$\exp(-2x)\sigma_U$.

We detail the estimates on one descending block of bounded drop
from $i$ to $j$. First allow any offset $Y$ for which this
descent is justified. Write $w=h_i+Y$ and let $U_*$ bound
all depths on it. As a function of the moving argument, the
spatial Hessian $\mathcal B_{ij}$ of the block map satisfies
\begin{equation}\label{ann:block-hessian}
 \norm{\mathcal B_{ij}}_{10,\exp(gw)}\le
     \operatorname{poly}(w)\exp\big(\alpha\gamma w+
                                \min(qw,U_*-w)\big).
\end{equation}
By \eqref{ann:weighted} the final differential has polynomial
size. The prefix norms are at most
$\operatorname{poly}(w)\exp(\min(qw,U_*-w))$ by the rebound
estimate and the upper bound $U_*$.
The disk at $\alpha w$ thus costs one factor of the inverse
radius for the Hessian. For its variations use
\eqref{ann:disk} through the eleventh derivative of the
differential, composing on the fitted parameter interval as
in \eqref{ann:composition}. This is where the order ten in
\eqref{ann:block-hessian} enters.

For a later deep record $c_*$ on the same descent define, for
$l=i,j$,
\[
   D_{c_*,l}^{\rm red}=D_l+
                  (S_{pl}-T_{10}S_{p c_*})V_l .
\]
In the same norm these vectors are bounded by
$\operatorname{poly}(w)\ee^w$. To verify this split the scalar
as $(1-T_{10})S_{pl}-T_{10}S_{l c_*}$. For the part above $l$,
a block at depth $w'\ge w-3$ has Taylor error at radius
$\exp(gw)$ bounded, up to polynomial factors, by
\[
                \exp(2w'+11g(w-w')) .
\]
One can use the chain through $i,j$ so each of these starting
depths is at least $w$. Sum using $11g>2$. For the part below
$l$, a Taylor term of degree $k\le10$ from depth $w'\le w$
costs at most $\operatorname{poly}(w)\exp(2w'+kg(w-w'))$.
Use $10g<2$. Now apply \eqref{ann:deep-shear}. The same
estimates include all the scaled derivatives in question.

\paragraph{Extracting a polynomial on a block.}
Take $Y=x$, $w=h_i+x$, $U_*=b+x$, and let $c_*=b_*$
on the exterior descent or $c_*=0$ on the valley descent.
By \eqref{ann:adapted},
\[
 \widetilde N_l=D_{c_*,l}^{\rm red}+p_{\rm low}(t)V_l,\qquad
 p_{\rm low}=\begin{cases}
       0&\text{on the exterior descent},\\
       T_{10}S_{b_*0}&\text{on the valley descent}.
      \end{cases}
\]
At the actual tests $|p_{\rm low}|\le\exp(2x)$ by
\eqref{ann:normalized}. We keep this polynomial outside the
Taylor expansion of the remaining factors.

If $h_j\le0$ then $w\le x+3$. Use the two vectors
$D_{c_*,l}^{\rm red},\exp(2w)V_l$ with scalar coefficients
$1,\exp(-2w)p_{\rm low}$. The latter polynomial has modulus at most
one at the tests, since it vanishes on the exterior descent
and $w\ge x$ on the valley descent. Expand the three normal
factors of $C_{ij}$ by multilinearity. This gives eight products
of polynomials with functions bounded on the radius $\exp(gw)$
in scaled order ten by
\[
           \operatorname{poly}(b+x)
                     \exp(3w+\alpha\gamma w+\min(qw,U_*-w)).
\]
Keep degree nine of the Taylor expansion of each function.
The degree of each product is at most $3\cdot10+9\le43$.
Since its polynomial factor has modulus at most one at the
tests, the error there has exponential cost at most
\[
             (3+\alpha\gamma+q-10g)w\le 1+1.999x
\]
for large $x$. Indeed the coefficient on the left is less
than $1.998$.

If $h_j>0$, using this last bound for the full depth would
be too costly. Instead put
\[
       Y=cb,\qquad A_*=x-Y,\qquad W_i=h_i+Y=w-A_*,
                    \qquad U_*'=b+Y .
\]
The entire descent to $j$ is at positive height. Thus it passes
all the estimates at the formal offset $Y$ by the early component
and the last observation of \S\ref{ann:levels}. To use this
fact, split off the polynomial from the lower part first.
At offset $x$ the exact new expression is
\[
        \widetilde N_l=D_{j,l}^{\rm red}
                          +(p_{\rm low}-T_{10}S_{j c_*})V_l .
\]
The polynomial in parentheses is bounded at the tests by
$P(w)\exp(2w)$ for a fixed polynomial $P\ge1$, by the lower
shear coefficient bound. Use $P(w)\exp(2w)V_l$ as second vector
and again a polynomial factor of modulus at most one. Rescaling
the argument by $\exp(-A_*)$ in the formal estimates now gives
the radius
\[
                            \exp(A_*+g W_i).
\]
Indeed $D_{j,l}^{\rm red}$ at $x$ equals $\exp(A_*)$ times its
formal version at the rescaled argument, and $V_l$ has the
inverse multiplier. Both vectors therefore cost
$\operatorname{poly}(b+x)\exp w$. The Hessian has the bound
\eqref{ann:block-hessian} with $W_i,U_*'$ as depths. After
Taylor expansion through degree nine the exponent in the error is
\begin{align*}
 3w+\alpha\gamma W_i+\min(qW_i,U_*'-W_i)-10(A_*+g W_i)
       &\le (2+\alpha\gamma-10g)W_i+U_*'-7A_*\\
       &\le (3+\alpha\gamma-10g)(b+cb)-7(x-cb)\\
       &\le 1+1.999x .
\end{align*}
Here $2+\alpha\gamma-10g>0$, $3+\alpha\gamma-10g<1.307$ and
$x\ge(.147+.93c)\beta$, with $0\le b-\beta<1/d_0$.
This explains the first linear lower bound in \eqref{ann:cell}.

There are polynomially many blocks since $b+x=O(x)$ on this
lower arm. Summing gives the claimed $[1.999]_x$ error on each
descent. By subtraction and multiplication by
$\exp(-2x)\sigma_U$ we obtain a column polynomial
$T_{\rm cub}$ of degree at most $43$ with $H(t)=T_{\rm cub}(t)+o(1)$
at every actual test. The passage identity here is used only at
these tests, where the whole moving trace stays in the domain
of the maps.

By \eqref{ann:transverse} the single polynomial
$r_j=T_{\rm cub}-T_{\rm grad}$ of degree at most $D_*$ is bounded
at every actual column test. Interpolating $D_*+1$ of these
separated values gives a uniform coefficient bound, so we can
change to the nominal arguments $s_i$. Together with the value
line of \eqref{ann:adjusted} we have obtained
\begin{equation}\label{ann:contact-at-site}
 \begin{aligned}
   a_P(t^P)+(p_i^0)(t_j)
      &=a_Q(t^Q)+(q_j^0)(s_i)+o(1),\\
   a'_P(t^P)+(p_i^0)'(t_j)
      &=a'_Q(t^Q)+(q_j^0)'(s_i)+r_j(s_i)+o(1).
 \end{aligned}
\end{equation}
Here $t^P,t^Q$ are the actual arguments at the same site and
$p_i^0,q_j^0$ are the line polynomials of \S\ref{ann:subtract}.

\subsection{Proof of the finite tests}\label{ann:completion}

It remains to pass from \eqref{ann:contact-at-site} to the
physical expressions \eqref{ann:traces}. We again use relative
dates, with $0$ at the anchor exterior $o$ and positive dates
inward. When writing a shear we keep its endpoints in the
original dates. Let $l$ be large and fixed. On the exterior
descent from the peak take a record $i_l$ of depth in
$[4l,4l+2]$ before $b_*$. It has relative date $h$ with
$l\le h\le H(1+l)^2$ by the jump bound and
Lemma~\ref{ann:passing}. Indeed the other exterior is farther
away than the latter bound for each fixed $l$ eventually.
At this record \eqref{ann:guard} and its first derivative give
\[
   |[E_h,U_h]-t|+|[E_h,V_h]-1|+|[E_h,W_h]|
                   \le6\exp(-5\varepsilon_0\cdot4l).
\]
This follows also for displacement by integrating the velocity.
The three norms are at most
$\operatorname{poly}(l)\exp(-4l)$ by the bounded-drop estimates.
Changing the actual $t$ to the nominal $y$ in the first bracket
condition adds $o(1)$ for each fixed $l$.

For the backward test put $\Omega_r=[N_r,\partial_t N_r]$,
using the transported field germ for the specified test.
We claim
\begin{equation}\label{ann:turn}
             \norm{N_{-l}}\le H,\qquad |\Omega_{-l}|\le H/l
\end{equation}
eventually for each sufficiently large $l$, with $H$ fixed.
First count $k$ steps outwards from the tested site's exterior
$o'$ and omit the normalizing division in constructing $N$.
For fixed $k$, at the test the resulting vector differs by
$o(1)$ from $E_k$ of \S\ref{ann:records} for that site, by
the error bound of \S\ref{ann:arms} and a bounded number of
iterates. The corresponding velocity differs by $o(1)$ from
$T_{0k}V_{o'}$, with $V_{o'}$ the moving velocity there.
The turn at the initial date is exactly
$-\sum_{i<N}L_i^*(V_{o'})$ by \eqref{ann:field}. At a step
a transported vector $n$ changes its turn by the bracket of
its new value with $\diff^2 L_-(V,n)$, by differentiation of
the transport and preservation of determinant. The turn
after $k$ steps is consequently
\[
                    -\sum_{k\le i<N}L_i^*(V_{o'})+o(1).
\]
Its absolute value is at most $C_{10}/(1+k)+o(1)$ by
\S\ref{ann:records}. The vector itself is bounded uniformly
by \eqref{ann:outside}, up to $o(1)$. Normalizing the vector
multiplies its turn by the square of the normalizing factor.
That factor is bounded. Use \eqref{ann:dates} to take
$k=l+O(1)$, one of finitely many choices at fixed $l$.
This proves \eqref{ann:turn} and finishes \eqref{ann:panel-depth}.

In the inward direction the turn increments are precisely
$B_r^*$, so
\[
       \partial_t C_0=\Omega_{-l}+\sum_{-l\le r<0} B_r^*
                                  -[N_0,\dot D_0+C_0 W_0].
\]
This uses $N_0=D_0+C_0V_0$ and $[N_0,V_0]=1$.
Similarly $S_{o i_l}$ is the sum of the $U_r^*$ up to $h$,
with the indicated derivatives, by \eqref{ann:telescope}.
By \eqref{ann:amplitude} and addition of shears,
\[
       a=C_0+S_{o i_l}+T_{10}S_{i_l b_*}
                              -(1-T_{10})S_{p i_l}.
\]
The last term has $C^1$ norm at most $1/l$ by
\eqref{ann:arm-rest}. The coefficients of $T_{10}S_{i_l b_*}$
are bounded for fixed $l$ by the lower part of the descent.
Thus for the value and derivative of that polynomial we may
replace the actual argument by the nominal one with an $o(1)$
error at fixed $l$. We obtain
\[
 \begin{aligned}
   a(t)&=P_0(h)+(T_{10}S_{i_l b_*})(y)+O_H(1/l),\\
   a'(t)&=P_1(l,h)+(T_{10}S_{i_l b_*})'(y)+O_H(1/l).
 \end{aligned}
\]
Add the displayed polynomial on each line to its $p_i^0$ or
$q_j^0$ in \eqref{ann:contact-at-site}. This proves
\eqref{ann:panel-equations} and completes the proof of
Lemma~\ref{ann:panel}.

\subsection{A limiting square of crossings}\label{ann:law}

Put $m=D_*$ and $n=m+2$. We now choose $n+1$ rows and $n+1$
columns, counting the two anchors. The purpose of the extra test
after $m+1$ is to leave one free interpolation argument on each
side.

Use arrays as in \S\ref{ann:rectangle} of increasing size $M'$
and choose the members of the original sequence so late that
the assertion on bits holds with error tending to zero, for
a number of bits tending to infinity. In particular for each
dyadic cut $a$ the fraction of row positions below $a$ tends
to $a$ in probability, and likewise for columns. Indeed its
mean is $a+o(1)$ and its second moment is $a^2+O(1/M')+o(1)$.

Independently draw $n+1$ row indices and $n+1$ column indices
uniformly with replacement. Accept if all sites at their
intersections are marked. The probability of acceptance is
at least
\begin{equation}\label{ann:accept}
                         \zeta=p_*^{(n+1)^2}>0 .
\end{equation}
With the array and rows fixed take the $(n+1)$st power of
the fraction of columns meeting all the rows in marks.
Average first over the rows by Jensen's inequality. The
average of the fraction itself is the mean of the $(n+1)$st
powers of the marked fractions in individual columns.
Applying Jensen again, and finally averaging over arrays,
gives \eqref{ann:accept}.

Use the first indices as row and column zero. Attach to each
row of the original array its position and the phase and
vector $E_0$ of its $P$ exterior at column zero, and to each
column the analogous data for $Q$ at row zero. Use any fixed
phase and zero vector if necessary off the marked entries.
These data, which we call the row and column marks, take values
in the compact space
\[
       [0,1]\times(\R/2\pi\Z)^2\times\overline{B}(0,1).
\]
The vector here is in physical coordinates. Its length at a
marked exterior is at most one. Record the side of $P$, the
factor $f$, the two anchor positions, and the two empirical
mark distributions $\alpha,\beta'$ on the whole array.
Denote this collection by $h$. Use the compact interval
$[1,2]$ for $f$.

Take weak limits $\xi$ of the unconditioned laws of $h$ and
$\mu$ of the accepted laws of $h$ together with the remaining
$n$ row and $n$ column marks. These limits exist on a common
subsequence by compactness. We have
\begin{equation}\label{ann:dominated}
 \dd\mu\le\zeta^{-1}\dd\xi(h)
             \prod_{i=1}^n\dd\alpha_h(P_i)
             \prod_{j=1}^n\dd\beta'_h(Q_j).
\end{equation}
Here $P_i,Q_j$ temporarily denote marks. Before acceptance
the draws in the two lists are independent given $h$ and have
exactly the indicated product law. This product depends weakly
continuously on $h$, which proves the inequality in the limit.
Under $\xi$ both position marginals are uniform almost surely,
by the cut estimates, or by approximating continuous functions
by step functions on dyadic intervals. Thus $\mu$-almost surely
the positions in each list including its anchor are distinct.
Under $\mu$ all $2n$ phase marginals are absolutely continuous,
by the bound in \S\ref{ann:rectangle} multiplied by $\zeta^{-1}$.

\paragraph{Passage of polynomial equations.}
For nodes $s_i,t_j$, $1\le i,j\le n$, say that two real matrices
$a,b$ admit corrections if
\begin{equation}\label{ann:fit}
      a_{ij}=q_j(s_i)-p_i(t_j),\qquad
      b_{ij}=r_j(s_i)-p_i'(t_j)
\end{equation}
for polynomials of degrees at most $m$. We have absorbed
$q_j'$ into $r_j$. This condition is closed at configurations
with distinct nodes in each list, even as the nodes vary.
For a proof, let $L_k(s)$ be the Lagrange basis for the first
$m+1$ nodes of $s$. Put
\[
                     J(s,t)=\sum_{k=1}^{m+1}L_k(s)p_k(t).
\]
Subtract $J(s_i,\cdot)$ from $p_i$, $J(\cdot,t_j)$ from $q_j$
and $\partial_t J(\cdot,t_j)$ from $r_j$.
This keeps \eqref{ann:fit} and makes the
first $m+1$ polynomials $p_i$ zero. Now $q_j,r_j$ are the
interpolants in $s$ of the first $m+1$ entries of the respective
columns. Each $p_i$ is recovered from $q_j(s_i)-a_{ij}$ by
interpolating in $t$ at the first $m+1$ nodes. This normalization
depends continuously on the data. It also proves closedness
when a fixed error bound is allowed, by taking a subsequence
of the bounded errors.

\paragraph{The two limits in the tests.}
Almost surely the side, factor, anchor positions and two lists
under $\mu$ are limits of corresponding data in accepted squares
on a subsequence. Indeed take successively the closed supports
given by the closures of all such data past each cutoff.
Use such a sequence for one realization, eventually with the
positions separated. Apply Lemma~\ref{ann:panel}. Translate
the lifts of the anchors at the exteriors by horizontal integers
to a bounded set, moving the tested lifts with them. Extract
convergent initial data, including all vectors and accelerations.
At any fixed range of dates the equations now pass to those
for $S_A$ and $S_A^{-1}$. Both directions converge in $C^2$ on
bounded sets. For the inverse direction, compare $G$ with
$S_A^{-1}$ using the uniform lower Lipschitz bound on $F$
and then differentiate $FG=\id$ twice. The negative sums for the central $E$ are finite
in the limit, by the bound on all their partial sums.

For each sufficiently large $l$ take a further subsequence with
the choices of $h$ in \eqref{ann:panel-depth} fixed on every
line, writing $h=h(l)$ locally for this cut date. There are
only finitely many choices for fixed $l$. The tests
\eqref{ann:panel-depth} pass to the limit. The differences
of the two tables of $P_0,P_1$ still admit corrections up
to errors bounded by $O_H(1/l)$, by the preceding interpolation
argument. In this first limit $s_i=f(v_i-v_0)$ and
$t_j=f(u_j-u_0)$ are now the limiting nodes. The two frames
of \S\ref{ann:rigidity} transform all the equations to equations
for $f_A$, with the factors $a_l,a_r$ in the determinants.
The formulas are unchanged if the lift of the base phase is
replaced by another and the entire displaced orbit is moved
with it. At a single step the displacement map and both jets
at the displaced point depend only on the base phase and
the displacement.

By summability in negative time and area absolute continuity,
the central vectors define regular crossings almost surely.
Use the unique contracting vectors with normalized brackets.
From \eqref{ann:panel-depth} we get \eqref{ann:close-dates},
since $(2/3)\cdot49>32$. The recognition argument gives the
exact orbits $\Gamma_r(y)$ and their first and second derivatives
at all tests, with $y=t_j$ or $s_i$. These are regular arguments
almost surely. To justify the assertion, fix the side, a line
mark and $h$ of \eqref{ann:dominated}. Under the dominating
product the opposite argument has a density, since its position
is uniform and $f\ne0$. Thus whenever a property holds for
almost every argument of this mark, the failure of the property
at the test together with this premise has measure zero.
Under $\mu$ the premise holds almost surely for regularity,
by absolute continuity of the phase and the transfer result
in \S\ref{ann:rigidity}. The same reasoning applies to approximate
differentiability of the profile. This use of the implication
avoids imposing any regularity on unused marks in the product
law. Finally $\norm{N_{-l}}\le H$ identifies the transported
transverse vector at each test with the normalized expanding
one. Its bracket with that vector is constant in time and
vanishes in the limit backwards.

It remains to send $l$ to infinity in the two corrected equations.
For each line, use the polynomial
\[
                      J_h=\sum_{0\le r<h}T_4 U_r
\]
in the notation of \eqref{ann:profile}. Subtract its value
and derivative from the two entries of the line, respectively.
This preserves the possibility of correction with the same
errors, since $m\ge4$. We claim
\begin{equation}\label{ann:limits}
 P_0(h)-J_h(y)\longrightarrow {\cal V}(y),\qquad
 P_1(l,h)-J_h'(y)\longrightarrow {\cal V}^{\dagger}(y).
\end{equation}

For clarity, the analytic tail estimate for the canonical curve
gives
\[
 \sup_{|w|<\exp(.8\chi r)}
          \norm{\Gamma_r'(w)-Y_r}=O(\ee^{-1.14\chi r})
\]
in complex coordinates for large $r$. This is the growing-disk
estimate of the regular profile theorem. Since
$\norm{B Y_r}$ is between constant multiples of
$\ee^{-1.01\chi r}$ and $\ee^{-.99\chi r}$, the quadratic
denominator defining $D_r$ by analytic continuation stays
away from zero by a constant times $\ee^{-2.02\chi r}$.
Consequently $\norm{D_r}=O(\ee^{1.03\chi r})$ there.
The imaginary part of $\Gamma_r$ is bounded by integration
from zero. Thus $U_r=O(\ee^{2.06\chi r})$ and on each fixed
disk $U_r-T_4U_r=O(\ee^{-1.94\chi r})$ eventually by Cauchy's
estimate. This gives convergence also for the derivatives.
The future sums in \eqref{ann:traces} after subtraction are
therefore convergent to $\mathcal G$ and $\mathcal G'$.

For the past sum the signed secant formula of the same theorem
gives, at almost every regular argument,
\begin{equation}\label{ann:past}
 \mathop{\rm ap\,lim}_{w\to y}
      \frac{[E(y),E(w)]_a}{w-y}
  =\sum_{r<0}
     [N_{r+1},\diff^2 f_A(\Gamma_r(y))
                         (\Gamma'_r(y),N_r)]_a .
\end{equation}
Here $N_0=E(y)$ in the frame, and the sum is absolutely
convergent. This is the variation with initial point velocity
$\Gamma'_0(y)$ and fixed sine parameter. One may first take
the secant within sets with a uniform past regularity bound
and then use their density points. The individual summands
are the changes of transverse turn, exactly the terms
$B_r^*$ in physical coordinates. Writing
$E=D_0+C_0\Gamma'_0$ along the regular parameters, the
approximate derivative of $C_0$ is the right side of
\eqref{ann:past} minus
$[E(y),D_0'(y)+C_0(y)\Gamma_0''(y)]_a$.
This proves \eqref{ann:limits} by \eqref{ann:traces}. The same
product argument just given permits the use of \eqref{ann:past}
at all our arguments.

The corrections pass to this second limit by \eqref{ann:fit}.
We have obtained the following fact. For $\mu$-almost every
sample, the marks give regular crossings at the corresponding
exteriors, and the two equations \eqref{ann:grid} hold for
the $n$-by-$n$ array of their profiles at $t_j,s_i$, with
$m_0=m$. No bounds on the original correction coefficients
were used in either limit.

\subsection{Two free arguments and a common change of height}
\label{ann:free}

The finite square need not have the invariances of the grid
in \S\ref{ann:rigidity}. To obtain them we will vary just the
last row and the last column.

\paragraph{A set of contacts.}
In the product dominating \eqref{ann:dominated}, draw the last
row mark by first drawing its uniform position $v$ and then
using a new independent uniform variable for the mark conditional
on $h,v$. Do the same for the last column mark with position $u$.
Such realizations can be chosen jointly measurably by
disintegration on standard Borel spaces and the quantile map
after a Borel embedding in $[0,1]$. Write
\[
                         s=f(v-v_0),\qquad t=f(u-u_0).
\]
Include in $d$ the data $h$, the first $m+1$ marks of each
list and the two new auxiliary uniform variables. The last
two marks are now functions $P_d(s),Q_d(t)$. We use the same
notation for the crossings they specify when regular. Use
arbitrary Borel defaults away from their defining sets.

Weight this realization of the product law by the density of
$\mu$ with respect to that product, evaluated at the resulting
data. Restrict to a side of positive probability and normalize.
Thus there is a probability $\pi$ on $(d,s,t)$ absolutely
continuous with respect to the law of $d$ before weighting
times $\dd s\,\dd t$, with two fixed opposite labels.
The two phase marginals are still absolutely continuous for
area. By the normalization in \eqref{ann:fit}, at $\pi$-almost
every triple there are the contacts
\begin{equation}\label{ann:free-contact}
 \begin{aligned}
 {\cal V}_{P_d(s)}(t)+p_{d,s}(t)
                  &={\cal V}_{Q_d(t)}(s)+q_{d,t}(s),\\
 {\cal V}_{P_d(s)}^\dagger(t)+p_{d,s}'(t)
                  &={\cal V}_{Q_d(t)}^\dagger(s)+r_{d,t}(s).
 \end{aligned}
\end{equation}
All degrees are at most $m$. The subscripts are essential.
The two column polynomials are obtained from their first
$m+1$ entries, so depend just on $d,t$. The row polynomial
is interpolated at the first $m+1$ columns, using only the
fixed data and the new row, so depends just on $d,s$.
The assertions about regularity and approximate derivatives
at these arguments hold on the same full set. We use Borel
representatives throughout. For instance an approximate
derivative can be read from limits in measure on shrinking
intervals of the difference quotients, with zero assigned
on failure.

\paragraph{The distribution at the center.}
For this triple take the two crossings
\[
       X(d,s,t)=\mathcal S_t P_d(s),\qquad Z(d,s,t)=\mathcal S_s Q_d(t).
\]
Their base points have absolutely continuous area marginals.
Indeed for an area null set the regular transfer property
applies at the base of $P_d(s)$ for almost every $t$, and
the conditional law of $t$ given $d,s$ has a density.
The other side is identical. Denote height change followed
by choice of the representative on the section by $H_r$.
As in \S\ref{ann:single}, add a common independent uniform
height $j_*\in[0,1]$. The marginals of $H_{j_*}X,H_{j_*}Z$ become
absolutely continuous on their sections. Restrict once to
a positive probability event with both densities bounded
by a fixed constant, and normalize. We denote the resulting
law by $\pi_0$. It is still absolutely continuous with respect
to the original law of $d$ times $\dd j_*\,\dd s\,\dd t$.
Write $\lambda_P,\lambda_Q$ for the finite reference measures
on the two sections.

Adjoin independently a uniform $v\in[0,1]$ and two independent
lists of independent uniforms $s_i,t_j$ on $(0,1)$, now
indexed from zero. Use the total common height change
\[
       r=j_*-(N+1)(1+v),\qquad
       \delta=\ee^r\le\ee^{-N}.
\]
The pair
\begin{equation}\label{ann:baseline}
                      (H_r X(d,s,t), H_r Z(d,s,t))
\end{equation}
has marginals bounded by fixed multiples of
$\lambda_P,\lambda_Q$ uniformly in $N$ and is independent of
the two lists. Its law is changed by $o(1)$ in total variation
under any fixed simultaneous change of height. Indeed after
$j_*$ we have averaged over an interval of length $N+1$.

Write $s^i=s+\delta s_i$, $t^j=t+\delta t_j$, and form the
two lists with marks
\begin{equation}\label{ann:lists}
 \begin{aligned}
        (s_i,P_i^{(N)})&=(s_i,H_r X(d,s^i,t)),\\
        (t_j,Q_j^{(N)})&=(t_j,H_r Z(d,s,t^j)).
 \end{aligned}
\end{equation}
The laws are separately exchangeable. The following observation
will be used for all three translations
\[
       (s,t)\longmapsto(s^i,t),\quad (s,t^j),\quad (s^i,t^j).
\]
Keeping all the other variables, the resulting law differs
from the original one by $o(1)$ in total variation. Indeed
the displacements depend only on the other variables, so one
can use translation continuity in $L^1(\R^2)$ for the density
of $\pi_0$ on each fiber and then dominated convergence.
In particular with probability tending to one the assertions
of \eqref{ann:free-contact} including regularity hold
simultaneously at all the translated arguments for any
prescribed finite number of indices.

\paragraph{Equations at the new arguments.}
For a row, recenter at $t$ and change height by $r$.
Equation~\eqref{ann:scale} gives a polynomial $J_i$ of degree
at most four such that, on the event just described,
\[
 {\cal V}_{P_i^{(N)}}(t_j)
       =\delta^{-2}{\cal V}_{P_d(s^i)}(t^j)+J_i(t_j)
\]
for all tested columns, with the corresponding derivative
formula using $\delta^{-1}$ and $J_i'$. In the latter identity
the approximate derivative is taken for the new profile.
The change-of-profile identity holds almost everywhere and
at the particular tested argument, which suffices to
transform the approximate derivative there. Write $K_j$ for
the corresponding polynomial on a column. Use
\begin{align*}
  \widetilde p_i(w)&=\delta^{-2}p_{d,s^i}(t+\delta w)-J_i(w),\\
  \widetilde q_j(w)&=\delta^{-2}q_{d,t^j}(s+\delta w)-K_j(w),\\
  \widetilde r_j(w)&=\delta^{-1}r_{d,t^j}(s+\delta w)-K_j'(w).
\end{align*}
The transformed values and approximate derivatives satisfy
\eqref{ann:grid} with the last polynomial absorbing the
column derivative as in \eqref{ann:fit}. Their degree bound
is still $m$. Thus every fixed finite square satisfies
these equations with probability tending to one.

\paragraph{The limiting lists.}
Let $\nu$ be the law of all the positions $s_i,t_j$.
For each $i$ the joint law of its row mark and all the
positions is within $o(1)$ in total variation of a measure
bounded by $C\lambda_P\otimes\nu$, with $C$ fixed. Use the
first translation to compare with the first marginal of
\eqref{ann:baseline} and the independent positions. Likewise
for each column use $C\lambda_Q\otimes\nu$. These bounds give
tightness of each marked coordinate and then of the laws of
the two lists, by choosing compact sets with summable error
probabilities. We work in the ambient product of the tori,
vector spaces and position intervals, so no topological
regularity of the section is needed. Pass to a weak limit.
The displayed dominations hold there with no error, by
testing against continuous functions, so in particular all
the limit marks are regular. The positions still have law
$\nu$ and separate exchangeability is preserved.

As in \S\ref{ann:single}, one may pass to this limit jointly
for any finite list of Borel functions each depending on one
mark and all positions. Indeed use Lusin's theorem for the
dominating measures on these coordinates. The exceptional
probabilities have arbitrarily small upper limit. This applies
to the profile, its approximate derivative, stable recentering,
and stable recentering followed by any fixed height change.
For the equations apply it to the two tables of differences
together with their nodes. The limiting data belong to
the closure of the set admitting corrections, since the
probability of this set tends to one. The nodes are distinct
almost surely. By \eqref{ann:fit} this proves the exact equations
\eqref{ann:grid} on the first $m+2$ indices, with $m_0=m$.

Finally consider the pair at the intersection of row and
column zero. Before taking the limit, stable recentering of
the two marks by $t_0,s_0$ respectively gives, modulo dates,
\[
                 (H_r X(d,s^0,t^0), H_r Z(d,s^0,t^0))
\]
with probability tending to one, by the translation and
scaling of the canonical curves. By the third translation
the law of this pair is within $o(1)$ of
\eqref{ann:baseline}. Consequently in the limit the recentered
pair has absolutely continuous crossing marginals, and is
invariant modulo dates under every common height change.
For the latter assertion compare the two laws before and
after any fixed height change and apply the same Lusin argument
to both. The recenterings in the limit are regular almost
surely, also directly by domination by the product of section
measure and $\nu$.

We have constructed precisely the second law of
\S\ref{ann:rigidity}. Its two multipliers would have to
coincide. This contradicts \eqref{ann:signs} and excludes
the two-maximum alternative. Together with \S\ref{ann:single}
and the selection of \S\S\ref{ann:choice}--\ref{ann:levels}
this proves Proposition~\ref{ann:tail}, and hence the real
annulus estimate of Proposition~\ref{ann:floor}.

\section{What is proved in Lean}
\label{sec:formalization}

\subsection{How to read the comparison}

We use Lean 4.37.1 and Mathlib revision
\mbox{\file{58f6e1abecd1dd1ec62c854c5c1d0aa266502bcf}}.
The file \file{comparator.json} lists nineteen theorems.
Their statements and the definitions they use appear together in
\file{Challenge.lean}. This file imports only Mathlib modules
and leaves a proof hole at each of the nineteen statements.
The module \file{Solution.lean} imports the proofs under the same
fully qualified names in an independent environment.
The comparison checks each statement with its definitions.
In particular, the entropy predicate, the resonant normal form
and the numerical enclosures are all specified.

\begin{center}
\small
\begin{tabular}{@{}llr@{}}
\toprule
Result & Subject & Declarations\\
\midrule
A1--A5 & Quadratic family & 8\\
A5 & Entropy threshold at the upper endpoint & 1\\
T4 & Polynomial forces & 1\\
T5 and T6 & Components and the Newhouse slice & 8\\
B & Reversible elliptic resonances & 1\\
\midrule
& Total & 19\\
\bottomrule
\end{tabular}
\end{center}

The first eighteen declarations belong to \lean{Henon.Paper}
and the last to \lean{RobustPositiveEntropy}.
The proof library \file{HenonProof.lean} also includes refinements
used in the text. We distinguish them below from the results
listed in \file{comparator.json}.

\subsection{The quadratic statements}

\begin{description}[style=nextline,leftmargin=1.1em]
\item[\lean{examples}, \lean{rational_turns}, \lean{disk}.]
The first theorem fixes all six initial sites and their
least periods in A1. The next takes positive relatively
prime \(p,q\) with \(2p<q,\ q\ge5\), and proves the two
positive assertions at the explicit parameters of A1.
The third states the area-zero obstruction on the entire
closed disk at the other site at \(5/4\). Larger disks
are handled by the three-cycle case. The positive predicate
in this row is \lean{Robust}, precisely
Definition~\ref{def:robust}. In particular the bound on
the powers is chosen before the constants, a sign is
chosen after them, and the inverse of the perturbation
need not itself satisfy a closeness test.
\item[\lean{residual}, \lean{simultaneous}.]
These compare the assertions on the real parameter line.
The first quantifies over every least period on one
dense \(G_\delta\). The second uses the predicate
\lean{Listed} of \eqref{eq:periods} and requires full
measure as well. Both implications are tested at every
elliptic site. Neither asserts existence everywhere.
For the Liouville, hyperbolic and annular refinements
see \lean{Henon.Refinement.all_periods_refined}.
For the precise trace and turn statements and the
Hausdorff losses see \lean{Henon.finite_turns} and
\lean{Henon.simultaneous}.
\item[\lean{cascade}.]
The predicate \lean{Main} specifies the full sequence
of continuously joined sites, least periods, increasing
turn parametrizations and the first-index choice in A4.
It includes the continuous selection in the whole open
interval and identifies the nonelliptic joins. The
accumulation bound and the conull dense \(G_\delta\)
with \(0\) and all finite flips are in the comparison.
For the limit ratio and the physical infinite chain
see \lean{Henon.Cascade.complete_chain}. The stronger
\lean{Henon.Paper.cascade_joint} uses the same witnesses
for the exclusions, the finite-sweep losses, common
turns, components and the slice conclusions.
\item[\lean{windows}, \lean{upper_endpoint}.]
The former uses the supremum of the elliptic locus, proves
its nonemptiness and upper boundedness and brackets its
supremum between \(28/5\) and 6. On an open interval
strictly inside each sufficiently small left neighborhood
it supplies a continuous elliptic branch of one listed
least period and the conull dense \(G_\delta\) assertion.
The width test in Lean is \(c\eps^8\le(u-l)^3\) with
\(c>0\), equivalent to the displayed exponent \(8/3\)
after changing the constant. The declaration
\lean{upper_endpoint} gives the bound \(\log2\)
for every parameter, equality on exactly the closed ray,
the threshold identification and the strict rational
bracket of Section~\ref{sec:top}. It uses cover entropy
on the compact uniform space \lean{OnePoint} \(\C\).
The period bounds, placement refinements and
the single-scale assertion are developed separately in
\file{HenonProof/Window/}, \file{HenonProof/Spacing/}
and \file{HenonProof/Scale/}. In particular
\lean{Henon.Spacing.spaced} permits either orientation
of the trace and \lean{Henon.Scale.fixed_scale} is for
unit sampling at the specified shrinking radius.
\item[\lean{trace_zero_windows}.]
This A5 comparison fixes a sequence of disjoint ordered intervals
with algebraic ends tending to the elliptic supremum. It gives the
two elementary length bounds, least periods and symmetry on the
closed intervals, analyticity and ellipticity on the open ones,
and strictly decreasing traces with the stated endpoint values.
The unique trace-zero parameter on each branch is algebraic and
has the local assertion for every length from eight on. For listed
lengths the branch admits a relatively conull dense $G_\delta$
of good parameters containing this point. This conclusion refers
to the displayed mark. Membership in the global set of parameters
working at \emph{all} listed marks is not required at this point.
\end{description}
\subsection{The polynomial and component statements}

The predicate \lean{Controls} uses the two different
finite sets in \eqref{eq:shell}. The outer boundary
uses the sampled orbit \(S\), and the holes use every
site of \(O\). The compact control is arbitrary subject
to containing the closed shell. The area floor is for
a carrier and its positive band. A component selected
from that band has positive area but is not assigned
the same floor. In \lean{Multiplicity} the robust finite
families are separated both in space and in exponents.
The infinite assertion concerns the unchanged maps.
A single inverse on the open image works for all the layers.
In \lean{LocalSRB}, ergodicity and entropy refer to the map
equal to $g$ on the compact carrier $L$ and to the identity
off $L$. The derivatives and orbit averages use $g$ itself,
and the unstable test uses the local inverse on $L$.
For this same $g$ and every $J$ such that \lean{PlaneDiffeo}
holds, the very same probability satisfies \lean{SRB}.
Here $g,J$ must be globally $C^2$ and mutually inverse.
The global conclusion tests plaques both on $L$ and in the
whole plane. The determinant condition is needed only on $L$
for this passage. See Section~\ref{sec:components}.

The separate lemma \lean{Henon.Paper.Robust.components_and_slices}
starts with Definition~\ref{def:robust}, a least period and the
closed trace bound. Its finite tests use a compact control containing
the whole tube. It also proves the countable conclusion and, for
$a\ne0$, both multiplicity assertions on the conservative slice.
The proof library and axiom audit also include
\lean{Henon.Paper.cascade_slice_domain} and
\lean{Henon.Paper.windows_slice_domain} for the intersection of
the open multiplicity sets, and \lean{Henon.entropy_zero},
\lean{Henon.exponent_zero} and \lean{Henon.no_srb_zero} at zero.
Here the predicate \lean{AdmitsSRB} requires a strictly positive
exponent and entropy. These refinements are outside the comparison
list.

\begin{description}[style=nextline,leftmargin=1.1em]
\item[\lean{polynomial}.]
This statement includes all of T4, with these controls
and components. The coefficient of
degree \(i+1\) has index \(i\) in \lean{Fin D}. The constant
term is the last coordinate. \lean{polynomialGood} requires
exact degree. The full-space claim is for this actual
success set. On each line outside the dimensional exception
it also tests the complements of the unions of failure
sets over all periods on the trace and turn lines.
Values outside the indicated elliptic ranges contribute
no failures. The proof needs the freedom of the nonconstant
coefficients after removing exceptional shapes. It gives
no assertion for an arbitrarily specified exceptional
shape or a prescribed constant term.
\item[\lean{components_examples}, \lean{components_rational}.]
These use the same sites and turns as A1, including
the three-cycle at \(5/4\). Each gives T5 and, for a
nonzero parameter, the stable finite and accumulating
Newhouse assertions of T6.
\item[\lean{components_residual}, \lean{components_listed}.]
These give the same conclusions at all elliptic sites
of A2 and A3 respectively, with a common parameter set
within each statement. The second requires full measure
and the listed lengths. Neither asks for a common
perturbation tolerance over all orbits.
\item[\lean{components_cascade}, \lean{components_windows}.]
These give the same strengthening on the A4 chain and
on the A5 windows. Both include the \(\sigma\)-finite
gauge loss and an open dense conull subdomain with
that loss for each prescribed finite multiplicity on
the conservative slice. For the cascade the good set
in the \(H_a\) coordinates still includes zero.
\item[\lean{components_trace_zero}.]
For every $n\ge8$ the comparison gives T5 and T6 at an algebraic
parameter between $28/5$ and $\TopA$ where a mark of least period
$n$ has trace zero. The sequence is strictly increasing and tends
to $\TopA$. The joint theorem \lean{Henon.Paper.windows_joint}
uses the very same windows for the scale selection, the trace-zero
parameters and both applications. It also records the finite loss
on the selected branch for a listed period.
\item[\lean{newhouse}.]
The parameter is \(3\), the transformed site is
\((1/3,-1/3)\), and \(b=-1\) in Newhouse's convention.
For each finite count, neighborhood and entropy ceiling
there is a common interval, and an infinite sequence
accumulates at the central site for \(a=3\).
The last conjunct gives the failure of residual absence
on the real parameter line. It does not assert a result
on a dissipative slice.
\end{description}

\subsection{Reversible elliptic resonances}

The declaration \mbox{\lean{RobustPositiveEntropy.theoremB}} formalizes
\hyperref[result:B]{Theorem B} of Section~\ref{result:B}.
The proof in Section~\ref{sec:proof-B} treats both directions
\(f,f^{-1}\) at the fixed point, with the order and class fixed
before the constants. The predicates \lean{AllScales} and
\lean{AllBands} record the two conclusions in original time.

\subsection{Supporting proofs}

\paragraph{The maximal common turn set.}
Take all turns in \((0,1/2)\) where both branches of A1 pass
the one-step disk test in both directions at every radius.
For \(m\ge12\), smoothing and restriction identify the \(C^m\)
and \(C^{m-1,1}\) sets (\lean{Core.turns_equal}).
At each radius a smaller disk gives local uniformity as the sites move.
Intersecting the open conditions at radii \(1/(n+1)\) gives a \(G_\delta\),
dense by the rational turns in \lean{Core.marked_parameters}.
Its irrational part is also dense \(G_\delta\). Both parameter
homeomorphisms preserve these properties. The band tests hold
at every common turn and at \(3,4\). For each fixed radius, count
and upper bound they hold locally uniformly on an open set
containing \(3,4\) and relatively dense in \((-1,4]\)
(\lean{Core.maximal_turns}).

\paragraph{Area and entropy.}
For an invariant Borel part of positive area in a compact
invariant set, \lean{SmoothPair.rate_compact} gives existence and
integrability of the top exponent almost everywhere, and
\lean{planeFormula} identifies its mean with metric entropy.
The entropy upper bound for a general invariant probability
on a compact set is \lean{SmoothPair.ks_upper}.
For a global smooth pair, the unstable conditional measures
and the selection of a positive-entropy component are treated
in \lean{SmoothPair.unstable} and \lean{AreaPart.srb_above}.
The countable decomposition on the positive locus is
\lean{SmoothPair.positive_decomposition}. These results are in
the \file{OpenDenseSquare} library.

\paragraph{Independent conservative counterexample.}
The declaration \lean{newhouse_counterexample} gives
one SRB measure in the specified \(1/20\) disk on an
interval about \(3\), the nonresidual assertion,
any prescribed finite count of distinct SRB probabilities
nearby in separated entropy intervals, and infinitely
many mutually singular probabilities at \(3\) with
decreasing exponents and entropies tending to zero and
supports in disks of radii \(2^{-n}\). This is the
independent square argument in Section~\ref{sec:newhouse}.
The finite assertion here records distinctness.
In \lean{Henon.stable_three} the disjoint rate intervals
also give mutual singularity, since the probabilities
concentrate on distinct level sets of the same exponent.
The full-measure basin common to the continuous tests
yields a Borel set of full area in each selected part
by \lean{AreaPart.area_basin}. This gives the assertion of \lean{Henon.Paper.newhouse}.

\subsection{Computations and the scope of checking}

Two reductions are useful when reading the machine proofs. First,
a theorem about returns may have an explicit input describing a
square, signs of coefficients or successful arithmetic tests.
To see the unconditional statement follow it through the solution
module. For example, \lean{Henon.Paper.polynomial} supplies both
the radial and angular arguments. Likewise
\lean{Henon.Paper.cascade_joint} includes the physical chain, and
\lean{Henon.Paper.upper_endpoint} compares the topological definition
with a supremum defined solely by the existence of elliptic sites.
The hyperbolic plateau at the end of Section~\ref{sec:top} uses
external results and is outside the formal claims.
The restriction to powers of two in
Section~\ref{sec:binary-sweeps} is an informal supplement.
Its additional reflected sweeps and the limitation on their
widths are independent of all the comparison theorems.

Second, Lean treats the approximate polynomials and inverse as
proposed witnesses. It verifies their sizes, residuals, tails and
action on balls. At the upper endpoint it checks directed bounds
against the orbit recurrence. These proofs include the passage
from finite bounds to infinite assertions and require no trust
in the numerical search. Appendix~\ref{sec:certificates} explains
the encoding.

Local checks compare the nineteen statements and their definitions
in separate environments. Kernel replay uses separate exports
and the default Lean kernel. The axiom audit also covers thirty-five
supplementary results, including the exact disk threshold and the
independent proof at \(3\). The proofs use only \lean{propext},
\lean{Classical.choice} and \lean{Quot.sound}. None depends on a
statement hole. Checking the informal quantifiers and the meaning
of SRB measures requires reading Sections~\ref{sec:results}
and~\ref{sec:components} alongside the comparison notes above.

\subsection{Sources, credits and review}

The results and arguments originated in unpublished research notes.
GPT-6.3 Astra (Persistent Mode) assisted with the research, proofs
and computational proposals. This manuscript and the accompanying
\href{https://github.com/junyucao1024/henon-robust-entropy}{Lean 4 formalization on GitHub}
can be read without the notes. Priority and novelty remain unverified.

The Lean project extends earlier AI-assisted proofs of the branch,
plane and counterexample results. Local arguments are in \file{HenonLocal},
parameter arguments in \file{HenonProof}. The \file{OpenDenseSquare}
extension in \file{vendor/open-dense} contains the square and annulus
proofs and parts of the plane theory. The files \file{formalization.yaml}
and \file{NOTICE} record revisions, adaptations and licences for the
Open Dense and small-parameter standard map projects, the OpenAI
standard map development and the KAM-dev strip estimates adapted
through it. The moderate-threshold project is related work only.
This project uses the Apache License 2.0.

OpenAI Codex (GPT-6, persistent mode) assisted with the formalization,
certificates, exposition and checks. Two additional Codex workers
contributed in particular to the annulus estimate, single-center windows
and secondary sampling. Mathematical checks and comparisons with the
text were automated self-review. Independent human review of this
version is unconfirmed.

\end{document}